\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{longtable}
\usepackage{hyperref}
\hypersetup{colorlinks=true, urlcolor=blue, linkcolor=black, citecolor=black, pdftitle={Improving Razmyslov's (1974) bound: the Nagata-Higman index is at most n\textasciicircum 2-2 for n>=3, and other miscellanea}, pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Arc}{\operatorname{Arc}}
\title[The Nagata--Higman index is at most $n^2-2$]{Improving Razmyslov's (1974) bound:\\ the Nagata--Higman index is at most $n^2-2$ for $n\ge3$,\\ and other miscellanea}
\author{Dave Goel}
\dedicatory{\normalfont\footnotesize First version: October 27, 2026. This version (1.96): November 24, 2026.}

\begin{document}

\begin{abstract}
Let $d(n)$ be the least $m$ such that every associative algebra over a field of characteristic zero satisfying $x^n=0$ also
satisfies $x_1x_2\cdots x_m=0$ (the Nagata--Higman index). Razmyslov proved $d(n)\le n^2$ in 1974, and the Kuzmin (1975) conjecture
is $d(n)=n(n+1)/2$. We prove $d(n)\le n^2-1$ for $n\ge2$ and $d(n)\le n^2-2$ for $n\ge3$; in particular $d(6)\le34$.\footnotemark{} The proof
uses Formanek's criterion in cycle form and studies, one isotypic block of $S_N$ at a time, the span of the $N$-cycles inside the
block: a block with two corners meets this span exactly when its shape is a self-conjugate hook, and for every $k\ge2$ the block of
$(k+1,2,1^{k-1})$, which has three corners, meets it too. The next step, $d(n)\le n^2-3$, reduces to one statement about the block of
$(n^{n-2},n-1,n-2)$; for every $n\ge4$ we prove the part of it that concerns the constituents with at most two rows of length $3$, and
for $n=5$ the whole statement (computer-assisted). Through the hook theorem the question becomes one about the polynomial identities of
Kemer's superalgebras $M_{k,l}$ over the Grassmann algebra: lower bounds for their PI degrees give upper bounds for $d(n)$, and the
lower half of the Samoilov (2010) conjecture on these PI degrees would give $d(n)<\frac89n^2$ for $n\ge3$.
\end{abstract}

\maketitle
\footnotetext[1]{\raggedright This is an expanded version of the following focused version~\cite{Go26}: \url{https://hexagonmath.org/2611.00526}}

\section{Introduction}\label{sec:intro}

Let $d(n)$ be the Nagata--Higman index of nil algebras of index $n$ in characteristic zero (defined in Subsection~\ref{subsec:NH}).
Below, $\lambda\vdash N$, $C_N$ is the span of the $N$-cycles in $F[S_N]$, $I_\lambda$ is the isotypic block of $\lambda$ and $U_\lambda:=C_N\cap I_\lambda$; $\operatorname{PIdeg}$ is the least degree of a polynomial identity, here of Kemer's superalgebras $M_{k,l}(\Lambda)$ over the Grassmann algebra $\Lambda$ (Section~\ref{sec:PI}). Our main results, each with the best result before this paper:

{\footnotesize
\renewcommand{\arraystretch}{1.1}
\begin{longtable}{|p{0.46\textwidth}|p{0.43\textwidth}|}
\hline
\textbf{New result} & \textbf{Best result before this paper}\\
\hline
\endfirsthead
\hline
\textbf{New result} (continued) & \textbf{Best result before this paper}\\
\hline
\endhead
$d(n)\le n^2-2$ for every $n\ge3$ (Theorems~\ref{thm:A}, \ref{thm:B}) &
$d(n)\le n^2$ (Razmyslov 1974 \cite{Ra74}), still called the best known upper bound in 2022 \cite{Ro22}\\
\hline
$d(6)\le34$ &
$d(6)\le36$ \cite{Ra74}; Higman's recursion gives $43$ \cite{Hi56}, from $d(5)\le21$\\
\hline
The images of the star elements, the conjugates of the Jucys--Murphy element $J_N$, generate $\End(S^\lambda)$ for every $\lambda\vdash N$ with at
least two removable corners (Theorem~\ref{thm:C}) &
None known to us; $J_1,\dots,J_N$ generate only the commutative Gelfand--Tsetlin algebra \cite{OV96}\\
\hline
A block with two corners meets the span $C_N$ of the $N$-cycles if and only if $\lambda$ is a self-conjugate hook
(Theorem~\ref{thm:D}) &
No classification known to us; the self-conjugate hooks meet $C_N$ (standard polynomial; cf.\ Kostant \cite{Ko58}), and $(3,3,2)$ does not, as $M_{1,2}(\Lambda)$ has no identity of degree $8$ (Vishne \cite{Vi02}; Lemma~\ref{lem:kemer})\\
\hline
The blocks $(k+1,2,1^{k-1})$, $k\ge2$, with three corners, meet $C_N$ (Theorem~\ref{thm:Dthree}; one finite computation) &
For $k=2$, $(3,2,1)$: classical ($[[x_1,x_2]^2,x_1]$ is Hall's identity of $M_2(F)$ and one of Popov's identities of $M_{1,1}(\Lambda)$ \cite{Po82}; Lemma~\ref{lem:kemer}); no infinite family known to us\\
\hline
Every staircase block $\mathrm{St}_m=(m,m-1,\dots,1)$, $m\ge2$, meets $C_N$; equivalently $\operatorname{PIdeg}\bigl(\bigoplus_{k+l=m-1}M_{k,l}(\Lambda)\bigr)=m(m+1)/2-1$
(Theorem~\ref{thm:staircase}) &
Kuzmin's element behind $d(n)\ge n(n+1)/2$ \cite{Ku75}, not known to lie in a single block; for $m\le3$ classical (Amitsur--Levitzki \cite{AL50}; Hall and Popov \cite{Po82})\\
\hline
$\operatorname{PIdeg}(M_{k,l}(\Lambda))\ge(k+1)(2l-k+1)$ for $1\le k\le l$ (Proposition~\ref{prop:PIresults}(d)) &
$(k+1)(l+1)-1$, from the hook theorem \cite{BR87}\\
\hline
The Samoilov (2010) conjecture holds for $M_{2,2}(\Lambda)$: $\operatorname{PIdeg}(M_{2,2}(\Lambda))=14$
(Theorem~\ref{thm:samoilov22}, computer-assisted) &
$9\le\operatorname{PIdeg}(M_{2,2}(\Lambda))\le14$: $9$ because the subalgebra $M_{1,2}(\Lambda)$ has no identity of degree $8$ (Vishne \cite{Vi02}), $14$ by Samoilov \cite{Sa10}; exact values were known for $M_{1,1}(\Lambda)$
($5$, Popov \cite{Po82}) and $M_{1,2}(\Lambda)$ ($9$, Vishne \cite{Vi02,Vi11})\\
\hline
For $n\ge3$: $d(n)\le n^2-3$ follows from one block statement, $U_{B(n,2)}=0$ with $B(n,2)=(n^{n-2},n-1,n-2)$, true for $n=4,5$ (through $d(4)=10$ \cite{VL93}); $d(n)\le n^2-k-1$, $k\le5$, from finitely
many (Theorems~\ref{thm:E}, \ref{thm:F}) &
Formanek's criterion \cite[Thm.~5]{Fo90} involves all blocks of the box jointly; no reduction to single blocks known to us\\
\hline
On $B(n,2)$, $n\ge4$, $N=n^2-3$: the kernel $K_{B(n,2)}$ (Subsection~\ref{subsec:Bdepth}) has no conjugation type with at most two columns, and every type of depth at most $n-1$ or with at most two rows
of length $3$ is $(3,1^{N-3})$, once (by hand up to finite exact computations); partial results on the deeper types (Section~\ref{sec:Bn2}) &
None; the block and its kernel are introduced here\\
\hline
If the lower half of the Samoilov (2010) conjecture holds for $M_{a,b}(\Lambda)$, $b-a\le1$, then $d(n)<\frac89n^2$ for $n\ge3$
(Theorem~\ref{thm:H}) &
No link between these PI degrees and $d(n)$ known to us\\
\hline
\end{longtable}}

\emph{In more detail}, each with its place in the literature:
{\small
\begin{itemize}[leftmargin=*, itemsep=1pt, topsep=3pt]
\item $d(n)\le n^2-2$ for every $n\ge3$ (Theorems~\ref{thm:A} and~\ref{thm:B}); to our knowledge, the first improvement for
general $n$ of Razmyslov's bound $d(n)\le n^2$ of 1974 \cite{Ra74}. In particular $d(6)\le34$.
\item The images of the star elements, the conjugates of the Jucys--Murphy element $J_N$ \cite{Ju74,Mu81}, generate $\End(S^\lambda)$
whenever $\lambda$ has at least two removable corners (Theorem~\ref{thm:C}).
\item A block with two corners meets the span of the $N$-cycles only for the self-conjugate hooks, and there in the image
of the standard polynomial (Theorem~\ref{thm:D} and Lemma~\ref{lem:H}; cf.\ Kostant \cite{Ko58}); an infinite family of blocks with three corners meets it
(Theorem~\ref{thm:Dthree}, through the Amitsur--Levitzki theorem \cite{AL50} and one finite computation).
\item Every staircase block meets the span of the $N$-cycles (Theorem~\ref{thm:staircase}): the element behind Kuzmin's
lower bound $d(n)\ge n(n+1)/2$ \cite{Ku75} lies in a single block.
\item Steps toward the Kuzmin (1975) conjecture $d(n)=n(n+1)/2$ \cite{Ku75}: for $n\ge3$, $d(n)\le n^2-3$ follows from the single statement
$U_{B(n,2)}=0$ (Theorem~\ref{thm:E}), which holds for $n=4,5$ (through $d(4)=10$ \cite{VL93}); and $d(n)\le n^2-k-1$, $k\le5$, follows from finitely many block
statements (Theorem~\ref{thm:F}).
\item On the first open block $B(n,2)$, for every $n\ge4$: its kernel has no conjugation type with at most two columns, and every type of depth at most $n-1$
or with at most two rows of length $3$ is $(3,1^{N-3})$, and it occurs once (Section~\ref{sec:Bn2}; by hand up to finite exact computations). In its
layers $b=3$ ($a\le(n^2-3)/2$) and $b=4$ ($4\le a\le(n^2-4)/2$), no eigenvector of the pencil at $\kappa=n$ has $y$-order $1$ (Theorem~\ref{thm:Aone},
Corollary~\ref{cor:Aonefour}; finitely many cases computed); no earlier result of this kind is known to us. At $b=3$ and $\kappa=n$, no $\varphi_f$ with $f\in\mathrm{K}_n(n)_\tau$, $\tau=(n^2-a-3,a,3)$, $3\le a\le(n^2-3)/2$, has $y$-order $0$ either (Theorem~\ref{thm:Azero}); with Theorem~\ref{thm:EO}, $\mathrm{K}_n(n)_\tau=0$ on the whole layer $b=3$ (Corollary~\ref{cor:Lthree}; new in type form for $n\ge7$ and $a\ge n-1$, and for $n=4,5,6$ a second proof of results computed here).
\item A transfer from the polynomial identities of Kemer's superalgebras \cite{Ke91}: the lower half of the Samoilov (2010)
conjecture \cite{Sa10} would give $d(n)<\frac89n^2$ (Theorem~\ref{thm:H}); and Samoilov's conjectured value
$\operatorname{PIdeg}(M_{2,2}(\Lambda))=14$ holds (Theorem~\ref{thm:samoilov22}, computer-assisted).
\end{itemize}}

\subsection{The Nagata--Higman theorem}\label{subsec:NH}
Let $F$ be a field of characteristic zero. Dubnov and Ivanov \cite{DI43}, Nagata \cite{Na52} and Higman \cite{Hi56} proved
that a nil algebra of bounded index is nilpotent: for every $n$ there is a number $m$ such that every associative (not
necessarily unital) $F$-algebra satisfying $x^n=0$ for all $x$ also satisfies $x_1x_2\cdots x_m=0$ for all $x_1,\dots,x_m$.
The theorem is also called the Dubnov--Ivanov--Nagata--Higman theorem \cite[\S5]{Dr23}; Higman's proof gives $m=2^n-1$.
The least such $m$ is the \emph{Nagata--Higman index} $d(n)$. Equivalently, $d(n)$ is the
least $m$ such that $x_1\cdots x_m$ lies in the T-ideal of the free algebra generated by $x^n$ \cite[\S1.3]{Ro22}; this is the
form we use (Section~\ref{sec:criterion}).

\subsection{Bounds and known values}\label{subsec:bounds}
Razmyslov \cite[final remark]{Ra74} proved $d(n)\le n^2$, using the trace identities of the matrix algebra $M_n(F)$ and the Cayley--Hamilton
theorem. Procesi \cite{Pr76} and Formanek \cite{Fo86,Fo87,Fo91} connected $d(n)$ with the degrees of generators of the invariants of
several $n\times n$ matrices; see \cite[Thm.~5.6]{Dr23}. In the other direction, Kuzmin \cite{Ku75} proved $d(n)\ge n(n+1)/2$,
by the word $x_2x_1x_2x_1^2\cdots x_2x_1^{n-1}$ (of degree $n(n+1)/2-1$, which does not lie in the T-ideal of $x^n$)
(see \cite[Thm.~1.7]{Do18}), and Kuzmin conjectured that $d(n)=n(n+1)/2$.

The exact values $d(1)=1$, $d(2)=3$ and $d(3)=6$ are classical (Dubnov \cite{Du35}, see \cite{Dr23}; for $n=3$ also Higman
\cite{Hi56}), and $d(4)=10$ was computed by Vaughan-Lee \cite{VL93} with a computer. An independent computation (ranks of the
relevant matrices modulo two primes; Appendix~\ref{app:dfour}) confirms $d(4)\le10$, and so $d(4)=10$ by Kuzmin's bound. Higman's argument gives
$d(n)\le2d(n-1)+1$ \cite{Hi56} (the same recursion, for characteristic $p>n$, appears in \cite[proof of Lemma~4.4]{Lo12}); with $d(4)=10$ this gives $d(5)\le21$.
For $n=5$, Shestakov and Zhukavets \cite{SZ04}, using Vaughan-Lee's reduction \cite{VL98} to superalgebras with at most $5$ generators, confirmed
Kuzmin's conjecture for $2$-generator superalgebras satisfying $x^5=0$ (they are nilpotent of degree $15$).

To our knowledge, in characteristic zero the bound $n^2$ has not been improved since 1974 for general $n$. Drensky \cite{Dr23} gives $n(n+1)/2\le d(n)\le n^2$
as ``the best known bounds'', Romano \cite[\S1.3]{Ro22} writes that $n^2$ ``to this day remains the best known upper bound'', and
Procesi \cite[Thm.~5.14]{Pr26}, stating Razmyslov's degree bound $n^2$ for the matrix invariants, calls it ``at the moment the best
result''. (For positive characteristic and for finitely generated nil algebras see Klein \cite{Kl00}
and Domokos \cite{Do18}.)

\subsection{Results}
\begin{mainthm}\label{thm:A}
For every $n\ge2$, $d(n)\le n^2-1$.
\end{mainthm}

\begin{mainthm}\label{thm:B}
For every $n\ge3$, $d(n)\le n^2-2$.
\end{mainthm}

Theorems~\ref{thm:A} and~\ref{thm:B} improve Razmyslov's bound $d(n)\le n^2$ of 1974 \cite{Ra74}, which, to our knowledge, had not been improved for general $n$ (Subsection~\ref{subsec:bounds}). Once Formanek's criterion is available, the proof of Theorem~\ref{thm:A} is short (Lemma~\ref{lem:onecorner}), but we have not found Theorem~\ref{thm:A} in print. With Kuzmin's bound, $n(n+1)/2\le d(n)\le n^2-2$ for $n\ge3$. Since $d(n)$ is known for $n\le4$, and $d(5)\le21$ (Subsection~\ref{subsec:bounds}), the new values begin at $n=6$:
$d(6)\le34$ (Higman's recursion gives $d(6)\le43$).

The remaining results concern single isotypic blocks. For $\lambda\vdash N$ let $I_\lambda\subseteq F[S_N]$ be the isotypic block
of $\lambda$, let $C_N$ be the span of the $N$-cycles, and put $U_\lambda:=C_N\cap I_\lambda$. Let $K_\lambda$ be the set of
elements of $I_\lambda$ whose coefficient vanishes on every permutation with a fixed point; $K_\lambda\supseteq U_\lambda$ for $N\ge2$. The \emph{star elements} are
$X^{(j)}:=\sum_{i\ne j}(i\,j)\in F[S_N]$, $1\le j\le N$.

\begin{mainthm}\label{thm:C}
Let $\lambda\vdash N$ have at least two removable corners. Then the operators $\rho_\lambda(X^{(j)})$, $1\le j\le N$, generate
$\End(S^\lambda)$ as a unital algebra; equivalently, only the scalars commute with all of them. (If $\lambda$ is a rectangle, every
$\rho_\lambda(X^{(j)})$ is a scalar.)
\end{mainthm}

The star element $X^{(N)}$ is the Jucys--Murphy element $J_N=\sum_{i<N}(i\,N)$ \cite{Ju74,Mu81}, and each $X^{(j)}$ is conjugate to it; the Jucys--Murphy elements $J_1,\dots,J_N$ together generate only a commutative subalgebra of $F[S_N]$, the Gelfand--Tsetlin algebra \cite{OV96}.

\begin{mainthm}\label{thm:D}
Let $\lambda$ have exactly two removable corners. Then $U_\lambda\ne0$ if and only if $\lambda$ is a self-conjugate hook
$(k,1^{k-1})$, $k\ge2$; in that case $U_\lambda$ is one-dimensional, spanned by an explicit element $f_\Gamma$
(Section~\ref{sec:blocks}). In particular, for $n\ge3$ and $1\le j\le n-2$, $U_\lambda=0$ for $\lambda=(n^{n-j},(n-j)^j)$, the
$n\times n$ box minus a $j\times j$ square.
\end{mainthm}

For the hook $(k,1^{k-1})$ the element $f_\Gamma$ is, up to a nonzero scalar, $\Phi(s_{2k-2})$: the image of the standard
polynomial $s_{2k-2}$ under the bijection $\Phi$ from words onto $N$-cycles of Section~\ref{sec:criterion} (Lemma~\ref{lem:H}; cf.\
Kostant \cite{Ko58}). We also record which standard polynomials
lie in the T-ideal of $x^n$: for $n\ge2$, $s_m\in(x^n)^T$ if and only if $m\ge2n-1$ (Proposition~\ref{prop:standard}). We make no
novelty claim here. That $s_{2n}\in(x^n)^T$ (and hence $s_m\in(x^n)^T$ for $m\ge2n$) follows from the Amitsur--Levitzki theorem
\cite{AL50} and Procesi's theorem that the T-ideal of $x^n$ contains every identity of $M_n(F)$ \cite[Cor.~4.8]{Pr76} (see also
\cite{Fo90}), and also directly from the Grassmann trick of Rosset's proof of the Amitsur--Levitzki theorem \cite{Ros76}; the sharp
case $m=2n-1$ uses a sign test.

Beyond two corners we have one infinite family:

\begin{mainthm}\label{thm:Dthree}
For every $k\ge2$, let $A_k:=(k+1,2,1^{k-1})$, a self-conjugate partition of $N=2k+2$ with three removable corners. Then
$U_{A_k}\ne0$; an explicit nonzero element is built from the standard polynomial $s_{2k}$ with one extra letter inserted after an even
number of letters (Theorem~\ref{thm:threecorners}).
\end{mainthm}

It goes one corner beyond the self-conjugate hooks of Theorem~\ref{thm:D}; to our knowledge, no earlier block with three corners was known to meet $C_N$.

The proof combines the Amitsur--Levitzki theorem, the supertrace identities of the matrix superalgebra $M_{1,1}(\Lambda)$ over the
Grassmann algebra $\Lambda$, and a finite exact computation (1024 cases; step (4) of the proof of Theorem~\ref{thm:threecorners}).

\begin{mainthm}[conditional]\label{thm:E}
Let $n\ge3$ and $B(n,2):=(n^{n-2},n-1,n-2)$. If $U_{B(n,2)}=0$, then $d(n)\le n^2-3$. The hypothesis fails for $n=3$, holds for
$n=4$ (by $d(4)=10$ \cite{VL93} and Proposition~\ref{prop:criterion}) and for $n=5$ (by $d(5)\le21$,
Subsection~\ref{subsec:bounds}, and Proposition~\ref{prop:criterion}), and is open for $n\ge6$.
\end{mainthm}

Its conclusion would be one more step from Razmyslov's bound $n^2$ \cite{Ra74} toward Kuzmin's conjectured value $n(n+1)/2$ \cite{Ku75}.

\begin{mainthm}\label{thm:F}
Let $n\ge3$ and $k\le5$. The bound $d(n)\le n^2-k-1$ follows from a finite, explicit list of statements about the blocks of finitely many
shapes obtained from the $n\times n$ box by removing a small partition at its corner: kernel statements, and, where a
shape has three parents, a level-two condition. For $k=3$ and $n\ge4$, all but three statements of the list are proved;
the three that remain are each about one block or one conjugate pair of blocks; they hold for $n=4$ (by $d(4)=10$
\cite{VL93}); for $n=5$ the first of them (the hypothesis of Theorem~\ref{thm:E}) holds and the other two are
open; all three are open for $n\ge6$.
\end{mainthm}

Like Theorem~\ref{thm:E}, it rests on Formanek's criterion \cite[Thm.~5]{Fo90} (Proposition~\ref{prop:criterion}).

The same reduction holds for every $k$, with conditions of higher level where a shape has more than three parents, under a
side condition that holds for $k\le12$ exactly when $k<n(n-1)$ (Corollary~\ref{cor:program}, Remarks~\ref{rem:side} and~\ref{rem:table}).

For the kernels themselves we give a uniform tool (Section~\ref{sec:casimir}): for every $n$ and every partition $\nu\ne(n^n)$ inside the
$n\times n$ square, with $\lambda(\nu)$ the box with $\nu$ removed at its corner (a partition of $N=n^2-|\nu|$), each irreducible constituent
of $K_{\lambda(\nu)}$ under conjugation by $S_N$ has at most $|\nu|$ columns, and the
joint kernel of all box shapes of one size is determined exactly by Kronecker coefficients of the box (Theorems~\ref{thm:casimir}
and~\ref{thm:jointkernel}). This gives no new bound by itself.

Finally (Section~\ref{sec:PI}) we translate the block problem into polynomial identities of Kemer's superalgebras $M_{k,l}(\Lambda)$~\cite{Ke91}: an
element of $C_N$ lies in the block $I_\lambda$ exactly when its polynomial is an identity of each $M_{r-1,c-1}(\Lambda)$, one for each corner
$(r,c)$ of $\lambda$ (Lemma~\ref{lem:kemer}). In this language the results above give, among other things, the lower bound
$\operatorname{PIdeg}(M_{k,l}(\Lambda))\ge(k+1)(2l-k+1)$ for $1\le k\le l$. Conversely, lower bounds for these PI degrees give upper bounds
for $d(n)$. Samoilov \cite{Sa10} proved that $\operatorname{PIdeg}(M_{a,b}(\Lambda))\le(a+1)(2b+1)-1$ for $a\le b$ and conjectured that this is
sharp; the open lower half of Samoilov's conjecture is the input that this route needs:

\begin{mainthm}[conditional]\label{thm:H}
Let $n\ge2$, $1\le a\le b\le n-1$ and $S:=(n-a)(n-b)$. If $\operatorname{PIdeg}(M_{a,b}(\Lambda))\ge n^2-S+1$, then $d(n)\le n^2-S$. In particular:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item if $\operatorname{PIdeg}(M_{a,a}(\Lambda))\ge\gamma a^2$ for all large $a$, with a constant $\gamma>1$, then
$d(n)\le\bigl(1-\bigl(\frac{\gamma-1}{\gamma+1}\bigr)^2+o(1)\bigr)n^2$;
\item if the lower half of Samoilov's conjecture holds for the algebras $M_{a,b}(\Lambda)$ with $b-a\le1$, then for every $n\ge3$,
$d(n)\le n^2-\lfloor(n+2)/3\rfloor\lfloor(n+4)/3\rfloor$, which is less than $\frac89n^2$.
\end{enumerate}
\end{mainthm}

We prove $\operatorname{PIdeg}(M_{a,a}(\Lambda))\ge(a+1)^2$ (Proposition~\ref{prop:PIresults}(d); its order $(a+1)^2-1$ is classical, by the
hook theorem, and (d) adds $1$); this is the constant $\gamma=1$ and gives only
Theorem~\ref{thm:A}. At $a=2$ a computer-assisted computation gives Samoilov's value $\operatorname{PIdeg}(M_{2,2}(\Lambda))=14$
(Theorem~\ref{thm:samoilov22}), so the Samoilov (2010) conjecture holds for $a=b=2$; it gives no new bound on $d(n)$. Samoilov's theorem gives $\gamma\le2$, and Samoilov's conjecture is $\gamma=2$. So any constant $\gamma>1$ in a lower bound would
give a saving quadratic in $n$. By Samoilov's theorem and Lemma~\ref{lem:reach}, for $n\ge3$ no single algebra $M_{a,b}(\Lambda)$ gives more than (b) through
Theorem~\ref{thm:H}, and no argument
through one shape can give more (Corollary~\ref{cor:ceiling}). The last statement rests on the staircases $\mathrm{St}_m=(m,m-1,\dots,1)$:
every staircase block meets the span of the $N$-cycles, that is, $U_{\mathrm{St}_m}\ne0$ for every $m\ge2$, or equivalently
$\operatorname{PIdeg}\bigl(\bigoplus_{k+l=m-1}M_{k,l}(\Lambda)\bigr)=m(m+1)/2-1$ (Theorem~\ref{thm:staircase}). The element we use is the one
behind Kuzmin's lower bound \cite{Ku75}; what is new, as far as we know, is that it lies in a single
block.

For the first open block $B(n,2)$, $n\ge4$ (Section~\ref{sec:Bn2}), and for the block $\lambda(3,1,1)$ of statement~(iii) in the proof of Theorem~\ref{thm:F} (Section~\ref{sec:L311}) we prove the partial results listed below. For $B(n,2)$ only the types with three columns, $\kappa'_3\ge3$ and depth at least $n$ remain open, and only for $n\ge6$ (for $n=4$ and $n=5$, $U_{B(n,2)}=0$ holds, see Theorem~\ref{thm:E}; for $n=5$ the whole kernel is computed, with a computer-assisted step, Theorem~\ref{thm:Bfive}).

\subsection*{What is proved, what is computer-assisted, and what is open}
For the reader's convenience we list the status of the main statements. ``By hand'' means that no step uses a computer; the finite exact computations used by items of (a) are named there.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item \emph{Proved by hand.} $d(n)\le n^2-1$ for $n\ge2$ and $d(n)\le n^2-2$ for $n\ge3$ (Theorems~\ref{thm:A}
and~\ref{thm:B}); the star elements (Theorem~\ref{thm:C}); the blocks with two corners (Theorem~\ref{thm:D}); the staircase blocks
(Theorem~\ref{thm:staircase}); the reductions of Theorems~\ref{thm:E} and~\ref{thm:F} and Corollary~\ref{cor:program}; the Casimir criterion
(Theorems~\ref{thm:casimir} and~\ref{thm:jointkernel}); the PI dictionary and the transfer (Lemma~\ref{lem:kemer}, Theorem~\ref{thm:H},
Proposition~\ref{prop:PIresults}(a), (d)). For the first open block $B(n,2)$ and every $n\ge4$: $K_{B(n,2)}$ has no conjugation type with at most two columns (Corollary~\ref{cor:firstlayer}(b)), and every type of depth
at most $n-1$ (Theorem~\ref{thm:Bdepth}) or with $\kappa'_3\le2$, that is,
with at most two rows of length $3$ (Corollaries~\ref{cor:steptwo} and~\ref{cor:Peven}, and Corollary~\ref{cor:Lthree} for $\kappa'_3=2$), is $(3,1^{N-3})$, and it occurs once; Theorem~\ref{thm:Bdepth}, and through it Corollary~\ref{cor:Peven}, also use the small exact computations of step (e) in the proof of Theorem~\ref{thm:zinj} (three matrices, of sizes $9$, $44$, $265$) and of Theorem~\ref{thm:Bwindow}(a) (one rank, on $120$ unknowns). Corollary~\ref{cor:Lthree} uses the finite exact computations named in Remark~\ref{rem:Azero}(2): the certificate of Lemma~\ref{lem:AzeroSzero} (over $\mathbb{Q}(x,\kappa)$), the translation equivariance in Lemma~\ref{lem:AzeroCH}, the base levels of Theorem~\ref{thm:AzeroK}, Lemma~\ref{lem:AzeroRW}, (A3) and the case $(4,6)$ in Part II, the three cases of Remark~\ref{rem:Aone}(2), and, for $n=4$, one exact rank computation. The finite-$n$ form of Theorem~\ref{thm:zinj}
holds for every $n$ at $b=2$ ($a\ge3$, $n\ge3$; Corollary~\ref{cor:Bzinj}) and at $b=3$ ($n\ge4$; Corollary~\ref{cor:Bthreezinj}); at every
other layer $b$ with $3b\le n^2$ and every $n\ge3$ it is reduced to the part of degree $0$ in $y$ of its kernel vectors (Corollary~\ref{cor:Oone}).
Every eigenvector of the pencil has $y$-order at most $2$ (Theorem~\ref{thm:EO}), and $y$-order $2$ does not occur for $4\le b\le n+2$,
nor for $b=n+3$ with $n\ge5$ (Corollary~\ref{cor:YOtwo}). In every layer $b\ge3$, the $y$-Hessian of an eigenvector of $y$-order $2$ has only monomials of full support (Corollary~\ref{cor:YOfull}). For $n\ge6$, $y$-order $2$ does not occur at $b=n+4$ either (Corollary~\ref{cor:YOnp2}). At $b=3$ and $\kappa=n$, $y$-order $1$ does not occur for
$a\le(n^2-3)/2$ (Theorem~\ref{thm:Aone}; by hand except the three finite cases $(n,a)=(4,5),(4,6),(5,11)$, Remark~\ref{rem:Aone}(2)). At $b=4$ and $\kappa=n$, $y$-order $1$ does not occur for any $n\ge4$, so every eigenvector has $y$-order $0$ (Corollary~\ref{cor:Aonefour}; by hand for $n\ge5$, and one finite computation for $n=4$). For the block
$\lambda(3,1)$ of statement~(ii) in the proof of Theorem~\ref{thm:F} ($k=3$): six weights of its first layer for $n\ge6$ (Theorem~\ref{thm:L31}), and
all its two-row types, at every depth, for $n\ge3$ (Corollary~\ref{cor:tworow31}).
\item \emph{Computer-assisted} (each step is an exact computation, described where it is used). The family of
Theorem~\ref{thm:Dthree} (one finite check of $1024$ cases), and through it Proposition~\ref{prop:PIresults}(b), (c); the hypothesis of Theorem~\ref{thm:E} for $n=4,5$ (through $d(4)=10$ \cite{VL93}); the independent check $d(4)\le10$ (Appendix~\ref{app:dfour}); the whole kernel
$K_{B(5,2)}$, a single copy of $(3,1^{19})$ (Theorem~\ref{thm:Bfive}); at $n=6$, $75$ of the $108$ possible conjugation types of $K_{B(6,2)}$,
all with depth at most $12$ or $\kappa'_3\le4$: $74$ do not occur, and $(3,1^{30})$ occurs once (Theorem~\ref{thm:Ksixsix}); at $n=7$ and $n=8$ some types with $\kappa'_3\le1$, now contained in
(a) (Corollaries~\ref{cor:Kseven} and~\ref{cor:Pone}); Theorem~\ref{thm:zinj} at $b=4$ for every $n\ge5$ (one rank, Theorem~\ref{thm:Bfourcert});
for $\lambda(3,1,1)$, statement~(iii): no type of depth at most $n-3$ for $n\ge5$ (Theorem~\ref{thm:L311}(b), through the computer-assisted Theorem~\ref{thm:K}) and no two-row type, at every depth,
for $n\ge3$ (Corollary~\ref{cor:tworow311}); for $\lambda(3,1)$: no three- or four-row type of depth at most $4$, $5$, $6$ for $n\ge7$, $8$, $9$
(Corollary~\ref{cor:shallow31}); and $\operatorname{PIdeg}(M_{2,2}(\Lambda))=14$ (Theorem~\ref{thm:samoilov22}).
\item \emph{Open.} The types of $K_{B(n,2)}$ with $\kappa'_3\ge3$ and depth at least $n$, for $n\ge6$
(Problem~\ref{prob:Bdeep}); so $d(n)\le n^2-3$ for $n\ge6$, and in particular $d(6)\le33$, is open; at $n=6$, $33$ types remain. Also open:
the rest of statements~(ii) and~(iii) for $\lambda(3,1)$ and $\lambda(3,1,1)$ (Problem~\ref{prob:kthree}) (with the hypothesis of Theorem~\ref{thm:E} they give
$d(n)\le n^2-4$; Theorem~\ref{thm:F}, $k=3$),
Conjecture~\ref{conj:B} beyond the cases above, Conjecture~\ref{conj:D}, the lower half
of the Samoilov (2010) conjecture (Problem~\ref{prob:samoilov}(b)), and the Kuzmin (1975) conjecture itself.
\end{enumerate}

\subsection{Method}
Our starting point is Formanek's criterion \cite[Thm.~5]{Fo90} (cf.\ \cite[final remark]{Ra74}, \cite[Thm.~3.3]{Pr76},
\cite{St89}), which we use in the following cycle form (Proposition~\ref{prop:criterion}): $d(n)\le m$ if and only if
$C_{m+1}\cap B_n=0$, where $B_n$ is the sum of the blocks $I_\lambda$ over the partitions $\lambda\vdash m+1$ that fit in the
$n\times n$ box. This is the nil analogue of the Helling--Razmyslov--Procesi description of the multilinear trace identities of matrix algebras
\cite{He74,Ra74,Pr76} (see \cite[Thm.~5.7]{Dr23}). The sign automorphism $\sigma\mapsto\sgn(\sigma)\sigma$ acts on $C_N$ by a scalar and exchanges
$I_\lambda$ and $I_{\lambda'}$, so $U_\lambda=0$ unless $\lambda=\lambda'$. On a block we restrict to $S_{N-1}$, where the
Jucys--Murphy element $J_N$ acts by the contents of the removable corners \cite{Ju74,Mu81,OV96}, and we use the star elements.
The elements that survive are controlled by Frobenius' theorem on the characters of the alternating group
\cite[2.5.13]{JK81}, the theorem that Kostant \cite{Ko58} related to the Amitsur--Levitzki theorem \cite{AL50}; for a
self-conjugate hook it is the main input to Lemma~\ref{lem:H}. The deletion map of the decoupling step is the trace map $p\mapsto\tr(p)$ of the Razmyslov--Procesi
correspondence between elements of $F[S_N]$ and multilinear trace polynomials (cf.\ the canonical projection of Kerov, Olshanski
and Vershik \cite{KOV93,KOV04}). In the
background, the self-conjugate shapes in the $n\times n$ box are indexed by the subsets of $\{1,3,\dots,2n-1\}$ (Frobenius
coordinates, \cite[I.1]{Ma95}), the degrees of the primitive classes of $\mathfrak{gl}_n$. A dual view is also useful: $K_\lambda=0$ if
and only if the images $\rho_\lambda(F[\Stab(j)])$, $1\le j\le N$, of the point-stabilizer group algebras span $\End(S^\lambda)$
(for the trace form).

\subsection{Organization}
Section~\ref{sec:criterion} fixes the setting and proves Formanek's criterion in cycle form. Section~\ref{sec:A} proves
Theorem~\ref{thm:A} and Section~\ref{sec:B} proves Theorem~\ref{thm:B}. Section~\ref{sec:blocks} treats single blocks and the star
elements (Theorems~\ref{thm:C} and~\ref{thm:D}), the standard polynomials (Subsection~\ref{subsec:hooks}), and the component
reduction and the deletion map used later (Subsection~\ref{subsec:deletion}). Section~\ref{sec:decoupling} restricts to $S_{N-1}$ and
proves Theorems~\ref{thm:E} and~\ref{thm:F} (the decoupling step), and Section~\ref{sec:casimir} gives the Casimir criterion for the
kernels $K_\lambda$. Section~\ref{sec:PI} is the bridge to PI degrees and proves Theorem~\ref{thm:H}.
Section~\ref{sec:Bn2} studies the first open block $B(n,2)$: the part of each kernel $K_{\lambda(\nu)}$ near the sign representation is a
finite problem that does not depend on $n$ (Theorem~\ref{thm:window}), and for $B(n,2)$, $n\ge4$, it is solved on every type of depth at most $n-1$
(Theorem~\ref{thm:Bdepth}), and for $n=5$ on every type (Theorem~\ref{thm:Bfive}, computer-assisted); Subsection~\ref{subsec:pencil} relates it to rectangles, Subsection~\ref{subsec:firstlayer} solves the rectangle problem for $\tau_3=1$, and Subsection~\ref{subsec:secondlayer} for $\tau=(ns-5,3,2)$, $n\ge4$; Subsection~\ref{subsec:sorder} shows that a nonzero invariant function of bidegree $(a,b)$ killed by $\mathcal{E}$ lies in the $m$-th power of the ideal of the closure of $\{(X,Y):X\text{ regular},\ Y\in\operatorname{Im}\operatorname{ad}_X\}$ only for $m\le\lfloor a/4\rfloor$; Subsection~\ref{subsec:lowering} applies the lowering operator of $\mathfrak{gl}_3$ to the line of Theorem~\ref{thm:pencil22} and finds the eigenvalue $(a+3)/n$ of the pencil in bidegree $(a,2)$ for all $a\ge3$ and $n\ge a+2$; Subsection~\ref{subsec:S12} shows that on the rectangle spaces either of the two tests alone cuts out the kernel, Subsection~\ref{subsec:mirror} proves the mirror symmetry $n\mapsto-n$ of the pencil at $b=2$, Subsection~\ref{subsec:Bzinj} proves Theorem~\ref{thm:zinj} at $b=2$ and $a\ge3$ for every $n\ge3$; Subsection~\ref{subsec:Bthree} shows that at
$b=3$, for every $n\ge4$, certain rows of $\mathcal{Z}$ at the points $(\operatorname{diag}(x),Z)$ with distinct $x_p$ and $Z$ off-diagonal (the slice rows) vanish on an element of
$\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$ exactly when it does not depend on $Z$ at the points $(\operatorname{diag}(x),Z+\operatorname{diag}(y))$;
with the rows at the points with $y\ne0$, the subsection then proves Theorem~\ref{thm:zinj} at $b=3$; Subsection~\ref{subsec:Bfour} proves it at $b=4$
for every $n\ge5$ (one step computer-assisted); and Subsection~\ref{subsec:theta} shows that $\mu=0$ occurs, and for $n\ge a+2$ with multiplicity at least the number of partitions of $a$ into parts $\ge2$. Subsection~\ref{subsec:link} shows, by the linkage theorem of Bernstein, Gelfand and Gelfand, that an eigenvector in the $\mathfrak{gl}_3$-module generated by passing highest weight vectors of higher weight has $\mu\in\{0,3\}$ or comes from a smaller layer, and so reduces Conjecture~\ref{conj:L2}, by induction on $a$, to one principle. Subsections~\ref{subsec:oddrows} and~\ref{subsec:Ltwostable} prove the conclusion of Conjecture~\ref{conj:L2} for every $a\ge3$ and $n\ge a+6$ (Theorem~\ref{thm:Ltwostable}); at $s=n$ this lies inside Theorem~\ref{thm:Bdepth}. Subsection~\ref{subsec:Pone} shows, with a computer, that $\kappa=n$ is not an eigenvalue at $b=2$ for odd $a$ at $18$ pairs $(n,a)$ with $4\le n\le8$ and $n\le a$; at $s=n$ these are types of depth $a\ge n$, beyond Theorem~\ref{thm:Bdepth}; Subsection~\ref{subsec:Lfive} reduces the statement at $\kappa=n$, for every $n\ge4$ and every dominant $a\ge n$, to one step of that proof. Subsection~\ref{subsec:Kseven} shows, with a computer, that at $n=7$ the eigenvalue $\kappa=7$ does not occur at $b=2$ for any $3\le a\le23$; so every conjugation type $\kappa$ of $K_{B(7,2)}$ with $\kappa'_3\le1$ is $(3,1^{43})$. Subsection~\ref{subsec:steptwo} proves, by hand, at every $n$ and for odd $a$, the one step to which Subsection~\ref{subsec:Lfive} reduces the statement at $\kappa=n$; so $\kappa=n$ is not an eigenvalue at $b=2$ for every $n\ge4$ and every odd $a$ with $n\le a\le(n^2-2)/2$. Subsections~\ref{subsec:evena} and~\ref{subsec:triangle} do the same for even $a$, by hand: there step~(2) fails, and one more row, a triangle of order-one rows computed in closed form, takes its place; so, for every $n\ge4$, every conjugation type $\kappa$ of $K_{B(n,2)}$ with $\kappa'_3\le1$ is $(3,1^{N-3})$. Section~\ref{sec:L311} extends the matrix-pair model to every self-conjugate $\nu$ (one test, built from a grid of $rc$
rank-one matrices, for each outer corner $(r,c)$ of $\nu$ with $rc\le k$) and treats $\lambda(3,1,1)$; Subsection~\ref{subsec:firstlayer311}
proves three cases of the first layer for $\nu=(3,1,1)$ (Conjecture~\ref{conj:L1311}); Subsection~\ref{subsec:firstlayer31} extends the corner
dictionary to every $\nu$ (the tests are then the live corners of $\nu'$) and, for $n\ge6$, excludes from $K_{\lambda(3,1)}$ the types of six
weights of the first layer (Theorem~\ref{thm:L31}), a first step on statement (ii) of Theorem~\ref{thm:F}; Subsection~\ref{subsec:zinj31}
shows that the leading term is injective on the column $(\tau_2,1,1)$, although its pointwise kernel is not $0$, and for $n\ge4$ excludes the
two-row types of depth $1,\dots,n-3$ (Corollary~\ref{cor:B31}); Subsection~\ref{subsec:L131} excludes all two-row types, at every depth and
for every $n\ge3$, using only the tests at diagonal points (Corollary~\ref{cor:tworow31}); Subsection~\ref{subsec:shallow31}, by exact
computer-assisted certificates, excludes the three- and four-row types of depth at most $4$ for $n\ge7$, at most $5$ for $n\ge8$ and at most $6$
for $n\ge9$ (Corollary~\ref{cor:shallow31}); and
Subsection~\ref{subsec:L1311col} proves Conjecture~\ref{conj:L1311} on the column $(\tau_2,1,1,1)$ and excludes from $K_{\lambda(3,1,1)}$ the
two-row types, at every depth and for every $n\ge3$ (Corollary~\ref{cor:tworow311}; with exact symbolic identities checked by computer).
Section~\ref{sec:open} collects what is known for small $n$ and the open problems, among them a
conjecture on single blocks (Conjecture~\ref{conj:D}) that would give Kuzmin's conjecture block by block.

\section{Setting and Formanek's criterion in cycle form}\label{sec:criterion}

\subsection{Setting}
Throughout, $F$ is a field of characteristic $0$, and $F\langle X\rangle$ is the free \emph{non-unitary} associative algebra on
$X=\{x_1,x_2,\dots\}$. Its endomorphisms send each letter to a polynomial without constant term. For $n\ge1$ let $T:=(x^n)^T$ be
the T-ideal generated by $x^n$ (the smallest ideal that contains $x^n$ and is closed under all endomorphisms), and
\[
d(n):=\min\{m: x_1\cdots x_m\in T\}.
\]
Let $V_m$ be the space of multilinear polynomials in $x_1,\dots,x_m$ (its basis is the $m!$ words in which each of
$x_1,\dots,x_m$ occurs once) and $W_{n,m}:=V_m\cap T$. We use the following standard facts.

\begin{enumerate}[label=(F\arabic*),start=0,leftmargin=*]
\item $d(n)\le m$ iff $x_1\cdots x_m\in T$ iff $W_{n,m}=V_m$. [$T$ is an ideal, and renaming the variables maps
$x_1\cdots x_m$ onto every word of $V_m$; \cite[Prop.~1.8]{Ro22}.]

\item \emph{Spanning set.} Let $L(y_1,\dots,y_n):=\sum_{\pi\in S_n}y_{\pi(1)}\cdots y_{\pi(n)}$. In characteristic $0$,
$T=(L)^T$: $L$ is the multilinear component of $(y_1+\dots+y_n)^n$, so $L\in T$ (a T-ideal over an infinite field
contains the multihomogeneous components of its elements), and $L(x,\dots,x)=n!\,x^n$. The T-ideal $(L)^T$ is spanned by the elements
$p\cdot L(h_1,\dots,h_n)\cdot q$, where $p,q$ are monomials or $1$ and the $h_i$ have no constant term. Indeed, this span is an
ideal, contains $L$, and is closed under every endomorphism of the non-unitary algebra ($\varphi$ maps $p\,L(h)\,q$
to $\varphi(p)\,L(\varphi(h_1),\dots,\varphi(h_n))\,\varphi(q)$; the $\varphi(h_i)$ have no constant term, and expanding
$\varphi(p)$, $\varphi(q)$ into monomials puts this in the span). By multilinearity the $h_i$ may
be taken to be monomials. Each such $p\cdot L(h)\cdot q$ is then multihomogeneous, so $V_m\cap T$ is spanned by the spanning
elements of multidegree $(1,\dots,1)$. These are exactly the elements
\[
a\cdot L(v_1,\dots,v_n)\cdot b,\qquad v_i \text{ nonempty words},\ a,b \text{ words or empty},
\]
in which every letter $x_1,\dots,x_m$ occurs exactly once.

\item \emph{Wedderburn and Young.} $F[S_N]=\bigoplus_{\lambda\vdash N}I_\lambda$ with $I_\lambda=F[S_N]e_\lambda$, where the
element $e_\lambda=(f^\lambda/N!)\sum_\sigma\chi_\lambda(\sigma)\sigma$ is a central primitive idempotent and $f^\lambda=\dim S^\lambda$;
$\rho_\lambda$ restricts to an isomorphism $I_\lambda\cong\End(S^\lambda)$. Each $I_\lambda$ is a simple algebra. The Specht
modules are defined over $\mathbb{Q}$ and are absolutely irreducible. Writing $a(\sigma)$ for the coefficient of $\sigma$ in $a$,
Fourier inversion reads
\[
a(\sigma)=\sum_\lambda\frac{f^\lambda}{N!}\tr\bigl(\rho_\lambda(\sigma^{-1})\rho_\lambda(a)\bigr).
\]
\cite{Ja78}

\item \emph{Orthogonality.} Put $\langle a,b\rangle:=\sum_\sigma a(\sigma)b(\sigma)$. The $I_\lambda$ are mutually orthogonal, and
$\langle\,,\rangle$ is nondegenerate. [$\langle a,b\rangle$ is the coefficient of $1$ in $a\cdot b^\vee$, where
$b^\vee:=\sum_\sigma b(\sigma)\sigma^{-1}$. The map $\vee$ is an anti-automorphism fixing each $e_\lambda$ (characters are real), so
$a\cdot b^\vee\in I_\lambda I_\mu=0$ for $a\in I_\lambda$, $b\in I_\mu$, $\lambda\ne\mu$.]

\item For $m\ge n$ regard $S_{n+1}\subseteq S_N$ (fixing $n+2,\dots,N$) and put $E:=\sum_{\pi\in S_{n+1}}\sgn(\pi)\pi$. The
two-sided ideal generated by $E$ is $I:=\bigoplus_{\ell(\lambda)\ge n+1}I_\lambda$, where $\ell(\lambda)$ is the number of rows.
[Each $I_\lambda$ is simple, so a two-sided ideal is the sum of the $I_\lambda$ it meets; $Ee_\lambda\ne0$ iff $\rho_\lambda(E)\ne0$
iff $\Res_{S_{n+1}}S^\lambda$ contains $\sgn$ iff $(1^{n+1})\subseteq\lambda$, by the iterated branching rule (F5).]

\item \emph{Branching rule.} $\Res^{S_N}_{S_{N-1}}S^\lambda\cong\bigoplus S^\mu$, over the $\mu$ obtained from $\lambda$ by
removing one removable corner. \cite[Thm.~9.2]{Ja78}

\item \emph{Burnside.} For an absolutely irreducible module $V$ of a group $G$, $\rho(F[G])=\End_F(V)$.

\item \emph{Sign twist.} $\varepsilon(\sigma):=\sgn(\sigma)\sigma$ extends to an algebra automorphism of $F[S_N]$ with
$\varepsilon(I_\lambda)=I_{\lambda'}$, where $\lambda'$ is the conjugate partition. On $C_N$ it is the scalar $(-1)^{N-1}$, because
every $N$-cycle has sign $(-1)^{N-1}$.
\end{enumerate}

\subsection{Notation}
We compose permutations right to left, $(\sigma\tau)(i)=\sigma(\tau(i))$. All of the following depends on $N$; we write
$B_n^{(N)}$ where $N$ must be shown.
$C_N$ is the span of the $N$-cycles in $F[S_N]$, and $P$ is the coordinate projection onto $C_N$ (orthogonal for
$\langle\,,\rangle$). Put
\[
A:=\bigoplus_{\ell(\lambda)\le n}I_\lambda,\qquad A':=\bigoplus_{\lambda_1\le n}I_\lambda,\qquad
B_n=B_n^{(N)}:=A\cap A'=\bigoplus_{\lambda\vdash N,\ \lambda\subseteq(n^n)}I_\lambda,
\]
the last sum being over the partitions of $N$ inside the $n\times n$ box. For a sequence $\alpha=(a_1,\dots,a_r)$ of elements of
$[m]$ we write $x_\alpha:=x_{a_1}\cdots x_{a_r}$ (the empty word if $r=0$).

\subsection{The criterion}
\begin{proposition}[Formanek's criterion, cycle form]\label{prop:criterion}
Let $n\ge1$, $m\ge n$ and $N=m+1$. Then
\[
\dim W_{n,m}=m!-\dim\bigl(C_N\cap B_n^{(N)}\bigr).
\]
In particular, $d(n)\le m$ if and only if $C_N\cap B_n^{(N)}=0$. (For $1\le m<n$ the formula also holds, trivially; see the
first line of the proof.)
\end{proposition}

Proposition~\ref{prop:criterion} is our form of Formanek's criterion \cite[Thm.~5]{Fo90}, from which Razmyslov's bound follows
(Remark~\ref{rem:razmyslov}); Strickland \cite{St89} gave a criterion in another form. We include a self-contained proof.

\begin{proof}
If $m<n$, every word has degree $m<n$, so $W_{n,m}=0$; every $\lambda\vdash N\le n$ fits in the box, so $B_n=F[S_N]$, and
$C_N\cap B_n=C_N$ has dimension $m!$. From now on $m\ge n$, so $S_{n+1}\subseteq S_N$.

\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{Words and $N$-cycles.} Let $\Phi(x_{j_1}\cdots x_{j_m})$ be the $N$-cycle $N\to j_1\to\dots\to j_m\to N$. This is a
bijection from the words onto the $N$-cycles, and a linear isomorphism $\Phi\colon V_m\to C_N$.

\item $I=\operatorname{span}\{\tau E_X:\tau\in S_N,\ X\subseteq[N],\ |X|=n+1\}$, where $E_X:=\sum_{\pi\in\Sym(X)}\sgn(\pi)\pi$.
[$gEh=(gh)E_{h^{-1}[n+1]}$, and conversely.]

\item If no $\tau\pi$ ($\pi\in\Sym(X)$) is an $N$-cycle, then $P(\tau E_X)=0$. Otherwise $\tau E_X=\sgn(\pi_0)\tau_0E_X$ with
$\tau_0=\tau\pi_0$ an $N$-cycle. So we may assume that $\tau$ is an $N$-cycle.

\item \emph{Arcs.} For $x\in X$ let $s(x):=\tau^k(x)$ for the least $k\ge1$ with $\tau^k(x)\in X$. Then $s$ is an
$(n+1)$-cycle on $X$. The \emph{arc} of $x\in X$ is $\Arc(x):=(\tau(x),\dots,s(x))$. The $n+1$ arcs $\Arc(x)$, $x\in X$, are
nonempty, they partition $[N]$, and $\Arc(x)$ ends at $s(x)$. For $\pi\in\Sym(X)$, $\tau\pi$ agrees with $\tau$ off $X$ and sends
$x$ to $\tau(\pi(x))$. From $x$, $\tau\pi$ runs through $\Arc(\pi(x))$ and lands on $s(\pi(x))$. So $\tau\pi$ is an $N$-cycle iff
$s\circ\pi$ is an $(n+1)$-cycle.

\item \emph{Constant sign.} Let $\Pi:=\{\pi\in\Sym(X): s\circ\pi \text{ is an $(n+1)$-cycle}\}$. Since $s$ is itself an
$(n+1)$-cycle, $\sgn(s)=(-1)^n$, and for $\pi\in\Pi$, $\sgn(\pi)=\sgn(s)\sgn(s\circ\pi)=(-1)^n(-1)^n=+1$. So
$P(\tau E_X)=\sum_{\pi\in\Pi}\tau\pi$, with no sign (for an $N$-cycle $\tau$).

\item The map $\pi\mapsto\rho:=s\circ\pi$ is a bijection from $\Pi$ onto the set of $(n+1)$-cycles on $X$. Since
$\pi(\rho^kx)=s^{-1}\rho^{k+1}x$, and $\Arc(s^{-1}z)$ is the arc that ends at $z$, $\tau\pi$ runs through the arcs ending at
$\rho(x),\rho^2(x),\dots$, in this order. So as $\pi$ runs over $\Pi$, the cyclic order of the arcs in $\tau\pi$ runs over every
cyclic order of the $n+1$ arcs exactly once, and each arc keeps its internal order. Let $\Arc_0=(\zeta,N,\xi)$ be the arc that
contains $N$, with $\xi$ (after $N$) and $\zeta$ (before $N$) possibly empty. Read from $N$, $\tau\pi$ is $\xi$, then the other
$n$ arcs $\Arc_1,\dots,\Arc_n$ in the linear order induced after $\Arc_0$, then $\zeta$. So
\[
\Phi^{-1}\Bigl(\sum_{\pi\in\Pi}\tau\pi\Bigr)=x_\xi\cdot L(x_{\Arc_1},\dots,x_{\Arc_n})\cdot x_\zeta ,
\]
and the $\Arc_i$ ($i\ge1$) are nonempty and avoid $N$. By (F1) this gives the \emph{forward half}, $P(I)\subseteq\Phi(W_{n,m})$.

\emph{Converse.} Given $a\cdot L(v_1,\dots,v_n)\cdot b$ as in (F1), take $\tau:=\Phi(av_1\cdots v_nb)$, and let $X$ consist of
the last letters of the $v_i$ together with $z$, where $z$ is the last letter of $a$, or $z:=N$ if $a$ is empty. The $v_i$ are nonempty and all
letters are distinct, so these are $n+1$ distinct points. Along $\tau$ we meet $N,a,v_1,\dots,v_n,b,N$. So the arcs are
$v_1,\dots,v_n$ and $\Arc_0=(b,N,a)$, or $(b,N)$ if $a$ is empty, and $\sum_{\pi\in\Pi}\tau\pi=\Phi(a\cdot L(v)\cdot b)$. Hence
$P(I)=\Phi(W_{n,m})$.

\item \emph{Duality.} For $c\in C_N$, $\langle c,a\rangle=\langle c,Pa\rangle$. So for $f\in C_N$: $f\perp\Phi(W_{n,m})$ iff
$f\perp I$ (by (6)) iff $f\in I^\perp$. Here $I^\perp=A$: (F3) gives $A\subseteq I^\perp$, and equality holds because
$\langle\,,\rangle$ is nondegenerate, so $\dim I^\perp=N!-\dim I=\dim A$ ((F2), (F4)). By (F7), $\varepsilon$ maps $C_N\cap A$ into
$C_N\cap A'$ ($\varepsilon$ is $\pm$ the identity on $C_N$ and sends $A$ to $A'$), so $C_N\cap A\subseteq C_N\cap A\cap A'=C_N\cap
B_n$; the reverse inclusion is trivial. So $C_N\cap\Phi(W_{n,m})^\perp=C_N\cap B_n$. The $N$-cycles are orthonormal, so
$\dim W_{n,m}=m!-\dim(C_N\cap B_n)$.
\end{enumerate}
Finally, by (F0), $d(n)\le m$ iff $\dim W_{n,m}=m!$ iff $C_N\cap B_n=0$.
\end{proof}

\begin{remark}[what the bounds use]\label{rem:forward}
Theorems~\ref{thm:A} and~\ref{thm:B} use only the direction ``$C_N\cap B_n=0\Rightarrow d(n)\le m$''. This direction needs only the forward half of
step~(6), $P(I)\subseteq\Phi(W_{n,m})$, together with $I^\perp=A$ and the sign twist in step~(7). The converse in step~(6) is needed
only for the exact dimension formula and for the direction ``$d(n)\le m\Rightarrow C_N\cap B_n=0$''.
\end{remark}

\begin{remark}[a direct proof of $C_N\cap A=C_N\cap A'$]
By step~(5), $\sgn(\pi)=+1$ on $\Pi$, so $P(\tau E_X)=P(\tau\cdot\sum_{\pi\in\Sym(X)}\pi)=P(\tau S_X)$ for an $N$-cycle $\tau$,
where $S_X:=\sum_{\pi\in\Sym(X)}\pi$ (and $P(\tau E_X)=\pm P(\tau S_X)$ in general, by step~(3)). Hence $P(I)=P(\varepsilon(I))$, where
$\varepsilon(I)=\bigoplus_{\lambda_1\ge n+1}I_\lambda$, and so $C_N\cap A=C_N\cap A'$ by the duality in step~(7). This explains why
(F7) works.
\end{remark}

\begin{remark}[Razmyslov's bound]\label{rem:razmyslov}
For $N>n^2$ no partition of $N$ fits in the $n\times n$ box, so $B_n^{(N)}=0$, and $d(n)\le n^2$.
\end{remark}

\section{The one-corner step: Theorem~\ref{thm:A}}\label{sec:A}

\begin{lemma}[one-corner step]\label{lem:onecorner}
For $n\ge2$, $C_{n^2}\cap B_n^{(n^2)}=0$.
\end{lemma}

\begin{proof}
Let $N=n^2$. The only partition of $n^2$ in the box is the square $\beta:=(n^n)$, so $B_n^{(N)}=I_\beta$. Let $f\in C_N\cap
I_\beta$ and $M:=\rho_\beta(f)$. Then $f(\sigma)=(f^\beta/N!)\tr(\rho_\beta(\sigma^{-1})M)$ by (F2). For $\sigma\in\Stab(N)=S_{N-1}$,
$\sigma$ is not an $N$-cycle, so $f(\sigma)=0$. The square has \emph{one} removable corner, so
$\Res_{S_{N-1}}S^\beta=S^{(n^{n-1},n-1)}$ is absolutely irreducible ((F5), (F2)), and by (F6) the $\rho_\beta(\sigma)$,
$\sigma\in S_{N-1}$, span $\End(S^\beta)$. Hence $\tr(YM)=0$ for every $Y\in\End(S^\beta)$, so $M=0$ and $f=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Apply Proposition~\ref{prop:criterion} with $m=n^2-1$ (here $m\ge n$ because $n\ge2$); by Lemma~\ref{lem:onecorner} and
the forward half of the criterion (Remark~\ref{rem:forward}), $d(n)\le n^2-1$.
\end{proof}

\begin{corollary}
$n(n+1)/2\le d(n)\le n^2-1$ for every $n\ge2$ (the lower bound is Kuzmin's \cite{Ku75}). The bound is new only for $n\ge6$:
$d(6)\le35$ (for $n=5$, $d(5)\le21$ is known, Subsection~\ref{subsec:bounds}).
\end{corollary}

\section{The two-corner step: Theorem~\ref{thm:B}}\label{sec:B}

\subsection{Reduction to one block}
Let $N=n^2-1$. We work over $\mathbb{C}$: every space below ($C_N$, $I_\nu$, their intersection) is defined over $\mathbb{Q}$, so its
dimension is the same over $\mathbb{Q}$, over $\mathbb{C}$, and over any field of characteristic $0$. Over $\mathbb{C}$ we may take
square roots (to normalize $\Gamma^2=I$ below), and the constituents of the restrictions to $A_N$ are defined. The only partition of
$N$ inside the $n\times n$ box is
\[
\nu:=(n^{n-1},n-1),
\]
the box minus one cell, which must be the removable corner $(n,n)$. So $B_n=I_\nu$, and by Proposition~\ref{prop:criterion} it
suffices to show $C_N\cap I_\nu=0$. For $f\in I_\nu$ put $M:=\rho_\nu(f)$; then
\[
f(\sigma)=\frac{f^\nu}{N!}\tr\bigl(\rho_\nu(\sigma^{-1})M\bigr).
\]

\subsection{Tools}
Besides (F2)--(F6) we use the following facts. For a standard tableau $T$ and an entry $k$, $c_T(k)$ is the content
(column minus row) of the cell of $k$ in $T$.

\begin{enumerate}[label=(\Alph*),leftmargin=*]
\item[(J)] \emph{Jucys--Murphy elements.} $J_k:=\sum_{i<k}(i\,k)$. On the Young (Gelfand--Tsetlin) basis $\{v_T\}$ of $S^\lambda$,
$J_kv_T=c_T(k)v_T$ \cite{Ju74,OV96}. Consecutive entries never have equal content. In particular $\rho(J_k)$ is diagonal in the
Young basis.

\item[(R)] $s:=(k,k+1)$ satisfies $sJ_{k+1}-J_ks=1$ [directly: $s(i,k+1)=(i,k)s$ for $i<k$]. Moreover $\rho(s)v_T\in
\operatorname{span}(v_T,v_{sT})$, with the $v_{sT}$ term only if $sT$ is standard (Young's seminormal form \cite{OV96},
\cite[Ch.~3]{CST10}). Taking the $v_T$-coefficient of the identity $sJ_{k+1}-J_ks=1$ gives
\[
\rho(s)_{TT}=\frac{1}{c_T(k+1)-c_T(k)} .
\]

\item[($\Gamma$)] For a self-conjugate $\lambda$, $S^\lambda\otimes\sgn\cong S^\lambda$, so there is an invertible
$\Gamma$ with
$\Gamma\rho(\sigma)=\sgn(\sigma)\rho(\sigma)\Gamma$. $\Gamma^2$ commutes with $\rho(S_N)$, so it is a scalar (Schur)
(nonzero, since $\Gamma$ is invertible), and over $\mathbb{C}$ we rescale to $\Gamma^2=I$. $\Gamma$ commutes with
$\rho(A_N)$, where $A_N$ is the alternating group, and the restriction of $S^\lambda$ to $A_N$ is the sum of two non-isomorphic irreducibles $V_+\oplus V_-$
\cite[\S2.5]{JK81}. $\Gamma\ne\pm I$, because $\Gamma$ anticommutes with $\rho((1\,2))\ne0$. So
(since $V_+\not\cong V_-$, $\Gamma$ preserves each of them and, by Schur's lemma, is a scalar on each; as $\Gamma^2=I$
these scalars are $\pm1$) $\Gamma=+1$ on one
constituent and $-1$ on the other: the eigenspaces of $\Gamma$ are the two $A_N$-constituents. Hence
\[
\psi(\sigma):=\tr(\rho(\sigma)\Gamma)
\]
vanishes for odd $\sigma$ (as $\Gamma\rho(\sigma)=-\rho(\sigma)\Gamma$), and $\psi=\pm(\chi_+-\chi_-)$ on $A_N$.
\emph{Frobenius' theorem} \cite[Thm.~2.5.13]{JK81}: let $h(\lambda)=(h_{11},h_{22},\dots,h_{dd})$ be the diagonal hook lengths, and
$\varepsilon_\lambda:=(-1)^{(N-d)/2}$. Then $\chi_+(\sigma)=\chi_-(\sigma)$ unless $\sigma$ has cycle type $h(\lambda)$. On the two
$A_N$-classes of that type, $\chi_\pm(\sigma)=\bigl(\varepsilon_\lambda\pm\sqrt{\varepsilon_\lambda\prod h_{ii}}\bigr)/2$, so
$\chi_+-\chi_-=\pm\sqrt{\varepsilon_\lambda\prod h_{ii}}\ne0$ there. So $\psi$ is supported \emph{exactly} on the permutations of
cycle type $h(\lambda)$.
\end{enumerate}

\subsection{Fixed points and the star elements}
Recall $X^{(j)}=\sum_{i\ne j}(i\,j)$, and put $Y_j:=\rho_\nu(X^{(j)})$.

\begin{lemma}[fixed points and stars]\label{lem:anticommute}
An element $f\in I_\nu$ vanishes on every permutation with a fixed point if and only if $MY_j=-Y_jM$ for all $j$.
\end{lemma}

\begin{proof}
$\nu$ has exactly two removable corners: $A=(n-1,n)$ with content $+1$ and $B=(n,n-1)$ with content $-1$. (The other row ends
$(i,n)$, $i<n-1$, are not removable: the next row has the same length.) By (F5), $\Res_{\Stab(N)}S^\nu=S^{\nu-A}\oplus
S^{\nu-B}$, with two different shapes. So by (F2) and (F6), $\rho(F[\Stab(N)])=\End(S^{\nu-A})\oplus\End(S^{\nu-B})$, block-diagonal
for this splitting. $Y_N=\rho(X^{(N)})=\rho(J_N)$ acts by $+1$ on the first block and by $-1$ on the second (J), so the block
projections are $P_\pm=(I\pm Y_N)/2$. Now ``$f=0$ on $\Stab(N)$'' holds iff $M\perp\rho(F[\Stab(N)])$ for the trace form
$(X,M)\mapsto\tr(XM)$ on $\End(S^\nu)$ (not the coefficient form of Section~\ref{sec:criterion}), iff $P_+MP_+=0=P_-MP_-$.
Expanding, $(I+Y)M(I+Y)=0$ and $(I-Y)M(I-Y)=0$ iff $YM+MY=0$ (use $Y^2=I$), where $Y=Y_N$.

\emph{Transfer to $\Stab(j)$.} Take $g\in S_N$ with $g(N)=j$. Then
\[
f(g\sigma g^{-1})=\frac{f^\nu}{N!}\tr\bigl(\rho(\sigma^{-1})\,\rho(g)^{-1}M\rho(g)\bigr),
\]
and $g\Stab(N)g^{-1}=\Stab(j)$. So $f=0$ on $\Stab(j)$ iff $\rho(g)^{-1}M\rho(g)$ anticommutes with
$Y_N$ iff $M$ anticommutes with $\rho(g)Y_N\rho(g)^{-1}=Y_j$. Every permutation with a fixed point lies in some $\Stab(j)$.
\end{proof}

\begin{lemma}[the star commutant for $\nu$]\label{lem:claimS}
For $n\ge2$, the only operators on $S^\nu$ that commute with all $Y_j$ are the scalars.
\end{lemma}

\begin{proof}
Let $\mathcal{A}$ be the unital algebra generated by $Y_1,\dots,Y_N$. Conjugation by $\rho(g)$ permutes the $Y_j$, so
$\mathcal{A}$ is stable under it.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $Y_N=\rho(J_N)\in\mathcal{A}$, so $P_\pm\in\mathcal{A}$.
\item $Y_{N-1}=\rho(J_{N-1}+s)$ with $s=(N-1,N)$, since $X^{(N-1)}=\sum_{i<N-1}(i,N-1)+(N,N-1)$.
\item $D:=P_+Y_{N-1}P_++P_-Y_{N-1}P_-\in\mathcal{A}$. Now $\rho(J_{N-1})$ is diagonal, hence block-diagonal. By (R), the
off-diagonal entries of $\rho(s)$ join $v_T$ to $v_{sT}$. When $sT$ is standard, $N$ sits at a corner of $\nu$ in $sT$, so
$c_{sT}(N)=c_T(N-1)$ is $\pm1$, and it differs from $c_T(N)$ (J). So these entries join \emph{different} $J_N$-eigenspaces. The
only off-diagonal entries of $\rho(s)$ are the $(sT,T)$ entries, and $N$ lies in different corners in $T$ and in $sT$, so the
block-diagonal part of $\rho(s)$ is its diagonal. Hence, by (R) with $k=N-1$,
\[
Dv_T=g\bigl(c_T(N-1),c_T(N)\bigr)v_T,\qquad g(x,y):=x+\frac{1}{y-x}.
\]
\item The possible pairs $(c_T(N-1),c_T(N))$: if $N$ is at $A$, then $N-1$ is at a corner of $\nu-A=(n^{n-2},n-1,n-1)$, whose
corners have contents $-1$ (the cell $B$) and $+2$ (the cell $(n-2,n)$, present iff $n\ge3$). If $N$ is at $B$, then $N-1$ is at a
corner of $\nu-B=(n^{n-1},n-2)$, whose corners have contents $+1$ (the cell $A$) and $-2$ (the cell $(n,n-2)$, present iff $n\ge3$).
The pairs and their values $(c_T(N),g)$ are
\[
(-1,1)\mapsto(1,-\tfrac12),\qquad(2,1)\mapsto(1,1),\qquad(1,-1)\mapsto(-1,\tfrac12),\qquad(-2,-1)\mapsto(-1,-1).
\]
They are all distinct. For $n=2$ only $(-1,1)$ and $(1,-1)$ occur, and they are still distinct. So $c_T(N-1)$ is a function of
the joint eigenvalue of the commuting diagonal pair $(Y_N,D)$, and $\rho(J_{N-1})=p(Y_N,D)$ for a polynomial $p$ (Lagrange
interpolation). So $\rho(J_{N-1})\in\mathcal{A}$, and $\rho(s)=Y_{N-1}-\rho(J_{N-1})\in\mathcal{A}$.
\item By (a)--(d), $\rho((N-1,N))\in\mathcal{A}$; conjugating, $\rho(t)\in\mathcal{A}$ for every transposition $t$. So
$\mathcal{A}\supseteq\rho(F[S_N])=\End(S^\nu)$ (F6), and its commutant is $F\cdot I$.\qedhere
\end{enumerate}
\end{proof}

\begin{remark}[scope]
Lemma~\ref{lem:claimS} uses the \emph{two} corners of $\nu$, and it fails for rectangles with at least two rows and two columns: for such a rectangle (one corner), $\rho(J_N)$ is a scalar, so every $Y_j$ is a scalar and the commutant of the stars is all of $\End(S^\lambda)$.
Lemma~\ref{lem:claimS} is the case $\lambda=\nu$ of Theorem~\ref{thm:C}.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:B}}
\begin{theorem}\label{thm:R2}
For every $n\ge3$, $C_{n^2-1}\cap B_n^{(n^2-1)}=0$. Hence $d(n)\le n^2-2$.
\end{theorem}

\begin{proof}
Let $f\in C_N\cap I_\nu$. A permutation with a fixed point is not an $N$-cycle, so by Lemma~\ref{lem:anticommute} $M$
anticommutes with every $Y_j$. The shape $\nu$ is self-conjugate ($\nu'=\nu$: columns $1,\dots,n-1$ have length $n$ and column
$n$ has length $n-1$), so $\Gamma$ exists ($\Gamma$). Each $X^{(j)}$ is a sum of transpositions, so $\Gamma$ anticommutes with every
$Y_j$. Then $\Gamma M$ commutes with every $Y_j$, so $\Gamma M=cI$ by Lemma~\ref{lem:claimS}, and $M=c\Gamma$. So
$f(\sigma)=c'\psi(\sigma^{-1})$, which by ($\Gamma$) is supported exactly on the cycle type $h(\nu)$. The diagonal cells of $\nu$ are
$(i,i)$ for $i=1,\dots,n-1$, each with arm $=$ leg $=n-i$, so
\[
h(\nu)=(2n-1,2n-3,\dots,5,3).
\]
All these hooks are odd, so $h(\nu)$ is an even type and lies in $A_N$, where $\psi\ne0$. For $n\ge3$ the type has $n-1\ge2$ cycles,
so it is not an $N$-cycle, and $f\in C_N$ vanishes there. Hence $c'=0$ and $f=0$. Proposition~\ref{prop:criterion} with $m=n^2-2$
(here $m\ge n$ because $n\ge2$) gives $d(n)\le n^2-2$.
\end{proof}

Theorem~\ref{thm:B} is Theorem~\ref{thm:R2}.

\begin{remark}[where $n\ge3$ enters]
For $n=2$, $h(\nu)=(3)$ \emph{is} the $N$-cycle type, so $\Gamma$ survives: $f=(1\,2\,3)-(1\,3\,2)\in C_3\cap I_{(2,1)}$, and
$d(2)=3$.
\end{remark}

\begin{corollary}
$n(n+1)/2\le d(n)\le n^2-2$ for $n\ge3$ (lower bound: Kuzmin \cite{Ku75}). The bound is new only for $n\ge6$:
$d(6)\le34$ (for $n=5$, $d(5)\le21$ is known, Subsection~\ref{subsec:bounds}).
\end{corollary}

\begin{remark}[Frobenius and Kostant]
The theorem of Frobenius used in ($\Gamma$) is the one that Kostant \cite{Ko58} connected with the Amitsur--Levitzki theorem
\cite{AL50}. For the self-conjugate hook $(k,1^{k-1})\vdash2k-1$ it is the main input to Lemma~\ref{lem:H}: there $f_\Gamma$ is a
nonzero multiple of $\Phi(s_{2k-2})$, the image of the standard polynomial.
\end{remark}

\section{Single blocks and the star elements}\label{sec:blocks}

Throughout this section $\lambda\vdash N$, $\rho=\rho_\lambda$, and for $f\in I_\lambda$ we put $M:=\rho(f)$, so that
$f(\sigma)=(f^\lambda/N!)\tr(\rho(\sigma^{-1})M)$ by (F2). We put $Y_j:=\rho(X^{(j)})$, as in Section~\ref{sec:B}. Where square roots
are needed we work over $\mathbb{C}$; as in Section~\ref{sec:B}, the spaces $U_\lambda$ and $K_\lambda$ are defined over $\mathbb{Q}$,
so their dimensions do not depend on the field.

\subsection{The sign twist and rectangles}

\begin{proposition}[sign twist]\label{prop:signtwist}
For every set $S$ of partitions of $N$, with $S':=\{\lambda':\lambda\in S\}$,
\[
C_N\cap\bigoplus_{\lambda\in S}I_\lambda\subseteq\bigoplus_{\lambda\in S\cap S'}I_\lambda .
\]
In particular $U_\lambda=0$ unless $\lambda=\lambda'$.
\end{proposition}

\begin{proof}
Let $f\in C_N\cap\bigoplus_SI_\lambda$, with components $f_\lambda$. Then $\varepsilon(f)=(-1)^{N-1}f$ by (F7), and the
$I_{\lambda'}$-component of $\varepsilon(f)$ is $\varepsilon(f_\lambda)$. So $f_{\lambda'}=(-1)^{N-1}\varepsilon(f_\lambda)$ for every
$\lambda$. If $\lambda\in S$ but $\lambda'\notin S$, the left side is $0$, so $\varepsilon(f_\lambda)=0$ and $f_\lambda=0$.
\end{proof}

\begin{remark}[rectangles]\label{rem:rectangles}
If $\lambda$ is a rectangle and $N\ge2$, the proof of Lemma~\ref{lem:onecorner} applies word for word (a rectangle has one removable
corner): no nonzero $f\in I_\lambda$ vanishes on $\Stab(N)$. In particular $K_\lambda=U_\lambda=0$.
\end{remark}

\subsection{Self-conjugate hooks and the standard polynomial}\label{subsec:hooks}
For Lemma~\ref{lem:H} and the example after it we work over $\mathbb{C}$, as in Section~\ref{sec:B}; the rest of this subsection
holds over any field $F$ of characteristic~$0$. For a self-conjugate $\lambda\vdash N$ take $\Gamma$ and
$\psi$ as in ($\Gamma$), and let $f_\Gamma\in I_\lambda$ be the element with $\rho_\lambda(f_\Gamma)=(N!/f^\lambda)\Gamma$; by
Fourier inversion (F2), $f_\Gamma(\sigma)=\psi(\sigma^{-1})$. For $m\ge1$ let
$s_m:=\sum_{\pi\in S_m}\sgn(\pi)\,x_{\pi(1)}\cdots x_{\pi(m)}$ be the standard polynomial, and let $\Phi\colon V_m\to C_{m+1}$ be the
isomorphism of step~(1) of the proof of Proposition~\ref{prop:criterion}. For a sequence $j=(j_1,\dots,j_m)$ that lists $[m]$, $\sgn(j)$ is
the sign of the permutation $i\mapsto j_i$. The \emph{arrangement} $(a_1,\dots,a_N)$ of an $N$-cycle $(a_1\,\dots\,a_N)$ is read as the
permutation $i\mapsto a_i$ of $[N]$.

\begin{lemma}[the hook element; cf.\ Kostant \cite{Ko58}]\label{lem:H}
Let $k\ge2$, $\lambda=(k,1^{k-1})$, $N=2k-1$ and $m=2k-2$. Then $f_\Gamma=c\,\Phi(s_m)$ for a constant $c\ne0$. In particular
$\Phi(s_m)\in I_\lambda$; since this is a linear condition with rational coefficients ($e_\lambda\in\mathbb{Q}[S_N]$), it holds over
every field of characteristic~$0$. With Theorem~\ref{thm:D}, $U_\lambda=\operatorname{span}\Phi(s_{2k-2})$.
\end{lemma}

\begin{proof}
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item By ($\Gamma$), $\Gamma$ is $+1$ on one $A_N$-constituent $V_+$ of $S^\lambda$ and $-1$ on the other, $V_-$, so
$\psi=\chi_+-\chi_-$ on $A_N$, and $\psi=0$ on the odd permutations. The character $\chi_-$ is $\chi_+$ conjugated by an odd
permutation, which swaps the two $A_N$-classes of a split class; so $\psi$ takes opposite values on the two $A_N$-classes of
$N$-cycles. Here $h(\lambda)=(N)$, so by Frobenius' theorem in ($\Gamma$), $\psi$ vanishes off the $N$-cycles and is nonzero on
them. So $f_\Gamma\in C_N\cap I_\lambda$.
\item The two $A_N$-classes of $N$-cycles ($N$ odd): the permutations that conjugate $(a_1\,\dots\,a_N)$ to $(b_1\,\dots\,b_N)$ form
the coset $\pi\langle(a_1\,\dots\,a_N)\rangle$, where $\pi\colon a_i\mapsto b_i$, and $\langle(a_1\,\dots\,a_N)\rangle\subseteq A_N$.
So the two cycles are $A_N$-conjugate iff their arrangements have equal sign. A change of starting point composes the arrangement
with an $N$-cycle of positions, which is even, so this sign is well defined.
\item $\Phi(x_{j_1}\cdots x_{j_m})=(N\,j_1\,\dots\,j_m)$ has arrangement sign $(-1)^{N-1}\sgn(j)=\sgn(j)$; its inverse
$(N\,j_m\,\dots\,j_1)$ has arrangement sign $\sgn(j)(-1)^{m(m-1)/2}$. By (1) and (2),
$f_\Gamma(\Phi(x_{j_1}\cdots x_{j_m}))=\psi\bigl(\Phi(x_{j_1}\cdots x_{j_m})^{-1}\bigr)=c\,\sgn(j)$ with one constant $c\ne0$.
\item Every $N$-cycle is $\Phi$ of exactly one word, and $f_\Gamma$ vanishes off the $N$-cycles, so $f_\Gamma=c\,\Phi(s_m)$.\qedhere
\end{enumerate}
\end{proof}

For $k=2$: $c^{-1}f_\Gamma=(1\,2\,3)-(1\,3\,2)=\Phi(x_1x_2-x_2x_1)=\Phi(s_2)$ (here $c=\pm i\sqrt3$).

\emph{Rationality.} $\psi$ is not a class function of $S_N$: it takes opposite values on the two $A_N$-classes of type $h(\lambda)$.
For $\lambda=(k,1^{k-1})$ these values are $\pm\sqrt{(-1)^{k-1}N}$ by ($\Gamma$), so $f_\Gamma$ has entries in
$\mathbb{Q}(\sqrt{(-1)^{k-1}N})$, which is $\mathbb{Q}$ only when $N$ is a perfect square. But $U_\lambda$ is defined over $\mathbb{Q}$, so
it always contains a nonzero rational element; Lemma~\ref{lem:H} exhibits one, $\Phi(s_{2k-2})$.

\begin{proposition}[standard polynomials in the T-ideal of $x^n$]\label{prop:standard}
Let $n\ge2$. Then $s_m\in T$ if and only if $m\ge2n-1$.
\end{proposition}

\begin{proof}
Let $\mathcal{S}:=\sum_{\sigma\in S_m}\sgn(\sigma)\sigma$ act on $V_m$ by renaming the variables ($\sigma$ sends $x_i$ to
$x_{\sigma(i)}$). For a word $\mu=x_{j_1}\cdots x_{j_m}$ put $\sgn(\mu):=\sgn(j)$; then $\mathcal{S}(\mu)=\sgn(\mu)s_m$, so $\mathcal{S}(g)=\langle g,s_m\rangle s_m$ with $\langle g,s_m\rangle=\sum_\mu g_\mu\sgn(\mu)$,
where $g_\mu$ is the coefficient of the word $\mu$ in $g$. Renaming preserves $T$, so $\mathcal{S}(W_{n,m})\subseteq W_{n,m}$; and
$\langle s_m,s_m\rangle=m!\ne0$. Hence $s_m\in W_{n,m}$ iff some $g\in W_{n,m}$ has $\langle g,s_m\rangle\ne0$, iff some
\emph{spanning} element does. By (F1), $W_{n,m}$ is spanned by the $g=a\cdot L(w_1,\dots,w_n)\cdot b$ ($a,b$ words or empty, $w_i$
nonempty words, every letter once). Reordering the blocks $w_i$ changes the sign of the word by the sign of the induced reordering
of the blocks of \emph{odd} length. So $\langle g,s_m\rangle=\pm n!$ if at most one $|w_i|$ is odd, and $\langle g,s_m\rangle=0$
otherwise (pair each order with the one that swaps two odd blocks). At most one odd $|w_i|$, with all $|w_i|\ge1$, forces
$\sum_i|w_i|\ge1+2(n-1)=2n-1$. So $s_m\notin T$ for $m\le2n-2$. For $m=2n-1$, $g=L(x_1,\,x_2x_3,\dots,x_{2n-2}x_{2n-1})$ has
$\langle g,s_m\rangle=\pm n!$, so $s_{2n-1}\in T$. Finally, $s_m\in T$ implies $s_{m+1}\in T$, since
$s_{m+1}(x_1,\dots,x_{m+1})=\sum_{i=1}^{m+1}(-1)^{i-1}x_i\,s_m(x_1,\dots,\widehat{x_i},\dots,x_{m+1})$.
\end{proof}

We make no novelty claim for Proposition~\ref{prop:standard}. Its case $m\ge2n$ ($s_{2n}\in T$, hence $s_m\in T$ for $m\ge2n$ by the last
step of the proof) follows from the Amitsur--Levitzki theorem \cite{AL50} and Procesi's theorem below \cite[Cor.~4.8]{Pr76}, and also
directly from the Grassmann trick of Rosset's proof of the Amitsur--Levitzki theorem \cite{Ros76} (Remark~\ref{rem:rosset}); the sharp
case $m=2n-1$ uses the sign test above. Recall that the least degree of a standard identity of $M_n(F)$ is $2n$ \cite{AL50}.

\begin{remark}[Rosset's trick]\label{rem:rosset}
Let $A$ satisfy $x^n=0$, and let $\Lambda$ be the Grassmann algebra on $e_1,e_2,\dots$, with even part $\Lambda_0$. In
characteristic $0$, $x^n=0$ is equivalent to the multilinear identity $L=0$ of (F1), so $A\otimes\Lambda_0$ ($\Lambda_0$ commutative) also
satisfies $x^n=0$. For $a_1,\dots,a_{2n}\in A$ put $w:=\sum_ia_i\otimes e_i$. Then $w^2=\sum_{i<j}[a_i,a_j]\otimes e_ie_j\in
A\otimes\Lambda_0$, so $w^{2n}=(w^2)^n=0$. The coefficient of $e_1\cdots e_{2n}$ in $w^{2n}$ is $s_{2n}(a_1,\dots,a_{2n})$. So $s_{2n}$
vanishes on $A$; taking $A=F\langle X\rangle/T$ gives $s_{2n}\in T$.
\end{remark}

\begin{remark}[Lemma~\ref{lem:H} and the Amitsur--Levitzki theorem]
The hook $(n+1,1^n)$ has $n+1$ rows. By Lemma~\ref{lem:H} with $k=n+1$, $\Phi(s_{2n})\in C_N\cap I$, where $N=2n+1$ and $I$ is as in (F3),
and $C_N\cap I\subseteq P(I)\subseteq\Phi(W_{n,2n})$ by the forward half of step~(6) of the proof of Proposition~\ref{prop:criterion}.
So $s_{2n}\in T$. This is Kostant's route to the Amitsur--Levitzki theorem read through Formanek's criterion: Lemma~\ref{lem:H}
explains where $\Phi(s_{2n})$ sits, and Proposition~\ref{prop:standard} gives the sharp threshold.
\end{remark}

\begin{remark}[identities of $M_n$]\label{rem:identities}
Every multilinear identity of $M_n(F)$ lies in $T$: this is classical \cite[Cor.~4.8]{Pr76}; see also \cite{Fo90}. In our setting:
by the Razmyslov--Procesi correspondence $g\mapsto\tr(g\,x_N)$ \cite{Ra74,Pr76} (conventions differ by $\sigma\mapsto\sigma^{-1}$, under
which $I$ and $C_N$ are stable), $\Phi$ maps the multilinear identities of degree $m$ of $M_n(F)$ onto $C_N\cap I$
(a nonzero identity of $M_n(F)$ has degree $\ge2n$ \cite{AL50}, so $m\ge2n>n$ and (F3) applies), and $C_N\cap I\subseteq P(I)=\Phi(W_{n,m})$.
\end{remark}

\subsection{The star elements: Theorem~\ref{thm:C}}\label{subsec:stars}
We work over $\mathbb{R}$, with Young's orthogonal form: $S^\lambda$ has the orthonormal Young basis $v_T$ ($T$ standard), every
$\rho(\sigma)$ is orthogonal, and so every $Y_j$ is symmetric. The statement over any field of characteristic~$0$ follows: in Young's
seminormal form the $Y_j$ have rational entries, the seminormal form is diagonally conjugate to the orthogonal form, and the dimension
of the algebra generated by rational matrices does not change under field extension. The $Y_j$ generate a $*$-closed, hence semisimple,
algebra, so by the double commutant theorem the two forms of Theorem~\ref{thm:C} are equivalent. Let $\mathcal{A}$ be the unital algebra
generated by $Y_1,\dots,Y_N$. Since $gX^{(j)}g^{-1}=X^{(g(j))}$, $\mathcal{A}$ is stable under conjugation by every $\rho(g)$. A corner
is a removable cell; contents of distinct corners differ by at least~$2$. Put $s:=(N-1,N)$ and $s':=(N-2,N-1)$. By (R),
$\rho(s)v_T\in\operatorname{span}(v_T,v_{sT})$ with $\rho(s)_{TT}=1/(c_T(N)-c_T(N-1))$, the $v_{sT}$ term occurring only if $sT$ is
standard; if $N-1$ and $N$ lie in one row (column) of $T$, then $\rho(s)v_T=+v_T$ ($-v_T$). The same holds for $s'$ with $N-2$, $N-1$.
(These facts hold in the orthogonal form as well as in the seminormal form, since the two are diagonally conjugate: same diagonal
entries, same support.)
If $\lambda$ is a rectangle, $\rho(J_N)$ acts by the content of the one corner, so every $Y_j$ is a scalar.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Steps (1)--(3) are those of Lemma~\ref{lem:claimS}, (a)--(d), for any number of corners; steps (4)--(6) settle the one case they leave
open.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item $Y_N=\rho(J_N)\in\mathcal{A}$, so the projections $P_X$ onto $V_X:=\operatorname{span}\{v_T: N\text{ at }X\}$ ($X$ a corner) lie
in $\mathcal{A}$.
\item $Y_{N-1}=\rho(J_{N-1})+\rho(s)$. Put $D:=\sum_XP_XY_{N-1}P_X\in\mathcal{A}$. When $sT$ is standard, $N$ sits in $sT$ at the cell of
$N-1$ in $T$, a corner different from the cell of $N$ in $T$. So the off-diagonal entries of $\rho(s)$ join different $V_X$, and
$Dv_T=g(c_T(N-1),c_T(N))v_T$ with $g(x,y):=x+1/(y-x)$.
\item Fix a corner $X$ with content $c_X$, and $T$ with $N$ at $X$. Then $N-1$ sits at a corner of $\lambda-X$: either at a corner
$Y\ne X$ of $\lambda$ (removing $X$ cannot block it), or at $X_-$, the cell left of $X$, or at $X_+$, the cell above $X$ (contents
$c_X-1$, $c_X+1$), when these are corners of $\lambda-X$. The values are $g(c_Y,c_X)=c_Y+1/(c_X-c_Y)$ and $g(c_X\pm1,c_X)=c_X$. With
$d_Y:=c_X-c_Y$ ($|d_Y|\ge2$),
\[
g(c_Y,c_X)=g(c_Z,c_X)\iff(d_Z-d_Y)\Bigl(1+\frac{1}{d_Yd_Z}\Bigr)=0\iff Y=Z\text{ or }d_Yd_Z=-1,
\]
and $g(c_Y,c_X)=c_X$ iff $d_Y^2=1$. Both exceptions are impossible for $|d|\ge2$. ($Y_N$ and $D$ commute: both are diagonal in the
Young basis.) So the joint eigenvalue of the pair $(Y_N,D)$ determines $c_T(N-1)$, except at a \emph{collision corner} $X$, where both
$X_-$ and $X_+$ are corners of $\lambda-X$. There the joint eigenspace for $(c_X,c_X)$ is $E:=E^-\oplus E^+$, with
$E^\mp:=\operatorname{span}\{v_T: N\text{ at }X,\ N-1\text{ at }X_\mp\}$.
\item Let $X=(i,\lambda_i)$ be a collision corner, so $\lambda_{i-1}=\lambda_i$ ($i\ge2$) and $\lambda_{i+1}\le\lambda_i-2$. The joint
spectral projection $\Pi_E$ is a polynomial in $Y_N$ and $D$, so $\Pi_E\in\mathcal{A}$. On $E$, $N-1$ and $N$ share a row ($E^-$) or a
column ($E^+$), so $\rho(s)=+1$ on $E^-$ and $-1$ on $E^+$. Hence $\rho(s)$ maps $E$ into $E$; it is symmetric, so it also maps
$E^\perp$ into $E^\perp$, and it commutes with $\Pi_E$. Put $\theta:=\rho(s)\Pi_E=\Pi_{E^-}-\Pi_{E^+}$. Now
$X^{(N-2)}=J_{N-2}+s'+ss's$, so
\[
H:=\Pi_EY_{N-2}\Pi_E=\rho(J_{N-2})\Pi_E+R+\theta R\theta,\qquad R:=\Pi_E\rho(s')\Pi_E.
\]
An off-diagonal entry of $R$ joins $T$ and $s'T$, both in $E$. The tableau $s'T$ has $N-1$ at the cell of $N-2$ in $T$; this must be
$X_-$ or $X_+$, and it is not the cell of $N-1$ in $T$. So $s'T$ lies in the \emph{other} summand: the off-diagonal entries of $R$ only
join $E^-$ to $E^+$. Then $R+\theta R\theta=2\operatorname{diag}(1/r'_T)$, with $r'_T=c_T(N-1)-c_T(N-2)$, and
\[
Hv_T=h(T)v_T,\qquad h(T):=c_T(N-2)+\frac{2}{c_T(N-1)-c_T(N-2)}\qquad(T\in E).
\]
\item \emph{The values of $h$.} Removing $X$ and $X_-$ changes only row $i$, whose new end $X_{--}$ may become removable, and row $i-1$,
whose end $X_+$ is removable; the cell above $X_-$ is blocked by $X_+$. Symmetrically, in $\lambda-X-X_+$ the cell left of $X_+$ is
blocked by $X_-$. The end of every other row is removable exactly when it was in $\lambda$ (for $\lambda-X-X_+$, read ``column''
for ``row''; this gives $X_{++}$ below). So the following lists are complete. For
$T\in E^-$, $N-2$ sits at a corner of $\lambda-X-X_-$:
\begin{itemize}
\item $X_+$, with $h=c_X+1-1=c_X$;
\item $X_{--}:=(i,\lambda_i-2)$, if it is a corner, with $h=c_X-2+2=c_X$;
\item a corner $Y\ne X$ of $\lambda$, with $h=h^-(Y):=c_Y+2/(c_X-1-c_Y)$.
\end{itemize}
For $T\in E^+$, $N-2$ sits at a corner of $\lambda-X-X_+$: at $X_-$, with $h=c_X$; at $X_{++}:=(i-2,\lambda_i)$, if it is a corner, with
$h=c_X$; or at a corner $Y\ne X$, with $h=h^+(Y):=c_Y+2/(c_X+1-c_Y)$.

\emph{Claim: every corner $Y\ne X$ has $|d_Y|\ge3$.} Every corner below row $i$ lies in a column $\le\lambda_{i+1}\le\lambda_i-2$ and in
a row $\ge i+1$, so its content is $\le c_X-3$. Row $i-1$ has no corner ($\lambda_{i-1}=\lambda_i$), so every corner above $X$ lies in a
row $\le i-2$ and a column $\ge\lambda_i+1$, so its content is $\ge c_X+3$.

So, for every corner $Y\ne X$, $h^-(Y)$ lies neither in $\{c_X\}$ nor in $\{h^+(Z): Z\ne X\text{ a corner}\}$:
\begin{itemize}
\item $h^-(Y)=c_X$ iff $d_Y^2-d_Y-2=0$, i.e.\ $d_Y\in\{2,-1\}$. Excluded.
\item $h^-(Y)=h^+(Z)$ iff $d_Z-d_Y=2/(d_Z+1)-2/(d_Y-1)$; the denominators are nonzero, as $|d|\ge3$. For $Z=Y$ this needs $d+1=d-1$,
which is impossible. For $Z\ne Y$, the left side has absolute value $|c_Y-c_Z|\ge2$. With $|d|\ge3$, $|d_Z+1|\ge2$ and $|d_Y-1|\ge2$,
so each term on the right has absolute value $\le1$, with equality only at $d_Z=-3$, $d_Y=3$; there the right side is $-2$ and the left
side is $-6$. Otherwise the right side has absolute value $<2$.
\end{itemize}
Since $\lambda$ has a corner $Y\ne X$, and $Y$ is still a corner of $\lambda-X-X_-$, the shape $\lambda-X-X_--Y$ is a partition, so some
$T\in E^-$ has $N-2$ at $Y$. So the $h^-(Y)$-eigenspace $E_Y$ of $H$ on $E$ is nonzero and lies inside $E^-$. Then
$\Pi_{E_Y}=\Pi_E\,p(H)\,\Pi_E$ for a Lagrange polynomial $p$ (the outer $\Pi_E$ removes the value $p(0)$ on $E^\perp$), so
$\Pi_{E_Y}\in\mathcal{A}$.
\item $E^-$ is $\rho(S_{N-2})$-stable and irreducible, isomorphic to $S^{\lambda-X-X_-}$ (the Young vectors with $N-1$, $N$ in fixed
cells). Put
\[
\operatorname{Avg}:=\frac{1}{(N-2)!}\sum_{g\in S_{N-2}}\rho(g)\,\Pi_{E_Y}\,\rho(g)^{-1}\in\mathcal{A}.
\]
It commutes with $\rho(S_{N-2})$, maps $E^-$ into $E^-$ and kills its orthogonal complement (each $\rho(g)$ is orthogonal and preserves
$E^-$). $S^{\lambda-X-X_-}$ is absolutely irreducible (F2), so Schur's lemma applies over $\mathbb{R}$, and
$\operatorname{Avg}=(\dim E_Y/\dim E^-)\,\Pi_{E^-}$ with a nonzero scalar (step (5)). So $\Pi_{E^-}\in\mathcal{A}$, and
$\rho(J_{N-1})\Pi_E=(c_X-1)\Pi_{E^-}+(c_X+1)(\Pi_E-\Pi_{E^-})\in\mathcal{A}$.
\item The joint spectral projections of $(Y_N,D)$ lie in $\mathcal{A}$ and sum to $I$. On every one except the collision spaces,
$\rho(J_{N-1})$ is a known scalar (step (3)). Steps (4)--(6) for one collision corner $X$ use only $\Pi_E$, $Y_{N-2}$, one other corner
$Y$ and the conjugation-stability of $\mathcal{A}$, so they apply to each collision corner separately. So $\rho(J_{N-1})\in\mathcal{A}$, and
$\rho(s)=Y_{N-1}-\rho(J_{N-1})\in\mathcal{A}$. Conjugating, $\rho(t)\in\mathcal{A}$ for every transposition $t$, so
$\mathcal{A}\supseteq\rho(F[S_N])=\End(S^\lambda)$ (F6).\qedhere
\end{enumerate}
\end{proof}

\begin{remark}
The separating value in step (5) comes from $N-2$ sitting at \emph{another} corner $Y$. This is why a rectangle with at least two rows and two
columns fails (one corner, which is a collision corner), and why two corners always suffice. For
self-conjugate two-corner shapes $((u+v)^u,u^v)$, collision corners occur exactly when $u,v\ge2$ (the smallest is $(4,4,2,2)$, $N=12$);
non-self-conjugate two-corner shapes can also have them, e.g.\ $(3,3,1)$, $(3,2,2)$, $(4,4,1,1)$, $(5,5,1)$.
\end{remark}

\subsection{Two corners: Theorem~\ref{thm:D}}\label{subsec:twocorners}

\begin{lemma}[two corners and fixed points]\label{lem:twocorners}
Let $\lambda$ have exactly two removable corners $A$, $B$, with contents $a>b$, and put $Z_j:=(2Y_j-(a+b))/(a-b)$. Then
$f\in I_\lambda$ lies in $K_\lambda$ if and only if $Z_jM=-MZ_j$ for all $j$. If $K_\lambda\ne0$, then every nonzero element of
$\rho(K_\lambda)$ is invertible, and $\dim K_\lambda=1$.
\end{lemma}

\begin{proof}
By (F5), $\Res_{\Stab(N)}S^\lambda=S^{\lambda-A}\oplus S^{\lambda-B}$, two different shapes, and $Y_N=\rho(J_N)$ acts on them by $a$
and $b$ (J); so $Z_N$ acts by $+1$ and $-1$. The proof of Lemma~\ref{lem:anticommute}, with $Z_N$ in place of $Y_N$, gives the first
claim. Now let $M\in\rho(K_\lambda)$ be nonzero. For $w\in\ker M$, $MZ_jw=-Z_jMw=0$, so $\ker M$ is invariant under every $Z_j$, hence
under the unital algebra they generate, which is that of the $Y_j$, i.e.\ $\End(S^\lambda)$ by Theorem~\ref{thm:C}. So $\ker M=0$. If
$M'\in\rho(K_\lambda)$ too, then $M^{-1}M'$ commutes with every $Z_j$, so it is a scalar (Theorem~\ref{thm:C}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
If $\lambda\ne\lambda'$, then $U_\lambda=0$ by Proposition~\ref{prop:signtwist}. Let $\lambda=\lambda'$ and write $\lambda=(p^u,q^v)$
with $p>q\ge1$. Then $\lambda'=((u+v)^q,u^{p-q})$, so $\lambda=\lambda'$ iff $q=u$ and $p=u+v$: $\lambda=((u+v)^u,u^v)$. The corners
are $A=(u,u+v)$, with content $v$, and $B=(u+v,u)$, with content $-v$; so $Z_j=Y_j/v$. $\Gamma$ anticommutes with every $Y_j$ (a sum
of transpositions), and $\Gamma^2=I$; so $M$ anticommutes with every $Z_j$ iff $\Gamma M$ commutes with every $Y_j$. By
Lemma~\ref{lem:twocorners} and Theorem~\ref{thm:C}, $\rho(K_\lambda)=\Gamma\cdot\{\text{scalars}\}$, i.e.\
$K_\lambda=\operatorname{span}(f_\Gamma)$. By ($\Gamma$), $f_\Gamma$ is supported exactly on the cycle type $h(\lambda)$. Now
$h(\lambda)=(N)$ iff $\lambda$ has one diagonal cell, iff $u=1$. If $u\ge2$, $h(\lambda)$ has $u\ge2$ parts, so $f_\Gamma$ vanishes on
the $N$-cycles, and $U_\lambda\subseteq K_\lambda\cap C_N=0$ (an $N$-cycle has no fixed point, as $N\ge2$). If $u=1$,
$\lambda=(v+1,1^v)$ is a hook, $f_\Gamma\in C_N$ by step (1) of the proof of Lemma~\ref{lem:H}, and so
$U_\lambda=K_\lambda=\operatorname{span}(f_\Gamma)$. Finally, for $n\ge3$ and $1\le j\le n-2$, the shape $(n^{n-j},(n-j)^j)$ is
$((u+v)^u,u^v)$ with $u=n-j\ge2$, $v=j\ge1$; it is self-conjugate with two corners and not a hook, so $U_\lambda=0$.
\end{proof}

For $j=1$ this is the block $\nu$ of Section~\ref{sec:B} (Theorem~\ref{thm:R2}). For $j\ge2$ it is a single-block statement only:
for instance, $d(n)\le n^2-5$ would also need the coupled blocks at $N=n^2-4$ (the decoupling step). The proof also shows $K_\lambda=\operatorname{span}(f_\Gamma)$
for every self-conjugate two-corner shape. For the other two-corner shapes:

\begin{corollary}\label{cor:nonsc}
Let $\lambda$ have exactly two removable corners $A$, $B$, with contents $a>b$, and suppose $K_\lambda\ne0$. Then $\dim K_\lambda=1$,
$f^{\lambda-A}=f^{\lambda-B}$, and $4c(\lambda)=N(a+b)$, where $c(\lambda)$ is the sum of the contents of the cells of $\lambda$.
\end{corollary}

\begin{proof}
$\dim K_\lambda=1$ is Lemma~\ref{lem:twocorners}. Let $M\in\rho(K_\lambda)$ be nonzero; it is invertible and $MZ_NM^{-1}=-Z_N$, so
$\tr Z_N=0$, i.e.\ $f^{\lambda-A}=f^{\lambda-B}$. Each transposition lies in exactly two stars, so $\sum_jX^{(j)}=2\mathcal{T}$ with
$\mathcal{T}:=\sum_{i<j}(i\,j)=\sum_kJ_k$, which acts on $S^\lambda$ by $c(\lambda)$ (J). Hence $\sum_jZ_j=\kappa\,I$ with
$\kappa=(4c(\lambda)-N(a+b))/(a-b)$. Summing $Z_jM+MZ_j=0$ over $j$ gives $2\kappa M=0$, so $\kappa=0$.
\end{proof}

The last condition does not need Theorem~\ref{thm:C}. The last two conditions are necessary for $K_\lambda\ne0$, not sufficient:
$(5,3)$ meets both ($4c=40=N(a+b)$, $f^{(4,3)}=f^{(5,2)}=14$), yet $K_{(5,3)}=0$ by direct computation.

\begin{remark}[three or more corners]\label{rem:threeplus}
For three or more corners, ``$f=0$ on $\Stab(N)$'' says that the diagonal blocks of $M$ for the eigenspaces of $Y_N$ vanish, which is
not one anticommutation relation; so Theorem~\ref{thm:C} does not by itself control $K_\lambda$ there.
\end{remark}

\subsection{A family with three corners}\label{subsec:threecorners}
For $k\ge2$ let $A_k:=(k+1,2,1^{k-1})\vdash N=2k+2$. It is self-conjugate, with diagonal hooks $(2k+1,1)$ and three removable corners.
In the letters $x_1,\dots,x_{2k},y$ put
\[
g_j:=\sum_{\pi\in S_{2k}}\sgn(\pi)\,x_{\pi(1)}\cdots x_{\pi(j)}\,y\,x_{\pi(j+1)}\cdots x_{\pi(2k)}\qquad(0\le j\le2k),
\]
so $g_0=ys_{2k}$ and $g_{2k}=s_{2k}y$, and
\[
g^*_k:=(k-1)(g_0+g_{2k})-2(g_2+g_4+\dots+g_{2k-2}).
\]
We regard $g^*_k$ as an element of $V_{2k+1}$, with $y=x_{2k+1}$.

\begin{theorem}\label{thm:threecorners}
For every $k\ge2$, $f_k:=\Phi(g^*_k)$ is a nonzero element of $U_{A_k}=C_N\cap I_{A_k}$.
\end{theorem}

For $k=2$, $A_2=(3,2,1)$, and $U_{(3,2,1)}$ is $15$-dimensional (by direct computation). For $k=1$ the formula gives $g^*_1=0$.
In the proof, $\Lambda$ is the Grassmann algebra on $e_1,e_2,\dots$, with even part $\Lambda_0$ and odd part $\Lambda_1$, and
\[
M_{1,1}(\Lambda):=\Bigl\{\begin{pmatrix}a&b\\c&d\end{pmatrix}: a,d\in\Lambda_0,\ b,c\in\Lambda_1\Bigr\}\subseteq M_2(\Lambda).
\]

\begin{proof}
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item \emph{$g^*_k$ is a consequence of $s_{2k}$, hence an identity of $M_k(F)$.} Let $O$ be the sum of the $g_j$ over odd $j$, and
$Q:=g_2+g_4+\dots+g_{2k-2}$. The substitution $x_i\mapsto x_iy$ is an endomorphism of the free algebra, so
$s_{2k}(x_1,\dots,x_iy,\dots,x_{2k})\in(s_{2k})^T$, and
\[
\sum_{i=1}^{2k}s_{2k}(x_1,\dots,x_iy,\dots,x_{2k})=g_1+\dots+g_{2k}
\]
(each term puts $y$ right after the letter $x_i$; summing over $i$ puts $y$ once after every position). Also
$s_{2k+1}(y,x_1,\dots,x_{2k})=\sum_j(-1)^jg_j$, and $s_{2k+1}\in(s_{2k})^T$ by the expansion
$s_{2k+1}(z_1,\dots,z_{2k+1})=\sum_i(-1)^{i-1}z_i\,s_{2k}(z_1,\dots,\widehat{z_i},\dots,z_{2k+1})$. So $g_0$, $g_{2k}$, $Q+O$ and $Q-O$ lie in
$(s_{2k})^T$; hence so do $Q$ and $g^*_k$. By the Amitsur--Levitzki theorem \cite{AL50}, $g^*_k$ is an identity of $M_k(F)$.
\item \emph{Dictionary.} If $g\in V_{N-1}$ is an identity of $M_k(F)$, then $\Phi(g)\in\bigoplus_{\ell(\mu)\ge k+1}I_\mu$: this is the
Razmyslov--Procesi description of the multilinear trace identities of $M_k$, applied to $\tr(g\,x_N)$ \cite{Ra74,Pr76,Fo91}, as in
Remark~\ref{rem:identities} (the conventions differ by $\sigma\mapsto\sigma^{-1}$, which fixes every $I_\mu$). So
$f_k\in\bigoplus_{\ell(\mu)\ge k+1}I_\mu$.
\item \emph{Summation by parts.} Put $c_j:=[x_{2j-1},x_{2j}]$ and $P_i:=\operatorname{Alt}(c_1\cdots c_i\,y\,c_{i+1}\cdots c_k)$, where
$\operatorname{Alt}=\sum_{\tau\in S_{2k}}\sgn(\tau)\tau$ renames $x_1,\dots,x_{2k}$. Expanding the $c_j$ gives $2^k$ words, each with
coefficient $(-1)^{(\text{number of swapped pairs})}$ and with that same sign as a permutation; so $P_i=2^kg_{2i}$. With
$w_i:=i(k-i)$ ($w_0=w_k=0$), the sum $\sum_{i=1}^{k-1}w_i(P_{i+1}-2P_i+P_{i-1})$ has coefficient $w_1=w_{k-1}=k-1$ at $P_0$ and $P_k$, and
$w_{m-1}-2w_m+w_{m+1}=-2$ at $P_m$, $1\le m\le k-1$; so
\[
g^*_k=2^{-k}\sum_{i=1}^{k-1}i(k-i)\,(P_{i+1}-2P_i+P_{i-1}).
\]
Expanding $[c_i,[c_{i+1},y]]$ into four terms, and using that swapping the pairs $i$ and $i+1$ is an even permutation of the $x$'s, gives
$P_{i+1}-2P_i+P_{i-1}=\operatorname{Alt}\bigl(c_1\cdots c_{i-1}[c_i,[c_{i+1},y]]c_{i+2}\cdots c_k\bigr)$. Split $\operatorname{Alt}$ over
the left cosets of the $S_4$ that permutes $x_{2i-1},\dots,x_{2i+2}$, with signs; the signed sum over this $S_4$ turns the word into
$c_1\cdots c_{i-1}R(x_{2i-1},\dots,x_{2i+2},y)c_{i+2}\cdots c_k$, where
\[
R(x_1,x_2,x_3,x_4,y):=\sum_{\pi\in S_4}\sgn(\pi)\,[[x_{\pi1},x_{\pi2}],[[x_{\pi3},x_{\pi4}],y]] .
\]
So $g^*_k\in(R)^T$. (For $k=2$ the same computation gives $R=4g^*_2$.)
\item \emph{$R$ is an identity of $M_{1,1}(\Lambda)$.} $R$ is multilinear, so it suffices to substitute spanning elements $u\otimes\xi$:
$u$ a matrix unit and $\xi$ a Grassmann monomial, even for $u=e_{11},e_{22}$ and odd for $u=e_{12},e_{21}$. Even monomials are central
and factor out, so we may take $\xi=1$ for the diagonal units; an odd monomial is an even monomial times one generator, so each
off-diagonal variable may be taken as $u\otimes\eta$ with $\eta$ one of the generators $e_j$; and if two variables share a generator, every term
vanishes. So the worst case is distinct generators $\eta_1,\eta_2,\dots$, and then a word $w$ contributes
$u_{w_1}\cdots u_{w_5}\otimes\varepsilon_{\mathrm{odd}}(w)\,\eta_1\cdots\eta_r$, where $\varepsilon_{\mathrm{odd}}(w)$ is the sign of the
order in which the odd letters occur in $w$. So $R$ vanishes on $M_{1,1}(\Lambda)$ iff
$\sum_wc_w\varepsilon_{\mathrm{odd}}(w)u_{w_1}\cdots u_{w_5}=0$ in $M_2(F)$ for each of the $4^5=1024$ assignments of matrix units. This
finite check was done by computer, in exact integer arithmetic, by independent programs: every one of the $1024$ sums is $0$. With
step (3), $g^*_k$ is an identity of $M_{1,1}(\Lambda)$.
\item \emph{Super dictionary.} Let $\mathcal{W}=Fw_0\oplus Fw_1$ ($w_0$ even, $w_1$ odd), and let $S_N$ act on
$\mathcal{W}^{\otimes N}$ by permuting the factors with the Koszul sign.

(a) \emph{The kernel of $F[S_N]\to\End(\mathcal{W}^{\otimes N})$ is $\bigoplus_{\mu_2\ge2}I_\mu$} (the hook theorem of Berele--Regev
\cite{BR87} and Sergeev \cite{Se85}, here for $F^{1|1}$; see \cite{CW12}). Indeed, let $\mathcal{W}_r$ be the span of the basis tensors with
$r$ odd factors. $S_N$ permutes them up to sign, transitively, and the stabilizer $S_{N-r}\times S_r$ of
$w_0^{\otimes(N-r)}\otimes w_1^{\otimes r}$ acts on it by $\mathrm{triv}\boxtimes\sgn$. So
$\mathcal{W}_r\cong\operatorname{Ind}_{S_{N-r}\times S_r}^{S_N}(\mathrm{triv}\boxtimes\sgn)$, which by Pieri's rule is
$S^{(N-r,1^r)}\oplus S^{(N-r+1,1^{r-1})}$ for $1\le r\le N-1$; $\mathcal{W}_0$ is trivial and $\mathcal{W}_N$ is the sign module. So exactly
the hooks occur.

(b) \emph{If $g\in V_{N-1}$ is an identity of $M_{1,1}(\Lambda)$, then $\Phi(g)$ acts as $0$ on $\mathcal{W}^{\otimes N}$.}
$M_{1,1}(\Lambda)$ is the even part of $\End(\mathcal{W})\otimes\Lambda$. For even $X_1,\dots,X_N$, acting $\Lambda$-linearly on
$(\mathcal{W}\otimes\Lambda)^{\otimes N}$, the supertrace
of $\sigma\circ(X_1\otimes\dots\otimes X_N)$ is the product over the cycles $(i_1\,\dots\,i_r)$ of $\sigma$ of
$\operatorname{str}(X_{i_1}\cdots X_{i_r})$, up to orientation: this is the super form of the classical trace identity, with no Koszul
signs because every $X_i$ is even \cite{Be88,Ra87}. So for $a:=\Phi(g)$,
$\operatorname{str}(a\circ(X_1\otimes\dots\otimes X_N))=\operatorname{str}(g(X_1,\dots,X_{N-1})X_N)=0$ for all $X_i\in M_{1,1}(\Lambda)$. Take
$X_i=A_i\otimes\xi_i$ with $A_i\in\End(\mathcal{W})$ homogeneous and $\xi_i=1$ ($A_i$ even) or a fresh generator ($A_i$ odd). Then
$X_1\otimes\dots\otimes X_N=\pm(A_1\otimes\dots\otimes A_N)\otimes\prod_i\xi_i$, with one sign for each parity pattern and a nonzero
Grassmann product; so $\operatorname{str}(a\circ(A_1\otimes\dots\otimes A_N))=0$ for all homogeneous $A_i$. These
$A_1\otimes\dots\otimes A_N$ span $\End(\mathcal{W}^{\otimes N})$, and the supertrace form is nondegenerate; so $a$ acts as $0$.

Neither the orientation convention ($I_\mu$ is stable under $\sigma\mapsto\sigma^{-1}$) nor the super-sign convention
($\varepsilon(I_\mu)=I_{\mu'}$, and the set of hooks is closed under $\mu\mapsto\mu'$) changes the kernel in (a). By (a), (b) and step (4),
$f_k\in\bigoplus_{\mu_2\ge2}I_\mu$.
\item \emph{Sign twist.} By steps (2) and (5), $f_k\in C_N\cap\bigoplus_{\mu\in S}I_\mu$ with $S=\{\mu:\ell(\mu)\ge k+1,\ \mu_2\ge2\}$, so
$f_k\in\bigoplus_{\mu\in S\cap S'}I_\mu$ by Proposition~\ref{prop:signtwist}. A partition of $2k+2$ with $\ell(\mu)\ge k+1$ and
$\mu_1\ge k+1$ uses at least $2k+1$ cells in its first row and column, so it is $(k+2,1^k)$, $(k+1,1^{k+1})$ or $A_k$; and $\mu_2\ge2$
leaves only $A_k$. So $f_k\in C_N\cap I_{A_k}$.
\item \emph{Nonzero.} $\Phi$ is injective, the $g_j$ have disjoint sets of words, and the coefficient of $g_0$ in $g^*_k$ is $k-1\ne0$.
\qedhere
\end{enumerate}
\end{proof}

\begin{remark}
Polynomial identities of $M_{1,1}(\Lambda)$ and supertrace identities must not be confused: the ordinary cocharacter of $M_{1,1}(\Lambda)$
lies in the $(2,2)$-hook (for $M_{k,l}(\Lambda)$ it lies in the $(k^2+l^2,2kl)$-hook \cite{BR87}), while step (5) concerns the
$(1,1)$-hook of the supertrace identities. By Leron \cite{Le73}, every multilinear identity of $M_k$ of degree $2k+1$ ($k>2$) is a
consequence of $s_{2k}$; by Remark~\ref{rem:identities} (both directions) and the partition count in step (6), these identities
correspond to $C_N\cap\bigl(I_{A_k}\oplus I_{(k+2,1^k)}\oplus I_{(k+1,1^{k+1})}\bigr)$. Leron's theorem is not used above.
\end{remark}

\subsection{Components and the deletion map}\label{subsec:deletion}
These two facts will be used in the decoupling step (Section~\ref{sec:decoupling}).

\begin{proposition}[component reduction]\label{prop:components}
Let $S=S'$ and $f\in C_N\cap\bigoplus_{\lambda\in S}I_\lambda$, with components $f_\lambda$ and $M_\lambda:=\rho_\lambda(f_\lambda)$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For each pair $\lambda\ne\lambda'$ in $S$, $f_{\lambda'}=(-1)^{N-1}\varepsilon(f_\lambda)$.
\item For each $\lambda=\lambda'$ in $S$, $\Gamma M_\lambda\Gamma^{-1}=(-1)^{N-1}M_\lambda$, so the component $f_\lambda$ (which need not lie
in $C_N$) vanishes on every permutation of sign $-(-1)^{N-1}$.
\item For a pair, $f_\lambda+f_{\lambda'}$ takes the value $f_\lambda(\sigma)\bigl(1+(-1)^{N-1}\sgn(\sigma)\bigr)$ at $\sigma$.
\end{enumerate}
So $f$ is determined by its components on one shape of each conjugate pair and on the self-conjugate shapes.
\end{proposition}

\begin{proof}
(i) is the proof of Proposition~\ref{prop:signtwist}. (ii): on $I_\lambda$ with $\lambda=\lambda'$, $\varepsilon$ acts as
$M\mapsto\Gamma M\Gamma^{-1}$, because $\rho(\varepsilon(\sigma))=\sgn(\sigma)\rho(\sigma)=\Gamma\rho(\sigma)\Gamma^{-1}$; and
$\varepsilon(f_\lambda)=(-1)^{N-1}f_\lambda$ gives $\sgn(\sigma)f_\lambda(\sigma)=(-1)^{N-1}f_\lambda(\sigma)$. (iii):
$(\varepsilon g)(\sigma)=\sgn(\sigma)g(\sigma)$.
\end{proof}

So $f$ vanishes automatically on the permutations of sign $-(-1)^{N-1}$; on those of sign $(-1)^{N-1}$,
$f(\sigma)=2\sum f_\lambda(\sigma)+\sum_{\lambda=\lambda'}f_\lambda(\sigma)$, the first sum over one shape of each pair in $S$. The condition
``$f$ vanishes off the $N$-cycles'' says that this sum vanishes on the non-$N$-cycles of sign $(-1)^{N-1}$. Only when $S$ is a single pair
is it a condition on one component alone. For example, at $N=n^2-2$ (the step $d(n)\le n^2-3$ of Theorem~\ref{thm:E}) the two box
shapes $(n^{n-1},n-2)$ and $(n^{n-2},(n-1)^2)$ are conjugate to each other, so the problem reduces to one block, with the condition only
on the permutations of sign $(-1)^{N-1}$.

\begin{proposition}[deletion map]\label{prop:deletion}
Let $\delta\colon F[S_{N+1}]\to F[S_N]$ send $\sigma$ to the permutation of $[N]$ obtained by cutting the point $N+1$ out of its cycle:
$\delta(\sigma)(i)=\sigma(i)$ if $\sigma(i)\ne N+1$, and $\delta(\sigma)(i)=\sigma(N+1)$ otherwise. Then $\delta$ is a map of
$S_N$-bimodules, $\delta(C_{N+1})\subseteq C_N$, and for $\lambda\vdash N+1$
\[
\delta(I_\lambda)=\bigoplus\{I_{\lambda-X}: X\text{ a corner of }\lambda,\ c_X\ne-1\},
\]
where $c_X$ is the content of $X$. Hence $\delta(C_{N+1}\cap B_n^{(N+1)})\subseteq C_N\cap B_n^{(N)}$.
\end{proposition}

\begin{proof}
$\delta(g\sigma h)=g\,\delta(\sigma)h$ for $g,h\in S_N$: check the two cases $\sigma(h(i))\ne N+1$ and $\sigma(h(i))=N+1$ ($h$ fixes $N+1$).
Cutting a point out of an $(N+1)$-cycle leaves an $N$-cycle. The preimages of $\tau\in S_N$ are $\tau$ and the $N$ permutations
$\tau\circ(i,N+1)$, $i\le N$, so $\delta(f)=\Res_{S_N}\bigl(f\cdot(1+J_{N+1})\bigr)$, where $\Res_{S_N}$ keeps the coefficients on $S_N$. As
an $S_N$-bimodule, $I_\lambda$ is the sum of the $S^{\mu}\boxtimes S^{\tilde\mu}$ over the shapes $\mu,\tilde\mu$ obtained from $\lambda$ by
removing a corner, while $F[S_N]$ has only the types $S^\mu\boxtimes S^\mu$, inside $I_\mu$; so $\delta(I_\lambda)\subseteq\bigoplus_X
I_{\lambda-X}$. For $f\in I_\lambda$, $J_{N+1}$ acts on the child $S^{\lambda-X}$ by $c_X$ (J), so the $I_{\lambda-X}$-part of
$\delta(f)$ is $(1+c_X)$ times the $I_{\lambda-X}$-part of $\Res_{S_N}(f)$; and the latter runs over all of $I_{\lambda-X}$, since by (F2) and (F5) it corresponds to the
$(\lambda-X)$-diagonal block of $\rho_\lambda(f)$, which is arbitrary. This gives the formula. Every partition inside a box shape is again
in the box.
\end{proof}

Proposition~\ref{prop:deletion} gives no injectivity or surjectivity between the spaces $C_{N+1}\cap B_n^{(N+1)}$ and
$C_N\cap B_n^{(N)}$: $\delta$ kills whole blocks ($\delta(I_{(2,2,2)})=0$, as its one corner has content $-1$), and $\delta(I_\lambda)$ can miss a
child block ($\delta$ kills the $I_{(N)}$-part of $I_{(N,1)}$).

\section{Decoupling: Theorems~\ref{thm:E} and~\ref{thm:F}}\label{sec:decoupling}

By Proposition~\ref{prop:criterion}, $d(n)\le n^2-k-1$ if and only if $C_N\cap B_n^{(N)}=0$ for $N=n^2-k$. For $k\ge2$ the ideal
$B_n^{(N)}$ is a sum of several blocks, and an element of $C_N\cap B_n^{(N)}$ need not lie in any one of them. In this section we
restrict to $S_{N-1}$, where each block splits into the blocks of its children, and we use the central element $\mathcal{T}$ to
separate the parents of a common child. This reduces $C_N\cap B_n^{(N)}=0$, level by level, to statements about the blocks of a
few shapes near the corner of the box.

\subsection{Restriction to $S_{N-1}$}\label{subsec:restriction}
In this section $\Res\colon F[S_N]\to F[S_{N-1}]$ keeps the coefficients on $S_{N-1}=\Stab(N)$, as in the proof of
Proposition~\ref{prop:deletion}. For $f\in F[S_N]$ and $\lambda\vdash N$, $f_\lambda:=fe_\lambda$ is the $I_\lambda$-component of
$f$. For a set $S$ of partitions of a number $M$ put
\[
U(S):=C_M\cap\bigoplus_{\lambda\in S}I_\lambda ,
\]
so that $U(\{\lambda\})=U_\lambda$, $U(\emptyset)=0$, and $C_N\cap B_n^{(N)}=U(S)$ for the set $S$ of the partitions of $N$ inside the
box. As in Corollary~\ref{cor:nonsc}, $\mathcal{T}=\sum_{i<j}(i\,j)$ is central and acts on $I_\lambda$ by the content sum $c(\lambda)$,
so $f\mathcal{T}^i=\sum_\lambda c(\lambda)^if_\lambda$. Let $\operatorname{cyc}(\sigma)$ be the number of cycles of $\sigma$, fixed points
included, and for $M\ge1$ and $i\ge0$ let $\mathcal{D}^{(i)}(M)$ be the span of the $\sigma\in S_M$ with $\operatorname{cyc}(\sigma)\le
i$ and $\operatorname{cyc}(\sigma)\equiv i\pmod 2$. So $\mathcal{D}^{(0)}(M)=0$, $\mathcal{D}^{(1)}(M)=C_M$, and $\mathcal{D}^{(2)}(M)$ is
the span of the permutations with exactly two cycles.

Let $S$ be a set of partitions of $N$. A \emph{child} of $S$ is a partition $\mu\vdash N-1$ with $\mu\subset\lambda$ for some
$\lambda\in S$; these $\lambda$ are the \emph{parents} of $\mu$, $p(\mu)$ is their number, and $p_{\max}(S)$ is the largest $p(\mu)$.
For $i\ge0$, $\operatorname{ch}_{>i}(S)$ is the set of the children with more than $i$ parents. A child with one parent is
\emph{private}.

\begin{lemma}[restriction]\label{lem:restriction}
Let $N\ge2$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For $h\in I_\lambda$, $\Res h\in\bigoplus_XI_{\lambda-X}$, the sum over the removable corners $X$ of $\lambda$.
\item Two different parents of the same child have different content sums.
\item For $f\in C_N$ and $i\ge0$, $\Res(f\mathcal{T}^i)\in\mathcal{D}^{(i)}(N-1)$. In particular $\Res f=0$ and
$\Res(f\mathcal{T})\in C_{N-1}$.
\item For $f\in C_N$, $\Res(f\mathcal{T})=\delta(f)$, where $\delta\colon F[S_N]\to F[S_{N-1}]$ is the deletion map of
Proposition~\ref{prop:deletion} (with $N-1$ in place of $N$).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $M=\rho_\lambda(h)$, so $h(\sigma)=(f^\lambda/N!)\tr(\rho_\lambda(\sigma^{-1})M)$ by (F2). By (F5), in a suitable basis
$\rho_\lambda(\sigma)=\bigoplus_X\rho_{\lambda-X}(\sigma)$ for $\sigma\in S_{N-1}$. So for $\sigma\in S_{N-1}$,
$h(\sigma)=\sum_X(f^\lambda/N!)\tr(\rho_{\lambda-X}(\sigma^{-1})M_X)$, where $M_X$ is the diagonal block of $M$ for $S^{\lambda-X}$. By
(F2) for $S_{N-1}$, the functions $\sigma\mapsto\tr(\rho_\mu(\sigma^{-1})A)$, $A\in\End(S^\mu)$, span $I_\mu$.

(b) If $\lambda\ne\lambda'$ are parents of $\mu$, then $\lambda=\mu+x$ and $\lambda'=\mu+x'$ for two different addable cells $x,x'$ of
$\mu$, and $c(\lambda)-c(\lambda')=c(x)-c(x')$. The contents of the addable cells of a partition strictly decrease from the top row to
the bottom row, so this is not $0$.

(c) The coefficient of $\sigma\in S_{N-1}$ in $f\mathcal{T}^i$ is $\sum f(\sigma t_1\cdots t_i)$, over the ordered $i$-tuples of
transpositions (each $t$ is an involution, and reversing the order of a tuple is a bijection). Right multiplication by a transposition
changes the number of cycles by exactly $1$: it joins two cycles or splits one. Since $f$ vanishes off the $N$-cycles, a nonzero
term needs $i$ such steps from $\operatorname{cyc}(\sigma)$ (counted in $S_N$) down to $1$; so $\operatorname{cyc}(\sigma)-1\le i$ and
$\operatorname{cyc}(\sigma)-1\equiv i\pmod2$. Since $\sigma$ fixes $N$, its number of cycles on $[N-1]$ is $\operatorname{cyc}(\sigma)-1$,
and this is $\ge1$ because $N-1\ge1$. Hence $\Res(f\mathcal{T}^i)\in\mathcal{D}^{(i)}(N-1)$; for $i=0,1$ this is the last claim.

(d) By the proof of Proposition~\ref{prop:deletion}, $\delta(f)=\Res(f(1+J_N))$. Write $\mathcal{T}=\mathcal{T}'+J_N$ with
$\mathcal{T}':=\sum_{i<j<N}(i\,j)\in F[S_{N-1}]$. $\Res$ is a map of right $F[S_{N-1}]$-modules, so for $f\in C_N$,
$\Res(f\mathcal{T}')=(\Res f)\mathcal{T}'=0$ by (c); also $\Res f=0$. So $\Res(f\mathcal{T})=\Res(fJ_N)=\delta(f)$.
\end{proof}

Under $\Phi$ (Section~\ref{sec:criterion}), the $N$-cycle $\Phi(w)$ of a word $w$ corresponds to the trace monomial $\tr(w\,x_N)$, and
cutting $N$ out of the cycle gives $\tr(w)$, that is, ``put $x_N=1$''. So by (d) the map $f\mapsto\Res(f\mathcal{T})$ on $C_N$ is the
trace map of the Razmyslov--Procesi correspondence mentioned in the introduction.

\subsection{The restriction lemma}\label{subsec:Rstar}

\begin{lemma}[restriction lemma]\label{lem:Rstar}
Let $N\ge2$ and let $S$ be a set of partitions of $N$. Assume, for each $i$ with $1\le i\le p_{\max}(S)-1$,
\[
(H_i)\qquad \mathcal{D}^{(i)}(N-1)\cap\bigoplus_{\mu\in\operatorname{ch}_{>i}(S)}I_\mu=0 .
\]
Then $f_\lambda\in K_\lambda$ for every $f\in U(S)$ and every $\lambda\in S$.
\end{lemma}

So $(H_1)$ says $U(\operatorname{ch}_{>1}(S))=0$, a statement at size $N-1$ about the children with at least two parents; for
$p_{\max}(S)=1$ there is no hypothesis. The assumption $N\ge2$ is needed: for $S=\{(1)\}$, the identity lies in $U(S)$, but
$K_{(1)}=0$, because the identity of $S_1$ has a fixed point.

\begin{proof}
Let $f\in U(S)$. For a child $\mu$ and a parent $\lambda$ of $\mu$, let $R_{\lambda,\mu}$ be the $I_\mu$-component of $\Res f_\lambda$.
By Lemma~\ref{lem:restriction}(a), $\Res f_\lambda=\sum_\mu R_{\lambda,\mu}$, over the children $\mu$ of $\lambda$. Since
$f\mathcal{T}^i=\sum_\lambda c(\lambda)^if_\lambda$, the $I_\mu$-component of $\Res(f\mathcal{T}^i)$ is
\[
\eta_i(\mu):=\sum_{\lambda\text{ a parent of }\mu}c(\lambda)^i\,R_{\lambda,\mu}.
\]
We show by induction on $i$ that $\eta_i(\mu)=0$ for every child $\mu$ and $0\le i\le p_{\max}(S)-1$. For $i=0$, $E_0(\mu)$ is a component
of $\Res f=0$ (Lemma~\ref{lem:restriction}(c)). Let $1\le i\le p_{\max}(S)-1$ and assume $\eta_0=\dots=\eta_{i-1}=0$ for every child. If
$p(\mu)\le i$, the equations $\eta_0(\mu)=\dots=\eta_{p(\mu)-1}(\mu)=0$ form a Vandermonde system in the $p(\mu)$ numbers $c(\lambda)$,
$\lambda$ a parent of $\mu$, which are distinct by Lemma~\ref{lem:restriction}(b); so every $R_{\lambda,\mu}=0$, and $\eta_i(\mu)=0$. Hence
$\Res(f\mathcal{T}^i)=\sum_\mu \eta_i(\mu)$ lies in $\bigoplus_{\mu\in\operatorname{ch}_{>i}(S)}I_\mu$, and by
Lemma~\ref{lem:restriction}(c) also in $\mathcal{D}^{(i)}(N-1)$. By $(H_i)$, $\Res(f\mathcal{T}^i)=0$, so $\eta_i(\mu)=0$ for every $\mu$.

Now every child $\mu$ has $\eta_0(\mu)=\dots=\eta_{p(\mu)-1}(\mu)=0$, since $p(\mu)\le p_{\max}(S)$, and the Vandermonde argument gives
$R_{\lambda,\mu}=0$ for all $\lambda$ and $\mu$. So $\Res f_\lambda=0$: $f_\lambda$ vanishes on $\Stab(N)$. For $g\in S_N$,
$g^{-1}fg$ again lies in $U(S)$ ($C_N$ and every block are stable under conjugation), and $(g^{-1}fg)_\lambda=g^{-1}f_\lambda g$, since
$e_\lambda$ is central; the hypotheses do not involve $f$. So $g^{-1}f_\lambda g$ vanishes on $\Stab(N)$, that is, $f_\lambda$ vanishes on
$g\Stab(N)g^{-1}=\Stab(g(N))$. Every permutation with a fixed point lies in some $\Stab(j)$, so $f_\lambda\in K_\lambda$.
\end{proof}

\begin{remark}[the hypotheses]\label{rem:hyps}
(1) $(H_1)$ cannot be dropped. Let $N=6$ and $S=\{(4,1,1),\allowbreak(3,1,1,1)\}$. The only common child is the hook $(3,1,1)$, and
$U_{(3,1,1)}\ne0$ (Theorem~\ref{thm:D}), so $(H_1)$ fails. The shape $(4,1,1)$ has two corners, with contents $3$ and $-2$,
and $4c(\lambda)=12\ne6=N(a+b)$; so $K_{(4,1,1)}=0$ by Corollary~\ref{cor:nonsc}, and $K_{(3,1,1,1)}=\varepsilon(K_{(4,1,1)})=0$. So the
conclusion of Lemma~\ref{lem:Rstar} would give $U(S)=0$. But $\dim U(S)=5$, by direct computation.

(2) $(H_2)$ cannot be dropped either. By direct computation over all $2^{11}$ sets $S$ of partitions of $6$: exactly $12$ of them have
$p_{\max}(S)=3$ and satisfy $(H_1)$ but not $(H_2)$, and for each of these $12$ the conclusion of Lemma~\ref{lem:Rstar} fails.

(3) A hypothesis $(H_i)$ can fail for small $N$ by counting alone: two subspaces of $F[S_{N-1}]$ whose dimensions add up to more than
$(N-1)!$ meet, so $(H_i)$ needs $\sum_{\mu\in\operatorname{ch}_{>i}(S)}(f^\mu)^2\le(N-1)!-\dim\mathcal{D}^{(i)}(N-1)$.
\end{remark}

\subsection{Two parents: Theorem~\ref{thm:E}}\label{subsec:twoparents}

\begin{proposition}[a conjugate pair]\label{prop:pair}
Let $N\ge2$ and let $\lambda\vdash N$ with $\lambda\ne\lambda'$, where $\lambda$ has exactly two removable corners, with contents $a>b$,
$4c(\lambda)\ne N(a+b)$, and $c(\lambda)\ne0$. Let $\mathcal{M}$ be the set of the common children of $\lambda$ and $\lambda'$, and choose
$g_1,\dots,g_N\in S_N$ with $g_j(N)=j$. Then $\Res(g^{-1}f_\lambda g)=(2c(\lambda))^{-1}\Res(g^{-1}fg\,\mathcal{T})\in U(\mathcal{M})$ for
every $f\in U(\{\lambda,\lambda'\})$ and $g\in S_N$, and
\[
f\longmapsto\bigl(\Res(g_j^{-1}f_\lambda g_j)\bigr)_{j=1,\dots,N}
\]
is an injective linear map from $U(\{\lambda,\lambda'\})$ into the direct sum of $N$ copies of $U(\mathcal{M})$. In particular
$\dim U(\{\lambda,\lambda'\})\le N\dim U(\mathcal{M})$, and $U(\{\lambda,\lambda'\})=0$ if $U(\mathcal{M})=0$ (for instance, if
$\lambda$ and $\lambda'$ have no common child).
\end{proposition}

\begin{proof}
Put $S=\{\lambda,\lambda'\}$. Conjugation negates contents, so $c(\lambda')=-c(\lambda)\ne c(\lambda)$. Let $f\in U(S)$, with
$R_{\lambda,\mu}$ as in the proof of Lemma~\ref{lem:Rstar}. Since $\Res f=0$ (Lemma~\ref{lem:restriction}(c)), $R_{\lambda,\mu}=0$ for a
private child $\mu$, and $R_{\lambda',\mu}=-R_{\lambda,\mu}$ for $\mu\in\mathcal{M}$. So the $I_\mu$-component of $\Res(f\mathcal{T})$ is
$0$ for a private $\mu$, and $c(\lambda)R_{\lambda,\mu}+c(\lambda')R_{\lambda',\mu}=2c(\lambda)R_{\lambda,\mu}$ for $\mu\in\mathcal{M}$.
Hence $\Res f_\lambda=\sum_{\mu\in\mathcal{M}}R_{\lambda,\mu}=(2c(\lambda))^{-1}\Res(f\mathcal{T})$, which lies in $C_{N-1}$
(Lemma~\ref{lem:restriction}(c)) and in $\bigoplus_{\mu\in\mathcal{M}}I_\mu$, that is, in $U(\mathcal{M})$. The same holds for
$g^{-1}fg\in U(S)$, whose $\lambda$-component is $g^{-1}f_\lambda g$. If all $\Res(g_j^{-1}f_\lambda g_j)$ vanish, then $f_\lambda$ vanishes
on every $\Stab(j)$, as in the proof of Lemma~\ref{lem:Rstar}; so $f_\lambda\in K_\lambda$, and $K_\lambda=0$ by
Corollary~\ref{cor:nonsc}, since $4c(\lambda)\ne N(a+b)$. Then $f_{\lambda'}=(-1)^{N-1}\varepsilon(f_\lambda)=0$ by
Proposition~\ref{prop:components}(i), and $f=0$.
\end{proof}

\begin{theorem}\label{thm:Rthree}
Let $n\ge3$, $N=n^2-2$, $\lambda:=(n^{n-1},n-2)$, and let $B:=B(n,2)=(n^{n-2},n-1,n-2)\vdash N-1$, the $n\times n$ box minus the hook
$(2,1)$ at its corner; $B$ is self-conjugate. For every $f\in C_N\cap B_n^{(N)}$ and every $g\in S_N$,
\[
\Res\bigl((g^{-1}fg)_\lambda\bigr)=\tfrac12\Res\bigl(g^{-1}fg\,\mathcal{T}\bigr)\in U_B ,
\]
and $\dim(C_N\cap B_n^{(N)})\le N\dim U_B$. Hence, if $U_B=0$, then $d(n)\le n^2-3$; this is Theorem~\ref{thm:E}.
\end{theorem}

\begin{proof}
The partitions of $N$ inside the box are the box minus two cells at its corner: $\lambda$ and $\lambda'=(n^{n-2},(n-1)^2)$, and
$\lambda\ne\lambda'$. So $C_N\cap B_n^{(N)}=U(\{\lambda,\lambda'\})$. The box has content sum $0$, and $\lambda$ lacks the cells $(n,n-1)$
and $(n,n)$, with contents $-1$ and $0$; so $c(\lambda)=1$. The partition $\lambda$ has two corners: $(n-1,n)$, with content $1$ and
$\lambda-(n-1,n)=B$, and $(n,n-2)$, with content $-2$ and $\lambda-(n,n-2)=(n^{n-1},n-3)=:\mu_b$; here $n\ge3$ makes $\mu_b$ a partition.
The children of $\lambda'$ are the conjugates $B'=B$ and $\mu_b'$. Now $\mu_b\not\subset\lambda'$ ($\mu_b$ has $n-1$ rows of length $n$,
$\lambda'$ only $n-2$), and so $\mu_b'\not\subset\lambda$. So $B$ is the only common child. Finally $a+b=-1$, and $4c(\lambda)=4\ne-N=N(a+b)$.
Proposition~\ref{prop:pair} applies, with $\mathcal{M}=\{B\}$ and $c(\lambda)=1$. If $U_B=0$, then $C_N\cap B_n^{(N)}=0$, and $d(n)\le
N-1=n^2-3$ by Proposition~\ref{prop:criterion}.
\end{proof}

\emph{The hypothesis $U_{B(n,2)}=0$.} For $n=3$, $B=(3,2,1)$ is the staircase, and $\dim U_{(3,2,1)}=15$
(Subsection~\ref{subsec:threecorners}), so the hypothesis fails; Theorem~\ref{thm:E} is sufficient, not necessary, since $d(3)=6$. For
$n=4$, $B=(4,4,3,2)\vdash13$ lies in the box, so $U_B\subseteq C_{13}\cap B_4^{(13)}$, which is $0$ by $d(4)=10$ \cite{VL93} and
Proposition~\ref{prop:criterion}; since the conclusion $d(4)\le13$ is weaker than this input, the case $n=4$ is a consistency check, not
evidence for the hypothesis. For $n=5$ it holds for the same reason, as $d(5)\le21=n^2-4$ (Subsection~\ref{subsec:bounds}),
and again the conclusion $d(5)\le22$ is weaker than the input. For $n\ge6$ the hypothesis is open. It would follow from $d(n)\le n^2-4$ (as $U_B\subseteq
C_{n^2-3}\cap B_n^{(n^2-3)}$), and hence from Kuzmin's conjecture. It is a statement about one self-conjugate block: no coupling between
shapes is left.

\begin{remark}[the shapes $B(n,2)$]\label{rem:Bn2}
The partitions whose removable corners have contents exactly $\{2,0,-2\}$ are exactly the $B(n,2)$, $n\ge3$, one for each size, and all of
them are self-conjugate. Indeed, the removable contents $x_1<\dots<x_r$ and the addable contents $y_0<\dots<y_r$ of a partition interlace,
$y_0<x_1<y_1<\dots<x_r<y_r$, satisfy $\sum y_i=\sum x_i$, and determine the partition (they are the minima and the maxima of its profile).
For $x=(-2,0,2)$ this forces $y_1=-1$, $y_2=1$ and $y_0+y_3=0$, so $(y_0,y_3)=(-n,n)$ with $n\ge3$; that is one partition for each $n$,
and $B(n,2)$ has addable contents $\{-n,-1,1,n\}$. The profile is symmetric, so the partition is self-conjugate. One step down, the
shapes with corner contents $\{1,-1\}$ are the $B(n,1)=\nu=(n^{n-1},n-1)$ of Section~\ref{sec:B}, and $U_\nu\ne0$ only for $n=2$
(Theorem~\ref{thm:R2} and the remark after it). The hypothesis of Theorem~\ref{thm:E} says the same for $B(n,2)$ (open for $n\ge6$),
with the exception $n=3$; in both cases the exception is the staircase.
\end{remark}

\begin{remark}[toward the hypothesis]\label{rem:towardB}
In this remark $N:=|B|=n^2-3$ (not $n^2-2$ as in Theorem~\ref{thm:Rthree}). $B$ has three corners, so Theorem~\ref{thm:C} applies: the
operators $Y_j=\rho_B(X^{(j)})$, $1\le j\le N$, generate $\End(S^B)$. Let $f\in I_B$ and $M=\rho_B(f)$. The operator $Y_N=\rho_B(J_N)$ has the eigenvalues $2,0,-2$ (the contents of the corners), and $f$ vanishes on $\Stab(N)$
if and only if the diagonal blocks of $M$ for these eigenspaces vanish (Remark~\ref{rem:threeplus}). Since
$\alpha^2+\alpha\beta+\beta^2=4$ for $\alpha\ne\beta$ in $\{2,0,-2\}$, and $3\alpha^2\ne4$, this says $Y_N^2M+Y_NMY_N+MY_N^2=4M$. So
$f\in K_B$ if and only if $Y_j^2M+Y_jMY_j+MY_j^2=4M$ for all $j$, and an element of $U_B$ also satisfies $\Gamma M\Gamma^{-1}=(-1)^nM$
(Proposition~\ref{prop:components}(ii): $(-1)^{N-1}=(-1)^n$). Unlike in Section~\ref{sec:B}, this is not an (anti)commutation relation, so
Theorem~\ref{thm:C} alone does not decide $U_B$.
\end{remark}

\subsection{The program: Theorem~\ref{thm:F}}\label{subsec:program}
Fix $n$. For a partition $\nu$ inside the $n\times n$ square let $\operatorname{rot}(\nu):=\{(n+1-i,n+1-j):(i,j)\in\nu\}$, and let
$\lambda(\nu)$ be the box minus $\operatorname{rot}(\nu)$, a partition of $n^2-|\nu|$: the box with $\nu$ removed at its corner. The
partitions of $N$ inside the box are exactly the $\lambda(\nu)$ with $\nu\vdash n^2-N$ inside the square, and the cell
$\operatorname{rot}(x)$ has content $-c(x)$. Hence:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item the corners of $\lambda(\nu)$ are the cells $\operatorname{rot}(x)$, for $x$ an addable cell of $\nu$ inside the square; so the
children of $\lambda(\nu)$ are the $\lambda(\nu+x)$, and the parents of $\lambda(\nu^+)$ are the $\lambda(\nu^+-y)$, for $y$ a removable
corner of $\nu^+$;
\item $c(\lambda(\nu))=c(\nu)$, as the box has content sum $0$; and $\lambda(\nu)'=\lambda(\nu')$.
\end{enumerate}

\emph{Levels.} For $k\ge0$ let $\mathcal{N}^{(0)}$ be the set of the partitions of $k$ inside the square, and let $\mathcal{N}^{(i+1)}$ be
the set of the partitions $\nu^+\vdash k+i+1$ inside the square that have at least two removable corners $y$ with
$\nu^+-y\in\mathcal{N}^{(i)}$. Let $q$ be the least $i$ with $\mathcal{N}^{(i)}=\emptyset$, and put
$\mathcal{L}^{(i)}:=\{\lambda(\nu):\nu\in\mathcal{N}^{(i)}\}$, a set of partitions of $n^2-k-i$. By (a), the children of $\mathcal{L}^{(i)}$ with at least two
parents in $\mathcal{L}^{(i)}$ form exactly $\mathcal{L}^{(i+1)}$, and $p(\lambda(\nu^+))$ is the number of $y$ with $\nu^+-y\in\mathcal{N}^{(i)}$. The set
$\mathcal{L}^{(0)}$ consists of all partitions of $n^2-k$ inside the box, so $U(\mathcal{L}^{(0)})=C_{n^2-k}\cap B_n^{(n^2-k)}$. For a set $S$ of
partitions of $M$, the \emph{kernel statement} $\mathrm{KF}(S)$ says: no nonzero $f\in U(S)$ has $f_\lambda\in K_\lambda$ for every
$\lambda\in S$. For one shape and $M\ge2$, $\mathrm{KF}(\{\lambda\})$ is $U_\lambda=0$, as $U_\lambda\subseteq K_\lambda$.

\begin{corollary}[the program]\label{cor:program}
Let $n\ge1$ and $k\ge0$, and assume that every nonempty level has size at least $2$, that is, $n^2-k-(q-1)\ge2$. Then $d(n)\le n^2-k-1$,
provided that for every level $i<q$:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item the hypotheses $(H_j)$ of Lemma~\ref{lem:Rstar} hold for $S=\mathcal{L}^{(i)}$, for $2\le j\le p_{\max}(\mathcal{L}^{(i)})-1$; and
\item $\mathrm{KF}(\mathcal{L}^{(i)})$ holds.
\end{enumerate}
\end{corollary}

\begin{proof}
We show $U(\mathcal{L}^{(i)})=0$ by downward induction on $i$, starting from $U(\mathcal{L}^{(q)})=U(\emptyset)=0$. At a level $i<q$, the hypothesis $(H_1)$
of Lemma~\ref{lem:Rstar} for $\mathcal{L}^{(i)}$ is $U(\mathcal{L}^{(i+1)})=0$, which holds by induction, and the other $(H_j)$ are (a). The lemma applies,
since the size is at least $2$; so every $f\in U(\mathcal{L}^{(i)})$ has $f_\lambda\in K_\lambda$ for all $\lambda$, and (b) gives $f=0$. At $i=0$
this says $C_{n^2-k}\cap B_n^{(n^2-k)}=0$, so $d(n)\le n^2-k-1$ by Proposition~\ref{prop:criterion}.
\end{proof}

For $k=0$ the only level is $\mathcal{L}^{(0)}=\{(n^n)\}$, a rectangle with $K=0$ (Remark~\ref{rem:rectangles}): this is Theorem~\ref{thm:A}. For
$k=1$ it is $\{\lambda(1)\}$, where $\lambda(1)=(n^{n-1},n-1)$ is the shape $\nu$ of Section~\ref{sec:B}, and $\mathrm{KF}$ is
$U_{\lambda(1)}=0$: Theorem~\ref{thm:B}. For $k=2$ the levels are $\{\lambda,\lambda'\}$ and $\{B(n,2)\}$
of Theorem~\ref{thm:Rthree}; $\mathrm{KF}$ holds at the first level because $K_\lambda=0$, and at the second it is $U_{B(n,2)}=0$: this is
Theorem~\ref{thm:E} again.

\begin{remark}[the side condition]\label{rem:side}
The levels inside the $n\times n$ square are the levels for large $n$ intersected with the square, with the same parent counts, because
every parent of a shape inside the square lies inside it. The side condition cannot be dropped: for $(n,k)=(2,2)$ the levels are
$\mathcal{L}^{(0)}=\{(2),(1,1)\}$ and $\mathcal{L}^{(1)}=\{(1)\}$, and (a), (b) hold ($K_{(2)}=K_{(1,1)}=0$, and $K_{(1)}=0$), but $d(2)=3$. A level of size $1$ has
$U=C_1\cap I_{(1)}=F\ne0$, so $(H_1)$ fails one level up, and the method cannot work there anyway. By enumeration of the levels, for
$2\le n\le7$ the side condition fails exactly when $k\ge n(n-1)$; this is far outside the range $k\le n(n-1)/2-1$ in which $d(n)\le
n^2-k-1$ is possible at all, by Kuzmin's bound. For $k\le12$ the same enumeration (for large $n$) gives $|\nu|\le35$ for every $\nu$ in every level, so
every shape has size at least $n^2-35\ge14$ for $n\ge7$; so for $k\le12$ the side condition holds for all $n\ge7$ as well,
and hence, for $k\le12$, exactly when $k<n(n-1)$. In particular it holds for $k\le5$ and $n\ge3$: for $n\ge4$ because then
$|\nu|\le10<n^2-1$, and for $n=3$ by the enumeration.
\end{remark}

\begin{remark}[how many hypotheses]\label{rem:table}
The following table, for large $n$, is computed by enumerating the levels. ``Levels'' is the number of nonempty levels $\mathcal{L}^{(i)}$
with $i\ge1$; ``parents'' is the largest $p_{\max}(\mathcal{L}^{(i)})$; ``hypotheses'' lists the $(H_j)$, $j\ge2$, needed in (a) at some level;
the last column counts the shapes with at least four parents, over all levels.
\[
\begin{array}{c|cccccccccccc}
k&1&2&3&4&5&6&7&8&9&10&11&12\\\hline
\text{levels}&0&1&2&4&5&8&9&12&14&17&18&23\\
\text{parents}&1&2&2&3&3&4&4&4&5&5&5&6\\
\text{hypotheses}&-&-&-&H_2&H_2&H_2,H_3&H_2,H_3&H_2,H_3&H_2\text{--}H_4&H_2\text{--}H_4&H_2\text{--}H_4&H_2\text{--}H_5\\
\ge4\text{ parents}&0&0&0&0&0&9&16&81&216&642&867&3670
\end{array}
\]
The first shape with four parents is $\lambda(\nu)$ for $\nu=(4,3,2,1)$, at $k=6$; its parents are the $\lambda(\nu-y)$ for the four
corners $y$ of the staircase. For fixed $k$ the reduction is to finitely many patterns $\nu$, each giving one statement for every $n$,
and the number of patterns grows fast with $k$. A saving that grows with $n$ ($k=k(n)\to\infty$) therefore needs statements that are
proved uniformly in the shape, not one shape at a time.
\end{remark}

For a conjugate pair the kernel statement is about one block:

\begin{lemma}[pair criterion]\label{lem:paircrit}
Let $\lambda\vdash N$, $N\ge2$, with $\lambda\ne\lambda'$. Then $\mathrm{KF}(\{\lambda,\lambda'\})$ holds if and only if no nonzero $h\in K_\lambda$
vanishes on every permutation of sign $(-1)^{N-1}$ without fixed points that is not an $N$-cycle.
\end{lemma}

\begin{proof}
Let $f\in U(\{\lambda,\lambda'\})$ with $f_\lambda\in K_\lambda$. By Proposition~\ref{prop:components}, $f_{\lambda'}=(-1)^{N-1}\varepsilon(f_\lambda)$
and $f(\sigma)=f_\lambda(\sigma)(1+(-1)^{N-1}\sgn(\sigma))$; so $h:=f_\lambda$ vanishes on the permutations of sign $(-1)^{N-1}$ that are
not $N$-cycles, and $h=0$ only if $f=0$. Conversely, for such an $h$, $f:=h+(-1)^{N-1}\varepsilon(h)$ takes the value
$h(\sigma)(1+(-1)^{N-1}\sgn(\sigma))$, which vanishes off the $N$-cycles; so $f\in U(\{\lambda,\lambda'\})$, its components $h$ and
$(-1)^{N-1}\varepsilon(h)$ lie in $K_\lambda$ and $K_{\lambda'}$, and $f\ne0$ if $h\ne0$.
\end{proof}

$K_\lambda=0$ is sufficient for $\mathrm{KF}(\{\lambda,\lambda'\})$; the criterion asks less.

\begin{proof}[Proof of Theorem~\ref{thm:F}]
Let $n\ge3$ and $k\le5$. By the table in Remark~\ref{rem:table} (the parent counts inside the square are those for large $n$, by
Remark~\ref{rem:side}), every shape in the levels has at most three parents, so (a) of
Corollary~\ref{cor:program} asks only for $(H_2)$, the level-two condition $\mathcal{D}^{(2)}(N-1)\cap\bigoplus I_\mu=0$ over the shapes
$\mu$ with three parents, and only for $k=4,5$; and the side condition holds (Remark~\ref{rem:side}). So
Corollary~\ref{cor:program} gives the finite list.

Now let $k=3$ and $n\ge4$. The levels are $\mathcal{N}^{(0)}=\{(3),(2,1),(1,1,1)\}$, $\mathcal{N}^{(1)}=\{(3,1),(2,1,1)\}$ and
$\mathcal{N}^{(2)}=\{(3,1,1)\}$, every child having two parents, and $\mathcal{N}^{(3)}=\emptyset$; there is no $(H_j)$ with $j\ge2$. At
level $0$, $\lambda(3)=(n^{n-1},n-3)$ has two corners ($n\ge4$), with contents $1$ and $-3$, and $c(\lambda(3))=c((3))=3$, so
$4c=12\ne-2N=N(a+b)$; hence $K_{\lambda(3)}=0$ (Corollary~\ref{cor:nonsc}) and $K_{\lambda(1,1,1)}=\varepsilon(K_{\lambda(3)})=0$. So an
$f\in U(\mathcal{L}^{(0)})$ with all components in the $K_\lambda$ equals $f_{\lambda(2,1)}\in U_{\lambda(2,1)}$, and $\mathrm{KF}(\mathcal{L}^{(0)})$ follows
from (i) below. Level $1$ is the conjugate pair $\lambda(3,1)$, $\lambda(2,1,1)$, handled by Lemma~\ref{lem:paircrit}, and level $2$ is one
shape. So $d(n)\le n^2-4$ follows from:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $U_{\lambda(2,1)}=0$, where $\lambda(2,1)=B(n,2)\vdash n^2-3$ (the hypothesis of Theorem~\ref{thm:E});
\item for $N=n^2-4$, no nonzero $h\in K_{\lambda(3,1)}$ vanishes on every permutation of sign $(-1)^{N-1}$ without fixed points that is
not an $N$-cycle;
\item $U_{\lambda(3,1,1)}=0$, at size $n^2-5$.
\end{enumerate}
Each is about one block or one conjugate pair. They hold for $n=4$: they are implied by $C_{13}\cap B_4^{(13)}=0$, $C_{12}\cap B_4^{(12)}=0$ and
$C_{11}\cap B_4^{(11)}=0$, which follow from $d(4)=10$ \cite{VL93} and Proposition~\ref{prop:criterion}. For $n=5$, (i) holds by $d(5)\le21$
(Subsection~\ref{subsec:bounds}) and Proposition~\ref{prop:criterion}; (ii) and (iii), at the sizes $21$ and $20$, would follow from
$d(5)\le20$ and $d(5)\le19$ and are open. All three are open for $n\ge6$. The shapes $\lambda(2,1)$,
$\lambda(3,1)$ and $\lambda(3,1,1)$ have three corners, so none of Theorem~\ref{thm:D}, Corollary~\ref{cor:nonsc} or
Remark~\ref{rem:rectangles} applies to them.
\end{proof}

\begin{remark}[$k=4$]\label{rem:kfour}
For $k=4$ and $n\ge4$ the levels $\mathcal{N}^{(0)},\dots,\mathcal{N}^{(4)}$ are (the shapes are the $\lambda(\nu)$; a superscript $[3]$ marks three
parents, all other shapes in $\mathcal{N}^{(i)}$, $i\ge1$, have two)
\[
\begin{gathered}
\{(4),(3,1),(2,2),(2,1,1),(1^4)\},\qquad \{(4,1),(3,2),(3,1,1),(2,2,1),(2,1^3)\},\\
\{(4,2),(4,1,1),(3,2,1)^{[3]},(3,1^3),(2,2,1,1)\},\quad \{(4,2,1)^{[3]},(4,1^3),(3,2,1,1)^{[3]}\},\quad \{(4,2,1,1)^{[3]}\}.
\end{gathered}
\]
Three steps need $(H_2)$: $\mathcal{D}^{(2)}\cap I_{\lambda(3,2,1)}=0$,
$\mathcal{D}^{(2)}\cap(I_{\lambda(4,2,1)}\oplus I_{\lambda(3,2,1,1)})=0$ and $\mathcal{D}^{(2)}\cap I_{\lambda(4,2,1,1)}=0$, at the sizes
$n^2-6$, $n^2-7$, $n^2-8$. At level $0$ the kernel statement is joint: $\lambda(2,2)$ is self-conjugate with two corners, so
$K_{\lambda(2,2)}=\operatorname{span}(f_\Gamma)\ne0$ (proof of Theorem~\ref{thm:D}), and the pair $\lambda(3,1)$, $\lambda(2,1,1)$ may have
$K\ne0$; the two can meet on the class $h(\lambda(2,2))$. This happens only for odd $n$. For even $n$, $N=n^2-4$ is even, and
Proposition~\ref{prop:components}(ii) gives $\Gamma M\Gamma^{-1}=-M$ on every self-conjugate block of an element of $C_N$, while $M=\Gamma$
for $f_\Gamma$; so $f_{\lambda(2,2)}=0$, and the statement at level $0$ is the pair statement of Lemma~\ref{lem:paircrit} for
$\lambda(3,1)$, $\lambda(2,1,1)$.
\end{remark}

\begin{remark}[$n=3$]\label{rem:nthree}
For $n=3$ and $k=3$ ($N=6$) the method proves a structural fact. The levels are $\{(3,3),(3,2,1),(2,2,2)\}$, $\{(3,2),(2,2,1)\}$ and
$\{(2,2)\}$. Here $U_{(2,2)}=0$ (a rectangle), and $K_{(3,2)}=0$ by Corollary~\ref{cor:nonsc} (corner contents $2$ and $0$, $c=2$, and
$8\ne10$), so $U(\{(3,2),(2,2,1)\})=0$ by Lemma~\ref{lem:Rstar}. At level $0$, Lemma~\ref{lem:Rstar} and $K_{(3,3)}=K_{(2,2,2)}=0$ give
$C_6\cap B_3^{(6)}=U_{(3,2,1)}$: at $N=6$ everything lives on the staircase block, which has dimension $15$. So statement (i) of the
proof of Theorem~\ref{thm:F} fails for $n=3$ (there $\lambda(2,1)=(3,2,1)$), as it must, since $d(3)=6>5$.
\end{remark}

\section{A Casimir criterion for the kernels $K_\lambda$}\label{sec:casimir}

The kernel statements of Section~\ref{sec:decoupling} concern the spaces $K_\lambda$ of the shapes $\lambda=\lambda(\nu)$ near the corner
of the box. In this section we put $\lambda(\nu)$ back into the box, using the $|\nu|$ cells that are left over. Inside the single
irreducible module of the box, the $N$ conditions ``$f$ vanishes on $\Stab(j)$'' add up to one Casimir identity. This gives a uniform
bound on the conjugation types that can occur in $K_{\lambda(\nu)}$ (Theorem~\ref{thm:casimir}) and an exact description of the joint
kernel of all box shapes of one size (Theorem~\ref{thm:jointkernel}). Nothing in this section needs the rectangle to be a square. No new
bound on $d(n)$ is claimed here.

\subsection{Setting}\label{subsec:casimirsetting}
Let $R$ be a rectangle, $k\ge0$ and $N=|R|-k\ge1$ (in this section $k$ is $|\nu|$, not the $k$ of a fixed program in
Section~\ref{sec:decoupling}). Split $[|R|]=I\sqcup O$ with $I=[N]$ (a set, not the ideal of (F4)) and $O=\{N+1,\dots,|R|\}$, so $|O|=k$. For a
partition $\alpha\subseteq R$, $\overline{\alpha}$ is the complement of $\alpha$ in $R$, rotated by $180$ degrees; it is a partition. For
$\nu\vdash k$ inside $R$ put $\lambda(\nu):=\overline{\nu}$, the rectangle with $\nu$ removed at its corner, as in
Subsection~\ref{subsec:program}. For a partition $\kappa$ with $\kappa_1\le k$, $\kappa^{+k}$ is $\kappa$ with one cell added at the
bottom of each of the columns $1,\dots,k$; it has exactly $k$ columns.

In this section $F=\mathbb{R}$; the spaces $K_\lambda$ and $JK_N$ (below) are defined over $\mathbb{Q}$, so their dimensions and their
decompositions do not depend on the field of characteristic $0$. Each $\rho_\lambda$ is Young's orthogonal form \cite[Ch.~3]{CST10}, so
$\rho_\lambda(\sigma^{-1})=\rho_\lambda(\sigma)^T$. On $\End(S^\lambda)$ we use $\langle A,B\rangle:=\tr(A^TB)$ (not the coefficient form of
(F3)) and the conjugation action
$\operatorname{Ad}(s)A:=\rho_\lambda(s)A\rho_\lambda(s)^T$, extended linearly to $F[S_N]$. For $M\in\End(S^\lambda)$ let $f_M\in F[S_N]$ be
the element with $f_M(\sigma)=\langle M,\rho_\lambda(\sigma)\rangle$. By (F2), $f_M=(N!/f^\lambda)\,f$ for the $f\in I_\lambda$ with
$\rho_\lambda(f)=M$; so $M\mapsto f_M$ is a linear bijection $\End(S^\lambda)\to I_\lambda$, and $f_{\operatorname{Ad}(s)M}(\sigma)=f_M(s^{-1}\sigma s)$.
$K_\lambda$ is stable under conjugation by $S_N$ (vanishing on the permutations with a fixed point is a conjugation-invariant
condition), so it is the direct sum of its $\kappa$-isotypic parts; $\kappa$ is a \emph{conjugation type} of $K_\lambda$ if its $\kappa$-part
is nonzero. For $j\in[N]$
let $\Delta_j$ be the orthogonal projection of $\End(S^\lambda)$ onto $\rho_\lambda(F[\Stab(j)])$; then $f_M$ vanishes on $\Stab(j)$ iff
$\Delta_jM=0$.

$g(\alpha,\beta,\gamma)$ is the Kronecker coefficient. Let $\operatorname{Mult}(\tau):=\operatorname{Hom}_{S_{|R|}}(S^\tau,\End(S^R))$ for the
action $\operatorname{Ad}$. Under $\operatorname{Ad}$, $\End(S^R)\cong S^R\otimes S^R$, so the $\tau$-isotypic part $\End(S^R)^\tau$ is
$S^\tau\otimes\operatorname{Mult}(\tau)$ (an element $x$ of $\operatorname{Mult}(\tau)$ applied to $v\in S^\tau$), with
$\dim\operatorname{Mult}(\tau)=g(R,R,\tau)$. $\mathcal{T}=\sum_t t$
(over all transpositions of $S_{|R|}$) and $\mathcal{T}_I$ (over those of $S_I$); $\operatorname{Ad}(\mathcal{T})$ acts on
$\End(S^R)^\tau$ by the scalar $c(\tau)$. Let $\Omega(O)$ be the commutant of $\rho_R(S_O)$ in $\End(S^R)$, and for $j\in I$ let
$\Omega_j$ be the commutant of $\rho_R(S_{O\cup\{j\}})$.

\subsection{Four lemmas}

\begin{lemma}[rectangles]\label{lem:rect}
For $a+b=|R|$, $\alpha\vdash a$ and $\beta\vdash b$, the Littlewood--Richardson coefficient $c^R_{\alpha,\beta}$ is $1$ if
$\alpha\subseteq R$ and $\beta=\overline{\alpha}$, and $0$ otherwise. Hence:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\Res_{S_I\times S_O}S^R=\bigoplus_{\nu\vdash k,\ \nu\subseteq R}S^{\lambda(\nu)}\boxtimes S^\nu$, with pairwise different $\nu$ and pairwise
different $\lambda(\nu)$; the same holds for $S_{I\setminus\{j\}}\times S_{O\cup\{j\}}$, with the blocks $S^{\overline{\mu}}\boxtimes S^\mu$,
$\mu\vdash k+1$;
\item $\Omega(O)=\bigoplus_\nu\End(S^{\lambda(\nu)})\otimes1_\nu$;
\item $\Omega_j=\rho_R(F[S_{I\setminus\{j\}}])$;
\item in Young's orthogonal basis $\{v_T\}$ of $S^R$, ordered by the pair (the restriction of $T$ to $I$, the restriction to $O$), the
block of $\nu$ is $S^{\lambda(\nu)}\otimes S^\nu$ with the product orthonormal basis: $S_I$ acts by $\rho_{\lambda(\nu)}\otimes1$, and
$S_O$ by $1\otimes\rho'$, with $\rho'$ orthogonally equivalent to $\rho_\nu$.
\end{enumerate}
\end{lemma}

\begin{proof}
Here and in the proof of Proposition~\ref{prop:tworow}, $s_\alpha$, $s_{R/\alpha}$ and $h_a$ are the Schur, skew Schur and complete
symmetric functions (not the standard polynomials of Subsection~\ref{subsec:hooks}), and $\langle\,,\rangle$ on symmetric functions is the
Hall inner product \cite[I]{Ma95}. $R/\alpha$ rotated by $180$ degrees is the straight shape $\overline{\alpha}$, and skew Schur functions do not change under this rotation,
so $s_{R/\alpha}=s_{\overline{\alpha}}$ and $c^R_{\alpha,\beta}=\langle s_{R/\alpha},s_\beta\rangle=[\beta=\overline{\alpha}]$. The map
$\alpha\mapsto\overline{\alpha}$ is injective; this gives (i). (ii): $\Res_{S_O}S^R$ is the sum of the pairwise different $S^\nu$, each with
multiplicity space $S^{\lambda(\nu)}$; by Schur's lemma the commutant is $\bigoplus\End(S^{\lambda(\nu)})\otimes1_\nu$. (iii): in the same way
the commutant of $S_{O\cup\{j\}}$ is $\bigoplus_\mu\End(S^{\overline{\mu}})\otimes1_\mu$. The $\overline{\mu}$ are pairwise different
irreducibles of $S_{I\setminus\{j\}}$, so by (F6) and (F2) $\rho_R(F[S_{I\setminus\{j\}}])$ is this sum too. (iv): in Young's orthogonal
form, $s_i=(i,i+1)$ acts on $v_T$ through the contents of the cells of $i$ and $i+1$ only, and changes $T$ only in these two entries. For
$i<N$ both lie in $T|_I$, for $i>N$ both lie in $T|_O$. So $s_i$ ($i<N$) acts by the orthogonal form of the shape $\lambda(\nu)$ of
$T|_I$, and $s_i$ ($i>N$) by the orthogonal form of the skew shape $R/\lambda(\nu)$. A rotation of $R/\lambda(\nu)$ by $180$ degrees with
reversed entries keeps every axial distance, so the latter is the orthogonal form of $\nu$, relabelled by conjugation with the longest
element of $S_O$.
\end{proof}

\begin{lemma}\label{lem:Ej}
For $j\in I$ let $\Pi_j:=\frac1{(k+1)!}\sum_{\pi\in S_{O\cup\{j\}}}\operatorname{Ad}(\pi)$, and for $Z\in\End(S^R)$ let
$\phi_Z(\sigma):=\langle Z,\rho_R(\sigma)\rangle$ for $\sigma\in S_I$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\Pi_j$ is the orthogonal projection of $\End(S^R)$ onto $\Omega_j$, and for every $Z$: $\Pi_jZ=0$ iff $\phi_Z$ vanishes on
$S_{I\setminus\{j\}}=\Stab_{S_I}(j)$.
\item For $Z=\sum_\nu M_\nu\otimes1_\nu\in\Omega(O)$ with $M_\nu\in\End(S^{\lambda(\nu)})$: $\phi_Z=\sum_\nu f^\nu f_{M_\nu}$, with
$f_{M_\nu}\in I_{\lambda(\nu)}$. The map $Z\mapsto\phi_Z$ is a linear bijection $\Omega(O)\to\bigoplus_\nu I_{\lambda(\nu)}$, and
$\phi_{\operatorname{Ad}(s)Z}(\sigma)=\phi_Z(s^{-1}\sigma s)$ for $s\in S_I$.
\item In particular, for one block $Z=M\otimes1_\nu$: $\Pi_jZ=0$ iff $\Delta_jM=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\operatorname{Ad}$ is orthogonal for $\langle\,,\rangle$, as $\rho_R$ is orthogonal, so averaging over $S_{O\cup\{j\}}$ is the
orthogonal projection onto the $\operatorname{Ad}(S_{O\cup\{j\}})$-fixed space, which is $\Omega_j$. By Lemma~\ref{lem:rect}(iii),
$\Omega_j$ is spanned by the $\rho_R(\sigma)$, $\sigma\in S_{I\setminus\{j\}}$, so $\Pi_jZ=0$ iff $Z\perp\rho_R(\sigma)$ for all these
$\sigma$. (b) By Lemma~\ref{lem:rect}(iv), $\rho_R(\sigma)$ ($\sigma\in S_I$) acts on the block of $\nu$ as $\rho_{\lambda(\nu)}(\sigma)\otimes1$,
so $\langle M_\nu\otimes1_\nu,\rho_R(\sigma)\rangle=f^\nu\langle M_\nu,\rho_{\lambda(\nu)}(\sigma)\rangle$, and different blocks are orthogonal.
The $\lambda(\nu)$ are pairwise different, $f^\nu\ne0$, and $M\mapsto f_M$ is a bijection onto $I_\lambda$; so $Z\mapsto\phi_Z$ is a bijection.
Equivariance: $\langle\rho(s)Z\rho(s)^T,\rho(\sigma)\rangle=\langle Z,\rho(s^{-1}\sigma s)\rangle$. (c) $\phi_Z=f^\nu f_M$, and by (a),
$\Pi_jZ=0$ iff $f_M=0$ on $\Stab(j)$ iff $\Delta_jM=0$.
\end{proof}

\begin{lemma}[Casimir identity]\label{lem:casimiridentity}
For every $Z\in\Omega(O)$,
\[
(k+1)\sum_{j\in I}\Pi_jZ=\Bigl(N-\binom k2\Bigr)Z+\operatorname{Ad}(\mathcal{T})Z-\operatorname{Ad}(\mathcal{T}_I)Z .
\]
\end{lemma}

\begin{proof}
$S_{O\cup\{j\}}=\bigsqcup_{x\in O\cup\{j\}}t_{xj}S_O$, where $t_{xj}$ is the transposition $(x\,j)$ and $t_{jj}:=\mathrm{id}$ (the left cosets
of $S_O$ are told apart by the image of $j$). Since $\operatorname{Ad}(s)Z=Z$ for $s\in S_O$, $(k+1)\Pi_jZ=Z+\sum_{i\in O}\operatorname{Ad}(t_{ij})Z$.
Sum over $j\in I$. The transpositions $t_{ij}$ with $i\in O$, $j\in I$ are all transpositions of $S_{|R|}$ except those of $S_I$ and the
$\binom k2$ of $S_O$, and each of the latter fixes $Z$.
\end{proof}

\begin{lemma}[a minimal horizontal strip]\label{lem:strip}
Let $\kappa\vdash N$ and $\tau\supseteq\kappa$ with $\tau/\kappa$ a horizontal strip of $k$ cells, and let $s(\tau/\kappa)$ be the sum of the
contents of the cells of $\tau/\kappa$. Then $s(\tau/\kappa)\ge\binom k2-N$, with equality iff $\kappa_1\le k$ and $\tau=\kappa^{+k}$.
\end{lemma}

\begin{proof}
The cells lie in different columns $b_1<\dots<b_k$; the cell in column $b$ sits in row $\kappa'_b+1$ and has content $b-1-\kappa'_b$ (also
for an empty column, where $\kappa'_b=0$). So $s=\sum_r(b_r-1)-\sum_r\kappa'_{b_r}$. The first sum is at least $0+1+\dots+(k-1)$, with
equality iff $\{b_r\}=\{1,\dots,k\}$; and $\sum_r\kappa'_{b_r}\le\sum_b\kappa'_b=N$, with equality iff $\kappa$ has no cell outside the
columns $b_r$.
\end{proof}

\subsection{One block}\label{subsec:casimirblock}

\begin{theorem}[Casimir criterion]\label{thm:casimir}
Let $\nu\vdash k$ lie inside $R$, $\lambda=\lambda(\nu)$, and let $M\in\End(S^\lambda)$ lie in the $\kappa$-isotypic part for the conjugation
action of $S_N$. Then $f_M\in K_\lambda$ if and only if $M\otimes1_\nu$ lies in $\End(S^R)^{\kappa^{+k}}$. If $\kappa_1>k$, then $f_M\in
K_\lambda$ only for $M=0$.
\end{theorem}

\begin{proof}
$Z:=M\otimes1_\nu\in\Omega(O)$, and $\operatorname{Ad}(\mathcal{T}_I)Z=c(\kappa)Z$, as $\mathcal{T}_I$ is central in $F[S_I]$ and $Z$ has
$S_I$-type $\kappa$. Write $Z=\sum_\tau Z_\tau$ with $Z_\tau\in\End(S^R)^\tau$; these parts are mutually orthogonal. The isotypic projections
are $\operatorname{Ad}$ of central idempotents of $F[S_{|R|}]$, so they commute with $\operatorname{Ad}(S_I\times S_O)$: each $Z_\tau$ lies in
$\Omega(O)$ and has $S_I$-type $\kappa$. If $Z_\tau\ne0$, then $\Res_{S_I\times S_O}S^\tau$ contains $S^\kappa\boxtimes(\text{trivial})$, so
$\tau/\kappa$ is a horizontal strip of $k$ cells (Pieri's rule), and $c(\tau)-c(\kappa)=s(\tau/\kappa)$. Since each $\Pi_j$ is an orthogonal
projection, Lemma~\ref{lem:casimiridentity} gives
\[
\sum_{j\in I}\|\Pi_jZ\|^2=\sum_{j\in I}\langle Z,\Pi_jZ\rangle=\frac1{k+1}\sum_\tau\Bigl(s(\tau/\kappa)-\Bigl(\binom k2-N\Bigr)\Bigr)\|Z_\tau\|^2 .
\]
By Lemma~\ref{lem:strip} every coefficient is $\ge0$, with equality iff $\tau=\kappa^{+k}$; if $\kappa_1>k$, then $\kappa^{+k}$ does not exist and
every coefficient is $>0$. By Lemma~\ref{lem:Ej}(c), $f_M\in K_\lambda$ iff every $\Pi_jZ=0$, iff the left side is $0$, iff $Z_\tau=0$ for every
$\tau\ne\kappa^{+k}$ (for $\kappa_1>k$: iff $Z=0$).
\end{proof}

\begin{corollary}\label{cor:casimir}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Every conjugation type $\kappa$ of $K_{\lambda(\nu)}$ has $\kappa_1\le|\nu|$, and its multiplicity is at most $g(R,R,\kappa^{+k})$.
\item Let $\Psi\colon S^\kappa\otimes\operatorname{Mult}(\kappa^{+k})\to\Omega(O)$ be the $S_I$-map that sends $v\otimes x$ to $x$ applied to
$v$, where $S^\kappa$ is the $\kappa\boxtimes(\text{trivial})$ component of $\Res_{S_I\times S_O}S^{\kappa^{+k}}$ (it occurs once, since
$c^{\kappa^{+k}}_{\kappa,(k)}=1$), and let $\pi_{\nu'}\colon\Omega(O)\to\End(S^{\lambda(\nu')})$ be the block projections. Put
$X_\nu:=\{x\in\operatorname{Mult}(\kappa^{+k}):\pi_{\nu'}(\Psi(v\otimes x))=0$ for all $v\in S^\kappa$ and all $\nu'\ne\nu\}$. Then the
multiplicity space $\operatorname{Hom}_{S_N}(S^\kappa,K_{\lambda(\nu)})$ is isomorphic to $X_\nu$.
\end{enumerate}
\end{corollary}

\begin{proof}
$\Psi$ is injective, with image the $S_O$-fixed, $S_I$-type-$\kappa$ part of $\End(S^R)^{\kappa^{+k}}\cong S^{\kappa^{+k}}\otimes
\operatorname{Mult}(\kappa^{+k})$ (by Pieri's rule, multiplicity $1$). By Theorem~\ref{thm:casimir}, $f_M\mapsto M\otimes1_\nu$ maps the
$\kappa$-part of $K_{\lambda(\nu)}$ injectively and $S_I$-equivariantly onto the part of $\Psi(S^\kappa\otimes\operatorname{Mult}(\kappa^{+k}))$
that lies in the single block $\nu$. Its preimage is an $S_I$-submodule of $S^\kappa\otimes\operatorname{Mult}(\kappa^{+k})$ ($S_I$ acting on the
first factor only), hence of the form $S^\kappa\otimes X$, and $X=X_\nu$. This gives (b), and (a) since $\dim X_\nu\le g(R,R,\kappa^{+k})$.
\end{proof}

For example (by direct computation), for $n=3$ and $\nu=(2,1)$, $K_{\lambda(\nu)}=K_{(3,2,1)}$ has the conjugation types $(3,3)$ and
$(3,1,1,1)$, each once and each with $3=|\nu|$ columns.

\subsection{The joint kernel}\label{subsec:jointkernel}

\begin{theorem}[joint kernel]\label{thm:jointkernel}
Let $\mathcal{F}_N\subseteq F[S_N]$ be the span of the permutations of $[N]$ without fixed points, and
$JK_N:=\bigl(\bigoplus_{\lambda\vdash N,\ \lambda\subseteq R}I_\lambda\bigr)\cap\mathcal{F}_N$. Under the conjugation action of $S_N$,
\[
JK_N\cong\bigoplus_{\kappa\vdash N,\ \kappa_1\le k}S^\kappa\otimes F^{\,g(R,R,\kappa^{+k})} .
\]
\end{theorem}

\begin{proof}
(1) The shapes of size $N$ inside $R$ are exactly the $\lambda(\nu)$, $\nu\vdash k$, $\nu\subseteq R$. By Lemma~\ref{lem:Ej}(b),
$Z\mapsto\phi_Z$ is an $S_I$-equivariant linear bijection $\Omega(O)\to\bigoplus_\nu I_{\lambda(\nu)}$, and by Lemma~\ref{lem:Ej}(a),
$\phi_Z\in JK_N$ iff $\phi_Z$ vanishes on $\Stab_{S_I}(j)$ for every $j\in I$, iff $\Pi_jZ=0$ for every $j\in I$. (2) The space
$\{Z\in\Omega(O):\Pi_jZ=0\text{ for all }j\in I\}$ is $\operatorname{Ad}(S_I)$-stable: for $s\in S_I$, $\operatorname{Ad}(s)\Pi_j
\operatorname{Ad}(s)^{-1}=\Pi_{s(j)}$, because $s$ fixes $O$ pointwise and $sS_{O\cup\{j\}}s^{-1}=S_{O\cup\{s(j)\}}$. So it is the direct sum
of its $\kappa$-parts. (3) For $Z\in\Omega(O)$ of $S_I$-type $\kappa$ (not necessarily in one block), the proof of
Theorem~\ref{thm:casimir} applies word for word, since it uses only $Z\in\Omega(O)$ and $\operatorname{Ad}(\mathcal{T}_I)Z=c(\kappa)Z$: so
$\Pi_jZ=0$ for all $j$ iff $Z\in\End(S^R)^{\kappa^{+k}}$, and $Z=0$ if $\kappa_1>k$. (4) Hence the $\kappa$-part of $JK_N$ is isomorphic to the
$S_O$-fixed, $S_I$-type-$\kappa$ part of $\End(S^R)^{\kappa^{+k}}$, which is $S^\kappa\otimes\operatorname{Mult}(\kappa^{+k})$, as in
Corollary~\ref{cor:casimir}.
\end{proof}

For the square $R=(n^n)$ and $N\ge2$, $U(S)\subseteq JK_N$ for the set $S$ of the box shapes of size $N$, since $N$-cycles have no fixed
points; so $C_N\cap B_n^{(N)}\subseteq JK_N$. For $k=0$ no $\kappa$ has $\kappa_1\le0$, so $JK_{n^2}=0$, which gives Theorem~\ref{thm:A}
again. For $k=1$ the only $\kappa\vdash n^2-1$ with $\kappa_1\le1$ is $(1^{n^2-1})$, with $\kappa^{+1}=(1^{n^2})$ and
$g(R,R,(1^{n^2}))=1$ (as $R=R'$). So $JK_{n^2-1}$ is one copy of the sign representation. Over $\mathbb{C}$ it is
$\operatorname{span}(f_\Gamma)$ for the shape $\lambda(1)=(n^{n-1},n-1)$ (the shape $\nu$ of Section~\ref{sec:B}): by ($\Gamma$) and the proof
of Theorem~\ref{thm:D}, $K_{\lambda(1)}=\operatorname{span}(f_\Gamma)$ with $f_\Gamma\ne0$; $f_\Gamma$ has conjugation type sign and is supported
on $h(\lambda(1))=(2n-1,2n-3,\dots,3)$, which has no fixed point. For $n\ge3$, $h(\lambda(1))$ has $n-1\ge2$ parts, so
$C_{n^2-1}\cap B_n^{(n^2-1)}=0$: Theorem~\ref{thm:B} again.

\begin{proposition}[two-row Kronecker coefficients of a rectangle]\label{prop:tworow}
For every rectangle $R$ and $1\le u\le|R|/2$,
\[
g\bigl(R,R,(|R|-u,u)\bigr)=\#_u(R)-\#_{u-1}(R),
\]
where $\#_i(R)$ is the number of partitions of $i$ inside $R$.
\end{proposition}

This is a lemma of Pak and Panova \cite[Lemma~3]{PP13}, stated there for every rectangle (see also \cite{PPV16}); we include the short
proof from Lemma~\ref{lem:rect}.

\begin{proof}
By Jacobi--Trudi, $s_{(a,b)}=h_ah_b-h_{a+1}h_{b-1}$ for $a\ge b\ge1$. Let $*$ be the Kronecker product of symmetric functions. Then
$\langle s_R*s_R,h_ah_b\rangle=\dim(S^R\otimes S^R)^{S_a\times S_b}=\sum_{\alpha\vdash a,\beta\vdash b}(c^R_{\alpha,\beta})^2$, which by
Lemma~\ref{lem:rect} is the number of $\alpha\vdash a$ inside $R$, that is $\#_a(R)=\#_b(R)$ (via $\alpha\mapsto\overline{\alpha}$). So
$g(R,R,(a,b))=\#_b(R)-\#_{b-1}(R)$.
\end{proof}

For the square and $k=2$, Theorem~\ref{thm:jointkernel} and Proposition~\ref{prop:tworow} give the joint kernel explicitly. The types are
$\kappa=(2^i,1^{N-2i})$, $0\le i\le N/2$, $N=n^2-2$, and $\kappa^{+2}=(2^{i+1},1^{N-2i})$ has conjugate $(n^2-i-1,i+1)$. Since
$g(R,R,\tau')=g(R,R',\tau)=g(R,R,\tau)$ for $R=R'$,
\[
JK_{n^2-2}\cong\bigoplus_{0\le i\le N/2}S^{(2^i,1^{N-2i})}\otimes F^{m_i},\qquad m_i=\#_{i+1}(n^n)-\#_i(n^n).
\]
For $n=3$, $(m_0,\dots,m_3)=(0,1,1,0)$; for $n=4$, $(m_0,\dots,m_7)=(0,1,1,2,0,2,0,1)$.

\begin{remark}[scope]\label{rem:casimirscope}
For $\lambda(3,1,1)$ (here $|\nu|=5$; this is statement (iii) of the proof of Theorem~\ref{thm:F}, where $k=3$), Theorem~\ref{thm:casimir}
says that every conjugation
type of $K_{\lambda(3,1,1)}$ has at most $5$ columns. This does not decide (iii). At $n=4$ the joint kernel $JK_{11}$ is large (by direct
computation, the type $(4,3,2,1,1)$ occurs $28$ times), while $K_{(4,3,3,1)}=0$, also by direct computation; so the single-block condition of
Corollary~\ref{cor:casimir}(b) carries the real content. Lemma~\ref{lem:rect} needs the outer shape to be a rectangle: only then is the
restriction of $S^R$ to $S_I\times S_O$ multiplicity-free with one block for each $\nu$. The smallest rectangle containing $\lambda(3,1,1)$ is
the square, so $5$ columns is the best bound this method gives for $\lambda(3,1,1)$.
\end{remark}

\section{A bridge to PI degrees}\label{sec:PI}

The blocks $I_\mu$ correspond, through the hook theorem of Berele--Regev and Sergeev, to Kemer's superalgebras $M_{k,l}(\Lambda)$. In this
section we show that an element of $C_N$ lies in one block $I_\lambda$ exactly when its polynomial is an identity of each
$M_{r-1,c-1}(\Lambda)$, one for each corner $(r,c)$ of $\lambda$ (Lemma~\ref{lem:kemer}), and we translate our results into statements about
PI degrees. Conversely, a lower bound
for the PI degree of one algebra $M_{a,b}(\Lambda)$ gives an upper bound for $d(n)$ (Theorems~\ref{thm:transfer} and~\ref{thm:transfertwo}).
Samoilov \cite{Sa10} proved an upper bound for these PI degrees and conjectured that it is sharp; Corollaries~\ref{cor:samoilov}
and~\ref{cor:samoilovquad} record what the lower half of Samoilov's conjecture gives, and Subsection~\ref{subsec:staircase} shows that every staircase
block meets the $N$-cycles, and Subsection~\ref{subsec:ceiling} that, therefore, one-shape arguments stop at $k=S(n)-1$.

\subsection{Kemer's algebras and the dictionary}\label{subsec:kemer}
$\Lambda$ is the Grassmann algebra of Subsection~\ref{subsec:threecorners}, with even part $\Lambda_0$ and odd part $\Lambda_1$. For
$k,l\ge0$, $M_{k,l}(\Lambda)$ is the algebra of $(k+l)\times(k+l)$ matrices over $\Lambda$ with entries in $\Lambda_0$ in the two diagonal
blocks of sizes $k$ and $l$ and entries in $\Lambda_1$ off them; $M_{1,1}(\Lambda)$ is the algebra of Subsection~\ref{subsec:threecorners},
$M_{k,l}(\Lambda)\cong M_{l,k}(\Lambda)$, and $M_{k,0}(\Lambda)=M_k(\Lambda_0)$ has the same multilinear identities as $M_k(F)$. For an
algebra $\mathcal{A}$, $\operatorname{Id}(\mathcal{A})\subseteq F\langle X\rangle$ is the T-ideal of its identities, and $\operatorname{PIdeg}(\mathcal{A})$ is the least
degree of a nonzero identity; it is attained by a multilinear identity (take a nonzero multihomogeneous component, as in (F1), and
linearize it). Let $\mathcal{H}(k,l):=\{\mu:\mu_{k+1}\le l\}$, the $(k,l)$-hook. A \emph{corner} of $\lambda$ is a cell $(r,c)$ with
$\lambda_r=c>\lambda_{r+1}$, and $\lambda$ is the union of the rectangles $(c^r)$ over its corners. The \emph{fat cross} of $(k,l)$ is
$\Xi_{k,l}:=((l+1)^{k+1})\cup((k+1)^{l+1})$; it is self-conjugate, $\Xi_{k,l}=\Xi_{l,k}$, and $|\Xi_{k,l}|=(l+1)^2-(l-k)^2=(k+1)(2l-k+1)$ for
$k\le l$.

Let $\mathcal{W}=F^{k|l}$, with $k$ even and $l$ odd basis vectors, and let $S_N$ act on $\mathcal{W}^{\otimes N}$ by permuting the factors
with the Koszul sign. The \emph{hook theorem} of Berele--Regev \cite{BR87} and Sergeev \cite{Se85} says that the kernel of
$F[S_N]\to\End(\mathcal{W}^{\otimes N})$ is exactly $\bigoplus_{\mu\notin\mathcal{H}(k,l)}I_\mu$; for $(k,l)=(1,1)$ this is step (5)(a) of the
proof of Theorem~\ref{thm:threecorners}. We use both directions: ``no module outside the hook occurs'' ($\bigoplus_{\mu\notin\mathcal{H}}I_\mu$
lies in the kernel) and ``every hook module occurs'' (the kernel lies in $\bigoplus_{\mu\notin\mathcal{H}}I_\mu$).

\begin{lemma}[supertrace duality]\label{lem:superduality}
Let $N\ge2$, $g\in V_{N-1}$ and $f=\Phi(g)$. Then $f$ acts as $0$ on $\mathcal{W}^{\otimes N}$ if and only if $g\in\operatorname{Id}(M_{k,l}(\Lambda))$.
\end{lemma}

\begin{proof}
``If'' is step (5)(b) of the proof of Theorem~\ref{thm:threecorners}, with $\mathcal{W}=F^{k|l}$ in place of $F^{1|1}$: the supertrace formula
for even $X_1,\dots,X_N\in\End(\mathcal{W})\otimes\Lambda$ \cite{Be88,Ra87} holds for every $(k,l)$, and the rest of the argument does not
use $k=l=1$. ``Only if'': if $f$ acts as $0$, it acts as $0$ on the $\Lambda$-linear extension to $(\mathcal{W}\otimes\Lambda)^{\otimes N}$, so
$\operatorname{str}(g(X_1,\dots,X_{N-1})X_N)=0$ for all $X_i\in M_{k,l}(\Lambda)$. Fix $X_1,\dots,X_{N-1}$ and put $Y:=g(X_1,\dots,X_{N-1})$. For a
position $(i,j)$ take $X_N:=e_{ji}\otimes\xi$, with $\xi=1$ if $(j,i)$ is an even position and $\xi$ a Grassmann generator that does not occur
in $Y$ if it is odd. Then $\operatorname{str}(YX_N)=\pm Y_{ij}\xi$, which is $0$ only if $Y_{ij}=0$. So $Y=0$.

Conventions: $\Phi(g^{\mathrm{rev}})=\Phi(g)^\vee$, where $\vee$ is the map $\sigma\mapsto\sigma^{-1}$ of (F3) and $g^{\mathrm{rev}}$ reverses
every monomial. The kernel of the action is a two-sided ideal, hence a sum of blocks, and $\vee$ fixes each $e_\mu$, so every block is
$\vee$-stable; so the orientation of the supertrace formula does not matter. Another super-sign convention replaces $\sigma$ by
$\varepsilon(\sigma)$, which turns $\mathcal{H}(k,l)$ into $\mathcal{H}(l,k)$; on $C_N$ this does not change the condition, by (F7)
($\varepsilon(f)=(-1)^{N-1}f$, so $f$ acts as $0$ iff $\varepsilon(f)$ does).
\end{proof}

\begin{lemma}[the Kemer dictionary]\label{lem:kemer}
Let $N\ge2$, let $\lambda\vdash N$ have the corners $(r_1,c_1),\dots,(r_s,c_s)$, and let $g\in V_{N-1}$. Then
\[
\Phi(g)\in I_\lambda\iff g\in\operatorname{Id}\bigl(M_{r_i-1,c_i-1}(\Lambda)\bigr)\ \text{for every }i=1,\dots,s .
\]
\end{lemma}

\begin{proof}
By the hook theorem and Lemma~\ref{lem:superduality}, $g\in\operatorname{Id}(M_{r-1,c-1}(\Lambda))$ iff $\Phi(g)\in\bigoplus_{\mu\notin
\mathcal{H}(r-1,c-1)}I_\mu$, and $\mu\notin\mathcal{H}(r-1,c-1)$ iff $\mu_r\ge c$ iff $\mu\supseteq(c^r)$. The block decomposition is direct, so the
intersection over $i$ is $\bigoplus I_\mu$ over the $\mu\vdash N$ that contain every $(c_i^{r_i})$, that is, $\mu\supseteq\lambda$; and the only
such $\mu$ is $\lambda$.
\end{proof}

For one corner this is the super form of the Razmyslov--Procesi duality \cite{Ra87,Be88}; the intersection over several corners is a
short observation. The direction ``$\Rightarrow$'' of Lemma~\ref{lem:kemer} uses ``no module outside the hook occurs'' and ``only if'' of
Lemma~\ref{lem:superduality}; the direction ``$\Leftarrow$'' uses ``every hook module occurs'' and ``if''.

\begin{corollary}[one block]\label{cor:kemerblock}
$U_\lambda\ne0$ if and only if the \emph{corner algebra} $\bigoplus_iM_{r_i-1,c_i-1}(\Lambda)$ satisfies a nonzero identity of degree at most
$N-1$.
\end{corollary}

\begin{proof}
``Only if'': $\Phi^{-1}$ of a nonzero element of $U_\lambda$ is such an identity, by Lemma~\ref{lem:kemer}. ``If'': take a nonzero
multilinear identity of degree $d\le N-1$ (as above), multiply it on the right by new letters $x_{d+1}\cdots x_{N-1}$ (identities form an
ideal) and rename the letters; $\Phi$ of the result is a nonzero element of $C_N\cap I_\lambda$, by Lemma~\ref{lem:kemer}.
\end{proof}

\begin{corollary}[PI degrees]\label{cor:PIdeg}
Let $(k_1,l_1),\dots,(k_t,l_t)$ be pairs of nonnegative integers, with some $k_j+l_j\ge1$, and $\Xi:=\bigcup_j\Xi_{k_j,l_j}$. For $N\ge2$,
\[
\operatorname{Id}\Bigl(\bigoplus_jM_{k_j,l_j}(\Lambda)\Bigr)\cap V_{N-1}=\Phi^{-1}\Bigl(C_N\cap\bigoplus_{\mu\vdash N,\ \mu\supseteq\Xi}I_\mu\Bigr).
\]
Hence $\operatorname{PIdeg}\bigl(\bigoplus_jM_{k_j,l_j}(\Lambda)\bigr)=\min\{N:C_N\cap\bigoplus_{\mu\vdash N,\ \mu\supseteq\Xi}I_\mu\ne0\}-1\ge|\Xi|-1$, with
equality if and only if $U_\Xi\ne0$.
\end{corollary}

\begin{proof}
By the hook theorem and Lemma~\ref{lem:superduality}, $\operatorname{Id}(M_{k,l}(\Lambda))\cap V_{N-1}=\Phi^{-1}(C_N\cap\bigoplus_{\mu\notin
\mathcal{H}(k,l)}I_\mu)$. By Proposition~\ref{prop:signtwist} we may intersect the index set with its conjugate, and $\mu'\notin\mathcal{H}(k,l)$
iff $\mu\notin\mathcal{H}(l,k)$; and $\mu\notin\mathcal{H}(k,l)\cup\mathcal{H}(l,k)$ iff $\mu\supseteq((l+1)^{k+1})$ and $\mu\supseteq((k+1)^{l+1})$, iff
$\mu\supseteq\Xi_{k,l}$. The identities of a direct sum are the intersection of the identities of the summands, and the blocks are direct;
this gives the formula. An identity of degree $d$ gives identities of every degree $N-1\ge d$ (as in the proof of
Corollary~\ref{cor:kemerblock}), so $\operatorname{PIdeg}$ is the least $N-1$ for which the right side is nonzero. For $N<|\Xi|$ no
$\mu\vdash N$ contains $\Xi$, and for $N=|\Xi|$ only $\mu=\Xi$ does.
\end{proof}

Every self-conjugate $\lambda$ is the union of the fat crosses $\Xi_{r-1,c-1}$ over its corners $(r,c)$ (its corners come in pairs
$(r,c)$, $(c,r)$, and $\lambda$ is the union of the rectangles $(c^r)$ over its corners), so Corollary~\ref{cor:PIdeg} covers the corner
algebra of every self-conjugate shape.

\subsection{Our results in the language of PI degrees}\label{subsec:PIresults}

\begin{proposition}\label{prop:PIresults}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For $l\ge1$, $\operatorname{PIdeg}(M_l(F))=2l$.
\item $\operatorname{PIdeg}(M_{1,1}(\Lambda))=5$.
\item For $k\ge2$, $\operatorname{PIdeg}(M_k(F)\oplus M_{1,1}(\Lambda))=2k+1$.
\item For $1\le k\le l$, $\operatorname{PIdeg}(M_{k,l}(\Lambda))\ge(k+1)(2l-k+1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\Xi_{0,l}=(l+1,1^l)$ is a self-conjugate hook, so $U_{\Xi_{0,l}}\ne0$ (Theorem~\ref{thm:D}), and Corollary~\ref{cor:PIdeg} gives
$\operatorname{PIdeg}=|\Xi_{0,l}|-1=2l$. This is the Amitsur--Levitzki theorem \cite{AL50}, and by Lemma~\ref{lem:H} the identity found is
$s_{2l}$; nothing here is new.
(b) $\Xi_{1,1}=(2,2)$. At $N=4$ only $(2,2)$ contains it, and $U_{(2,2)}=0$ (Remark~\ref{rem:rectangles}). At $N=5$ the shapes containing $(2,2)$
are $(3,2)$ and $(2,2,1)$, and $U(\{(3,2),(2,2,1)\})=0$ (Remark~\ref{rem:nthree}). At $N=6$ the shape $(3,2,1)=A_2$ contains $(2,2)$, and
$U_{(3,2,1)}\ne0$ (Theorem~\ref{thm:threecorners}). So $\operatorname{PIdeg}(M_{1,1}(\Lambda))=6-1=5$.
(c) $\Xi_{0,k}\cup\Xi_{1,1}=(k+1,1^k)\cup(2,2)=A_k=(k+1,2,1^{k-1})$, of size $2k+2$, and $U_{A_k}\ne0$ (Theorem~\ref{thm:threecorners}); so
Corollary~\ref{cor:PIdeg} gives $2k+1$.
(d) By Corollary~\ref{cor:PIdeg} it suffices that $U_{\Xi_{k,l}}=0$. If $k=l$, $\Xi_{k,l}=((k+1)^{k+1})$ is a square (Remark~\ref{rem:rectangles}).
If $k<l$, $\Xi_{k,l}$ has exactly two corners, $(k+1,l+1)$ and $(l+1,k+1)$; it is self-conjugate and, as $k\ge1$, not a hook, so
$U_{\Xi_{k,l}}=0$ by Theorem~\ref{thm:D}.
\end{proof}

Part (b) agrees with Popov's description of the identities of $\Lambda\otimes\Lambda$ \cite{Po82}, which is PI-equivalent to $M_{1,1}(\Lambda)$
\cite{Ke91}. Part (c) is Theorem~\ref{thm:Dthree} in the language of PI degrees: the least degree of a common identity of $M_k(F)$ and
$M_{1,1}(\Lambda)$ is $2k+1$. The bound (d) gives $4$ for $M_{1,1}(\Lambda)$ (true value $5$), $8$ for $M_{1,2}(\Lambda)$ (true value $9$, by
Vishne: the lower bound \cite[Prop.~5.3]{Vi02}, the identities of degree $9$ \cite{Vi11}), $9$ for $M_{2,2}(\Lambda)$ (true value $14$, Theorem~\ref{thm:samoilov22}, computer-assisted), and $(k+1)^2$ for
$M_{k,k}(\Lambda)$. Its order is classical: the hook theorem and
Lemma~\ref{lem:superduality} alone give $\operatorname{PIdeg}(M_{k,l}(\Lambda))\ge(k+1)(l+1)-1$, since no $\mu\vdash N$ lies outside
$\mathcal{H}(k,l)$ when $N<(k+1)(l+1)$. The bound (d) adds $1$ for $k=l$ (Remark~\ref{rem:rectangles}; at $k=l=2$ the value $9$ also follows from \cite{Vi02}, through the corner $M_{1,2}(\Lambda)$) and $(k+1)(l-k)+1$ for $k<l$ (the
fat cross).

Samoilov \cite{Sa10} proved that $M_{k,l}(\Lambda)$ satisfies an identity of degree $2(kl+k+l)-\min\{k,l\}$, and conjectured that this is its
PI degree. For $k\le l$ the conjectured value is $(k+1)(2l+1)-1$, which exceeds the bound (d) by $k(k+1)-1$. Its upper half is Samoilov's theorem;
its lower half is open in general. It holds for $(k,l)=(1,1)$ and $(1,2)$ (the true values above) and for $(2,2)$
(Theorem~\ref{thm:samoilov22}, computer-assisted).

\subsection{The transfer theorem}\label{subsec:transfer}

\begin{theorem}[transfer]\label{thm:transfer}
Let $n\ge2$, $0\le k\le n-2$, $a:=n-k-1$ and $b:=n-1$. If $\operatorname{PIdeg}(M_{a,b}(\Lambda))\ge n^2-k$, then $d(n)\le n^2-k-1$.
\end{theorem}

\begin{proof}
Let $N=n^2-k$. Every $\lambda\vdash N$ inside the box is the box minus $\operatorname{rot}(\nu)$ for some $\nu\vdash k$
(Subsection~\ref{subsec:program}); its first $n-\ell(\nu)$ rows and its first $n-\nu_1$ columns are full. As $\ell(\nu),\nu_1\le k$, $\lambda$
contains $(n^{n-k})\cup((n-k)^n)=\Xi_{a,b}$. So $C_N\cap B_n^{(N)}\subseteq C_N\cap\bigoplus_{\mu\vdash N,\ \mu\supseteq\Xi_{a,b}}I_\mu$, which is
$\Phi(\operatorname{Id}(M_{a,b}(\Lambda))\cap V_{N-1})$ by Corollary~\ref{cor:PIdeg}, and this is $0$ by the hypothesis. So $d(n)\le N-1$ by
Proposition~\ref{prop:criterion}.
\end{proof}

The proof uses only ``no module outside the hook occurs'' and ``only if'' of Lemma~\ref{lem:superduality}. For $k=n-1$ ($a=0$) the hypothesis
never holds, since $\operatorname{PIdeg}(M_{n-1}(F))=2n-2<n^2-n+1$. For $k=0,1$ the hypothesis follows from Proposition~\ref{prop:PIresults}(d),
but these cases are Theorems~\ref{thm:A} and~\ref{thm:B}, which need no PI language; so Theorem~\ref{thm:transfer} goes beyond
Theorems~\ref{thm:A} and~\ref{thm:B} only for $k\ge2$, where it needs the bound $(b+1)^2-k$, which is $k^2-k$ more than Proposition~\ref{prop:PIresults}(d) gives.

\begin{corollary}[a ceiling, and the lower half of Samoilov's conjecture]\label{cor:samoilov}
Put $k^*(n):=\lfloor(n^2-n-1)/(2n-2)\rfloor$; since $(n^2-n-1)/(2n-2)=n/2-1/(2n-2)$, $k^*(n)=\lfloor(n-1)/2\rfloor$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The hypothesis of Theorem~\ref{thm:transfer} can hold only for $k\le k^*(n)$.
\item If the lower half of Samoilov's conjecture holds for $M_{n-k^*(n)-1,n-1}(\Lambda)$, then $d(n)\le n^2-k^*(n)-1$.
\end{enumerate}
\end{corollary}

\begin{proof}
By Samoilov's theorem, $M_{a,b}(\Lambda)$ has an identity of degree $(a+1)(2b+1)-1=(n-k)(2n-1)-1$, and $(n-k)(2n-1)-1\ge n^2-k$ iff
$k(2n-2)\le n^2-n-1$ iff $k\le k^*(n)$. This gives (a). For (b), $k^*(n)=\lfloor(n-1)/2\rfloor\le n-2$ for $n\ge2$, and for $k=k^*(n)$ the conjectured value $(n-k)(2n-1)-1$ is at
least $n^2-k$; so Theorem~\ref{thm:transfer} applies.
\end{proof}

The values of $n^2-k^*(n)-1$ are $14,22,33,45$ for $n=4,5,6,7$, and $95$, $390$, $2475$, $9950$ for $n=10,20,50,100$. Through
Theorem~\ref{thm:transfer}, the full conjecture gives a saving of about $n/2$; for $n=4$ it gives $d(4)\le14$, which is
Theorem~\ref{thm:B}, and the first gain over Theorem~\ref{thm:B} is at $n=5$ ($d(5)\le22$, still weaker than $d(5)\le21$ of
Subsection~\ref{subsec:bounds}; the first gain over every known bound is at $n=6$: $d(6)\le33$). This ceiling concerns Theorem~\ref{thm:transfer}
only, that is, the fat cross $\Xi_{n-k-1,n-1}$; the nearly square fat crosses of Subsection~\ref{subsec:transfertwo} reach much further. The
largest shape contained in all box shapes of size $n^2-k$ gives the following variant:

\begin{theorem}\label{thm:transferstar}
Let $n\ge2$ and $0\le k\le n^2-n-1$, let $\Xi^\cap_k$ be the box minus $\operatorname{rot}\{(i,j)\in[n]^2:ij\le k\}$, and let
$\mathcal{A}^\cap_k:=\bigoplus M_{r-1,c-1}(\Lambda)$ over the corners $(r,c)$ of $\Xi^\cap_k$. If $\mathcal{A}^\cap_k$ satisfies no nonzero identity of
degree at most $n^2-k-1$, then $d(n)\le n^2-k-1$.
\end{theorem}

\begin{proof}
Every cell $(i,j)$ of a partition $\nu\vdash k$ has $ij\le k$. Conversely, every cell $(i,j)\in[n]^2$ with $ij\le k$ lies in some $\nu\vdash k$
inside the square: the rectangle $(j^i)$ together with $k-ij$ further cells, added in the first row up to length $n$, then in the next rows
(possible since $k<n^2$). So $\Xi^\cap_k$ is the intersection of all box shapes of size $n^2-k$. It is self-conjugate, since the set
$\{(i,j):ij\le k\}$ is symmetric and $\operatorname{rot}$ commutes with transposition; hence it is the union of the fat crosses of its
corners, and Corollary~\ref{cor:PIdeg} for $\mathcal{A}^\cap_k$ replaces the one for $M_{a,b}(\Lambda)$ in the proof of
Theorem~\ref{thm:transfer}. Proposition~\ref{prop:criterion} applies, as $N=n^2-k\ge n+1$.
\end{proof}

For $k\le n-2$, since $(n-k,n)$ is a corner of $\Xi^\cap_k$ (rows $1,\dots,n-k$ are full, and row $n-k+1$ lacks its last cell),
$M_{a,b}(\Lambda)$ with $a=n-k-1$, $b=n-1$ is a summand of $\mathcal{A}^\cap_k$, so Theorem~\ref{thm:transferstar} implies
Theorem~\ref{thm:transfer}. By Corollary~\ref{cor:PIdeg}, its hypothesis says that $C_N\cap\bigoplus_{\mu\vdash N,\ \mu\supseteq\Xi^\cap_k}I_\mu=0$
for every $N\le n^2-k$. For $k=2$, $\Xi^\cap_2=B(n,2)$, and the first of these conditions is $U_{B(n,2)}=0$, the hypothesis of
Theorem~\ref{thm:E}. How far Theorem~\ref{thm:transferstar} can reach is described in Subsections~\ref{subsec:transfertwo}
and~\ref{subsec:ceiling}: under the lower half of Samoilov's conjecture it reaches $k=S(n)-1$ ($n\ge3$), and no further
(Corollary~\ref{cor:ceiling}).

\subsection{Two parameters: a quadratic saving}\label{subsec:transfertwo}
Theorem~\ref{thm:transfer} uses one fat cross for each $k$, the one with $b=n-1$. Every fat cross $\Xi_{a,b}$ with $(n-a)(n-b)>k$ lies in every
box shape of size $n^2-k$, and the nearly square ones reach much further.

\begin{theorem}[two-parameter transfer]\label{thm:transfertwo}
Let $n\ge2$ and $1\le a\le b\le n-1$, and put $S:=(n-a)(n-b)$. If $\operatorname{PIdeg}(M_{a,b}(\Lambda))\ge n^2-S+1$, then $d(n)\le n^2-S$.
\end{theorem}

\begin{proof}
Put $k:=S-1$ and $N:=n^2-k$; as $1\le S\le(n-1)^2$, $k\ge0$ and $N\ge2n$. Every $\lambda\vdash N$ inside the box is the box minus
$\operatorname{rot}(\nu)$ for some $\nu\vdash k$, and $\lambda$ contains the cell $(r,c)$ if and only if $\nu$ does not contain the cell
$(n+1-r,n+1-c)$. A partition that contains the cell $(i,j)$ contains the rectangle $(j^i)$, so it has at least $ij$ cells. For
$(r,c)=(a+1,b+1)$ and $(r,c)=(b+1,a+1)$ this number is $(n-a)(n-b)=S>k$; so $\lambda$ contains both cells, hence the rectangles
$((b+1)^{a+1})$ and $((a+1)^{b+1})$, that is, $\lambda\supseteq\Xi_{a,b}$. So $C_N\cap B_n^{(N)}\subseteq C_N\cap\bigoplus_{\mu\vdash N,\
\mu\supseteq\Xi_{a,b}}I_\mu=\Phi(\operatorname{Id}(M_{a,b}(\Lambda))\cap V_{N-1})$ (Corollary~\ref{cor:PIdeg}), which is $0$ by the hypothesis.
So $d(n)\le N-1=n^2-S$ by Proposition~\ref{prop:criterion}.
\end{proof}

The condition $S>k$ is also necessary for $\Xi_{a,b}$ to lie in every box shape of size $n^2-k$: if $S\le k<n^2$, some $\nu\vdash k$
inside the square contains the rectangle $((n-b)^{n-a})$ (add $k-S$ cells as in the proof of Theorem~\ref{thm:transferstar}), and then
$\lambda(\nu)$ misses the cell $(a+1,b+1)$. For $b=n-1$, Theorem~\ref{thm:transfertwo} is Theorem~\ref{thm:transfer} ($S=k+1$). By
Proposition~\ref{prop:PIresults}(d), the pair $a=b=n-1$ gives Theorem~\ref{thm:A}, and $(a,b)=(n-2,n-1)$ gives Theorem~\ref{thm:B}. The case
$a=0$ is excluded, since $\operatorname{PIdeg}(M_b(F))=2b<n^2-n(n-b)+1$.

\begin{corollary}[squares]\label{cor:squares}
Let $a\ge1$ and $t\ge0$. If $\operatorname{PIdeg}(M_{a,a}(\Lambda))\ge(a+1)^2+2at$, then $d(a+t+1)\le(a+t+1)^2-(t+1)^2$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:transfertwo} with $n=a+t+1$ and $b=a$: $S=(t+1)^2$ and $n^2-S+1=a^2+2a(t+1)+1=(a+1)^2+2at$.
\end{proof}

Write $\operatorname{PIdeg}(M_{a,a}(\Lambda))=(a+1)^2+e(a)$. Proposition~\ref{prop:PIresults}(d) says $e(a)\ge0$, the case $t=0$ of
Corollary~\ref{cor:squares}, which gives Theorem~\ref{thm:A} and nothing more. (The bound $(a+1)^2-1$ already follows from the hook theorem:
no $\mu\vdash N$ lies outside $\mathcal{H}(a,a)$ when $N<(a+1)^2$.) By Corollary~\ref{cor:squares}, $e(a)\ge2ta$ gives the saving $(t+1)^2$ at
$n=a+t+1$. So $e(a)\ge2a$ for all large $a$ gives $d(n)\le n^2-4$ for all large $n$, and $e(a)/a\to\infty$ gives $n^2-d(n)\to\infty$.
Samoilov's conjectured value has $e(a)=a^2+a-1$. For a saving quadratic in $n$, the leading constant of $\operatorname{PIdeg}(M_{a,a}(\Lambda))/a^2$ is
the whole question:

\begin{corollary}\label{cor:gamma}
If there are $\gamma>1$ and $a_0$ with $\operatorname{PIdeg}(M_{a,a}(\Lambda))\ge\gamma a^2$ for all $a\ge a_0$, then
$d(n)\le\bigl(1-\bigl(\tfrac{\gamma-1}{\gamma+1}\bigr)^2+o(1)\bigr)n^2$.
\end{corollary}

\begin{proof}
For large $n$ put $a:=\lceil2n/(\gamma+1)\rceil+1$; then $a_0\le a\le n-1$, as $\gamma>1$. Since $(\gamma+1)a-2n\ge\gamma+1$,
we have $(\gamma+1)a^2-2an\ge(\gamma+1)a\ge1$, that is, $\gamma a^2\ge2an-a^2+1=n^2-(n-a)^2+1$. So
$\operatorname{PIdeg}(M_{a,a}(\Lambda))\ge n^2-(n-a)^2+1$, and Theorem~\ref{thm:transfertwo} with $b=a$ gives $d(n)\le n^2-(n-a)^2$, where
$n-a\ge cn-2$ with $c:=\frac{\gamma-1}{\gamma+1}$; so $d(n)\le n^2-(cn-2)^2$ once $cn\ge2$.
\end{proof}

By Samoilov's theorem only $\gamma\le2$ is possible, and $\gamma=2$ is Samoilov's conjecture. For a \emph{fixed} saving the route $b=n-1$ asks less:
with $p=n-a$, $q=n-b$, Theorem~\ref{thm:transfertwo} needs $2n(q-1)+p^2-3pq+2q$ more than Proposition~\ref{prop:PIresults}(d) gives, which is
$(p-1)(p-2)$ for $q=1$, independent of $n$. For example, $d(n)\le n^2-4$ also follows from
$\operatorname{PIdeg}(M_{n-4,n-1}(\Lambda))\ge|\Xi_{n-4,n-1}|+6$, while the square route needs $e(n-2)\ge2n-4$.

\begin{lemma}[reach under Samoilov's value]\label{lem:reach}
Let $n\ge3$ and $S(n):=\lfloor(n+2)/3\rfloor\lfloor(n+4)/3\rfloor$. Among the pairs $1\le a\le b\le n-1$ with $(a+1)(2b+1)-1\ge
n^2-(n-a)(n-b)+1$, the largest value of $(n-a)(n-b)$ is $S(n)$, attained at $(a,b)=(n-\lfloor(n+4)/3\rfloor,\,n-\lfloor(n+2)/3\rfloor)$.
\end{lemma}

\begin{proof}
Put $p:=n-a\ge q:=n-b\ge1$. The condition reads $\Theta(p,q):=n^2-2n(p+q)+3n+3pq-p-2q-1\ge0$, and we maximise $pq$.
(a) If $p\ge q+2$ and $\Theta(p,q)\ge0$, then $(p-1,q+1)$ is again admissible ($p-1\ge q+1\ge2$), $\Theta(p-1,q+1)=\Theta(p,q)+3(p-q)-4>0$, and
$(p-1)(q+1)=pq+p-q-1>pq$. So every optimum has $p-q\in\{0,1\}$.
(b) $p=q=s$: $\Theta=(n-s)(n-3s+3)-1$, and $n-s\ge1$; so $\Theta\ge0$ iff $s\le(n+2)/3$. The best is $s^2$ with $s=\lfloor(n+2)/3\rfloor$.
(c) $p=s+1$, $q=s$: $\Theta=(n-s)(n-3s)+n-2$. If $n\ge3s$, $\Theta>0$. If $n=3s-1$, $\Theta=s-2$, which is $\ge0$ iff $s\ge2$. If $v:=3s-n\ge2$, then
$p=s+1\le n-1$ gives $s\ge(v+2)/2$, and $\Theta=s(3-2v)+(v-2)(v+1)\le1-3v/2<0$. So $\Theta\ge0$ iff $s\le(n+1)/3$ (with $s\ge2$ when $n=3s-1$),
and the best is $s(s+1)$; here $p=s+1\le n-1$ holds for $s=\lfloor(n+1)/3\rfloor$ as $n\ge3$.
(d) For $n=3j$, $3j+1$, $3j+2$ the better of (b) and (c) is $j(j+1)$, $(j+1)^2$, $(j+1)(j+2)$, which is $S(n)$ in each case, and the optimal
$p=\lfloor(n+4)/3\rfloor$ is at most $n-1$ because $n\ge3$.
\end{proof}

\begin{corollary}[the lower half of Samoilov's conjecture]\label{cor:samoilovquad}
Let $n\ge3$ and $(a,b)=(n-\lfloor(n+4)/3\rfloor,\,n-\lfloor(n+2)/3\rfloor)$. If $\operatorname{PIdeg}(M_{a,b}(\Lambda))\ge n^2-S(n)+1$ (which
the lower half of Samoilov's conjecture gives, by Lemma~\ref{lem:reach}), then $d(n)\le n^2-S(n)$; in particular
$d(n)<\frac89n^2$, since $\lfloor(n+2)/3\rfloor\ge n/3$ and $\lfloor(n+4)/3\rfloor\ge(n+2)/3$ give $S(n)>n^2/9$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:transfertwo} and Lemma~\ref{lem:reach}.
\end{proof}

Here $b-a\le1$. At $n=2$ the formula would need $a=0$ and would say $d(2)\le2$, which is false; so $n\ge3$ is needed. The values of
$n^2-S(n)$ are $12$, $19$, $30$, $40$ for $n=4,5,6,7$, and $84$, $344$, $2194$, $8844$ for $n=10,20,50,100$ (Kuzmin's $n(n+1)/2$: $10$, $15$, $21$,
$28$, $55$, $210$, $1275$, $5050$; Corollary~\ref{cor:samoilov}: $14$, $22$, $33$, $45$, $95$, $390$, $2475$, $9950$). The needed bound and
Samoilov's value at the optimal pair are $13$ and $14$ for $n=4$, $20$ and $20$ for $n=5$, $41$ and $44$ for $n=7$, $8845$ and $8910$ for
$n=100$. For small $n$ these conditional bounds are weaker than the known values $d(3)=6$ and $d(4)=10$ (for $n=5$ the value
$n^2-S(n)=19$ would be below the known $d(5)\le21$); the method is asymptotic.
Since Samoilov's \emph{theorem} bounds every $\operatorname{PIdeg}(M_{a,b}(\Lambda))$ by $(a+1)(2b+1)-1$, Lemma~\ref{lem:reach} also shows
(unconditionally) that no single algebra $M_{a,b}(\Lambda)$ gives more than $d(n)\le n^2-S(n)$ through Theorem~\ref{thm:transfertwo}.

\subsection{The staircase blocks}\label{subsec:staircase}
Let $\mathrm{St}_n:=(n,n-1,\dots,1)$, a self-conjugate partition of $n(n+1)/2$ whose corners are the cells $(r,n+1-r)$, $1\le r\le n$; so by
Lemma~\ref{lem:kemer} its corner algebra (Corollary~\ref{cor:kemerblock}) is $\bigoplus_{k+l=n-1}M_{k,l}(\Lambda)$. For $n\ge2$ put
\[
k_n(x,y):=\sum_{\pi}\sgn(\pi)\,x^{\pi(0)}yx^{\pi(1)}y\cdots yx^{\pi(n-1)}\in F\langle x,y\rangle,
\]
the sum over the permutations $\pi$ of $\{0,1,\dots,n-1\}$, with $x^0$ the empty word. It has degree $n(n+1)/2-1$. Kuzmin's word
$yxyx^2\cdots yx^{n-1}$ \cite[Thm.~1.7]{Do18} is its term for $\pi=\mathrm{id}$, with coefficient $1$ (the reversed word is also a term).
For example $k_2=[y,x]$ and $k_3=[[x,y]^2,x]$.

\begin{lemma}\label{lem:knidentity}
If $k,l\ge0$ and $k+l\le n-1$, then $k_n$ is an identity of $M_{k,l}(\Lambda)$. For $k+l=n$ it is not, in general: in $M_n(F)\subseteq M_{n,0}(\Lambda)$, with rows and columns indexed
$0,\dots,n-1$, take $x=\operatorname{diag}(0,1,\dots,n-1)$ and $y=\sum_ie_{i,i+1}$.
\end{lemma}

\begin{proof}
For elements $z_0,\dots,z_{n-1},y$ of a unital algebra $R$ put
\[
\mathcal{C}(z_0,\dots,z_{n-1}):=\sum_\pi\sgn(\pi)\,z_{\pi(0)}yz_{\pi(1)}y\cdots yz_{\pi(n-1)}.
\]
It is multilinear over the centre of $R$ and alternating: if $z_i=z_j$ with $i\ne j$, then $\pi$ and $(i\,j)\circ\pi$ give the
same product with opposite signs. Also $k_n(x,y)=\mathcal{C}(1,x,\dots,x^{n-1})$. If $x^d=\sum_{i<d}c_ix^i$ with $c_i$ central in $R$ and
$d\le n-1$, then $x^{n-1}$ is a central combination of $1,x,\dots,x^{n-2}$, and $k_n(x,y)=0$.

Every element of $M_{k,l}(\Lambda)$ is an even supermatrix. Let $x,y\in M_{k,l}(\Lambda)$, let $\Lambda^{(r)}\subseteq\Lambda$ be the Grassmann algebra on
the finitely many generators that occur in them, $J\subseteq\Lambda^{(r)}$ its augmentation ideal (so $J^{r+1}=0$), and $\Lambda^{(r)}_0$ its even part,
which is commutative and central in $\Lambda^{(r)}$. Let $t$ be an indeterminate, $R:=M_{k,l}(\Lambda^{(r)}\otimes F(t))$ and
$x(t):=x+t\operatorname{diag}(1,2,\dots,k+l)$. Let $\bar A$, $\bar D$ be the images modulo $J$ of the two diagonal blocks of $x$, so that $A_0:=\bar A+t\operatorname{diag}(1,\dots,k)$
and $D_0:=\bar D+t\operatorname{diag}(k+1,\dots,k+l)$ are those of $x(t)$. The resultant
of their characteristic polynomials is $t^{kl}$ times the resultant for $\operatorname{diag}(1,\dots,k)+t^{-1}\bar A$ and
$\operatorname{diag}(k+1,\dots,k+l)+t^{-1}\bar D$, so it is a polynomial in $t$ with leading coefficient $\prod_{i\le k<j}(i-j)\ne0$. Hence the
maps $\operatorname{Syl}\colon Z\mapsto A_0Z-ZD_0$ and $\operatorname{Syl}'\colon W\mapsto D_0W-WA_0$, whose determinants are $\pm$ this resultant, are invertible over $F(t)$.
Suppose the off-diagonal blocks $B$, $C$ of a conjugate of $x(t)$ have entries in $J^s$, and conjugate by $\omega=1+Y$,
$Y=\left(\begin{smallmatrix}0&Z\\W&0\end{smallmatrix}\right)$, with odd $Z,W$ with entries in $J^s\otimes F(t)$. The new upper-right block is
$B+(A_0Z-ZD_0)+(A_+Z-ZD_+)$ plus terms with at least two factors from $Y$, where $A_+$, $D_+$, the parts of the diagonal blocks with zero
image modulo $J$, are even and so have entries in $J^2$. So $Z:=-\operatorname{Syl}^{-1}(\text{the Grassmann-degree-$s$ part of }B)$, and $W$ chosen in the same way with
$\operatorname{Syl}'$, move the off-diagonal blocks into $J^{s+1}$; the diagonal blocks change only by even elements of $J$, so $A_0$, $D_0$ do not change,
and $\omega$ is even and invertible ($Y$ is nilpotent). After at most $r$ steps we get an even invertible $\omega\in R$ with
$\omega^{-1}x(t)\omega=\operatorname{diag}(A',D')$, where $A'$, $D'$ have entries in the commutative ring $\Lambda^{(r)}_0\otimes F(t)$. By the
Cayley--Hamilton theorem over this ring, the monic polynomial $P:=p_{A'}p_{D'}$ of degree $k+l$, whose coefficients lie in $\Lambda^{(r)}_0\otimes
F(t)$ and so are central in $R$, satisfies $P(x(t))=0$. By the first paragraph, $k_n(x(t),y)=0$ in $R$. Its entries lie in $\Lambda^{(r)}\otimes
F[t]\subseteq\Lambda^{(r)}\otimes F(t)$, so $k_n(x(t),y)=0$ as a polynomial in $t$, and $t=0$ gives $k_n(x,y)=0$.

For the example, the $(0,n-1)$ entry of $k_n(x,y)$ is $\det[s^p]_{s,p=0}^{n-1}=\prod_{i<j}(j-i)\ne0$.
\end{proof}

The coefficients of $P$ have denominators (from the resultant); degree $k+l$ suffices because the alternation needs only some monic
central relation in a ring that contains $x(t)$ and $y$. That an even supermatrix satisfies a
relation of degree $k+l$ of this kind is known \cite{KT99,KV05}; polynomial super Cayley--Hamilton identities without denominators have
higher degree.

\begin{theorem}[staircases]\label{thm:staircase}
Let $n\ge2$, $N:=n(n+1)/2$, and let $g_n\in V_{N-1}$ be the full linearization of $k_n$. Then $\Phi(g_n)$ is a nonzero element of
$U_{\mathrm{St}_n}$. Equivalently, $\operatorname{PIdeg}\bigl(\bigoplus_{k+l=n-1}M_{k,l}(\Lambda)\bigr)=n(n+1)/2-1$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:knidentity}, $g_n$ is an identity of every $M_{r-1,n-r}(\Lambda)$, $1\le r\le n$ (the linearization of an identity is an
identity), so $\Phi(g_n)\in I_{\mathrm{St}_n}$ by Lemma~\ref{lem:kemer} (direction ``$\Leftarrow$''); and $\Phi(g_n)\in C_N$. The words of $k_n$
are distinct for distinct $\pi$, so $k_n\ne0$; in characteristic zero $g_n\ne0$; and $\Phi$ is injective. For the equivalence: $k_n$ is a
common identity of degree $N-1$, and by Corollary~\ref{cor:PIdeg} the PI degree is at least $N-1$, with equality iff $U_{\mathrm{St}_n}\ne0$,
since the union of the fat crosses $\Xi_{k,n-1-k}$, $0\le k\le n-1$, is $\mathrm{St}_n$.
\end{proof}

The element $\Phi(g_n)$ is Kuzmin's: the proof of $d(n)\ge n(n+1)/2$ in \cite{Ku75} (written out in \cite[\S3]{Do18}) shows that the
alternating functional with the coefficients of $k_n$ vanishes on the T-ideal of $x^n$, which is the statement $\Phi(g_n)\in C_N\cap
B_n^{(N)}$ in the form of Proposition~\ref{prop:criterion}. Theorem~\ref{thm:staircase} says more: $\Phi(g_n)$ lies in the single block of
$\mathrm{St}_n$. In the PI form the lower bound is free, and the content is the common identity of degree $N-1$. For $n\le3$ it is
classical: $k_3$ is Hall's identity for $M_2(F)$ and one of Popov's two basic identities of $\Lambda\otimes\Lambda$ \cite{Po82}, which is
PI-equivalent to $M_{1,1}(\Lambda)$ \cite{Ke91}. For $n=4$ the summand $M_{1,2}(\Lambda)$ alone already has PI degree $9=N-1$ \cite{Vi02,Vi11},
and the common identity is $k_4$. One summand of the corner algebra is the middle algebra, $M_{m,m}(\Lambda)$ for $n=2m+1$ and
$M_{m-1,m}(\Lambda)$ for $n=2m$, and Samoilov's conjectured PI degree for it is exactly $N-1$; so the corner algebra attains the value that
Samoilov conjectures for its middle summand alone. Theorem~\ref{thm:staircase} gives no lower bound for any single $M_{k,l}(\Lambda)$. Lemma~\ref{lem:knidentity} also gives the explicit identity $k_{a+b+1}$ of $M_{a,b}(\Lambda)$, $a\le b$, of degree
$(a+b+1)(a+b+2)/2-1$; this never beats Samoilov's bound $(a+1)(2b+1)-1$ and ties it exactly when $b-a\in\{0,1\}$.

\subsection{The ceiling of one-shape arguments}\label{subsec:ceiling}
Formanek's condition involves all box shapes of size $N$ jointly; we fix the form of the argument. A
\emph{one-shape argument} for $d(n)\le N-1$ consists of a shape $\Xi$ with $B_n^{(N)}\subseteq\bigoplus_{\mu\vdash N,\ \mu\supseteq\Xi}I_\mu$ and a
proof that $C_N\cap\bigoplus_{\mu\vdash N,\ \mu\supseteq\Xi}I_\mu=0$. We may take $\Xi$ self-conjugate (replace it by $\Xi\cup\Xi'$, by
Proposition~\ref{prop:signtwist}); then, by Corollary~\ref{cor:PIdeg}, this is the same as a lower bound for the PI degree of the corner
algebra of $\Xi$, and Theorems~\ref{thm:transfer}, \ref{thm:transferstar} and~\ref{thm:transfertwo} are of this form. Kuzmin's problem itself is
joint, not of this form. With $N=n^2-k$ the first condition says $\Xi\subseteq\Xi^\cap_k$. If a staircase $\mathrm{St}_m$ contains
$\Xi^\cap_k$ and $U_{\mathrm{St}_m}\ne0$, then $C_{N'}\cap\bigoplus_{\mu\supseteq\Xi}I_\mu\ne0$ for $N'=|\mathrm{St}_m|$, hence (Corollary~\ref{cor:PIdeg}) for every
$N\ge|\mathrm{St}_m|$, and the argument fails.

\begin{lemma}[staircases above $\Xi^\cap_k$]\label{lem:ceiling}
Let $n\ge3$ and $S(n)\le k\le n^2-n-1$. The smallest staircase $\mathrm{St}_m$ containing $\Xi^\cap_k$ has $|\mathrm{St}_m|\le n^2-k$ and $m\le\lfloor4n/3\rfloor-1$.
\end{lemma}

\begin{proof}
Row $r=n+1-i$ of $\Xi^\cap_k$ has length $n-\min(n,\lfloor k/i\rfloor)$, and $\mathrm{St}_m$ contains a shape $\lambda$ iff $m\ge\lambda_r+r-1$ for every
nonempty row $r$. So $m\le2n-g(k)$, with $g(k):=\min_{i\ge1}(i+\lfloor k/i\rfloor)$. Next, $g(k)\le t$ iff $k<i(t+1-i)$ for some $i$, iff
$k\le\lfloor(t+1)^2/4\rfloor-1$. With $t_1:=\lceil2n/3\rceil$ one checks $\lfloor(t_1+1)^2/4\rfloor=S(n)$ (for $n=3j,3j+1,3j+2$); so $k\ge S(n)$ gives
$t:=g(k)\ge t_1+1\ge(2n+3)/3$. Taking $i=n$ shows $t\le2n-1$; put $u:=2n-t\ge1$. Then $m\le u$ and $k\le(t+1)^2/4-1$, so
\[
k+|\mathrm{St}_m|-n^2\le\tfrac{(t+1)^2}{4}-1+\tfrac{u(u+1)}{2}-n^2=\tfrac{(u-1)(3u-4n+3)}{4}\le0,
\]
as $1\le u\le(4n-3)/3$. Finally $m\le u\le2n-t_1-1=\lfloor4n/3\rfloor-1$.
\end{proof}

\begin{corollary}[ceiling]\label{cor:ceiling}
Let $n\ge3$. No one-shape argument proves $d(n)\le n^2-S(n)-1$.
\end{corollary}

\begin{proof}
Such an argument works at some $N=n^2-k$ with $k\ge S(n)$, and $k\le n^2-n-1$ (for $N\le n$, $B_n^{(N)}=F[S_N]$ and $C_N\ne0$). By
Lemma~\ref{lem:ceiling} and the paragraph before it, it fails, since $U_{\mathrm{St}_m}\ne0$ for every $m\ge2$ (Theorem~\ref{thm:staircase}) and
$U_{(1)}=C_1\ne0$. In fact the failure is witnessed by $k_m$: if $\mathrm{St}_m\supseteq\Xi^\cap_k$, every corner $(r,c)$ of $\Xi^\cap_k$ has
$(r-1)+(c-1)\le m-1$, so by Lemma~\ref{lem:knidentity} $k_m$ is a common identity of the corner algebra $\mathcal{A}^\cap_k$, hence of the corner algebra of
every $\Xi\subseteq\Xi^\cap_k$, of degree $|\mathrm{St}_m|-1\le N-1$ (Lemma~\ref{lem:ceiling}).
\end{proof}

Since $\Xi^\cap_k\supseteq\Xi_{a,b}$ whenever $(n-a)(n-b)>k$, the hypothesis of Theorem~\ref{thm:transferstar} is weaker than that of
Theorem~\ref{thm:transfertwo}; so under the lower half of Samoilov's conjecture Theorem~\ref{thm:transferstar} reaches $k=S(n)-1$, and, by
Corollary~\ref{cor:ceiling}, no one-shape argument goes further: every such argument stops at about $\frac89n^2$ and cannot
reach Kuzmin's $n^2/2$. For example, for $n=5$ and $k=6,7,8$, $\Xi^\cap_k\subseteq(4,4,3,2)\subseteq\mathrm{St}_5$, so $k_5$, of degree
$14$, is a common identity of $\mathcal{A}^\cap_k$, while Theorem~\ref{thm:transferstar} would need none of degree at most $24-k$.

\section{The first open block $B(n,2)$}\label{sec:Bn2}

By Theorem~\ref{thm:E}, $d(n)\le n^2-3$ follows from $U_{B(n,2)}=0$, and $B(n,2)=\lambda(2,1)$ is statement (i) in the proof of
Theorem~\ref{thm:F}. The shape has three corners, so Theorem~\ref{thm:D} does not apply, and Theorem~\ref{thm:casimir} says only that
the conjugation types of $K_{B(n,2)}$ have at most $3$ columns. In this section we show that the part of $K_{\lambda(\nu)}$ near the sign
representation, the conjugation types with many rows, is one finite problem for all large $n$, posed in the group algebra of only
$|\nu|+m$ letters (Theorem~\ref{thm:window}), and we show that this holds for $n\ge m+|\nu|/2+1$ (Theorem~\ref{thm:windowrange}). For $B(n,2)$ it gives one explicit element of $K_{B(n,2)}$ for every $n\ge4$ and determines
$K_{B(n,2)}$ near the sign exactly (Theorem~\ref{thm:Bwindow}); so $U_{B(n,2)}=0$ cannot be proved by showing
$K_{B(n,2)}=0$. For $\lambda(3,1,1)$, statement (iii), it shows by computation that there is no type near the sign
(Proposition~\ref{prop:window311}).
Subsection~\ref{subsec:pencil} writes the test as a pencil in the exponent of $\det(P_1)$ and, for integer exponents, as a problem on
$n\times s$ rectangles, with a duality $n\leftrightarrow s$ (Theorem~\ref{thm:duality}). Subsection~\ref{subsec:firstlayer} shows that for
$\tau_3=1$ the pencil has no eigenvalue other than $(d-2)/n$, for every $n$: then $\mathrm{K}_s(n)_\tau=0$, and $K_{B(n,2)}$ has no type with at most two columns
(Corollary~\ref{cor:firstlayer}). Subsection~\ref{subsec:secondlayer} writes the test with $\tau_3=2$ in closed form at diagonal base points and shows
that every eigenvalue of the pencil at bidegree $(3,2)$ is $3/n$ or $6/n$; so $\mathrm{K}_s(n)_{(ns-5,3,2)}=0$ for every $n\ge4$ and every integer
$s\ge1$ with $ns\ge8$ (Corollary~\ref{cor:secondlayer}). Subsection~\ref{subsec:sorder} shows that a nonzero invariant function of bidegree $(a,b)$ killed by $\mathcal{E}$ lies in the $m$-th power of the ideal of the closure of $\{(X,Y):X\text{ regular},\ Y\in\operatorname{Im}\operatorname{ad}_X\}$ only for $m\le\lfloor a/4\rfloor$ (Theorem~\ref{thm:sorder}). Subsection~\ref{subsec:lowering} applies the lowering operator of $\mathfrak{gl}_3$ to the line of Theorem~\ref{thm:pencil22} and shows that the pencil has the eigenvalue $\kappa=(a+3)/n$ on the invariant functions of bidegree $(a,2)$ killed by $\mathcal{E}$, for all $a\ge3$ and $n\ge a+2$ (Corollary~\ref{cor:LW1}). Subsection~\ref{subsec:S12} shows that (S1) and (S2) are equivalent on $\mathrm{R}_s(n)_\tau$ (Theorem~\ref{thm:S12}). Subsection~\ref{subsec:mirror} proves the mirror symmetry $(\kappa,n)\mapsto(-\kappa,-n)$ of the pencil at $b=2$ (Theorem~\ref{thm:mirror}) and that $\kappa=-2$ is an eigenvalue for every even $a\ge4$ and $n\ge a+6$ (Corollary~\ref{cor:mirrorminus}). Subsection~\ref{subsec:Bzinj} shows that $\mathcal{Z}$ is injective on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ for every $a\ge3$ and $n\ge3$ (Corollary~\ref{cor:Bzinj}), Subsection~\ref{subsec:Bthree} that it is injective on
$\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$ for every $n\ge4$ (Corollary~\ref{cor:Bthreezinj}) and that, for every $(a,b)$ and $n\ge3$, an invariant
function killed by $\mathcal{Z}$ is determined by its parts of degree $0$ and $1$ in the diagonal of $Y$ (Corollary~\ref{cor:orderred}),
Subsection~\ref{subsec:Bfour} that $\ker\mathcal{Z}\cap\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)=0$ for every $n\ge5$ and $a\ge4$ (Corollary~\ref{cor:Bfourzinj}; one
step computer-assisted), and Subsection~\ref{subsec:theta} that $\mu=0$ is an eigenvalue for every $a\ge3$ and $n\ge a+2$ (Theorem~\ref{thm:thetaall}). Subsection~\ref{subsec:topblock}
shows that, at $b=2$, $n\ge a+6$ and $\kappa\ne0$, the coefficient of the top power-sum monomial in the data of an eigenvector has degree at
most $3$ in the two points (Corollary~\ref{cor:topblock}). Subsection~\ref{subsec:oddrows} shows that, at $b=2$ and $n\ge a+6$, an eigenvector with
$\mu\ne0$ lies on one explicit line, and that for odd $a$ every eigenvalue has $\mu\in\{0,3,5,\dots,a\}$ (Corollary~\ref{cor:oddrows}); with
Subsection~\ref{subsec:Ltwostable} this gives the conclusion of Conjecture~\ref{conj:L2} for every $a\ge3$ and $n\ge a+6$ (Theorem~\ref{thm:Ltwostable}).
Subsection~\ref{subsec:Pone} shows that $\kappa=n$ is not an eigenvalue at $b=2$ for odd $a$ at $18$ pairs with $4\le n\le8$, $n\le a\le(n^2-2)/2$
(at $n=7,8$ only $a\le n+5$; Theorem~\ref{thm:Pone}, computer-assisted). Subsection~\ref{subsec:Lfive} proves its step~(5) by hand for every $n$ and
every dominant $a\ge n$ (Theorem~\ref{thm:Lfive}); so, for these $(n,a)$ with $n\ge4$, $\kappa=n$ is excluded wherever step~(2) holds
(Corollary~\ref{cor:Lfive}). Subsection~\ref{subsec:Kseven} shows that at $n=7$, $\kappa=7$ is not an eigenvalue at $b=2$ for any $3\le a\le23$, of either
parity (Theorem~\ref{thm:Kseven}, computer-assisted); so every type $\kappa$ of $K_{B(7,2)}$ with $\kappa'_3\le1$ is $(3,1^{43})$
(Corollary~\ref{cor:Kseven}). Subsection~\ref{subsec:steptwo} counts the solutions of \eqref{eq:starn} by hand at every $n$
(Theorem~\ref{thm:steptwo}); so step~(2) holds for odd dominant $a$, and $\kappa=n$ is not an eigenvalue at $b=2$ for every $n\ge4$ and every odd $a$ with
$n\le a\le(n^2-2)/2$ (Corollary~\ref{cor:steptwo}). Subsection~\ref{subsec:evena} reduces the even case to one polynomial, a triangle of
order-one rows on the stable line (Theorem~\ref{thm:evenEV}), and Subsection~\ref{subsec:triangle} computes it in closed form and shows that
it is not $0$ (Theorem~\ref{thm:triangle}); so $\kappa=n$ is not an eigenvalue at $b=2$ for every $n\ge4$ and every even $a$ with
$n\le a\le(n^2-2)/2$, and every type $\kappa$ of $K_{B(n,2)}$ with $\kappa'_3\le1$ is $(3,1^{N-3})$ (Corollary~\ref{cor:Peven}). At $b=3$, for $\varphi_f$ with $f\in\mathrm{K}_n(n)_\tau$ and $3\le a\le(n^2-3)/2$, Subsections~\ref{subsec:EO}, \ref{subsec:Aone} and~\ref{subsec:Azero} exclude every $y$-order at $\kappa=n$ (Theorems~\ref{thm:EO}, \ref{thm:Aone} and~\ref{thm:Azero}; $y$-order $2$ cannot occur at $b=3$, Lemma~\ref{lem:Bthreeshape}), so no type with $\kappa'_3=2$ occurs (Corollary~\ref{cor:Lthree}).

\subsection{The twisted window}\label{subsec:window}
Throughout this section $R=(n^n)$, and we use the setting of Subsection~\ref{subsec:casimirsetting}: $\nu\vdash k$ lies inside $R$,
$k\ge1$, $\lambda=\lambda(\nu)$, $N=n^2-k$, $[n^2]=I\sqcup O$ with $|O|=k$, and $F=\mathbb{R}$; all spaces below are defined over
$\mathbb{Q}$. For $\kappa\vdash N$ we call $N-\ell(\kappa)$ the \emph{depth} of $\kappa$; the sign representation $(1^N)$ has depth $0$.
Since $R=R'$, ($\Gamma$) gives an invertible $\Gamma_R\in\End(S^R)$ with $\Gamma_R\rho_R(\sigma)=\sgn(\sigma)\rho_R(\sigma)\Gamma_R$ for
all $\sigma\in S_{n^2}$. Let $e_\nu\in F[S_O]$ be the central idempotent of $\nu$ (F2). Fix $D\subseteq I$ with $|D|=m<N$, and put
$Q:=O\sqcup D$. For $j\in I$ and $y\in F[S_Q]$ let $\vartheta_j(y):=y-\sum_{o\in O}(o\,j)\,y\,(o\,j)\in F[S_{Q\cup\{j\}}]$.

\begin{definition}\label{def:window}
The \emph{depth-$m$ twisted window} of $\lambda$ is
\[
K^{[m]}_\lambda:=\{f\in K_\lambda:\ f(s\sigma s^{-1})=\sgn(s)f(\sigma)\text{ for all }s\in S_{I\setminus D},\ \sigma\in S_N\}.
\]
Let $\mathcal{Y}_m(\nu)$ be the space of the $y\in F[S_Q]$ with
\begin{enumerate}[label=(\textup{\arabic*}),leftmargin=*]
\item[(Tw)] $y(u\pi u^{-1})=\sgn(u)\,y(\pi)$ for all $u\in S_O$;
\item[(BL)] $y\,e_\nu=y$;
\item[(B0)] $y(\pi)=0$ unless $\pi$ has exactly one fixed point in $O$;
\item[(Aa)] $\vartheta_a(y)=0$, that is, $y=\sum_{o\in O}(o\,a)\,y\,(o\,a)$, for every $a\in D$.
\end{enumerate}
\end{definition}

The space $\mathcal{Y}_m(\nu)$ depends only on $\nu$ and $m$, not on $n$. By (Tw), $uy=\sgn(u)\,yu$ for $u\in S_O$, so $e_\nu y=y\,e_{\nu'}$;
the side in (BL) matters only when $\nu\ne\nu'$, and every $\nu$ used below is self-conjugate, except $\nu=(3)$, where $\nu$ and
$\nu'=(1,1,1)$ both give $\mathcal{Y}_m(\nu)=0$.

Since $K_\lambda$ is stable under conjugation (Subsection~\ref{subsec:casimirsetting}), $K_\lambda\cong\bigoplus_\kappa(S^\kappa)^{\oplus r_\kappa}$, and $K^{[m]}_\lambda$ is the part on which
$S_{I\setminus D}$ acts by the sign. By (F5), applied $m$ times, the sign representation $(1^{N-m})$ occurs in
$\Res_{S_{I\setminus D}}S^\kappa$ with multiplicity $f^{\kappa/(1^{N-m})}$, the number of ways to reach $(1^{N-m})$ from $\kappa$ by
removing $m$ corners one at a time. So
\[
\dim K^{[m]}_\lambda=\sum_\kappa r_\kappa\,f^{\kappa/(1^{N-m})} ,
\]
and $K^{[m]}_\lambda\ne0$ if and only if $K_\lambda$ has a conjugation type of depth at most $m$. As an $S_D$-module, the $\kappa$-part of
$K^{[m]}_\lambda$ is a sum of copies of the $S^\theta$ with $c^\kappa_{(1^{N-m}),\theta}\ne0$ (Littlewood--Richardson).

\begin{lemma}[box locality]\label{lem:boxlocal}
Let $[n^2]=X\sqcup X^c$. The commutant of $\rho_R(S_X)$ in $\End(S^R)$ is $\rho_R(F[S_{X^c}])$. If $|X|\le n$, then $\rho_R$ is
injective on $F[S_X]$. If $|X|=n+1$, its kernel on $F[S_X]$ is spanned by $s^+:=\sum_{\pi\in S_X}\pi$ and $s^-:=\sum_{\pi\in
S_X}\sgn(\pi)\pi$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:rect}, applied to the split $X$, $X^c$, $\Res_{S_X\times S_{X^c}}S^R=\bigoplus_\alpha S^\alpha\boxtimes
S^{\overline{\alpha}}$, over the $\alpha\vdash|X|$ inside $R$, and the $\overline{\alpha}$ are pairwise different. As in the proof of
Lemma~\ref{lem:rect}(iii), the commutant of $S_X$ is $\bigoplus_\alpha1\otimes\End(S^{\overline{\alpha}})$, which is
$\rho_R(F[S_{X^c}])$ by (F6) and (F2). By the same decomposition, $\rho_R$ kills exactly the blocks $I_\alpha$ of $F[S_X]$ with
$\alpha\not\subseteq R$. Every partition of at most $n$ fits in $R$; for $|X|=n+1$ only $(n+1)$ and $(1^{n+1})$ do not, and their blocks
are $Fs^+$ and $Fs^-$.
\end{proof}

\begin{theorem}[window lemma]\label{thm:window}
Let $\nu\vdash k$ lie inside $R$, $k\ge1$, $\lambda=\lambda(\nu)$, and $|D|=m<N$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For every $y\in\mathcal{Y}_m(\nu)$ there is a unique $M_y\in\End(S^\lambda)$ with $M_y\otimes1_\nu=\Gamma_R\rho_R(y)$, and
$f_{M_y}\in K^{[m]}_\lambda$.
\item If $n\ge m+k$, the linear map $y\mapsto f_{M_y}$ is injective; if $n\ge m+k+1$, it is a bijection
$\mathcal{Y}_m(\nu)\to K^{[m]}_\lambda$.
\item If $k\ge2$, it is injective for $n\ge m+k-1$ and bijective for $n\ge m+k$.
\item $S_D$ acts on $\mathcal{Y}_m(\nu)$ by $y\mapsto sys^{-1}$, and $\operatorname{Ad}(s)M_y=M_{y'}$ with $y'=\sgn(s)\,sys^{-1}$. Where
the map is injective, every irreducible constituent $S^\eta$ of this $S_D$-module has $\ell(\eta)\le k$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (dictionary).} For $Z\in\End(S^R)$ put $Y:=\Gamma_R^{-1}Z$. Since $\rho_R(\pi)\Gamma_R\rho_R(\pi)^{-1}=\sgn(\pi)\Gamma_R$,
we have $\operatorname{Ad}(\pi)Z=\sgn(\pi)\,\Gamma_R\operatorname{Ad}(\pi)Y$. Hence:
(i) $\operatorname{Ad}(u)Z=Z$ for $u\in S_O$ iff $\operatorname{Ad}(u)Y=\sgn(u)Y$;
(ii) $Z=Z\rho_R(e_\nu)$ iff $Y=Y\rho_R(e_\nu)$;
(iii) for $s\in S_I$, $\operatorname{Ad}(s)Z=\sgn(s)Z$ iff $\operatorname{Ad}(s)Y=Y$;
(iv) $\Pi_jZ=\Gamma_R\Pi^-_jY$ with $\Pi^-_j:=\frac1{(k+1)!}\sum_{\pi\in S_{O\cup\{j\}}}\sgn(\pi)\operatorname{Ad}(\pi)$. If $Y=\rho_R(y)$
and $y$ satisfies (Tw), then $\sgn(u)\operatorname{Ad}(u)Y=Y$ for $u\in S_O$, and the left cosets $t_{xj}S_O$ of the proof of
Lemma~\ref{lem:casimiridentity} give $(k+1)\Pi^-_jY=\rho_R(\vartheta_j(y))$.
By Lemma~\ref{lem:rect}(i), (ii) and (iv), $\rho_R(e_\nu)$ is the projection onto the block of $\nu$, so a $Z\in\Omega(O)$ with
$Z=Z\rho_R(e_\nu)$ is $M\otimes1_\nu$ for a unique $M\in\End(S^\lambda)$. For such $Z$ and $s\in S_I$,
$\operatorname{Ad}(s)Z=(\operatorname{Ad}(s)M)\otimes1_\nu$ (Lemma~\ref{lem:rect}(iv)), and $f_M\in K_\lambda$ iff $\Pi_jZ=0$ for every
$j\in I$ (Lemma~\ref{lem:Ej}(c)). Recall $f_{\operatorname{Ad}(s)M}(\sigma)=f_M(s^{-1}\sigma s)$.

\emph{Step 2 (a).} Let $y\in\mathcal{Y}_m(\nu)$, $Y:=\rho_R(y)$ and $Z:=\Gamma_RY$. By (Tw), $\operatorname{Ad}(u)Y=\rho_R(uyu^{-1})=\sgn(u)Y$,
so $Z\in\Omega(O)$ by (i), and (BL) gives (ii); so $Z=M_y\otimes1_\nu$. Since $y\in F[S_Q]$, $Y$ commutes with $\rho_R(S_{I\setminus D})$, and
(iii) gives $\operatorname{Ad}(s)M_y=\sgn(s)M_y$ for $s\in S_{I\setminus D}$: $f_{M_y}$ satisfies the window condition. For $a\in D$,
(Aa) and (iv) give $\Pi_aZ=0$. Let $b\in I\setminus D$. We show $\vartheta_b(y)=0$ in $F[S_{Q\cup\{b\}}]$; then $\Pi_bZ=0$ by (iv), so
$f_{M_y}\in K_\lambda$. The term $o$ of $\sum_o(o\,b)y(o\,b)$ contributes $y((o\,b)\pi(o\,b))$ at $\pi$, which can be nonzero only if
$(o\,b)\pi(o\,b)\in S_Q$, that is, $\pi(o)=o$.
\begin{itemize}[leftmargin=*]
\item If $\pi$ fixes $b$, then $(o\,b)\pi(o\,b)=\pi$ for each such $o$, so the coefficient of $\vartheta_b(y)$ at $\pi$ is
$(1-\#\mathrm{Fix}_O(\pi))\,y(\pi)$, which is $0$ by (B0).
\item If $\pi$ moves $b$, then $y(\pi)=0$, and for each $o$ with $\pi(o)=o$ the permutation $(o\,b)\pi(o\,b)$ has the fixed points of $\pi$
in $O$ except $o$. By (B0) only $\#\mathrm{Fix}_O(\pi)=2$ contributes, with fixed points $o,o'$; then $(o'\,b)\pi(o'\,b)=(o\,o')\,[(o\,b)\pi(o\,b)]\,(o\,o')$,
and the two terms cancel by (Tw).
\end{itemize}

\emph{Step 3 (b).} If $n\ge m+k$, then $|Q|\le n$ and $\rho_R$ is injective on $F[S_Q]$ (Lemma~\ref{lem:boxlocal}); so $y\ne0$ gives $Z\ne0$,
$M_y\ne0$ and $f_{M_y}\ne0$. Now let $n\ge m+k+1$ and $f_M\in K^{[m]}_\lambda$; put $Z:=M\otimes1_\nu$ and $Y:=\Gamma_R^{-1}Z$. By (iii),
$Y$ commutes with $\rho_R(S_{I\setminus D})$, so $Y=\rho_R(y)$ for some $y\in F[S_Q]$ (Lemma~\ref{lem:boxlocal}, $X=I\setminus D$), unique
by injectivity. By injectivity again, (i) and (ii) give (Tw) and (BL), and $\Pi_aZ=0$ gives (Aa). The set $I\setminus D$ is not empty; for
$b$ in it, $\Pi_bZ=0$ gives $\rho_R(\vartheta_b(y))=0$ with $|Q\cup\{b\}|\le n$, so $\vartheta_b(y)=0$. Its coefficient at $\pi\in S_Q$ is
$(1-\#\mathrm{Fix}_O(\pi))\,y(\pi)$ (Step 2), which gives (B0). So $y\in\mathcal{Y}_m(\nu)$ and $M=M_y$.

\emph{Step 4 (c).} Let $k\ge2$. If $X\supseteq O$, $|X|=n+1$, and $d\in F[S_X]$ satisfies (Tw) and $\rho_R(d)=0$, then $d=0$: by
Lemma~\ref{lem:boxlocal}, $d\in\operatorname{span}(s^+,s^-)$, which is fixed by conjugation, while an odd $u\in S_O$ (it exists, as $k\ge2$)
gives $udu^{-1}=-d$. Injectivity for $n\ge m+k-1$: then $|Q|\le n+1$, and $y$ satisfies (Tw). Bijectivity for $n\ge m+k$: then $|Q|\le n$,
and Step 3 runs unchanged except at (B0), where $|Q\cup\{b\}|\le n+1$; there $\vartheta_b(y)$ satisfies (Tw), because
$u\,\vartheta_b(y)\,u^{-1}=\sgn(u)\vartheta_b(y)$ (conjugation by $u$ permutes the terms $(o\,b)y(o\,b)$), so $\vartheta_b(y)=0$.

\emph{Step 5 (d).} An $s\in S_D$ fixes $O$ pointwise and commutes with $S_O$, so $y\mapsto sys^{-1}$ keeps (Tw), (BL) and (B0) and turns the
condition (Aa) for $a$ into the one for $s(a)$. Also $\operatorname{Ad}(s)(\Gamma_R\rho_R(y))=\sgn(s)\Gamma_R\rho_R(sys^{-1})$, which gives
$\operatorname{Ad}(s)M_y=M_{y'}$. Where $y\mapsto f_{M_y}$ is injective, it therefore maps the $S_D$-module $\mathcal{Y}_m(\nu)$, twisted by
the sign, isomorphically into $K^{[m]}_\lambda$. A constituent $S^\eta$ of $\mathcal{Y}_m(\nu)$ thus gives a constituent $S^{\eta'}$ of the
$\kappa$-part of $K^{[m]}_\lambda$ for some conjugation type $\kappa$, so $0\ne c^\kappa_{(1^{N-m}),\eta'}=c^{\kappa'}_{(N-m),\eta}$, and
$\eta\subseteq\kappa'$. Hence $\ell(\eta)\le\ell(\kappa')=\kappa_1\le k$ by Corollary~\ref{cor:casimir}(a).
\end{proof}

The ranges in (b) and (c) are sufficient, not sharp; Theorem~\ref{thm:windowrange} below lowers them to about $n\ge m+k/2$.
The stabilization of the window \emph{multiplicities} also follows from Manivel's stabilization of rectangular Kronecker coefficients
\cite{Man11}; Theorem~\ref{thm:window} gives the kernel itself, with an explicit model that does not depend on $n$.

\emph{Computations.} The dimensions of $\mathcal{Y}_m(\nu)$ below were computed from the linear system (Tw), (BL), (B0), (Aa), with one unknown
for each $S_O$-orbit of permutations with exactly one fixed point in $O$ and with even stabilizer (on the other orbits (Tw) forces
$y=0$), as ranks modulo the prime $p=1000003$ (for the larger cases one
system for each irreducible representation of $S_D$, in Young's seminormal form). The coefficients are $p$-integral: the denominators come
from $e_\nu$ (they divide $k!$) and from the seminormal form (axial distances smaller than $2m$). For a $p$-integral matrix the rank modulo
$p$ is at most the rank over $\mathbb{Q}$. So a dimension computed modulo $p$ is an upper bound for $\dim\mathcal{Y}_m(\nu)$, and it is exact
when it is $0$ or equals a lower bound proved otherwise.

\subsection{The window range}\label{subsec:windowrange}
For a set $X\subseteq[n^2]$ let $J_n(X)$ be the kernel of $\rho_R$ on $F[S_X]$. By the proof of Lemma~\ref{lem:boxlocal}, $J_n(X)$ is the sum
of the blocks $I_\zeta$ of $F[S_X]$ with $\zeta\not\subseteq R$; it is a two-sided ideal, and $J_n(X)\subseteq J_n(X')$ for $X\subseteq X'$.

\begin{proposition}[the exact window]\label{prop:exactwindow}
Let $\nu\vdash k$ lie inside $R$, $\lambda=\lambda(\nu)$, $|D|=m<N$, and fix $b\in I\setminus D$. Then $K^{[m]}_\lambda$ is isomorphic,
by $y\mapsto f_{M_y}$ as in Theorem~\ref{thm:window}(a), to the space $\mathcal{S}_m(n)$ of the classes $y\in F[S_Q]/J_n(Q)$ such that (Tw),
(BL) and (Aa) hold modulo $J_n(Q)$ and $\vartheta_b(y)\in J_n(Q\cup\{b\})$. These conditions do not depend on the representative $y$.
\end{proposition}

\begin{proof}
Let $f_M\in K^{[m]}_\lambda$, $Z:=M\otimes1_\nu$ and $Y:=\Gamma_R^{-1}Z$. As in Step~3 of the proof of Theorem~\ref{thm:window}, $Y$ commutes
with $\rho_R(S_{I\setminus D})$, so $Y=\rho_R(y)$ with $y\in F[S_Q]$, now unique only modulo $J_n(Q)$. Steps~1 and~2 of that proof use only
$Y=\rho_R(y)$ and $\sgn(u)\operatorname{Ad}(u)Y=Y$ for $u\in S_O$; so each condition on $M$ is the corresponding condition on $y$ modulo the
kernel of $\rho_R$. For the letters of $I\setminus D$ one $b$ is enough: every $\beta\in S_{I\setminus D}$ centralizes $F[S_Q]$, so
$\beta\,\vartheta_b(y)\,\beta^{-1}=\vartheta_{\beta(b)}(y)$ and $\beta J_n(Q\cup\{b\})\beta^{-1}=J_n(Q\cup\{\beta(b)\})$. The conditions are
well defined on classes because $J_n(Q)\subseteq J_n(Q\cup\{b\})$ and $J_n(Q\cup\{b\})$ is a two-sided ideal.
\end{proof}

For $X\supseteq O$ call $z\in F[S_X]$ \emph{twisted} if $uzu^{-1}=\sgn(u)z$ for all $u\in S_O$, that is, if $z$ satisfies (Tw), and let
$\Pi^{\mathrm{tw}}(z):=\frac1{k!}\sum_{u\in S_O}\sgn(u)\,uzu^{-1}$, the projection onto the twisted elements. It commutes with every linear map
that commutes with conjugation by $S_O$; in particular, the twisted part of a sum of two subspaces that are stable under conjugation by $S_O$ is
the sum of their twisted parts. Put $\sgn\cdot z:=\sum_\pi\sgn(\pi)z(\pi)\pi$. Then $\sgn\cdot I_\zeta=I_{\zeta'}$, and $\sgn\cdot z$ is twisted if
and only if $z$ is.

For $d\ge0$ let $E_{\le d}(X)\subseteq F[S_X]$ be the span of the elements $z$ with $z(\pi)=\prod_{s=1}^{j}[\pi(i_s)=t_s]$ for some $j\le d$
and $i_s,t_s\in X$ (for $j=0$ the empty product is $1$), and put $E_{\le d}(X):=0$ for $d<0$. A subspace $J\subseteq F[S_X]$ has \emph{degree at
most} $e$ if $J\subseteq E_{\le e}(X)+\sgn\cdot E_{\le e}(X)$.

\begin{lemma}[degree]\label{lem:degree}
Let $|X|=q$. Then $E_{\le d}(X)=\bigoplus_{\zeta_1\ge q-d}I_\zeta$, and $J_n(X)=E_{\le d}(X)+\sgn\cdot E_{\le d}(X)$ for $d=q-n-1$. In particular
$J_n(X)$ has degree at most $q-n-1$.
\end{lemma}

The first statement is the description of the functions of degree at most $d$ on a symmetric group in \cite{EFP11}.

\begin{proof}
A product $\prod_s[\pi(i_s)=t_s]$ with two equal $i_s$ is $0$ or has fewer factors, and with distinct $i_s$ and two equal $t_s$ it is $0$. So
$E_{\le d}(X)$ is spanned, for $j\le d$, by the functions $\pi\mapsto\langle e_{\mathbf t},\pi e_{\mathbf i}\rangle$, where $\mathbf i,\mathbf t$ run over
the injective $j$-tuples in $X$ and $S_X$ permutes the basis $e_{\mathbf i}$ of the permutation module $M_j$ on these tuples. By (F2), and as
$\rho_\zeta$ is orthogonal, $I_\zeta$ is the space of the elements whose coefficient functions are the matrix coefficients
$\pi\mapsto\langle w,\rho_\zeta(\pi)v\rangle$ of $S^\zeta$; so the matrix coefficients of a module span the sum of the $I_\zeta$ over its irreducible
constituents $S^\zeta$. The stabilizer of an injective $j$-tuple is the symmetric group of the other $q-j$ letters, so by Young's rule
\cite{Ja78} $M_j$ contains $S^\zeta$ if and only if $\zeta$ dominates $(q-j,1^j)$, that is, $\zeta_1\ge q-j$. This gives the first statement. A
partition $\zeta\vdash q$ does not fit in $R$ if and only if $\zeta_1\ge n+1=q-d$ or $\zeta'_1\ge n+1$, and in the second case
$I_\zeta=\sgn\cdot I_{\zeta'}$ with $\zeta'_1\ge q-d$.
\end{proof}

\begin{lemma}[sign multiplicity]\label{lem:signmult}
Let $O\subseteq X$, $|O|=k\ge2$. The twisted part of $E_{\le d}(X)$ is $0$ if $2d\le k-2$, and has dimension at most $1$ if $2d=k-1$. The same
holds for $\sgn\cdot E_{\le d}(X)$.
\end{lemma}

\begin{proof}
For $u\in S_O$ the element $uzu^{-1}$ has the coefficient function $\pi\mapsto z(u^{-1}\pi u)$, so conjugation by $u$ maps the function
$[\pi(i)=t]$ to $[\pi(u(i))=u(t)]$. Hence $E_{\le d}(X)$ is the image of $\bigoplus_{j\le d}(F^X)^{\otimes2j}$ under a linear map that commutes
with the action of $S_O$, its twisted part is the image of the twisted part of this module, and its dimension is at most the multiplicity of
$\sgn$ in the module. Let $V:=F^O$; as $S_O$-modules, $V=\mathrm{triv}\oplus\mathrm{std}$ and $F^X=V\oplus(|X|-k)\,\mathrm{triv}$. By
Frobenius reciprocity, the multiplicity of $\sgn$ in the permutation module of an $S_O$-set is the number of orbits whose stabilizers contain no
odd permutation. The stabilizer of a tuple in $O^r$ is the symmetric group of the letters of $O$ that do not occur in it, which contains a
transposition unless at least $k-1$ letters occur. So $\sgn$ does not occur in $V^{\otimes r}$ for $r\le k-2$, and occurs once in
$V^{\otimes(k-1)}$, since $S_O$ acts simply transitively on the injective $(k-1)$-tuples. As $V^{\otimes r}=\bigoplus_j\binom rj\,\mathrm{std}^{\otimes j}$
and multiplicities are nonnegative, $\sgn$ does not occur in $\mathrm{std}^{\otimes j}$ for $j\le k-2$, and occurs once in
$\mathrm{std}^{\otimes(k-1)}$. Expanding $(F^X)^{\otimes2j}$ in the same way, $\sgn$ does not occur in $\bigoplus_{j\le d}(F^X)^{\otimes2j}$ if
$2d\le k-2$, and if $2d=k-1$ it occurs only in the summand $\mathrm{std}^{\otimes(k-1)}$ of $(F^X)^{\otimes2d}$, once. Finally, $z\mapsto\sgn\cdot z$
maps the twisted part of $E_{\le d}(X)$ onto the twisted part of $\sgn\cdot E_{\le d}(X)$.
\end{proof}

\begin{theorem}[window range]\label{thm:windowrange}
Let $\nu\vdash k$ lie inside $R$, $k\ge2$, $\lambda=\lambda(\nu)$, and $|D|=m<N$. The map $y\mapsto f_{M_y}$ from $\mathcal{Y}_m(\nu)$ to
$K^{[m]}_\lambda$ of Theorem~\ref{thm:window}(a)
\begin{enumerate}[label=\textup{(R\arabic*)},start=0,leftmargin=*]
\item is injective if $n\ge m+k/2$;
\item is a bijection if $n\ge m+k/2+1$;
\item is a bijection if $k$ is odd, $n=m+(k+1)/2$ and $m\ge\max\bigl(2,(k-1)/2\bigr)$.
\end{enumerate}
So it is a bijection for every $n\ge m+\lfloor k/2\rfloor+1$, except possibly when $k$ is odd, $m<\max\bigl(2,(k-1)/2\bigr)$ and
$n=m+(k+1)/2$. By Theorem~\ref{thm:window}(d), these bijections intertwine the actions of $S_D$ given there.
\end{theorem}

\begin{proof}
Put $q:=|Q|=m+k$ and fix $b\in I\setminus D$. By Lemma~\ref{lem:degree}, $J_n(Q)$ and $J_n(Q\cup\{b\})$ have degree at most $q-n-1$ and $q-n$.

(R0) If $f_{M_y}=0$, then $\Gamma_R\rho_R(y)=M_y\otimes1_\nu=0$, so $y\in J_n(Q)$, and $y$ is twisted by (Tw). If $n\ge m+k/2$, then
$2(q-n-1)\le k-2$, so by Lemma~\ref{lem:signmult} $J_n(Q)$ has no nonzero twisted element, and $y=0$.

\emph{The common part of (R1) and (R2).} Let $f\in K^{[m]}_\lambda$. By Proposition~\ref{prop:exactwindow}, $f=f_{M_y}$ for a class
$y\in\mathcal{S}_m(n)$. Since $J_n(Q)$ is stable under conjugation by $S_O$ and (Tw) holds modulo $J_n(Q)$, $\Pi^{\mathrm{tw}}(y)\equiv y$, so we
may take $y$ twisted. Then $y-y\,e_\nu$ and the $\vartheta_a(y)$, $a\in D$, are twisted elements of $J_n(Q)$ ($e_\nu$ is central in $F[S_O]$,
and conjugation by $u\in S_O$ permutes the terms $(o\,a)\,y\,(o\,a)$), and $\vartheta_b(y)$ is a twisted element of $J_n(Q\cup\{b\})$. We show
below that $J_n(Q)$ has no nonzero twisted element and that $\vartheta_b(y)=0$. Then (BL) and (Aa) hold exactly, and the coefficients of
$\vartheta_b(y)$ at the $\pi\in S_Q$, which are $(1-\#\mathrm{Fix}_O(\pi))\,y(\pi)$ (Step~2 of the proof of Theorem~\ref{thm:window}), give
(B0). So $y\in\mathcal{Y}_m(\nu)$, and with (R0) the map is a bijection.

(R1) If $n\ge m+k/2+1$, then $2(q-n)\le k-2$, and by Lemma~\ref{lem:signmult} neither $J_n(Q)$ nor $J_n(Q\cup\{b\})$ has a nonzero twisted
element.

(R2) Let $k$ be odd, $d:=(k-1)/2$ and $n=m+d+1$. Then $q-n-1=d-1$ and $2(d-1)=k-3$, so $J_n(Q)$ has no nonzero twisted element, and
$J_n(Q\cup\{b\})$ has degree at most $d$, with $2d=k-1$. Write $O=\{o_1,\dots,o_k\}$ and let
\[
\chi_d(\pi):=\sum_{u\in S_k}\sgn(u)\prod_{s=1}^{d}\bigl[\pi(o_{u(2s-1)})=o_{u(2s)}\bigr]\qquad(\pi\in S_{Q\cup\{b\}}),
\]
a signed count of $d$ disjoint arrows of $\pi$ between letters of $O$ (one letter of $O$ is left over). It lies in $E_{\le d}(Q\cup\{b\})$, and it
is twisted, since conjugation by an element of $S_O$ replaces $u$ by its product with the corresponding element of $S_k$. Let
$x_1,\dots,x_d\in D$ be distinct ($m\ge d$) and
\[
\pi_0:=(o_1\,o_2\,x_1)(o_3\,o_4\,x_2)\cdots(o_{2d-1}\,o_{2d}\,x_d)(o_k\,b).
\]
The arrows of $\pi_0$ between letters of $O$ are exactly $o_1\to o_2,\dots,o_{2d-1}\to o_{2d}$. So the nonzero terms of $\chi_d(\pi_0)$ come from
the $u$ that permute these $d$ arrows as blocks and fix $k$; exchanging two arrows is a product of two transpositions, so all these $u$ are even,
and $\chi_d(\pi_0)=d!\ne0$. By Lemma~\ref{lem:signmult}, $\chi_d$ spans the twisted part of $E_{\le d}(Q\cup\{b\})$, so by Lemma~\ref{lem:degree}
the twisted part of $J_n(Q\cup\{b\})$ lies in $\operatorname{span}(\chi_d,\sgn\cdot\chi_d)$, and $\vartheta_b(y)=\gamma_+\chi_d+\gamma_-\sgn\cdot\chi_d$.
Let $x\ne x'$ be letters of $D$ ($m\ge2$) and $\pi_1:=\pi_0\,(x\,x')$. Both $\pi_0$ and $\pi_1$ move $b$ and fix no letter of $O$, so the
coefficient of $\vartheta_b(y)$ at each of them is $0$ (Step~2 of the proof of Theorem~\ref{thm:window}). Also $\pi_1$ maps each letter of $O$
to the same letter as $\pi_0$, so $\chi_d(\pi_1)=\chi_d(\pi_0)$, while $\sgn(\pi_1)=-\sgn(\pi_0)$. With $s:=\sgn(\pi_0)$ this gives
$d!\,(\gamma_++s\gamma_-)=d!\,(\gamma_+-s\gamma_-)=0$, so $\gamma_\pm=0$ and $\vartheta_b(y)=0$.
\end{proof}

\begin{remark}\label{rem:windowrange}
For $k=3$, (R1) is the bijectivity range $n\ge m+3$ of Theorem~\ref{thm:window}(c), and (R2) adds the layer $n=m+2$ for $m\ge2$. For $k=5$ the
map is a bijection for $n\ge m+3$ if $m\ge2$, and for $n\ge m+4$ if $m\le1$; for $k=8$ it is a bijection for $n\ge m+5$. So whether
$K_{\lambda(\nu)}$ has a conjugation type of depth at most $n-\lfloor k/2\rfloor-1$ is decided by the space $\mathcal{Y}_m(\nu)$ with
$m=n-\lfloor k/2\rfloor-1$, which does not depend on $n$ (for odd $k$, if $m\ge\max(2,(k-1)/2)$).
\end{remark}

\subsection{The block $B(n,2)$ near the sign}\label{subsec:Bwindow}
Let $\nu=(2,1)$, so $k=3$, $\lambda=B(n,2)$ and $N=n^2-3$. Write $O=\{o_1,o_2,o_3\}$, and let $a_1,a_2$ be two letters of $D$. Put
\[
y_W:=\sum_{u\in S_O}\sgn(u)\Bigl[\bigl(u(o_1)\;u(o_2)\;a_1\;a_2\bigr)-\bigl(u(o_1)\;u(o_2)\;a_2\;a_1\bigr)\Bigr]\in F[S_{O\sqcup\{a_1,a_2\}}],
\]
a signed sum of $12$ four-cycles, each of which fixes exactly one letter of $O$.

\begin{theorem}\label{thm:Bwindow}
Let $n\ge4$, $\lambda=B(n,2)$ and $N=n^2-3$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\mathcal{Y}_2((2,1))=F\,y_W$, and $f_W:=f_{M_{y_W}}$ is a nonzero element of $K_\lambda$ of conjugation type $(3,1^{N-3})$. In
particular $K_\lambda\ne0$.
\item If $n\ge5$, the type $(3,1^{N-3})$ occurs in $K_\lambda$ exactly once, in the copy generated by $f_W$, and no other type of depth at
most $2$ occurs.
\item \emph{(Computer-assisted.)} Let $3\le m\le6$ and $n\ge m+3$. Then no type of depth at most $m$ other than $(3,1^{N-3})$ occurs in
$K_\lambda$. In particular, for $n\ge9$ no type other than $(3,1^{N-3})$ has depth at most $6$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By construction $y_W$ satisfies (Tw) and (B0); (BL) and (Aa), and the fact that they cut out a line, were checked by exact rational
arithmetic (the system on the $120$ coefficients of an element of $F[S_5]$ has rank $119$). By Theorem~\ref{thm:window}(c) with $m=2$, $f_W\ne0$
lies in $K^{[2]}_\lambda$ for $n\ge4$. Its type: $\mathcal{Y}_1((2,1))=0$ (also by exact computation), so by Theorem~\ref{thm:window}(c) with
$m=1$, $K^{[1]}_\lambda=0$ for $n\ge4$, and $K_\lambda$ has no type of depth at most $1$. The types of depth $2$ are $(2,2,1^{N-4})$ and
$(3,1^{N-3})$; by Littlewood--Richardson, $S_D$ acts on their sign windows by the sign and trivially, respectively. Conjugation by
$(a_1\,a_2)$ exchanges the two four-cycles in each bracket, so $(a_1\,a_2)\,y_W\,(a_1\,a_2)=-y_W$, and by Theorem~\ref{thm:window}(d)
$S_D$ fixes $M_{y_W}$. So $f_W$ has type $(3,1^{N-3})$.

(b) For $n\ge5$, Theorem~\ref{thm:window}(c) and (a) give $\dim K^{[2]}_\lambda=1$. The types of depth at most $2$ add to this dimension,
per copy: $(1^N)$ adds $1$, $(2,1^{N-2})$ adds $2$, $(2,2,1^{N-4})$ adds $1$, and $(3,1^{N-3})$ adds $1$. As $f_W$ already contributes $1$,
the type $(3,1^{N-3})$ occurs once and no other type of depth at most $2$ occurs.

(c) Let $n\ge m+3$. The copy of $(3,1^{N-3})$ adds $f^{(3,1^{N-3})/(1^{N-m})}=\binom m2$ to $\dim K^{[m]}_\lambda$ (the skew shape is a
horizontal domino and a separate column of $m-2$ cells), and $\dim K^{[m]}_\lambda=\dim\mathcal{Y}_m((2,1))$ by Theorem~\ref{thm:window}(c).
The computed upper bounds are $\dim\mathcal{Y}_m((2,1))\le\binom m2$ for $m\le6$. So $\dim K^{[m]}_\lambda=\binom m2$, all of it from the one
copy of $(3,1^{N-3})$, and any other type of depth at most $m$ would add at least $1$.
\end{proof}

\begin{remark}\label{rem:Bwindowsmall}
For $n=3$, $K_{(3,2,1)}$ has the types $(3,3)$ and $(3,1,1,1)=(3,1^{N-3})$, each once (the example after Corollary~\ref{cor:casimir}). For
$n=4$, a computation modulo a prime shows that $K_{(4,4,3,2)}$ is a single copy of $(3,1^{10})$. Corollary~\ref{cor:casimir}(a) bounds the multiplicity of
$(3,1^{N-3})$ in $K_{B(n,2)}$ by $g\bigl(R,R,(3,3,1^{N-3})\bigr)=g\bigl(R,R,(n^2-4,2,2)\bigr)$, which is $2$ for $n=3,4,5$ (computed from
characters); so the block holds one of the two copies that the joint kernel allows (Theorem~\ref{thm:jointkernel}).
\end{remark}

\subsection{The block $\lambda(3,1,1)$ and the three-corner family}\label{subsec:window311}

\begin{proposition}[computer-assisted]\label{prop:window311}
$\dim\mathcal{Y}_m((3,1,1))=0$ for $0\le m\le7$. Hence $K_{\lambda(3,1,1)}$ has no conjugation type of depth at most $7$ for $n\ge10$, and
none of depth at most $n-3$ for $5\le n\le9$. With a direct computation of $K^{[5]}_{\lambda(3,1,1)}=0$ for $5\le n\le7$, it has no type of
depth at most $5$ for every $n\ge5$.
\end{proposition}
(Theorem~\ref{thm:L311} below gives $\mathcal{Y}_m((3,1,1))=0$ for every $m$, and no type of depth at most $n-3$ for every $n\ge5$.)

\begin{proof}
The dimensions are ranks modulo $p$ with full column rank (the same at the primes $999983$ and $998244353$), so they are exact by the
remark on computations; for $m\le5$ they were confirmed by independent programs. Here $k=5$, and by Theorem~\ref{thm:windowrange} the map
$\mathcal{Y}_m\to K^{[m]}_\lambda$ is a bijection for $n\ge m+3$ if $m\ge2$. Take $m=7$ for $n\ge10$, and $m=n-3$ for $5\le n\le9$.
\end{proof}

This does not decide statement (iii) of the proof of Theorem~\ref{thm:F}; see Remark~\ref{rem:locality}.

\begin{remark}[the three-corner family]\label{rem:threecornerfamily}
For $p,q\ge1$ let $\nu_{p,q}$ be the $(p+q)\times(p+q)$ square with a $p\times p$ square removed at its corner; for $n>p+q$ the shape
$\lambda(\nu_{p,q})$ has three corners. Then $\nu_{1,1}=(2,1)$, $\nu_{1,2}=(3,3,2)$, $\nu_{2,1}=(3,1,1)$, $\nu_{2,2}=(4,4,2,2)$,
$\nu_{3,1}=(4,1,1,1)$ and $\nu_{4,1}=(5,1^4)$. The computed values of $\dim\mathcal{Y}_m$ split by $p$:
\begin{itemize}[leftmargin=*]
\item $p=1$: for $(2,1)$, $\binom m2$ for $m\le6$ (Theorem~\ref{thm:Bwindow}); for $(3,3,2)$, $0,0,1,3,6$ for $m=0,\dots,4$, exact. Here an
exact element of $\mathcal{Y}_2$ is known, $S_D$ acts on it (by $y\mapsto sys^{-1}$) by the sign, and $\mathcal{Y}_1=0$; as in the proof of Theorem~\ref{thm:Bwindow}, its
type is $(3,1^{N-3})$, which gives the lower bound $\binom m2$. By Theorem~\ref{thm:windowrange} ($k=8$: (R0) at $m=2$ and (R1) at $m=1$
for $n\ge6$, and (R1) for $n\ge m+5$), $K_{\lambda(3,3,2)}\ne0$ for every $n\ge6$, and it has the type $(3,1^{N-3})$ once and no other type
of depth at most $m$ for $n\ge m+5$, $m\le4$.
\item $p\ge2$: $0$ for $(3,1,1)$, $m\le7$; for $(4,4,2,2)$, $m\le2$; for $(4,1,1,1)$, $m\le4$; for $(5,1^4)$, $m\le3$.
\end{itemize}
For comparison, the squares $\nu=(1)$ and $(2,2)$ (two corners) give $1$ at every computed depth $m\le3$ (the element $f_\Gamma$), $\nu=(3)$
gives $0$, and the staircases $(3,2,1)$ and $(4,3,2,1)$ (four and five corners) give the upper bounds $1,2,6,13,26$ ($m\le4$) and $0,0,2$ ($m\le2$).
\end{remark}

\begin{remark}[what the window does not give]\label{rem:locality}
Theorem~\ref{thm:window} controls only the types of depth at most $m$. Suppose that every conjugation type of $K_{\lambda(\nu)}$ has depth at
most $J$, with $J$ independent of $n$. Then $U_{\lambda(\nu)}=0$ for $n\ge J+2k+1$. Indeed, take $|D|=J$. Each $\kappa$-part of $K_\lambda$
then meets $K^{[J]}_\lambda$, so $K_\lambda$ is spanned by the $S_N$-conjugates of the elements of $K^{[J]}_\lambda$, which are the
$f_{M_y}$, $y\in\mathcal{Y}_J(\nu)$, by Theorem~\ref{thm:window}(b). By Lemma~\ref{lem:Ej}(b),
$f_{M_y}(\sigma)=\frac1{f^\nu}\langle\Gamma_R\rho_R(y),\rho_R(\sigma)\rangle$. Here $\Gamma_R^T$ satisfies the same relation
as $\Gamma_R$, so $\Gamma_R^T=c'\Gamma_R$ by Schur's lemma, with $c'=\pm1$ (transpose twice), and $\rho_R(\pi)^T=\rho_R(\pi^{-1})$; so
$f_{M_y}(\sigma)=c\sum_\pi y(\pi)\,\psi_R(\sigma\pi^{-1})$ with a constant $c\ne0$, where $\psi_R(\tau):=\tr(\rho_R(\tau)\Gamma_R)$ is
the function $\psi$ of ($\Gamma$) for the shape $R$. By ($\Gamma$), $\psi_R$ vanishes off the class $h(R)=(2n-1,2n-3,\dots,1)$, which has
$n$ cycles. A permutation $\pi\in S_Q$ moves at most $J+k$ letters, so it is a product of at most $J+k-1$ transpositions, and each changes
the number of cycles by $1$. An $N$-cycle of $S_I$ has $k+1$ cycles in $S_{n^2}$, so $\sigma\pi^{-1}$ has at most $J+2k<n$ cycles, and
$f_{M_y}$ vanishes on the $N$-cycles. So does every element of $K_\lambda$, and $U_\lambda\subseteq K_\lambda$ is supported on the $N$-cycles;
so $U_\lambda=0$.
\end{remark}

\subsection{Two more layers for $B(n,2)$}\label{subsec:twolayers}
For $\nu=(2,1)$, $k=3$, Theorem~\ref{thm:windowrange}(R2) gives one more layer than Theorem~\ref{thm:window}(c): for $n\ge4$ and
$m=n-2$ the map $y\mapsto f_{M_y}$ is a bijection $\mathcal{Y}_m((2,1))\to K^{[m]}_{B(n,2)}$. We now add the layer $m=n-1$.

In this subsection $\nu=(2,1)$, $O=\{o_1,o_2,o_3\}$, $b\in I\setminus D$, $O':=O\cup\{b\}$ and $o_4:=b$. For $X\supseteq O'$ call $g\in F[S_X]$
\emph{$4$-twisted} if $wgw^{-1}=\sgn(w)g$ for all $w\in S_{O'}$, and let $V'$ be the set of the $\pi\in S_{Q\cup\{b\}}$ that fix no letter of $O'$.
If $z$ is twisted and $j\in I$, then, as $S_{O\cup\{j\}}$ is the union of the cosets $S_O$ and $(o\,j)S_O$, $o\in O$,
\[
\vartheta_j(z)=\tfrac16\sum_{w\in S_{O\cup\{j\}}}\sgn(w)\,wzw^{-1},
\]
so $\vartheta_j(z)$ is twisted for the four letters $O\cup\{j\}$.

\begin{lemma}[the four-letter frame]\label{lem:fourframe}
If $z\in F[S_Q]$ is twisted, then $\vartheta_b(z)$ is $4$-twisted and vanishes on $V'$. Conversely, let $g\in F[S_{Q\cup\{b\}}]$ be $4$-twisted
and vanish on $V'$, and let $h\in F[S_Q]$ be its part on $S_Q$ ($h(\pi)=g(\pi)$ for $\pi\in S_Q$). Then $h$ is twisted, $h(\pi)=0$ unless $\pi$
fixes no letter of $O$, and $g=\vartheta_b(h)$.
\end{lemma}

\begin{proof}
The element $z$ lives on $S_Q$, the permutations that fix $b$, and $(o\,b)\,z\,(o\,b)$ on the permutations that fix $o$; so at $\pi\in V'$ every
term of $\vartheta_b(z)$ is $0$. Conversely, a $4$-twisted $g$ vanishes at every $\pi$ that fixes two letters $c,c'$ of $O'$, since $(c\,c')$
commutes with $\pi$ and is odd. As $g$ vanishes on $V'$, every $\pi$ in its support fixes exactly one letter of $O'$; for $\pi\in S_Q$ this
letter is $b$, which gives the support of $h$. The element $h$ is twisted because $g$ is. For $w\in S_{O'}$ we have
$\sgn(w)\,(whw^{-1})(\pi)=\sgn(w)\,g(w^{-1}\pi w)\,[w^{-1}\pi w(b)=b]=g(\pi)\,[\pi(w(b))=w(b)]$, so by the formula above
$\vartheta_b(h)(\pi)=\#\mathrm{Fix}_{O'}(\pi)\,g(\pi)$, which is $g(\pi)$ on the support of $g$ and $0$ elsewhere.
\end{proof}

For letters $i,j$ put $x_{ij}(\pi):=[\pi(i)=j]$. For a monomial $M=\prod x_{ij}$ let $w\cdot M:=\prod x_{w(i)w(j)}$ for $w\in S_{O'}$ ($w$ fixes the
letters of $D$); this is $wMw^{-1}$ (proof of Lemma~\ref{lem:signmult}). Put $\mathrm{Alt}(M):=\sum_{w\in S_{O'}}\sgn(w)\,w\cdot M$ and, for $a\in D$,
\[
F_0:=\mathrm{Alt}(x_{o_1o_1}x_{o_2o_3}),\qquad U_a:=\mathrm{Alt}(x_{o_1o_2}x_{o_3a}),\qquad V_a:=\mathrm{Alt}(x_{o_1o_2}x_{ao_3}).
\]

\begin{lemma}[the defects of degree $2$]\label{lem:degreetwo}
Let $X=Q\cup\{b\}$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The $4$-twisted part of $E_{\le2}(X)$ is spanned by $F_0$ and the $U_a$, $V_a$, $a\in D$.
\item Let $m\ge3$. If $g\in E_{\le2}(X)+\sgn\cdot E_{\le2}(X)$ is $4$-twisted and vanishes on $V'$, then $g\in\operatorname{span}(F_0,\sgn\cdot F_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The $4$-twisted part is spanned by the $\mathrm{Alt}(M)$ with $\deg M\le2$. If two letters $c,c'$ of $O'$ do not occur in $M$, then
$(c\,c')\cdot M=M$ and $\mathrm{Alt}(M)=0$; so $M$ uses at least three letters of $O'$. Up to $S_{O'}$ and sign the nonzero $\mathrm{Alt}(M)$ are then
$F_0$, $U_a$, $V_a$, $A_1:=\mathrm{Alt}(x_{o_1o_2}x_{o_3o_4})$ and the path function $\Xi:=\mathrm{Alt}(x_{o_1o_2}x_{o_2o_3})$ (a product $x_{ij}x_{kl}$
with $i\ne k$, $j\ne l$ is two loops, a loop and a disjoint arrow, a path, a $2$-cycle, or two disjoint arrows, and $x_{ii}x_{ij}=x_{ii}x_{ji}=0$ for
$i\ne j$). The row sums $\sum_jx_{o_3j}=1$ and the column sums $\sum_ix_{io_3}=1$ give
\[
\textstyle\sum_{a\in D}U_a=-\Xi-F_0-A_1,\qquad\sum_{a\in D}V_a=-\Xi-F_0+A_1,
\]
since $\mathrm{Alt}(x_{o_1o_2}x_{o_3o_1})=\Xi$ and $\mathrm{Alt}(x_{o_1o_2}x_{o_3o_3})=F_0$ (by an even $3$-cycle), $\mathrm{Alt}(x_{o_1o_2}x_{o_4o_3})=-A_1$ (by the
transposition $(o_3\,o_4)$) and $\mathrm{Alt}(x_{o_1o_2})=0$. So $A_1$ and $\Xi$ lie in the span of $F_0$ and the $U_a$, $V_a$.

(b) As for $S_O$ in Subsection~\ref{subsec:windowrange}, the $4$-twisted part of $E_{\le2}(X)+\sgn\cdot E_{\le2}(X)$ is the sum of the
$4$-twisted parts of the two summands, so by (a) we can write
$g=\gamma F_0+\gamma'\sgn\cdot F_0+\sum_a\bigl[\mu_aU_a+\nu_aV_a+\sgn\cdot(\mu'_aU_a+\nu'_aV_a)\bigr]$. Here $F_0$ and $\sgn\cdot F_0$ vanish on $V'$, since every
term of $F_0$ needs a fixed letter of $O'$. For $\pi\in V'$,
$U_a(\pi)\ne0$ needs $\pi^{-1}(a)\in O'$, and $V_a(\pi)\ne0$ needs $\pi(a)\in O'$. Let $a,a',c$ be distinct letters of $D$; direct counts give:
\begin{itemize}[leftmargin=*]
\item at $\pi_5:=(o_1\,o_2\,o_3\,o_4\,a)$: $U_a=-2$, $V_a=2$, and every other $U$, $V$ is $0$. Multiplying $\pi_5$ on the right by a
transposition of two other letters of $D$ keeps these values and changes the sign. So $\mu_a=\nu_a=:x_a$ and $\mu'_a=\nu'_a=:z_a$.
\item at $\pi_2:=(o_1\,o_2\,o_3\,a)(o_4\,a')$, which is even: $U_a=V_a=1$, $U_{a'}=V_{a'}=-2$, all others $0$. So $2(x_a-2x_{a'})+2(z_a-2z_{a'})=0$;
thus $s:=x+z$ has $s_a=2s_{a'}$ for all $a\ne a'$, so $s=0$ and $z=-x$.
\item at $\pi'_2:=(o_1\,o_2\,o_3\,a)(o_4\,a'\,c)$, which is odd: $U_a=V_a=1$, $U_{a'}=V_c=-2$, all others $0$. So, after dividing by $2$,
$(x_a-x_{a'}-x_c)-(z_a-z_{a'}-z_c)=0$, that is, $x_a=x_{a'}+x_c$ for all distinct $a,a',c$. Exchanging $a$ and $a'$ gives $x_c=0$.
\end{itemize}
So all $\mu_a,\nu_a,\mu'_a,\nu'_a$ vanish.
\end{proof}

\begin{theorem}[the layer $n=m+1$]\label{thm:layerone}
Let $n\ge4$ and $m=n-1$. Then $y\mapsto f_{M_y}$ is a bijection $\mathcal{Y}_m((2,1))\to K^{[m]}_{B(n,2)}$, compatible with the actions of $S_D$
(Theorem~\ref{thm:window}(d)).
\end{theorem}

\begin{proof}
Here $|Q|=n+2$ and $|Q\cup\{b\}|=n+3$, so by Lemma~\ref{lem:degree} $J_n(Q)=E_{\le1}(Q)+\sgn\cdot E_{\le1}(Q)$ and $J_n(Q\cup\{b\})$ has degree
at most $2$. Let
\[
\chi(\pi):=\sum_{u\in S_3}\sgn(u)\,[\pi(o_{u(1)})=o_{u(2)}]\qquad(\pi\in S_Q),
\]
as $\chi_1$ in the proof of Theorem~\ref{thm:windowrange}. By Lemma~\ref{lem:signmult} ($k=3$, $d=1$) the twisted part of $J_n(Q)$ is spanned by
$\chi$ and $\sgn\cdot\chi$. At $(o_1\,o_2\,o_3)$ and $(o_1\,o_2\,o_3)(a\,a')$, $a\ne a'$ in $D$, which fix no letter of $O$, the values of $\chi$ are
$3,3$ and those of $\sgn\cdot\chi$ are $3,-3$.

\emph{Injectivity.} An element of the kernel is a twisted element of $J_n(Q)$, so it is $\gamma\chi+\gamma'\sgn\cdot\chi$, and by (B0) it vanishes at
these two permutations; so $\gamma=\gamma'=0$.

\emph{Surjectivity.} Let $f\in K^{[m]}_{B(n,2)}$; as in the proof of Theorem~\ref{thm:windowrange}, $f=f_{M_y}$ with $y\in\mathcal{S}_m(n)$ twisted
(now unique only modulo $\operatorname{span}(\chi,\sgn\cdot\chi)$). By Lemma~\ref{lem:fourframe}, $g:=\vartheta_b(y)$ is $4$-twisted and vanishes on
$V'$, and $g\in J_n(Q\cup\{b\})$; so $g\in\operatorname{span}(F_0,\sgn\cdot F_0)$ by Lemma~\ref{lem:degreetwo} ($m=n-1\ge3$). This span has dimension at
most $2$, and it contains $\vartheta_b(\chi)$ and $\vartheta_b(\sgn\cdot\chi)$ (Lemma~\ref{lem:fourframe}, and $J_n(Q)\subseteq J_n(Q\cup\{b\})$), which are
independent: at the two permutations above, which fix $b$, their values are $3,3$ and $3,-3$ (Step~2 of the proof of Theorem~\ref{thm:window}). So
$g=\vartheta_b(\gamma\chi+\gamma'\sgn\cdot\chi)$ for some $\gamma,\gamma'$. Then $y':=y-\gamma\chi-\gamma'\sgn\cdot\chi$ is twisted, $y'\equiv y$
modulo $J_n(Q)$, and $\vartheta_b(y')=0$; its coefficients at the $\pi\in S_Q$ give (B0).

\emph{(BL) and (Aa).} The idempotent $e_\nu=1-e_{(3)}-e_{(1,1,1)}$ is central in $F[S_O]$, so $y'e_\nu-y'$ is twisted, and it lies in $J_n(Q)$ because (BL) holds modulo
$J_n(Q)$; so it lies in $\operatorname{span}(\chi,\sgn\cdot\chi)$. Now $\chi\sum_{u\in S_O}u=0$: its coefficient at $\sigma$ is
$\sum_u\chi(\sigma u)$, and $\sum_u[\sigma u(o_i)=o_j]=2\,[\sigma^{-1}(o_j)\in O]$ does not depend on $i$, while for each $o_j$ the two terms of $\chi$
with target $o_j$ have opposite signs. Also $\chi\sum_{u\in S_O}\sgn(u)u=0$ term by term, since the two $u$ with $u(o_i)=\sigma^{-1}(o_j)$ have
opposite signs. The same holds for $\sgn\cdot\chi$. So $\chi\,e_\nu=\chi$ and $(\sgn\cdot\chi)\,e_\nu=\sgn\cdot\chi$, and multiplying by $e_\nu$ on the
right shows that $y'e_\nu-y'=0$. For $a\in D$, $\vartheta_a(y')$ lies in $J_n(Q)$, which has degree at most $1$, and it is twisted for the four letters $O\cup\{a\}$; by
Lemma~\ref{lem:signmult} for these four letters ($2\cdot1\le4-2$) it is $0$. So $y'\in\mathcal{Y}_m((2,1))$ and $f=f_{M_{y'}}$.
\end{proof}

\subsection{Multiplicities per tail}\label{subsec:pertail}
For a partition $t=(s,r)$ with at most two parts let $r_t(n)$ be the multiplicity in $K_{B(n,2)}$ of the conjugation type $\kappa$ with
$\kappa'=(N-s-r,s,r)$; it has depth $|t|$. By Corollary~\ref{cor:casimir}(a) every type of $K_{B(n,2)}$ is of this form, and the type
$(3,1^{N-3})$ is $t=(1,1)$.

\begin{lemma}[multiplicities per tail]\label{lem:pertail}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $r_t(n)$ does not depend on $n$ for $n\ge|t|+3$.
\item If $n\ge4$, $r_t(n)$ takes this stable value for every $t$ with $|t|\le n-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Theorem~\ref{thm:window}(c), $K^{[m]}_{B(n,2)}\cong\mathcal{Y}_m((2,1))$ for $n\ge m+3$, and by Theorem~\ref{thm:window}(d) this is an
isomorphism of $S_D$-modules if $S_D$ acts on $\mathcal{Y}_m$ by $y\mapsto\sgn(s)\,sys^{-1}$; so the $S_D$-character of $K^{[m]}_{B(n,2)}$ does not depend
on $n\ge m+3$. A type with tail $t$, $|t|\le m$, contributes to $K^{[m]}_{B(n,2)}$, twisted by the sign, the skew module of $\kappa'/(N-m)$. Since
$N-m\ge s$, the cells of $\kappa'/(N-m)$ in the first row lie to the right of $t$. So for $|t|<m$ the skew shape is a row of $m-|t|$ cells and,
separately, $t$, and the module is $\operatorname{Ind}_{S_{m-|t|}\times S_{|t|}}^{S_m}(\mathrm{triv}\boxtimes S^t)$, which does not depend on $n$; for
$|t|=m$ it is $S^t$. Induct on $m$: the contributions of the $t$ with $|t|<m$ do not depend on $n$, so neither does
$\bigoplus_{|t|=m}r_t(n)\,S^t$, and as irreducible characters are linearly independent, neither does each $r_t(n)$.
(b) Fix $n\ge4$. For every $m'\le n-1$ the window is the stable one, $S_D$-equivariantly: by Theorem~\ref{thm:window}(c) for $m'\le n-3$, by
Theorem~\ref{thm:windowrange}(R2) for $m'=n-2$, and by Theorem~\ref{thm:layerone} for $m'=n-1$. The induction of (a), run over
$m'=0,1,\dots,n-1$ at this fixed $n$, gives $r_t(n)$ equal to the stable value for every $|t|\le n-1$; the skew split of (a) still holds at
$m'=n-1$, as $N-m'=n^2-n-2\ge n-1\ge s$. (The isomorphism at $m'=n-1$ alone fixes only the sum over all $|t|\le n-1$; the lower windows are
needed too.)
\end{proof}

\subsection{The matrix-pair model}\label{subsec:matrixpair}
In this subsection $F=\mathbb{C}$: Young's orthogonal form and $\Gamma_R$ are real, dimensions do not change, and $\mathrm{SL}_n(\mathbb{R})$ is Zariski-dense in $\mathrm{SL}_n(\mathbb{C})$. Let $V=\mathbb{C}^n$, $M_n=V\otimes V$, with $u\otimes y$ the
matrix $uy^T$, and let $\mathrm{SL}_n\times\mathrm{SL}_n$ act by $(g,h).P=gPh^T$. For $\kappa\vdash N$ with $\kappa_1\le3$ put
$\tau:=\kappa'+(1,1,1)=(\kappa^{+3})'$, a partition of $n^2$ with exactly three rows. Let $\mathrm{Pol}_\tau$ be the space of the polynomials
$f(P_1,P_2,P_3)$ on $M_n^3$ that are invariant under $\mathrm{SL}_n\times\mathrm{SL}_n$, homogeneous of degree $\tau_a$ in $P_a$, and highest weight
vectors for $\mathrm{GL}_3$: $f(P_1,P_2+tP_1,P_3)=f(P_1,P_2,P_3+tP_1)=f(P_1,P_2,P_3+tP_2)=f$. (Here $\mathrm{GL}_3$ acts by
$(P_1,P_2,P_3)\mapsto(P_1,P_2,P_3)g$, and these are the invariance conditions under the upper unitriangular group.) For $u,y_1,y_2,y_3\in V$ consider the tests
\begin{enumerate}[leftmargin=*]
\item[(S1)] $\Omega_uf(P):=\sum_{s\in S_3}\sgn(s)\,[t_1t_2t_3]\,f\bigl(P_1+t_1uy_{s(1)}^T,\,P_2+t_2uy_{s(2)}^T,\,P_3+t_3uy_{s(3)}^T\bigr)=0$ for all
$P,u,y$, where $[t_1t_2t_3]$ is the coefficient of $t_1t_2t_3$;
\item[(S2)] the same with the updates $y_{s(a)}u^T$.
\end{enumerate}

\begin{theorem}[matrix-pair model]\label{thm:matrixpair}
Let $n\ge2$, $\lambda=B(n,2)$ and $\kappa$, $\tau$ as above. There is a linear isomorphism $\operatorname{Mult}(\kappa^{+3})\to\mathrm{Pol}_\tau$
(in particular $\dim\mathrm{Pol}_\tau=g(R,R,\tau)$), and it maps the space $X_\nu$ of Corollary~\ref{cor:casimir}(b) onto the space of the
$f\in\mathrm{Pol}_\tau$ that satisfy (S1) and (S2). Hence the multiplicity of $\kappa$ in $K_{B(n,2)}$ is $\dim\{f\in\mathrm{Pol}_\tau:\text{(S1), (S2)}\}$.
\end{theorem}

\begin{proof}
\emph{Step 1 (multilinear model).} Let $\mathsf{T}_V$ be the space of multilinear $\mathrm{SL}(V)$-invariant forms on $V^{n^2}$, with
$(s.t)(v_1,\dots,v_{n^2}):=t(v_{s(1)},\dots,v_{s(n^2)})$. By Schur--Weyl duality, $V^{\otimes n^2}=\bigoplus_{\ell(\mu)\le n}S_\mu(V)\otimes S^\mu$,
and $S_\mu(V)$ has an $\mathrm{SL}(V)$-invariant only if $\mu$ is a rectangle with $n$ rows, so $\mathsf{T}_V\cong(S^R)^*\cong S^R$ ($S_m$-modules are
self-dual); fix an $S_{n^2}$-isomorphism $\theta\colon S^R\to\mathsf{T}_V$. The space $\mathcal{M}$ of multilinear invariant functions
$F(X_1,\dots,X_{n^2})$ of $n^2$ matrices is $\mathsf{T}_V\otimes\mathsf{T}_V$, determined by the values at rank-one arguments $u_i\otimes y_i$.
It carries the diagonal action $(s.F)(X_1,\dots)=F(X_{s(1)},\dots)$ and the action on the second factor,
$(s*F)(u_1\otimes y_1,\dots)=F(u_1\otimes y_{s(1)},\dots)$. Put $\Theta(vw^T):=\theta(v)\otimes\theta(w)$ for $v,w\in S^R$. As $\rho_R$ is orthogonal,
$\Theta(\operatorname{Ad}(s)Z)=s.\Theta(Z)$ and $\Theta(Z\rho_R(s))=s^{-1}*\Theta(Z)$; for the central idempotents $e_\mu$ of $F[S_O]$ (which are inverse-closed),
$\Theta(Z\rho_R(e_\mu))=e_\mu*\Theta(Z)$.

\emph{Step 2 (outer blocks).} Let $Y$ be twisted ($\operatorname{Ad}(u)Y=\sgn(u)Y$, $u\in S_O$) and $F:=\Theta(Y)$; then $F$ is alternating
in its three outer arguments, a linear form on $\Lambda^3W$, $W:=V\otimes V$, for fixed inner arguments $X_I$. By Schur--Weyl duality on the
three slots, $\Lambda^3W=\bigoplus_{\alpha\vdash3}S_\alpha V\otimes S_{\alpha'}V$, and $e_\mu$ acting on the second factor projects onto the
summand $S_{\mu'}V\otimes S_\mu V$. The summand $\mathrm{Sym}^3V\otimes\Lambda^3V$ ($\mu=(1,1,1)$) is spanned by the antisymmetrizations of
$(u\otimes y_1)\otimes(u\otimes y_2)\otimes(u\otimes y_3)$, which are $u^{\otimes3}\otimes(y_1\wedge y_2\wedge y_3)$; similarly for
$\Lambda^3V\otimes\mathrm{Sym}^3V$. Hence $Y\rho_R(e_{(1,1,1)})=0$ if and only if $F(X_I;uy_1^T,uy_2^T,uy_3^T)=0$ for all $X_I,u,y$, and
$Y\rho_R(e_{(3)})=0$ if and only if $F(X_I;y_1u^T,y_2u^T,y_3u^T)=0$.

\emph{Step 3 (polynomials).} Let $G_1,G_2,G_3$ be consecutive groups of slots of sizes $\tau_1,\tau_2,\tau_3$, and $w_\tau\ne0$ a vector of
$S^\tau$ fixed by $S_{G_1}\times S_{G_2}\times S_{G_3}$ (a line, by Young's rule). For $\tilde x\in\operatorname{Hom}_{S_{n^2}}(S^\tau,\mathcal{M})$ let
$f_{\tilde x}(P_1,P_2,P_3):=\tilde x(w_\tau)(P_1,\dots,P_1,P_2,\dots,P_2,P_3,\dots,P_3)$, with $P_a$ in the slots of $G_a$. This is invariant and of
multidegree $\tau$. It is a highest weight vector: as $\tilde x(w_\tau)$ is symmetric in the slots of $G_2$, the coefficient of $t^\ell$ in
$f_{\tilde x}(P_1,P_2+tP_1,P_3)$ is $\binom{\tau_2}{\ell}$ times the restitution of $\tilde x(w_\ell)$, where $w_\ell$ is the average of $w_\tau$ over a
Young subgroup of type $(\tau_1+\ell,\tau_2-\ell,\tau_3)$, whose sorted type strictly dominates $\tau$ for $\ell\ge1$; by Young's rule $w_\ell=0$.
The other two operators are the same (with $\binom{\tau_3}{\ell}$). The map $\tilde x\mapsto f_{\tilde x}$ is
injective (polarization recovers $\tilde x(w_\tau)$, which generates). By the Cauchy formula the invariant polynomials of degree $n^2$ form
$\bigoplus_\tau S_\tau(M_n^*)^{\mathrm{SL}\times\mathrm{SL}}\otimes S_\tau(\mathbb{C}^3)$ (over the $\tau$ with at most three rows), and
$\dim S_\tau(V\otimes V)^{\mathrm{SL}\times\mathrm{SL}}=g(\tau,R,R)$; so $\dim\mathrm{Pol}_\tau=g(R,R,\tau)=\dim\operatorname{Hom}(S^\tau,\mathcal{M})$, and
the map is a bijection.

\emph{Step 4 (the twist and the tests).} As $S^\tau\cong S^{\kappa^{+3}}\otimes\sgn$, fix $\epsilon\colon S^\tau\to S^{\kappa^{+3}}$ with
$\epsilon(sw)=\sgn(s)s\epsilon(w)$ and put $\tilde x:=\Theta\circ\Gamma_R^{-1}\circ x\circ\epsilon$ for $x\in\operatorname{Mult}(\kappa^{+3})$, with $\Gamma_R$
the invertible operator of ($\Gamma$) in Section~\ref{sec:B}. From $\Gamma_R\rho_R(s)=\sgn(s)\rho_R(s)\Gamma_R$ we get
$\rho_R(s)\Gamma_R^{-1}=\sgn(s)\Gamma_R^{-1}\rho_R(s)$, so $\Gamma_R^{-1}\operatorname{Ad}(s)Z=\sgn(s)\operatorname{Ad}(s)\Gamma_R^{-1}Z$, and $x\mapsto\tilde x$ is an isomorphism onto
$\operatorname{Hom}_{S_{n^2}}(S^\tau,\mathcal{M})$; with Step~3 this is the isomorphism of the theorem. Under $\epsilon$ the vectors $v$ of
Corollary~\ref{cor:casimir}(b) become the $\kappa'\boxtimes\sgn$ component of $\Res_{S_I\times S_O}S^\tau$, which by Pieri's rule is the whole
$S_O$-sign part (as $\tau$ has three rows, $\kappa'$ is the only $\mu$ with $\tau/\mu$ a vertical strip of three cells). So, by
Corollary~\ref{cor:casimir}(b) (with $\nu'=(3),(1,1,1)$) and Step~2, $x\in X_\nu$ if and only if $\tilde x(w)$ vanishes at the outer
arguments $(uy_a^T)$ and $(y_au^T)$ for every $w$ in the $S_O$-sign part of $S^\tau$. This condition is the same for every three-element set
of slots in place of $O$ (by equivariance); take $O'$ to consist of the first slot of each $G_a$. By multilinearity and the symmetry of
$\tilde x(w_\tau)$ in each group,
\[
\Omega_uf_{\tilde x}(P)=\tau_1\tau_2\tau_3\,\tilde x(w')\bigl(P_1,\dots,P_3;\,uy_1^T,uy_2^T,uy_3^T\bigr),\qquad
w':=\textstyle\sum_{s\in S_{O'}}\sgn(s)\,s\,w_\tau ,
\]
with the $P_a$ in the slots $G_a\setminus O'$, and likewise for (S2). The vector $w'$ lies in the $S_{O'}$-sign part. So $x\in X_\nu$ gives (S1)
and (S2). Conversely, (S1) says that $\tilde x(w')(P,\dots;\,\cdot\,)$ vanishes on $\mathrm{Sym}^3V\otimes\Lambda^3V$. As $\tilde x(w')$ is alternating in
the slots $O'$, the function $e_{(1,1,1)}*\tilde x(w')$, which is $\tilde x(w')$ composed with the sign projector on the second factors of
these slots, sees only $\mathrm{Sym}^3V\otimes\Lambda^3V$ there; it is symmetric in each group $G_a\setminus O'$ and its restitution vanishes, so
it is $0$. The map
$w\mapsto e_{(1,1,1)}*\tilde x(w)$ on the $S_{O'}$-sign part, which is irreducible ($\cong S^{\kappa'}$) for $S_{[n^2]\setminus O'}$, is equivariant (the action $*$ on
the slots $O'$ commutes with permutations of the other slots) and kills $w'$, which is not $0$ by Lemma~\ref{lem:lemmaA}; so it is $0$. The same holds for $e_{(3)}$ with (S2), and $x\in X_\nu$.
\end{proof}

\begin{lemma}\label{lem:lemmaA}
The vector $w'$ in the proof of Theorem~\ref{thm:matrixpair} is not $0$.
\end{lemma}

\begin{proof}
Realize $S^\tau$ as the left ideal $F[S_{n^2}]\,a_tb_t$ for the tableau $t$ whose rows are $G_1,G_2,G_3$, with $a_t$ the row symmetrizer and $b_t$
the column antisymmetrizer. Then $a_tb_t$ is fixed by the row group, so $w_\tau$ is a multiple of it, and $O'$ is the first column of $t$ (one cell in each row, as $\tau$ has exactly three rows). For
$s\in S_{O'}\subseteq C_t$, $sa_tb_t=a_{st}\,sb_t=\sgn(s)\,a_{st}b_t$, where $a_{st}=sa_ts^{-1}$. So $w'$ is a multiple of
$\sum_{s\in S_{O'}}a_{st}b_t$. The coefficient of the identity in $a_{st}b_t$ is $\sum_{c\in R_{st}\cap C_t}\sgn(c)$, and $R_{st}\cap C_t=\{e\}$:
such a $c$ fixes every entry $t(i,j)$ with $j\ge2$ (the only entry of row $i$ of $st$ in column $j$ of $t$), and each entry $s(t(i,1))$ (the only
entry of row $i$ of $st$ in the first column). So the coefficient of the identity in $\sum_sa_{st}b_t$ is $6$.
\end{proof}

Which test belongs to which block depends on conventions (exchanging the two factors of $\Theta$, replacing every $P$ by $P^T$, or
multiplying a twisted $Y$ on the left instead of the right exchanges them); the theorem uses both. Only the inclusion of $X_\nu$ in the space cut out by (S1) is used below.

\emph{The chart.} Let $d:=\tau_2+\tau_3\le n$, $(a,b):=(\tau_2,\tau_3)$. For $f\in\mathrm{Pol}_\tau$ put $\varphi_f(A,B):=f(I,A,B)$. On
$\det P_1\ne0$, $f=\det(P_1)^n\varphi_f(P_1^{-1}P_2,P_1^{-1}P_3)$ (write $P_1=cg$ with $g\in\mathrm{SL}_n$ and use homogeneity), so $f\mapsto\varphi_f$
is injective. The function $\varphi_f$ is a polynomial invariant of pairs of matrices under simultaneous conjugation, hence a trace polynomial
\cite{Pr76}; by the highest weight conditions at $P_1=I$ it depends only on the traceless parts of $A$, $B$, and it is killed by
$\mathcal{E}:=A\,\partial/\partial B$ (replace one $B$ by $A$). Write $[d]=\mathsf{A}\sqcup\mathsf{B}$ with $\mathsf{A}=\{1,\dots,a\}$, and for $\sigma\in S_d$ let
$\operatorname{tr}_\sigma:=\prod_{(c_1c_2\cdots)}\tr(X_{c_1}X_{c_2}\cdots)$, the product over the cycles of $\sigma$, with $X_c=A$ for $c\in\mathsf{A}$ and $X_c=B$
otherwise. Then $\varphi_f=\varphi_g:=\sum_\sigma g(\sigma)\operatorname{tr}_\sigma$ for a function $g$ on the derangements of $S_d$ (a fixed point would
give the trace of a traceless matrix), invariant under conjugation by $S_{\mathsf{A}}\times S_{\mathsf{B}}$, and unique for $n\ge d$; and
$\mathcal{E}\varphi_g=0$ if and only if
\[
\text{(HW)}\qquad g+\textstyle\sum_{i\in\mathsf{A}}g^{(i\,j)}=0\quad\text{for every }j\in\mathsf{B},\qquad g^{(i\,j)}(\sigma):=g\bigl((i\,j)\,\sigma\,(i\,j)\bigr),
\]
($\mathcal{E}$ turns one letter $j\in\mathsf{B}$ into $A$; the result is symmetrized over the cosets of $S_{\mathsf{A}}$ in $S_{\mathsf{A}\cup\{j\}}$,
with representatives $e$ and the $(i\,j)$). Let $\mathrm{HW}_{(a,b)}$ be the space of these $g$. For $n\ge d$ the trace monomials without fixed
points are linearly independent on traceless matrices \cite{Ra74,Pr76}, and $f\mapsto g$ is an isomorphism
$\mathrm{Pol}_\tau\cong\mathrm{HW}_{(a,b)}$, with inverse $\det(P_1)^{n-d}\varphi_g\bigl((\operatorname{adj}(P_1)P_2)_0,(\operatorname{adj}(P_1)P_3)_0\bigr)$ ($X_0$ is the traceless part of $X$).

\begin{lemma}[the test in the chart]\label{lem:chartformula}
For $f\in\mathrm{Pol}_\tau$, at $P_1=I$, $P_2=A$, $P_3=B$,
\[
\Omega_uf=\operatorname{Alt}_y\Bigl[D^3\varphi_f[E_1,E_2,E_3]+(n-2)(y_1\cdot u)\,D^2\varphi_f[E_2,E_3]\Bigr],
\]
with $E_1=-(uy_1^TA,\,uy_1^TB)$, $E_2=(uy_2^T,0)$, $E_3=(0,uy_3^T)$, $\varphi_f$ evaluated on traceless parts, and $\operatorname{Alt}_y$ the signed sum
over the permutations of $y_1,y_2,y_3$.
\end{lemma}

\begin{proof}
With $t_a^2=0$: $\det(I+t_1uy_1^T)^n=1+nt_1(y_1\cdot u)$, $(I+t_1uy_1^T)^{-1}=I-t_1uy_1^T$, and
$(I+t_1uy_1^T)^{-1}(A+t_2uy_2^T)=A+t_2uy_2^T-t_1uy_1^TA-t_1t_2(y_1\cdot u)uy_2^T$, and likewise for $B$, $t_3$, $y_3$. The coefficient of
$t_1t_2t_3$ in $\det(P_1)^n\varphi_f(P_1^{-1}P_2,P_1^{-1}P_3)$ is $D^3\varphi_f[E_1,E_2,E_3]-2(y_1\cdot u)D^2\varphi_f[E_2,E_3]+n(y_1\cdot u)D^2\varphi_f[E_2,E_3]$.
\end{proof}

The test at $P_1=I$ is a nonzero multiple of the test at any $P_1$ with $\det P_1\ne0$ (the test is equivariant, and $f$ is homogeneous in
$P_1$), and these $P_1$ are dense; so (S1) holds if and only if it holds at $P_1=I$. Let
\[
\mathcal{Z}(\varphi):=\operatorname{Alt}_y\Bigl[(y_1\cdot u)\,D^2\varphi\bigl[(uy_2^T,0),(0,uy_3^T)\bigr]\Bigr].
\]
The values of the test are combinations of the functions $(\text{a product of traces of words of length}\ge2\text{ in }A,B)\cdot
\det[y_i\cdot w_cu]_{i,c=1,2,3}$, with words $w_1,w_2,w_3$ (one may be empty); these are linearly independent for $n\ge d+1$, apart from the
antisymmetry of the determinant (Schur--Weyl duality in the form of the second fundamental theorem \cite{Pr76}: $F[S_\ell]\to\End(V^{\otimes\ell})$
is injective for $\ell\le n$; then set $u_1=u_2=u_3$ and alternate the $y_i$).

\begin{lemma}\label{lem:powercount}
In the basis $g$ of $\mathrm{HW}_{(a,b)}$ and the functions above, the test (S1) at $P_1=I$ is a matrix $\mathbf{M}(n)=n\,\mathcal{Z}+\mathbf{M}_0+
\mathbf{M}_{-}(n)$, where $\mathbf{M}_0$ does not depend on $n$ and $\mathbf{M}_{-}(n)$ is a combination of negative powers of $n$. Hence, if
$\mathcal{Z}$ is injective on $\mathrm{HW}_{(a,b)}$, then (S1) is injective on $\mathrm{Pol}_\tau$ for all but finitely many $n$.
\end{lemma}

\begin{proof}
The only explicit positive power of $n$ is the factor $n-2$. Each traceless projection $X\mapsto X-\frac{\tr X}{n}I$ brings a factor $1/n$,
and a factor $\tr I=n$ needs a cycle made only of projected letters; as every cycle of $\operatorname{tr}_\sigma$ has length at least $2$, that takes
at least two projections. So the projections never raise the power of $n$. Inside the $(n-2)$-term, the projections of $E_2$ and $E_3$ give a
factor $(y_2\cdot u)$ or $(y_3\cdot u)$, which is symmetric with $(y_1\cdot u)$ under the alternation, so these terms vanish. Hence the coefficient
of $n$ is exactly $\mathcal{Z}$. For the second statement: choose a nonzero maximal minor of $\mathcal{Z}$; the same minor of $\mathbf{M}(n)/n$ is a polynomial in $1/n$
with this constant term, so it vanishes for only finitely many $n$.
\end{proof}

\subsection{Theorem Z-INJ}\label{subsec:zinj}

\begin{theorem}[Z-INJ]\label{thm:zinj}
For $a\ge b\ge1$, $\ker\mathcal{Z}\cap\mathrm{HW}_{(a,b)}=0$, except for $(a,b)=(2,2)$, where it is spanned by $\tr([A,B]^2)$.
\end{theorem}

\begin{proof}
\emph{(a) Fibres.} Fix $i\in\mathsf{A}$ (direction $uy_2^T$) and $j\in\mathsf{B}$ (direction $uy_3^T$) and cut them out of $\operatorname{tr}_\sigma$. The
result is $(y_1\cdot u)(y_2\cdot wu)(y_3\cdot w'u)$ times the other cycles, where $w$ is the segment after $i$ and $w'$ the segment after $j$, each
ending before the next of $i,j$; after the alternation it is $u\wedge wu\wedge w'u$ times the rest, and it is $0$ if $w$ or $w'$ is empty. For
$t=(i\,j)$ the four derangements $\sigma$, $t\sigma$, $\sigma t$, $t\sigma t$ give the same term, with signs $+,+,-,-$, and no other
permutation gives it ($(i\,w)(j\,w')$, $(i\,w\,j\,w')$, $(i\,w'\,j\,w)$, $(i\,w')(j\,w)$). All pairs $(i,j)$ contribute alike, by the invariance
of $g$, and invariants inject into coinvariants. Hence, for one fixed pair and with
$T_t g(\sigma):=g(\sigma)+g(t\sigma)-g(\sigma t)-g(t\sigma t)$,
\[
\mathcal{Z}(\varphi_g)=0\iff T_t g(\sigma)=0\text{ for every derangement }\sigma\text{ with }\sigma(i)\ne j\text{ and }\sigma(j)\ne i .
\]
\emph{(b) A sum identity.} Extend $g$ by $0$ to $S_d$. For every $\sigma$, $\sum_{t\in\mathsf{A}\times\mathsf{B}}[g(t\sigma)-g(\sigma t)]=0$: over all
transpositions the two sums agree, since $\sigma^{-1}t\sigma$ runs over them, and for $t$ inside $\mathsf{A}$ or inside $\mathsf{B}$,
$g(t\sigma)=g(t(\sigma t)t)=g(\sigma t)$ by invariance. With (HW), summed over $j$, $\sum_t g^t=-bg$, so
$\sum_{t\in\mathsf{A}\times\mathsf{B}}T_t g=ab\,g+b\,g=b(a+1)\,g$.

\emph{(c) Locality.} If $\sigma(i)=j$ but $\sigma(j)\ne i$ (or the reverse), then $t\sigma$ and $\sigma t$ have a fixed point, so
$T_t g(\sigma)=g(\sigma)-g(t\sigma t)$. If $(i\,j)$ is a cycle of $\sigma$, then $T_t g(\sigma)=0$. So for $g\in\mathrm{HW}_{(a,b)}$ with
$\mathcal{Z}(\varphi_g)=0$,
\[
b(a+1)\,g=Lg,\qquad (Lg)(\sigma):=\sum_{t\in\operatorname{Adj}(\sigma)}\bigl(g(\sigma)-g(t\sigma t)\bigr),
\]
where $\operatorname{Adj}(\sigma)$ is the set of pairs in $\mathsf{A}\times\mathsf{B}$ adjacent in $\sigma$ in exactly one direction. The relation is
symmetric: if $\sigma(i)=j$ and $\sigma(j)\ne i$, then $\sigma':=t\sigma t$ has $\sigma'(j)=i$ and $\sigma'(i)=\sigma(j)\notin\{i,j\}$. So $L$ is
the Laplacian of a graph on the derangements (possibly with multiple edges, without loops): it exchanges the colours of an adjacent
$\mathsf{A}$--$\mathsf{B}$ pair.

\emph{(d) The bound.} The eigenvalues of a graph Laplacian are at most twice the largest degree, and $|\operatorname{Adj}(\sigma)|\le2b$, because each
letter of $\mathsf{B}$ has only two neighbours on its cycle. So $g\ne0$ needs $b(a+1)\le4b$, that is $a\le3$.

\emph{(e) $a\le3$.} For $a=3$ and $b=1,2,3$ the matrix $b(a+1)I-L$ on all derangements of $S_d$ ($9$, $44$ and $265$ of them) is positive
definite, by an exact $LDL^T$ decomposition over $\mathbb{Q}$ (all pivots positive; the smallest are $4/3$, $15776/5409$, $32472/6277$); so
$Lg=b(a+1)g$ forces $g=0$. For $(1,1)$ the only derangement is $(1\,2)$ and (HW) reads $2g=0$. For $(2,1)$, $g$ is constant on the two
$3$-cycles and (HW) reads $3g=0$. For $(2,2)$, $b(a+1)=6$ is the largest eigenvalue of $L$; $\tr([A,B]^2)$ lies in $\mathrm{HW}_{(2,2)}$ and in
$\ker\mathcal{Z}$, and on the $9$ derangements the kernel in $\mathrm{HW}_{(2,2)}$ (of dimension $2$) is exactly one-dimensional, by exact
computation.
\end{proof}

\begin{remark}\label{rem:zinj}
For $b=1$ there is a second proof. Here $\varphi=\sum_jg_j(p)\tr(A^jB)$ with $p_\ell=\tr A^\ell$, and (HW) reads $\sum_jg_jp_{j+1}=0$. One finds
$\mathcal{Z}(\varphi)=\sum_{j,\ell}\ell\,(\partial g_j/\partial p_\ell)\,[0,\ell-1,j]$, where $[e_1,e_2,e_3]=\det[y_i\cdot A^{e_c}u]$. With
$q_\ell:=g_{\ell-1}$ and $P_\ell:=p_\ell/\ell$, $\mathcal{Z}(\varphi)=0$ says that the form $\sum_\ell q_\ell\,dP_\ell$ is closed, so $q_\ell=\partial Q_0/\partial P_\ell$,
and (HW) gives $0=\sum_\ell q_\ell p_\ell=(a+1)Q_0$ by Euler's identity. The bound in (d) is the standard estimate $\lambda_{\max}\le2\Delta$; the
colour exchange is an exclusion process of the kind studied for the interchange process \cite{CLR10}, of which we use only this bound.
\end{remark}

\subsection{The kernel of $B(n,2)$ to depth $n-1$}\label{subsec:Bdepth}

\begin{theorem}\label{thm:Bdepth}
For every $n\ge4$, every conjugation type of $K_{B(n,2)}$ of depth at most $n-1$ is $(3,1^{N-3})$, and it occurs once.
\end{theorem}

\begin{proof}
Let $t=(s,r)$, $(a,b)=(s+1,r+1)$ and $\tau=(n'^2-|t|-2,s+1,r+1)$ for large $n'$, so that $d=|t|+2\le n'-1$. If $(a,b)\ne(2,2)$, then
$\mathcal{Z}$ is injective on $\mathrm{HW}_{(a,b)}$ by Theorem~\ref{thm:zinj}, so (S1) is injective on $\mathrm{Pol}_\tau$ for all large $n'$
(Lemma~\ref{lem:powercount}), and $r_t(n')=0$ by Theorem~\ref{thm:matrixpair}. For $(a,b)=(2,2)$, that is $t=(1,1)$, the kernel of $\mathcal{Z}$ on
$\mathrm{HW}_{(2,2)}$ has dimension $1$, so the kernel of (S1) has dimension at most $1$ for all large $n'$ (lower semicontinuity of the rank),
and $r_{(1,1)}(n')=1$ by Theorem~\ref{thm:Bwindow}. These are the stable values, so by Lemma~\ref{lem:pertail}(b) $r_t(n)=0$ for $t\ne(1,1)$ and
$r_{(1,1)}(n)=1$ for every $n\ge4$ and $|t|\le n-1$.
\end{proof}

\begin{corollary}\label{cor:Bdeep}
Let $n\ge4$. The copy of $(3,1^{N-3})$ in $K_{B(n,2)}$ meets $U_{B(n,2)}$ only in $0$. Hence $U_{B(n,2)}$ lies in the sum of the isotypic parts of
$K_{B(n,2)}$ of depth at least $n$; in particular $U_{B(n,2)}=0$ if $K_{B(n,2)}$ has no type of depth at least $n$.
\end{corollary}

\begin{proof}
The copy is spanned by the $S_N$-conjugates of $f_W$ (Theorem~\ref{thm:Bwindow}(b) for $n\ge5$; for $n=4$, Theorem~\ref{thm:windowrange}(R2) gives
$\dim K^{[2]}_{B(4,2)}=1$). By Remark~\ref{rem:locality}, $f_W(\sigma)=c\sum_\pi y_W(\pi)\psi_R(\sigma\pi^{-1})$. Let $\sigma$ be an $N$-cycle of $S_I$ and
$\pi$ one of the four-cycles $(o\,o'\,a_1\,a_2)$, $(o\,o'\,a_2\,a_1)$ of $y_W$. Then $\sigma\pi^{-1}$ has exactly $3$ cycles: the third letter of $O$
alone; for $\pi=(o\,o'\,a_1\,a_2)$ the cycle $o'\to o\to\sigma(a_2)\to\dots\to a_1\to o'$, which contains both $o$ and $o'$; and the cycle
$\sigma(a_1)\to\dots\to a_2\to\sigma(a_1)$, which contains no letter of $O$ (for the other four-cycle exchange $a_1$ and $a_2$). As $\psi_R$ vanishes off the class $h(R)$,
which has $n\ne3$ cycles, $f_W$ and all its conjugates vanish on the $N$-cycles. An element of the copy supported on the $N$-cycles is therefore
$0$. Since $U_{B(n,2)}\subseteq K_{B(n,2)}$ is stable under conjugation, its part of type $(3,1^{N-3})$ lies in the copy, so it is $0$, and by
Theorem~\ref{thm:Bdepth} no other type of depth at most $n-1$ is available.
\end{proof}

\begin{remark}[what remains]\label{rem:Bremains}
So, for $n\ge4$, $U_{B(n,2)}=0$, the hypothesis of Theorem~\ref{thm:E}, is proved on every conjugation type of depth at most $n-1$, and it is
open only on the types of depth at least $n$, and, by Corollary~\ref{cor:firstlayer}(b) below, only on those with three columns, and not on those with $\kappa'_3=1$ (Theorem~\ref{thm:Bdepth} and Corollaries~\ref{cor:steptwo} and~\ref{cor:Peven} below), nor on those with $\kappa'_3=2$ (Corollary~\ref{cor:Lthree} below) (for $n\ge6$; it holds for $n=4$ and $n=5$, and fails for $n=3$). For $n=5$ it holds on all types, by $d(5)\le21$
(Subsection~\ref{subsec:bounds}) and Proposition~\ref{prop:criterion}; Theorem~\ref{thm:Bdepth} alone leaves the types of depth at least
$5$ open there; Theorem~\ref{thm:Bfive} below settles them by computation, for $K_{B(5,2)}$ and not only for $U_{B(5,2)}$. The layers must fail somewhere: for $n=3$, $K_{(3,2,1)}$ has the
type $(3,3)$, of depth $4=n+1$. The window method reaches at most depth about $2n-3$:
for $|Q|$ beyond about $2n$ the shapes outside the box are no longer of low degree. The types of depth from about $2n$ to $2N/3$ need another
idea.
\end{remark}

\subsection{The case $n=5$}\label{subsec:Bfive}
For $n=5$ we compute every conjugation type of $K_{B(5,2)}$, including those of depth at least $5$, which Theorem~\ref{thm:Bdepth} does not
reach. Here $B(5,2)=(5,5,5,4,3)$ and $N=22$. By Subsection~\ref{subsec:pertail} the types are the $\kappa$ with $\kappa'=(N-s-r,s,r)$; put
$(a,b):=(s+1,r+1)$, so that $\tau=\kappa'+(1,1,1)=(25-a-b,a,b)$, with $a\ge b\ge1$ and $25-a-b\ge a$. There are $52$ such $\tau$, and
$d:=a+b$ runs from $2$ to $16$; the depth of $\kappa$ is $d-2$.

\begin{theorem}[computer-assisted]\label{thm:Bfive}
$K_{B(5,2)}$ is the single copy of $(3,1^{19})$ spanned by the $S_N$-conjugates of $f_W$.
\end{theorem}

By Corollary~\ref{cor:Bdeep} this gives $U_{B(5,2)}=0$. That is classical ($d(5)\le21$, see Theorem~\ref{thm:E}), so here it is a consistency
check: the block method reaches it without the computation of $d(4)$. The content of the theorem is the kernel itself; a bound on $d(5)$
controls only the part $U_{B(5,2)}$ of $K_{B(5,2)}$.

For a type $\tau$ put $\mathcal{K}(\tau):=\{f\in\mathrm{Pol}_\tau:\text{(S1), (S2)}\}$; by Theorem~\ref{thm:matrixpair} the multiplicity of $\kappa$ in
$K_{B(5,2)}$ is $\dim\mathcal{K}(\tau)$.

\emph{Functions.} Let $\mathcal{F}_{(a,b)}$ be the space of the polynomial functions $\varphi(A,B)$ on $\mathfrak{sl}_5\times\mathfrak{sl}_5$ that are
invariant under simultaneous conjugation and of bidegree $(a,b)$, and $\mathcal{F}^{\mathcal{E}}_{(a,b)}:=\ker\mathcal{E}$, with
$(\mathcal{E}\varphi)(A,B)=\frac{d}{dt}\varphi(A,B+tA)|_{t=0}$. The chart paragraph of Subsection~\ref{subsec:matrixpair} up to the trace
polynomials does not use $d\le n$: for $f\in\mathrm{Pol}_\tau$ the function $\varphi_f(A,B)=f(I,A,B)$, restricted to traceless $A,B$, lies in
$\mathcal{F}^{\mathcal{E}}_{(a,b)}$, $f=\det(P_1)^5\varphi_f\bigl((P_1^{-1}P_2)_0,(P_1^{-1}P_3)_0\bigr)$ on $\det P_1\ne0$, and $f\mapsto\varphi_f$ is
injective. Here $d$ may exceed $5$, where the trace monomials are no longer independent; so we work with the functions themselves.

\emph{Conditions.} Let $f\in\mathcal{K}(\tau)$, $\varphi:=\varphi_f$, and $F(P):=\det(P_1)^5\varphi\bigl((P_1^{-1}P_2)_0,(P_1^{-1}P_3)_0\bigr)$ on
$\det P_1\ne0$. Then:
\begin{enumerate}[leftmargin=*]
\item[(G)] at every $P$ with $\det P_1\ne0$ the tests (S1) and (S2) hold with $F$ in place of $f$ (as $F=f$ near $P$; only the first order in
$t_1$ is used);
\item[(P)] if $d\ge5$: $\varphi\bigl((\operatorname{adj}(P_1)P_2)_0,(\operatorname{adj}(P_1)P_3)_0\bigr)=\det(P_1)^{d-5}f(P)$ for all $P$ (both sides are
polynomials, and they agree on $\det P_1\ne0$, as $P_1^{-1}=\operatorname{adj}(P_1)/\det(P_1)$ and $\varphi$ has total degree $d$); so, if
$d>5$, along every curve $P_1(s)$ with $\det P_1(0)=0$ (exactly) the left side vanishes to order at least $d-5$ at $s=0$.
\end{enumerate}
Both are linear conditions on $\varphi$.

\emph{Exact dimensions.} By Cauchy's formula $\mathbb{C}[M_5]_a=\bigoplus_{\alpha\vdash a,\,\ell(\alpha)\le5}S_\alpha V\otimes S_\alpha V^*$, and by
the Littlewood--Richardson rule, the $\mathrm{GL}_5$-invariants of bidegree $(a,b)$ on $M_5\times M_5$ have dimension
\[
\textstyle f_{\mathfrak{gl}}(a,b)=\sum_{\rho\vdash a,\ \pi\vdash b}\frac1{z_\rho z_\pi}\sum_{\mu\vdash a+b,\ \ell(\mu)\le5}\chi^\mu(\rho\cup\pi)^2 .
\]
As $M_5=\mathfrak{sl}_5\oplus\mathbb{C}I$ and the traces are invariant, the bigraded Hilbert series of the $\dim\mathcal{F}_{(a,b)}$ is
$(1-x)(1-y)$ times that of the $f_{\mathfrak{gl}}(a,b)$. Finally $\mathfrak{gl}_2$ acts on $\bigoplus_{a+b=d}\mathcal{F}_{(a,b)}$ by
polarization, completely reducibly, and for $a\ge b$ the raising operator $\mathcal{E}$ maps $\mathcal{F}_{(a,b)}$ onto $\mathcal{F}_{(a+1,b-1)}$;
so $\operatorname{hw}(a,b):=\dim\mathcal{F}^{\mathcal{E}}_{(a,b)}=\dim\mathcal{F}_{(a,b)}-\dim\mathcal{F}_{(a+1,b-1)}$. These numbers are computed exactly
from characters (Murnaghan--Nakayama), with tests against $n=2$, against Teranishi's Hilbert series for $n=3$ \cite{Te86}, and against the
independence of trace monomials below degree $n+1$.

\emph{Ranks modulo $p$.} Let $T(a,b)$ be the set of trace monomials of bidegree $(a,b)$ (products of traces of cyclic words of length at
least $2$ in $A$, $B$), $\operatorname{ev}\colon\mathbb{Q}^{T(a,b)}\to\mathcal{F}_{(a,b)}$ the evaluation, $\mathcal{E}_{\mathrm{f}}\colon
\mathbb{Q}^{T(a,b)}\to\mathbb{Q}^{T(a+1,b-1)}$ the formal operator (replace one $B$ by $A$, summed over the $B$'s), so that
$\operatorname{ev}\circ\mathcal{E}_{\mathrm{f}}=\mathcal{E}\circ\operatorname{ev}$, and $H:=\ker\mathcal{E}_{\mathrm{f}}$. Let $p>5$ be a prime.

\begin{lemma}\label{lem:Bfiverank}
Suppose that (R1) $\mathcal{E}_{\mathrm{f}}$ has rank $|T(a+1,b-1)|$ modulo $p$; (R2) the values of a basis of $H_p:=\ker(\mathcal{E}_{\mathrm{f}}\bmod p)$
at some points of $\mathfrak{sl}_5(\mathbb{F}_p)^2$ have rank $\operatorname{hw}(a,b)$; and (R3) a set of rows, each a condition (G) or (P)
at an $\mathbb{F}_p$-point and computed modulo $p$ as below, has rank $r$ on $H_p$. Then $\dim\mathcal{K}(\tau)\le\operatorname{hw}(a,b)-r$.
\end{lemma}

\begin{proof}
The rank of a $p$-integral matrix can only drop modulo $p$. So (R1) gives $\operatorname{rank}_p\mathcal{E}_{\mathrm{f}}=\operatorname{rank}_{\mathbb{Q}}
\mathcal{E}_{\mathrm{f}}$, $\dim H_p=\dim H$, and $H_p$ is the reduction of the saturated lattice $L:=H\cap\mathbb{Z}_{(p)}^{T(a,b)}$. Lift every
point to a rational point of the same kind: a traceless matrix to a traceless integer matrix; for (G), $P_1$ with $\det P_1\not\equiv0$ to an
integer matrix, so $\det P_1\ne0$; for (P), the curve $P_1(s)=p_0+se$, where the last row of $p_0$ is a combination $r_1\,\mathrm{row}_1+r_2\,\mathrm{row}_2$ of
the first two rows, by lifting the first four rows, $r_1$, $r_2$, $e$, $P_2$, $P_3$ and defining the last row over $\mathbb{Z}$ by the same
combination, so that $\det p_0=0$ exactly. (An entrywise lift of $p_0$ has $\det p_0\ne0$ in general, and there (P) is not a condition.) At
these points every row is a true condition, and the computation uses only ring operations, $1/5$ (traceless parts), the inverse of a
matrix with determinant prime to $p$, the cofactor adjugate, and the interpolation of the expansion in $s$ at $s=1,\dots,5$ (Vandermonde
determinant $288$); all of these are $p$-integral. So the rows of (R3) are the reductions of a $p$-integral matrix $S$ of true conditions, and
$r\le\operatorname{rank}_{\mathbb{Q}}(S|_H)$. In the same way (R2) gives $\operatorname{rank}(\operatorname{ev}|_H)\ge\operatorname{hw}(a,b)$, and as
$\operatorname{ev}(H)\subseteq\mathcal{F}^{\mathcal{E}}_{(a,b)}$, $\operatorname{ev}(H)=\mathcal{F}^{\mathcal{E}}_{(a,b)}$. Each row of $S$ is a linear form in
$\varphi=\operatorname{ev}(h)$, so it vanishes on $\ker(\operatorname{ev}|_H)$, and the solutions of $S$ in $\mathcal{F}^{\mathcal{E}}_{(a,b)}$ form a space of
dimension $\operatorname{hw}(a,b)-\operatorname{rank}_{\mathbb{Q}}(S|_H)\le\operatorname{hw}(a,b)-r$. It contains $\varphi_f$ for every $f\in\mathcal{K}(\tau)$,
and $f\mapsto\varphi_f$ is injective.
\end{proof}

Nothing random enters the conclusion: bad points can only lower $r$. The first fundamental theorem for matrix invariants is not needed, as
(R2) gives $\operatorname{ev}(H)=\mathcal{F}^{\mathcal{E}}_{(a,b)}$ directly.

\begin{proof}[Proof of Theorem~\ref{thm:Bfive}]
With $p=33554393$ and the rows (G) and (P) (for (P), the coefficients of $s^0,\dots,s^{d-6}$) at random points, (R1) and (R2) hold for all
$52$ types, and Lemma~\ref{lem:Bfiverank} gives $\dim\mathcal{K}(\tau)=0$ for every $\tau$ except $\tau=(21,2,2)$, where it gives
$\dim\mathcal{K}(\tau)\le1$. This $\tau$ is $\kappa=(3,1^{19})$, which occurs in $K_{B(5,2)}$ exactly once, in the copy generated by $f_W$
(Theorem~\ref{thm:Bwindow}(b)).
\end{proof}

\begin{remark}[checks]\label{rem:Bfivechecks}
(a) The values $\operatorname{hw}(a,b)$ go up to $590$, at $(a,b)=(9,7)$. The rows (P) alone cut $\mathcal{F}^{\mathcal{E}}_{(a,b)}$ down to
exactly $g(R,R,\tau)=\dim\mathrm{Pol}_\tau$ on every type, a check of Theorem~\ref{thm:matrixpair}.
(b) The same program finds, for $n=3$, the bound $1$ exactly at the two types $(3,1,1,1)$ and $(3,3)$ of $K_{(3,2,1)}$, both of which occur (the
example after Corollary~\ref{cor:casimir}), and $0$ elsewhere; for $n=4$ it finds only $(3,1^{10})$ (Remark~\ref{rem:Bwindowsmall}).
(c) An independent program, by another method (one weight of $\mathrm{GL}_3$, $(9,8,8)$, which occurs in all $52$ types, a determinantal basis, and
the tests only at points with $P_1=I+t_1uy^T$, so with no rows (P)), gives the theorem again; this is a second complete certificate. An
exact rational re-implementation of the first program on $8$ of the $52$ types gives the same bounds; it is a partial check.
(d) Two more runs of the first program, with the chart form of the tests (Lemma~\ref{lem:chartformula}), with and without the rows (P), agree
with it type by type on the types they cover.
\end{remark}

\subsection{The pencil and the rectangle problem}\label{subsec:pencil}
In this subsection $F=\mathbb{C}$. The test (S1) at $P_1=I$ has an exact form in which $n$ appears explicitly only as the exponent of
$\det(P_1)^n$ in the chart (it also appears through the size of the matrices). Letting the exponent vary gives a pencil, and for integer
exponents a family of problems on $n\times s$ rectangles.

Let $\varphi$ be a polynomial on $\mathfrak{sl}_n\times\mathfrak{sl}_n$, invariant under simultaneous conjugation, of bidegree $(a,b)$, $d:=a+b$,
and put $\tilde\varphi(X,Y):=\varphi(X_0,Y_0)$ on $M_n\times M_n$. For $s\in\mathbb{C}$ let
\[
f_s(P_1,P_2,P_3):=\det(P_1)^s\,\tilde\varphi\bigl(P_1^{-1}P_2,P_1^{-1}P_3\bigr)
\]
near $P_1=I$ (for $s\in\mathbb{Z}$ a rational function on $\det P_1\ne0$); for $s=n$ this is the chart of Subsection~\ref{subsec:matrixpair}.
At a base point $(A_2,A_3)\in M_n^2$ put $\beta(X,Y):=\partial_{A_2}[X]\,\partial_{A_3}[Y]\,\tilde\varphi$ (the coefficient of $\epsilon_1\epsilon_2$ in
$\tilde\varphi(A_2+\epsilon_1X,A_3+\epsilon_2Y)$), $\omega(X,Y):=\beta(X,Y)-\beta(Y,X)$,
\[
\Omega f_s(B_1,B_2,B_3):=\sum_{\sigma\in S_3}\sgn(\sigma)\,[t_1t_2t_3]\,f_s\bigl(I+t_1B_{\sigma(1)},A_2+t_2B_{\sigma(2)},A_3+t_3B_{\sigma(3)}\bigr),
\]
and, writing $\hat B_i$ for the other two of $B_1,B_2,B_3$ in their order, $W\circ X:=\frac12(WX+XW)$ and $J(W):=(W\circ A_2,W\circ A_3)$,
\[
(\tr\wedge\omega)(B_1,B_2,B_3):=\sum_i(-1)^{i-1}\tr(B_i)\,\omega(\hat B_i),\qquad
(\mathfrak{L}\omega)(B_1,B_2,B_3):=\sum_i(-1)^{i-1}D_{J(B_i)}\,\omega(\hat B_i),
\]
where $D_V$ is the derivative in the base point along $V$, with the arguments $\hat B_i$ fixed.

\begin{lemma}[identity J]\label{lem:identityJ}
For every $s\in\mathbb{C}$, every base point and all $B_1,B_2,B_3\in M_n$: $\Omega f_s=s\,(\tr\wedge\omega)-\mathfrak{L}\omega$.
\end{lemma}

\begin{proof}
Modulo $t_a^2$: $\det(I+t_1X_1)^s=1+st_1\tr X_1$, $(I+t_1X_1)^{-1}=I-t_1X_1$, and $(I+t_1X_1)^{-1}(A_2+t_2X_2)=A_2+t_2X_2-t_1X_1A_2-t_1t_2X_1X_2$, and
likewise for $A_3$, $t_3$, $X_3$. So the coefficient of $t_1t_2t_3$ in $f_s(I+t_1X_1,A_2+t_2X_2,A_3+t_3X_3)$ is
$s\tr(X_1)\beta(X_2,X_3)-D_{L(X_1)}\beta(X_2,X_3)-\beta(X_1X_2,X_3)-\beta(X_2,X_1X_3)$, with $L(W):=(WA_2,WA_3)$. Alternating the first term
gives $s(\tr\wedge\omega)$. Write $L(W)=J(W)+\frac12C(W)$ with $C(W):=([W,A_2],[W,A_3])$; the $J$-part alternates to $-\mathfrak{L}\omega$.
Differentiating the conjugation invariance $\beta_{gAg^{-1}}(gXg^{-1},gYg^{-1})=\beta_A(X,Y)$ at $g=\exp(\epsilon W)$ gives
$D_{C(W)}\beta(X,Y)=-\beta([W,X],Y)-\beta(X,[W,Y])$. In the alternation, $\beta(X_1X_2,X_3)$ may be replaced by $\frac12\beta([X_1,X_2],X_3)$
(exchange $X_1$, $X_2$) and $\beta(X_2,X_1X_3)$ by $\frac12\beta(X_2,[X_1,X_3])$ (exchange $X_1$, $X_3$); with the previous identity the
$C$-part and these two terms cancel.
\end{proof}

\begin{corollary}[the pencil]\label{cor:pencil}
Put $\mathcal{Z}(\varphi):=\tr\wedge\omega$ and $\mathcal{J}(\varphi):=\mathfrak{L}\omega$, both at $B_i=uy_i^T$ ($i=1,2,3$).
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\Omega f_s=\lambda\,(\tr\wedge\omega)-\mathfrak{L}_0\omega$ with $\lambda=s-(d-2)/n$, where $\mathfrak{L}_0$ is $\mathfrak{L}$ with every $B_i$
replaced by its traceless part.
\item Let $s\in\mathbb{Z}$. Then $f_s$ satisfies (S1) at every $P$ with $\det P_1\ne0$ if and only if $s\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ for
all base points and all $u,y_1,y_2,y_3$; and it satisfies (S2) there if and only if the same holds for $\varphi^T(X,Y):=\varphi(X^T,Y^T)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) $J(B)=J(B_0)+\frac{\tr B}{n}(A_2,A_3)$, and $\omega$ is homogeneous of degree $d-2$ in the base point, so $\mathfrak{L}\omega=\mathfrak{L}_0\omega+
\frac{d-2}{n}\,\tr\wedge\omega$. (b) For $g,h\in\mathrm{GL}_n$, $f_s(gP)=\det(g)^sf_s(P)$ and $f_s(Ph^T)=\det(h)^sf_s(P)$ (conjugation invariance
of $\tilde\varphi$). Writing $P_1=g$, the test at $P$ is $\det(g)^s$ times the test at $(I,g^{-1}P_2,g^{-1}P_3)$ with $u$ replaced by $g^{-1}u$; and at
$P_1=I$ it is $\Omega f_s(uy_1^T,uy_2^T,uy_3^T)$, which is $s\mathcal{Z}(\varphi)-\mathcal{J}(\varphi)$ by Lemma~\ref{lem:identityJ}. For (S2),
$f_s(P^T)$ is the function $f_s$ built from $\varphi^T$, and (S2) for $f$ is (S1) for $P\mapsto f(P^T)$.
\end{proof}

At rank-one arguments, $\tr\wedge\omega=\operatorname{Alt}_y\bigl[(y_1\cdot u)\,\beta(uy_2^T,uy_3^T)\bigr]$, so $\mathcal{Z}$ is the
operator of Subsection~\ref{subsec:matrixpair}; Theorem~\ref{thm:zinj} describes its kernel on $\mathrm{HW}_{(a,b)}$ in the stable range. At $b=2$ and $a\ge3$, $\mathcal{Z}$ is injective on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ for every $n\ge3$ (Corollary~\ref{cor:Bzinj}). For fixed $n$
and $(a,b)$, $s\mathcal{Z}-\mathcal{J}$ is a linear pencil in $s$ on the invariant functions killed by $\mathcal{E}$, and the test of
Theorem~\ref{thm:matrixpair} is its value at $s=n$, exactly. For integer $s$ the pencil asks the same question for $n\times s$ rectangles:

\emph{The rectangle problem.} For integers $s,n\ge1$ and $\tau\vdash ns$ with at most three rows, let $\mathrm{R}_s(n)_\tau$ be the space of the
polynomials $f$ on $M_n^3$ with $f(gPh^T)=f(P)$ for $g,h\in\mathrm{SL}_n$ that are highest weight vectors of weight $\tau$ for $\mathrm{GL}_3$ (as
in Subsection~\ref{subsec:matrixpair}), and let $\mathrm{K}_s(n)_\tau\subseteq\mathrm{R}_s(n)_\tau$ be the subspace cut out by (S1) and (S2).

\begin{lemma}\label{lem:rectangle}
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\dim\mathrm{R}_s(n)_\tau=g\bigl((s^n),(s^n),\tau\bigr)$, and every $f\in\mathrm{R}_s(n)_\tau$ has degree $s$ in each row and in each column of $P$.
\item $f\mapsto\varphi_f:=f(I,\cdot,\cdot)$ is injective on $\mathrm{R}_s(n)_\tau$; $f=\det(P_1)^s\varphi_f\bigl((P_1^{-1}P_2)_0,(P_1^{-1}P_3)_0\bigr)$ on
$\det P_1\ne0$; and $\varphi_f$ is a conjugation-invariant polynomial in the traceless parts, of bidegree $(\tau_2,\tau_3)$, killed by $\mathcal{E}$.
Conversely, let $\varphi$ be such a polynomial, of bidegree $(a,b)$, $d:=a+b$, with $\tau:=(ns-d,a,b)$ a partition; then $\varphi$ comes from
$\mathrm{R}_s(n)_\tau$ if $d\le s$, and, if $d>s$, if and only if $\det(P_1)^{d-s}$ divides
$\varphi\bigl((\operatorname{adj}(P_1)P_2)_0,(\operatorname{adj}(P_1)P_3)_0\bigr)$. (If $ns-d<a$, no nonzero $\varphi$ of bidegree $(a,b)$ comes from a
highest weight vector.)
\item If $\tau_3\ge1$, then $\mathrm{K}_n(n)_\tau$ is the space of Theorem~\ref{thm:matrixpair}, so the multiplicity of $\kappa=(\tau-(1,1,1))'$ in
$K_{B(n,2)}$ is $\dim\mathrm{K}_n(n)_\tau$. (If $\tau_3=0$, $f$ does not involve $P_3$, and $\mathrm{K}_s(n)_\tau=\mathrm{R}_s(n)_\tau$.)
\item $\dim\mathrm{R}_s(n)_\tau=\dim\mathrm{R}_n(s)_\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By the Cauchy formula for $\mathbb{C}^n\otimes\mathbb{C}^n\otimes\mathbb{C}^3$, an $\mathrm{SL}_n$-invariant in $S_\alpha(\mathbb{C}^n)$ needs
$\alpha=(k^n)$, so the degree is $ns$ and $\alpha=\beta=(s^n)$; the torus of $\mathrm{GL}_n$ acts on that line by $\det^s$. (ii) As in the chart
paragraph of Subsection~\ref{subsec:matrixpair}, with the exponent $s$ in place of $n$ ($f(P_1Q)=\det(P_1)^sf(Q)$ for the left action); the
converse is the identity $\varphi((\operatorname{adj}(P_1)P_2)_0,(\operatorname{adj}(P_1)P_3)_0)=\det(P_1)^{d-s}f(P)$, as (P) in
Subsection~\ref{subsec:Bfive}; a highest weight vector of a weight that is not a partition is $0$. (iii) is the setting of
Theorem~\ref{thm:matrixpair}. (iv) $g(\lambda',\mu',\nu)=g(\lambda,\mu,\nu)$ and $(s^n)'=(n^s)$.
\end{proof}

\begin{theorem}[duality]\label{thm:duality}
For all $n,s\ge1$ and every $\tau$, $\mathrm{K}_s(n)_\tau\cong\mathrm{K}_n(s)_\tau$; the isomorphism exchanges (S1) and (S2).
\end{theorem}

\begin{proof}
Put $m:=ns$, $R:=(s^n)$ and $R':=(n^s)$. Steps 1 and 3 of the proof of Theorem~\ref{thm:matrixpair} do not use that $R$ is a square: the
multilinear $\mathrm{SL}_n$-invariant forms $\mathsf{T}_R$ on $V^{\otimes m}$ form a copy of $S^R$ (the only $\mu\vdash m$ with an
$\mathrm{SL}_n$-invariant in $S_\mu(V)$ is the rectangle with $n$ rows), the multilinear invariant functions of $m$ matrices are
$\mathcal{M}_R=\mathsf{T}_R\otimes\mathsf{T}_R$ (left vectors, right vectors), and $\tilde x\mapsto f_{\tilde x}$ is a bijection
$\operatorname{Hom}_{S_m}(S^\tau,\mathcal{M}_R)\to\mathrm{R}_s(n)_\tau$ (Young's rule for the highest weight conditions, polarization for injectivity,
and $g(R,R,\tau)$ on both sides). If $\tau_3=0$ both tests are empty. Otherwise the coefficient of $t_1t_2t_3$ puts $uy_a^T$ into one slot of each
group, and the alternated $y$'s with the repeated $u$ span $\mathrm{Sym}^3V\otimes\Lambda^3V$ in these slots $O'$; so (S1) says
$(e_{(3)}\otimes e_{(1,1,1)})\cdot\tilde x(w_\tau)=0$ and (S2) says $(e_{(1,1,1)}\otimes e_{(3)})\cdot\tilde x(w_\tau)=0$, with $e_\mu$ the central
idempotents of $F[S_{O'}]$ acting on the first, resp.\ second, factor. Fix $\epsilon\colon\mathsf{T}_R\to\mathsf{T}_{R'}$ with
$\epsilon(\sigma v)=\sgn(\sigma)\sigma\epsilon(v)$ ($S^{R'}\cong S^R\otimes\sgn$) and put $\iota:=\epsilon\otimes\epsilon$. It commutes with the
diagonal action, so $\tilde x\mapsto\iota\circ\tilde x$ is a bijection onto $\operatorname{Hom}_{S_m}(S^\tau,\mathcal{M}_{R'})$ with the same $\tau$ and
$w_\tau$; and on one factor $\epsilon(e_\mu v)=e_{\mu'}\epsilon(v)$. So (S1) for $R$ becomes (S2) for $R'$, and (S2) for $R$ becomes (S1) for $R'$.
\end{proof}

By Theorem~\ref{thm:S12} below, (S1) alone cuts out $\mathrm{K}_s(n)_\tau$ in $\mathrm{R}_s(n)_\tau$.

\begin{proposition}\label{prop:smallsides}
If $s\le2$ or $n\le2$, then $\mathrm{K}_s(n)_\tau=\mathrm{R}_s(n)_\tau$.
\end{proposition}

\begin{proof}
If $s\le2$: after moving $u$ to $e_1$, $f$ has degree $s\le2$ in the entries of the first row (Lemma~\ref{lem:rectangle}(i)), and the coefficient
of $t_1t_2t_3$ is a third derivative in these entries; likewise for the columns and (S2). If $n\le2$: an alternating trilinear form on
$\mathbb{C}^n$ is $0$.
\end{proof}

For a side $3$ there is a classical invariant. Let $(K_a)_{\alpha\beta}:=\varepsilon_{a\alpha\beta}$ ($a,\alpha,\beta\in\{1,2,3\}$) and
$G_K(P):=\det\bigl(\sum_aK_a\otimes P_a\bigr)$, the determinant of the $3n\times3n$ matrix with blocks $\sum_a(K_a)_{\alpha\beta}P_a$. This is the
determinant of the Koszul flattening of the tensor $P\in\mathbb{C}^3\otimes\mathbb{C}^n\otimes\mathbb{C}^n$, that is, Strassen's equation
\cite{Str83,LO13}.

\begin{lemma}\label{lem:GK}
$G_K\in\mathrm{R}_3(n)_{(n,n,n)}$, $G_K(I,A,B)=(-1)^n\det[A,B]$, and $G_K\ne0$ for $n\ge2$.
\end{lemma}

\begin{proof}
$\sum_aK_a\otimes(gP_ah^T)=(I_3\otimes g)(\sum_aK_a\otimes P_a)(I_3\otimes h^T)$. For $x\in\mathrm{GL}_3$ acting on the index $a$, the cross-product
rule $xu\times xv=\det(x)x^{-T}(u\times v)$ gives $\sum_ax_{ab}K_a=\det(x)\,x^{-T}K_bx^{-1}$ (the exponent below is the same for the other convention), so the determinant changes by
$\det(x)^{3n-n-n}=\det(x)^n$: weight $(n,n,n)$. At $P_1=I$ the Schur complement of the block $\bigl(\begin{smallmatrix}0&I\\-I&0\end{smallmatrix}\bigr)$
(determinant $1$) is $-[A,B]$. For $A=\operatorname{diag}(1,2,\dots,n)$ and $B$ the cyclic shift ($Be_i=e_{i+1}$), $[A,B]$ is $B$ times an
invertible diagonal matrix, so $\det[A,B]\ne0$.
\end{proof}

\begin{theorem}\label{thm:GK}
$G_K$ satisfies (S1) and (S2) for every $n$. So $\mathrm{K}_3(n)_{(n,n,n)}\ne0$ for every $n\ge2$, and, by Theorem~\ref{thm:duality},
$\mathrm{K}_s(3)_{(s,s,s)}\ne0$ for every $s\ge2$. For $n=3$, $G_K$ is the type $(3,3)$ of $K_{(3,2,1)}$ (the example after
Corollary~\ref{cor:casimir}): Strassen's invariant of degree $9$.
\end{theorem}

\begin{proof}
At $u=e_1$, by Cauchy--Binet, (S1) says $D_{1,J}G_K=0$ for every set $J=\{j_1<j_2<j_3\}$ of columns, where
$D_{1,J}:=\det[\partial/\partial(P_a)_{1j_b}]_{a,b}$; this suffices, as $G_K$ is left $\mathrm{SL}_n$-invariant. The first rows of $P_1,P_2,P_3$ enter
only the three rows $(\alpha,1)$ of the block matrix, with entry $(e_\beta\times x_j)_\alpha$ in column $(\beta,j)$, where
$x_j:=((P_1)_{1j},(P_2)_{1j},(P_3)_{1j})$. In the Laplace expansion along these three rows the complementary minors do not involve the first
rows, so $D_{1,J}G_K$ is a combination of the values $F(e_{\beta_1},e_{\beta_2},e_{\beta_3};e_1,e_2,e_3)$ of
\[
F(a,b,c;x,y,z):=\textstyle\sum_{\pi\in S_3}\sgn(\pi)\det[a\times x_{\pi(1)},\,b\times x_{\pi(2)},\,c\times x_{\pi(3)}],\qquad(x_1,x_2,x_3):=(x,y,z).
\]
$F$ is invariant under $\mathrm{SL}_3$ acting on all six vectors, alternating in $(x,y,z)$ and symmetric in $(a,b,c)$. So
$F=\det(x,y,z)\,\gamma(a,b,c)$ with $\gamma$ an $\mathrm{SL}_3$-invariant trilinear form, hence a multiple of $\det$, which is alternating; as
$\gamma$ is symmetric, $\gamma=0$. For (S2): $K_a^T=-K_a$ gives $G_K(P^T)=(-1)^{3n}G_K(P)$, and (S2) for $G_K$ is (S1) for $P\mapsto G_K(P^T)$. The statement for
$\mathrm{K}_s(3)$ follows by Theorem~\ref{thm:duality} applied to $G_K$ for $s\times s$ matrices. For $n=3$, $\tau=(3,3,3)$ is
$\kappa=(2,2,2)'=(3,3)$, and by Lemma~\ref{lem:rectangle}(iii) and that example the multiplicity of $(3,3)$ in $K_{(3,2,1)}$ is $1$.
\end{proof}

\begin{theorem}\label{thm:pencil22}
Let $n\ge3$, $c:=\tr([A,B]^2)$ and $G:=\langle A,A\rangle\langle B,B\rangle-\langle A,B\rangle^2$ with $\langle X,Y\rangle:=\tr(X_0Y_0)$. For every
$\kappa\in\mathbb{C}$ the kernel of $\kappa\mathcal{Z}-\mathcal{J}$ on the invariant functions of bidegree $(2,2)$ killed by $\mathcal{E}$, which
are $\operatorname{span}\{c,G\}$, is the line spanned by $(n\kappa-2)\,c+2n\,G$. Hence, for every $s\ge4$, $\dim\mathrm{K}_s(n)_{(ns-4,2,2)}=1$; at
$s=n\ge4$ the line is the type $(3,1^{N-3})$ of $K_{B(n,2)}$.
\end{theorem}

\begin{proof}
Fix a base point $(A_2,A_3)$ and $B_i=uy_i^T$, and put $a_i:=y_i\cdot u$, $p_i:=y_i^TA_2u$, $q_i:=y_i^TA_3u$, $c_i:=y_i^TCu$ with
$C:=[A_2,A_3]$, and $D:=\det(a,p,q)$ (rows $a,p,q$). For row vectors $x,v,w$, $\sum_i(-1)^{i-1}x_i(v_jw_k-v_kw_j)=\det(x,v,w)$, with $(j,k)$ the
complement of $i$ in increasing order. For $c$: $\beta(X,Y)=2\tr([A_2,Y][X,A_3])+2\tr(C[X,Y])$, and at $X=B_j$, $Y=B_k$ one finds
$\omega(B_j,B_k)=6(a_jc_k-a_kc_j)$ at every base point; so $\mathcal{Z}(c)=6\det(a,a,c)=0$. Differentiating along $J(B_i)$, with
$D_{J(B)}C=\frac12(BC+CB)+A_2BA_3-A_3BA_2$, so that $y_k^T(D_{J(B_i)}C)u=\frac12(a_kc_i+c_ka_i)+p_kq_i-q_kp_i$, and alternating:
$\mathcal{J}(c)=6[\frac12\det(a,a,c)+\det(q,a,p)-\det(p,a,q)]=12D$. For $G$: $\omega(X,Y)=6(\langle A_2,X\rangle\langle A_3,Y\rangle-\langle
A_2,Y\rangle\langle A_3,X\rangle)$; with $p'_j:=\langle A_2,B_j\rangle=p_j-\frac{\tr A_2}{n}a_j$ and $q'_j$ likewise, $\mathcal{Z}(G)=6\det(a,p',q')=6D$,
and, as $\langle B_i\circ A_2,B_j\rangle=\frac12(p_ia_j+a_ip_j)-p_ia_j/n$, alternating gives $\mathcal{J}(G)=12D/n$. So
$(\kappa\mathcal{Z}-\mathcal{J})(xc+yG)=D\bigl(-12x+(6\kappa-12/n)y\bigr)$, which vanishes identically if and only if $x:y=(n\kappa-2):2n$, as $D$ is not
identically $0$ for $n\ge3$. The functions $c$ and $G$ are killed by $\mathcal{E}$ and are independent ($\mathcal{Z}(c)=0\ne\mathcal{Z}(G)$), and the
space of these functions has dimension $2$ (for $n\ge4$, four independent trace monomials of bidegree $(2,2)$ and two of bidegree
$(3,1)$, onto which $\mathcal{E}$ maps; for $n=3$ by an exact count). For $s\ge4=d$ every such $\varphi$ gives $f_s\in\mathrm{R}_s(n)_{(ns-4,2,2)}$
(Lemma~\ref{lem:rectangle}(ii)), and $c^T=c$, $G^T=G$, so Corollary~\ref{cor:pencil}(b) gives the line for (S1) and for (S2). At $s=n\ge4$ it is the
type $(3,1^{N-3})$ by Lemma~\ref{lem:rectangle}(iii).
\end{proof}

At $s=n\ge5$ this is the multiplicity $1$ of Theorem~\ref{thm:Bwindow}(b), by another route, and it covers $n=4$ as well.

\begin{remark}[computations]\label{rem:pencilcomp}
The following are computer-assisted (exact computations modulo primes; where they are ranks, they bound dimensions from above as in
Lemma~\ref{lem:Bfiverank}), and are not used in any proof. (a) $\mathrm{K}_4(4)$ and $\mathrm{K}_5(5)$ (Remark~\ref{rem:Bwindowsmall}, Theorem~\ref{thm:Bfive}) and
$\mathrm{K}_5(4)\cong\mathrm{K}_4(5)$ (one weight space $(7,7,6)$, which occurs in every type) have, in three-row weights, only the type
$(ns-4,2,2)$. (b) Theorem~\ref{thm:duality} was found from type-by-type computations for $(n,s)=(3,4)$, $(3,6)$ and $(3,5)$ (at $(5,5)$) and their
duals, and agrees with later ones for $(4,5)$ and $(5,4)$. (c) $G_K$ passes (S1) and (S2) in direct computations from the $3n\times3n$ determinant for $n=3,\dots,6$ (by a second
program for $n=3,4,5$). (d) For $n=3,\dots,7$ (all bidegrees with $d\le12$ for $n\le5$; $15$ bidegrees with $d\le11$ at $n=6$; $4$ with $d\le8$ at $n=7$), the rational
values of $s$ at which $s\mathcal{Z}-\mathcal{J}$ has a kernel on all functions killed by $\mathcal{E}$ were computed (one-sided: a true value
of small height is not missed): no integer $s\ge4$ occurs outside $(a,b)=(2,2)$ for
$n\ge4$, and the integers $s\ge4$ at $n=3$ are the side-$3$ values of Theorem~\ref{thm:GK}. (e) In the stable range, at $(a,b)=(4,2)$, $(4,4)$ and $(6,2)$, the kernels at $s=2$ and $s=-2$ are
lines whose coefficients, fitted exactly as rational functions of $n$, are exchanged by $n\mapsto-n$ together with the sign
$(-1)^{\text{number of trace factors}}$ of each trace monomial ($86$ of $86$ coefficients); at $b=2$ this is Theorem~\ref{thm:mirror} with Corollary~\ref{cor:mirror}(ii), for every $a\ge2$ and $n\ge a+6$, and $\kappa=-2$ occurs for every even $a\ge4$ and $n\ge a+6$ (Corollary~\ref{cor:mirrorminus}).
\end{remark}

\subsection{The first layer}\label{subsec:firstlayer}
In this subsection $F=\mathbb{C}$ and $n\ge3$. We show that, when $b=1$, the pencil of Corollary~\ref{cor:pencil} has no eigenvalue other than $(d-2)/n$, for every $n$ and every $a$. Let
$\mathcal{F}_{(a,b)}(n)$ be the space of the functions $\varphi$ of Subsection~\ref{subsec:pencil} (polynomials on $\mathfrak{sl}_n\times\mathfrak{sl}_n$,
invariant under simultaneous conjugation, of bidegree $(a,b)$), and $\mathcal{F}^{\mathcal{E}}_{(a,b)}(n):=\ker\mathcal{E}$, as in
Subsection~\ref{subsec:Bfive} with $n$ in place of $5$. On $\mathbb{C}^n$ we use the vector $\mathbf{1}:=(1,\dots,1)$, the $1$-form
$\eta:=\sum_ldx_l$, the Euler field $\xi:=\sum_lx_l\,\partial/\partial x_l$ and the interior product $\iota_v$ with a vector field $v$; for a
$2$-form $\Theta=\frac12\sum_{m,l}\Theta_{ml}\,dx_m\wedge dx_l$ ($\Theta_{lm}=-\Theta_{ml}$) we write $\Theta(v,w)=\sum_{m,l}\Theta_{ml}v_mw_l$,
$\partial_j\Theta$ for the form whose coefficients are the $\partial\Theta_{ml}/\partial x_j$, and
$(\eta\wedge\Theta)(v_1,v_2,v_3)=\eta(v_1)\Theta(v_2,v_3)-\eta(v_2)\Theta(v_1,v_3)+\eta(v_3)\Theta(v_1,v_2)$.

\begin{lemma}\label{lem:bone}
Let $\varphi\in\mathcal{F}_{(a,1)}(n)$. Then $\tilde\varphi(X,Y)=\tr(h(X)Y)$ for a unique polynomial map $h\colon M_n\to\mathfrak{sl}_n$ that is
equivariant under conjugation, homogeneous of degree $a$, and satisfies $h(X+cI)=h(X)$. For $x\in\mathbb{C}^n$,
$h(\operatorname{diag}(x))=\operatorname{diag}(h_1(x),\dots,h_n(x))$ with polynomials $h_l$, homogeneous of degree $a$, such that $\sum_lh_l=0$
and $h_l(x+c\mathbf{1})=h_l(x)$. Put $\theta:=\sum_lh_l\,dx_l$ and $\Theta:=d\theta$. Then $\mathcal{E}\varphi=0$ if and only if
$\sum_lx_lh_l=0$, that is, $\iota_\xi\theta=0$.
\end{lemma}

\begin{proof}
$h(X)$ is the traceless matrix with $\tr(h(X)Y)=\tilde\varphi(X,Y)$ for all $Y$; it is traceless because $\tilde\varphi$ sees only $Y_0$, and
equivariance, homogeneity and the invariance under $X\mapsto X+cI$ come from those of $\tilde\varphi$. Conjugation by an invertible diagonal
matrix fixes $X=\operatorname{diag}(x)$, hence fixes $h(X)$, so $h(X)$ is diagonal; its entries $h_l$ are polynomials in $x$ with the stated
properties. As $\varphi$ is linear in $Y$, $\mathcal{E}\varphi=0$ means $\varphi(X,X)=0$, that is, $\tilde\varphi(X,X)=\tr(h(X)X)=0$ for all $X$;
by equivariance and density of the diagonalizable matrices this is $\sum_lx_lh_l(x)=0$ for all $x$.
\end{proof}

\begin{proposition}[the test in eigenvalue coordinates]\label{prop:eigencoords}
Let $\varphi\in\mathcal{F}_{(a,1)}(n)$, take the base point $(A_2,A_3)=(X,Y)$ with $X=\operatorname{diag}(x)$, $x_1,\dots,x_n$ distinct, and $Y$
arbitrary, and let $B_k=uy_k^T$ and $v_k:=(u_ly_{kl})_l\in\mathbb{C}^n$ $(k=1,2,3)$. Then, with the forms evaluated at $x$,
\[
\mathcal{Z}(\varphi)(B_1,B_2,B_3)=(\eta\wedge\Theta)(v_1,v_2,v_3),\qquad\mathcal{J}(\varphi)(B_1,B_2,B_3)=(d^x\Theta)(v_1,v_2,v_3),
\]
where $d^x\Theta:=\sum_jx_j\,dx_j\wedge\partial_j\Theta$.
If every $u_l\ne0$, the triple $(v_1,v_2,v_3)$ runs over all of $(\mathbb{C}^n)^3$ as the $y_k$ vary.
\end{proposition}

\begin{proof}
\emph{Step 1.} Write $U=U_d+[W,X]$ with $U_d$ the diagonal part of $U$ and $W_{ij}=U_{ij}/(x_j-x_i)$ for $i\ne j$, $W_{ii}=0$. Equivariance gives
$Dh[[W,X]]=[W,h(X)]$, and $Dh[U_d]=\operatorname{diag}\bigl(\sum_mU_{mm}\partial_mh_l\bigr)_l$ by Lemma~\ref{lem:bone}. So
\[
\beta(U,V)=\tr(Dh[U]\,V)=\sum_{m,l}(\partial_mh_l)\,U_{mm}V_{ll}+\sum_{i\ne j}h[i,j]\,U_{ij}V_{ji},
\]
with $h[i,j]:=(h_j-h_i)/(x_j-x_i)=h[j,i]$.
These are the divided differences of the Dalecki\u{\i}--Kre\u{\i}n formula, which appear in the Hessians of spectral functions for $h=\nabla f$
\cite{LS01}; here $h$ need not be a gradient, and $\Theta\ne0$ exactly when it is not. The second sum is symmetric in $(U,V)$, so
$\omega(U,V)=\Theta(\operatorname{diag}U,\operatorname{diag}V)$. As $\operatorname{diag}B_k=v_k$ and $\tr B_k=\eta(v_k)$, this gives
$\mathcal{Z}(\varphi)=(\eta\wedge\Theta)(v_1,v_2,v_3)$.

\emph{Step 2.} $\omega$ does not depend on $Y$, so in $J(B)=(B\circ X,B\circ Y)$ only $B\circ X$ acts. For a direction
$\zeta=\zeta_d+[W',X]$ at $X$ ($W'$ built from $\zeta$ as $W$ from $U$ in Step 1), the part $\zeta_d$ moves $X$ along diagonal matrices with distinct entries, where Step 1 applies, and the
conjugation invariance of $\omega$ handles $[W',X]$:
\begin{gather*}
D_\zeta\omega(U,V)=(\partial_{\operatorname{diag}\zeta}\Theta)(\operatorname{diag}U,\operatorname{diag}V)+\Theta(q(\zeta,U),\operatorname{diag}V)
+\Theta(\operatorname{diag}U,q(\zeta,V)),\\
q_l(\zeta,U):=-[W',U]_{ll}=\sum_{j\ne l}\frac{\zeta_{lj}U_{jl}+U_{lj}\zeta_{jl}}{x_l-x_j},
\end{gather*}
with $\partial_w\Theta:=\sum_jw_j\partial_j\Theta$.

\emph{Step 3.} For $\zeta=B_k\circ X$ and $U=B_i$ we have $(B_k\circ X)_{lj}=\frac12(x_l+x_j)u_ly_{kj}$, so
\[
q_l(B_k\circ X,B_i)=\sum_{j\ne l}\tfrac12(x_l+x_j)\,u_lu_j\,\frac{y_{kj}y_{il}+y_{ij}y_{kl}}{x_l-x_j},
\]
which is symmetric in $(k,i)$. Put $g(k,i,j):=\Theta(q(B_k\circ X,B_i),v_j)$. With $(i,j)$ the other two indices in increasing order,
the $q$-part of $\mathcal{J}(\varphi)$ is
\[
\sum_k(-1)^{k-1}\bigl[g(k,i,j)-g(k,j,i)\bigr]=\sum_{\pi\in S_3}\sgn(\pi)\,g(\pi(1),\pi(2),\pi(3)),
\]
and this is $0$, as $g$ is symmetric in its first two arguments.

\emph{Step 4.} $\operatorname{diag}(B_k\circ X)=(x_lv_{kl})_l$, so the rest of $\mathcal{J}(\varphi)$ is
$\sum_k(-1)^{k-1}(\partial_{x\cdot v_k}\Theta)(\hat v_k)=\sum_jx_j\,(dx_j\wedge\partial_j\Theta)(v_1,v_2,v_3)$, where $x\cdot v:=(x_lv_l)_l$
and $\hat v_k$ is the pair of the other two vectors in their order. The last sentence of the proposition holds because $v_{kl}=u_ly_{kl}$.
\end{proof}

\begin{theorem}[the first layer]\label{thm:firstlayer}
Let $n\ge3$, $a\ge1$ and $\kappa\in\mathbb{C}$ with $\kappa\ne(a-1)/n$. If $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,1)}(n)$ satisfies
$\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every base point and for all $u,y_1,y_2,y_3$, then $\varphi=0$. That is, on
$\mathcal{F}^{\mathcal{E}}_{(a,1)}(n)$ the pencil $\kappa\mathcal{Z}-\mathcal{J}$ has no eigenvalue other than $\kappa=(d-2)/n$.
\end{theorem}

\begin{proof}
Let $x$ have distinct coordinates. By Proposition~\ref{prop:eigencoords}, with every $u_l\ne0$, $\kappa\,(\eta\wedge\Theta)=d^x\Theta$ as
$3$-forms at $x$. We contract with $\mathbf{1}$. First, $\iota_{\mathbf{1}}\Theta=0$: by Cartan's formula
$\iota_{\mathbf{1}}d\theta=L_{\mathbf{1}}\theta-d\,\iota_{\mathbf{1}}\theta$, where $L_{\mathbf{1}}\theta=\sum_l(\partial_{\mathbf{1}}h_l)\,dx_l=0$
(the $h_l$ are invariant under $x\mapsto x+c\mathbf{1}$) and $\iota_{\mathbf{1}}\theta=\sum_lh_l=0$. Hence
$\iota_{\mathbf{1}}(\eta\wedge\Theta)=\eta(\mathbf{1})\Theta-\eta\wedge\iota_{\mathbf{1}}\Theta=n\Theta$. Second, as $\mathbf{1}$ is constant,
$\iota_{\mathbf{1}}$ commutes with $\partial_j$, so
$\iota_{\mathbf{1}}(d^x\Theta)=\sum_jx_j\bigl[(\iota_{\mathbf{1}}dx_j)\,\partial_j\Theta-dx_j\wedge\partial_j(\iota_{\mathbf{1}}\Theta)\bigr]
=\sum_jx_j\,\partial_j\Theta=(a-1)\Theta$, since the coefficients of $\Theta$ are homogeneous of degree $a-1$. So $(n\kappa-(a-1))\Theta=0$,
and $\Theta=0$ at $x$, hence everywhere. Now $h_l$ is homogeneous of degree $a$, so $L_\xi\theta=(a+1)\theta$, while Cartan's formula and
Lemma~\ref{lem:bone} give $L_\xi\theta=d\,\iota_\xi\theta+\iota_\xi\Theta=0$. So $\theta=0$: $h$ vanishes on the diagonal matrices, hence, by
equivariance, on the dense set of diagonalizable matrices, so $h=0$ and $\varphi=0$. Finally $d=a+1$, so $(a-1)/n=(d-2)/n$.
\end{proof}

\begin{corollary}\label{cor:firstlayer}
Let $n\ge3$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For every integer $s\ge1$ and every $\tau\vdash ns$ with $\tau_3=1$, $\mathrm{K}_s(n)_\tau=0$.
\item $K_{B(n,2)}$ ($N=n^2-3$) has no conjugation type $\kappa$ with $\kappa'=(N-\sigma,\sigma)$, $\sigma\ge0$, that is, no type with at most two columns; in
the notation of Subsection~\ref{subsec:pertail}, $r_{(\sigma)}(n)=0$ for every $\sigma$. So, by Corollary~\ref{cor:casimir}(a),
every conjugation type of $K_{B(n,2)}$ has exactly three columns.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $f\in\mathrm{K}_s(n)_\tau$ and $a:=\tau_2$. By Lemma~\ref{lem:rectangle}(ii), $\varphi_f\in\mathcal{F}^{\mathcal{E}}_{(a,1)}(n)$ and $f$ is
the function $f_s$ built from $\varphi_f$; by Corollary~\ref{cor:pencil}(b), $s\,\mathcal{Z}(\varphi_f)=\mathcal{J}(\varphi_f)$. If $s=(a-1)/n$,
then $\tau_1=ns-a-1=-2$, which is impossible. So $\varphi_f=0$ by Theorem~\ref{thm:firstlayer}, and $f=0$ by the injectivity in
Lemma~\ref{lem:rectangle}(ii). (b) For $\kappa'=(N-\sigma,\sigma)$ put $\tau:=\kappa'+(1,1,1)=(N-\sigma+1,\sigma+1,1)\vdash n^2$. By
Lemma~\ref{lem:rectangle}(iii) the multiplicity of $\kappa$ in $K_{B(n,2)}$ is $\dim\mathrm{K}_n(n)_\tau$, which is $0$ by (a) with $s=n$.
\end{proof}

\begin{remark}\label{rem:firstlayer}
(1) Theorem~\ref{thm:Bdepth} gives (b) for $\sigma\le n-1$ ($n\ge4$); the new range is $\sigma\ge n$ (for $n=3$, (b) also follows from the example after Corollary~\ref{cor:casimir}). The proof of Theorem~\ref{thm:firstlayer}
works with the exact test at the given $n$, for every $s$, with no expansion in $1/n$ and no condition between $a$ and $n$, so the trace identities
of $n\times n$ matrices never enter. For $n=s=6$, (a) says that the whole column $\tau=(35-a,a,1)$, $1\le a\le17$, of $\mathrm{K}_6(6)$ is $0$;
Theorem~\ref{thm:Bdepth} with Lemma~\ref{lem:rectangle}(iii) covers $a\le6$.

(2) The spaces are not small. By Kostant's theorem \cite{Ko63} the conjugation-equivariant polynomial maps $\mathfrak{sl}_n\to\mathfrak{sl}_n$
form a free module over $\mathbb{C}[\mathfrak{sl}_n]^{\mathrm{SL}_n}=\mathbb{C}[P_2,\dots,P_n]$, $P_m:=\tr(X^m)/m$, and a basis is given by the
gradients $\nabla P_{k+1}=(X^k)_0$, $1\le k\le n-1$ (Vust \cite[Ch.~III, \S2]{Vu74}, Ra\"{\i}s \cite{Rai88}; see \cite[\S2]{PY12}). So
$\varphi=\sum_{k=1}^{n-1}c_k\tr(X^kY)$ with unique $c_k\in\mathbb{C}[P_2,\dots,P_n]$ of weighted degree $a-k$, and $\mathcal{E}\varphi=0$ if and
only if $\sum_kc_k\tr(X^{k+1})=0$. The $\tr(X^{k+1})$ generate the ideal of positive weighted degree, so $(c_k)\mapsto\sum_kc_k\tr(X^{k+1})$ is
onto $\mathbb{C}[P]_{a+1}$, and, with $\mathbb{C}[P]_j$ the part of weighted degree $j$,
\[
\dim\mathcal{F}^{\mathcal{E}}_{(a,1)}(n)=\sum_{k=1}^{n-1}\dim\mathbb{C}[P]_{a-k}-\dim\mathbb{C}[P]_{a+1}.
\] For $n=6$ this is $0$ for $a\le3$ and
$1,1,3,4,6,8,12,14,20,25,31,38,48,56$ for $a=4,\dots,17$.

(3) The contraction with $\mathbf{1}$ is the contraction with a corner $B_1=uy^T$ for which $\operatorname{diag}(B_1)$ is a multiple of
$\mathbf{1}$, that is, $B_1^0\in\operatorname{Im}\operatorname{ad}_X$ at diagonal $X$ with distinct entries. The following coordinate-free statement shows why the
$\mathfrak{L}_0$-part of the test vanishes there.

\emph{Proposition I.} Let $b=1$ ($\varphi$ need not be killed by $\mathcal{E}$), let $(A_2,A_3)=(X,Y)$ be any base point, $W\in M_n$, and $B_1\in M_n$ with $B_1^0=[W,X]$. Then
$(\mathfrak{L}_0\omega)(B_1,B_2,B_3)=0$ for all $B_2,B_3\in M_n$.

\emph{Proof.} (i) $\omega$ depends only on $X$, and only on the traceless parts of its arguments.
(ii) For all $X$, $W$ and $V$, $\omega_X([W,X],V)=0$: conjugation invariance gives $\beta([W,X],V)=-\tilde\varphi(X,[W,V])$; and the function
$X'\mapsto\tilde\varphi(X',[W,X'])$, which is $\tr([X',h(X')]W)$, is identically $0$, so its derivative along $V$ gives $\beta(V,[W,X])=-\tilde\varphi(X,[W,V])$. (iii) $D_{[W',X]}\omega(U,V)=-\omega([W',U],V)-\omega(U,[W',V])$ for
every $W'$ (conjugation invariance; by (i) the $Y$-part of the direction does not matter). (iv) $[W,X]\circ X=\frac12[W,X^2]=[W\circ X,X]$. By (iii) and (iv) the first term of $\mathfrak{L}_0\omega(B_1,B_2,B_3)$ is
$-\omega([W\circ X,B_2],B_3)-\omega(B_2,[W\circ X,B_3])$. In the second, $B_1$ is held fixed while the base point moves to $X'$; by (i) and by
(ii) at $X'$, $\omega_{X'}(B_1,B_3)=\omega_{X'}([W,X-X'],B_3)$, whose derivative at $X'=X$ along $V$ is $-\omega([W,V],B_3)$; with
$V=B_2^0\circ X$ and (ii) again, $-D_{J(B_2^0)}\omega(B_1,B_3)=\omega([W,B_2\circ X],B_3)$. Likewise
$D_{J(B_3^0)}\omega(B_1,B_2)=-\omega([W,B_3\circ X],B_2)$. The sum is $\omega(Q(B_2),B_3)-\omega(Q(B_3),B_2)$ with
$Q(B):=[W,B\circ X]-[W\circ X,B]$, and $2Q(B)=[W,BX+XB]-[WX+XW,B]=[WB+BW,X]$, so $Q(B)=[W\circ B,X]$ and both terms vanish by (ii). $\square$

With Corollary~\ref{cor:pencil}(a) this gives a second proof of Theorem~\ref{thm:firstlayer}: take $X=\operatorname{diag}(x)$ with distinct $x_l$, $u$ with every $u_l\ne0$ (so $u$ is
cyclic for $X$), and $y_*$ with $y_*^TX^ju=\tr(X^j)/n$ ($0\le j\le n-1$); then $\tr B_1=1$ and $B_1^0$ is orthogonal to the centralizer of $X$, so
$B_1^0\in\operatorname{Im}\operatorname{ad}_X$. By Corollary~\ref{cor:pencil}(a) and Proposition~I, the test at $(B_1,B_2,B_3)$ is then $\lambda\,(\tr\wedge\omega)(B_1,B_2,B_3)=\lambda\,\omega(B_2,B_3)$
by (ii), with $\lambda=\kappa-(d-2)/n$, so $\lambda\ne0$ forces $\omega=0$ on all corners, that is, $\Theta=0$ by Step 1 of the proof of
Proposition~\ref{prop:eigencoords}, and $\varphi=0$ as in the proof of Theorem~\ref{thm:firstlayer}.

(4) We do not claim that $\kappa=(d-2)/n$ is an eigenvalue for every $(a,1)$. For $n=3$ its eigenspace is all of
$\mathcal{F}^{\mathcal{E}}_{(a,1)}(3)$: at $\lambda=0$ the test is $-(d^x\Theta-\frac{a-1}{n}\,\eta\wedge\Theta)$ (at diagonal $X$ with distinct entries;
elsewhere by conjugation and density), this $3$-form is killed by $\iota_{\mathbf{1}}$, and $\iota_{\mathbf{1}}$ is injective on $3$-forms on $\mathbb{C}^3$.

(5) (Computations, not used.) Proposition~\ref{prop:eigencoords} agrees with the definition of $\Omega f_s$ in $12$ cases ($(a,n)=(4,3)$, $(4,4)$, $(5,4)$,
four values of $s$ each); Proposition~I in its $\lambda$-form holds in $16$ cases ($n=3,4,5$); and in an independent closed form of the whole test the full
pencil, solved exactly for $n=3,4,5$ and $a=4,\dots,9$, and the pencil tool of Remark~\ref{rem:pencilcomp}, run also on the rows with $b=1$
for $n=6$, $a\le13$ and $n=7$, $a\le12$ ($42$ nonzero rows with $b=1$ for $n=3,\dots,7$ in all), show only the eigenvalue $(d-2)/n$, with $\mathcal{Z}$ injective.
\end{remark}

\subsection{The second layer}\label{subsec:secondlayer}
In this subsection $F=\mathbb{C}$, $n\ge3$ and $b=2$, and we keep the notation of Subsection~\ref{subsec:firstlayer}. We write the test at
diagonal base points in closed form (Propositions~\ref{prop:orderone} and~\ref{prop:orderzero}, the analogues for $b=2$ of
Proposition~\ref{prop:eigencoords}), express the diagonal data of a kernel vector
through its off-diagonal data (Lemma~\ref{lem:elim}), and show that every eigenvalue of the pencil on $\mathcal{F}^{\mathcal{E}}_{(3,2)}(n)$
is $3/n$ or $6/n$, for every $n\ge4$ (Theorem~\ref{thm:secondlayer}). We write $\mu:=n\kappa-a$; so $\mu=0$ is $\kappa=(d-2)/n$, the only possible eigenvalue when $b=1$
(Theorem~\ref{thm:firstlayer}).

\emph{The torus form.} Let $\varphi\in\mathcal{F}_{(a,2)}(n)$. Then $\tilde\varphi(X,Y)=Q_X(Y,Y)$, where $Q_X$ is a symmetric bilinear form on
$M_n$ that is polynomial and homogeneous of degree $a$ in $X$, with $Q_{gXg^{-1}}(gVg^{-1},gV'g^{-1})=Q_X(V,V')$, $Q_{X+cI}=Q_X$ and
$Q_X(I,\cdot)=0$ (as $\tilde\varphi$ sees only $X_0$ and $Y_0$). Let $X=\operatorname{diag}(x)$ with $x_1,\dots,x_n$ distinct, and
$x_{ij}:=x_i-x_j$. Conjugation by invertible diagonal matrices fixes $X$, so only the products $V_{rt}V'_{tr}$ ($r\ne t$) and $V_{rr}V'_{tt}$
occur in $Q_X$:
\begin{equation}\label{eq:Qtorus}
Q_X(V,V')=\sum_{r\ne t}\mathsf{F}_{rt}V_{rt}V'_{tr}+\sum_{r,t}\mathsf{G}_{rt}V_{rr}V'_{tt},
\end{equation}
with $\mathsf{F}_{rt}=\mathsf{F}_{tr}$ and $\mathsf{G}_{rt}=\mathsf{G}_{tr}$ polynomials in $x$, homogeneous of degree $a$ and invariant under
$x\mapsto x+c\mathbf{1}$. $Q_X(I,\cdot)=0$ gives $\mathsf{G}\mathbf{1}=0$. Since $(\mathcal{E}\varphi)(A,B)=\frac{d}{dt}\varphi(A,B+tA)|_{t=0}$
gives $\widetilde{\mathcal{E}\varphi}(X,Y)=2Q_X(X,Y)$, and $Q_X(X,V)=\sum_t(\mathsf{G}x)_tV_{tt}$ at $X=\operatorname{diag}(x)$, we have $\mathcal{E}\varphi=0$ if and only if
$\mathsf{G}x=0$ for all $x$ (by equivariance and density, as in Lemma~\ref{lem:bone}). For $U\in M_n$ write $U=U_d+[W_U,X]$ as in Step~1 of the
proof of Proposition~\ref{prop:eigencoords} ($U_d$ diagonal, $(W_U)_{rt}=U_{rt}/x_{tr}$ for $r\ne t$). Differentiating the equivariance at
$g=\exp(\epsilon W_U)$ gives, for the derivative $D_U$ of $X\mapsto Q_X$ along $U$,
\begin{equation}\label{eq:DQ}
(D_UQ)(V,V')=(\partial_{\operatorname{diag}U}Q)(V,V')-Q([W_U,V],V')-Q(V,[W_U,V']),
\end{equation}
where $\partial_w:=\sum_mw_m\partial_m$ acts on the coefficients $\mathsf{F}_{rt}$, $\mathsf{G}_{rt}$ in \eqref{eq:Qtorus}. (The torus form
and \eqref{eq:DQ} are standard; compare the Dalecki\u{\i}--Kre\u{\i}n formula in Step~1 of the proof of Proposition~\ref{prop:eigencoords}
and \cite{LS01}.) Here $\beta(U,V)=2(D_UQ)(Y,V)$, so the test is linear in $Y$, and it suffices to take $Y=E_{pq}$ ($p\ne q$) and $Y$ diagonal.
We take the corners with $u=\mathbf{1}$, $B_k=\mathbf{1}v_k^T$ ($v_k\in\mathbb{C}^n$), so that $\operatorname{diag}B_k=v_k$ and
$\tr B_k=\eta(v_k)$; we use only these corners, which is enough, as the test is used here only as a necessary condition.

\emph{Notation.} For $r\ne s$ put $\mathsf{H}_{rs}:=x_{rs}\mathsf{F}_{rs}$ (so $\mathsf{H}_{sr}=-\mathsf{H}_{rs}$; $\mathsf{H}_{rr}:=0$) and
$\mathsf{H}_{rwt}:=\mathsf{H}_{rw}+\mathsf{H}_{wt}+\mathsf{H}_{tr}$. For $p\ne q$ let $\psi^{(pq)}:=\sum_{w\ne p}\psi^{(pq)}_w\,dx_w$, where
\begin{gather*}
\psi^{(pq)}_w:=\partial_w\mathsf{F}_{pq}+\frac{\mathsf{G}_{qw}-\mathsf{G}_{pw}}{x_{pq}}+\mathsf{c}^{(pq)}_w\quad(w\notin\{p,q\}),\qquad
\psi^{(pq)}_q:=\partial_q\mathsf{F}_{pq}+\frac{\mathsf{G}_{qq}-\mathsf{G}_{pq}-\mathsf{F}_{pq}}{x_{pq}},\\
\mathsf{c}^{(pq)}_w:=\frac{\mathsf{F}_{qw}-\mathsf{F}_{pq}}{x_{pw}}+\frac{\mathsf{F}_{pw}-\mathsf{F}_{pq}}{x_{wq}}=\frac{\mathsf{H}_{pwq}}{x_{pw}x_{wq}},
\end{gather*}
and $\mathsf{c}^{(pq)}:=\sum_{w\notin\{p,q\}}\mathsf{c}^{(pq)}_w\,dx_w$. For $1\le j\le n$ let $\gamma_j:=\sum_t\mathsf{G}_{jt}\,dx_t$ and
$\Theta_j:=d\gamma_j$, and for a constant $y\in\mathbb{C}^n$ let $\Theta_y:=\sum_jy_j\Theta_j$. As in Subsection~\ref{subsec:firstlayer},
$\partial_m$ acts on forms coefficientwise and $d^x:=\sum_mx_m\,dx_m\wedge\partial_m$. Finally
$\mathsf{a}_r:=\frac12\sum_{m\ne r}\frac{x_r+x_m}{x_{mr}}\,dx_m$, a $1$-form.

\begin{proposition}[the test at $Y=E_{pq}$]\label{prop:orderone}
Let $\varphi\in\mathcal{F}_{(a,2)}(n)$, $X=\operatorname{diag}(x)$ with distinct $x_l$, $Y=E_{pq}$ with $p\ne q$, and $B_k=\mathbf{1}v_k^T$
$(k=1,2,3)$. Then
\[
(\kappa\mathcal{Z}-\mathcal{J})(\varphi)(B_1,B_2,B_3)=2\,(\Psi_{pq}\wedge dx_p)(v_1,v_2,v_3),
\]
where, with $\psi:=\psi^{(pq)}$ and $\delta_m\psi:=(\psi^{(pq)}-\psi^{(pm)})/x_{mq}-(\psi^{(pq)}-\psi^{(mq)})/x_{mp}$,
\[
\Psi_{pq}:=\kappa\,\eta\wedge\psi-x_q\,dx_q\wedge\Bigl(\partial_q\psi-\frac{\psi}{x_{pq}}\Bigr)-\sum_{m\notin\{p,q\}}x_m\,dx_m\wedge(\partial_m\psi-\delta_m\psi)
-\frac{x_p\Theta_p-x_q\Theta_q}{x_{pq}}.
\]
The same holds with every explicit coefficient $x_l$ in $\Psi_{pq}$ (not the arguments of $\mathsf{F}$, $\mathsf{G}$, $\psi$, $\Theta$) replaced
by $x_l+c$, for any $c\in\mathbb{C}$. (The $dx_p$-components of the $1$-forms $\psi^{(\cdot\,\cdot)}$ never matter, as every term is wedged
with $dx_p$.)
\end{proposition}

\begin{proof}
\emph{Step 1 ($\omega$ at $Y=E_{pq}$ and at $Y=E_{jj}$).} We claim that for all $U,V\in M_n$, with $u:=\operatorname{diag}U$ and
$v:=\operatorname{diag}V$,
\begin{gather*}
\tfrac12\,\omega_{E_{pq}}(U,V)=V_{qp}\,\alpha(u)-U_{qp}\,\alpha(v)+\sum_{r\notin\{p,q\}}\mathsf{c}^{(pq)}_r\,(U_{qr}V_{rp}-V_{qr}U_{rp}),\\
\alpha(w):=\partial_w\mathsf{F}_{pq}+\bigl[(\mathsf{G}w)_q-(\mathsf{G}w)_p+\mathsf{F}_{pq}(w_p-w_q)\bigr]/x_{pq},
\end{gather*}
and $\omega_{E_{jj}}(U,V)=2\Theta_j(u,v)$, where $\omega_Y$ is $\omega$ at the base point $(X,Y)$. By \eqref{eq:Qtorus},
$Q(E_{pq},V)=\mathsf{F}_{pq}V_{qp}$, $Q(E_{rq},V)=\mathsf{F}_{rq}V_{qr}$ $(r\ne q)$, $Q(E_{pt},V)=\mathsf{F}_{pt}V_{tp}$ $(t\ne p)$ and
$Q(E_{jj},V)=(\mathsf{G}v)_j$. With $W:=W_U$ we have $[W,E_{pq}]=\sum_rW_{rp}E_{rq}-\sum_tW_{qt}E_{pt}$, so
\begin{gather*}
Q([W,E_{pq}],V)=\sum_{r\notin\{p,q\}}\frac{U_{rp}\mathsf{F}_{rq}V_{qr}}{x_{pr}}-\sum_{t\notin\{p,q\}}\frac{U_{qt}\mathsf{F}_{pt}V_{tp}}{x_{tq}}
+\frac{U_{qp}\bigl((\mathsf{G}v)_q-(\mathsf{G}v)_p\bigr)}{x_{pq}},\\
Q(E_{pq},[W,V])=\mathsf{F}_{pq}[W,V]_{qp}=\mathsf{F}_{pq}\Bigl(\sum_{m\ne q}\frac{U_{qm}V_{mp}}{x_{mq}}-\sum_{m\ne p}\frac{V_{qm}U_{mp}}{x_{pm}}\Bigr),
\end{gather*}
and $(\partial_uQ)(E_{pq},V)=(\partial_u\mathsf{F}_{pq})V_{qp}$. Insert these in \eqref{eq:DQ} and antisymmetrize in $(U,V)$: the
$\mathsf{F}_{rq}$- and $\mathsf{F}_{pt}$-terms give the parts $\mathsf{F}_{qr}/x_{pr}$ and $\mathsf{F}_{pr}/x_{rq}$ of
$\mathsf{c}^{(pq)}_r(U_{qr}V_{rp}-V_{qr}U_{rp})$; the $\mathsf{F}_{pq}$-terms with $m\notin\{p,q\}$ give the rest,
$-\mathsf{F}_{pq}(1/x_{mq}+1/x_{pm})$; and the terms $m=p$ (first sum) and $m=q$ (second sum) give
$\mathsf{F}_{pq}[V_{qp}(u_p-u_q)-U_{qp}(v_p-v_q)]/x_{pq}$. At $Y=E_{jj}$: $[W,E_{jj}]$ is off-diagonal, and
\[
Q([W,E_{jj}],V)=\sum_{r\ne j}\frac{\mathsf{F}_{rj}(U_{rj}V_{jr}+U_{jr}V_{rj})}{x_{jr}},\qquad
Q(E_{jj},[W,V])=\sum_{t,\,m\ne t}\frac{\mathsf{G}_{jt}(U_{tm}V_{mt}+V_{tm}U_{mt})}{x_{mt}}
\]
are symmetric in $(U,V)$; so they cancel in $\omega$, and what is left is $2\sum_{m,t}\partial_m\mathsf{G}_{jt}\,(u_mv_t-v_mu_t)=2\Theta_j(u,v)$.

On corners, $U=\mathbf{1}v^T$ and $V=\mathbf{1}v'^T$ give $U_{rt}=v_t$, $V_{rt}=v'_t$, and Step~1 becomes
$\omega_{E_{pq}}(\mathbf{1}v^T,\mathbf{1}v'^T)=2(\psi^{(pq)}\wedge dx_p)(v,v')$ (the $dx_p$-component of the $1$-form
$\alpha+\mathsf{c}^{(pq)}$ cancels). So $\tr\wedge\omega=2\,\eta\wedge\psi\wedge dx_p$.

\emph{Step 2 (the motion).} Let $B=\mathbf{1}w^T$. Then $(B\circ X)_{rt}=w_t(x_r+x_t)/2$, so $B\circ X=\operatorname{diag}(x\cdot w)+[W'_w,X]$ with
$(W'_w)_{rt}=w_t(x_r+x_t)/(2x_{tr})$ for $r\ne t$. The conjugation invariance of $\omega$, in the base point and the arguments jointly,
and the linearity of $\omega$ in $Y$ give, with $Y'(w):=B\circ Y-[W'_w,Y]$,
\[
D_{J(B)}\omega(U,V)=(\partial_{x\cdot w}\omega)(U,V)+\omega_{Y'(w)}(U,V)-\omega([W'_w,U],V)-\omega(U,[W'_w,V]),
\]
where $\partial_{x\cdot w}$ moves $X$ along diagonal matrices. At $Y=E_{pq}$ a direct computation of the entries gives
\[
Y'(w)=\sum_{r\notin\{p,q\}}w_p\frac{x_r}{x_{rp}}E_{rq}+\sum_{t\notin\{p,q\}}w_t\frac{x_t}{x_{tq}}E_{pt}+\frac{w_p+w_q}2E_{pq}
+\frac{w_p}{x_{pq}}(x_pE_{pp}-x_qE_{qq}).
\]

\emph{Step 3 (the conjugation terms).} Put $\mathsf{a}(w):=(\mathsf{a}_r(w))_r$. Then $W'_w\mathbf{1}=\mathsf{a}(w)$ and
$v^TW'_w=-(w\cdot\mathsf{a}(v))^T$ with $(w\cdot\mathsf{a}(v))_t:=w_t\mathsf{a}_t(v)$, so
$[W'_w,\mathbf{1}v^T]=\mathsf{a}(w)v^T+\mathbf{1}(w\cdot\mathsf{a}(v))^T$. By Step~1 for general $U$, $V$ (the $dx_p$-components again
cancel),
\begin{align*}
&\tfrac12\bigl[\omega(\mathsf{a}(w)v^T,\mathbf{1}v'^T)+\omega(\mathbf{1}v^T,\mathsf{a}(w)v'^T)\bigr]\\
&\qquad=v'_p\bigl[\psi(\mathsf{a}(w)\cdot v)+\mathsf{a}_q(w)\psi(v)\bigr]-v_p\bigl[\psi(\mathsf{a}(w)\cdot v')+\mathsf{a}_q(w)\psi(v')\bigr],\\
&\tfrac12\bigl[\omega(\mathbf{1}(w\cdot\mathsf{a}(v))^T,\mathbf{1}v'^T)+\omega(\mathbf{1}v^T,\mathbf{1}(w\cdot\mathsf{a}(v'))^T)\bigr]\\
&\qquad=v'_p\,\psi(w\cdot\mathsf{a}(v))-v_p\,\psi(w\cdot\mathsf{a}(v'))-w_p\bigl[\mathsf{a}_p(v)\psi(v')-\mathsf{a}_p(v')\psi(v)\bigr].
\end{align*}
Here $\psi(\mathsf{a}(w)\cdot v)+\psi(w\cdot\mathsf{a}(v))=\sum_m\psi_mS_m(w,v)$ with $S_m(w,v):=\mathsf{a}_m(w)v_m+w_m\mathsf{a}_m(v)$, which is
symmetric in $(w,v)$. With $(i,j)$ the other two indices in increasing order, put $g(k,i,j):=(v_j)_p\sum_m\psi_mS_m(v_k,v_i)$; the
corresponding part of $\sum_k(-1)^{k-1}\bigl[\omega([W'_{v_k},B_i],B_j)+\omega(B_i,[W'_{v_k},B_j])\bigr]$ is twice the full alternation of $g$
over $S_3$, which is $0$ as $g$ is symmetric in its first two arguments (as in Step~3 of the proof of Proposition~\ref{prop:eigencoords}). What
is left alternates to $2(\mathsf{a}_q\wedge\psi\wedge dx_p-dx_p\wedge\mathsf{a}_p\wedge\psi)=2(\mathsf{a}_q-\mathsf{a}_p)\wedge\psi\wedge dx_p$.

\emph{Step 4 (assembly).} By Lemma~\ref{lem:identityJ} with $s=\kappa$, $(\kappa\mathcal{Z}-\mathcal{J})(\varphi)=\kappa(\tr\wedge\omega)-\mathfrak{L}\omega$,
and by Step~2, $\mathfrak{L}\omega=\mathrm{(I)}+\mathrm{(II)}-\mathrm{(III)}$ with:
(I) $=\sum_k(-1)^{k-1}(\partial_{x\cdot v_k}\omega)(\hat v_k)=2\sum_mx_m\,dx_m\wedge\partial_m\psi\wedge dx_p$, since the corner formula of Step~1 holds at
every diagonal $X$ with distinct entries and $x\cdot w$ moves $X$ along such matrices;
(II) $=\sum_k(-1)^{k-1}\omega_{Y'(v_k)}(\hat v_k)=\sum_El_E\wedge\omega_E$, where $Y'(w)=\sum_El_E(w)E$; with
$\omega_{E_{rq}}=2\psi^{(rq)}\wedge dx_r$, $\omega_{E_{pt}}=2\psi^{(pt)}\wedge dx_p$ (Step~1 for these pairs) and $\omega_{E_{jj}}=2\Theta_j$ on corners,
\begin{align*}
\tfrac12\mathrm{(II)}={}&\sum_{r\notin\{p,q\}}\frac{x_r}{x_{rp}}\,dx_p\wedge\psi^{(rq)}\wedge dx_r+\sum_{t\notin\{p,q\}}\frac{x_t}{x_{tq}}\,dx_t\wedge\psi^{(pt)}\wedge dx_p\\
&+\frac12\,dx_q\wedge\psi\wedge dx_p+\frac1{x_{pq}}\,dx_p\wedge(x_p\Theta_p-x_q\Theta_q);
\end{align*}
(III) $=2(\mathsf{a}_q-\mathsf{a}_p)\wedge\psi\wedge dx_p$ (Step~3). Now
$\mathsf{a}_q-\mathsf{a}_p=\sum_{m\notin\{p,q\}}x_m\bigl(\frac1{x_{mq}}-\frac1{x_{mp}}\bigr)dx_m+\frac{x_p+x_q}{2x_{pq}}(dx_p+dx_q)$. The
$dx_q$-terms give $-x_q\,dx_q\wedge\partial_q\psi\wedge dx_p-\frac12dx_q\wedge\psi\wedge dx_p+\frac{x_p+x_q}{2x_{pq}}dx_q\wedge\psi\wedge dx_p=
-x_q\,dx_q\wedge(\partial_q\psi-\psi/x_{pq})\wedge dx_p$, and, as $dx_p\wedge\psi^{(mq)}\wedge dx_m=-dx_m\wedge\psi^{(mq)}\wedge dx_p$, the
$dx_m$-terms give $-x_m\,dx_m\wedge(\partial_m\psi-\delta_m\psi)\wedge dx_p$. With $dx_p\wedge\Theta=\Theta\wedge dx_p$ this is the formula.

\emph{Step 5 (the shift).} $f_s(P_1,P_2+cP_1,P_3)=f_s(P_1,P_2,P_3)$, as $P_1^{-1}(P_2+cP_1)=P_1^{-1}P_2+cI$ has the same traceless part. So
$\Omega f_s$ at the base point $(X+cI,Y)$ is $\Omega f_s$ at $(X,Y)$ plus a multiple of $\partial_{P_2}[B_i]\,\partial_{P_2}[B_j]\,\partial_{P_3}[B_k]f_s$,
which is symmetric in $(i,j)$ and dies in the alternation. As $\mathsf{F}$, $\mathsf{G}$, $\psi$ and $\Theta$ are invariant under
$x\mapsto x+c\mathbf{1}$, only the explicit coefficients move, $x_l\mapsto x_l+c$.
\end{proof}

\begin{proposition}[the test at diagonal $Y$]\label{prop:orderzero}
Let $\varphi$, $X$ and $B_k$ be as in Proposition~\ref{prop:orderone}, and $Y=\operatorname{diag}(y)$. Then
\[
\tfrac12(\kappa\mathcal{Z}-\mathcal{J})(\varphi)(B_1,B_2,B_3)=\Bigl(\kappa\,\eta\wedge\Theta_y-d^x\Theta_y-\sum_jy_j\,dx_j\wedge\Theta_j
-\sum_{r\ne t}\varpi_{rt}\,dx_t\wedge\psi^{(rt)}\wedge dx_r\Bigr)(v_1,v_2,v_3),
\]
with $\varpi_{rt}:=(x_ty_r-x_ry_t)/x_{tr}$; and the same holds with every explicit coefficient $x_l$ replaced by $x_l+c$.
\end{proposition}

\begin{proof}
By Step~1 of the previous proof, $\omega_Y=\sum_jy_j\omega_{E_{jj}}$ is $2\Theta_y$ evaluated on the diagonal parts, for all arguments. So
$\tr\wedge\omega=2\,\eta\wedge\Theta_y$ and (I) $=2d^x\Theta_y$. In (III), $\operatorname{diag}[W'_w,\mathbf{1}v^T]=S(w,v)$ is symmetric in
$(w,v)$, so the conjugation terms $\Theta_y(S(v_k,v_i),v_j)$ are symmetric in $(k,i)$ and alternate to $0$. In (II), for $B=\mathbf{1}w^T$ the
matrix $B\circ Y-[W'_w,Y]$ has the off-diagonal entries $w_t\bigl[\frac{y_r+y_t}2-\frac{(x_r+x_t)(y_t-y_r)}{2x_{tr}}\bigr]=w_t\varpi_{rt}$ and
the diagonal entries $w_ty_t$; so $\frac12\mathrm{(II)}=\sum_{r\ne t}\varpi_{rt}\,dx_t\wedge\psi^{(rt)}\wedge dx_r+\sum_ty_t\,dx_t\wedge\Theta_t$.
The shift is Step~5 of the previous proof.
\end{proof}

\begin{lemma}[elimination]\label{lem:elim}
Let $\varphi\in\mathcal{F}_{(a,2)}(n)$ and $X$ as above, $Y=E_{jj}$, and put
\[
R_j:=2\sum_{r\ne j}\bigl[\mathsf{c}^{(rj)}\wedge(dx_r-dx_j)-\mathsf{c}^{(rj)}(\mathbf{1})\,dx_j\wedge dx_r\bigr]
\]
(it involves $\mathsf{F}$ only). Then
\[
(\kappa\mathcal{Z}-\mathcal{J})(\varphi)(\mathbf{1}\mathbf{1}^T,\mathbf{1}v^T,\mathbf{1}v'^T)=2\,(\mu\,\Theta_j-R_j)(v,v').
\]
Hence, if $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ satisfies $\kappa\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every base point and for all
$u,y_1,y_2,y_3$, and $\mu\ne0$, then for all $j\ne t$
\[
\mu\,(a+1)\,\mathsf{G}_{jt}=\frac2{x_{tj}}\sum_{w\notin\{t,j\}}\mathsf{H}_{twj}.
\]
\end{lemma}

\begin{proof}
Evaluating a $3$-form at $(\mathbf{1},v,v')$ is evaluating its contraction $\iota_{\mathbf{1}}$ at $(v,v')$. As in the proof of
Theorem~\ref{thm:firstlayer}, we contract with $\mathbf{1}$, here the shifted form of Proposition~\ref{prop:orderzero} with $c=-x_j$, at $y=e_j$. First, $\iota_{\mathbf{1}}\Theta_j=L_{\mathbf{1}}\gamma_j-d\,\iota_{\mathbf{1}}\gamma_j=0$,
as the $\mathsf{G}_{jt}$ are invariant under $x\mapsto x+c\mathbf{1}$ and $\iota_{\mathbf{1}}\gamma_j=(\mathsf{G}\mathbf{1})_j=0$. So
$\iota_{\mathbf{1}}(\eta\wedge\Theta_j)=n\Theta_j$; the $d^x$-term contracts to $\sum_m(x_m-x_j)\partial_m\Theta_j=(a-1)\Theta_j$, as the
coefficients of $\Theta_j$ are homogeneous of degree $a-1$ and $\sum_m\partial_m\Theta_j=0$ (the same as for the plain form); and
$\iota_{\mathbf{1}}(dx_j\wedge\Theta_j)=\Theta_j$. Together these give $(n\kappa-a)\Theta_j=\mu\Theta_j$. In the last term
$\varpi_{jt}=\varpi_{rj}=1$, all other $\varpi_{rt}$ vanish, and the term is
$-\sum_{r\ne j}dx_r\wedge(\psi^{(jr)}-\psi^{(rj)})\wedge dx_j$. In $\psi^{(jr)}_w-\psi^{(rj)}_w$ ($w\notin\{j,r\}$) the $\partial_w\mathsf{F}$- and
$\mathsf{G}$-parts cancel, and $\mathsf{c}^{(jr)}_w=-\mathsf{c}^{(rj)}_w$ ($\mathsf{H}_{jwr}=-\mathsf{H}_{rwj}$, same denominator); so the term is
$2\sum_rdx_r\wedge\mathsf{c}^{(rj)}\wedge dx_j$, and as $\iota_{\mathbf{1}}(dx_r\wedge\mathsf{c}\wedge dx_j)=\mathsf{c}\wedge(dx_j-dx_r)-\mathsf{c}(\mathbf{1})\,dx_r\wedge dx_j$,
its contraction is $-R_j$. This proves the identity.

For a kernel vector with $\mu\ne0$ it gives $\mu\,d\gamma_j=R_j$ at every $x$ with distinct coordinates. By Cartan's formula,
$\iota_\xi d\gamma_j=L_\xi\gamma_j-d\,\iota_\xi\gamma_j=(a+1)\gamma_j$, as $\iota_\xi\gamma_j=(\mathsf{G}x)_j=0$; and $\iota_\xi d\gamma_j=\iota_{\xi-x_j\mathbf{1}}d\gamma_j$,
as $\iota_{\mathbf{1}}d\gamma_j=0$. So $\mu(a+1)\gamma_j=\iota_{\xi-x_j\mathbf{1}}R_j$. The $dx_t$-component ($t\ne j$) of the right side is
$2\sum_wx_{wj}\bigl(\mathsf{c}^{(tj)}_w-\mathsf{c}^{(wj)}_t\bigr)$, and
$\mathsf{c}^{(tj)}_w-\mathsf{c}^{(wj)}_t=\mathsf{H}_{twj}\bigl(\frac1{x_{tw}x_{wj}}+\frac1{x_{wt}x_{tj}}\bigr)=\frac{\mathsf{H}_{twj}}{x_{wj}x_{tj}}$, which
gives the formula.
\end{proof}

\begin{corollary}[two-point form]\label{cor:twopoint}
Suppose that $\mathsf{F}_{rs}=\mathsf{F}(x_r,x_s)$ for $r\ne s$, where $\mathsf{F}(\zeta,\zeta')$ is a polynomial in $\zeta,\zeta'$ whose
coefficients are polynomials in the power sums of $x$, and put $\mathfrak{h}(\zeta):=\sum_w(\zeta-x_w)\mathsf{F}(\zeta,x_w)$. Then
$\sum_{w\notin\{t,j\}}\mathsf{H}_{twj}=\mathfrak{h}(x_t)-\mathfrak{h}(x_j)-nx_{tj}\mathsf{F}(x_t,x_j)$. So, under the hypotheses of the second
part of Lemma~\ref{lem:elim}, $\mu(a+1)\mathsf{G}_{jt}=2\bigl(\mathfrak{h}[x_j,x_t]-n\mathsf{F}(x_j,x_t)\bigr)$ for $j\ne t$, where
$\mathfrak{h}[\zeta,\zeta']:=(\mathfrak{h}(\zeta)-\mathfrak{h}(\zeta'))/(\zeta-\zeta')$.
\end{corollary}

\begin{proof}
In the sum over all $w$ of $\mathsf{H}_{tw}+\mathsf{H}_{wj}+\mathsf{H}_{jt}$ the terms $w=t$ and $w=j$ vanish; the rest is
$\sum_w\mathsf{H}_{tw}-\sum_w\mathsf{H}_{jw}+n\mathsf{H}_{jt}$, and $\sum_w\mathsf{H}_{tw}=\mathfrak{h}(x_t)$.
\end{proof}

\begin{theorem}[the second layer at $a=3$]\label{thm:secondlayer}
Let $n\ge4$,
\[
\varphi_1:=\tr(A^2)\tr(AB^2)+\tr(A^3)\tr(B^2)-2\tr(A^2B)\tr(AB),\qquad\varphi_2:=\tr(A[A,B]^2)
\]
($A,B\in\mathfrak{sl}_n$). Then $\mathcal{F}^{\mathcal{E}}_{(3,2)}(n)$ has the basis $\varphi_1,\varphi_2$. If $0\ne\varphi\in\mathcal{F}^{\mathcal{E}}_{(3,2)}(n)$ and
$\kappa\in\mathbb{C}$ satisfy $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every base point and for all $u,y_1,y_2,y_3$, then either
$\kappa=3/n$ and $\varphi\in\mathbb{C}\varphi_1$, or $\kappa=6/n$ and $\varphi\in\mathbb{C}(n\varphi_1+6\varphi_2)$. That is, every eigenvalue
of the pencil on $\mathcal{F}^{\mathcal{E}}_{(3,2)}(n)$ has $\mu=n\kappa-3\in\{0,3\}$.
\end{theorem}

\begin{proof}
(a) \emph{The space.} Let $M$ be the span of the formal trace monomials in $A,B$ of degree $5$ without a factor of degree $1$; linear
substitutions of $(A,B)$ make $M$ a polynomial $\mathrm{GL}_2$-module. Its weight space $M_{(3,2)}$ has the basis $\tr(A^3B^2)$,
$\tr(A^2BAB)$, $\tr(A^2B)\tr(AB)$, $\tr(A^2)\tr(AB^2)$, $\tr(A^3)\tr(B^2)$, and $M_{(4,1)}$ the basis $\tr(A^4B)$, $\tr(A^2)\tr(A^2B)$,
$\tr(A^3)\tr(AB)$; so the irreducible module of highest weight $(3,2)$ occurs in $M$ with multiplicity $5-3=2$. Evaluation on
$\mathfrak{sl}_n^2$ is $\mathrm{GL}_2$-equivariant and maps $M$ onto the invariants of degree $5$ (by the first fundamental theorem
\cite{Pr76}, as the monomials with a factor $\tr A$ or $\tr B$ vanish), and $\dim\mathcal{F}^{\mathcal{E}}_{(3,2)}(n)$ is the multiplicity of
that irreducible in the image; so it is at most $2$, for every $n$. Next, $\mathcal{E}\varphi_2=0$ as $[A,B+tA]=[A,B]$, and
$\mathcal{E}\varphi_1=2\tr(A^2)\tr(A^2B)+2\tr(A^3)\tr(AB)-2\tr(A^3)\tr(AB)-2\tr(A^2B)\tr(A^2)=0$. By (b) below, $\mathsf{G}=0$ for
$\varphi_2$, while $\mathsf{F}\ne0$ for $\varphi_2$ and $\mathsf{G}_{13}=-6\ne0$ for $\varphi_1$ at $x=(1,-1,2,-2,0,\dots,0)$ (here $n\ge4$ is used);
so $\varphi_1$, $\varphi_2$ are linearly independent.

(b) \emph{The data.} Write $z_l:=x_l-p_1/n$ with $p_1:=\sum_lx_l$, and $P_k:=\sum_lz_l^k$ (so $P_1=0$); then $\partial_wz_l=\delta_{wl}-1/n$
and $\partial_wP_k=k(z_w^{k-1}-P_{k-1}/n)$. As $X_0=\operatorname{diag}(z)$, the trace monomials give directly, for every $n$ and $r\ne t$:
\begin{gather*}
\varphi_1:\quad\mathsf{F}_{rt}=\tfrac12P_2(z_r+z_t)+P_3,\qquad\mathsf{G}_{rt}=-z_rz_t(z_r+z_t)-P_3/n;\\
\varphi_2:\quad\mathsf{F}_{rt}=-\tfrac12(z_r+z_t)(z_r-z_t)^2,\qquad\mathsf{G}=0.
\end{gather*}
For $\varphi_1$, $\mathsf{H}_{rs}=\mathfrak{h}_1(z_r)-\mathfrak{h}_1(z_s)$ with $\mathfrak{h}_1(u):=\frac12P_2u^2+P_3u$, so $\mathsf{c}=0$. For
$\varphi_2$, $\mathsf{H}_{pwq}=uv(u+v)(3z_w+u-v)$ with $u:=z_p-z_w$, $v:=z_w-z_q$, so $\mathsf{c}^{(pq)}_w=(z_p-z_q)(z_p+z_q+z_w)$. Hence, for
$w\notin\{p,q\}$,
\[
\psi^{(pq)}_w[\varphi_1]=4z_w^2+2z_w(z_p+z_q)-4P_2/n,\qquad\psi^{(pq)}_w[\varphi_2]=(z_p-z_q)^2/n+(z_p-z_q)(z_p+z_q+z_w).
\]

(c) \emph{The rows.} Let $i,l,p,q$ be distinct (so $n\ge4$). As $(\Psi_{pq}\wedge dx_p)(e_p,e_i,e_l)=\Psi_{pq}(e_i,e_l)$, Proposition~\ref{prop:orderone}
in its shifted form with $c=-x_p$ (so that $x_p+c=0$, $x_q+c=-x_{pq}$, and the $\Theta$-term is $-\Theta_q$) gives, for a kernel vector,
\[
\kappa(\psi_l-\psi_i)-x'_i(\nabla_i\psi)_l+x'_l(\nabla_l\psi)_i-(\partial_i\mathsf{G}_{ql}-\partial_l\mathsf{G}_{qi})=0,\qquad
x'_m:=x_m-x_p,\quad\nabla_m:=\partial_m-\delta_m,
\]
with $\psi=\psi^{(pq)}$. We evaluate it at points with $p_1=0$, where $z=x$. Note
$(\nabla_i\psi)_l=\partial_i\psi^{(pq)}_l-(\psi^{(pq)}_l-\psi^{(pi)}_l)/x_{iq}+(\psi^{(pq)}_l-\psi^{(iq)}_l)/x_{ip}$. For $\varphi_1$:
$\partial_i\psi^{(pq)}_l=-(8z_i+12z_l+2z_p+2z_q)/n$, the two difference quotients are both $-2z_l$ and cancel, and
$\partial_i\mathsf{G}_{ql}-\partial_l\mathsf{G}_{qi}=-\frac4n(z_i-z_l)(z_i+z_l+z_q)$; the row is
\[
\Bigl(\frac6n-2\kappa\Bigr)(z_i-z_l)(2z_i+2z_l+z_p+z_q).
\]
For $\varphi_2$: $\partial_i\psi^{(pq)}_l=-3(z_p-z_q)/n$, and $(\nabla_i\psi)_l=(\nabla_l\psi)_i=-\frac6n(z_p-z_q)-(2z_i+2z_l+z_p+z_q)$; the row is
\[
(z_i-z_l)\Bigl[\Bigl(\frac6n-\kappa\Bigr)(z_p-z_q)+(2z_i+2z_l+z_p+z_q)\Bigr].
\]
The power sums $P_2$, $P_3$ cancel in both rows.

(d) \emph{The eigenvalues.} By (a), $\varphi=\alpha\varphi_1+\beta\varphi_2$, and the row is linear in $\varphi$:
\[
(z_i-z_l)\Bigl[\Bigl(\alpha\Bigl(\frac6n-2\kappa\Bigr)+\beta\Bigr)(2z_i+2z_l+z_p+z_q)+\beta\Bigl(\frac6n-\kappa\Bigr)(z_p-z_q)\Bigr]=0
\]
at every point with $p_1=0$ and distinct coordinates. As $z_i\ne z_l$ there, the bracket vanishes on a dense subset of the hyperplane
$p_1=0$, hence on all of it. For $n\ge5$, $z_i,z_l,z_p,z_q$ are independent there; for $n=4$, $z_i+z_l+z_p+z_q=0$, so
$2z_i+2z_l+z_p+z_q=z_i+z_l$, and $z_i+z_l$ and $z_p-z_q$ are still independent linear forms on that plane. So $\beta(6/n-\kappa)=0$ and $\alpha(6/n-2\kappa)+\beta=0$: either $\beta=0$, $\alpha\ne0$ and
$\kappa=3/n$, or $\kappa=6/n$ and $\beta=6\alpha/n$.
\end{proof}

\begin{corollary}\label{cor:secondlayer}
For every $n\ge4$ and every integer $s\ge1$ with $ns\ge8$, $\mathrm{K}_s(n)_{(ns-5,3,2)}=0$. By Theorem~\ref{thm:duality}, also
$\mathrm{K}_s(3)_{(3s-5,3,2)}=0$ for every $s\ge4$.
\end{corollary}

\begin{proof}
Let $f\in\mathrm{K}_s(n)_\tau$, $\tau=(ns-5,3,2)$ (a partition as $ns\ge8$). By Lemma~\ref{lem:rectangle}(ii),
$\varphi_f\in\mathcal{F}^{\mathcal{E}}_{(3,2)}(n)$ and $f$ is the function $f_s$ built from $\varphi_f$; by Corollary~\ref{cor:pencil}(b),
$s\,\mathcal{Z}(\varphi_f)=\mathcal{J}(\varphi_f)$. If $\varphi_f\ne0$, Theorem~\ref{thm:secondlayer} gives $ns-3\in\{0,3\}$, that is $ns\le6$,
which is excluded. So $\varphi_f=0$, and $f=0$ by the injectivity in Lemma~\ref{lem:rectangle}(ii). The second statement is the first with
$(n,s)$ replaced by $(s,3)$, and Theorem~\ref{thm:duality}.
\end{proof}

\begin{remark}\label{rem:secondlayer}
(1) For $s\le2$ the test is empty (Proposition~\ref{prop:smallsides}), and the corollary is a statement on the Kronecker coefficients
$g((s^n),(s^n),\tau)$ (Lemma~\ref{lem:rectangle}(i)), which we do not count as new. For $s=n$ the type $\tau=(n^2-5,3,2)$ is, by
Lemma~\ref{lem:rectangle}(iii), the conjugation type of $K_{B(n,2)}$ whose conjugate is $(n^2-6,2,1)$, of depth $3\le n-1$, so it is
covered by Theorem~\ref{thm:Bdepth}. The new cases are $3\le s\ne n$ ($n\ge4$), and matrix size $3$ through Theorem~\ref{thm:duality}. The
two eigenvectors $\varphi_1$ and $n\varphi_1+6\varphi_2$ had been found by exact computation at $n=7,8$; what is new is that there is no other
eigenvalue, for every $n\ge4$. The value $\mu=3$ can be an integer $\kappa$: for $n=6$ the kernel at $\kappa=1$ is spanned by
$6\varphi_1+6\varphi_2$ (by the computations in (5)), and it gives no element of $\mathrm{K}_1(6)$ only because $(1,3,2)$ is not a partition.

(2) The rows are triangular in the basis $\varphi_1,\varphi_2$: the part antisymmetric in $(p,q)$ (it comes from $\mathsf{c}$, antisymmetric in
$z_p\leftrightarrow z_q$) sees only $\varphi_2$, with the factor $6/n-\kappa=-(\mu-3)/n$, and the symmetric part has the factor
$6/n-2\kappa=-2\mu/n$ on $\varphi_1$. Lemma~\ref{lem:elim} agrees: at points with $p_1=0$, $\mathfrak{h}[\zeta,\zeta']-n\mathsf{F}(\zeta,\zeta')$
in Corollary~\ref{cor:twopoint} is $0$ for $\varphi_1$, and for $\varphi_2$ it is $-n\zeta\zeta'(\zeta+\zeta')-P_3$, which at
$(\zeta,\zeta')=(x_j,x_t)$ is $n\mathsf{G}_{jt}$ of $\varphi_1$; so a kernel vector $\alpha\varphi_1+\beta\varphi_2$ with $\mu\ne0$ has
$4\mu\alpha=2n\beta$, that is $\alpha:\beta=n:2\mu$.

(3) For $a=2$, Lemma~\ref{lem:elim} gives one inclusion of Theorem~\ref{thm:pencil22} by another route. With $c$ and $G$ as there, at points
with $p_1=0$: for $c$, $\mathsf{F}(\zeta,\zeta')=-(\zeta-\zeta')^2$, $\mathsf{G}=0$ and $\mathfrak{h}[\zeta,\zeta']-n\mathsf{F}=-3(n\zeta\zeta'+P_2)$;
for $G$, $\mathsf{F}=P_2$, $\mathsf{G}_{jt}=-(nx_jx_t+P_2)/n$ and $\mathfrak{h}[\zeta,\zeta']-n\mathsf{F}=0$. So for $\kappa\ne2/n$ a kernel vector
$\alpha c+\beta G$ has $\alpha:\beta=\mu:2n=(n\kappa-2):2n$, the line of Theorem~\ref{thm:pencil22}.

(4) (Computations beyond $a=3$; the rows give an upper bound on the spectrum, and we do not claim that every value listed occurs.) With $n$
symbolic, the rows $\Psi_{pq}(e_i,e_l)=0$ (with $i,l,p,q$ distinct, and with $i=q$) at $(4,2)$ have the common factor
$(\kappa-2)(\kappa+2)(n\kappa-7)(n\kappa-4)^2$; this is valid for all but finitely many $n$ (a greatest common divisor of determinants over
$\mathbb{Q}(n)$). At $(5,2)$ the rows with $i,l,p,q$ distinct give $(11\kappa-8)(11\kappa-5)^2$ for $n=11$ and $(3\kappa-2)(12\kappa-5)^2$
for $n=12$, and at $(6,2)$ and $n=13$ both kinds of rows give $(\kappa-2)(\kappa+2)(13\kappa-9)(13\kappa-6)^4$. In all these cases every
eigenvalue has $\mu\in\{0,3\}$ or $\kappa=\pm2$, and we expect this for all $n\ge4$ and $a\ge3$. For $n\ge a+6$ it is
Theorem~\ref{thm:Ltwostable} (see Remark~\ref{rem:Ltwostable}(1)). At $(4,2)$ the $n$-symbolic determinants
are invariant under $(\kappa,n)\mapsto(-\kappa,-n)$ (compare Remark~\ref{rem:pencilcomp}(e)), and so is $\mu=n\kappa-a$. See Theorem~\ref{thm:mirror}.

(5) (Computations, not used.) Proposition~\ref{prop:orderone} (plain and shifted forms; $60$ cases) and Proposition~\ref{prop:orderzero}
with the identity of Lemma~\ref{lem:elim} ($70$ cases) agree with the definition of $\Omega f_s$ for five functions of bidegrees $(2,2)$,
$(3,2)$ and $(4,2)$, at $n=3,4$ and $s=n,2,-3$; and Proposition~\ref{prop:orderone} does on all rows with $i,l,p,q$ distinct for $\varphi_1$,
$\varphi_2$ at $n=5$ ($36$ cases). Both eigenvalues of Theorem~\ref{thm:secondlayer} occur, each with a one-dimensional kernel: exact computations from the
definition at general base points find exactly $\{3/n,6/n\}$, with the eigenvectors $\varphi_1$ and $n\varphi_1+6\varphi_2$, for
$n=4,5,6,7$. An independent end-to-end computation from (S1) and (S2) gives $\mathrm{K}_s(n)_{(ns-5,3,2)}=0$ for
$(n,s)=(5,3),(5,6),(5,7),(6,3),(6,5),(6,7)$.
\end{remark}

\subsection{The order along $\mathcal{S}$}\label{subsec:sorder}
In this subsection $F=\mathbb{C}$ and $n\ge2$. Let $V:=\mathfrak{sl}_n\times\mathfrak{sl}_n$, with $\mathrm{GL}_n$ acting by simultaneous
conjugation, and let $\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ be as in Subsection~\ref{subsec:firstlayer}. Put
\[
\ell_i:=\tr(X^iY)\quad(1\le i\le n-1),\qquad \mathfrak{p}:=(\ell_1,\dots,\ell_{n-1})\subset\mathbb{C}[V],\qquad R:=\mathbb{C}[P_2,\dots,P_n],
\]
with $P_m=\tr(X^m)/m$ as in Remark~\ref{rem:firstlayer}(2), viewed as functions of $X$. So $\ell_i$ has bidegree $(i,1)$, $\mathcal{E}\ell_i=\tr(X^{i+1})$,
and $dP_{k}(X)[Y]=\ell_{k-1}$. The $\ell_i$ are the linear-in-$Y$ invariants of Remark~\ref{rem:firstlayer}(2). Let $\mathcal{S}$ be the closure in $V$
of $\{(X,Y):X\text{ regular},\ Y\in\operatorname{Im}\operatorname{ad}_X\}$, and for $1\le i<j\le n-1$ let
\[
w_{ij}:=\tr(X^{j+1})\,\ell_i-\tr(X^{i+1})\,\ell_j\in\mathcal{F}^{\mathcal{E}}_{(i+j+1,1)}(n)
\]
($\mathcal{E}w_{ij}=0$). For $n\ge3$, $w_{12}$ spans $\mathcal{F}^{\mathcal{E}}_{(4,1)}(n)$ (the dimension formula of
Remark~\ref{rem:firstlayer}(2) gives $1$ for $a=4$ and every $n\ge3$). We show that a nonzero element of $\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ lies
in $\mathfrak{p}^m$ only for $m\le\lfloor a/4\rfloor$ (Theorem~\ref{thm:sorder}).

\begin{proposition}\label{prop:Sci}
Let $n\ge2$. The zero set of $\ell_1,\dots,\ell_{n-1}$ is $\mathcal{S}$; $\mathcal{S}$ is irreducible of codimension $n-1$; $\ell_1,\dots,\ell_{n-1}$ is
a regular sequence in $\mathbb{C}[V]$; and $\mathfrak{p}$ is the prime ideal of $\mathcal{S}$. So $\mathbb{C}[\mathcal{S}]:=\mathbb{C}[V]/\mathfrak{p}$ is a
Cohen--Macaulay domain, and it is free over $R$.
\end{proposition}

\begin{proof}
Steps (1)--(2) are the method of Geoffriau \cite[Th\'eor\`eme~2.4]{Ge94} (written there for the nullcone of a Takiff algebra), here in type A.
(1) The trace form is nondegenerate and $\operatorname{ad}_X$ is skew for it, so $\operatorname{Im}\operatorname{ad}_X=(\ker\operatorname{ad}_X)^\perp$.
For regular $X$ the centralizer of $X$ in $\mathfrak{gl}_n$ is $\mathbb{C}[X]=\operatorname{span}(I,X,\dots,X^{n-1})$, so for $Y\in\mathfrak{sl}_n$:
$Y\in\operatorname{Im}\operatorname{ad}_X$ if and only if $\ell_i(X,Y)=0$ for $1\le i\le n-1$. Over the regular $X$ the zero set is therefore a vector
bundle of rank $(n^2-1)-(n-1)$, irreducible and smooth, since $d_Y\ell_i=(X^i)_0$ are independent exactly for regular $X$ \cite{Ko63}; $\mathcal{S}$ is
its closure.
(2) Let $X$ have minimal polynomial of degree $m<n$ and Jordan type $\mu^\lambda$ at each eigenvalue $\lambda$. Then
$\dim\mathfrak{z}(X)=\sum_\lambda\sum_i(\mu^{\lambda\prime}_i)^2$, $n=\sum_\lambda\sum_i\mu^{\lambda\prime}_i$ and $m=\sum_\lambda\mu^\lambda_1$, so
$n-m=\sum(\mu'_i-1)$, and $\mu'(\mu'-1)\ge2(\mu'-1)$ for every integer $\mu'\ge1$ gives $\dim\mathfrak{z}(X)-n\ge2(n-m)$. A stratum of fixed Jordan type
with $r\le m$ distinct eigenvalues has dimension at most $(n^2-n-2(n-m))+m$ in $\mathfrak{gl}_n$, so codimension at least $3(n-m)$; it is stable under
$X\mapsto X+cI$, so the same holds in $\mathfrak{sl}_n$. Over such $X$ the $\ell_i$ impose only $m-1$ independent conditions on $Y$, since
$\operatorname{span}\{(X^i)_0\}=(\mathbb{C}[X]+\mathbb{C}I)/\mathbb{C}I$ has dimension $m-1$. So the part of the zero set over the stratum has dimension at most
$\dim V-3(n-m)-(m-1)=\dim\mathcal{S}-2(n-m)<\dim\mathcal{S}$. There are finitely many strata, and by Krull every component of the zero set has dimension at
least $\dim V-(n-1)=\dim\mathcal{S}$; so the zero set is $\mathcal{S}$, and it is irreducible.
(3) The $\ell_i$ are homogeneous of positive degree in the polynomial ring $\mathbb{C}[V]$ and cut out a set of codimension $n-1$, so they form a regular
sequence (in any order), and $\mathbb{C}[V]/\mathfrak{p}$ is Cohen--Macaulay. It is generically reduced (the Jacobian has rank $n-1$ on the regular part,
by (1)), hence reduced, and $\mathfrak{p}$ is the prime ideal of $\mathcal{S}$. For freeness: $R[\ell_1,\dots,\ell_{n-1}]=\mathbb{C}[P_k,dP_k[Y]]$, and the
$2(n-1)$ homogeneous elements $P_2,\dots,P_n,\ell_1,\dots,\ell_{n-1}$ have the common zero set $\{X\text{ nilpotent},\ Y\perp\mathbb{C}[X]\}$, which over
the nilpotent orbit with minimal polynomial of degree $m$ has dimension at most $(n^2-n-2(n-m))+(n^2-m)=2n^2-3n+m\le2n^2-2n$ (by (2)); there are finitely
many nilpotent orbits, so its codimension in $V$ (of dimension $2n^2-2$) is $2(n-1)$. So these elements form a regular sequence, $\mathbb{C}[V]$ is free over $R[\ell]$, and
$\mathbb{C}[\mathcal{S}]=\mathbb{C}[V]\otimes_{R[\ell]}R$ is free over $R$. (For $n=2$, $\mathfrak{p}=(\tr XY)$ is a nondegenerate quadric in $6$ variables, and
(1)--(3) go through unchanged.)
\end{proof}

\begin{remark}\label{rem:Sci}
Proposition~\ref{prop:Sci} is classical in substance: $\mathcal{S}$ is the fibre over $R\times0$ of the first-jet map $\pi(X,Y)=(P_k(X),dP_k(X)[Y])_k$ of
the adjoint quotient $\chi$, and the complete intersection property and freeness of first jets are due to Geoffriau \cite{Ge94} and Eisenbud and Frenkel
\cite[Theorems~A.2, A.4]{EF01}; see also Ra\"{\i}s and Tauvel \cite{RT92} for the Takiff algebra and its invariants. The irreducibility also follows from the literature, for every semisimple Lie
algebra in place of $\mathfrak{sl}_n$: $\pi$ is flat \cite[Theorem~A.4]{EF01}, so $\mathcal{S}\to\operatorname{Spec}R$ is flat, hence open; the fibre over
$(r,0)$ is the first jet scheme of $\chi^{-1}(r)$, which is irreducible by Musta\c{t}\u{a}'s theorem \cite[Theorem~3.3]{Mu01}, since the fibres of $\chi$
have rational singularities (a classical fact; in type A, also by Musta\c{t}\u{a}'s criterion \cite[Proposition~1.4]{Mu01} with the count of step (2) on a fibre); and an open map onto an
irreducible base with irreducible fibres has an irreducible source. We found no statement for $\mathcal{S}$ itself; the proof above is elementary and
complete.
\end{remark}

For $\varphi\in\mathbb{C}[V]$, $\varphi\ne0$, let $\operatorname{ord}(\varphi):=\max\{m:\varphi\in\mathfrak{p}^m\}$.

\begin{lemma}\label{lem:ordS}
$\operatorname{ord}(\varphi)$ is at most the largest $Y$-degree of a nonzero $Y$-homogeneous component of $\varphi$. The associated graded ring
$\operatorname{gr}_{\mathfrak{p}}\mathbb{C}[V]$ is the polynomial ring $\mathbb{C}[\mathcal{S}][t_1,\dots,t_{n-1}]$ ($t_i$ the class of $\ell_i$), a domain.
The leading symbol $\sigma(\varphi)$, the class of $\varphi$ in $\mathfrak{p}^m/\mathfrak{p}^{m+1}$ with $m=\operatorname{ord}(\varphi)$, is a nonzero element
of $\mathbb{C}[\mathcal{S}][t]_m$; if $\varphi$ is bihomogeneous, $\sigma(\varphi)$ is bihomogeneous of the same bidegree when $t_i$ has bidegree $(i,1)$; and $\sigma(\varphi)$ is $\mathrm{GL}_n$-invariant if $\varphi$ is.
\end{lemma}

\begin{proof}
Each $\ell_i$ is $Y$-homogeneous of degree $1$, so every $Y$-homogeneous component of an element of $\mathfrak{p}^m$ has $Y$-degree at least $m$. A regular
sequence is quasi-regular \cite[Theorem~16.2]{Mat86}, which gives $\operatorname{gr}_{\mathfrak{p}}$; it is a domain because $\mathbb{C}[\mathcal{S}]$ is
(Proposition~\ref{prop:Sci}). $\mathrm{GL}_n$ fixes each $\ell_i$, so it acts on $\operatorname{gr}$ fixing each $t_i$.
\end{proof}

\begin{lemma}\label{lem:transverse}
Let $\varphi\in\mathbb{C}[V]^{\mathrm{GL}_n}$ be bihomogeneous of bidegree $(a,b)$, $\varphi\ne0$, and $m:=\operatorname{ord}(\varphi)$. For traceless
$x\in\mathbb{C}^n$ with distinct entries write $Y=D+Z$ ($D$ diagonal traceless, $Z$ off-diagonal) and $\varphi(\operatorname{diag}x,D+Z)=\sum_kF_k$, with $F_k$
of degree $k$ in $Z$ and $b-k$ in $D$. Then $F_k=0$ for $k>b-m$, for every such $x$; and $F_{b-m}\ne0$ for all $x$ in a nonempty Zariski-open set, which
depends on $\varphi$; so, for such $x$, $\operatorname{ord}(\varphi)=\min\{b-k:F_k\ne0\}$.
\end{lemma}

\begin{proof}
On the slice $\Sigma_x:=\{\operatorname{diag}x\}\times\mathfrak{sl}_n$, $\ell_i(\operatorname{diag}x,D+Z)=\tau_i(D):=\sum_lx_l^iD_l$, linear in $D$ and free of $Z$.
Write $\varphi=\sum_{|\alpha|=m}\ell^\alpha g_\alpha+r$ with $r\in\mathfrak{p}^{m+1}$, so $\sigma(\varphi)=\sum_\alpha\bar g_\alpha t^\alpha$. (a) Every element of
$\mathfrak{p}^j$ restricts to $\Sigma_x$ with $D$-degree at least $j$; so the part of $\varphi|_{\Sigma_x}$ of $D$-degree $m$ is
$\sigma(\varphi)(\operatorname{diag}x,Z)$ at $t=\tau(D)$, and the parts of $D$-degree less than $m$ vanish. (b) On traceless $D$, $D\mapsto(\tau_1(D),\dots,
\tau_{n-1}(D))$ is a linear isomorphism (Vandermonde, with $\tau_0(D)=0$), so $F_{b-m}\ne0$ if and only if $\sigma(\varphi)(\operatorname{diag}x,Z)\in\mathbb{C}[t]_m$
is nonzero for some $Z$. (c) The coefficients of $\sigma(\varphi)$ are $\mathrm{GL}_n$-invariant functions on $\mathcal{S}$, not all $0$ (Lemma~\ref{lem:ordS}).
The pairs with $X$ regular semisimple form a dense open subset of the irreducible $\mathcal{S}$, and each is conjugate to some $(\operatorname{diag}x,Z)$ with
$Z$ off-diagonal (dimension check: $(n-1)+(n^2-n)$ for these pairs and $n^2-n$ for $\mathrm{GL}_n/T$ add up to $\dim\mathcal{S}=2n^2-n-1$). So
$\sigma(\varphi)(\operatorname{diag}x,Z)\ne0$ for $(x,Z)$ in a nonempty open set.
\end{proof}

One fixed $x$ need not work for a whole space, since every $r\in R$ is the constant $r(x)$ on $\Sigma_x$: for $n=3$,
$\varphi=(P_2(x)^3P_3^2-P_3(x)^2P_2^3)\,w_{12}\in\mathcal{F}^{\mathcal{E}}_{(10,1)}(3)$ has $\operatorname{ord}(\varphi)=1$, but every $F_k=0$ at that $x$.

\begin{theorem}[the order bound]\label{thm:sorder}
Let $n\ge2$. Every nonzero $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ has $\operatorname{ord}(\varphi)\le\lfloor a/4\rfloor$. For $n\ge3$ the bound is
attained: $w_{12}^m\in\mathcal{F}^{\mathcal{E}}_{(4m,m)}(n)$ has order $m$.
\end{theorem}

\begin{proof}
Let $m:=\operatorname{ord}(\varphi)$ and $\sigma:=\sigma(\varphi)\ne0$. (i) $\mathcal{E}$ maps $\mathfrak{p}^m$ into $\mathfrak{p}^{m-1}$, and on the graded pieces it
induces $1\otimes\mathcal{D}$ with $\mathcal{D}:=\sum_i\tr(X^{i+1})\,\partial/\partial t_i$: indeed
$\mathcal{E}(\ell^\alpha g)=\sum_i\alpha_i\tr(X^{i+1})\ell^{\alpha-e_i}g+\ell^\alpha\,\mathcal{E}g$, with the last term in $\mathfrak{p}^m$. As $\mathcal{E}\varphi=0$,
$\mathcal{D}\sigma=0$ in $\mathbb{C}[\mathcal{S}][t]_{m-1}$. (ii) On $R[t]$, with $q_i:=\tr(X^{i+1})$ (generators of $R$),
$\mathcal{D}=\sum_iq_i\,\partial/\partial t_i$ is the basic Weitzenb\"ock derivation of $n-1$ copies of $\mathbb{C}^2$. Its kernel is generated by the $q_i$ and
the minors $q_it_j-q_jt_i$; this is Nowicki's conjecture \cite[\S6.9]{Now94}, proved by Khoury \cite{Kh08} and by Drensky and Makar-Limanov \cite{DML09}. The
minor $q_jt_i-q_it_j$ is the symbol of $w_{ij}$, so in $t$-degree $m$ the kernel of $\mathcal{D}$ is the $R$-span of the products of $m$ symbols of $w_{ij}$'s.
(iii) $\mathbb{C}[\mathcal{S}]$ is flat over $R$ (Proposition~\ref{prop:Sci}) and $\mathcal{D}$ is $R$-linear between free $R$-modules, so the kernel of
$1\otimes\mathcal{D}$ on $\mathbb{C}[\mathcal{S}][t]_m$ is $\mathbb{C}[\mathcal{S}]\otimes_R\ker\mathcal{D}$: $\sigma=\sum_Jc_J\sigma(w_J)$, with $w_J$ running over the
products of $m$ factors $w_{ij}$ and $c_J\in\mathbb{C}[\mathcal{S}]$ bihomogeneous. (iv) $\deg_Xw_{ij}=i+j+1\ge4$ and $\mathbb{C}[\mathcal{S}]$ is nonnegatively
graded, so $\sigma\ne0$ forces $a\ge4m$.
Sharpness: $w_{12}^m$ lies in $\mathcal{F}^{\mathcal{E}}_{(4m,m)}(n)$ ($\mathcal{E}$ is a derivation), and its symbol $(\tr(X^3)t_1-\tr(X^2)t_2)^m$ is nonzero in the domain
$\mathbb{C}[\mathcal{S}][t]$, as $\tr(X^2)\ne0$ on $\mathcal{S}$; so its order is $m=a/4$.
\end{proof}

\begin{corollary}\label{cor:sorder}
Let $n\ge2$ and $a<16$. Every nonzero $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ has $\operatorname{ord}(\varphi)\le3$, so, by Lemma~\ref{lem:transverse},
at generic diagonal $X$ (generic for this $\varphi$) some $F_k$ with $k\ge b-3$ is nonzero.
\end{corollary}

\begin{remark}\label{rem:sorder}
(1) For $n=2$ there is one $\ell$ only, and $\ker\mathcal{D}=R$ on $R[t]=\mathbb{C}[P_2,t_1]$: $(1\otimes\mathcal{D})(ct^m)=2mP_2ct^{m-1}=0$ forces $c=0$. So every
nonzero element of $\mathcal{F}^{\mathcal{E}}_{(a,b)}(2)$ has order $0$.

(2) The proof uses only that $\varphi$ is bihomogeneous with $\mathcal{E}\varphi=0$, so the bound holds for every such $\varphi\in\mathbb{C}[V]$. Since
$\operatorname{gr}_{\mathfrak{p}}$ is a domain, the order is additive; for $n\ge3$ the bound is attained also at $(4m+2,m)$ and $(4m+3,m)$, by $w_{12}^mP_2$ and
$w_{12}^mP_3$. To leading order along $\mathcal{S}$ every element of $\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ is a combination $\sum_Jc_Jw_J$, with
$\mathrm{GL}_n$-invariant coefficients $c_J\in\mathbb{C}[\mathcal{S}]$ (apply the Reynolds operator to (iii)), of products of elements of the first layer.

(3) Corollary~\ref{cor:sorder} does not show that the rows of the test (S1) with the corner $B_1=\mathbf{1}\mathbf{1}^T$ at the points $(\operatorname{diag}x,Z)$ of $\mathcal{S}$ alone decide the pencil
$\kappa\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$; we do not know whether they do, and by the example after Lemma~\ref{lem:transverse} an argument
of this kind must let $x$ vary, or treat the multiples by elements of $R$ separately. (Computations, not used.) The orders of Lemma~\ref{lem:transverse}, measured for $n=4$ with a fresh random $x$ for each
sample, are within $\lfloor a/4\rfloor$: every nonzero element has order $0$ at $(a,b)=(3,3)$, $(4,3)$, $(5,3)$, $(4,4)$, $(5,4)$ and $(6,4)$; at $(6,3)$ and
$(7,3)$ the elements of positive order form subspaces of dimensions $3$ and $4$, of order $1$; at $(8,2)$ the part of order $2$ is spanned by $w_{12}^2$. In
$24$ cases with $b=2,3,4$ and $n=4,\dots,10$ the eigenvalues of the pencil from the rows with the corner
$B_1=\mathbf{1}\mathbf{1}^T$ at points of $\mathcal{S}$ alone are those from all rows, and every eigenvector found has order $0$; with $u=e_1$ (not cyclic for $\operatorname{diag}x$) in place of $\mathbf{1}$ these rows are not enough.
\end{remark}

\subsection{Lowering}\label{subsec:lowering}
In this subsection $F=\mathbb{C}$ and $n\ge3$. We show that the pencil $\kappa\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ has the
eigenvalue $\kappa=(a+3)/n$, that is $\mu=3$ in the notation of Subsection~\ref{subsec:secondlayer}, for every $a\ge3$ and $n\ge a+2$
(Corollary~\ref{cor:LW1}), with an explicit eigenvector: the image of the line of Theorem~\ref{thm:pencil22} under a power of the lowering
operator of $\mathfrak{gl}_3$. For $a=3$ the eigenvector is a multiple of $n\varphi_1+6\varphi_2$, for every $n\ge4$
(Corollary~\ref{cor:LWthree}). We do not show here that there is no other eigenvalue (Conjecture~\ref{conj:L2}; for $n\ge a+6$ see Theorem~\ref{thm:Ltwostable}), that $\mu=0$ occurs (that is shown in Subsection~\ref{subsec:theta}), or that the eigenvector spans the eigenspace of $\mu=3$ when $a\ge4$.

\emph{Setting.} Let $\mathcal{N}\subset\mathrm{GL}_n$ be a convex neighbourhood of $I$ that is stable under transposition (for example
$\|P_1-I\|<\frac12$), and fix, for $s\in\mathbb{C}$, the branch of $\det^s$ on $\mathcal{N}$ with $\det(I)^s=1$. For $g\in\mathcal{N}$ and $Q_1$ in a
ball $\mathcal{B}\subseteq\mathcal{N}$ around $I$ with $g\mathcal{B}\subseteq\mathcal{N}$ we have $\det(gQ_1)^s=\det(g)^s\det(Q_1)^s$: both sides
are branches of $\det(gQ_1)^s$ on the connected set $\mathcal{B}$, so their ratio is continuous with values in the countable set
$\{e^{2\pi ijs}:j\in\mathbb{Z}\}$, hence constant, and it is $1$ at $Q_1=I$. In the same way, $\det(P_1^T)^s=\det(P_1)^s$ on
$\mathcal{N}$. For $k\ge2$ and $1\le i,j\le k$ let $E_{ij}:=\sum_{r,c}(P_i)_{rc}\,\partial/\partial(P_j)_{rc}$ on functions of $k$ matrices $P=(P_1,\dots,P_k)$, so that
$E_{ij}f(P)=\frac{d}{dt}f(\dots,P_j+tP_i,\dots)|_{t=0}$ for $i\ne j$, $E_{ii}$ is the Euler operator in $P_i$, and
$[E_{ij},E_{pq}]=\delta_{jp}E_{iq}-\delta_{qi}E_{pj}$. The $E_{ij}$ with $i<j$ are the raising operators of Subsection~\ref{subsec:matrixpair}
(there the highest weight conditions are $E_{ij}f=0$ for $i<j$), and $E_{21}f(P)=\frac{d}{dt}f(P_1+tP_2,P_2,\dots)|_{t=0}$ is the lowering
operator. For a holomorphic $f$ on an open set of $M_n^k$ let $\Omega f(P)$ be the alternating $k$-form on $M_n$
\[
\Omega f(P)(B_1,\dots,B_k):=\sum_{\sigma\in S_k}\sgn(\sigma)\,[t_1\cdots t_k]\,f\bigl(P_1+t_1B_{\sigma(1)},\dots,P_k+t_kB_{\sigma(k)}\bigr),
\]
as in Subsection~\ref{subsec:test311}; (S1) and (S2) are values of $\Omega f(P)$.

\begin{theorem}[lowering]\label{thm:LW}
Let $k\ge2$, let $\mathcal{U}\subseteq M_n^k$ be open, and let $\Pi$ be a linear map on the space of $k$-forms on $M_n$ that does not depend on
$P$; say that $f$ passes $\Pi$ on $\mathcal{U}$ if $\Pi(\Omega f(P))=0$ for every $P\in\mathcal{U}$. Let $v$ be holomorphic on $\mathcal{U}$, with
$E_{ij}v=0$ for $i<j$ and $E_{ii}v=\tau_iv$ for all $i$, and suppose that $v$ passes $\Pi$ on $\mathcal{U}$. If $m:=\tau_1-\tau_2+1$ is a
positive integer, then $E_{21}^mv$ has the same properties, with the weight $\tau-m(e_1-e_2)$.
\end{theorem}

Examples of $\Pi$ are the evaluation at fixed $B_1,\dots,B_k$ (so (S1) and (S2), for each fixed $u,y_1,y_2,y_3$, are of this form) and the
restriction to a fixed subspace of $\Lambda^kM_n$, as in \eqref{eq:test311}. The function $E_{21}^mv$ may be $0$.

\begin{proof}
(i) Write $\partial_i[B]$ for the derivative in $P_i$ in the direction $B$, so that
\[
\Omega f(P)(B_1,\dots,B_k)=\sum_{\sigma\in S_k}\sgn(\sigma)\prod_i\partial_i[B_{\sigma(i)}]f.
\]
As $E_{21}$ is linear in $P_2$, $\partial_2[B]E_{21}=E_{21}\partial_2[B]+\partial_1[B]$, and $\partial_i[B]$ commutes with $E_{21}$ for $i\ne2$. So
$\Omega(E_{21}f)-E_{21}(\Omega f)$ is the alternating sum with $\partial_2[B_{\sigma(2)}]$ replaced by $\partial_1[B_{\sigma(2)}]$; this has two
derivatives in slot $1$, is symmetric in $(\sigma(1),\sigma(2))$, and alternates to $0$. As $\Pi$ does not depend on $P$,
$\Pi\Omega(E_{21}f)=E_{21}(\Pi\Omega f)$ on $\mathcal{U}$, so $E_{21}^mv$ passes $\Pi$ on $\mathcal{U}$. (ii) $E_{12}$, $E_{21}$ and
$E_{11}-E_{22}$ span a copy of $\mathfrak{sl}_2$, and
\[
E_{12}E_{21}^mv=m(\tau_1-\tau_2-m+1)\,E_{21}^{m-1}v=0
\]
\cite[\S7.2, Lemma~(c)]{Hu72} (its proof uses only the commutation relations, so it holds in every module). For $j\ge3$, $[E_{1j},E_{21}]=-E_{2j}$ and
$[E_{2j},E_{21}]=0$, and $E_{1j}v=E_{2j}v=0$, so $E_{1j}E_{21}^mv=0$; the $E_{ij}$ with $3\le i<j$ commute with $E_{21}$. The weight of
$E_{21}^mv$ is $\tau-m(e_1-e_2)$.
\end{proof}

From now on $\mathcal{U}:=\mathcal{N}\times M_n^{k-1}$; the transposition $\mathsf{T}(P):=(P_1^T,\dots,P_k^T)$ maps $\mathcal{U}$ to itself. For
$\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ and $s\in\mathbb{C}$, \emph{the function built from $\varphi$ with exponent $s$} is
$f_s(P):=\det(P_1)^s\tilde\varphi(P_1^{-1}P_2,P_1^{-1}P_3)$ on $\mathcal{U}$ ($k=3$), as in Subsection~\ref{subsec:pencil}. It is a highest weight
vector of weight $\tau=(ns-d,a,b)$, for every $s$: $E_{12}f_s=E_{13}f_s=0$ as $\tilde\varphi$ sees only $X_0$ and $Y_0$, $E_{23}f_s=0$ as
$\mathcal{E}\varphi=0$, and $E_{ii}f_s=\tau_if_s$.

\begin{remark}\label{rem:LW}
(1) Theorem~\ref{thm:LW} is classical in substance: part (i) of the proof is the infinitesimal unipotent case of the equivariance
$\Omega(f\circ g)=\det(g)\,(\Omega f)\circ g$ of Cayley's $\Omega$-process (for $k=2$ see \cite[Ch.~5]{Ol99}; the general case is the same chain-rule computation), and part (ii) is the rule for singular vectors in
Verma modules \cite{Ve68,BGG71}; see also \cite{Hu08}. What is new here is the application: applied to functions $f_s$ that are not
polynomials, with a source for every $s$ (Theorem~\ref{thm:pencil22}), it gives eigenvalues of the pencil (Proposition~\ref{prop:LW1},
Corollaries~\ref{cor:LWthree} and~\ref{cor:LW1}) and functions that pass the test of $\nu=(2,2)$ (Corollary~\ref{cor:LW2}).

(2) Put $\mu:=\tau_1+k-1$; for $k=3$, $b=2$ and $\kappa=s$ this is $\mu=n\kappa-a$ of Subsection~\ref{subsec:secondlayer}, and for $k=4$ it is
a label only. A source $v$ with $\mu=0$ gives nothing, as then $m=2-k-\tau_2\le0$. A source that passes $\Pi$ for every $s$ gives, for each
$m\ge1$, a target at $ns_0=d+\tau_2+m-1$, with $\mu'=\tau_2+k-2$ and $\tau'_1-\tau'_2=-m-1<0$; as a polynomial highest weight vector of a
weight that is not a partition is $0$, a nonzero target is never a polynomial.

(3) If $v$ is a polynomial in $P$, it lies in a finite-dimensional $\mathrm{GL}_k$-module, the $\mathfrak{sl}_2$-string through $v$ has length
$\tau_1-\tau_2+1$, and $E_{21}^mv=0$ for $m=\tau_1-\tau_2+1$. So Theorem~\ref{thm:LW} gives new eigenvectors only from sources that are not
polynomials, for example at $s_0\notin\mathbb{Z}$, but also at $s_0=1$ when $n=a+3$ in Proposition~\ref{prop:LW1}; for $n=6$ and $a=3$,
Corollary~\ref{cor:LWthree} gives $\varphi_{\mathrm{LW}}=-24(\varphi_1+\varphi_2)\ne0$, the kernel at $\kappa=1$ of Remark~\ref{rem:secondlayer}(1).
\end{remark}

\begin{proposition}\label{prop:LW1}
Let $a\ge3$, $s:=(a+3)/n$, and $\varphi':=(a+1)\,c+2n\,G\in\mathcal{F}^{\mathcal{E}}_{(2,2)}(n)$, with $c$ and $G$ as in
Theorem~\ref{thm:pencil22}. For a polynomial $\psi$ on $M_n\times M_n$ let
\[
(T_s\psi)(X,Y):=s\tr(X)\,\psi(X,Y)-\frac{d}{d\epsilon}\,\psi\bigl(X+\epsilon X^2,\,Y+\epsilon XY\bigr)\Big|_{\epsilon=0},
\]
put $\psi_0:=\tilde\varphi'$ and $\psi_{j+1}:=T_s\psi_j$, and let $\varphi_{\mathrm{LW}}$ be the restriction of $\psi_{a-2}$ to
$\mathfrak{sl}_n\times\mathfrak{sl}_n$. Then $\varphi_{\mathrm{LW}}\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$, $\tilde\varphi_{\mathrm{LW}}=\psi_{a-2}$, and
$s\,\mathcal{Z}(\varphi_{\mathrm{LW}})=\mathcal{J}(\varphi_{\mathrm{LW}})$ at every base point and for all $u,y_1,y_2,y_3$; the function built from
$\varphi_{\mathrm{LW}}$ with exponent $s$ passes (S1) and (S2) at every point of $\mathcal{U}$. So, if $\varphi_{\mathrm{LW}}\ne0$, then
$\kappa=(a+3)/n$ is an eigenvalue of the pencil on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$, with eigenvector $\varphi_{\mathrm{LW}}$.
\end{proposition}

(For $a=2$ the same construction has $m=0$, and $\varphi_{\mathrm{LW}}=\varphi'$ is the line itself.)

\begin{proof}
Let $f'$ be the function built from $\varphi'$ with exponent $s$, of weight $\tau=(ns-4,2,2)=(a-1,2,2)$, and put $m:=a-2=\tau_1-\tau_2+1$.

(1) \emph{$T_s$ is $E_{21}$ in the chart.} For a polynomial $\psi$ let $h(P):=\det(P_1)^s\psi(X,Y)$ on $\mathcal{U}$, with $X:=P_1^{-1}P_2$ and
$Y:=P_1^{-1}P_3$. Then $P_1+tP_2=P_1(I+tX)$, $\det(P_1(I+tX))^s=\det(P_1)^s\det(I+tX)^s$ (Setting), $\frac{d}{dt}\det(I+tX)^s|_{t=0}=s\tr X$,
$(I+tX)^{-1}X=X-tX^2+O(t^2)$ and $(I+tX)^{-1}Y=Y-tXY+O(t^2)$. So $E_{21}h=\det(P_1)^s(T_s\psi)(X,Y)$, and
$E_{21}^mf'=\det(P_1)^s\psi_m(P_1^{-1}P_2,P_1^{-1}P_3)$.

(2) \emph{$f'$ passes (S1) on $\mathcal{U}$.} The proof of Theorem~\ref{thm:pencil22} gives $(\kappa\mathcal{Z}-\mathcal{J})((n\kappa-2)c+2nG)=0$
at every base point, for every $\kappa\in\mathbb{C}$; at $\kappa=s$ this function is $\varphi'$. By Lemma~\ref{lem:identityJ} (which holds for
every $s\in\mathbb{C}$), $f'$ passes (S1) at the points with $P_1=I$. For $P\in\mathcal{U}$ write $P=gQ$ with $g:=P_1$ and
$Q:=(I,g^{-1}P_2,g^{-1}P_3)$. Then $f'(gQ')=\det(g)^sf'(Q')$ for $Q'$ near $Q$ (Setting), and $P_i+tuy^T=g(Q_i+t(g^{-1}u)y^T)$; so (S1) for
$f'$ at $P$ with $u$ is $\det(g)^s$ times (S1) at $Q$ with $g^{-1}u$, which is $0$ (as in the proof of Corollary~\ref{cor:pencil}(b)).

(3) By (2) and Theorem~\ref{thm:LW}, applied for each fixed $u,y_1,y_2,y_3$ with $\Pi$ the evaluation at $B_i=uy_i^T$, the function
$E_{21}^mf'$ passes (S1) on $\mathcal{U}$, is killed by $E_{12}$, $E_{13}$ and $E_{23}$, and has weight $\tau-m(e_1-e_2)=(1,a,2)$.

(4) Both terms of $T_s$ preserve conjugation invariance, so $\psi_m$ is a conjugation-invariant polynomial. As $E_{12}$, $E_{13}$, $E_{23}$
kill $E_{21}^mf'$, (1) at $P_1=I$ gives $\psi_m(X+tI,Y)=\psi_m(X,Y+tI)=\psi_m(X,Y+tX)=\psi_m(X,Y)$ for all $X,Y\in M_n$, and by the weight
$\psi_m$ has bidegree $(a,2)$. Hence $\psi_m=\tilde\varphi_{\mathrm{LW}}$ with $\varphi_{\mathrm{LW}}\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$, and
$E_{21}^mf'$ is the function built from $\varphi_{\mathrm{LW}}$ with exponent $s$. At $P_1=I$, (S1) for it is
$(s\mathcal{Z}-\mathcal{J})(\varphi_{\mathrm{LW}})$ by Lemma~\ref{lem:identityJ}, which is $0$ by (3).

(5) \emph{(S2).} The test (S2) is of the form of Theorem~\ref{thm:LW} ($B_i=y_iu^T$), and (S2) for a function $h$ at $P$ is (S1) for
$h\circ\mathsf{T}$ at $\mathsf{T}(P)$. As $\det(P_1^T)^s=\det(P_1)^s$ on $\mathcal{N}$ (Setting) and $(P_1^T)^{-1}P_i^T=(P_iP_1^{-1})^T$ is
conjugate to $(P_1^{-1}P_i)^T$ by $P_1^{-T}$, simultaneously for $i=2,3$, the conjugation invariance of $\tilde\varphi'$ shows that
$f'\circ\mathsf{T}$ is the function built from $\varphi'^T$; and $\varphi'^T=\varphi'$, as $c^T=c$ and $G^T=G$. So $f'$ passes (S2) on
$\mathcal{U}$ by (2), and $E_{21}^mf'$ passes (S2) on $\mathcal{U}$ by Theorem~\ref{thm:LW}.
\end{proof}

There is no consequence for rectangles: the weight $(1,a,2)$ is not a partition (compare Remark~\ref{rem:secondlayer}(1)).

\begin{corollary}\label{cor:LWthree}
For $a=3$, $\varphi_{\mathrm{LW}}=-4(n\varphi_1+6\varphi_2)$. Hence, for every $n\ge4$, $\kappa=6/n$ is an eigenvalue of the pencil on
$\mathcal{F}^{\mathcal{E}}_{(3,2)}(n)$, with eigenspace $\mathbb{C}(n\varphi_1+6\varphi_2)$.
\end{corollary}

\begin{proof}
Here $m=1$, $s=6/n$ and $\varphi'=4c+2nG$. At traceless $A,B$ the term $s\tr(A)\psi_0$ vanishes, so
$\varphi_{\mathrm{LW}}(A,B)=-\frac{d}{d\epsilon}\varphi'\bigl(A+\epsilon(A^2)_0,B+\epsilon(AB)_0\bigr)|_{\epsilon=0}$. For $c$, with $C:=[A,B]$:
$\frac{d}{d\epsilon}[A+\epsilon A^2,B+\epsilon AB]=[A^2,B]+[A,AB]=(AC+CA)+AC$, so $\frac{d}{d\epsilon}\tr(C^2)=2\tr(C(2AC+CA))=6\tr(AC^2)=6\varphi_2$.
For $G$: $\frac{d}{d\epsilon}\tr(A^2)=2\tr(A^3)$, $\frac{d}{d\epsilon}\tr(B^2)=2\tr(AB^2)$ and $\frac{d}{d\epsilon}\tr(AB)=2\tr(A^2B)$, so
$\frac{d}{d\epsilon}G=2\bigl(\tr(A^3)\tr(B^2)+\tr(A^2)\tr(AB^2)-2\tr(AB)\tr(A^2B)\bigr)=2\varphi_1$. So
$\varphi_{\mathrm{LW}}=-(4\cdot6\varphi_2+2n\cdot2\varphi_1)=-4(n\varphi_1+6\varphi_2)$, which is nonzero for $n\ge4$, as $\varphi_1$ and
$\varphi_2$ are independent (Theorem~\ref{thm:secondlayer}). Proposition~\ref{prop:LW1} gives the eigenvalue, and Theorem~\ref{thm:secondlayer}
gives that the eigenspace is at most this line.
\end{proof}

So Theorem~\ref{thm:secondlayer} has, for every $n\ge4$, the eigenvalue $\mu=3$ with a proof; $\mu=0$ has one by Corollary~\ref{cor:thetathree}.

\begin{lemma}\label{lem:LWnonzero}
If $n\ge a+2$, then $\varphi_{\mathrm{LW}}\ne0$.
\end{lemma}

\begin{proof}
Let $X=\operatorname{diag}(x)$ with distinct $x_l$, and let $Y$ have zero diagonal. As for the torus form \eqref{eq:Qtorus}, a conjugation-invariant
polynomial $\psi$ on $M_n\times M_n$ that is homogeneous of degree $2$ in $Y$ has there the form
\[
\psi(X,Y)=\sum_{r\ne t}\mathsf{F}_{rt}Y_{rt}Y_{tr},
\]
with $\mathsf{F}_{rt}=\mathsf{F}_{tr}$, and $\mathsf{F}_{rt}=\mathsf{F}(x_r,x_t)$ for a polynomial $\mathsf{F}(u,v)$ in $u$, $v$ and the power sums
$p_j:=\sum_lx_l^j$ (conjugation by permutation matrices shows that $\mathsf{F}_{rt}$ is $\mathsf{F}_{12}$ with the coordinates
permuted, and that $\mathsf{F}_{12}$ is symmetric in $x_3,\dots,x_n$, hence a polynomial in $x_1$, $x_2$ and the $p_j-x_1^j-x_2^j$). We call
$\mathsf{F}$ the data of $\psi$. As $X^2$ is diagonal and $XY$ has zero diagonal, $T_s$ maps these functions to functions of the same kind,
and the data of $T_s\psi$ can be taken to be
\[
s\,p_1\mathsf{F}-\mathcal{D}\mathsf{F}-(u+v)\mathsf{F},\qquad\mathcal{D}:=u^2\partial_u+v^2\partial_v+\textstyle\sum_jj\,p_{j+1}\partial_{p_j}:
\]
the first term is $s\tr(X)\psi$; the second is the derivative along $X^2=\operatorname{diag}(x_l^2)$, as $\sum_mx_m^2\partial_{x_m}p_j=jp_{j+1}$;
the third is $\frac{d}{d\epsilon}\psi(X,Y+\epsilon XY)=\sum_{r\ne t}(x_r+x_t)\mathsf{F}_{rt}Y_{rt}Y_{tr}$. Give $u$ and $v$ the weight $1$ and $p_j$
the weight $j$. The data of $\psi_0$ have weight $2$ (below), and each of the three terms raises the weight by exactly $1$, so the data of
$\psi_{a-2}$ are weighted homogeneous of weight $a$ and involve only $p_1,\dots,p_a$.

Let $\mathsf{F}^\circ\in\mathbb{C}[u,v]$ be the image of $\mathsf{F}$ modulo the ideal $(p_1,p_2,\dots)$. This ideal contains $sp_1\mathsf{F}$
and is mapped into itself by $\mathcal{D}$, so the data of $T_s\psi$ have $\mathsf{F}^\circ$ equal to $O\mathsf{F}^\circ$, with
$O:=-\bigl((u+v)+u^2\partial_u+v^2\partial_v\bigr)$. The operator $O$ is injective: if $u^iv^j$ is the lexicographically leading monomial of a
polynomial ($u>v$), the leading monomial of its image is $u^{i+1}v^j$, with the coefficient multiplied by $-(i+1)$. For $c$,
$[X,Y]_{rt}=(x_r-x_t)Y_{rt}$ gives the data $-(u-v)^2$; for $G$, $\langle Y,Y\rangle=\tr(Y^2)=\sum_{r\ne t}Y_{rt}Y_{tr}$ and $\langle X,Y\rangle=0$
give the data $\langle X,X\rangle=p_2-p_1^2/n$. So $\psi_0=\tilde\varphi'$ has $\mathsf{F}^\circ=-(a+1)(u-v)^2$, and $\psi_{a-2}$ has
$\mathsf{F}^\circ=O^{a-2}\bigl(-(a+1)(u-v)^2\bigr)\ne0$.

Finally, for $n\ge a+2$ the functions $x_r$, $x_t$, $p_1,\dots,p_a$ on $\mathbb{C}^n$ are algebraically independent: subtracting
$x_r^j+x_t^j$ from $p_j$ (a triangular change of variables) leaves the power sums $p_1,\dots,p_a$ of the other $n-2\ge a$ coordinates. So the
data of $\psi_{a-2}$, a nonzero polynomial in $u,v,p_1,\dots,p_a$, give a nonzero function of $x$; hence $\psi_{a-2}\ne0$, and
$\varphi_{\mathrm{LW}}\ne0$, as $\tilde\varphi_{\mathrm{LW}}=\psi_{a-2}$ (Proposition~\ref{prop:LW1}).
\end{proof}

At $a=3$: $O(-4(u-v)^2)=12(u+v)(u-v)^2$, which is $\mathsf{F}^\circ$ of $-4(n\varphi_1+6\varphi_2)$ by the data in the proof of
Theorem~\ref{thm:secondlayer}(b) (written there in the variables $z_l=x_l-p_1/n$).

\begin{corollary}\label{cor:LW1}
For every $a\ge3$ and every $n\ge a+2$, $\kappa=(a+3)/n$ (that is, $\mu=3$) is an eigenvalue of the pencil $\kappa\mathcal{Z}-\mathcal{J}$ on
$\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$, with eigenvector $\varphi_{\mathrm{LW}}$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:LW1} and Lemma~\ref{lem:LWnonzero}.
\end{proof}

(Computations, not used.) The computations of Remark~\ref{rem:secondlayer}(4) at $(a,n)=(5,11)$, $(5,12)$ and $(6,13)$ find a kernel of
dimension $1$ at $\mu=3$.

\emph{The block $\nu=(2,2)$.} The same mechanism works for other tests. Let $k=4$ and $\nu=(2,2)$. The live corners of $\nu$ are $(1,3)$ and
$(3,1)$, and by Lemma~\ref{lem:cornerrule}(iii), (iv) a function $f$ passes the corner tests $(T_{1,3})$ and $(T_{3,1})$ of
Subsection~\ref{subsec:corner} at $P$ if and only if $\Omega f(P)$ vanishes on $\bigoplus_{\alpha\ne(2,2)}S_\alpha V\otimes S_{\alpha'}V$, a
subspace of $\Lambda^4M_n$ that does not depend on $P$. So these two tests together are a test $\Pi$ as in Theorem~\ref{thm:LW}; we call it the
test of $\nu=(2,2)$.

\begin{corollary}\label{cor:LW2}
Let $\varphi_0(X_2,X_3,X_4):=\tr(X_2[X_3,X_4])$ and, for $s\in\mathbb{C}$,
\[
f_s(P):=\det(P_1)^s\varphi_0\bigl(P_1^{-1}P_2,P_1^{-1}P_3,P_1^{-1}P_4\bigr)\quad\text{on }\mathcal{U}=\mathcal{N}\times M_n^3.
\]
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For every $s\in\mathbb{C}$, $f_s$ is a highest weight vector of weight $(ns-3,1,1,1)$, and it passes the test of $\nu=(2,2)$ on
$\mathcal{U}$.
\item For every integer $m\ge1$ and $s_0:=(m+3)/n$, the function $E_{21}^mf_{s_0}$ is killed by the $E_{ij}$ with $i<j$, has weight
$(0,m+1,1,1)$, and passes the test of $\nu=(2,2)$ on $\mathcal{U}$.
\end{enumerate}
We do not know whether $E_{21}^mf_{s_0}\ne0$.
\end{corollary}

\begin{proof}
(a) $\varphi_0$ is alternating and invariant under $X_j\mapsto X_j+cI$, so $E_{1j}f_s=0$, and $E_{ij}f_s=0$ for $2\le i<j$, as
$X_j\mapsto X_j+tX_i$ adds a term with two equal arguments; the weight is clear. At $P_1=I$, the computation of Lemma~\ref{lem:chart5} (with
four slots and the exponent $s$ in place of $n$) gives the coefficient of $t_1\cdots t_4$ in $f_s(I+t_1W,A_2+t_2V_2,\dots,A_4+t_4V_4)$ as
$s\tr(W)\varphi_0(V_2,V_3,V_4)$, minus double derivatives in one slot, which vanish as $\varphi_0$ is trilinear, minus the terms
$\varphi_0(\dots,WV_j,\dots)$, which are traces of products of four of the matrices $W,V_2,V_3,V_4$. Alternated over the $B$'s, each trace
of a product of four of them gives $0$, as a cyclic permutation of four letters is odd. So $\Omega f_s(I,A)=6s\,(\tr\wedge\varphi_0)$, with
$(\tr\wedge\varphi_0)(B_1,\dots,B_4):=\sum_i(-1)^{i-1}\tr(B_i)\varphi_0(\hat B_i)$. This form is invariant under conjugation, which acts on
$S_\alpha V\otimes S_{\alpha'}V$ as on $S_\alpha V\otimes S_{\alpha'}V^*$, and $(S_\alpha V\otimes S_{\alpha'}V^*)^{\mathrm{GL}_n}=\operatorname{Hom}(S_{\alpha'}V,S_\alpha V)^{\mathrm{GL}_n}$
is $0$ unless $\alpha=\alpha'$. As $(2,2)$ is the only self-conjugate partition of $4$, the form vanishes on
$\bigoplus_{\alpha\ne(2,2)}S_\alpha V\otimes S_{\alpha'}V$. For general $P\in\mathcal{U}$, as in step (2) of the proof of
Proposition~\ref{prop:LW1}, $\Omega f_s(gQ)(B_1,\dots,B_4)=\det(g)^s\,\Omega f_s(Q)(g^{-1}B_1,\dots,g^{-1}B_4)$ with $g=P_1$, and the subspace is
stable under $B\mapsto g^{-1}B$. (b) Theorem~\ref{thm:LW} with $\tau=(ns_0-3,1,1,1)$ and $m=\tau_1-\tau_2+1=ns_0-3$.
\end{proof}

\begin{remark}\label{rem:LW2}
(1) The targets of Corollary~\ref{cor:LW2}(b) have $\mu=3$ in the sense of Remark~\ref{rem:LW}(2), with $\lambda':=(\tau'_2,\tau'_3,\tau'_4)=
(m+1,1,1)$ and $ns_0=|\lambda'|$; as $\tau'_1<\tau'_2$, they are never polynomials. (2) (Computations, not used.) For $n=4,5$, the values of
$s$ at which the test of $\nu=(2,2)$, with eight random instances of each corner test, computed modulo a prime from the definition, has a nonzero
kernel on the functions $\det(P_1)^s\tilde\varphi(P_1^{-1}P_2,P_1^{-1}P_3,P_1^{-1}P_4)$, with $\varphi$ an invariant of multidegree $\lambda'$
killed by the raising operators, were computed. The values with $\mu=3$ that were found are exactly $s=(m+3)/n$ for $\lambda'=(m+1,1,1)$,
$m=1,2,3$ (that is, $s=1,\frac45$; $\frac54,1$; $\frac32,\frac65$ for $n=4,5$), each with a kernel of dimension $1$; for $\lambda'=(2,2,1)$ and
$(3,2,1)$ only $\mu=0$ was found. That the kernel vectors are the functions $E_{21}^mf_{s_0}$ was not checked.
\end{remark}

\subsection{One test suffices}\label{subsec:S12}
In this subsection $F=\mathbb{C}$. We show that on $\mathrm{R}_s(n)_\tau$ the tests (S1) and (S2) are equivalent, so that $\mathrm{K}_s(n)_\tau$ is cut out by
(S1) alone (Theorem~\ref{thm:S12}), and that the two Cauchy parts of the test that correspond to (S1) and (S2) give the same operator on
$\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$, for every exponent $s\in\mathbb{C}$ (Corollary~\ref{cor:S12}). The proof is on the symmetric group side: each test
says that an orthogonal projection kills a vector, and on a rectangle the two sums of these projections are equal, because the star sum
$\sum_{j\ne i}(i\,j)$ is a scalar there.

Let $s,n\ge1$, $R:=(s^n)$, $d:=ns$, and $\tau\vdash d$ with at most three rows. For a partition $\lambda\vdash d$ let $\rho=\rho_\lambda$ be Young's
orthogonal form, so $\rho(g)^T=\rho(g^{-1})$. For a $3$-set $K\subseteq[d]$ put $e^K_{\mathrm{tr}}:=\frac16\sum_{g\in S_K}g$ and
$e^K_{\mathrm{sg}}:=\frac16\sum_{g\in S_K}\sgn(g)\,g$; both are inverse-closed, so their images under $\rho$ are orthogonal projections. Let
$V_\tau:=(S^R\otimes S^R\otimes S^\tau)^{S_d}$ (diagonal action), with the product Hermitian inner product ($\rho$ is real orthogonal, hence unitary), and
\[
\Pi_K:=\rho(e^K_{\mathrm{tr}})\otimes\rho(e^K_{\mathrm{sg}})\otimes1,\qquad\Pi'_K:=\rho(e^K_{\mathrm{sg}})\otimes\rho(e^K_{\mathrm{tr}})\otimes1 .
\]
We identify $S^R\otimes S^R$ with $\End(S^R)$ by $x\otimes y\mapsto xy^T$, so that $A\otimes B$ acts as $M\mapsto AMB^T$. As in the proof of
Corollary~\ref{cor:nonsc}, $\mathcal{T}:=\sum_{i<j}(i\,j)$ acts on $S^\lambda$ by the content sum $c(\lambda)$; for the rectangle, $e_R:=s-n$ is the content of
its corner and $c(R)=d\,e_R/2$.

\begin{lemma}\label{lem:S12dict}
There is a linear isomorphism $\mathrm{R}_s(n)_\tau\to V_\tau$, $f\mapsto m_f$, such that $f$ satisfies (S1) if and only if $\Pi_Km_f=0$, and (S2) if
and only if $\Pi'_Km_f=0$, for one (equivalently, every) $3$-set $K$.
\end{lemma}

\begin{proof}
This is the multilinear model of Steps~1 and~3 of the proof of Theorem~\ref{thm:matrixpair}, which do not use that $R$ is a square (as in the
proof of Theorem~\ref{thm:duality}); we give it in invariant form. (1) Write $M_n\otimes\mathbb{C}^3=V\otimes W\otimes U$ ($V=W=\mathbb{C}^n$ for rows and
columns, $U=\mathbb{C}^3$ for the slots). By Schur--Weyl duality on each factor, the polynomials of degree $d$ are
$\bigoplus_{\alpha,\beta,\gamma}S_\alpha V^*\otimes S_\beta W^*\otimes S_\gamma U^*\otimes(S^\alpha\otimes S^\beta\otimes S^\gamma)^{S_d}$. (2) The
$\mathrm{SL}_n\times\mathrm{SL}_n$-invariance keeps only $\alpha=\beta=R$, and the multidegree and the highest weight condition keep only $\gamma=\tau$,
with a line of highest weight vectors; so $f=h\otimes m_f$ with $h$ fixed and $m_f\in V_\tau$. (3) The coefficient of $t_1t_2t_3$ in (S1) is the
third derivative of $f$ in the directions $uy_{\sigma(a)}^T\otimes e_a$; after the symmetrization over the diagonal $S_3$ that the symmetric
tensor of $f$ allows, the alternated tensor is a nonzero multiple of $u^{\otimes3}\otimes(y_1\wedge y_2\wedge y_3)\otimes(e_1\wedge e_2\wedge e_3)$,
and these span $\mathrm{Sym}^3V\otimes\Lambda^3W\otimes\Lambda^3U$. As the powers $P^{\otimes(d-3)}$ span the symmetric tensors in the other
positions, (S1) holds if and only if $(e^K_{\mathrm{tr}}\otimes e^K_{\mathrm{sg}}\otimes e^K_{\mathrm{sg}})m_f=0$, with $K$ the last three positions. (4) For
$m\in V_\tau$ and $g\in S_K$, $(1\otimes1\otimes g)m=(g^{-1}\otimes g^{-1}\otimes1)m$; with $e^K_{\mathrm{tr}}g^{-1}=e^K_{\mathrm{tr}}$ and
$e^K_{\mathrm{sg}}g^{-1}=\sgn(g)e^K_{\mathrm{sg}}$ this gives $(e^K_{\mathrm{tr}}\otimes e^K_{\mathrm{sg}}\otimes e^K_{\mathrm{sg}})m=\Pi_Km$. For another
$3$-set $\pi K$, $\Pi_{\pi K}=(\pi\otimes\pi\otimes\pi)\Pi_K(\pi\otimes\pi\otimes\pi)^{-1}$ and $m$ is invariant. (5) For (S2) exchange $u$ and $y$, which
gives $\Lambda^3V\otimes\mathrm{Sym}^3W\otimes\Lambda^3U$, that is $\Pi'_K$.
\end{proof}

\begin{lemma}\label{lem:starsum}
For each $i\in[d]$, the star element $X^{(i)}=\sum_{j\ne i}(i\,j)$ acts on $S^R$ as the scalar $e_R=s-n$ (compare Theorem~\ref{thm:C}).
\end{lemma}

\begin{proof}
Let $\mathcal{T}_i$ be the sum of the transpositions that fix $i$; then $X^{(i)}=\mathcal{T}-\mathcal{T}_i$. The restriction of $S^R$ to the stabilizer
$S_{d-1}$ of $i$ is irreducible, of the shape $R$ minus its only removable cell, so $\mathcal{T}_i$ acts by $c(R)$ minus the content $e_R$ of that
cell. This is the classical fact that the Jucys--Murphy element $J_d$ acts by the content of the cell of $d$ \cite{Ju74,Mu81,OV96}, as $d$
always sits in the corner of a standard tableau of shape $R$.
\end{proof}

\begin{lemma}\label{lem:S12sum}
For every $M\in\End(S^R)$,
\[
\sum_K\rho(e^K_{\mathrm{tr}})\,M\,\rho(e^K_{\mathrm{sg}})=\sum_K\rho(e^K_{\mathrm{sg}})\,M\,\rho(e^K_{\mathrm{tr}}).
\]
\end{lemma}

\begin{proof}
For $A,B\in S_3$ put $D[A,B](M):=\sum_\iota\rho(\iota(A))\,M\,\rho(\iota(B))^T$, the sum over the $d(d-1)(d-2)$ injections $\iota\colon\{1,2,3\}\to[d]$,
where $\iota(A)$ acts as $A$ on $\iota(\{1,2,3\})$ through $\iota$ and fixes the other points. Relabelling $\iota$ gives
$D[A,B]=D[\pi A\pi^{-1},\pi B\pi^{-1}]$ for $\pi\in S_3$. Each $3$-set has six injections onto it, and
$36\,(e^K_{\mathrm{tr}}\otimes e^K_{\mathrm{sg}}-e^K_{\mathrm{sg}}\otimes e^K_{\mathrm{tr}})=\sum_{g,h\in S_K}(\sgn h-\sgn g)\,g\otimes h$, to which only the pairs
(even, odd) and (odd, even) contribute. Under simultaneous conjugation the pairs (even, odd) of $S_3$ form two classes, $(\mathrm{id},t)$ (three
pairs) and $(c^{\pm1},t)$ (six pairs), with $t$ a transposition and $c$ a $3$-cycle. With $\rho(e)^T=\rho(e)$ the lemma is therefore
$3D[t,\mathrm{id}]+6D[t,c]=3D[\mathrm{id},t]+6D[c,t]$, and it suffices to show $D[\mathrm{id},t]=D[t,\mathrm{id}]$ and $D[c,t]=D[t,c]$. First,
$\sum_\iota\iota(t)=2(d-2)\mathcal{T}$, so both $D[\mathrm{id},t](M)$ and $D[t,\mathrm{id}](M)$ are $2(d-2)c(R)M$. Second, take $c=(1\,2\,3)$ and
$t=(1\,2)$; for $\iota=(i,j,l)$, $\iota(c)=(i\,l)(i\,j)$ and $\iota(c)^{-1}=(i\,j)(i\,l)$. With $\operatorname{Ad}_{\mathcal{T}}(M):=\sum_t\rho(t)M\rho(t)$ and
Lemma~\ref{lem:starsum},
\[
D[c,t](M)=\sum_{i\ne j}\rho(X^{(i)}-(i\,j))\rho(i\,j)M\rho(i\,j)=2e_R\operatorname{Ad}_{\mathcal{T}}(M)-2c(R)M,
\]
and in the same way $D[t,c](M)=\sum_{i\ne j}\rho(i\,j)M\rho(i\,j)\rho(X^{(i)}-(i\,j))=2e_R\operatorname{Ad}_{\mathcal{T}}(M)-2c(R)M$.
\end{proof}

\begin{theorem}\label{thm:S12}
Let $s,n\ge1$ and $\tau\vdash ns$ with at most three rows. Then $f\in\mathrm{R}_s(n)_\tau$ satisfies (S1) if and only if it satisfies (S2). Hence
$\mathrm{K}_s(n)_\tau=\{f\in\mathrm{R}_s(n)_\tau:\text{(S1)}\}$, and, for $s=n$, by Theorem~\ref{thm:matrixpair}, the multiplicity of $\kappa$ in $K_{B(n,2)}$ is
$\dim\{f\in\mathrm{Pol}_\tau:\text{(S1)}\}$, with $\tau=\kappa'+(1,1,1)$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:S12sum}, read on $S^R\otimes S^R=\End(S^R)$ and tensored with the identity on $S^\tau$, gives $\sum_K\Pi_K=\sum_K\Pi'_K$. For
$m\in V_\tau$,
\[
\textstyle\sum_K|\Pi_Km|^2=\langle m,\sum_K\Pi_Km\rangle=\langle m,\sum_K\Pi'_Km\rangle=\sum_K|\Pi'_Km|^2 .
\]
As $m$ is $S_d$-invariant, $|\Pi_{\pi K}m|=|\Pi_Km|$ and $|\Pi'_{\pi K}m|=|\Pi'_Km|$ for all $\pi\in S_d$; so $|\Pi_Km|=|\Pi'_Km|$ for every $K$, and
Lemma~\ref{lem:S12dict} gives the claim.
\end{proof}

\begin{remark}\label{rem:S12}
(1) $\rho_R(e^K_{\mathrm{tr}})=0$ unless $R$ has at least three columns, and $\rho_R(e^K_{\mathrm{sg}})=0$ unless it has at least three rows; so both
tests are empty unless $s,n\ge3$, in accordance with Proposition~\ref{prop:smallsides}, and the smallest case with content is $R=(3,3,3)$.
(2) Tensoring both factors with the sign character maps (S1) for $(R,R)$ to (S2) for $(R',R')$, $R'=(n^s)$, and $g(R,R,\tau)=g(R',R',\tau)$
(Theorem~\ref{thm:duality}); at $s=n$ this gives equal dimensions of the two kernels for free. Theorem~\ref{thm:S12} says that they are the
same subspace. (3) The argument gives more on the whole space: a sum of positive operators has the intersection of their kernels as its
kernel, so $\bigcap_K\ker\Pi_K=\bigcap_K\ker\Pi'_K$ on $S^R\otimes S^R\otimes S^\tau$, without invariance (we do not use this). For one fixed $K$,
the two conditions can differ on $S^R\otimes S^R\otimes S^\tau$; on $V_\tau$ they coincide. (4) The rectangle is essential. The computation of
Lemma~\ref{lem:S12sum} for any $\lambda$ in place of $R$ gives
\[
\textstyle\sum_K\rho(e^K_{\mathrm{tr}})M\rho(e^K_{\mathrm{sg}})-\sum_K\rho(e^K_{\mathrm{sg}})M\rho(e^K_{\mathrm{tr}})=-\frac1{18}\sum_i\bigl[\rho(X^{(i)}),\sum_{j\ne i}\rho(i\,j)M\rho(i\,j)\bigr],
\]
which is in general not $0$; and with two rectangles $R_1$ (rows) and $R_2$ (columns) of the same size, $\sum_K\Pi_K-\sum_K\Pi'_K=
-(e_{R_1}-e_{R_2})(4\operatorname{Ad}_{\mathcal{T}}-d(d-4))/36$, with $\operatorname{Ad}_{\mathcal{T}}=\sum_t\rho_{R_1}(t)\otimes\rho_{R_2}(t)$; on $V_\tau$, $\operatorname{Ad}_{\mathcal{T}}=c(\tau)$, so there this is the
scalar $-(e_{R_1}-e_{R_2})(4c(\tau)-d(d-4))/36$, in general not $0$. (5) Lemma~\ref{lem:starsum} is classical; we did not find Lemma~\ref{lem:S12sum}, Theorem~\ref{thm:S12} or
Corollary~\ref{cor:S12} in the literature. The theory of Capelli operators for multiplicity-free actions \cite{HU91} does not apply directly,
as the action of $\mathrm{GL}_n\times\mathrm{GL}_n\times\mathrm{GL}_3$ on $\mathbb{C}^n\otimes\mathbb{C}^n\otimes\mathbb{C}^3$ is not multiplicity free.
(6) (Computations, not used.) In computations modulo primes with sampled rows at integer $s$, $n=3,\dots,6$ ($112$ pairs of $n$ and a type),
the kernels with and without the rows of (S2) agree (some of these runs are on a space larger than $\mathrm{R}_s(n)_\tau$, outside Theorem~\ref{thm:S12}); so do direct computations of $\mathrm{K}_s(n)_\tau$ from $f_s$ at
$(n,s)=(3,4),(4,3),(3,5),(5,3)$ ($22$ cases).
\end{remark}

A computation may therefore drop the rows of (S2) when its search space is exactly $\mathrm{R}_s(n)_\tau$; this does not cover a computation on a
larger space, or with finitely many sampled rows.

\emph{The pencil.} Let $\pi_3$, $\pi_{21}$, $\pi_{111}$ be the projections of $\Lambda^3(V\otimes W)=\mathrm{Sym}^3V\otimes\Lambda^3W\oplus
S_{21}V\otimes S_{21}W\oplus\Lambda^3V\otimes\mathrm{Sym}^3W$ onto its summands; on rank-one arguments, $\pi_3$ symmetrizes the row vectors,
\[
(\pi_3T)(u_1a_1^T,u_2a_2^T,u_3a_3^T)=\tfrac16\textstyle\sum_{\varrho\in S_3}T(u_{\varrho(1)}a_1^T,u_{\varrho(2)}a_2^T,u_{\varrho(3)}a_3^T),
\]
$\pi_{111}$ is the same with $\sgn(\varrho)$, and $\pi_{21}=1-\pi_3-\pi_{111}$. For a function $f$ of $P=(P_1,P_2,P_3)$ put
$\mathcal{C}_\lambda f(P):=(\pi_\lambda\Omega f(P))(P_1,P_2,P_3)$, with $\Omega f(P)$ as in Subsection~\ref{subsec:lowering}; for
$\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ and $s\in\mathbb{C}$ let $C_\lambda(s)\varphi$ be $\mathcal{C}_\lambda f_s$ at $P=(I,X,Y)$, as a function of
$(X,Y)$, where $f_s$ is built from $\varphi$ with exponent $s$. By Lemma~\ref{lem:identityJ}, $C_\lambda(s)=s\,\mathcal{Z}_\lambda-\mathcal{J}_\lambda$ is
affine in $s$, with $\mathcal{Z}_\lambda\varphi:=(\pi_\lambda(\tr\wedge\omega))(I,X,Y)$ and $\mathcal{J}_\lambda\varphi:=(\pi_\lambda(\mathfrak{L}\omega))(I,X,Y)$ at the base point $(X,Y)$ (Subsection~\ref{subsec:pencil}). Put $\operatorname{cap}(\tau):=(\tau_1+2)(\tau_2+1)\tau_3$, with $\tau=(ns-a-b,a,b)$; for non-integer $s$ it is the affine
expression $(ns-a-b+2)(a+1)b$.

\begin{lemma}\label{lem:S12capelli}
For $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ and every $s\in\mathbb{C}$, $C_3(s)\varphi+C_{21}(s)\varphi+C_{111}(s)\varphi=\operatorname{cap}(\tau)\varphi$.
\end{lemma}

\begin{proof}
The left side is $\mathcal{C}f_s=\Omega f_s(P)(P_1,P_2,P_3)=\sum_\sigma\sgn(\sigma)\,{:}E_{\sigma(1),1}E_{\sigma(2),2}E_{\sigma(3),3}{:}\,f_s$ at $P=(I,X,Y)$
(the polarization operators $E_{ab}$ of Subsection~\ref{subsec:lowering}, normally ordered: the $P$'s to the left). By Capelli's identity (in the
column-determinant form; \cite[\S1]{HU91}) it is the column determinant of $E+\operatorname{diag}(2,1,0)$, which acts on a highest weight vector of
weight $\tau$ by $\prod_i(\tau_i+3-i)=\operatorname{cap}(\tau)$. For integers $s\ge a+b$ this applies to the polynomial $f_s$
(Lemma~\ref{lem:rectangle}(ii)); both sides are affine in $s$, so it holds for every $s$.
\end{proof}

\begin{corollary}\label{cor:S12}
For every $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ and every $s\in\mathbb{C}$, $C_3(s)\varphi=C_{111}(s)\varphi$. The maps $C_\lambda(s)$ send
$\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ into itself, and $C_{21}(s)=\operatorname{cap}(\tau)-2C_3(s)$. At an integer $s$, $\mathcal{C}_3$ acts on
$\mathrm{R}_s(n)_\tau$ as $6\sum_K\Pi_K\ge0$, with kernel $\mathrm{K}_s(n)_\tau$.
\end{corollary}

\begin{proof}
\emph{Tensor model.} In the notation of the proof of Lemma~\ref{lem:S12dict}, the three slot derivatives in $\mathcal{C}_3f$ remove three tensor
positions; $\pi_3$ is $e_{\mathrm{tr}}$ on their $V$-parts, and the slot alternation, after the diagonal symmetrization, is $e_{\mathrm{sg}}$ on their
$U$-parts; on symmetric tensors this is $e_{\mathrm{tr}}\otimes e_{\mathrm{sg}}\otimes e_{\mathrm{sg}}$ on these positions. Reading the result as a
polynomial symmetrizes over $S_d$, which gives $c_d\sum_K(e^K_{\mathrm{tr}}\otimes e^K_{\mathrm{sg}}\otimes e^K_{\mathrm{sg}})$ with
$c_d=d(d-1)(d-2)/\binom d3=6$; on $V_\tau$ this is $6\sum_K\Pi_K$ (step (4) of that proof). Likewise $\mathcal{C}_{111}=6\sum_K\Pi'_K$ on $V_\tau$.
\emph{Equality.} Let $s\ge a+b$ be an integer. Then $f_s=\det(P_1)^{s-a-b}\tilde\varphi(\operatorname{adj}(P_1)P_2,\operatorname{adj}(P_1)P_3)$ is a polynomial
in $\mathrm{R}_s(n)_\tau$, $\tau=(ns-a-b,a,b)$ (Lemma~\ref{lem:rectangle}(ii), case $a+b\le s$; $\tau$ is a partition, as $a\ge b$ and $ns\ge2(a+b)\ge2a+b$ for $n\ge2$). By the tensor model and Lemma~\ref{lem:S12sum},
$\mathcal{C}_3f_s=\mathcal{C}_{111}f_s$ as polynomials; at $P=(I,X,Y)$ this is $C_3(s)\varphi=C_{111}(s)\varphi$. Both sides are affine in $s$, so they
agree for every $s$. \emph{Into $\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$.} At these $s$, $\mathcal{C}_3$ and $\mathcal{C}_{111}$ map $\mathrm{R}_s(n)_\tau$ into
itself (tensor model), and so does $\mathcal{C}_{21}$ by Lemma~\ref{lem:S12capelli}; the values at $P_1=I$ of elements of $\mathrm{R}_s(n)_\tau$ lie in
$\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ (Lemma~\ref{lem:rectangle}(ii)). So $C_\lambda(s)$ maps $\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ into itself at these $s$; as
$C_\lambda(s)=s\,\mathcal{Z}_\lambda-\mathcal{J}_\lambda$, so do $\mathcal{Z}_\lambda$ and $\mathcal{J}_\lambda$, hence $C_\lambda(s)$ for every $s$. The last
statement is the tensor model with Lemma~\ref{lem:S12dict}.
\end{proof}

Equal spectra of $C_3(s)$ and $C_{111}(s)$ would be automatic (they are exchanged by the transposition $\varphi\mapsto\varphi^T$, as in
Remark~\ref{rem:S12}(2)); Corollary~\ref{cor:S12} says that the operators are equal. (The argument also gives $C_3(s)=C_{111}(s)$ on every
conjugation-invariant $\varphi$, by Lemma~\ref{lem:S12sum} for every $\gamma$ in place of $\tau$; we do not use this.)

\subsection{The mirror $n\mapsto-n$}\label{subsec:mirror}
In this subsection $F=\mathbb{C}$ and $b=2$, and we keep the notation of Subsection~\ref{subsec:secondlayer}. Remark~\ref{rem:pencilcomp}(e)
records that the kernels of the pencil at $\kappa=2$ and $\kappa=-2$ are exchanged by $n\mapsto-n$ together with the sign
$(-1)^{\text{number of trace factors}}$ of each trace monomial. We prove this at $b=2$ for every $a$ (Theorem~\ref{thm:mirror}), for a formal
system whose specializations at the integers $n\ge a+6$ are the pencils, and deduce that $\kappa=-2$ is an eigenvalue for every even $a\ge4$ and
every $n\ge a+6$ (Corollary~\ref{cor:mirrorminus}). The mechanism is a $\mathbb{Z}/2$-grading in which $n$, $\kappa$ and the power sums are odd:
every row of the test splits into two parts of opposite parity, and on the kernel both parts vanish.

\emph{The formal system.} Let $\mathcal{M}$ be the set of trace monomials $m$ in $(A,B)$ of bidegree $(a,2)$ without a factor $\tr A$ or $\tr B$,
let $k(m)$ be the number of trace factors of $m$, and for $\mathbf{c}\in\mathbb{C}^{\mathcal{M}}$ put $\varphi_{\mathbf{c}}:=\sum_mc_m\,m$ and
$(\sigma\mathbf{c})_m:=(-1)^{k(m)}c_m$. As in the proof of Theorem~\ref{thm:secondlayer}, $z_l:=x_l-p_1/n$ and $P_k:=\sum_lz_l^k$, so $P_0=n$ and
$P_1=0$. For each $m$ there are symmetric polynomials $\mathsf{F}_m(s,t)$ and $\mathsf{G}_m(s,t)$, with coefficients in
$\mathbb{C}[1/n,P_2,\dots,P_a]$, such that the data \eqref{eq:Qtorus} of $m$ at $X=\operatorname{diag}(x)$ are
\[
\mathsf{F}_{rt}=\mathsf{F}_m(z_r,z_t)\quad(r\ne t),\qquad\mathsf{G}_{rt}=\mathsf{G}_m(z_r,z_t)+\delta_{rt}\,\mathsf{F}_m(z_r,z_r)
\]
(see the proof of Lemma~\ref{lem:mirrorD}; for example, $\tr(ABAB)$ has $\mathsf{F}=st$ and $\mathsf{G}=-(s^2+t^2)/n+P_2/n^2$). For $\kappa\in\mathbb{C}$
and $n\in\mathbb{C}\setminus\{0\}$ let $T(\kappa,n)$ be the following set of linear conditions on $\mathbf{c}$. Insert the data of $\varphi_{\mathbf{c}}$ into
(1) the components of $\mathsf{G}x=0$; (2) the components $\Psi_{pq}(e_i,e_l)$ of Proposition~\ref{prop:orderone}, for $p,q,i,l$ distinct (the
\emph{generic} order-one rows) and for $i=q$ (the \emph{coincident} ones); (3) the components $(e_i,e_l,e_m)$ of the right side of
Proposition~\ref{prop:orderzero} at $y=e_j$, for $j\notin\{i,l,m\}$ (generic) and for $j=i$ (coincident); all with the explicit coefficients
$x_l$ unshifted. Regard the coordinates that occur and the power sums $p_1,\dots,p_{a+2}$ as independent variables, with $\partial_wp_k=kx_w^{k-1}$,
and $n$ as a parameter, and require each component to vanish as a polynomial. (Each component of (2) and (3) involves at most four coordinates;
the sums over all coordinates in (1) raise the index of the power sums to at most $a+1$.) Each condition is linear in $\mathbf{c}$, with
coefficients in $\mathbb{C}[\kappa,1/n]$. Every shifted form (Propositions~\ref{prop:orderone} and~\ref{prop:orderzero}: $x_l\mapsto x_l+c$, also
with $c=-p_1/n$ or $c=-x_j$) gives the same polynomials: at each integer $n\ge a+6$ the forms agree as functions, hence as polynomials by the
independence in Corollary~\ref{cor:mirror}(i) below, and their coefficients are polynomials in $1/n$, so they agree for every $n\ne0$.

\emph{The grading.} Let $\mathcal{I}$ be the substitution $(\kappa,n,p_1,p_2,\dots)\mapsto(-\kappa,-n,-p_1,-p_2,\dots)$, with the coordinates
$x_r$ fixed. A polynomial $E$ in $\kappa$, $1/n$, the $p_k$ and the coordinates has \emph{parity} $\epsilon\in\mathbb{Z}/2$ if
$E\circ\mathcal{I}=(-1)^\epsilon E$. Since $p_1/n$ is fixed, every $z_l$ is fixed; and $P_k=\sum_j\binom kj(-p_1/n)^{k-j}p_j$ with $p_0=n$, so
every $P_k$ ($k\ge0$) is odd. The derivative of a coefficient through the power sums, $\mathcal{D}_w:=\sum_kkx_w^{k-1}\partial/\partial p_k$, is
odd; derivatives in the coordinates, divided differences and explicit coordinates are even.

\begin{lemma}[parity of the data]\label{lem:mirrorD}
For $m\in\mathcal{M}$ with $k=k(m)$, $\mathsf{F}_m$ has parity $k-1$ and $\mathsf{G}_m$ has parity $k$.
\end{lemma}

\begin{proof}
Here $X_0=\operatorname{diag}(z)$, $\tr(X_0^l)=P_l$ and $Y_0=Y-(\tr Y/n)I$. If both letters $B$ lie in one trace,
$m=\tr(A^iBA^jB)\prod_{l=1}^{k-1}\tr(A^{\lambda_l})$, and
\[
\tr(X_0^iY_0X_0^jY_0)=\tr(X_0^iYX_0^jY)-\tfrac2n\tr(Y)\tr(X_0^{i+j}Y)+\tfrac1{n^2}\tr(Y)^2P_{i+j}.
\]
Off-diagonal $Y$ gives $\mathsf{F}=\frac12(s^it^j+s^jt^i)$, of parity $0$. Diagonal $Y$ gives the diagonal part $\mathsf{F}(s,s)$ and
$\mathsf{G}=-\frac1n(s^{i+j}+t^{i+j})+\frac1{n^2}P_{i+j}$, of parity $1$; for $i+j=0$ the last term is $P_0/n^2=1/n$, of parity $1$ because
$P_0=n$ has parity $1$, and for $i+j=1$ it is $0$. The other $k-1$ factors are odd. If the two letters $B$ lie in two traces,
$m=\tr(A^iB)\tr(A^jB)\prod_{l=1}^{k-2}\tr(A^{\lambda_l})$ with $i,j\ge1$; then $\mathsf{F}=0$, and $\tr(X_0^iY_0)=\tr(X_0^iY)-(\tr Y/n)P_i$
gives $\mathsf{G}$ as the symmetrization of $s^it^j-\frac{P_j}{n}s^i-\frac{P_i}{n}t^j+\frac{P_iP_j}{n^2}$, of parity $0$; with the $k-2$
factors, parity $k$.
\end{proof}

For the rows, write $\psi^{(pq)}_w=\Lambda(z_p,z_q;z_w)$ for $w\notin\{p,q\}$ (Proposition~\ref{prop:orderone}), where $\Lambda:=L+C$ with
\begin{gather*}
L(s,s';t):=\mathcal{D}_t\mathsf{F}(s,s')-\frac{\mathsf{G}(s,t)-\mathsf{G}(s',t)}{s-s'},\\
C(s,s';t):=\frac{(s-t)\mathsf{F}(s,t)+(t-s')\mathsf{F}(t,s')+(s'-s)\mathsf{F}(s',s)}{(s-t)(t-s')}
\end{gather*}
($\mathcal{D}_t$ is $\mathcal{D}_w$ with $z_w=t$, that is, $x_w=t+p_1/n$; $C(z_p,z_q;z_w)=\mathsf{c}^{(pq)}_w$). For the data of $m$, $L$ is symmetric in $(s,s')$ of parity
$k(m)$, and $C$ is antisymmetric in $(s,s')$ of parity $k(m)-1$ (Lemma~\ref{lem:mirrorD}).

\begin{lemma}[parity of the rows]\label{lem:mirrorrows}
Let $m\in\mathcal{M}$, $k=k(m)$, and consider the rows of $T(\kappa,n)$ for the single function $m$, as polynomials.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For $p,q,i,l$ distinct let $R_{pq}:=\Psi_{pq}(e_i,e_l)$ and $R^\pm:=\frac12(R_{pq}\pm R_{qp})$. Then $R^+$ has parity $k+1$ and $R^-$ has
parity $k$.
\item The coincident row $\Psi_{pq}(e_q,e_l)$ is $R_{pq}$ with $x_i:=x_q$ (the generic row is a polynomial in $x_i$). This holds for every
symmetric datum $(\mathsf{F},\mathsf{G})$.
\item The generic order-zero rows have parity $k$. Each coincident order-zero row is a generic one with $x_i:=x_j$ plus a polynomial of parity $k+1$.
\item The components of $\mathsf{G}x$ have parity $k+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By Proposition~\ref{prop:orderone},
$R_{pq}=\kappa(\psi_l-\psi_i)-x_i(\partial_i\psi-\delta_i\psi)_l+x_l(\partial_l\psi-\delta_l\psi)_i-\frac{x_p\Theta_p-x_q\Theta_q}{x_{pq}}(e_i,e_l)$
with $\psi=\psi^{(pq)}$, and $R_{qp}$ is the same polynomial with $x_p$ and $x_q$ exchanged. Under this exchange the $L$-parts of the entries
$\psi_w$ and $\partial_i\psi_l=\mathcal{D}_i\psi_l$ are unchanged and their $C$-parts change sign. In
$\delta_i\psi=(\psi^{(pq)}-\psi^{(pi)})/x_{iq}-(\psi^{(pq)}-\psi^{(iq)})/x_{ip}$ it is the other way round: for a symmetric $\Lambda$ the exchange
changes the sign of $\delta_i\psi$, for an antisymmetric one it does not. The $\Theta$-term is unchanged, as numerator and denominator change sign;
its entries $\Theta_p(e_i,e_l)=\mathcal{D}_i\mathsf{G}(z_p,z_l)-\mathcal{D}_l\mathsf{G}(z_p,z_i)$ have parity $k+1$. Counting odd factors ($\kappa$,
$\mathcal{D}$), the unchanged terms $\kappa L$, $x\mathcal{D}L$, $x\,\delta C$ and the $\Theta$-term have parity $k+1$, and the terms that change
sign, $\kappa C$, $x\mathcal{D}C$ and $x\,\delta L$, have parity $k$.

(ii) The $\kappa$-terms agree: as $t\to s'$, $C(s,s';t)\to\partial_2\mathsf{F}(s,s')+(\mathsf{F}(s',s')-\mathsf{F}(s,s'))/(s-s')$, so
$\Lambda(z_p,z_q;z_q)=\mathcal{D}_q\mathsf{F}+\partial_2\mathsf{F}+\bigl(\mathsf{G}(z_q,z_q)+\mathsf{F}(z_q,z_q)-\mathsf{G}(z_p,z_q)-\mathsf{F}(z_p,z_q)\bigr)/x_{pq}$,
which is $\psi^{(pq)}_q$ of Proposition~\ref{prop:orderone} with $\mathsf{G}_{qq}=\mathsf{G}(z_q,z_q)+\mathsf{F}(z_q,z_q)$. The entries of the
$\delta_l$- and $\Theta_p$-terms are limits of the generic ones. Two differences remain:
$x_q\Lambda(z_q,z_q;z_l)/x_{pq}$ from $\partial_q\psi-\psi/x_{pq}$, and $x_q\bigl(\partial_1\mathsf{G}(z_q,z_l)-\mathcal{D}_l\mathsf{F}(z_q,z_q)\bigr)/x_{pq}$
from $\Theta_q(e_q,e_l)=\partial_q\mathsf{G}_{ql}-\partial_l\mathsf{G}_{qq}$. Their sum is $0$, since $C(s,s;t)=0$ and
$L(s,s;t)=\mathcal{D}_t\mathsf{F}(s,s)-\partial_1\mathsf{G}(s,t)$.

(iii) In the generic rows, $\kappa\,\eta\wedge\Theta_j-d^x\Theta_j$, every entry $\Theta_j(e_u,e_v)=\mathcal{D}_u\mathsf{G}(z_j,z_v)-\mathcal{D}_v\mathsf{G}(z_j,z_u)$
has parity $k+1$, and $\partial_u$ acts on it as $\mathcal{D}_u$; so the parity is $k$. For the coincident row use the shift $c=-x_j$
(so $\varpi_{jt}=\varpi_{rj}=1$ and all other $\varpi_{rt}=0$, as in the proof of Lemma~\ref{lem:elim}) and $x':=x-x_j$:
\[
D_3=\kappa(\Theta_{lm}-\Theta_{jm}+\Theta_{jl})+x'_l\partial_l\Theta_{jm}-x'_m\partial_m\Theta_{jl}-\Theta_{lm}-2\bigl(\mathsf{c}^{(jl)}_m-\mathsf{c}^{(jm)}_l\bigr),
\]
with $\Theta_{uv}:=\Theta_j(e_u,e_v)$. Here $\Theta_{jv}=[\mathcal{D}_j\mathsf{G}(z_j,z_v)-\mathcal{D}_v\mathsf{G}(z_j,z_j)]
+[\partial_1\mathsf{G}(z_j,z_v)-\mathcal{D}_v\mathsf{F}(z_j,z_j)]$, the first bracket of parity $k+1$ and the second of parity $k$. The first
brackets give exactly the generic row at $(e_i,e_l,e_m)$ with $x_i:=x_j$ (there $x'_i=0$ and $\Theta_{iv}$ becomes the first bracket). All other
terms, namely the second brackets with $\kappa$ or $x'\partial$, $-\Theta_{lm}$, and the $\mathsf{c}$-terms ($\mathsf{F}$ only), have parity $k+1$.

(iv) $(\mathsf{G}x)_r=\sum_t\mathsf{G}(z_r,z_t)x_t+\mathsf{F}(z_r,z_r)x_r$, and $\sum_tz_t^l\,x_t=P_{l+1}+(p_1/n)P_l$ is odd.
\end{proof}

\begin{theorem}\label{thm:mirror}
For every $a\ge2$, $\kappa\in\mathbb{C}$ and $n\in\mathbb{C}\setminus\{0\}$: $\mathbf{c}\in\ker T(\kappa,n)$ if and only if
$\sigma\mathbf{c}\in\ker T(-\kappa,-n)$.
\end{theorem}

\begin{proof}
Take as \emph{parts} the components of $\mathsf{G}x$, the $R^\pm$, the generic order-zero rows, and the two summands of each coincident
order-zero row in Lemma~\ref{lem:mirrorrows}(iii). By that lemma, each part $E$ satisfies $E_m\circ\mathcal{I}=\varepsilon_E(-1)^{k(m)}E_m$ for
all $m$, with a sign $\varepsilon_E$ independent of $m$. Let $\mathbf{c}\in\ker T(\kappa,n)$. Then every part vanishes at $\mathbf{c}$ identically:
the $R^\pm$ are combinations of rows, and the generic order-zero row vanishes identically in $x_i$, so its value at $x_i:=x_j$ vanishes and with it
the other summand. Hence
\[
\sum_m(\sigma\mathbf{c})_m\,E_m(-\kappa,-n,-p)=\varepsilon_E\sum_mc_m\,E_m(\kappa,n,p)=0
\]
identically, and as the $p_k$ are independent variables, $\sum_m(\sigma\mathbf{c})_mE_m(-\kappa,-n,p)=0$: each part of $T(-\kappa,-n)$ vanishes at
$\sigma\mathbf{c}$. Adding the parts, so do all rows of $T(-\kappa,-n)$ except the coincident order-one rows, and these follow by
Lemma~\ref{lem:mirrorrows}(ii). As $\sigma$ and $\mathcal{I}$ are involutions, the converse holds too.
\end{proof}

\begin{corollary}\label{cor:mirror}
Let $a\ge2$ and $\mathrm{Spec}_a:=\{(\kappa,n)\in\mathbb{C}\times\mathbb{C}^*:\ker T(\kappa,n)\ne0\}$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\mathrm{Spec}_a$ is Zariski closed and $\mathrm{Spec}_a=-\mathrm{Spec}_a$. For every integer $n\ge a+6$, $\mathbf{c}\mapsto\varphi_{\mathbf{c}}$ maps
$\ker T(\kappa,n)$ isomorphically onto the kernel of $\kappa\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$; so the fibre of
$\mathrm{Spec}_a$ over $n$ is the set of eigenvalues of the pencil there.
\item Let $\kappa(n)\in\mathbb{C}(n)$ and $\mathbf{c}(n)\in\mathbb{C}(n)^{\mathcal{M}}\setminus\{0\}$ with $0\ne\varphi_{\mathbf{c}(n)}$ in the kernel of
$\kappa(n)\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ for infinitely many integers $n\ge a+6$. Then $\varphi_{\sigma\mathbf{c}(-n)}$ is a nonzero element of the kernel of
$-\kappa(-n)\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ at every integer $n\ge a+6$ except the poles of $\kappa(-n)$ and $\mathbf{c}(-n)$ and the zeros of $\mathbf{c}(-n)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) The conditions of $T(\kappa,n)$ are the coefficients of finitely many polynomials, linear in $\mathbf{c}$ and polynomial in $\kappa$ and $1/n$;
so $\mathrm{Spec}_a$, where they have rank $<|\mathcal{M}|$, is closed, and it is symmetric by Theorem~\ref{thm:mirror}. Let $n\ge a+6$ be an
integer. Since $n\ge a+2$, the elements of $\mathcal{M}$ are linearly independent functions on $\mathfrak{sl}_n^2$ (for $n\ge d$ the trace monomials without
fixed points are linearly independent on traceless matrices, Subsection~\ref{subsec:matrixpair}). Next,
$\mathcal{E}\varphi=0$ if and only if $\mathsf{G}x=0$ (Subsection~\ref{subsec:secondlayer}). The test is linear in $Y$, so $Y=E_{pq}$ and diagonal
$Y$ suffice; base points with $X$ regular diagonal and corners with $u=\mathbf{1}$ suffice, by conjugation and density (a sufficiency not
needed in Subsection~\ref{subsec:secondlayer}); $\Psi_{pq}\wedge dx_p=0$ if and only if
$\Psi_{pq}(e_i,e_l)=0$ for all $i,l\ne p$; and Propositions~\ref{prop:orderone} and~\ref{prop:orderzero} give the rows (2) and (3). Each row is a
polynomial in at most four coordinates and $p_1,\dots,p_{a+2}$, and these are algebraically independent functions on $\mathbb{C}^n$ for $n\ge a+6$
(as in the proof of Lemma~\ref{lem:LWnonzero}); so a row vanishes as a function if and only if it vanishes as a polynomial.
(ii) $T(\kappa(n'),n')\,\mathbf{c}(n')=0$ holds for infinitely many integers $n'$ and is rational in $n'$, so it holds identically. Put $n'=-n$,
with $n$ not a pole of $\kappa(-n)$ or $\mathbf{c}(-n)$: by Theorem~\ref{thm:mirror}, $\sigma\mathbf{c}(-n)\in\ker T(-\kappa(-n),n)$, and (i) applies.
\end{proof}

\begin{corollary}\label{cor:mirrorminus}
For every even $a\ge4$ and every integer $n\ge a+6$, $\kappa=-2$ is an eigenvalue of the pencil $\kappa\mathcal{Z}-\mathcal{J}$ on
$\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$. (For $a=2$ every $\kappa$ is an eigenvalue, by Theorem~\ref{thm:pencil22}.)
\end{corollary}

\begin{proof}
Let $n\ge a+1$ and $\tau:=(2n-a-2,a,2)$, a partition. By Lemma~\ref{lem:rectangle}(i), $\dim\mathrm{R}_2(n)_\tau=g((2^n),(2^n),\tau)=
g((n,n),(n,n),\tau)$ (conjugating two of the three partitions does not change $g$). By the rule $s_{(n,n)}*s_{(n,n)}=\sum_\lambda s_\lambda$, over the
$\lambda\vdash2n$ with at most four parts which, padded with zeros to four parts, are all even or all odd \cite[(1.1)]{BWZ10} (credited there to
\cite[Theorem~I.1]{GWXZ09}), and as $\tau$ padded is $(2n-a-2,a,2,0)$, all even, $\mathrm{R}_2(n)_\tau\ne0$. Let $0\ne f\in\mathrm{R}_2(n)_\tau$,
which is $\mathrm{K}_2(n)_\tau$ (Proposition~\ref{prop:smallsides}). By Lemma~\ref{lem:rectangle}(ii), $0\ne\varphi_f\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$
and $f$ is the function $f_2$ built from $\varphi_f$; so $2\mathcal{Z}(\varphi_f)=\mathcal{J}(\varphi_f)$ by Corollary~\ref{cor:pencil}(b). By
Corollary~\ref{cor:mirror}(i), $(2,n)\in\mathrm{Spec}_a$ for every integer $n\ge a+6$. The intersection of $\mathrm{Spec}_a$ with the line
$\{\kappa=2\}\cong\mathbb{C}^*$ is closed and infinite, hence the whole line; by Theorem~\ref{thm:mirror}, $\mathrm{Spec}_a$ contains the line
$\{\kappa=-2\}$, and Corollary~\ref{cor:mirror}(i) gives the claim.
\end{proof}

\begin{remark}\label{rem:mirror}
(1) Theorem~\ref{thm:mirror} is the precise form of Remark~\ref{rem:pencilcomp}(e): there the kernels at $\kappa=\pm2$ were fitted as rational
functions of $n$, and Corollary~\ref{cor:mirror}(ii) is that statement for every rational family of eigenvectors at $b=2$ and $n\ge a+6$. We do
not claim that $\kappa$ and $-\kappa$ occur at the same $n$ when $\kappa$ depends on $n$; the families $\kappa=(\mu+a)/n$ are mapped to
themselves. If a constant $\kappa$ occurs at infinitely many integers $n\ge a+6$, then $-\kappa$ occurs at every integer $n\ge a+6$, by the
argument of Corollary~\ref{cor:mirrorminus}. For $a+2\le n\le a+5$ only one inclusion survives: a formal identity implies the functional one, so
$\varphi_{\mathbf{c}}$ is in the kernel of the pencil for every $\mathbf{c}\in\ker T(\kappa,n)$.
(2) The rows themselves are not homogeneous for the grading; only their parts under the exchange $p\leftrightarrow q$ are
(Lemma~\ref{lem:mirrorrows}). The rule $n\mapsto-n$ with a sign for each closed loop is classical folklore \cite{Ki71}, \cite[Ch.~13]{Cv08},
\cite{MV11}; for example $\dim S_\lambda(\mathbb{C}^{-n})=(-1)^{|\lambda|}\dim S_{\lambda'}(\mathbb{C}^n)$, and $\kappa=s$ is odd because $\det^s$
becomes $\mathrm{Ber}^{-s}$. We know no source that treats a test of this kind.
(3) (Computations, not used.) Lemma~\ref{lem:mirrorD} and Lemma~\ref{lem:mirrorrows}(i), (ii), (iv) were checked for every trace monomial at
$a=3,4,5$, and Lemma~\ref{lem:mirrorrows}(iii) at $a=3,4$, with $n$ symbolic; at $a=3$ the generic order-zero rows vanish identically, so $a=4$ is the first nontrivial check of~(iii). An independent program
confirms Theorem~\ref{thm:mirror} on the full system at $a=3,4$ ($\mathrm{Spec}$ at $n=-11$ is minus $\mathrm{Spec}$ at $n=11$, with $\sigma$
mapping each kernel onto the mirror kernel). The values $\kappa=\pm2$ occur at $(4,2)$ and $(6,2)$; they do not occur at $(3,2)$ for any $n\ge4$
(Theorem~\ref{thm:secondlayer}), nor at $(5,2)$ for $n=11,12$ (Remark~\ref{rem:secondlayer}(4)); for odd $a$ and $n\ge a+6$ they are absent
(Corollary~\ref{cor:oddrows}(i)).
\end{remark}

\subsection{Theorem Z-INJ at $b=2$ for every $n$}\label{subsec:Bzinj}
In this subsection $F=\mathbb{C}$, $n\ge3$ and $b=2$, and we keep the notation of Subsection~\ref{subsec:secondlayer}; for $v,v'\in\mathbb{C}^n$
we write $\mathsf{G}(v,v'):=v^T\mathsf{G}v'$. Theorem~\ref{thm:zinj} is proved in the stable range: the trace monomials without fixed points are
linearly independent for $n\ge d$, and the test values for $n\ge d+1$; so at $b=2$ it gives $\ker\mathcal{Z}\cap\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)=0$
for $a\ge3$ and $n\ge a+3$. We prove this for every $n\ge3$ (Corollary~\ref{cor:Bzinj}), from the $\kappa$-part of the test at $Y=E_{pq}$ alone
(Theorem~\ref{thm:Btwo}). On each triangle of coordinates these rows become a $3\times3$ system whose determinant has the factor $a-2$; at $a=2$ this
factor leaves exactly the line of $\tr([A,B]^2)$, the exception in Theorem~\ref{thm:zinj}.

\begin{lemma}[the $\kappa$-part at $Y=E_{pq}$]\label{lem:Brows}
Let $\varphi\in\mathcal{F}_{(a,2)}(n)$, $X=\operatorname{diag}(x)$ with distinct $x_l$, and $Y=E_{pq}$ with $p\ne q$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\mathcal{Z}(\varphi)(\mathbf{1}v_1^T,\mathbf{1}v_2^T,\mathbf{1}v_3^T)=2\,(\eta\wedge\psi^{(pq)}\wedge dx_p)(v_1,v_2,v_3)$ for all
$v_1,v_2,v_3\in\mathbb{C}^n$.
\item The following are equivalent: this vanishes for all $v_1,v_2,v_3$; it vanishes for $v_1=\mathbf{1}$ and all $v_2,v_3$;
$\psi^{(pq)}_w=\psi^{(pq)}_q$ for every $w\notin\{p,q\}$.
\item For distinct $l,k,m$ put $\mathsf{r}_{lkm}:=\psi^{(ml)}_k-\psi^{(ml)}_l$. Then
\[
\mathsf{r}_{lkm}=\mathsf{c}^{(ml)}_k+(\partial_k-\partial_l)\mathsf{F}_{lm}+\frac{\mathsf{F}_{lm}-\mathsf{G}(e_l-e_m,e_l-e_k)}{x_{ml}},\qquad
\mathsf{c}^{(ml)}_k=\frac{\mathsf{F}_{lk}-\mathsf{F}_{lm}}{x_{mk}}+\frac{\mathsf{F}_{km}-\mathsf{F}_{lm}}{x_{kl}}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $\mathcal{Z}(\varphi)=\tr\wedge\omega$ (Corollary~\ref{cor:pencil}), this is the corner formula $\tr\wedge\omega=2\,\eta\wedge\psi\wedge dx_p$
at the end of Step~1 of the proof of Proposition~\ref{prop:orderone}, which uses only $\varphi\in\mathcal{F}_{(a,2)}(n)$.
(b) Write $\psi:=\psi^{(pq)}$. The value at $v_1=\mathbf{1}$ is the contraction $\iota_{\mathbf{1}}(\eta\wedge\psi\wedge dx_p)=
n\,\psi\wedge dx_p-\eta\wedge\iota_{\mathbf{1}}(\psi\wedge dx_p)$; if it vanishes, then $\psi\wedge dx_p=\frac1n\,\eta\wedge\iota_{\mathbf{1}}(\psi\wedge dx_p)$,
so $\eta\wedge\psi\wedge dx_p=0$. So the first two conditions are equivalent. As $\eta\wedge dx_p\ne0$, $\eta\wedge\psi\wedge dx_p=0$ if and only if
$\psi=c_1\eta+c_2\,dx_p$ for some numbers $c_1,c_2$ (at each $x$); as $\psi$ has no $dx_p$-component, this says that $\psi_w$ is the same for every $w\ne p$.
(c) By the definitions in Subsection~\ref{subsec:secondlayer}, $\psi^{(ml)}_k=\partial_k\mathsf{F}_{ml}+(\mathsf{G}_{lk}-\mathsf{G}_{mk})/x_{ml}+
\mathsf{c}^{(ml)}_k$ and $\psi^{(ml)}_l=\partial_l\mathsf{F}_{ml}+(\mathsf{G}_{ll}-\mathsf{G}_{ml}-\mathsf{F}_{ml})/x_{ml}$, and
$\mathsf{G}_{lk}-\mathsf{G}_{mk}-\mathsf{G}_{ll}+\mathsf{G}_{ml}=-\mathsf{G}(e_l-e_m,e_l-e_k)$; $\mathsf{F}$ and $\mathsf{G}$ are symmetric.
\end{proof}

\begin{theorem}[the rows at $Y=E_{pq}$]\label{thm:Btwo}
Let $n\ge3$ and $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$, and suppose that at every base point $(\operatorname{diag}(x),E_{pq})$ with
distinct $x_l$ and $p\ne q$, $\mathcal{Z}(\varphi)(B_1,B_2,B_3)=0$ for $B_1=\mathbf{1}\mathbf{1}^T$ and all $B_2=\mathbf{1}v^T$, $B_3=\mathbf{1}v'^T$; equivalently
(Lemma~\ref{lem:Brows}), $\mathsf{r}_{lkm}=0$ for all distinct $l,k,m$, at every $x$ with distinct coordinates. If $a\ge3$, then $\varphi=0$. If
$a=2$, then $\varphi$ is a multiple of $\tr([A,B]^2)$, and $\tr([A,B]^2)$ satisfies the hypothesis.
\end{theorem}

\begin{proof}
Put $\varrho_{lm}:=\frac12\mathsf{G}(e_l-e_m,e_l-e_m)$.

\emph{Step 1 (exchange of $l$ and $m$).} By Lemma~\ref{lem:Brows}(c), with $\mathsf{c}^{(lm)}_k=-\mathsf{c}^{(ml)}_k$, $x_{lm}=-x_{ml}$,
$(e_l-e_k)+(e_m-e_k)=e_l+e_m-2e_k$ and $(e_l-e_k)-(e_m-e_k)=e_l-e_m$,
\begin{gather*}
0=\mathsf{r}_{lkm}+\mathsf{r}_{mkl}=(2\partial_k-\partial_l-\partial_m)\mathsf{F}_{lm}-\frac{\mathsf{G}(e_l-e_m,e_l+e_m-2e_k)}{x_{ml}},\tag{$\Sigma$}\\
0=\mathsf{r}_{lkm}-\mathsf{r}_{mkl}=2\mathsf{c}^{(ml)}_k+(\partial_m-\partial_l)\mathsf{F}_{lm}+\frac{2(\mathsf{F}_{lm}-\varrho_{lm})}{x_{ml}}.\tag{$\Delta$}
\end{gather*}

\emph{Step 2 ($\varrho$ from $\mathsf{F}$).} Let first $\sum_lx_l=0$. For $k\notin\{l,m\}$, ($\Sigma$) and
$\mathsf{G}(e_l-e_m,e_l+e_m)=\mathsf{G}_{ll}-\mathsf{G}_{mm}$ give
\[
\mathsf{G}(e_l-e_m,e_k)=\tfrac12(\mathsf{G}_{ll}-\mathsf{G}_{mm})-\tfrac12x_{ml}(2\partial_k-\partial_l-\partial_m)\mathsf{F}_{lm},
\]
and $\mathsf{G}(e_l-e_m,e_l)=\mathsf{G}_{ll}-\mathsf{G}_{lm}$, $\mathsf{G}(e_l-e_m,e_m)=\mathsf{G}_{lm}-\mathsf{G}_{mm}$. As $\mathcal{E}\varphi=0$, $\mathsf{G}x=0$,
so $0=\sum_kx_k\,\mathsf{G}(e_l-e_m,e_k)$. Insert these values, use $\sum_{k\notin\{l,m\}}x_k=-(x_l+x_m)$ (the only use of $\sum_lx_l=0$) and Euler's
identity $\sum_kx_k\partial_k\mathsf{F}_{lm}=a\mathsf{F}_{lm}$: the $\mathsf{G}$-terms add up to $x_{lm}\varrho_{lm}$ and the $\mathsf{F}$-terms to
$\frac12x_{lm}\bigl(2a\mathsf{F}_{lm}-x_{lm}(\partial_l-\partial_m)\mathsf{F}_{lm}\bigr)$. Dividing by $x_{lm}$,
\[
\varrho_{lm}=-a\mathsf{F}_{lm}+\tfrac12x_{lm}(\partial_l-\partial_m)\mathsf{F}_{lm}.
\]
Both sides are invariant under $x\mapsto x+c\mathbf{1}$, so this holds at every $x$ with distinct coordinates. In ($\Delta$),
$(\mathsf{F}_{lm}-\varrho_{lm})/x_{ml}=(a+1)\mathsf{F}_{lm}/x_{ml}+\frac12(\partial_l-\partial_m)\mathsf{F}_{lm}$, and the derivative terms cancel:
\[
(a+1)\,\mathsf{F}_{lm}=x_{lm}\,\mathsf{c}^{(ml)}_k=x_{ml}\Bigl(\frac{\mathsf{F}_{lm}-\mathsf{F}_{km}}{x_{kl}}+\frac{\mathsf{F}_{lm}-\mathsf{F}_{lk}}{x_{mk}}\Bigr)
\tag{$\star$}
\]
for all distinct $l,k,m$, at every $x$ with distinct coordinates.

\emph{Step 3 (one triangle).} Fix distinct $l,k,m$ and put $f_1:=\mathsf{F}_{lm}$, $f_2:=\mathsf{F}_{lk}$, $f_3:=\mathsf{F}_{km}$, $\alpha:=x_{kl}$,
$\beta:=x_{mk}$ and $\gamma:=\alpha+\beta=x_{ml}$. Cleared of denominators, ($\star$) for the edges $lm$, $lk$, $km$ (with third vertices $k$, $m$, $l$)
reads
\begin{gather*}
(\gamma^2-(a+1)\alpha\beta)f_1-\alpha\gamma f_2-\beta\gamma f_3=0,\qquad
\alpha\gamma f_1-(\alpha^2+(a+1)\beta\gamma)f_2-\alpha\beta f_3=0,\\
\beta\gamma f_1-\alpha\beta f_2-(\beta^2+(a+1)\alpha\gamma)f_3=0.
\end{gather*}
Up to the signs of the last two equations, this is $\mathsf{K}(f_1,f_2,f_3)^T=0$ with
\[
\mathsf{K}:=\mathbf{w}\mathbf{w}^T+(a+1)\mathsf{D},\qquad\mathbf{w}:=(\gamma,-\alpha,-\beta)^T,\qquad\mathsf{D}:=\operatorname{diag}(-\alpha\beta,\beta\gamma,\alpha\gamma).
\]
Since $\mathbf{w}^T\mathsf{D}^{-1}\mathbf{w}=-\frac{\gamma^2}{\alpha\beta}+\frac{\alpha^2}{\beta\gamma}+\frac{\beta^2}{\alpha\gamma}=\frac{\alpha^3+\beta^3-\gamma^3}{\alpha\beta\gamma}=-3$,
the determinant formula for a rank-one update gives
\[
\det\mathsf{K}=(a+1)^3\det\mathsf{D}\,\Bigl(1+\frac{\mathbf{w}^T\mathsf{D}^{-1}\mathbf{w}}{a+1}\Bigr)=-(a+1)^2(a-2)\,\alpha^2\beta^2\gamma^2 .
\]
For $a\ge3$ this is not $0$, as the coordinates are distinct; so $f_1=f_2=f_3=0$. As $n\ge3$, every pair $\{l,m\}$ lies in a triangle, so
$\mathsf{F}_{lm}=0$ for all $l\ne m$.

\emph{Step 4 ($\mathsf{G}$).} With $\mathsf{F}=0$, Step~2 gives $\varrho_{lm}=0$, that is $\mathsf{G}_{lm}=(\mathsf{G}_{ll}+\mathsf{G}_{mm})/2$ for all $l\ne m$.
Then $0=(\mathsf{G}\mathbf{1})_l=(n\mathsf{G}_{ll}+\tr\mathsf{G})/2$ for every $l$, so all $\mathsf{G}_{ll}$ are equal to one number $g_0$, $\mathsf{G}=g_0\mathbf{1}\mathbf{1}^T$,
and $\mathsf{G}\mathbf{1}=0$ gives $g_0=0$. By \eqref{eq:Qtorus}, $\tilde\varphi$ vanishes at every $(X,Y)$ with $X$ diagonal with distinct
entries; the $\mathrm{GL}_n$-saturation of this set is dense, so $\varphi=0$.

\emph{The case $a=2$.} Here $3\mathsf{D}$ is invertible and $\mathbf{w}\mathbf{w}^T$ has rank $1$, so $\mathsf{K}$ has rank $2$, and its kernel is spanned by
$\mathsf{D}^{-1}\mathbf{w}$ (as $\mathsf{K}\mathsf{D}^{-1}\mathbf{w}=\mathbf{w}(\mathbf{w}^T\mathsf{D}^{-1}\mathbf{w}+3)=0$), which is proportional to
$(\gamma^2,\alpha^2,\beta^2)$. So on each triangle $T$ there is a function $\chi_T$ of $x$ with $\mathsf{F}_{rt}=\chi_T\,x_{rt}^2$ on the three edges of $T$.
Two triangles with a common edge have the same $\chi_T$ ($x_{rt}\ne0$), and any two triangles are joined by a chain of triangles in which
consecutive ones share an edge; so $\chi_T=\chi$ for all $T$. Then $x_{13}^2\mathsf{F}_{12}=x_{12}^2\mathsf{F}_{13}$ as polynomials, so $x_{12}^2$ divides
$\mathsf{F}_{12}$, and $\chi=\mathsf{F}_{12}/x_{12}^2$ is a polynomial of degree $a-2=0$, a constant. If $\varphi$ and $\varphi'$ satisfy the hypothesis
and have the same $\mathsf{F}$, then $\varphi-\varphi'$ satisfies it with $\mathsf{F}=0$, and Steps~2 and~4 (which do not use $a\ge3$) give
$\varphi=\varphi'$. Finally $\tr([A,B]^2)\in\mathcal{F}^{\mathcal{E}}_{(2,2)}(n)$, as $[A,B+tA]=[A,B]$; at $X=\operatorname{diag}(x)$,
$[X,Y]_{rt}=x_{rt}Y_{rt}$ gives $\mathsf{F}_{rt}=-x_{rt}^2$ and $\mathsf{G}=0$ (as in Remark~\ref{rem:secondlayer}(3)), and the terms of
$\mathsf{r}_{lkm}$ in Lemma~\ref{lem:Brows}(c) are $-(2x_l-x_k-x_m)$ and $-(x_l+x_k-2x_m)$ (from $\mathsf{c}^{(ml)}_k$), $2x_{lm}$ and $x_{lm}$,
which add up to $0$. So $\varphi=-\chi\tr([A,B]^2)$.
\end{proof}

\begin{corollary}[Z-INJ at $b=2$]\label{cor:Bzinj}
Let $n\ge3$, $a\ge3$ and $h:=\dim\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\mathcal{Z}(\varphi)\ne0$ for every $0\ne\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$.
\item For all but at most $h$ values of $\kappa$, the rows of Proposition~\ref{prop:orderone} (the test at the base points
$(\operatorname{diag}(x),E_{pq})$ on the corners $\mathbf{1}v_k^T$) are injective on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$. In particular the pencil
$\kappa\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ has at most $h$ eigenvalues.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) If $\mathcal{Z}(\varphi)=0$ at every base point and for all $u,y_1,y_2,y_3$, then in particular the hypothesis of Theorem~\ref{thm:Btwo} holds
($u=\mathbf{1}$, $y_1=\mathbf{1}$), so $\varphi=0$. (b) Each row is a linear form $\kappa\ell-\ell'$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$, where $\ell$
is the corresponding row of $\mathcal{Z}$. The rows with $v_1=\mathbf{1}$ are among them, so by Theorem~\ref{thm:Btwo} the forms $\ell$ have no
common zero other than $0$, so some $h$ of them, $\ell_1,\dots,\ell_h$, are linearly independent. For a basis $\varphi_1,\dots,\varphi_h$,
$\det\bigl(\kappa\ell_i(\varphi_j)-\ell'_i(\varphi_j)\bigr)$ is a polynomial in $\kappa$ of degree $h$ with leading coefficient
$\det(\ell_i(\varphi_j))\ne0$; outside its at most $h$ roots these $h$ rows are injective. An eigenvalue (a $\kappa$ with
$\kappa\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ for some $\varphi\ne0$, at every base point and for all $u,y_1,y_2,y_3$) is one of these roots.
\end{proof}

\begin{remark}\label{rem:Btwo}
(1) At $b=2$ and $n\ge a+3$, Corollary~\ref{cor:Bzinj}(a) follows from Theorem~\ref{thm:zinj}; for $3\le n\le a+2$ it is new. The mechanism differs
from the proof of Theorem~\ref{thm:zinj}: a $3\times3$ system on each triangle of coordinates instead of a graph Laplacian, and the exception
$(a,b)=(2,2)$ appears as the factor $a-2$ of $\det\mathsf{K}$.

(2) The proof uses the conjugation invariance, the degree $2$ in $Y$ (through \eqref{eq:Qtorus}), the invariances under $X\mapsto X+cI$ and $Y\mapsto Y+cI$,
the homogeneity, and $\mathcal{E}\varphi=0$ only through $\mathsf{G}x=0$; no computer. Lemma~\ref{lem:Brows}(a) is Step~1 of the proof of
Proposition~\ref{prop:orderone}. Corollary~\ref{cor:Bzinj}(b) bounds the number of eigenvalues and says nothing about which values occur; compare
Conjecture~\ref{conj:L2}.

(3) (Computations, not used.) Exact computations over $\mathbb{Q}$, with bases of $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ built from trace monomials and
$\omega$ computed from its definition, confirm
\[
\omega(E_{lk},E_{km})+\omega(E_{kk},E_{lm})-\omega(E_{ll},E_{lm})=2\mathsf{r}_{lkm}
\]
at the base points $(\operatorname{diag}(x),E_{ml})$ for all ordered triples $(l,k,m)$, and give rows $\mathsf{r}_{lkm}$ of rank $h$, for $a=3,4,5$ at $n=3$ and $n=5$, for $a=3,\dots,7$ at $n=4$, and for $(a,n)=(3,6)$; at $a=2$ ($n=3,4,5$), $\tr([A,B]^2)$ satisfies the rows.
Independent computations modulo the prime $999983$ give $\ker\mathcal{Z}\cap\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)=0$ for $a=3,\dots,7$ at $n=3$,
for $a=3,\dots,6$ at $n=4$, and for $(a,n)=(3,5),(4,5),(3,6)$, and the line of $\tr([A,B]^2)$ for $(a,n)=(2,3),(2,4)$.
\end{remark}

\subsection{The slice rows and Theorem Z-INJ at $b=3$}\label{subsec:Bthree}
In this subsection $F=\mathbb{C}$, $b=3$ and $n\ge4$ unless said, and we use $\beta$, $\omega$ and $\mathcal{Z}$ of Subsection~\ref{subsec:pencil}.
We write $D:=\operatorname{diag}(x)$ with distinct $x_p$, $x_{pq}:=x_p-x_q$, $\theta_{pq}:=1/x_{qp}$ and $\Delta_{pq}:=e_p-e_q$. Every pair $(X,Y)$
with $X$ regular semisimple is conjugate to a \emph{base point} $(D,Z+\operatorname{diag}(y))$ with $Z$ off-diagonal; the base points with $y=0$
are the \emph{slice points} $(D,Z)$ (so $(D_0,Z)\in\mathcal{S}$, Subsection~\ref{subsec:sorder}). We show that the rows of $\mathcal{Z}$ at the slice
points listed in Lemma~\ref{lem:Bthreecoef} vanish on $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$ exactly when $\tilde\varphi$ at the base points
depends only on $x$ and $y$ (Theorem~\ref{thm:Bthree}). With Lemma~\ref{lem:LemmaY}, which kills that part with the rows at the base points
with $y\ne0$, this gives Theorem~\ref{thm:zinj} at $b=3$ for every $n\ge4$ (Corollary~\ref{cor:Bthreezinj}). Lemma~\ref{lem:order} extends
Lemma~\ref{lem:LemmaY} to every order $k\ge2$ in $y$, for every $(a,b)$ and $n\ge3$, and so reduces Theorem~\ref{thm:zinj} to the parts of degree $0$
and $1$ in $y$ (Corollary~\ref{cor:orderred}). At a base point $(D,Y)$, $\beta(U,V)=
\partial_X[U]\,\partial_Y[V]\,\tilde\varphi(D,Y)$. Differentiating the conjugation invariance at $g=\exp(\epsilon E_{pq})$, with
$[E_{pq},D]=x_{qp}E_{pq}$, and then along $V$ in $Y$, gives for every $Y$
\begin{equation}\label{eq:Bthreebeta}
\beta(E_{pq},V)=-\theta_{pq}\bigl[\partial_Y^2\tilde\varphi([E_{pq},Y],V)+\partial_Y[[E_{pq},V]]\tilde\varphi\bigr]\quad(p\ne q),\qquad
\beta(E_{pp},V)=\partial_{x_p}\partial_Y[V]\tilde\varphi,
\end{equation}
and $[E_{pq},Z]=Z_{qp}(E_{pp}-E_{qq})+\sum_{r\notin\{p,q\}}Z_{qr}E_{pr}-\sum_{r\notin\{p,q\}}Z_{rp}E_{rq}$ for $Z$ off-diagonal.

\emph{Corners.} For $B_i=uy_i^T$ ($i=1,2,3$), $\tr B_i=u\cdot y_i$, so $\mathcal{Z}(\varphi)(B_1,B_2,B_3)=\mathsf{Q}_u(y_1,y_2,y_3)$ with
$\mathsf{Q}_u:=u\wedge\omega^u$ and $\omega^u(y,z):=\omega(uy^T,uz^T)$ (conventions of Subsection~\ref{subsec:firstlayer}, $u$ read as the $1$-form
$y\mapsto u\cdot y$). The \emph{slice rows} are the following coefficients of $\mathsf{Q}_u$, as a polynomial in $u$, at the slice points.

\begin{lemma}[the slice rows]\label{lem:Bthreecoef}
On the basis $e_i\wedge e_j\wedge e_h$, the coefficient of $u_l^3$ in $\mathsf{Q}_u$ has the entries $\omega(E_{lj},E_{lh})$ at $e_l\wedge e_j\wedge e_h$
\emph{(the rows $[l^3]$)}, and the coefficient of $u_l^2u_k$ ($k\ne l$) has the entries \emph{(the rows $[l^2k]$)}
\begin{gather*}
\mathsf{c}(l,k,m):=\omega(E_{lk},E_{km})+\omega(E_{kk},E_{lm})-\omega(E_{ll},E_{lm})\ \text{ at } e_l\wedge e_k\wedge e_m,\\
\mathsf{P}(l,k;i,j):=\omega(E_{li},E_{kj})+\omega(E_{ki},E_{lj})\ \text{ at } e_l\wedge e_i\wedge e_j\ (\{i,j\}\cap\{l,k\}=\emptyset),\\
\omega(E_{li},E_{lj})\ \text{ at } e_k\wedge e_i\wedge e_j\ (l\notin\{i,j\}).
\end{gather*}
\end{lemma}

\begin{proof}
$\omega^u=\sum_{\alpha,\gamma}u_\alpha u_\gamma\,\omega^{(\alpha\gamma)}$ with $\omega^{(\alpha\gamma)}(y,z):=\frac12\sum_{s,t}y_sz_t\bigl(
\omega(E_{\alpha s},E_{\gamma t})+\omega(E_{\gamma s},E_{\alpha t})\bigr)$, which is alternating. So the coefficient of $u_l^3$ is
$e_l\wedge\omega^{(ll)}$ and that of $u_l^2u_k$ is $e_k\wedge\omega^{(ll)}+2e_l\wedge\omega^{(lk)}$; evaluate at $(e_l,e_j,e_h)$,
$(e_l,e_k,e_m)$, $(e_l,e_i,e_j)$ and $(e_k,e_i,e_j)$.
\end{proof}

\begin{lemma}[the shape at $b=3$]\label{lem:Bthreeshape}
Let $\varphi\in\mathcal{F}_{(a,3)}(n)$ and $\Phi(x,y,Z):=\tilde\varphi(D,Z+\operatorname{diag}(y))$. Then
\[
\Phi=\sum_{\text{directed }3\text{-cycles}}\mathsf{F}_{pqr}Z_{pq}Z_{qr}Z_{rp}+\sum_sy_s\,\mathsf{N}_s(Z)+\mathsf{C}(x;y),\qquad
\mathsf{N}_s(Z):=\sum_{p\ne q}\mathsf{n}^s_{pq}Z_{pq}Z_{qp},
\]
with $\mathsf{F}_{pqr}=\mathsf{F}_{qrp}=\mathsf{F}_{rpq}$ (the two orientations $\mathsf{F}_{pqr}$, $\mathsf{F}_{qpr}$ of a triangle are independent),
$\mathsf{n}^s_{pq}=\mathsf{n}^s_{qp}$ and $\mathsf{C}$ a cubic form in $y$; there is no term $y_sy_tZ_{pq}$. $\mathsf{F}$, $\mathsf{n}$, $\mathsf{C}$ are
polynomials in $x$, homogeneous of degree $a$ and invariant under $x\mapsto x+c\mathbf{1}$, and $\sum_s\mathsf{n}^s_{pq}=0$. If
$\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$, then $\sum_sx_s\mathsf{n}^s_{pq}=0$.
\end{lemma}

\begin{proof}
$\Phi$ has degree $3$ in $(y,Z)$, and conjugation by invertible diagonal matrices fixes $D$; $Z_{pq}$ has weight $e_p-e_q$ and $y_s$ weight $0$.
A monomial of weight $0$ and degree $3$ is a directed $3$-cycle, $y_s$ times a $2$-cycle $Z_{pq}Z_{qp}$, or $y_sy_ty_u$; $y_sy_tZ_{pq}$ has weight
$e_p-e_q\ne0$. $Y\mapsto Y+cI$ does not change $\tilde\varphi$, so $\sum_s\partial\Phi/\partial y_s=0$, whose $Z^2$-part gives $\sum_s\mathsf{n}^s_{pq}=0$.
As $\widetilde{\mathcal{E}\varphi}(D,Y)=\partial_Y[D]\tilde\varphi=\sum_sx_s\partial\Phi/\partial y_s$, whose $y^0$-part is $\sum_sx_s\mathsf{N}_s(Z)$,
$\mathcal{E}\varphi=0$ gives $\sum_sx_s\mathsf{n}^s_{pq}=0$.
\end{proof}

Each directed $3$-cycle is counted once (a rotation is the same cycle), and the coefficient of $y_sZ_{pq}Z_{qp}$ in $\Phi$ is $2\mathsf{n}^s_{pq}$.
Lemma~\ref{lem:Bthreeshape} is the analogue at $b=3$ of the torus form \eqref{eq:Qtorus}. At $y=0$:
$\partial\Phi/\partial Z_{pq}=\sum_{r\notin\{p,q\}}\mathsf{F}_{pqr}Z_{qr}Z_{rp}$, $\partial\Phi/\partial y_s=\mathsf{N}_s(Z)$,
$\partial^2\Phi/\partial Z_{pq}\partial Z_{qr}=\mathsf{F}_{pqr}Z_{rp}$ ($p,q,r$ distinct), $\partial^2\Phi/\partial Z_{ij}\partial Z_{hk}=0$ unless
$Z_{ij}Z_{hk}$ is part of a $3$-cycle, $\partial^2\Phi/\partial y_s\partial Z_{pq}=2\mathsf{n}^s_{pq}Z_{qp}$, and $\partial^2\Phi/\partial y_s\partial y_t=0$.
\emph{Spectator notation:} for an index $r$ put $\mathsf{f}^{(r)}_{pq}:=\mathsf{F}_{pqr}$ ($p,q\ne r$; $\mathsf{f}^{(r)}_{qp}=\mathsf{F}_{qpr}$ is the
other orientation) and $\mathsf{M}^{(r)}(s,t):=\mathsf{n}^s_{tr}$ ($s$ any index, $t\ne r$; the first slot is the $y$-index, the second an edge
index, and $\mathsf{M}^{(r)}$ is not symmetric). Then $\mathbf{1}^T\mathsf{M}^{(r)}=0$, $x^T\mathsf{M}^{(r)}=0$ (if $\mathcal{E}\varphi=0$) and
$\mathsf{n}^s_{tr}=\mathsf{M}^{(r)}(s,t)=\mathsf{M}^{(t)}(s,r)$. For a vector $v$ and $p\ne q$ put $D_{pq}(v):=(v_p-v_q)/x_{pq}$.

\begin{lemma}[the slice rows in closed form]\label{lem:Bthreerows}
Let $\varphi\in\mathcal{F}_{(a,3)}(n)$, at a slice point $(D,Z)$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For distinct $l,j,h$: $\omega(E_{lj},E_{lh})=Z_{jl}Z_{hl}\bigl\{\theta_{lh}\bigl[2(\mathsf{n}^l_{lj}-\mathsf{n}^h_{lj})-\mathsf{F}_{ljh}\bigr]
-\theta_{lj}\bigl[2(\mathsf{n}^l_{lh}-\mathsf{n}^j_{lh})-\mathsf{F}_{lhj}\bigr]\bigr\}$.
\item For distinct $l,k,m$: $\mathsf{c}(l,k,m)=\sum_{r\notin\{l,m\}}\mathsf{c}_r(l,k,m)\,Z_{mr}Z_{rl}$, where for $r\notin\{l,k,m\}$, with
$\mathsf{f}:=\mathsf{f}^{(r)}$ and $\mathsf{M}:=\mathsf{M}^{(r)}$,
\[
\mathsf{c}_r(l,k,m)=\theta_{lk}(\mathsf{f}_{km}-\mathsf{f}_{lm})+\theta_{km}(\mathsf{f}_{lk}-\mathsf{f}_{lm})+(\partial_k-\partial_l)\mathsf{f}_{lm}
+\theta_{lm}\mathsf{f}_{lm}-2\theta_{lm}\mathsf{M}(\Delta_{lk},\Delta_{lm}),
\]
and for $r=k$ (the \emph{near} term), with $\mathsf{f}:=\mathsf{f}^{(k)}$ and $\mathsf{M}:=\mathsf{M}^{(k)}$,
\[
\mathsf{c}_k(l,k,m)=(\partial_k-\partial_l)\mathsf{f}_{lm}+(\theta_{lm}-\theta_{lk}-\theta_{km})\mathsf{f}_{lm}-2\theta_{lm}\mathsf{M}(\Delta_{lk},\Delta_{lm})
+\mathsf{X},\quad\text{where}
\]
\[
\mathsf{X}:=-2\theta_{lk}\mathsf{M}(\Delta_{lk},e_m)-2\theta_{km}\mathsf{M}(\Delta_{mk},e_l).
\]
\item For distinct $l,k,i,j$: $\mathsf{P}(l,k;i,j)=\mathsf{A}\,Z_{il}Z_{jk}+\mathsf{B}\,Z_{ik}Z_{jl}$ with
\[
\mathsf{A}=-2\theta_{li}(\mathsf{n}^l_{kj}-\mathsf{n}^i_{kj})+2\theta_{kj}(\mathsf{n}^k_{li}-\mathsf{n}^j_{li})-\theta_{ki}(\mathsf{F}_{klj}-\mathsf{F}_{lji})
+\theta_{lj}(\mathsf{F}_{lki}-\mathsf{F}_{kij}),
\]
and $\mathsf{B}$ the same with $l$ and $k$ exchanged ($\mathsf{P}$ is symmetric in $l,k$).
\item With $\mathsf{f}:=\mathsf{f}^{(k)}$ and $\mathsf{M}:=\mathsf{M}^{(k)}$, the coefficient of $Z_{lk}Z_{mk}$ in the row $[k^3]$ at $(e_k,e_l,e_m)$ (that
is, (i) with apex $k$) vanishes if and only if $\theta_{km}\mathsf{f}_{lm}-\theta_{kl}\mathsf{f}_{ml}=2\theta_{km}\mathsf{M}(\Delta_{km},e_l)
-2\theta_{kl}\mathsf{M}(\Delta_{kl},e_m)=\mathsf{X}$. So where the rows $[l^3]$ vanish, the near term is
\[
\mathrm{NEAR}(l,k,m):=(\partial_k-\partial_l)\mathsf{f}_{lm}+\theta_{lm}\mathsf{f}_{lm}+\theta_{lk}(\mathsf{f}_{ml}-\mathsf{f}_{lm})
-2\theta_{lm}\mathsf{M}(\Delta_{lk},\Delta_{lm}).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
All terms come from \eqref{eq:Bthreebeta} at $y=0$ and the jets above; (ii) is, per spectator $r$, the analogue at $b=3$ of
Lemma~\ref{lem:Brows}(c) (compare Remark~\ref{rem:Btwo}(3)).
(i) $[E_{lj},E_{lh}]=0$. In $\partial_Y^2\tilde\varphi([E_{lj},Z],E_{lh})$ the diagonal part $Z_{jl}(E_{ll}-E_{jj})$ gives
$2Z_{jl}(\mathsf{n}^l_{lh}-\mathsf{n}^j_{lh})Z_{hl}$; the terms $Z_{jr}E_{lr}$ give $0$ (two edges out of $l$ are never in one $3$-cycle); of
$-Z_{rl}E_{rj}$ only $r=h$ survives (the cycle $l\to h\to j\to l$), giving $-Z_{hl}\mathsf{F}_{lhj}Z_{jl}$. So $\beta(E_{lj},E_{lh})=
-\theta_{lj}Z_{jl}Z_{hl}[2(\mathsf{n}^l_{lh}-\mathsf{n}^j_{lh})-\mathsf{F}_{lhj}]$; exchange $j$ and $h$ and subtract.

(ii) Per entry, the coefficient of $Z_{mr}Z_{rl}$. (A) $\omega(E_{ll},E_{lm})$: $\beta(E_{ll},E_{lm})=\partial_l\,\partial\Phi/\partial Z_{lm}$ gives
$\partial_l\mathsf{F}_{lmr}$; in $\beta(E_{lm},E_{ll})$, $[E_{lm},E_{ll}]=-E_{lm}$ gives $-\mathsf{F}_{lmr}$, and the terms $Z_{mr}E_{lr}$ and $-Z_{rl}E_{rm}$ of $[E_{lm},Z]$, paired with the diagonal direction $E_{ll}$,
give $2(\mathsf{n}^l_{lr}-\mathsf{n}^l_{rm})$; so $\omega(E_{ll},E_{lm})$ contributes $\partial_l\mathsf{F}_{lmr}+\theta_{lm}[2(\mathsf{n}^l_{lr}-\mathsf{n}^l_{rm})
-\mathsf{F}_{lmr}]$. (C) $\omega(E_{kk},E_{lm})$ contributes $\partial_k\mathsf{F}_{lmr}+2\theta_{lm}(\mathsf{n}^k_{lr}-\mathsf{n}^k_{rm})$
($[E_{lm},E_{kk}]=0$). (B) $\omega(E_{lk},E_{km})$: $[E_{lk},E_{km}]=E_{lm}$ gives $\mathsf{F}_{lmr}$; in $\partial_Y^2\tilde\varphi([E_{lk},Z],E_{km})$ the
diagonal part gives $2(\mathsf{n}^l_{km}-\mathsf{n}^k_{km})Z_{kl}Z_{mk}$ (only $r=k$) and $-Z_{rl}E_{rk}$ gives $-\mathsf{F}_{rkm}Z_{mr}Z_{rl}$
($r\notin\{l,k,m\}$); symmetrically for $\beta(E_{km},E_{lk})$, with $[E_{km},E_{lk}]=-E_{lm}$, the diagonal part
$2(\mathsf{n}^k_{lk}-\mathsf{n}^m_{lk})Z_{mk}Z_{kl}$ and $Z_{mr}E_{kr}$ giving $\mathsf{F}_{lkr}$. Two kinds of terms in (B) vanish: the
$2$-cycle pairings (in $\beta(E_{lk},E_{km})$ the term $-Z_{ml}E_{mk}$ of $[E_{lk},Z]$ meets $E_{km}$, and in $\beta(E_{km},E_{lk})$ the term
$Z_{ml}E_{kl}$ of $[E_{km},Z]$ meets $E_{lk}$; they give $\partial^2\Phi/\partial Z_{mk}\partial Z_{km}$ and $\partial^2\Phi/\partial Z_{kl}\partial Z_{lk}$,
which are $0$ at $y=0$), and the terms $Z_{kr}E_{lr}$ against $E_{km}$ and $-Z_{rk}E_{rm}$ against $E_{lk}$, which give $0$ because the two
edges would both enter $m$, or both leave $l$, or use four vertices. Collect (B)$+$(C)$-$(A); at $r=k$ the cycles $\mathsf{F}_{kkm}$ (the $r=k$
value of $\mathsf{F}_{rkm}$) and $\mathsf{F}_{lkk}$ do not exist, and the two diagonal parts of (B) give $\mathsf{X}$.

(iii) $[E_{li},E_{kj}]=0$. In $\partial_Y^2\tilde\varphi([E_{li},Z],E_{kj})$ the diagonal part gives $2(\mathsf{n}^l_{kj}-\mathsf{n}^i_{kj})Z_{il}Z_{jk}$;
$Z_{ir}E_{lr}$ survives only for $r=k$ (the cycle $l\to k\to j\to l$): $Z_{ik}\mathsf{F}_{lkj}Z_{jl}$; $-Z_{rl}E_{ri}$ only for $r=j$ (the cycle
$k\to j\to i\to k$): $-Z_{jl}\mathsf{F}_{kji}Z_{ik}$. So
\[
\omega(E_{li},E_{kj})=-\theta_{li}\bigl[2(\mathsf{n}^l_{kj}-\mathsf{n}^i_{kj})Z_{il}Z_{jk}+(\mathsf{F}_{lkj}-\mathsf{F}_{kji})Z_{ik}Z_{jl}\bigr]
+\theta_{kj}\bigl[2(\mathsf{n}^k_{li}-\mathsf{n}^j_{li})Z_{jk}Z_{il}+(\mathsf{F}_{kli}-\mathsf{F}_{lij})Z_{ik}Z_{jl}\bigr];
\]
add the same with $l$ and $k$ exchanged.

(iv) This is (i) with $(l,j,h)$ replaced by $(k,l,m)$, written with $\mathsf{f}^{(k)}_{lm}=\mathsf{F}_{lmk}=\mathsf{F}_{klm}$ and
$\mathsf{n}^s_{lk}=\mathsf{M}^{(k)}(s,l)$.
\end{proof}

\begin{theorem}[$\mathsf{F}=0$ forces $\mathsf{N}=0$]\label{thm:Bthreeone}
Let $n\ge4$ and $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$ with $\mathsf{F}=0$ ($\varphi$ vanishes on $\mathcal{S}$). If $\mathsf{c}(l,k,m)=0$ at every
slice point for all distinct $l,k,m$, then $\mathsf{N}=0$.
\end{theorem}

\begin{proof}
Work at traceless $x$ (every quantity is invariant under $x\mapsto x+c\mathbf{1}$). $\mathsf{F}=0$ kills $\mathsf{f}$ and its derivatives, so
Lemma~\ref{lem:Bthreerows}(ii) gives, for every $r$, (1) $\mathsf{M}^{(r)}(\Delta_{lk},\Delta_{lm})=0$ for distinct $l,k,m$ in $R:=[n]\setminus\{r\}$,
and (2) the near rows $-2\theta_{lm}\mathsf{M}^{(k)}(\Delta_{lk},\Delta_{lm})+\mathsf{X}=0$. (The rows $[l^3]$ and $\mathsf{P}$ are not used.)

\emph{Step 1} ($n\ge4$, so $|R|\ge3$). A matrix $B$ on $R\times R$ with $B(\Delta_{lk},\Delta_{lm})=0$ for all distinct $l,k,m\in R$ has the form
$B(s,t)=u_s+v_t$: fix $l_0\in R$ and put $u_s:=B(s,l_0)$, $v_t:=B(l_0,t)-B(l_0,l_0)$; the row $(l_0;k,m)$ gives $B(k,m)=u_k+v_m$ for $k\ne m$, both
$\ne l_0$; the entries with an index $l_0$ hold by definition; the row $(k;l_0,m)$ ($m\notin\{k,l_0\}$, which exists as $|R|\ge3$) gives
$B(k,k)=u_k+v_k$.

\emph{Step 2.} Apply Step~1 to $B=\mathsf{M}^{(r)}$ on $R\times R$; the row $s=r$ is free so far. $\mathbf{1}^T\mathsf{M}^{(r)}=0$ gives
$\mathsf{M}^{(r)}(r,t)=-U-(n-1)v_t$ with $U:=\sum_{s\in R}u_s$; then $x^T\mathsf{M}^{(r)}=0$ and $\sum_{s\in R}x_s=-x_r$ give
$-nx_rv_t=x_rU-\sum_{s\in R}x_su_s$, so $v_t$ does not depend on $t$ ($x_r\ne0$ at generic $x$). Absorbing the constant into $u$,
$\mathsf{M}^{(r)}(s,t)=u^{(r)}_s$ for every $s\in[n]$ and $t\in R$.

\emph{Step 3.} $\mathsf{n}^s_{tr}=\mathsf{M}^{(r)}(s,t)=u^{(r)}_s$ and $\mathsf{n}^s_{tr}=\mathsf{n}^s_{rt}=\mathsf{M}^{(t)}(s,r)=u^{(t)}_s$; so
$u^{(r)}_s=:\bar u_s$ does not depend on $r$, and $\mathsf{n}^s_{pq}=\bar u_s$ for all $s$ and all pairs, with $\sum_s\bar u_s=0$ and $\sum_sx_s\bar u_s=0$.

\emph{Step 4.} Now $\mathsf{M}^{(k)}(\Delta_{lk},\Delta_{lm})=0$, and $\mathsf{X}=-2\theta_{lk}(\bar u_l-\bar u_k)-2\theta_{km}(\bar u_m-\bar u_k)=0$
reads $D_{kl}(\bar u)=D_{mk}(\bar u)$ for all distinct $l,k,m$: all slopes of $\bar u$ against $x$ agree, so $\bar u_s=\alpha+\gamma x_s$.
Then $\sum_s\bar u_s=n\alpha=0$ and $\sum_sx_s\bar u_s=\gamma\sum_sx_s^2=0$ (generic traceless $x$), so $\bar u=0$ and $\mathsf{N}=0$.
\end{proof}

For the next theorem split $\mathsf{F}_{pqr}=\sigma(pqr)+\tau(p,q,r)$ by orientation: $\sigma(pqr):=(\mathsf{F}_{pqr}+\mathsf{F}_{qpr})/2$ depends only on
the triangle $\{p,q,r\}$, and $\tau(p,q,r):=(\mathsf{F}_{pqr}-\mathsf{F}_{qpr})/2$ is alternating. In spectator notation $\mathsf{f}^{(r)}=\mathsf{s}+\mathsf{t}$
with $\mathsf{s}_{lm}=\mathsf{s}^{(r)}_{lm}=\sigma(lmr)$ and $\mathsf{t}_{lm}=\mathsf{t}^{(r)}_{lm}=\tau(l,m,r)$; so $\mathsf{s}^{(r)}_{lm}=\mathsf{s}^{(l)}_{mr}$ and
$\mathsf{t}^{(r)}_{lm}=\mathsf{t}^{(l)}_{mr}$. Both $\sigma$ and $\tau$ are homogeneous of degree $a$ and invariant under $x\mapsto x+c\mathbf{1}$. Put
$\mathsf{V}(p,q,r):=x_{pq}x_{qr}x_{rp}$ (alternating), and for a $4$-set $Q$ and $w\in Q$ write $\sigma_w:=\sigma(Q\setminus\{w\})$. Let
$p_2:=\sum_ix_i^2$.

\begin{theorem}[the slice rows force $\mathsf{F}=0$]\label{thm:Bthreezero}
Let $n\ge4$ and $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$. If every row $[l^3]$ and every row $[l^2k]$ ($\mathsf{c}$ and $\mathsf{P}$) vanishes at
every slice point, then $\mathsf{F}=0$.
\end{theorem}

\begin{proof}
\emph{Step A ($\mathsf{P}$-rows: $\sigma$ is affine on every $4$-set).} $\mathsf{A}(i,j;l,k)$, the coefficient of $Z_{li}Z_{kj}$ in $\mathsf{P}(i,j;l,k)$, is
a row, as is $\mathsf{A}(l,k;i,j)$. Their $\mathsf{n}$-parts are equal (both are $2[D_{li}(\nu_{kj})-D_{kj}(\nu_{li})]$, where $\nu_{pq}:=(\mathsf{n}^s_{pq})_s$).
In the $\mathsf{F}$-parts the four triangles of $Q=\{l,k,i,j\}$ each occur once with opposite orientations ($\mathsf{F}_{klj}$ with $\mathsf{F}_{jlk}$,
$\mathsf{F}_{lji}$ with $\mathsf{F}_{ijl}$, $\mathsf{F}_{lki}$ with $\mathsf{F}_{ikl}$, $\mathsf{F}_{kij}$ with $\mathsf{F}_{jik}$), so $\tau$ cancels and
\[
\mathsf{A}(l,k;i,j)-\mathsf{A}(i,j;l,k)=2\theta_{ki}(\sigma_k-\sigma_i)+2\theta_{lj}(\sigma_j-\sigma_l).
\]
So the slope $S(p,q):=(\sigma_p-\sigma_q)/x_{pq}$ satisfies $S(i,k)=S(j,l)$ for each of the three perfect matchings of $Q$. Then
$\sigma_w=\alpha_Q+\gamma_Qx_w$ on $Q$: write $Q=\{1,2,3,4\}$ and let $\delta_w$ be $\sigma_w$ minus the affine function of $x_w$ through the
points $1$ and $2$, so that $\delta_1=\delta_2=0$; $S(1,2)=S(3,4)$
gives $\delta_3=\delta_4=:c$; $S(1,3)=S(2,4)$ and $S(1,4)=S(2,3)$ give $c=0$ unless $x_1-x_3=x_2-x_4$ and $x_1-x_4=x_2-x_3$, which would give
$x_3=x_4$. Consequence: for distinct $l,k,m,r$, $\theta_{lk}(\mathsf{s}_{km}-\mathsf{s}_{lm})+\theta_{km}(\mathsf{s}_{lk}-\mathsf{s}_{lm})=-\gamma_Q+\gamma_Q=0$
($\mathsf{s}=\mathsf{s}^{(r)}$, $Q=\{l,k,m,r\}$).

\emph{Step B ($\mathsf{c}$-rows: spectator against near).} Fix distinct $l,m,r$. For $k\notin\{l,m\}$ let $\mathsf{E}_k$ be the $\mathsf{f}$-part of the
row with $\mathsf{n}$-term $-2\theta_{lm}\mathsf{M}^{(r)}(\Delta_{lk},\Delta_{lm})$: the spectator row $\mathsf{c}_r(l,k,m)$ for $k\ne r$, and
$\mathrm{NEAR}(l,r,m)$ for $k=r$ (Lemma~\ref{lem:Bthreerows}(iv); the rows $[l^3]$ are used here). Let $\mathsf{E}'_k$ be the same for $(m,l)$. Then
$\mathsf{E}_k=2\theta_{lm}\mathsf{M}^{(r)}(\Delta_{lk},\Delta_{lm})$ and $\mathsf{E}'_k=2\theta_{ml}\mathsf{M}^{(r)}(\Delta_{mk},\Delta_{ml})$, so
\begin{equation}\label{eq:BthreeB1}
\mathsf{E}_k-\mathsf{E}'_k=2\theta_{lm}\mathsf{M}^{(r)}(\Delta_{lm},\Delta_{lm})=:4\theta_{lm}\mathsf{q}\quad\text{does not depend on }k.
\end{equation}
Written out ($\mathsf{f}=\mathsf{s}+\mathsf{t}$, spectator $r$):
\begin{gather*}
\mathsf{E}_k-\mathsf{E}'_k=2\theta_{lk}(\mathsf{s}_{km}-\mathsf{s}_{lm})+2\theta_{km}(\mathsf{s}_{lk}-\mathsf{s}_{lm})+2\theta_{lm}\mathsf{s}_{lm}\\
+(\partial_m-\partial_l)\mathsf{s}_{lm}+(2\partial_k-\partial_l-\partial_m)\mathsf{t}_{lm}\quad(k\ne r),\\
\mathsf{E}_r-\mathsf{E}'_r=2\theta_{lm}\mathsf{s}_{lm}+(\partial_m-\partial_l)\mathsf{s}_{lm}+(2\partial_r-\partial_l-\partial_m)\mathsf{t}_{lm}\\
-2(\theta_{lr}+\theta_{mr})\mathsf{t}_{lm}.
\end{gather*}
\eqref{eq:BthreeB1} for $k\notin\{l,m,r\}$ against $k=r$, with Step~A, gives
\begin{equation}\label{eq:BthreeODE}
(\partial_k-\partial_r)\tau(l,m,r)=-(\theta_{lr}+\theta_{mr})\,\tau(l,m,r)\qquad\text{for every }k\notin\{l,m,r\}.
\end{equation}

\emph{Step C (Euler: $(a-3)\tau=0$).} Rotating $(l,m,r)$ in \eqref{eq:BthreeODE} gives $(\partial_k-\partial_l)\tau=-(\theta_{ml}+\theta_{rl})\tau$ and
$(\partial_k-\partial_m)\tau=-(\theta_{rm}+\theta_{lm})\tau$ for the same $\tau=\tau(l,m,r)$; for two outside indices $k,k'$, $(\partial_k-\partial_{k'})\tau=0$.
At traceless $x$ Euler's identity reads $a\tau=\sum_px_p(\partial_p-\partial_k)\tau$, so
\[
a\tau=\bigl[x_r(\theta_{lr}+\theta_{mr})+x_l(\theta_{ml}+\theta_{rl})+x_m(\theta_{rm}+\theta_{lm})\bigr]\tau=3\tau
\]
($x_r\theta_{lr}+x_l\theta_{rl}=1$, and the same for the other two pairs). So $\tau=0$ if $a\ne3$. If $a=3$: $\partial_r\log\mathsf{V}(l,m,r)=
\theta_{lr}+\theta_{mr}$ (and rotations), so every $(\partial_p-\partial_k)(\tau/\mathsf{V})$ vanishes; with the translation invariance, $\tau/\mathsf{V}$ is
constant, $\tau(l,m,r)=c_T\mathsf{V}(l,m,r)$. $\varphi$ is invariant under permutation matrices, so $\mathsf{F}_{\pi(p)\pi(q)\pi(r)}(\pi x)=\mathsf{F}_{pqr}(x)$
with $(\pi x)_{\pi(p)}:=x_p$; $\mathsf{V}$ transforms in the same way, so $c_T=c$ is one constant for all triangles. (This is the shape of
$\tr([A,B]^3)$, whose $\mathsf{F}$ is $3\mathsf{V}$.)

\emph{Step D (the $\mathcal{E}$-contraction: $\sigma$ from $\tau$).} Fix distinct $l,m,r$; $\mathsf{s}:=\mathsf{s}^{(r)}$, $\mathsf{t}:=\mathsf{t}^{(r)}$,
$\mathsf{M}:=\mathsf{M}^{(r)}$; work at traceless $x$. (D1) $\mathsf{E}_k=2\theta_{lm}\mathsf{M}(\Delta_{lk},\Delta_{lm})$ and
$\mathsf{E}'_k=2\theta_{ml}\mathsf{M}(\Delta_{mk},\Delta_{ml})$ for every $k\notin\{l,m\}$ ($k=r$: the near rows). (D2) For $w\in\mathbb{C}^n$ with
$w_r=0$, $\sum_{k\notin\{l,m\}}x_k=-(x_l+x_m)$ and $x^T\mathsf{M}=0$ give
\[
\sum_{k\notin\{l,m\}}x_k\mathsf{M}(\Delta_{lk},w)=-(x_l+x_m)\mathsf{M}(e_l,w)+x_l\mathsf{M}(e_l,w)+x_m\mathsf{M}(e_m,w)=-x_m\mathsf{M}(\Delta_{lm},w).
\]
(D3) By (D1), (D2) with $w=\Delta_{lm}$, and $\mathsf{M}(\Delta_{ml},\Delta_{ml})=\mathsf{M}(\Delta_{lm},\Delta_{lm})=2\mathsf{q}$:
$\sum_{k\notin\{l,m\}}x_k\mathsf{E}_k=-4\theta_{lm}x_m\mathsf{q}$ and $\sum_{k\notin\{l,m\}}x_k\mathsf{E}'_k=4\theta_{lm}x_l\mathsf{q}$, so
$\sum_{k\notin\{l,m\}}x_k(\mathsf{E}_k+\mathsf{E}'_k)=-4\mathsf{q}$, and with \eqref{eq:BthreeB1}
\[
\mathsf{E}_k-\mathsf{E}'_k=-\theta_{lm}\sum_{k'\notin\{l,m\}}x_{k'}(\mathsf{E}_{k'}+\mathsf{E}'_{k'})\qquad\text{for every }k\notin\{l,m\}.
\]
(D4) By Lemma~\ref{lem:Bthreerows}(ii), (iv) with $\mathsf{f}=\mathsf{s}+\mathsf{t}$, the $\theta$-terms in $\mathsf{s}$ cancel in the sums, and
\begin{gather*}
\mathsf{E}_{k'}+\mathsf{E}'_{k'}=(2\partial_{k'}-\partial_l-\partial_m)\mathsf{s}_{lm}+(\partial_m-\partial_l)\mathsf{t}_{lm}+2\theta_{lm}\mathsf{t}_{lm}+\rho_{k'}
\quad(k'\ne r),\\
\rho_{k'}:=2\theta_{lk'}(\mathsf{t}_{k'm}-\mathsf{t}_{lm})+2\theta_{k'm}(\mathsf{t}_{lk'}-\mathsf{t}_{lm}),\\
\mathsf{E}_r+\mathsf{E}'_r=(2\partial_r-\partial_l-\partial_m)\mathsf{s}_{lm}+(\partial_m-\partial_l)\mathsf{t}_{lm}+2\theta_{lm}\mathsf{t}_{lm}+\rho_r,\\
\rho_r:=2(\theta_{mr}-\theta_{lr})\mathsf{t}_{lm}.
\end{gather*}
(Term by term: $\theta_{lk'}(\mathsf{f}_{k'm}-\mathsf{f}_{lm})+\theta_{k'l}(\mathsf{f}_{mk'}-\mathsf{f}_{ml})=2\theta_{lk'}(\mathsf{t}_{k'm}-\mathsf{t}_{lm})$;
$\theta_{k'm}(\mathsf{f}_{lk'}-\mathsf{f}_{lm})+\theta_{mk'}(\mathsf{f}_{k'l}-\mathsf{f}_{ml})=2\theta_{k'm}(\mathsf{t}_{lk'}-\mathsf{t}_{lm})$;
$(\partial_{k'}-\partial_l)\mathsf{f}_{lm}+(\partial_{k'}-\partial_m)\mathsf{f}_{ml}=(2\partial_{k'}-\partial_l-\partial_m)\mathsf{s}_{lm}+(\partial_m-\partial_l)\mathsf{t}_{lm}$;
$\theta_{lm}\mathsf{f}_{lm}+\theta_{ml}\mathsf{f}_{ml}=2\theta_{lm}\mathsf{t}_{lm}$; near: $\theta_{lr}(\mathsf{f}_{ml}-\mathsf{f}_{lm})+\theta_{mr}(\mathsf{f}_{lm}-\mathsf{f}_{ml})
=2(\theta_{mr}-\theta_{lr})\mathsf{t}_{lm}$.)
(D5) Euler's identity for $\mathsf{s}$ and $\sum_{k'\notin\{l,m\}}x_{k'}=-(x_l+x_m)$ give
\begin{gather*}
\sum_{k'\notin\{l,m\}}x_{k'}(2\partial_{k'}-\partial_l-\partial_m)\mathsf{s}_{lm}=2a\,\mathsf{s}_{lm}+x_{ml}(\partial_l-\partial_m)\mathsf{s}_{lm},\\
\sum_{k'\notin\{l,m\}}x_{k'}\bigl[(\partial_m-\partial_l)\mathsf{t}_{lm}+2\theta_{lm}\mathsf{t}_{lm}\bigr]=-(x_l+x_m)\bigl[(\partial_m-\partial_l)\mathsf{t}_{lm}
+2\theta_{lm}\mathsf{t}_{lm}\bigr],
\end{gather*}
and $\mathsf{T}_{lm}:=\sum_{k'\notin\{l,m\}}x_{k'}\rho_{k'}=\sum_{k'\notin\{l,m,r\}}x_{k'}\bigl[2\theta_{lk'}(\mathsf{t}_{k'm}-\mathsf{t}_{lm})
+2\theta_{k'm}(\mathsf{t}_{lk'}-\mathsf{t}_{lm})\bigr]+2x_r(\theta_{mr}-\theta_{lr})\mathsf{t}_{lm}$. So, with $\theta_{lm}x_{ml}=1$,
\[
-\theta_{lm}\sum_{k'}x_{k'}(\mathsf{E}_{k'}+\mathsf{E}'_{k'})=-2a\theta_{lm}\mathsf{s}_{lm}+(\partial_m-\partial_l)\mathsf{s}_{lm}+\theta_{lm}(x_l+x_m)
\bigl[(\partial_m-\partial_l)\mathsf{t}_{lm}+2\theta_{lm}\mathsf{t}_{lm}\bigr]-\theta_{lm}\mathsf{T}_{lm}.
\]
(D6) For $k\notin\{l,m,r\}$, Steps B and A give $\mathsf{E}_k-\mathsf{E}'_k=2\theta_{lm}\mathsf{s}_{lm}+(\partial_m-\partial_l)\mathsf{s}_{lm}+
(2\partial_k-\partial_l-\partial_m)\mathsf{t}_{lm}$. Put it into (D3); $(\partial_m-\partial_l)\mathsf{s}_{lm}$ cancels:
\begin{equation}\label{eq:BthreeStar}
2(a+1)\theta_{lm}\sigma(lmr)=\mathcal{R}_r(\mathsf{t}):=-(2\partial_k-\partial_l-\partial_m)\mathsf{t}_{lm}+\theta_{lm}(x_l+x_m)\bigl[(\partial_m-\partial_l)\mathsf{t}_{lm}
+2\theta_{lm}\mathsf{t}_{lm}\bigr]-\theta_{lm}\mathsf{T}_{lm},
\end{equation}
which does not depend on $k$, by \eqref{eq:BthreeODE}. If $a\ne3$, then $\mathsf{t}=0$ by Step~C, so $\sigma=0$.

(D7) Let $a=3$. By Step~C, $\mathsf{t}^{(r)}_{pq}=c\,\mathsf{V}(p,q,r)$ for all $p,q\ne r$; take $c=1$, write $u,v,w$ for $x_l,x_m,x_r$, and put
$P:=u+v$, $\mathsf{V}:=\mathsf{V}(l,m,r)=(u-v)(v-w)(w-u)$. Then $\partial_k\mathsf{V}=0$ for $k\notin\{l,m,r\}$, and
\begin{gather*}
(2\partial_k-\partial_l-\partial_m)\mathsf{V}=\partial_r\mathsf{V}=(u-v)(u+v-2w),\qquad (\partial_m-\partial_l)\mathsf{V}=2w^2-2wP-u^2-v^2+4uv,\\
2(x_l+x_m)\theta_{lm}\mathsf{V}=-2P(v-w)(w-u).
\end{gather*}
For an outside $k'$ with $y:=x_{k'}$: $\mathsf{V}(k',m,r)-\mathsf{V}(l,m,r)=(v-w)(y-u)(v+w-y-u)$ and $\mathsf{V}(l,k',r)-\mathsf{V}(l,m,r)=(w-u)(y-v)(u+w-y-v)$,
so $\rho_{k'}=2(v-w)(v+w-y-u)-2(w-u)(u+w-y-v)=2(2w-P)y+2Q'$ with $Q':=(u-v)^2-2w^2+wP$, and $\rho_r=2(\theta_{mr}-\theta_{lr})\mathsf{V}=2(u-v)^2$.
With $\sum_{\mathrm{out}}y=-(P+w)$ and $\sum_{\mathrm{out}}y^2=p_2-u^2-v^2-w^2$,
\begin{gather*}
\mathsf{T}_{lm}=2(2w-P)(p_2-u^2-v^2-w^2)-2Q'(P+w)+2w(u-v)^2\\
=2(2w-P)p_2-6wP^2+8uvw+4uvP+4Pw^2 .
\end{gather*}
The other three terms of $x_{ml}\mathcal{R}_r$ are $(u-v)^2(P-2w)+P(2w^2-2wP-u^2-v^2+4uv)-2P(v-w)(w-u)=4Pw^2-6wP^2+4uvP+8uvw$. Hence
$x_{ml}\mathcal{R}_r=2(P-2w)p_2$, and \eqref{eq:BthreeStar} with $2(a+1)=8$ gives, for general $c$,
\[
\sigma(lmr)=c\,(x_l+x_m-2x_r)\,p_2/4 .
\]
(At $n=4$, $c=1$ and $(u,v,w,y)=(-3,-1,0,4)$: $\mathsf{V}(l,m,r)=6$, $\mathsf{V}(k',m,r)=20$, $\mathsf{V}(l,k',r)=-84$, $\rho_{k'}=40$, $\rho_r=8$,
$\mathsf{T}_{lm}=4\cdot40+0\cdot8=160$, the other three terms give $-16-8-24=-48$, and $x_{ml}\mathcal{R}_r=-208=2(P-2w)p_2$ with $P=-4$, $p_2=26$,
so $\sigma=-26$. At $(u,v,w,y)=(2,-1,3,-4)$: $\mathsf{V}(l,m,r)=-12$, $\mathsf{V}(k',m,r)=84$, $\mathsf{V}(l,k',r)=-42$, $\rho_{k'}=-52$, $\rho_r=18$,
$\mathsf{T}_{lm}=(-4)(-52)+3\cdot18=262$, the other three terms give $-45-1+8=-38$, and $x_{ml}\mathcal{R}_r=-300$ with $P=1$, $p_2=30$, so
$\sigma=-37.5$.)

(D8) $\sigma(lmr)$ is symmetric in $l,m,r$ ($\sigma(lmr)=\mathsf{s}^{(r)}_{lm}=\mathsf{s}^{(l)}_{mr}$), and (D7) for the pair $(m,r)$ with spectator $l$ gives
$\sigma(lmr)=c\,(x_m+x_r-2x_l)\,p_2/4$. So $3c\,x_{lr}\,p_2=0$ as polynomials, and $p_2$ is a nonzero polynomial on the traceless hyperplane, so
$c=0$. Then $\tau=0$, and $\sigma=0$ by \eqref{eq:BthreeStar}. So $\mathsf{F}=0$ for every $a$.
\end{proof}

\begin{theorem}[B3]\label{thm:Bthree}
Let $n\ge4$, let $a$ be arbitrary, and let $\mathsf{F}$, $\mathsf{N}$ be as in Lemma~\ref{lem:Bthreeshape}. The elements of $\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$ on
which every row $[l^3]$ and $[l^2k]$ vanishes at every slice point are exactly those with $\mathsf{F}=0$ and $\mathsf{N}=0$, that is, with
$\tilde\varphi(D,Z+\operatorname{diag}(y))=\mathsf{C}(x;y)$ at all base points.
\end{theorem}

\begin{proof}
If the rows vanish, Theorem~\ref{thm:Bthreezero} gives $\mathsf{F}=0$ and then Theorem~\ref{thm:Bthreeone} gives $\mathsf{N}=0$. Conversely, by
Lemma~\ref{lem:Bthreerows} every row is a function of $\mathsf{F}$, $\mathsf{N}$ and the first derivatives of $\mathsf{F}$, and $\mathsf{F}=0$ as a
function gives $\partial\mathsf{F}=0$.
\end{proof}

\begin{remark}\label{rem:Bthree}
(1) The kernel in Theorem~\ref{thm:Bthree} can be nonzero. The function $w_{12}=\tr(X^3)\tr(XY)-\tr(X^2)\tr(X^2Y)$ of
Subsection~\ref{subsec:sorder} spans $\mathcal{F}^{\mathcal{E}}_{(4,1)}(n)$; at a base point with traceless $x$, with $p_k:=\sum_ix_i^k$, $\tilde w_{12}=\sum_sg_s(x)y_s$ with
$g_s=p_3x_s-p_2x_s^2+p_2^2/n$, since every $Z_{pq}$ has nonzero torus weight. $\mathcal{E}$ is a derivation, so $w_{12}^3$ lies in $\mathcal{F}^{\mathcal{E}}_{(12,3)}(n)$;
it is nonzero for $n\ge3$, cubic in $y$ alone at the base points, and has $\mathsf{F}=\mathsf{N}=0$. We do not decide for which $a$ the kernel is nonzero.
This does not conflict with Theorem~\ref{thm:zinj}: the slice rows are only part of the rows of $\mathcal{Z}$.

(2) At $a=3$ the $\mathsf{c}$-rows, the rows $[l^3]$ (through $\mathrm{NEAR}$) and the $\mathsf{P}$-differences allow $\tau=c\mathsf{V}$, which solves
\eqref{eq:BthreeODE}; the $\mathcal{E}$-contraction (D2) then forces a $\sigma$ that is not symmetric, which kills $c$. So $\tr([A,B]^3)\in
\mathcal{F}^{\mathcal{E}}_{(3,3)}(n)$ ($\mathsf{F}=3\mathsf{V}$, $\tau=3\mathsf{V}$, $\sigma=0$, $\mathsf{N}=0$) is not in the kernel of the slice rows; a
direct witness is one row $[l^3]$: by Lemma~\ref{lem:Bthreerows}(i), $\omega(E_{lj},E_{lh})=3x_{hj}(2x_l-x_h-x_j)Z_{jl}Z_{hl}\ne0$. This agrees
with Theorem~\ref{thm:zinj} at $(3,3)$ in its range.

(3) What is used where. $\mathcal{E}\varphi=0$ enters only through $x^T\mathsf{M}^{(r)}=0$ (Step~D2 and Steps~2 and~4 of the proof of
Theorem~\ref{thm:Bthreeone}); the invariance under $Y\mapsto Y+cI$ only through $\mathbf{1}^T\mathsf{M}^{(r)}=0$ (the same two steps); the invariance
under $x\mapsto x+c\mathbf{1}$ through the use of traceless $x$, which every step may assume (it is used in Steps~2 and~4 of the proof of
Theorem~\ref{thm:Bthreeone} and in Steps~C, D2, D5, D7 and D8). The $\mathsf{n}$-part of the $\mathsf{P}$-rows, the rows $[l^3]$ outside the near
term, and the coefficients of $u_lu_ku_m$ ($l,k,m$ distinct) are not used. The proofs use $a$ only through $a+1\ne0$ and the factor $a-3$;
$\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)=0$ for $a<3$, as a highest weight vector needs $a\ge b$.

(4) Theorem~\ref{thm:Bthree} and Theorem~\ref{thm:zinj} do not imply each other: Theorem~\ref{thm:Bthree} uses only the slice rows and leaves the
part $\mathsf{C}$, but holds for every $n\ge4$, while Theorem~\ref{thm:zinj} at $b=3$ uses all rows of $\mathcal{Z}$ and is proved in the stable range $n\ge a+4$
(Lemma~\ref{lem:LemmaY} removes the part $\mathsf{C}$; see Corollary~\ref{cor:Bthreezinj}).
This differs from $b=2$, where Corollary~\ref{cor:Bzinj}(a) contains Theorem~\ref{thm:zinj} at $b=2$ and $a\ge3$.
\end{remark}

\begin{lemma}[Lemma Y]\label{lem:LemmaY}
Let $b\ge2$, $n\ge3$ and $\varphi\in\mathcal{F}_{(a,b)}(n)$; so $\tilde\varphi(X,Y+\gamma I)=\tilde\varphi(X,Y)$ for all $\gamma$. Suppose that
\begin{equation}\label{eq:LemmaYC}
\tilde\varphi(D,Z+\operatorname{diag}(y))=\mathsf{C}(x;y)
\end{equation}
does not depend on $Z$ (for all $x$ with distinct entries, all $y$ and all off-diagonal $Z$), and that $\mathcal{Z}(\varphi)$ vanishes at every base
point $(D,Z+\operatorname{diag}(y))$. Then $\varphi=0$.
\end{lemma}

\begin{proof}
Below $p,q,r,s,t$ are matrix indices. Put $\mathsf{C}_s:=\partial\mathsf{C}/\partial y_s$ and $\mathsf{C}_{st}:=\partial^2\mathsf{C}/\partial y_s\partial y_t$.

(0) By \eqref{eq:LemmaYC}, $\tilde\varphi(D,\cdot)$ depends only on the diagonal of its argument, so $\partial_Y[V]\tilde\varphi=\sum_s\mathsf{C}_sV_{ss}$ and
$\partial_Y^2\tilde\varphi(W,V)=\sum_{s,t}\mathsf{C}_{st}W_{ss}V_{tt}$ (at $\operatorname{diag}Y=y$). The diagonal of $[E_{pq},Y]$ is $Y_{qp}\Delta_{pq}=Z_{qp}\Delta_{pq}$,
and that of $[E_{pq},V]$ is $V_{qp}\Delta_{pq}$. So \eqref{eq:Bthreebeta} gives, for $p\ne q$,
$\beta(E_{pq},V)=-\theta_{pq}\bigl[Z_{qp}\sum_t(\mathsf{C}_{pt}-\mathsf{C}_{qt})V_{tt}+V_{qp}(\mathsf{C}_p-\mathsf{C}_q)\bigr]$, and
$\beta(E_{pp},V)=\sum_s\partial_{x_p}\mathsf{C}_s\,V_{ss}$. With $U_d:=(U_{tt})_t$ and the vector $K_{pq}:=(\mathsf{C}_{pt}-\mathsf{C}_{qt})_t$, linearity in $U$ gives
\[
\beta(U,V)=-\sum_{p\ne q}\theta_{pq}U_{pq}\bigl[Z_{qp}(K_{pq}\cdot V_d)+V_{qp}(\mathsf{C}_p-\mathsf{C}_q)\bigr]+\sum_{p,s}U_{pp}V_{ss}\,\partial_{x_p}\mathsf{C}_s .
\]
In $\omega(U,V)=\beta(U,V)-\beta(V,U)$ the terms with $\mathsf{C}_p-\mathsf{C}_q$ cancel: in $\beta(V,U)$ they are
$-\theta_{pq}V_{pq}U_{qp}(\mathsf{C}_p-\mathsf{C}_q)$, and exchanging $p$ and $q$ turns these into the terms
$-\theta_{pq}U_{pq}V_{qp}(\mathsf{C}_p-\mathsf{C}_q)$ of $\beta(U,V)$. Hence
\[
\omega(U,V)=\sum_{p,s}U_{pp}V_{ss}\,\Omega_{ps}-\sum_{p\ne q}\theta_{pq}Z_{qp}\bigl[U_{pq}(K_{pq}\cdot V_d)-V_{pq}(K_{pq}\cdot U_d)\bigr],\qquad
\Omega_{ps}:=\partial_{x_p}\mathsf{C}_s-\partial_{x_s}\mathsf{C}_p,
\]
and $\omega$ is affine in $Z$.

(1) Take the coefficient of $Z_{qp}$ ($p\ne q$) in $\mathsf{Q}_u$ at the base points. With $U=uv^T$ and $V=uv'^T$ ($v,v'\in\mathbb{C}^n$ are the
corner vectors, not the diagonal $y$ of the base point; $U_{pq}=u_pv_q$, $U_d=(u_tv_t)_t$), only the term $(p,q)$ of (0) carries $Z_{qp}$, and the
coefficient of $Z_{qp}$ in $\omega^u(v,v')$ is $-\theta_{pq}u_p\bigl[v_q(w_{pq}\cdot v')-v'_q(w_{pq}\cdot v)\bigr]=-\theta_{pq}u_p\,(e_q\wedge w_{pq})(v,v')$ with
$w_{pq}:=\sum_tu_t(\mathsf{C}_{pt}-\mathsf{C}_{qt})e_t$.
So the coefficient of $Z_{qp}$ in $\mathsf{Q}_u=u\wedge\omega^u$ is
\[
-\theta_{pq}u_p\,(u\wedge e_q\wedge w_{pq})=-\theta_{pq}u_p\sum_{s<t;\ s,t\ne q}u_su_t\bigl(K^{(pq)}_t-K^{(pq)}_s\bigr)\,e_s\wedge e_q\wedge e_t,\qquad
K^{(pq)}_t:=\mathsf{C}_{pt}-\mathsf{C}_{qt}
\]
(the pair $(s,t)$ gives $u_su_tK^{(pq)}_t\,e_s\wedge e_q\wedge e_t$, the pair $(t,s)$ gives $-u_su_tK^{(pq)}_s\,e_s\wedge e_q\wedge e_t$, and the terms with
$s$ or $t$ equal to $q$ vanish). As $\theta_{pq}\ne0$ and these $3$-forms are linearly independent, it vanishes for all $u$ if and only if
$K^{(pq)}_t=K^{(pq)}_s$ for all $s,t\ne q$. So for all $p\ne q$, $\mathsf{C}_{pt}-\mathsf{C}_{qt}$ does not depend on $t\ne q$.

(2) Take $r\notin\{p,q\}$ (here $n\ge3$ is used). From $(p,q)$ at $t=p$ and $t=r$: $\mathsf{C}_{pp}-\mathsf{C}_{qp}=\mathsf{C}_{pr}-\mathsf{C}_{qr}$;
from $(q,p)$ at $t=q$ and $t=r$: $\mathsf{C}_{qq}-\mathsf{C}_{pq}=\mathsf{C}_{qr}-\mathsf{C}_{pr}$. Adding, $\mathsf{C}_{pp}+\mathsf{C}_{qq}=2\mathsf{C}_{pq}$ for all $p\ne q$;
with $h_s:=\mathsf{C}_{ss}/2$ this reads $\mathsf{C}_{st}=h_s+h_t$ for all $s,t$. Only the components $\mathsf{c}(p,r,q)$ and $\mathsf{c}(q,r,p)$ of
Lemma~\ref{lem:Bthreecoef}, at base points with $y\ne0$, were used.

(3) $\tilde\varphi(X,Y+\gamma I)=\tilde\varphi(X,Y)$ gives $\mathsf{C}(x;y+\gamma\mathbf{1})=\mathsf{C}(x;y)$, so $\sum_s\mathsf{C}_s=0$ and $\sum_t\mathsf{C}_{st}=0$ for
every $s$: $nh_s+\sum_th_t=0$. So $h_s=-\frac1n\sum_th_t$ for all $s$; summing, $\sum_th_t=0$, so $h=0$ and $\mathsf{C}_{st}=0$. (This finish is the
algebra of Step~4 of the proof of Theorem~\ref{thm:Btwo}, applied to the Hessian of $\mathsf{C}$.)

(4) So $\mathsf{C}$ is affine in $y$; it is homogeneous of degree $b\ge2$ in $y$, so $\mathsf{C}=0$. By \eqref{eq:LemmaYC}, $\tilde\varphi$ vanishes at every
$(D,Y)$ with $D$ diagonal with distinct entries; the $\mathrm{GL}_n$-saturation of this set is dense, so $\varphi=0$.
\end{proof}

\begin{corollary}[Z-INJ at $b=3$]\label{cor:Bthreezinj}
Let $n\ge4$, let $a$ be arbitrary, and $h:=\dim\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\mathcal{Z}(\varphi)\ne0$ for every $0\ne\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$.
\item The pencil $\kappa\mathcal{Z}-\mathcal{J}$ is injective on $\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$ for all but at most $h$ values of $\kappa$; in particular it
has at most $h$ eigenvalues there.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Let $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$ with $\mathcal{Z}(\varphi)=0$. The slice rows are coefficients of $\mathsf{Q}_u$ at the slice points, so they
vanish, and Theorem~\ref{thm:Bthree} gives $\mathsf{F}=0$ and $\mathsf{N}=0$. By Lemma~\ref{lem:Bthreeshape}, $\tilde\varphi(D,Z+\operatorname{diag}(y))=
\mathsf{C}(x;y)$, which is \eqref{eq:LemmaYC}; Lemma~\ref{lem:LemmaY} ($b=3$, $n\ge4$) gives $\varphi=0$. (b) As in the proof of
Corollary~\ref{cor:Bzinj}(b), with (a) in place of Theorem~\ref{thm:Btwo}.
\end{proof}

\begin{remark}\label{rem:LemmaY}
(1) Lemma~\ref{lem:LemmaY} uses only the conjugation invariance (through \eqref{eq:Bthreebeta} and \eqref{eq:LemmaYC}) and the invariance under
$Y\mapsto Y+\gamma I$; it does not use $\mathcal{E}\varphi=0$ or the part $\Omega$ of $\omega$, and needs only $n\ge3$; $\mathcal{E}\varphi=0$ enters
Corollary~\ref{cor:Bthreezinj} only through Theorem~\ref{thm:Bthree}. The invariance under $Y\mapsto Y+\gamma I$ is essential: on
$M_n\times M_n$, $(\tr X)^a(\tr Y)^b$ satisfies \eqref{eq:LemmaYC} with $\mathsf{C}=(\sum x)^a(\sum y)^b$, and its $\beta(U,V)=ab(\tr X)^{a-1}(\tr Y)^{b-1}
\tr U\tr V$ is symmetric, so $\omega=0$ and $\tr\wedge\omega=0$, although the function is not $0$.

(2) At $b=2$ with $\mathsf{F}=0$, Lemma~\ref{lem:LemmaY} reproduces the end of the proof of Theorem~\ref{thm:Btwo} (Step~4: $\mathsf{G}=0$) from the
same $\mathsf{c}$-rows, without $\mathcal{E}\varphi=0$; the steps differ (Theorem~\ref{thm:Btwo} goes through ($\Delta$) and Step~4, the lemma through
its steps (2)--(3)).

(3) For $w_{12}^3$ of Remark~\ref{rem:Bthree}(1), $\mathsf{C}=(g\cdot y)^3$ and $\mathsf{C}_{st}=6(g\cdot y)g_sg_t$, so steps (1)--(2) would need
$6(g\cdot y)(g_s-g_t)^2=0$, that is, $g$ constant, and then $g=0$ as $\sum_sg_s=0$. But $g\ne0$ for $n\ge3$ (at $n=3$, $x=(1,-1,0)$:
$g=(-\frac23,-\frac23,\frac43)$). So $\mathcal{Z}(w_{12}^3)\ne0$ for every $n\ge3$: $w_{12}^3$ lies in the kernel of the slice rows but not in that of
$\mathcal{Z}$.

(4) Corollary~\ref{cor:Bthreezinj}(a) is Theorem~\ref{thm:zinj} at $b=3$ for every $n\ge4$: new for $4\le n\le a+3$, and a second proof for
$n\ge a+4$, by a different mechanism. The case $n=3$ at $b=3$ is not covered (Theorem~\ref{thm:Bthree} needs $n\ge4$). With
Corollary~\ref{cor:Bzinj}(a), Theorem~\ref{thm:zinj} now holds for every $n$ at $b=2$ ($a\ge3$, $n\ge3$) and at $b=3$ ($n\ge4$); for $b\ge5$, and for $b=4$ with
$n=3,4$, only its stable range is known. Lemma~\ref{lem:LemmaY} applies for every $b\ge2$, and Lemma~\ref{lem:order} below removes every order $k\ge2$ in $y$; so for
$b\ge4$ what is missing is the analogue of $\mathsf{F}=\mathsf{N}=0$, that is $\Phi_0=\Phi_1=0$ in the notation of Lemma~\ref{lem:order}
(Corollary~\ref{cor:orderred}). At $b=4$ and $n\ge5$ this is done in Subsection~\ref{subsec:Bfour} (Corollary~\ref{cor:Bfourzinj}); for
$b\ge5$, and for $b=4$ with $n=3,4$, it is not done here.
\end{remark}

\begin{lemma}[order lemma]\label{lem:order}
Let $n\ge3$, let $a,b$ be arbitrary and $0\ne\varphi\in\mathcal{F}_{(a,b)}(n)$; so $\tilde\varphi(X,Y+\gamma I)=\tilde\varphi(X,Y)$ for all $\gamma$.
Let $\Phi(x,y,Z):=\tilde\varphi(D,Z+\operatorname{diag}(y))$ as in Lemma~\ref{lem:Bthreeshape}, let $\Phi_j$ be the part of $\Phi$ of degree $j$ in
$y$ (a polynomial in $x$, $y$ and $Z$, which may depend on $Z$), and let $k$ be the least $j$ with $\Phi_j\ne0$, the \emph{$y$-order} of $\varphi$
($\Phi\ne0$ by the density argument of step~(4) of the proof of Lemma~\ref{lem:LemmaY}). If $k\ge2$, then $\mathsf{Q}_u\ne0$ at some base point
$(D,Z+\operatorname{diag}(y))$; in particular $\mathcal{Z}(\varphi)\ne0$.
\end{lemma}

\begin{proof}
Suppose that $\mathsf{Q}_u=0$ at every base point. Then every coefficient of $\mathsf{Q}_u$ as a polynomial in $u$ vanishes there, and so does each
of its parts of fixed degree in $y$. All quantities below are polynomials in $(y,Z)$ with coefficients in $\mathbb{C}[x,\theta_{pq}:p\ne q]$, a domain.
Below $p,q,r,s,t$ are matrix indices. Put $\mathsf{C}_{st}:=\partial^2\Phi_k/\partial y_s\partial y_t$: a symmetric matrix, homogeneous of degree
$k-2$ in $y$, which may depend on $x$ and $Z$.

(0) On a polynomial homogeneous of degree $j$ in $y$, a derivative along a diagonal matrix gives degree $j-1$, a derivative along an off-diagonal
matrix gives degree $j$, and $\partial_{x_p}$ keeps the degree. For $p\ne q$ write $[E_{pq},Y]=W_d+W_o$, with $W_d=Z_{qp}\Delta_{pq}$ its diagonal
and $W_o$ off-diagonal (its entries are $Z_{qs}$, $-Z_{sp}$ and $y_q-y_p$, of degree at most $1$ in $y$), and $V=V_d+V_o$ likewise. In
\eqref{eq:Bthreebeta}, on $\Phi_j$ the terms $\partial_Y^2\tilde\varphi(W_d,V_d)$, $\partial_Y^2\tilde\varphi(W_d,V_o)$, $\partial_Y^2\tilde\varphi(W_o,V_d)$,
$\partial_Y^2\tilde\varphi(W_o,V_o)$, $\partial_Y[[E_{pq},V]]\tilde\varphi$ and $\partial_{x_p}\partial_Y[V]\tilde\varphi$ have degree at least $j-2$, $j-1$,
$j-1$, $j$, $j-1$ and $j-1$ in $y$. As $\Phi_j=0$ for $j<k$, the part of degree $k-2$ in $y$ of $\beta(E_{pq},V)$ is
$-\theta_{pq}Z_{qp}\sum_{s,t}(\Delta_{pq})_s\mathsf{C}_{st}V_{tt}$, and that of $\beta(E_{pp},V)$ is $0$. With $U_d$ and $K_{pq}:=(\mathsf{C}_{pt}-\mathsf{C}_{qt})_t$
as in the proof of Lemma~\ref{lem:LemmaY}, the part of degree $k-2$ in $y$ of $\omega$ is therefore
\[
\omega_{[k-2]}(U,V)=-\sum_{p\ne q}\theta_{pq}Z_{qp}\bigl[U_{pq}(K_{pq}\cdot V_d)-V_{pq}(K_{pq}\cdot U_d)\bigr].
\]

(1) Let $p,q,r$ be distinct (here $n\ge3$ is used). By Lemma~\ref{lem:Bthreecoef}, $\mathsf{c}(p,r,q)=\omega(E_{pr},E_{rq})+\omega(E_{rr},E_{pq})-
\omega(E_{pp},E_{pq})$ is a coefficient of $\mathsf{Q}_u$, so its part of degree $k-2$ in $y$ vanishes. By (0), $\omega_{[k-2]}(E_{pr},E_{rq})=0$, as
both diagonals are $0$, and
\[
\omega_{[k-2]}(E_{rr},E_{pq})=\theta_{pq}Z_{qp}(\mathsf{C}_{pr}-\mathsf{C}_{qr}),\qquad\omega_{[k-2]}(E_{pp},E_{pq})=\theta_{pq}Z_{qp}(\mathsf{C}_{pp}-\mathsf{C}_{qp}).
\]
So
\[
0=\theta_{pq}Z_{qp}\bigl[(\mathsf{C}_{pr}-\mathsf{C}_{qr})-(\mathsf{C}_{pp}-\mathsf{C}_{qp})\bigr]=-\theta_{pq}Z_{qp}\,\Delta_{pq}^T\mathsf{C}\,\Delta_{pr},
\]
and, as $\theta_{pq}Z_{qp}\ne0$ in a domain, $\mathsf{C}_{pr}-\mathsf{C}_{qr}=\mathsf{C}_{pp}-\mathsf{C}_{qp}$. So for all $p\ne q$, $\mathsf{C}_{pt}-\mathsf{C}_{qt}$
does not depend on $t\ne q$: the conclusion of step~(1) of the proof of Lemma~\ref{lem:LemmaY}, now with $\mathsf{C}_{st}$ depending on $Z$.

(2) $\Phi(x,y+\gamma\mathbf{1},Z)=\Phi(x,y,Z)$, as $\operatorname{diag}(y+\gamma\mathbf{1})=\operatorname{diag}(y)+\gamma I$. The part of degree $k-1$ in $y$
and $1$ in $\gamma$ of this identity is $\gamma\sum_s\partial\Phi_k/\partial y_s=0$; so $\sum_t\mathsf{C}_{st}=0$ for every $s$. Steps~(2) and~(3) of
the proof of Lemma~\ref{lem:LemmaY} use only the conclusion of (1), the symmetry of $\mathsf{C}$ and $\sum_t\mathsf{C}_{st}=0$, pointwise in $(x,y,Z)$;
so they give $\mathsf{C}_{st}=0$.

(3) So $\Phi_k$ is affine in $y$; it is homogeneous of degree $k\ge2$ in $y$, so $\Phi_k=0$, against the choice of $k$.
\end{proof}

\begin{corollary}[reduction to $y$-degrees $0$ and $1$]\label{cor:orderred}
Let $n\ge3$, let $a,b$ be arbitrary, and let $\Phi_0$, $\Phi_1$ be as in Lemma~\ref{lem:order}.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $\varphi\in\mathcal{F}_{(a,b)}(n)$, $\mathcal{Z}(\varphi)=0$ and $\Phi_0=\Phi_1=0$, then $\varphi=0$.
\item $\ker\mathcal{Z}\cap\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)=0$ if and only if every $\varphi$ in it has $\Phi_0=\Phi_1=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) If $\varphi\ne0$, its $y$-order is at least $2$, and $\mathcal{Z}(\varphi)=0$ gives $\mathsf{Q}_u=0$ at every base point (Corners); this contradicts
Lemma~\ref{lem:order}. (b) ``Only if'' holds as the intersection is $0$; ``if'' is (a).
\end{proof}

\begin{remark}\label{rem:order}
(1) Lemma~\ref{lem:order} contains Lemma~\ref{lem:LemmaY}: for $\varphi$ of bidegree $(a,b)$, $\Phi$ is homogeneous of degree $b$ in $(y,Z)$, so
\eqref{eq:LemmaYC} says $\Phi=\Phi_b$, that is, $y$-order $b$. The proofs differ in step (1): that of Lemma~\ref{lem:LemmaY} separates the coefficients of $Z_{qp}$
in $\mathsf{Q}_u$, which needs $\mathsf{C}$ free of $Z$; that of Lemma~\ref{lem:order} uses one row $\mathsf{c}(p,r,q)$ in degree $k-2$ in $y$, where
$\theta_{pq}Z_{qp}$ is a factor in a domain, so $\mathsf{C}_{st}$ may depend on $Z$.

(2) What is used: \eqref{eq:Bthreebeta}, the invariance under $Y\mapsto Y+\gamma I$, $n\ge3$, and only the rows $\mathsf{c}$ of
Lemma~\ref{lem:Bthreecoef} at base points, in degree $k-2$ in $y$ (for $k=2$ these are slice rows at the slice points); only the corner values
$\mathsf{Q}_u$, with one common $u$, enter. Not used: $\mathcal{E}\varphi=0$, the bidegree, the invariance under $X\mapsto X+\gamma I$. The
invariance under $Y\mapsto Y+\gamma I$ is essential, by the example of Remark~\ref{rem:LemmaY}(1). The parts $\Phi_0$ and $\Phi_1$ need an input
such as $\mathcal{E}\varphi=0$: $\varphi=\tr(X_0^aY_0)$ ($a\ge1$) has $\beta(U,V)=\sum_{i=0}^{a-1}\tr(X_0^iU_0X_0^{a-1-i}V_0)$, which is symmetric, so
$\mathcal{Z}(\varphi)=0$; its $y$-order is $1$, and $\mathcal{E}\varphi=\tr(X_0^{a+1})\ne0$. Likewise $\tr(Y_0^4)$ has $\beta=0$ and $y$-order $0$.

(3) At $b=2$, $\Phi=\Phi_0+\Phi_2$ with $\Phi_0=\sum_{r\ne t}\mathsf{F}_{rt}Z_{rt}Z_{tr}$ (by \eqref{eq:Qtorus}; $\Phi_1=0$ by the torus weight, as in the
proof of Lemma~\ref{lem:Bthreeshape}), and Steps~1--3 of the proof of Theorem~\ref{thm:Btwo} give $\mathsf{F}=0$ for $a\ge3$. At $b=3$ and
$n\ge4$, Theorem~\ref{thm:Bthree} gives $\mathsf{F}=\mathsf{N}=0$, that is $\Phi_0=\Phi_1=0$ (Lemma~\ref{lem:Bthreeshape}). With Corollary~\ref{cor:orderred}(a)
this gives Corollary~\ref{cor:Bzinj}(a) and Corollary~\ref{cor:Bthreezinj}(a) again, the latter with Lemma~\ref{lem:order} in place of
Lemma~\ref{lem:LemmaY}. At $a=b=2$ the line of $\tr([A,B]^2)$ is consistent with this: its $\Phi=\Phi_0=-\sum_{r\ne t}x_{rt}^2Z_{rt}Z_{tr}\ne0$.

(4) By the invariance under $X\mapsto X+\gamma I$ and $Y\mapsto Y+\gamma I$, each $\Phi_j$ is nonzero if and only if it is nonzero at traceless $x$
and $y$; there $\Phi$ is the expansion of Lemma~\ref{lem:transverse}, whose diagonal part of $Y$ is $\operatorname{diag}(y)$ here, with $\Phi_j=F_{b-j}$. So
for $0\ne\varphi$ of bidegree $(a,b)$ the $y$-order is $\operatorname{ord}(\varphi)$, and Lemma~\ref{lem:order} says $\operatorname{ord}(\varphi)\le1$ for every
$0\ne\varphi\in\mathcal{F}_{(a,b)}(n)$ with $\mathcal{Z}(\varphi)=0$, $n\ge3$. Compare Theorem~\ref{thm:sorder} ($\operatorname{ord}(\varphi)\le\lfloor
a/4\rfloor$ on $\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$); neither implies the other.

(5) By Corollary~\ref{cor:orderred}(b), Theorem~\ref{thm:zinj} at any $(a,b,n)$ with $n\ge3$ is equivalent to: $\mathcal{Z}(\varphi)=0$ and
$\mathcal{E}\varphi=0$ force $\Phi_0=\Phi_1=0$. For $b\ge4$ the slice rows at the slice points also contain the $y$-Hessian of $\Phi_2$
(step~(0) with $k=2$), which such an argument must remove. At $b=4$ and $n\ge5$ this is Theorem~\ref{thm:Bfour}, where it is shown to vanish in
step~(1) of the proof ($\mathsf{G}_e=0$), before $\mathsf{N}$; for $b\ge5$, and for $b=4$ with $n=3,4$, it is open outside the stable range. By Theorem~\ref{thm:Oone}, for every layer that occurs ($3b\le n^2$) only the part $\Phi_0=0$ is open (Corollary~\ref{cor:Oone}).
\end{remark}

\subsection{Theta vectors}\label{subsec:theta}
In this subsection $F=\mathbb{C}$, $n\ge3$, and we keep the setting of Subsection~\ref{subsec:lowering} with $k=3$ and
$\mathcal{U}=\mathcal{N}\times M_n^2$. We show that $\mu=0$ occurs. The function built from an invariant of $A$ alone does not depend on $P_3$,
so it passes every test, for every $s$. At $ns=a$ the singular vector of $\mathfrak{gl}_3$ for the root $\theta=e_1-e_3$ turns it into a
highest weight vector of weight $(-2,a,2)$, which still passes the tests, and so gives an eigenvector of the pencil at $\kappa=a/n$
(Theorem~\ref{thm:theta}). At $a=3$ this eigenvector is $-(6/n)\varphi_1$ for every $n\ge4$ (Corollary~\ref{cor:thetathree}), and for every
$a\ge4$ and $n\ge a+2$ it is not $0$ for the source $\tr(A^{a-2})\tr(A^2)$ (Theorem~\ref{thm:thetaall}). Corollary~\ref{cor:Lvalues} lists where
each value of Conjecture~\ref{conj:L2} is now known to occur.

\begin{lemma}\label{lem:OmegaE}
Let $k\ge2$, $i\ne j$, and let $\Pi$ and $\mathcal{U}$ be as in Theorem~\ref{thm:LW}. Then $\Pi\,\Omega(E_{ij}f)=E_{ij}(\Pi\,\Omega f)$ for every
holomorphic $f$ on $\mathcal{U}$. In particular, if $f$ passes $\Pi$ on $\mathcal{U}$, so does $E_{ij}f$.
\end{lemma}

\begin{proof}
As $E_{ij}$ is linear in $P_i$, $\partial_i[B]E_{ij}=E_{ij}\partial_i[B]+\partial_j[B]$, and $\partial_l[B]$ commutes with $E_{ij}$ for $l\ne i$.
So $\Omega(E_{ij}f)-E_{ij}(\Omega f)$ is the alternating sum with $\partial_i[B_{\sigma(i)}]$ replaced by $\partial_j[B_{\sigma(i)}]$; it has two
derivatives in slot $j$, is symmetric in $(\sigma(i),\sigma(j))$, and alternates to $0$. This is part (i) of the proof of Theorem~\ref{thm:LW},
with $(i,j)$ in place of $(2,1)$; $\Pi$ does not depend on $P$, and $E_{ij}$ is a vector field on $\mathcal{U}$.
\end{proof}

\begin{lemma}[the singular vector for $\theta$]\label{lem:thetasing}
Let $V$ be a module for the Lie algebra spanned by the $E_{ij}$ ($1\le i,j\le3$), $a\in\mathbb{C}$, and $v\in V$ with $E_{12}v=E_{23}v=0$,
$(E_{11}-E_{22})v=-a\,v$ and $(E_{22}-E_{33})v=a\,v$. Put
\[
\mathsf{S}_a:=E_{21}^2E_{32}^2-2(a-1)\,E_{21}E_{31}E_{32}+a(a-1)\,E_{31}^2,\qquad w:=\mathsf{S}_av.
\]
Then $E_{12}w=E_{23}w=E_{13}w=0$, and if $E_{ii}v=\tau_iv$ ($i=1,2,3$), then $w$ has the weight $\tau-2(e_1-e_3)$.
\end{lemma}

\begin{proof}
Write $e_1:=E_{12}$, $e_2:=E_{23}$, $f_1:=E_{21}$, $f_2:=E_{32}$, $f_\theta:=E_{31}$, $h_1:=E_{11}-E_{22}$, $h_2:=E_{22}-E_{33}$, and
$\lambda_1:=-a$, $\lambda_2:=a$. From $[E_{ij},E_{pq}]=\delta_{jp}E_{iq}-\delta_{qi}E_{pj}$: $[f_1,f_2]=-f_\theta$, $[f_1,f_\theta]=[f_2,f_\theta]=0$,
$[e_1,f_1]=h_1$, $[e_1,f_2]=0$, $[e_1,f_\theta]=-f_2$, $[e_2,f_2]=h_2$, $[e_2,f_1]=0$, $[e_2,f_\theta]=f_1$; $f_1$, $f_2$, $f_\theta$ change the
$h_1$-eigenvalue by $-2$, $+1$, $-1$ and the $h_2$-eigenvalue by $+1$, $-2$, $-1$; and $[e_1,f_1^2]=2f_1(h_1-1)$, $[e_2,f_2^2]=2f_2(h_2-1)$. Then
\begin{gather*}
e_1f_1^2f_2^2v=2(\lambda_1+1)f_1f_2^2v,\qquad e_1f_1f_\theta f_2v=-f_1f_2^2v+\lambda_1f_\theta f_2v,\qquad e_1f_\theta^2v=-2f_\theta f_2v,\\
e_2f_1^2f_2^2v=2(\lambda_2-1)f_1^2f_2v,\qquad e_2f_1f_\theta f_2v=\lambda_2f_1f_\theta v+f_1^2f_2v,\qquad e_2f_\theta^2v=2f_1f_\theta v .
\end{gather*}
So, for $w=f_1^2f_2^2v+c_2f_1f_\theta f_2v+c_3f_\theta^2v$,
\[
e_1w=\bigl(2(\lambda_1+1)-c_2\bigr)f_1f_2^2v+(c_2\lambda_1-2c_3)f_\theta f_2v,\qquad
e_2w=\bigl(2(\lambda_2-1)+c_2\bigr)f_1^2f_2v+(c_2\lambda_2+2c_3)f_1f_\theta v,
\]
and $c_2=-2(a-1)$, $c_3=a(a-1)$ make all four coefficients $0$. Then $E_{13}w=[e_1,e_2]w=0$. The weight is clear.
\end{proof}

\begin{theorem}[theta vectors]\label{thm:theta}
Let $a\ge1$, $s:=a/n$, $\varphi\in\mathcal{F}_{(a,0)}(n)$, $v$ the function built from $\varphi$ with exponent $s$, and $w:=\mathsf{S}_av$. Then
$w$ is the function built with exponent $s$ from some $\varphi_w\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$; $w$ passes (S1) and (S2) at every point
of $\mathcal{U}$; and $s\,\mathcal{Z}(\varphi_w)=\mathcal{J}(\varphi_w)$ at every base point and for all $u,y_1,y_2,y_3$. So, if $\varphi_w\ne0$, then
$\kappa=a/n$ ($\mu=0$) is an eigenvalue of the pencil on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$, with eigenvector $\varphi_w$; for $a\ge3$,
$\mathcal{Z}(\varphi_w)\ne0$ by Corollary~\ref{cor:Bzinj}(a).
\end{theorem}

\begin{proof}
(1) \emph{The chart.} For a polynomial $\psi$ on $M_n\times M_n$ let $h(P):=\det(P_1)^s\psi(X,Y)$ with $X:=P_1^{-1}P_2$, $Y:=P_1^{-1}P_3$. By step (1)
of the proof of Proposition~\ref{prop:LW1}, $E_{21}h=\det(P_1)^s(T_s\psi)(X,Y)$. As $P_2+tP_3=P_1(X+tY)$, $E_{32}h=\det(P_1)^s\,
\frac{d}{d\epsilon}\psi(X+\epsilon Y,Y)|_{\epsilon=0}$; as $P_1+tP_3=P_1(I+tY)$, in the same way as for $E_{21}$,
$E_{31}h=\det(P_1)^s\bigl(s\tr(Y)\psi-\frac{d}{d\epsilon}\psi(X+\epsilon YX,Y+\epsilon Y^2)|_{\epsilon=0}\bigr)$. These operations preserve
conjugation invariance, so $w=\det(P_1)^s\psi_w(X,Y)$ with $\psi_w$ a conjugation-invariant polynomial.

(2) \emph{Highest weight.} $v$ is a highest weight vector of weight $(ns-a,a,0)=(0,a,0)$ (Subsection~\ref{subsec:lowering}, with $b=0$), so
$(E_{11}-E_{22})v=-av$ and $(E_{22}-E_{33})v=av$. By Lemma~\ref{lem:thetasing}, $E_{12}$, $E_{13}$, $E_{23}$ kill $w$, of weight $(-2,a,2)$. As in step
(4) of the proof of Proposition~\ref{prop:LW1}, $\psi_w(X+tI,Y)=\psi_w(X,Y+tI)=\psi_w(X,Y+tX)=\psi_w(X,Y)$ and $\psi_w$ has bidegree $(a,2)$; so
$\psi_w=\tilde\varphi_w$ with $\varphi_w\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$.

(3) \emph{The tests.} $v$ does not depend on $P_3$, and every term of $\Omega v(P)(B_1,B_2,B_3)$ contains a derivative in $P_3$; so $\Omega v=0$,
and $v$ passes every $\Pi$ on $\mathcal{U}$, in particular (S1) and (S2) for each fixed $u,y_1,y_2,y_3$. By Lemma~\ref{lem:OmegaE}, so does
$w$.

(4) At $P_1=I$, (S1) for $w$ is $(s\mathcal{Z}-\mathcal{J})(\varphi_w)$ by Lemma~\ref{lem:identityJ}, which holds for every $s\in\mathbb{C}$.
\end{proof}

\begin{lemma}[the data of the $\theta$-words]\label{lem:thetadata}
Let $\Phi$ be a symmetric polynomial on $\mathbb{C}^n$, $\psi$ the conjugation-invariant polynomial on $M_n$ with $\psi(\operatorname{diag}(x))=\Phi(x)$,
$s\in\mathbb{C}$ and $v:=\det(P_1)^s\psi(P_1^{-1}P_2)$. With $u:=x_r$, $v':=x_t$ ($r\ne t$), $\Phi_r:=\partial\Phi/\partial x_r$ and
\[
\alpha_\Phi:=\frac{\Phi_r-\Phi_t}{u-v'},\qquad\beta_\Phi:=-\tfrac12\bigl(\alpha_\Phi(u+v')+\Phi_r+\Phi_t\bigr),\qquad
\gamma_\Phi:=\alpha_\Phi uv'+u\Phi_r+v'\Phi_t-s\Phi,
\]
the functions $E_{32}^2v$, $E_{31}E_{32}v$, $E_{31}^2v$ are $\det(P_1)^s$ times conjugation-invariant polynomials that are quadratic in $Y$, with the
data (in the sense of the proof of Lemma~\ref{lem:LWnonzero}) $\alpha_\Phi$, $\beta_\Phi$, $\gamma_\Phi$. On such functions $E_{21}$ acts on the
data by $\mathsf{L}_s\mathsf{F}:=sp_1\mathsf{F}-\mathcal{D}\mathsf{F}-(u+v')\mathsf{F}$, with $\mathcal{D}$ as there. So $\mathsf{S}_av$ has the data
\[
\mathsf{W}_s[\Phi]:=\mathsf{L}_s^2\alpha_\Phi-2(a-1)\,\mathsf{L}_s\beta_\Phi+a(a-1)\,\gamma_\Phi .
\]
These are identities of polynomials in $u$, $v'$ and the power sums $p_1,p_2,\dots$ (with $p_0=n$), obtained by the chain rule; so they hold at
every $n$, also where the $p_j$ are dependent, and $\Phi\mapsto\mathsf{W}_s[\Phi]$ is linear.
\end{lemma}

\begin{proof}
Let $X=\operatorname{diag}(x)$ with distinct $x_l$ and let $Y$ have zero diagonal. Then $D\psi[H]=\sum_l\Phi_lH_{ll}$, and, for $H$, $K$ with zero
diagonal, $D^2\psi[H,K]=\sum_{r\ne t}\frac{\Phi_r-\Phi_t}{x_r-x_t}H_{rt}K_{tr}$ (the Dalecki\u{\i}--Kre\u{\i}n formula; compare Step~1 of the
proof of Proposition~\ref{prop:eigencoords}). By (1) of the proof of Theorem~\ref{thm:theta}, at $P_1=I$: $E_{32}^2v=D^2\psi[Y,Y]$;
$E_{31}E_{32}v=s\tr(Y)D\psi[Y]-D^2\psi[Y,YX]-D\psi[Y^2]$; and $E_{31}^2v=s^2\tr(Y)^2\psi-2s\tr(Y)D\psi[YX]+D^2\psi[YX,YX]+2D\psi[Y^2X]-s\tr(Y^2)\psi$.
Here $\tr Y=0$, $YX$ has zero diagonal, $(YX)_{rt}=Y_{rt}x_t$, and $(Y^2)_{ll}=\sum_tY_{lt}Y_{tl}$; symmetrizing in $(r,t)$ gives the data
$\alpha_\Phi$, $\beta_\Phi$, $\gamma_\Phi$. By the proof of Lemma~\ref{lem:LWnonzero}, $E_{21}$ ($=T_s$ in the chart) acts on the data by
$\mathsf{L}_s$, as $X^2$ is diagonal and $XY$ has zero diagonal; so the outer $E_{21}$'s keep the set $\{X\text{ diagonal}\}\times\{Y\text{ with zero
diagonal}\}$ (on which $\tr Y=0$), and only the values of the inner words there are needed. Translation invariance of $\Phi$ is not used.
\end{proof}

\begin{corollary}\label{cor:thetathree}
For $a=3$, $\varphi=\tr(A^3)$ and every $n\ge4$: $\varphi_w=-(6/n)\varphi_1$. Hence $\kappa=3/n$ ($\mu=0$) is an eigenvalue of the pencil on
$\mathcal{F}^{\mathcal{E}}_{(3,2)}(n)$ for every $n\ge4$, with eigenspace $\mathbb{C}\varphi_1$ (found before by the computations of Remark~\ref{rem:secondlayer}(5)).
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:theta}, $\varphi_w$ is in the kernel at $\kappa=3/n$, which is contained in $\mathbb{C}\varphi_1$ by
Theorem~\ref{thm:secondlayer}; so $\varphi_w=c\,\varphi_1$. We compare data. For $\varphi_1$ they are $\frac12P_2(z_r+z_t)+P_3$
(step (b) of the proof of Theorem~\ref{thm:secondlayer}, with $P_k:=\sum_lz_l^k$), with the coefficient $1$ at the monomial $p_3$. For $\varphi_w$, Lemma~\ref{lem:thetadata} with $\Phi=P_3$,
$s=3/n$, so that $\mathsf{W}_s[\Phi]=\mathsf{L}_s^2\alpha_\Phi-4\mathsf{L}_s\beta_\Phi+6\gamma_\Phi$: $\Phi_r=3u^2-\frac3n(p_2+2up_1)+\frac6{n^2}p_1^2$, $\alpha_\Phi=3(u+v')-\frac6np_1$ and
$\beta_\Phi=-\frac32(u+v')^2-\frac32(u^2+v'^2)+\frac6np_1(u+v')+\frac3np_2-\frac6{n^2}p_1^2$. The monomial $p_3$ arises in $6\gamma_\Phi$ only from
$-6s\Phi$, with the coefficient $-18/n$; in $-4\mathsf{L}_s\beta_\Phi$ only from $-\mathcal{D}$ applied to $\frac3np_2$ ($\mathcal{D}p_2=2p_3$),
giving $+24/n$; and in $\mathsf{L}_s^2\alpha_\Phi$ only from $\mathcal{D}^2$ applied to $-\frac6np_1$ ($\mathcal{D}p_1=p_2$), giving $-12/n$. So the
coefficient of $p_3$ in the data of $\varphi_w$ is $-6/n$. For $n\ge5$ the functions $u,v',p_1,p_2,p_3$ are algebraically independent on
$\mathbb{C}^n$ (as in the proof of Lemma~\ref{lem:LWnonzero}), so $c=-6/n$. Then, for every $n\ge5$, the identity
$\mathsf{W}_{3/n}[P_3]=-\frac6n\cdot(\text{data of }\varphi_1)$ holds coefficientwise as polynomials in $u,v',p_1,p_2,p_3$; the coefficients
are Laurent polynomials in $n$, given by the same formulas for every $n$, so it holds for every $n$, and in particular, by
Lemma~\ref{lem:thetadata}, as functions at $n=4$. At $n=4$ the data of
$\varphi_1$ are not $0$ ($x=(1,-1,2,-2)$, $(r,t)=(1,3)$: $\frac12\cdot10\cdot3+0=15$), so $c=-6/4$.
\end{proof}

All nine coefficients of this identity, in the basis $u^3+v'^3$, $uv'(u+v')$, $p_1(u^2+v'^2)$, $p_1uv'$, $p_1^2(u+v')$, $p_2(u+v')$, $p_1^3$,
$p_1p_2$, $p_3$, can also be computed by hand, which gives a second proof for $n=4$. With Corollary~\ref{cor:LWthree}, both eigenvalues of
Theorem~\ref{thm:secondlayer} now have a proof, with the eigenspaces $\mathbb{C}\varphi_1$ and $\mathbb{C}(n\varphi_1+6\varphi_2)$.

\begin{lemma}\label{lem:hm}
Let $h_m:=\sum_{i=0}^mu^iv'^{m-i}$ ($h_{-1}:=0$) and $O:=-\bigl((u+v')+u^2\partial_u+v'^2\partial_{v'}\bigr)$, as in the proof of
Lemma~\ref{lem:LWnonzero}.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For $\Phi=p_k$: $\alpha_\Phi=kh_{k-2}$, $\beta_\Phi=-kh_{k-1}$ and $\gamma_\Phi=kh_k-sp_k$.
\item $O\,h_m=-(m+1)\,h_{m+1}$ for every $m\ge0$.
\item Modulo the ideal $(p_1,p_2,\dots)$, $\mathsf{W}_s[p_k]\equiv k(a-k)(a-k-1)\,h_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\Phi_r=ku^{k-1}$, so $\alpha_\Phi=k(u^{k-1}-v'^{k-1})/(u-v')=kh_{k-2}$. With $h_m(u+v')=h_{m+1}+uv'h_{m-1}$ and $u^j+v'^j=h_j-uv'h_{j-2}$:
$\alpha_\Phi(u+v')+\Phi_r+\Phi_t=2kh_{k-1}$ and $\alpha_\Phi uv'+u\Phi_r+v'\Phi_t=k(uv'h_{k-2}+u^k+v'^k)=kh_k$.
(b) Put $T:=u^2\partial_u+v'^2\partial_{v'}$. As $T(u-v')=u^2-v'^2$, $T((u-v')f)=(u-v')(T+u+v')f=-(u-v')\,Of$. With $(u-v')h_m=u^{m+1}-v'^{m+1}$ and
$Tu^j=ju^{j+1}$: $-(u-v')\,Oh_m=(m+1)(u^{m+2}-v'^{m+2})=(m+1)(u-v')h_{m+1}$.
(c) Modulo the ideal, $\mathsf{L}_sf=Of$ for $f\in\mathbb{C}[u,v']$, and $\mathsf{L}_s$ maps the ideal into itself (proof of
Lemma~\ref{lem:LWnonzero}). By (a) and (b), $O^2(kh_{k-2})=k^2(k-1)h_k$ and $O(-kh_{k-1})=k^2h_k$, so $\mathsf{W}_s[p_k]\equiv
kh_k\bigl(k(k-1)-2(a-1)k+a(a-1)\bigr)=k(a-k)(a-k-1)h_k$.
\end{proof}

\begin{theorem}[theta vectors for every $a$]\label{thm:thetaall}
Let $a\ge4$, $n\ge a+2$, and $\varphi:=\tr(A^{a-2})\tr(A^2)\in\mathcal{F}_{(a,0)}(n)$. Then $\varphi_w\ne0$. Hence, with Corollary~\ref{cor:thetathree}, $\kappa=a/n$ ($\mu=0$) is an
eigenvalue of the pencil on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ for every $a\ge3$ and $n\ge a+2$.
\end{theorem}

\begin{proof}
Give $u$, $v'$ the weight $1$ and $p_j$ the weight $j$ ($p_0=n$ and $s$ are scalars). Then $\alpha_\Phi$, $\beta_\Phi$, $\gamma_\Phi$ have the weights
$a-2$, $a-1$, $a$, and $\mathsf{L}_s$ raises the weight by exactly $1$; so the data of $\varphi_w$ are weighted homogeneous of weight $a$ and
involve only $p_1,\dots,p_a$. As $u,v',p_1,\dots,p_a$ are algebraically independent on $\mathbb{C}^n$ for $n\ge a+2$ (proof of
Lemma~\ref{lem:LWnonzero}), it suffices to show $\mathsf{W}_s[\Phi]\ne0$ as a polynomial, for $\Phi(x)=P_{a-2}P_2$, $P_k:=\sum_l(x_l-p_1/n)^k$.

Count the degree in $p_1,p_2,\dots$ (the \emph{$p$-degree}). As $P_k=p_k+{}$(terms of $p$-degree $\ge2$), $\Phi=p_{a-2}p_2+{}$(terms of $p$-degree
$\ge3$). The maps $\Phi\mapsto\alpha_\Phi,\beta_\Phi,\gamma_\Phi$ lower the $p$-degree by at most $1$ (a derivative $\partial/\partial x_r$ removes at most one
factor $p_j$), and $\mathsf{L}_s$ does not lower it; so the part of $p$-degree $1$ of $\mathsf{W}_s[\Phi]$ is that of $\mathsf{W}_s[p_{a-2}p_2]$. For
$\Phi=p_kp_2$ ($k:=a-2$), Lemma~\ref{lem:hm}(a) gives $\alpha_\Phi=p_2\,kh_{k-2}+p_k\,2h_0$, $\beta_\Phi=-p_2\,kh_{k-1}-p_k\,2h_1$ and
$\gamma_\Phi=p_2\,kh_k+p_k\,2h_2-sp_kp_2$. For a monomial $P$ of $p$-degree $1$ and $f\in\mathbb{C}[u,v']$,
$\mathsf{L}_s(Pf)=sp_1Pf+P\,Of-(\mathcal{D}P)f$, where $\mathcal{D}p_j=jp_{j+1}$, and the first term has $p$-degree $2$. So the part of $p$-degree $1$ is
a combination of the monomials $p_2$, $p_k$, $\mathcal{D}p_2=2p_3$, $\mathcal{D}p_k=kp_{k+1}$, $\mathcal{D}^2p_2=6p_4$, $\mathcal{D}^2p_k=k(k+1)p_{k+2}$.
If $a\ge5$, then $k,3,k+1,4,k+2\ne2$, so the coefficient of $p_2$ comes from the terms with the factor $p_2$ only, and by
Lemma~\ref{lem:hm}(c) it is $k(a-k)(a-k-1)h_k=2(a-2)h_{a-2}\ne0$. If $a=4$, then $k=2$, both terms carry $p_2$, and the coefficient is $2\cdot2\cdot2\cdot1\cdot
h_2=8h_2\ne0$. So $\mathsf{W}_s[\Phi]\ne0$ and $\varphi_w\ne0$. The last statement follows with Theorem~\ref{thm:theta} and, for $a=3$,
Corollary~\ref{cor:thetathree}.
\end{proof}

\begin{corollary}\label{cor:Lvalues}
Let $n\ge4$. Each value allowed by Conjecture~\ref{conj:L2} is an eigenvalue of the pencil on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ in the
following cases:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\mu=0$: every $a\ge3$ and $n\ge a+2$, and $a=3$, $n\ge4$ (Theorem~\ref{thm:thetaall}, Corollary~\ref{cor:thetathree});
\item $\mu=3$: every $a\ge3$ and $n\ge a+2$, and $a=3$, $n\ge4$ (Corollaries~\ref{cor:LW1} and~\ref{cor:LWthree});
\item $\kappa=2$: every even $a\ge4$ and $n\ge a+1$ (the first part of the proof of Corollary~\ref{cor:mirrorminus});
\item $\kappa=-2$: every even $a\ge4$ and $n\ge a+6$ (Corollary~\ref{cor:mirrorminus}).
\end{enumerate}
At $a=3$, $\kappa=\pm2$ do not occur (Theorem~\ref{thm:secondlayer}).
\end{corollary}

\begin{proof}
(c) is the first part of the proof of Corollary~\ref{cor:mirrorminus}: for even $a$ and $n\ge a+1$, $\tau=(2n-a-2,a,2)$ is a partition with all
parts even, so $\mathrm{R}_2(n)_\tau\ne0$ by Lemma~\ref{lem:rectangle}(i) and the Kronecker rule there; $0\ne f\in\mathrm{R}_2(n)_\tau=\mathrm{K}_2(n)_\tau$
(Proposition~\ref{prop:smallsides}) gives $0\ne\varphi_f$ with $2\mathcal{Z}(\varphi_f)=\mathcal{J}(\varphi_f)$ (Lemma~\ref{lem:rectangle}(ii),
Corollary~\ref{cor:pencil}(b)). The rest is cited. At $a=3$, $\kappa=\pm2$ would give $\mu=\pm2n-3\notin\{0,3\}$.
\end{proof}

\begin{remark}\label{rem:theta}
(1) Lemma~\ref{lem:OmegaE} is the infinitesimal form of the equivariance of Cayley's $\Omega$-process, as in Remark~\ref{rem:LW}(1).
Lemma~\ref{lem:thetasing} is classical: a singular vector of weight $\lambda-2\theta$ in the Verma module $M(\lambda)$ exists and is unique up to
a scalar when $\langle\lambda+\rho,\theta^\vee\rangle=2$ \cite{Ve68,BGG71}, and its form is the case $m=2$ of \cite{MFF86}, the product
$E_{21}^{a+1}E_{32}^2E_{21}^{1-a}$ expanded by their rules; the proof above uses only the relations. What is new is the application: a source that passes
every test for a trivial reason, lowered to an eigenvector of the pencil. Unlike Proposition~\ref{prop:LW1}, the condition $ns=a$ comes from the
singular vector, not from a pencil. At $ns=a$ the
source has the weight $(0,a,0)$, which is not a partition, so it is not a polynomial (Remark~\ref{rem:LW}(2)), and the obstruction of
Remark~\ref{rem:LW}(3) does not apply; the target weight $(-2,a,2)$ is not a partition either, so there is no consequence for rectangles.

(2) At $a=2$, Lemma~\ref{lem:thetadata} with $\Phi=P_2=p_2-p_1^2/n$ and $s=2/n$ gives $\alpha_\Phi=2$, $\beta_\Phi=-2(u+v')+2p_1/n$ and the data
$-\frac4nP_2$ for $\varphi_w$, which are $-\frac4n$ times the data of $G$ (proof of Lemma~\ref{lem:LWnonzero}); $G$ spans the kernel of
Theorem~\ref{thm:pencil22} at $\kappa=2/n$. With Corollary~\ref{cor:thetathree} this tests Lemma~\ref{lem:thetadata} against two known kernels.

(3) (Computations, not used.) For $3\le a\le7$ the vectors $\varphi_w$ of the basis $\prod_i\tr(A^{\lambda_i})$ of $\mathcal{F}_{(a,0)}(n)$ (parts
$\lambda_i\in[2,n]$) are linearly independent for every $n\ge3$: for $n\ge a+2$ by a nonzero pivot minor of their data over $\mathbb{Q}[n]$ (a
monomial in $n$), and for $3\le n\le a+1$ by direct exact computation. So $\dim\ker(\kappa\mathcal{Z}-\mathcal{J})\ge\dim\mathcal{F}_{(a,0)}(n)$ at
$\kappa=a/n$ for these $a$. An independent computation with the full action of $\mathfrak{gl}_3$ on formal trace polynomials confirms
Theorem~\ref{thm:theta} at $n=13$ for $a=3,4,5,6$ and every source.

(4) We do not show that the vectors $\varphi_w$ span the eigenspace of $\mu=0$, nor that they are independent for $a\ge8$ and $3\le n\le a+1$ (for $n\ge a+2$ they are, by Theorem~\ref{thm:thetamult}); and
Corollary~\ref{cor:Lvalues} does not say that every value occurs at every $(a,n)$: $\kappa=\pm2$ for odd $a\ge5$, $\mu=3$ and $\mu=0$ for
$a\ge4$ and $4\le n\le a+1$ (for $\mu=0$ and $a\le7$ by the computations of (3) only), $\kappa=2$ for $n\le a$ and $\kappa=-2$ for $n\le a+5$
are open.
\end{remark}

\emph{All sources.} Theorem~\ref{thm:thetaall} gives $\varphi_w\ne0$ for one source. The map $\varphi\mapsto\varphi_w$ is in fact injective
for $a\ge3$ and $n\ge a+2$, so the eigenvalue $\mu=0$ has multiplicity at least $\dim\mathcal{F}_{(a,0)}(n)$.

\begin{theorem}[independence of the theta vectors]\label{thm:thetamult}
Let $a\ge3$ and $n\ge a+2$. For a partition $\lambda$ of $a$ with all parts $\ge2$ let $P_\lambda:=\prod_i\tr(A^{\lambda_i})$, and let
$\varphi_w(\lambda)$ be the vector of Theorem~\ref{thm:theta} with $\varphi=P_\lambda$ and $s=a/n$. Then the $\varphi_w(\lambda)$ are linearly
independent. Hence $\dim\ker(\kappa\mathcal{Z}-\mathcal{J})\ge p_{\ge2}(a)$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ at $\kappa=a/n$, where $p_{\ge2}(a)$
is the number of partitions of $a$ into parts $\ge2$.
\end{theorem}

For $n\ge a$ the $P_\lambda$ are a basis of $\mathcal{F}_{(a,0)}(n)$ (the invariants of one traceless matrix form the polynomial ring in
$\tr(A^2),\dots,\tr(A^n)$, and every part is at most $a\le n$), so $p_{\ge2}(a)=\dim\mathcal{F}_{(a,0)}(n)$. At $a=3$ the theorem gives
$\varphi_w\ne0$ for $n\ge5$; Corollary~\ref{cor:thetathree} is stronger.

We use the notation of Lemmas~\ref{lem:thetadata}, \ref{lem:hm} and of the proof of Theorem~\ref{thm:thetaall}: $P_k=\sum_l(x_l-p_1/n)^k$, the
$p$-degree is the degree in $p_1,p_2,\dots$, and $\mathcal{D}_p:=\sum_jjp_{j+1}\partial/\partial p_j$. As $u,v',p_1,\dots,p_a$ are algebraically
independent, distinct $p$-monomials are linearly independent over $\mathbb{C}[u,v']$; the \emph{coefficient} of a $p$-monomial means its
coefficient in $\mathbb{C}[u,v']$. For $k\ge1$ put $\Delta_k:=kh_{k-2}$ and $\mathsf{b}_k:=-kh_{k-1}$. By Lemma~\ref{lem:hm}(a) these are
$\alpha_{p_k}$ and $\beta_{p_k}$ for $k\ge2$; for $k=1$ directly, $\Phi_r=1$ gives $\alpha_{p_1}=0=\Delta_1$, $\beta_{p_1}=-1=\mathsf{b}_1$ and
$\gamma_{p_1}=h_1-sp_1$.

\begin{lemma}\label{lem:thetalead}
Let $\mu$ be a partition of $a$ with $r$ parts $\mu_i\ge1$, $p_\mu:=\prod_ip_{\mu_i}$ and $P_{(-i)}:=\prod_{j\ne i}p_{\mu_j}$ ($i$ runs over the $r$
parts, with multiplicity). Then $\mathsf{W}_s[p_\mu]$ has $p$-degree $\ge r-1$, and its part of $p$-degree $r-1$ is
\[
\mathrm{Lead}[p_\mu]=\sum_{i=1}^r\Bigl[\mu_i(a-\mu_i)(a-\mu_i-1)\,h_{\mu_i}P_{(-i)}-2\mu_i(a-\mu_i)\,h_{\mu_i-1}\,\mathcal{D}_pP_{(-i)}
+\mu_i\,h_{\mu_i-2}\,\mathcal{D}_p^2P_{(-i)}\Bigr].
\]
For any source $\Phi$, a term of $p$-degree $d$ of $\Phi$ contributes to $\mathsf{W}_s[\Phi]$ only in $p$-degree $\ge d-1$.
\end{lemma}

\begin{proof}
The last statement is the degree count in the proof of Theorem~\ref{thm:thetaall}. For $\Phi=p_\mu$, $\Phi_r=\sum_iP_{(-i)}\mu_iu^{\mu_i-1}$, so
termwise $\alpha_\Phi=\sum_iP_{(-i)}\Delta_{\mu_i}$, $\beta_\Phi=\sum_iP_{(-i)}\mathsf{b}_{\mu_i}$ and $\gamma_\Phi=\sum_iP_{(-i)}\mu_ih_{\mu_i}-sp_\mu$. For a
$p$-monomial $P$ and $f\in\mathbb{C}[u,v']$, $\mathsf{L}_s(Pf)=sp_1Pf+P\,Of-(\mathcal{D}_pP)f$, and the first term raises the $p$-degree; so in
$p$-degree $r-1$, $\mathsf{L}_s$ acts as $O-\mathcal{D}_p$, and $O$ and $\mathcal{D}_p$ commute. Hence the part of $p$-degree $r-1$ is
$\sum_i\bigl[P_{(-i)}(O^2\Delta_{\mu_i}-2(a-1)O\mathsf{b}_{\mu_i}+a(a-1)\mu_ih_{\mu_i})-\mathcal{D}_pP_{(-i)}(2O\Delta_{\mu_i}-2(a-1)\mathsf{b}_{\mu_i})+
\mathcal{D}_p^2P_{(-i)}\Delta_{\mu_i}\bigr]$. The first bracket is $k(a-k)(a-k-1)h_k$ with $k=\mu_i$ (proof of Lemma~\ref{lem:hm}(c); for
$k=1$: $-2(a-1)O(-1)+a(a-1)h_1=(a-1)(a-2)h_1$, as $O(-1)=h_1$). By Lemma~\ref{lem:hm}(b), $O\Delta_k=-k(k-1)h_{k-1}$ for $k\ge2$, and
$O\Delta_1=0$; so $2O\Delta_k-2(a-1)\mathsf{b}_k=2k(a-k)h_{k-1}$ for every $k\ge1$.
\end{proof}

\begin{lemma}\label{lem:thetatri}
Let $r\ge2$, and let $c_\lambda\in\mathbb{C}$ for the partitions $\lambda$ of $a$ with $r$ parts, all $\ge2$. If
$\sum_\lambda c_\lambda\mathrm{Lead}[p_\lambda]=0$, then every $c_\lambda=0$.
\end{lemma}

\begin{proof}
Suppose not, and take $\lambda^*$ with $c_{\lambda^*}\ne0$ whose largest part $\lambda^*_1$ is maximal among those $\lambda$; let $m$ be the
multiplicity of $\lambda^*_1$ in $\lambda^*$, and $M:=\prod_{j\ge2}p_{\lambda^*_j}$, of weight $a-\lambda^*_1$. The $p$-monomials in
$\mathrm{Lead}[p_\lambda]$ are $P_{(-i)}$ (weight $a-\lambda_i$) and those of $\mathcal{D}_pP_{(-i)}$ and $\mathcal{D}_p^2P_{(-i)}$ (weights
$a-\lambda_i+1$ and $a-\lambda_i+2$). For $c_\lambda\ne0$ we have $\lambda_i\le\lambda^*_1$; so $M$ occurs only as $P_{(-i)}$ with
$\lambda_i=\lambda^*_1$ and $\lambda$ minus that part equal to $\lambda^*$ minus $\lambda^*_1$, that is, $\lambda=\lambda^*$. Its coefficient is
$c_{\lambda^*}m\lambda^*_1(a-\lambda^*_1)(a-\lambda^*_1-1)h_{\lambda^*_1}\ne0$, since $2\le\lambda^*_1\le a-2$. A contradiction.
\end{proof}

\begin{lemma}\label{lem:thetaone}
Put $\epsilon_j:=h_{a-j}p_j$. For $\Phi=P_a$ (the source $\tr(A^a)$), the part of $p$-degree $0$ of $\mathsf{W}_s[\Phi]$ is $0$, and its part of $p$-degree
$1$ is
\[
D_1:=\tfrac an\bigl[(a-2)\epsilon_2-2(a-1)\epsilon_3-(a-1)(a-2)\epsilon_{a-1}+(a-1)(a-2)\epsilon_a\bigr],
\]
a formal sum in the symbols $\epsilon_j$ (equal symbols add: at $a=3$, $D_1=-\frac3n(\epsilon_2+2\epsilon_3)$).
\end{lemma}

\begin{proof}
$P_a=p_a-\frac anp_1p_{a-1}+{}$(terms of $p$-degree $\ge3$), as $a\ge3$; by Lemma~\ref{lem:thetalead} only the first two terms reach $p$-degree
$\le1$. (a) $\Phi=p_a$: $\alpha_\Phi=ah_{a-2}$ and $\beta_\Phi=-ah_{a-1}$ contain no $p_j$, so $\mathsf{L}_s\alpha_\Phi=sp_1\alpha_\Phi+O\alpha_\Phi$ and
$\mathsf{L}_s^2\alpha_\Phi=s^2p_1^2\alpha_\Phi+2sp_1O\alpha_\Phi-sp_2\alpha_\Phi+O^2\alpha_\Phi$. The part of $p$-degree $0$ is $a\cdot0\cdot(-1)h_a=0$
(Lemma~\ref{lem:hm}(c)). In $p$-degree $1$: $2sp_1O\alpha_\Phi-sp_2\alpha_\Phi-2(a-1)sp_1\beta_\Phi-a(a-1)sp_a$; as $O\alpha_\Phi=-a(a-1)h_{a-1}$,
the $p_1$-terms cancel, and $-\frac{a^2}n(\epsilon_2+(a-1)\epsilon_a)$ is left. (b) $-\frac anp_1p_{a-1}$: by Lemma~\ref{lem:thetalead} with $\mu=(a-1,1)$,
$\mathrm{Lead}[p_1p_{a-1}]=-2(a-1)\epsilon_2+2(a-1)\epsilon_3+(a-1)(a-2)\epsilon_{a-1}-2(a-1)^2\epsilon_a$. Adding (a) and $-\frac an$ times (b) gives $D_1$.
\end{proof}

\begin{lemma}\label{lem:thetatwo}
Let $g(m):=(m-1)\epsilon_m-2m\epsilon_{m+1}+(m+1)\epsilon_{m+2}$. For $\lambda=(a-k,k)$ with $2\le k\le a/2$, $\mathrm{Lead}[p_\lambda]=k(a-k)\bigl(g(k)+g(a-k)\bigr)$.
\end{lemma}

\begin{proof}
For a part $x$ with partner $y=a-x$: $P_{(-i)}=p_y$, $\mathcal{D}_pp_y=yp_{y+1}$, $\mathcal{D}_p^2p_y=y(y+1)p_{y+2}$, and $h_x=h_{a-y}$; so its term
in Lemma~\ref{lem:thetalead} is $xy\,g(y)$. Sum over the two parts (for $k=a-k$ the two equal parts are counted separately).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:thetamult}]
Let $\sum_\lambda c_\lambda\varphi_w(\lambda)=0$. As $\varphi\mapsto\varphi_w$ and $\Phi\mapsto\mathsf{W}_s[\Phi]$ are linear, the source
$\Phi:=\sum_\lambda c_\lambda P_\lambda$ has $\varphi_w=0$, so its data vanish; they are $\mathsf{W}_s[\Phi]$ (Lemma~\ref{lem:thetadata}), which is
symmetric in $u,v'$ and involves only $u,v',p_1,\dots,p_a$, so $\mathsf{W}_s[\Phi]=0$ as a polynomial (as in the proof of
Theorem~\ref{thm:thetaall}). A source with $r$ factors contributes only in $p$-degree $\ge r-1$, and, by the last part of
Lemma~\ref{lem:thetalead}, its part of $p$-degree $r-1$ is $\mathrm{Lead}[p_\lambda]$ (the centring terms of $P_\lambda$ have $p$-degree $\ge r+1$).

(1) In $p$-degree $1$ only $r\le2$ contribute: $c_{(a)}D_1+\sum_{2\le k\le a/2}c_{(a-k,k)}k(a-k)\bigl(g(k)+g(a-k)\bigr)=0$. The indices of
$g(k)$ and $g(a-k)$ lie in $[2,a]$, so every term lies in the span of $\epsilon_2,\dots,\epsilon_a$, which are linearly independent. Let $\ell$ be the
linear functional with $\ell(\epsilon_j)=1/(j-1)$. Then $\ell(g(m))=1-2+1=0$ for $2\le m\le a-2$, and
$\ell(D_1)=\frac an\bigl[(a-2)-(a-1)-(a-1)+(a-2)\bigr]=-\frac{2a}n\ne0$. So $c_{(a)}=0$.

(2) If some $c_\lambda\ne0$, let $r_0\ge2$ be the least number of parts with a nonzero coefficient. In $p$-degree $r_0-1$ only these
sources contribute, so $\sum_{\lambda}c_\lambda\mathrm{Lead}[p_\lambda]=0$ over them, and Lemma~\ref{lem:thetatri} gives a contradiction. So all
$c_\lambda=0$; each $\varphi_w(\lambda)$ is in the kernel at $\kappa=a/n$ by Theorem~\ref{thm:theta}.
\end{proof}

\begin{remark}\label{rem:thetamult}
(1) The triangularity in Lemma~\ref{lem:thetatri} is the step that separates the sources with two or more factors; the functional $\ell$
of step (1) separates the single-trace source $\tr(A^a)$, whose lowest part has $p$-degree $1$.
(2) (Computations, not used.) The bound is attained at $a=5$ and $a=6$: the computations of
Remark~\ref{rem:secondlayer}(4), whose rows give upper bounds for the kernel, have $\mu=0$ with multiplicity $2$ at $a=5$ ($n=11,12$) and $4$
at $a=6$ ($n=13$), which are $p_{\ge2}(5)$ and $p_{\ge2}(6)$.
(3) We do not show that the $\varphi_w$ span the eigenspace of $\mu=0$, nor their independence for $a\ge8$ and $3\le n\le a+1$, nor that no
other eigenvalue occurs (Conjecture~\ref{conj:L2}; for $n\ge a+6$ see Theorem~\ref{thm:Ltwostable}).
\end{remark}

\subsection{Linkage}\label{subsec:link}
In this subsection $F=\mathbb{C}$, $n\ge3$, and we keep the setting of Subsection~\ref{subsec:lowering} with $k=3$ and
$\mathcal{U}=\mathcal{N}\times M_n^2$. Subsections~\ref{subsec:lowering} and~\ref{subsec:theta} found the values $\mu=3$ and $\mu=0$ of
Conjecture~\ref{conj:L2} by applying lowering operators of $\mathfrak{gl}_3$ to functions that pass the tests. Here we show that this mechanism
gives only the following: an eigenvector in the $\mathfrak{gl}_3$-module generated by passing highest weight vectors of higher weight has $\mu=0$ or
$\mu=3$, or comes from an eigenvector of a smaller layer (Proposition~\ref{prop:link}). The proof is the linkage theorem of Bernstein,
Gelfand and Gelfand. So Conjecture~\ref{conj:L2} follows, by induction on $a$, from one principle (Corollary~\ref{cor:linkred}). We also
record the Kronecker structure of the pencil (Lemma~\ref{lem:KR}). We do not prove Conjecture~\ref{conj:L2} for any new $a$ here (for $n\ge a+6$
see Subsection~\ref{subsec:Ltwostable}).

\emph{The module.} For $s\in\mathbb{C}$ let $\mathcal{V}_s$ be the space of the functions $h(P)=\det(P_1)^s\psi(P_1^{-1}P_2,P_1^{-1}P_3)$ on
$\mathcal{U}$, where $\psi$ runs over all conjugation-invariant polynomials on $M_n\times M_n$ (with no traceless projection). The function built
from $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ with exponent $s$ lies in $\mathcal{V}_s$, with $\psi=\tilde\varphi$. For $\psi$ of bidegree
$(a',b')$ put $\lambda(a',b'):=(ns-a'-b',a',b')$. Let $\mathcal{P}_s\subseteq\mathcal{V}_s$ be the subspace of the functions that pass (S1) at
every point of $\mathcal{U}$, for all $u,y_1,y_2,y_3$.

\begin{lemma}\label{lem:Vmodule}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\mathcal{V}_s$ is stable under every $E_{ij}$, and $h$ as above, with $\psi$ of bidegree $(a',b')$, has the weight $\lambda(a',b')$. The
weight determines $(a',b')$, the weight spaces are finite dimensional, and $E_{12}$, $E_{13}$, $E_{23}$ act locally nilpotently.
\item The highest weight vectors of weight $\lambda(a',b')$ in $\mathcal{V}_s$ are exactly the functions built from the
$\varphi\in\mathcal{F}^{\mathcal{E}}_{(a',b')}(n)$ with exponent $s$.
\item $\mathcal{P}_s$ is a $\mathfrak{gl}_3$-submodule of $\mathcal{V}_s$, and every weight component of an element of $\mathcal{P}_s$ lies in
$\mathcal{P}_s$.
\item Let $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a',b')}(n)$. The function built from $\varphi$ with exponent $s$ lies in $\mathcal{P}_s$ if and
only if $s\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every base point and for all $u,y_1,y_2,y_3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $X:=P_1^{-1}P_2$ and $Y:=P_1^{-1}P_3$. For $E_{21}$, $E_{32}$ and $E_{31}$ see step (1) of the proof of Theorem~\ref{thm:theta}. $E_{12}$
replaces $P_2$ by $P_2+tP_1$, that is $X$ by $X+tI$, with $Y$ and $\det P_1$ fixed; so $E_{12}h=\det(P_1)^s\frac{d}{dt}\psi(X+tI,Y)|_{t=0}$.
In the same way $E_{13}h=\det(P_1)^s\frac{d}{dt}\psi(X,Y+tI)|_{t=0}$ and $E_{23}h=\det(P_1)^s\frac{d}{dt}\psi(X,Y+tX)|_{t=0}$. All these keep the
form $\det(P_1)^s\times$(a conjugation-invariant polynomial in $X,Y$), and $E_{11}$, $E_{22}$, $E_{33}$ act by $ns-a'-b'$, $a'$, $b'$ (Euler
operators). A weight $\lambda(a'',b'')$ is $\ge\lambda(a',b')$ only if $b''\le b'$ and $a''+b''\le a'+b'$, and $E_{12}$, $E_{23}$, $E_{13}$ lower
$a'+2b'$ by $1$, $1$, $2$; this gives the local nilpotence.
(b) $E_{12}h=E_{13}h=0$ says that $\psi$ is invariant under $X\mapsto X+tI$ and under $Y\mapsto Y+tI$, so $\psi=\tilde\varphi$ with $\varphi$ the
restriction of $\psi$ to $\mathfrak{sl}_n\times\mathfrak{sl}_n$; then $E_{23}h=0$ says $\mathcal{E}\varphi=0$. The converse is stated in
Subsection~\ref{subsec:lowering}.
(c) For $i\ne j$ this is Lemma~\ref{lem:OmegaE}. For $E_{ii}$: $\partial_i[B]E_{ii}=E_{ii}\partial_i[B]+\partial_i[B]$, and $\partial_l[B]$
commutes with $E_{ii}$ for $l\ne i$, so $\Omega(E_{ii}f)=(E_{ii}+1)\Omega f$, and a test that does not depend on $P$ commutes with $E_{ii}+1$.
An element of $\mathcal{V}_s$ is a finite sum of weight vectors with distinct weights, and each of them is a polynomial in $E_{11}$,
$E_{22}$, $E_{33}$ applied to the sum.
(d) Let $f$ be the function built from $\varphi$ with exponent $s$, and $P\in\mathcal{U}$. By the identity $\det(gQ_1)^s=\det(g)^s\det(Q_1)^s$ of
Subsection~\ref{subsec:lowering}, $f(P')=\det(P_1)^sf(P_1^{-1}P_1',P_1^{-1}P_2',P_1^{-1}P_3')$ for $P'$ near $P$. So (S1) at $P$ is $\det(P_1)^s$
times (S1) at $(I,P_1^{-1}P_2,P_1^{-1}P_3)$ with $u$ replaced by $P_1^{-1}u$, as in the proof of Corollary~\ref{cor:pencil}(b); and at $P_1=I$,
(S1) is $(s\mathcal{Z}-\mathcal{J})(\varphi)$ at the base point $(P_2,P_3)$, by Lemma~\ref{lem:identityJ}, which holds for every $s\in\mathbb{C}$.
\end{proof}

Let $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ be an eigenvector of the pencil at $\kappa=s$, and $v$ the function built from $\varphi$
with exponent $s$. We call $\varphi$ a \emph{descent} if $v\in\sum_{j=1}^JU(\mathfrak{gl}_3)v'_j$ for finitely many nonzero highest weight
vectors $v'_j\in\mathcal{P}_s$ of weights $\lambda'_j\ne\lambda(a,2)$. (By Lemma~\ref{lem:Vmodule}(b)--(d), every highest weight vector of
weight $\lambda(a,2)$ in such a sum comes from an eigenvector at $\kappa=s$.)

\begin{proposition}[linkage]\label{prop:link}
Let $a\ge3$, $n\ge3$ and $s\in\mathbb{C}$, and let $\varphi$ be a descent at $\kappa=s$. Then one of the following holds:
\begin{enumerate}[label=(\Alph*),leftmargin=*]
\item $ns=a$ ($\mu=0$), and some $v'_j$ has the weight $\lambda(a,0)$;
\item $ns=a+3$ ($\mu=3$), and some $v'_j$ has the weight $\lambda(2,2)$;
\item $ns=a+a'+1$ for some $3\le a'\le a-1$, and $s$ is an eigenvalue of the pencil on $\mathcal{F}^{\mathcal{E}}_{(a',2)}(n)$, with
$ns-a'=a+1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $\mathfrak{n}^-$ be spanned by $E_{21}$, $E_{31}$, $E_{32}$. Each $N_j:=U(\mathfrak{gl}_3)v'_j=U(\mathfrak{n}^-)v'_j$ is a highest weight
module, a quotient of the Verma module $M(\lambda'_j)$, and lies in category $\mathcal{O}$ by Lemma~\ref{lem:Vmodule}(a).
(2) $v$ is a highest weight vector of weight $\lambda:=\lambda(a,2)$ in $N:=\sum_jN_j$, so the simple module $L(\lambda)$ is a subquotient of $N$,
hence of $\bigoplus_jN_j$, hence of some $N_j$; so $[M(\lambda'_j):L(\lambda)]\ne0$.
(3) By the theorem of Bernstein, Gelfand and Gelfand \cite{BGG71}, which holds for arbitrary weights (see also \cite{Ja77} and
\cite[Ch.~5]{Hu08}), $\lambda$ is then strongly linked to $\lambda'_j$. We use only the consequence that
$\lambda+(2,1,0)=w(\lambda'_j+(2,1,0))$ for some $w\in S_3$ and that $\lambda'_j-\lambda$ is a sum of positive roots; replacing the integral
Weyl group by $S_3$ only weakens the statement. (The centre $E_{11}+E_{22}+E_{33}$ acts on $\mathcal{V}_s$ by the scalar $ns$, so the statements
for $\mathfrak{gl}_3$ and $\mathfrak{sl}_3$ agree, and $(2,1,0)$ differs from the half sum of the positive roots by an $S_3$-invariant vector.)
(4) Write $\lambda'_j=\lambda(a',b')$; then $\mathcal{F}^{\mathcal{E}}_{(a',b')}(n)\ne0$ by Lemma~\ref{lem:Vmodule}(b). As
$\lambda'_j-\lambda=(a+2-a'-b',a'-a,b'-2)$, it is a sum of positive roots only if $b'\le2$ and $a'+b'\le a+2$. With
$\lambda+(2,1,0)=(ns-a,a+1,2)$ and $\lambda'_j+(2,1,0)=(ns-a'-b'+2,a'+1,b')$ the six $w$ give: the identity gives $\lambda'_j=\lambda$,
which is excluded; the transposition $(12)$ gives $b'=2$ and $ns=a+a'+1$ (a step along $e_1-e_2$ with $m=a-a'$, so $a'\le a-1$); $(13)$ gives
$a'=a$ and $b'=ns-a$ (a step along $\theta$ with $m=2-b'>0$, so $b'\in\{0,1\}$); $(23)$ gives $a'=1$ and $b'=a+1>2$; one $3$-cycle gives
$b'=a+1>2$, and the other gives $a'=1$.
(5) For $n\ge3$ the layers $(1,0)$, $(1,1)$, $(1,2)$, $(0,1)$, $(0,2)$ have $\mathcal{F}^{\mathcal{E}}=0$: $\mathcal{F}_{(1,0)}(n)=0$ as $\tr A=0$;
$\mathcal{F}_{(1,1)}(n)=\mathbb{C}\tr(AB)$ with $\mathcal{E}\tr(AB)=\tr(A^2)\ne0$; $\mathcal{F}_{(1,2)}(n)=\mathbb{C}\tr(AB^2)$ with
$\mathcal{E}\tr(AB^2)=2\tr(A^2B)\ne0$; $\mathcal{F}_{(0,1)}(n)=0$; $\mathcal{F}_{(0,2)}(n)=\mathbb{C}\tr(B^2)$ with $\mathcal{E}\tr(B^2)=2\tr(AB)\ne0$.
So only $(12)$ with $a'\ge2$ and $(13)$ remain.
(6) In case $(13)$ with $b'=1$, $v'_j$ comes from $\mathcal{F}^{\mathcal{E}}_{(a,1)}(n)$ and lies in $\mathcal{P}_s$, so $ns=a-1$ by
Lemma~\ref{lem:Vmodule}(d) and Theorem~\ref{thm:firstlayer}, while $(13)$ needs $ns=a+1$; this is excluded. Case $(13)$ with $b'=0$ is (A).
(7) In case $(12)$, $a'=2$ gives $ns=a+3$, which is (B). For $3\le a'\le a-1$, $v'_j$ comes from an eigenvector at $\kappa=s$ on
$\mathcal{F}^{\mathcal{E}}_{(a',2)}(n)$, by Lemma~\ref{lem:Vmodule}(d); this is (C).
\end{proof}

\begin{remark}\label{rem:link}
(1) In (A) the step is the $\theta$-step of Lemma~\ref{lem:thetasing} ($m=2$), and in (B) it is $E_{21}^m$ with $m=a-2=\tau_1-\tau_2+1$ for the
weight $\tau=(ns-4,2,2)$ of the source, as in Theorem~\ref{thm:LW}.
(2) For $n\ge a+2$ both (A) and (B) occur: the theta vectors of Theorem~\ref{thm:thetamult} and the vector $\varphi_{\mathrm{LW}}$ of
Corollary~\ref{cor:LW1} are descents.
(3) In (A)--(C), $0<ns\le2a$. So for $n\ge a+1$ the eigenvalues $\kappa=\pm2$ are never descents. The bound on $n$ is needed: for $n=4$ and
$a=5$, case (B) has $ns=8=2n$.
(4) The same bookkeeping on the layer $(a,1)$ (target weight $(ns-a-1,a,1)$) leaves the $\theta$-step with $m=1$ from the layer $(a,0)$ and the
function $\det(P_1)^s$ (layer $(0,0)$), both at $ns=a-1$, and first-layer sources $(a',1)$ along $e_1-e_2$ at $ns=a+a'$, which do not pass by
Theorem~\ref{thm:firstlayer}. So the descents at $b=1$ give exactly the eigenvalue $\kappa=(a-1)/n$ of Theorem~\ref{thm:firstlayer}.
\end{remark}

\begin{corollary}[a reduction of Conjecture~\ref{conj:L2}]\label{cor:linkred}
Let $n\ge3$ and $a\ge3$. Suppose that for every $a'$ with $3\le a'<a$ every eigenvalue $\kappa$ of the pencil on
$\mathcal{F}^{\mathcal{E}}_{(a',2)}(n)$ has $n\kappa-a'\in\{0,3\}$ or $\kappa=\pm2$, and that the following holds:
\begin{enumerate}[label=(P1),leftmargin=*]
\item every eigenvector of the pencil on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ at an eigenvalue $\kappa\ne\pm2$ is a descent.
\end{enumerate}
Then every eigenvalue $\kappa$ of the pencil on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ has $n\kappa-a\in\{0,3\}$ or $\kappa=\pm2$. In particular, if
(P1) holds at $(a,n)$ for every $a\ge3$, then the conclusion of Conjecture~\ref{conj:L2} holds at $n$ for every $a\ge3$.
\end{corollary}

\begin{proof}
Let $s\ne\pm2$ be an eigenvalue on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$, with an eigenvector $\varphi$. By (P1), $\varphi$ is a descent. In case
(C) of Proposition~\ref{prop:link}, $s\ne\pm2$ is an eigenvalue on $\mathcal{F}^{\mathcal{E}}_{(a',2)}(n)$ with $ns-a'=a+1\ge4$, against the
hypothesis at $a'$. So (A) or (B) holds. For $a=3$, case (C) is empty. The second statement follows by induction on $a$.
\end{proof}

\begin{remark}\label{rem:linkP1}
(1) (P1) is sufficient for the conclusion of Conjecture~\ref{conj:L2}, but it says more. Category $\mathcal{O}$ splits by central characters, so
a descent lies in the sum of those $N_j$ for which $\lambda'_j$ is in the orbit of $\lambda$ under the dot action and $\lambda'_j\ge\lambda$. At
$ns=a+3$ the only such nonempty layer is $(2,2)$, and the part of weight $\lambda$ of $U(\mathfrak{n}^-)v'$, for $v'$ of weight $\lambda(2,2)$, is
$\mathbb{C}E_{21}^{a-2}v'$; the passing sources of weight $\lambda(2,2)$ form one line (Theorem~\ref{thm:pencil22}). So (P1) at $\mu=3$ says that
the eigenspace of $\mu=3$ is spanned by $\varphi_{\mathrm{LW}}$, which is not known for $a\ge4$. At $ns=a$, (P1) says that every eigenvector of
$\mu=0$ lies in $U(\mathfrak{gl}_3)$ applied to the sources of the layer $(a,0)$ (compare Remark~\ref{rem:thetamult}(3)).
(2) In (A)--(C) of Proposition~\ref{prop:link}, $ns$ is an integer; indeed, if $ns\notin\mathbb{Z}$, then for every layer only the roots
$\pm(e_2-e_3)$ are integral for $\lambda(a',b')$. So (P1) at $(a,n)$ implies that every eigenvalue $\kappa$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$
has $n\kappa\in\mathbb{Z}$; the conclusion of Conjecture~\ref{conj:L2} implies this too.
(3) (Not used.) In the cases of Remark~\ref{rem:KR}(2), every eigenspace at $\kappa\ne\pm2$ is spanned by theta vectors or by
$\varphi_{\mathrm{LW}}$ (at $a=3$ by Theorem~\ref{thm:secondlayer} and Corollaries~\ref{cor:thetathree} and~\ref{cor:LWthree}; otherwise by the
computations), and these are descents; so (P1) holds there. At $a=3$ this is only a consistency check, as Theorem~\ref{thm:secondlayer} is used.
\end{remark}

\emph{Counting.} The pencil has more rows than columns, so its eigenvalues are governed by its Kronecker structure.

\begin{lemma}[Kronecker structure]\label{lem:KR}
Let $\kappa Z-M$ be an $N\times h$ pencil of complex matrices with $Z$ injective, and let $g(\kappa)$ be the greatest common divisor of its
$h\times h$ minors.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The Kronecker canonical form of $\kappa Z-M$ consists of a regular part of size $r=\deg g$ and left singular blocks $L_{\epsilon_i}^T$, with
$r+\sum_i\epsilon_i=h$; there are no right singular blocks and no infinite elementary divisors.
\item The eigenvalues and all Jordan chains lie in the regular part, and for a canonical system of Jordan chains at $\kappa_0$ the lengths add
up to the multiplicity of $\kappa_0$ as a root of $g$.
\item If $S$ is a set of rows with $Z_S$ injective, then $g$ divides the greatest common divisor of the $h\times h$ minors of the rows $S$; and
$g$ divides $\det(R(\kappa Z-M))$ for every constant $h\times N$ matrix $R$ for which this determinant is not $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
This is Kronecker's theory \cite[Ch.~XII, \S\S4--5]{Ga98}, together with two consequences of the injectivity of $Z$: a right singular block
would give a polynomial $x(\kappa)\ne0$ with $(\kappa Z-M)x=0$, whose top coefficient lies in $\ker Z=0$; and an infinite elementary divisor
has a nilpotent, hence not injective, $Z$-part. The blocks $L_\epsilon^T$ have full column rank at every $\kappa$, so kernels and Jordan chains
have no component there. The $h$-th determinantal divisor does not change under constant equivalence, and a nonzero $h\times h$ minor of
the canonical form is the determinant of the regular part times an $\epsilon_i\times\epsilon_i$ minor of each $L_{\epsilon_i}^T$; these minors
include $\pm1$, so $g$ is the determinant of the regular part up to a constant. For (iii), the minors of the rows $S$ are minors of the
pencil, and $\det(R(\kappa Z-M))$ is a linear combination of $h\times h$ minors (Cauchy--Binet).
\end{proof}

\begin{remark}\label{rem:KR}
(1) Let $T(a):=p_{\ge2}(a)+1+2\epsilon(a)$, with $\epsilon(a)=1$ for even $a$ and $0$ for odd $a$. For $n\ge a+2$, and for even $a$ also
$n\ge a+6$, Theorem~\ref{thm:thetamult}, Corollary~\ref{cor:LW1} and Corollary~\ref{cor:Lvalues}(c), (d) give $T(a)$ linearly independent
eigenvectors at the eigenvalues $a/n$, $(a+3)/n$, $2$, $-2$, which are distinct there ($(a+3)/n=2$ would need $n=(a+3)/2<a+2$, and $a/n=2$ would
need $n=a/2$). In bases of $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ and of the polynomial test values the pencil is a finite matrix, and
$\mathcal{Z}$ is injective (Corollary~\ref{cor:Bzinj}); so Lemma~\ref{lem:KR} applies, and its $r$ is at least $T(a)$. So
$r\le T(a)$ would give $r=T(a)$, the conclusion of Conjecture~\ref{conj:L2} and a semisimple regular part; and the conclusion of
Conjecture~\ref{conj:L2} at $(a,n)$ is equivalent to ``every root of $g$ is an allowed value'', not to $r\le T(a)$, since an allowed value may
have a larger multiplicity.
(2) At $a=3$, Corollaries~\ref{cor:thetathree} and~\ref{cor:LWthree} give the eigenvalues $3/n$ and $6/n$ for every $n\ge4$,
which are all of them by Theorem~\ref{thm:secondlayer}; so $r=h=2=T(3)$. (Computations, not used.) The common factors of Remark~\ref{rem:secondlayer}(4) are upper bounds for $g$, by Lemma~\ref{lem:KR}(iii).
Their degrees are $5$ at $a=4$ ($n$ symbolic), $3$ at $a=5$ ($n=11,12$) and $7$ at $a=6$ ($n=13$), which are $T(a)$. So in these cases
$r=T(a)$, the regular part is semisimple, and $\sum_i\epsilon_i=h-T(a)$ is $1$, $5$, $5$, $9$ ($h=\dim\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)=6$, $8$, $8$,
$16$). At $a=4$ this holds for all but finitely many $n\ge10$, as the common factor is a greatest common divisor over $\mathbb{Q}(n)$. Apart
from Theorem~\ref{thm:secondlayer} and, for $n\ge a+6$, Theorem~\ref{thm:Ltwostable}, the only upper bounds we have come from such row
computations.
\end{remark}

\subsection{The top block at $b=2$}\label{subsec:topblock}
In this subsection $F=\mathbb{C}$ and $b=2$, and we keep the notation of Subsection~\ref{subsec:mirror}: the data $\mathsf{F}(s,t)$, $\mathsf{G}(s,t)$
(symmetric, with coefficients in $\mathbb{C}[1/n,P_2,P_3,\dots]$), $z_l=x_l-p_1/n$, $\mathcal{D}_w$, and $\Lambda=L+C$. Write the data as
$(\mathsf{F},\mathsf{G})=\sum_\lambda P_\lambda\,v_\lambda$, where $\lambda$ runs over the partitions with all parts at least $2$,
$P_\lambda:=\prod_iP_{\lambda_i}$, and $v_\lambda$ is a pair of symmetric polynomials in $(s,t)$ over $\mathbb{C}[1/n]$, homogeneous of degree
$a-|\lambda|$; call $\ell(\lambda)$ the \emph{$P$-degree} and $|\lambda|$ the \emph{weight}. We show that for $n\ge a+6$ and an eigenvector at
$\kappa\ne0$ the coefficient $v_\lambda$ at the top monomial (largest $P$-degree, and then largest weight) has degree at most $3$
(Theorem~\ref{thm:topblock}, Corollary~\ref{cor:topblock}). This does not exclude any value of $\kappa$ (Remark~\ref{rem:topblock}(4)). Put
$\varepsilon:=-1/n$, let $\partial_{\mathbf{1}}$ be the sum of the derivatives in all slots ($\partial_s+\partial_t$ on a function of $(s,t)$),
and $\sigma_\pm:=s\pm t$.

\emph{The row.} For distinct $p,q,i,l$ write $\Lambda(p,q;l)$ for $\Lambda(z_p,z_q;z_l)$, and so on, and $z_{ip}:=z_i-z_p$. The generic
order-one row $\Psi_{pq}(e_i,e_l)$ of Subsection~\ref{subsec:mirror}, in the shifted form $c=-x_p$ of Proposition~\ref{prop:orderone} (the
same polynomial), is
\begin{equation}\label{eq:topP}
\mathsf{P}:=\kappa\bigl(\Lambda(p,q;l)-\Lambda(p,q;i)\bigr)-z_{ip}\nabla(i;l)+z_{lp}\nabla(l;i)-\bigl(\mathcal{D}_i\mathsf{G}(z_q,z_l)-\mathcal{D}_l\mathsf{G}(z_q,z_i)\bigr),
\end{equation}
where $\nabla(i;l):=\mathcal{D}_i\Lambda(p,q;l)+\frac{\Lambda(p,q;l)-\Lambda(p,i;l)}{z_q-z_i}-\frac{\Lambda(p,q;l)-\Lambda(i,q;l)}{z_p-z_i}$ is
$(\partial_i\psi-\delta_i\psi)_l$ for $\psi=\psi^{(pq)}$, and the last term is the $\Theta$-term $-\Theta_q(e_i,e_l)$. By
Corollary~\ref{cor:mirror}(i), if $a\ge2$, $n\ge a+6$ and $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ satisfies $\kappa\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$, then
$\mathsf{P}=0$ as a polynomial in $z_p,z_q,z_i,z_l$ and the $P_k$. In centred variables, $\mathcal{D}_wP_k=k(z_w^{k-1}-P_{k-1}/n)$ and
$\mathcal{D}_wz_r=-1/n$, so
\[
\mathcal{D}_w=\sum_k\Bigl(kz_w^{k-1}-\frac knP_{k-1}\Bigr)\frac{\partial}{\partial P_k}+\varepsilon\,\partial_{\mathbf{1}},
\]
with $\partial_{\mathbf{1}}$ acting on the slots (three slots on $\Lambda(p,q;l)$); in $\mathsf{P}$ no $\mathcal{D}_w$ acts on a function evaluated
at $z_w$. $\mathsf{P}$ is antisymmetric in $(i,l)$, and so is every $\mathsf{R}_dv$ below; so $\mathsf{R}_dv=z_{li}S$ with $S$ symmetric in $(i,l)$.

\begin{lemma}[the top block]\label{lem:topblock}
Let $n\ge a+6$, let $0\ne\varphi\in\mathcal{F}_{(a,2)}(n)$, and suppose that its data satisfy $\mathsf{P}=0$ as a polynomial for all distinct
$p,q,i,l$. Some $v_\lambda$ is nonzero; let $\ell_0$ be the largest $P$-degree with some $v_\lambda\ne0$, and among the $\lambda$ with
$\ell(\lambda)=\ell_0$ and $v_\lambda\ne0$ let $\lambda$ have the largest weight. Then $\mathsf{R}_dv_\lambda=0$ with $d:=a-|\lambda|$, where
$\mathsf{R}_d$ is $\mathsf{P}$ with every $\mathcal{D}_w$ replaced by $\varepsilon\partial_{\mathbf{1}}$, as a linear map on pairs $v=(F,G)$ of
symmetric polynomials of degree $d$ in $(s,t)$.
\end{lemma}

\begin{proof}
The data determine $\tilde\varphi$ at every $(\operatorname{diag}(x),Y)$, by \eqref{eq:Qtorus}, hence $\varphi$ by density; so they are
not $0$, and for $n\ge a+6$ the $z$'s and the $P_k$ that occur are algebraically independent, so the expansion in the $P_\lambda$ is unique
and some $v_\lambda\ne0$; for the same reason $\mathsf{P}=0$ holds coefficientwise in the $P_\lambda$. In $\mathsf{P}$ the part $kz_w^{k-1}\partial/\partial P_k$
of $\mathcal{D}_w$ lowers the $P$-degree by $1$; the part $-\frac knP_{k-1}\partial/\partial P_k$ keeps it and lowers the weight by $1$ (and kills $P_2$,
as $P_1=0$); $\varepsilon\partial_{\mathbf{1}}$ keeps both; all other operations in $\mathsf{P}$ keep both. So the $P_\lambda$-component of $\mathsf{P}$
gets nothing from $P$-degree above $\ell_0$ (there is none) or from weight above $|\lambda|$ in $P$-degree $\ell_0$ (all $0$), also in the terms
where $\mathcal{D}_i$ acts on the term $\mathcal{D}_l\mathsf{F}$ of $\Lambda(p,q;l)$; what is left is $\mathsf{R}_dv_\lambda$.
\end{proof}

\begin{lemma}[tools]\label{lem:toptools}
Let $v=(F,G)$ be of degree $d$, $\partial_{\mathbf{1}}v=:(F_1,G_1)$, $L_0(s,s';t):=-\frac{G(s,t)-G(s',t)}{s-s'}+C(s,s';t)$ with $C$ built from
$F$, and $\chi_F$, $\chi_1$ as in (b) for $F$, $F_1$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\partial_{\mathbf{1}}(\mathsf{R}_dv)=\mathsf{R}_{d-1}(\partial_{\mathbf{1}}v)$, where on the left $\partial_{\mathbf{1}}$ is the sum of the
derivatives in $z_p,z_q,z_i,z_l$. So $\ker\mathsf{R}$ is $\partial_{\mathbf{1}}$-stable, and if $\partial_{\mathbf{1}}v\in\ker\mathsf{R}_{d-1}$, then
$\mathsf{R}_dv$ is invariant under a common shift of $z_p,z_q,z_i,z_l$.
\item $C(s,s';t)=(s-s')\chi_F(s,s',t)$ with $\chi_F$ symmetric in its three arguments. For $F=s^4+t^4$, $s^3t+st^3$, $s^2t^2$, $s^3+t^3$,
$s^2t+st^2$, $s^2+t^2$, $st$, $\chi_F$ is $-h_2$, $h_2-e_2$, $e_2$, $-e_1$, $e_1$, $-1$, $1$, where $h_j$, $e_j$ are the complete and the
elementary symmetric polynomials in three variables.
\item $\mathsf{R}_dv=Q_0[v]+\varepsilon Q_1[\partial_{\mathbf{1}}v]+\varepsilon^2z_{li}(\partial_{\mathbf{1}}^2F)(z_p,z_q)$, where
\begin{align*}
Q_0[v]&=\kappa\bigl(L_0(p,q;l)-L_0(p,q;i)\bigr)-L_0(p,q;l)+L_0(i,q;l)+L_0(p,q;i)-L_0(l,q;i)\\
&\qquad-z_{ip}L_0[p;q,i\,|\,l]+z_{lp}L_0[p;q,l\,|\,i],\\
Q_1[F_1,G_1]&=-z_{ip}\bigl[L_0^{(1)}(p,q;l)+F_1[p;q,i]-F_1[p,i;q]\bigr]+z_{lp}\bigl[L_0^{(1)}(p,q;i)+F_1[p;q,l]-F_1[p,l;q]\bigr]\\
&\qquad-G_1(z_q,z_l)+G_1(z_q,z_i),
\end{align*}
with $L_0[p;q,i\,|\,l]:=(L_0(p,q;l)-L_0(p,i;l))/(z_q-z_i)$, $F_1[p;q,i]:=(F_1(z_p,z_q)-F_1(z_p,z_i))/(z_q-z_i)$,
$F_1[p,i;q]:=(F_1(z_p,z_q)-F_1(z_i,z_q))/(z_p-z_i)$, and $L_0^{(1)}$ being $L_0$ for $(F_1,G_1)$. In particular $Q_1$ does not involve $\kappa$.
\item Write $p,q,i,l$ also for $z_p,z_q,z_i,z_l$, $\partial_s$ for the derivative in the first slot, and
$F_1[0;q,l]:=(F_1(0,q)-F_1(0,l))/(q-l)$. At $p=q=0$,
\begin{multline*}
\mathsf{R}_dv=\kappa\bigl(\partial_sG(0,i)-\partial_sG(0,l)\bigr)-2(l-i)\chi_F(0,i,l)\\
+\varepsilon\bigl[i\,\partial_sG_1(0,l)-l\,\partial_sG_1(0,i)+G_1(0,i)-G_1(0,l)\bigr]+\varepsilon^2(l-i)(\partial_{\mathbf{1}}^2F)(0,0),
\end{multline*}
and, if $d\ge2$, at $p=i=0$,
\begin{multline*}
\mathsf{R}_dv=-\kappa\,\frac{G(q,l)-G(0,l)-G(q,0)}{q}+\kappa q\bigl(\chi_F(0,q,0)-\chi_F(0,q,l)\bigr)-q\chi_F(0,q,0)\\
-(l-q)\chi_F(l,q,0)+\frac{l\bigl(l\chi_F(0,l,0)-q\chi_F(0,q,0)\bigr)}{q-l}+\varepsilon^2l\,(\partial_{\mathbf{1}}^2F)(0,q)\\
+\varepsilon\Bigl[-\frac{l\,G_1(q,0)}{q}-lq\,\chi_1(0,q,0)+l\,F_1[0;q,l]+F_1(0,q)-F_1(l,q)-G_1(q,l)+G_1(q,0)\Bigr].
\end{multline*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\mathsf{R}_dv$ is built from $v$ by evaluations at the $z$'s, divided differences in the $z$'s, multiplication by $\kappa$ and by differences
of the $z$'s, and $\varepsilon\partial_{\mathbf{1}}$. A common shift of the four $z$'s by $c$ turns $v(z_r,z_t)$ into $v_c(z_r,z_t)$,
$v_c(s,t):=v(s+c,t+c)$, and leaves the rest unchanged; so $\mathsf{R}_d[v](z+c\mathbf{1})=\mathsf{R}_d[v_c](z)$, and the part linear in $c$ is the
claim. (b) With $K(r,r'):=rF(r,r')$, $(r-r')F(r,r')=K(r,r')-K(r',r)$, so the numerator of $C$ is, for each monomial $r^\alpha r'^\beta$ of $K$, minus
the alternant with exponents $(\alpha,\beta,0)$ in $(s,s',t)$, and the denominator is $-(s-t)(s'-t)$. So $C$ is $(s-s')$ times a sum of
alternants divided by the Vandermonde product $(s-s')(s-t)(s'-t)$, and each such quotient is symmetric. The seven values follow by direct division. (c) Insert
$\mathcal{D}_w\mapsto\varepsilon\partial_{\mathbf{1}}$ into \eqref{eq:topP}: $\Lambda=\varepsilon\partial_{\mathbf{1}}F(s,s')+L_0$; the term
$-z_{ip}\cdot\bigl(-\frac{\Lambda(p,q;l)-\Lambda(i,q;l)}{z_p-z_i}\bigr)$ is $-\Lambda(p,q;l)+\Lambda(i,q;l)$, and likewise for $(l;i)$; the part
$\varepsilon\partial_{\mathbf{1}}F(s,s')$ of $\Lambda$ does not depend on the third slot, so it cancels in the $\kappa$-difference and gives the
divided differences of $F_1$; $\partial_{\mathbf{1}}L_0[v]=L_0[\partial_{\mathbf{1}}v]$; and the two $\varepsilon^2$ terms add up to $z_{li}$.
(d) At $p=q=0$ the terms of $Q_0$ combine to $\kappa(L_0(0,0;l)-L_0(0,0;i))+[L_0(i,0;l)-L_0(0,i;l)]-[L_0(l,0;i)-L_0(0,l;i)]$, and
$L_0(0,0;t)=-\partial_sG(0,t)$; the $G$-parts of the brackets cancel, as $(G(s,t)-G(s',t))/(s-s')$ is symmetric in $(s,s')$, leaving
$2i\chi_F(i,0,l)-2l\chi_F(l,0,i)$. In $Q_1$ the terms in $F_1$ cancel, as $F_1$ is symmetric. At $p=i=0$, $Q_0=\kappa(L_0(0,q;l)-L_0(0,q;0))+
L_0(0,q;0)-L_0(l,q;0)+l(L_0(0,q;0)-L_0(0,l;0))/(q-l)$; with $g(x):=G(x,0)$ (and $G(0,0)=0$ for $d\ge1$) its $G$-terms without $\kappa$ add up to
$-g(q)/q+(g(l)-g(q))/(l-q)+(g(l)-lg(q)/q)/(q-l)=0$. The rest is direct; $G_1(0,0)=0$ needs $d\ge2$.
\end{proof}

\begin{lemma}[the small degrees]\label{lem:topsmall}
Let $\varepsilon\ne0$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let $d\ge3$ and $\kappa\ne0$. If $v=(f\sigma_-^d,g\sigma_-^d)\in\ker\mathsf{R}_d$ (a pair invariant under a common shift; nonzero only for
even $d$), then $f=g=0$.
\item $d=2$: for $F=f_1\sigma_+^2+f_2\sigma_-^2$, $G=g_1\sigma_+^2+g_2\sigma_-^2$, $\mathsf{R}_2v=z_{li}c_2$ with
$c_2=2\kappa(g_2-g_1)-2f_1+6f_2-8\varepsilon g_1+8\varepsilon^2f_1$.
\item $d=3$: let $\mathbf{k}_3:=\bigl(\sigma_+^3+\sigma_+\sigma_-^2,\,(\varepsilon-\frac\kappa2)\sigma_+^3-3(\varepsilon+\frac\kappa2)\sigma_+\sigma_-^2\bigr)$
and $\mathbf{k}_3':=(2\varepsilon\sigma_+\sigma_-^2,\sigma_+\sigma_-^2)$. Then $\ker\mathsf{R}_3=\mathbb{C}\mathbf{k}_3$ if $\kappa\ne-6\varepsilon$, and
$\ker\mathsf{R}_3=\mathbb{C}\mathbf{k}_3+\mathbb{C}\mathbf{k}_3'$ if $\kappa=-6\varepsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Here $\partial_{\mathbf{1}}v=0$, so $\mathsf{R}_dv=Q_0[v]$, and with $X:=s-t$, $Y:=s'-t$, $L_0(s,s';t)=f\,C^\circ(X,Y)-g\,h_{d-1}(X,Y)$ with
$C^\circ(X,Y):=\bigl(X^{d+1}-Y^{d+1}-(X-Y)^{d+1}\bigr)/(-XY)$, which is antisymmetric. As in the proof of Lemma~\ref{lem:toptools}(d), at
$p=q=0$ the row is $\kappa(L_0(0,0;l)-L_0(0,0;i))$ plus the bracket below; here $L_0(0,0;t)=dg\,t^{d-1}$ and $[L_0(i,0;l)-L_0(0,i;l)]-[L_0(l,0;i)-L_0(0,l;i)]=2f\bigl(C^\circ(i-l,-l)-C^\circ(l-i,-i)\bigr)=2fN/(il)$ with
$N:=(i-l)^{d+1}+l^{d+1}-i^{d+1}=\sum_{j=1}^d\binom{d+1}j(-1)^ji^{d+1-j}l^j$. So
\[
\mathsf{R}_dv=\kappa dg\bigl(l^{d-1}-i^{d-1}\bigr)+2f\sum_{j=1}^d\binom{d+1}j(-1)^ji^{d-j}l^{j-1}.
\]
The monomial $il^{d-2}$ ($j=d-1$; it differs from $i^{d-1}$ and $l^{d-1}$ as $d\ge3$) has the coefficient $-d(d+1)f$ ($d$ even), so $f=0$, and
then $\kappa dg=0$. (b) Lemma~\ref{lem:toptools}(d) at $p=q=0$, with (b) of that lemma. (c) Write $F=f_1\sigma_+^3+f_2\sigma_+\sigma_-^2$,
$G=g_1\sigma_+^3+g_2\sigma_+\sigma_-^2$, $A:=f_1-f_2$, $B:=3g_1-g_2$. By Lemma~\ref{lem:toptools}, $\mathsf{R}_3v=z_{li}\bigl(c_pz_p+c_qz_q+c'(z_i+z_l)\bigr)$:
the point $p=q=0$ gives $c'=-\kappa B-4A-2\varepsilon(3g_1+g_2)$, the point $p=i=0$ gives
$c_q=-\kappa B-2\kappa A-2A-12\varepsilon A-2\varepsilon(9g_1-g_2)+24\varepsilon^2f_1$, and Lemma~\ref{lem:toptools}(a) with (b) above gives
$c_p+c_q+2c'=c_2(\partial_{\mathbf{1}}v)$, so
$c_p-c_q=4A(\kappa+6\varepsilon)$. So $\mathsf{R}_3v=0$ if and only if $A(\kappa+6\varepsilon)=0$, $(c_p+c_q)/2=-\kappa B-2A-2\varepsilon(9g_1-g_2)+
24\varepsilon^2f_1=0$ and $c'=0$. In the variables $(A,f_1,g_1,g_2)$ these rows are triangular: the first involves $A$ only; $c'=0$ reads
$-(3\kappa+6\varepsilon)g_1+(\kappa-2\varepsilon)g_2=4A$, whose $(g_1,g_2)$-part is not $0$ as $\varepsilon\ne0$; and only the second contains $f_1$, with
the coefficient $24\varepsilon^2\ne0$. So the rank is $3$ if $\kappa\ne-6\varepsilon$ and $2$ if $\kappa=-6\varepsilon$, and $\mathbf{k}_3$, $\mathbf{k}_3'$
satisfy the equations.
\end{proof}

\begin{lemma}[degree $4$]\label{lem:topfour}
Let $\varepsilon\ne0$ and $\kappa\ne0$, and $(n,\kappa)\notin\{(3,2),(-3,-2)\}$. Then $\ker\mathsf{R}_4=0$. At $\kappa=0$, $(0,\sigma_-^4)\in\ker\mathsf{R}_4$;
at $(n,\kappa)=(3,2)$ and $(-3,-2)$, $\ker\mathsf{R}_4\ne0$.
\end{lemma}

\begin{proof}
\emph{Reduction.} If $v\in\ker\mathsf{R}_4$, then $\partial_{\mathbf{1}}v\in\ker\mathsf{R}_3$ (Lemma~\ref{lem:toptools}(a)). The kernel of $\partial_{\mathbf{1}}$ in
degree $4$ consists of the pairs $(f\sigma_-^4,g\sigma_-^4)$, and $\partial_{\mathbf{1}}\mathbf{w}_1=8\mathbf{k}_3$, $\partial_{\mathbf{1}}\mathbf{w}_4=4\mathbf{k}_3'$
for
\begin{gather*}
\mathbf{w}_1:=\bigl(\sigma_+^4+2\sigma_+^2\sigma_-^2,\,(\varepsilon-\tfrac\kappa2)\sigma_+^4-6(\varepsilon+\tfrac\kappa2)\sigma_+^2\sigma_-^2\bigr),\\
\mathbf{w}_2:=(\sigma_-^4,0),\qquad\mathbf{w}_3:=(0,\sigma_-^4),\qquad\mathbf{w}_4:=(2\varepsilon\sigma_+^2\sigma_-^2,\sigma_+^2\sigma_-^2).
\end{gather*}
So by Lemma~\ref{lem:topsmall}(c), $v=\xi_1\mathbf{w}_1+\xi_2\mathbf{w}_2+\xi_3\mathbf{w}_3+\xi_4\mathbf{w}_4$, with $\xi_4=0$ unless $\kappa=-6\varepsilon$; then
$\partial_{\mathbf{1}}v\in\ker\mathsf{R}_3$, so $\mathsf{R}_4v$ is shift invariant, and at $z_p=0$ it is
$z_{li}\bigl(\mathsf{v}_1z_q^2+\mathsf{v}_2z_q(z_i+z_l)+\mathsf{v}_3(z_i^2+z_l^2)+\mathsf{v}_4z_iz_l\bigr)$; so $\mathsf{R}_4v=0$ if and only if
$\mathsf{v}_1=\dots=\mathsf{v}_4=0$.

\emph{The functionals.} For degree-$4$ data write $\chi_F=c_hh_2+c_ee_2$, and let $g_{jk}$, $f'_{jk}$, $g'_{jk}$, $f''_{jk}$ be the coefficients
of $s^jt^k$ in $G$, $F_1$, $G_1$ and $\partial_{\mathbf{1}}^2F$. Lemma~\ref{lem:toptools}(d) gives (the point $p=i=0$ the coefficients of $q^2l$,
$ql^2$, $l^3$; the point $p=q=0$ those of $i^2+l^2$ and $il$; both give the same $\mathsf{v}_3$)
\begin{gather*}
\mathsf{v}_1=-\kappa g_{13}-c_h+c_e-\kappa(c_h+c_e)+\varepsilon(2f'_{03}-2f'_{12}-g'_{03}-g'_{12})+\varepsilon^2f''_{02},\\
\mathsf{v}_2=-\kappa g_{22}-c_h-c_e-\kappa c_h+\varepsilon(f'_{03}-f'_{12}-g'_{12}),\\
\mathsf{v}_3=-\kappa g_{13}-2c_h-\varepsilon g'_{03},\qquad\mathsf{v}_4=-\kappa g_{13}-2c_h-2c_e+\varepsilon(g'_{12}-g'_{03}).
\end{gather*}
For the four vectors this gives $(\mathsf{v}_1,\mathsf{v}_2,\mathsf{v}_3,\mathsf{v}_4)$ below, from the data (by Lemma~\ref{lem:toptools}(b))
$\mathbf{w}_1$: $c_h=1$, $c_e=-2$, $g_{13}=4\varepsilon-2\kappa$, $g_{22}=18\varepsilon+3\kappa$, $(f'_{03},f'_{12},g'_{03},g'_{12})=(16,16,-16(\varepsilon+\kappa),48\varepsilon)$,
$f''_{02}=64$; $\mathbf{w}_2$: $c_h=-5$, $c_e=10$; $\mathbf{w}_3$: $g_{13}=-4$, $g_{22}=6$; $\mathbf{w}_4$: $c_h=-2\varepsilon$, $c_e=-4\varepsilon$, $g_{13}=0$,
$g_{22}=-2$, $(f'_{03},f'_{12},g'_{03},g'_{12})=(8\varepsilon,-8\varepsilon,4,-4)$, $f''_{02}=16\varepsilon$ (all other entries $0$):
\begin{gather*}
\mathbf{w}_1:\ \bigl(2\kappa^2+12\varepsilon\kappa+\kappa+32\varepsilon^2-3,\ -3\kappa^2-18\varepsilon\kappa-\kappa-48\varepsilon^2+1,\\
2\kappa^2+12\varepsilon\kappa+16\varepsilon^2-2,\ 2\kappa^2+12\varepsilon\kappa+64\varepsilon^2+2\bigr),\\
\mathbf{w}_2:\ (15-5\kappa,\,-5+5\kappa,\,10,\,-10),\qquad\mathbf{w}_3:\ (4\kappa,\,-6\kappa,\,4\kappa,\,4\kappa),\\
\mathbf{w}_4:\ \bigl(-2\varepsilon+6\varepsilon\kappa+32\varepsilon^2+16\varepsilon^3,\ 2\kappa+10\varepsilon+2\varepsilon\kappa+16\varepsilon^2,\ 0,\ 4\varepsilon\bigr).
\end{gather*}
Put $\mathbf{r}_1:=3\mathsf{v}_1+2\mathsf{v}_2$, $\mathbf{r}_2:=(\mathsf{v}_4-\mathsf{v}_3)/4$, $\mathbf{r}_3:=(\mathsf{v}_3+\mathsf{v}_4)/4$. Then
\begin{gather*}
\mathbf{r}_1=(\kappa-7)(\xi_1-5\xi_2)+(-10\varepsilon-4\varepsilon^2+48\varepsilon^3)\xi_4,\qquad\mathbf{r}_2=(12\varepsilon^2+1)\xi_1-5\xi_2+\varepsilon\xi_4,\\
\mathbf{r}_3=(\kappa^2+6\varepsilon\kappa+20\varepsilon^2)\xi_1+2\kappa\xi_3+\varepsilon\xi_4,
\end{gather*}
where the $\xi_4$-coefficient of $\mathbf{r}_1$ is its value at $\kappa=-6\varepsilon$, the only case with $\xi_4\ne0$.

\emph{The cases.} Let $\kappa\ne-6\varepsilon$, so $\xi_4=0$; this case uses only $\varepsilon\ne0$ and $\kappa\ne0$. If $\kappa\ne7$, $\mathbf{r}_1=0$ gives
$\xi_1=5\xi_2$, then $\mathbf{r}_2=0$ gives $12\varepsilon^2\xi_1=0$, so $\xi_1=\xi_2=0$, and $\mathbf{r}_3=2\kappa\xi_3=0$. If $\kappa=7$, $\mathbf{r}_2$ and
$\mathbf{r}_3$ give $\xi_2=(12\varepsilon^2+1)\xi_1/5$ and $\xi_3=-(49+42\varepsilon+20\varepsilon^2)\xi_1/14$, and then
$\mathsf{v}_1=(102+84\varepsilon+32\varepsilon^2)\xi_1-20\xi_2+28\xi_3=-56\varepsilon^2\xi_1$, so $\xi_1=0$. Let $\kappa=-6\varepsilon$. Then $\mathbf{r}_2$, $\mathbf{r}_3$
give $\xi_2=((12\varepsilon^2+1)\xi_1+\varepsilon\xi_4)/5$ and $\xi_3=(20\varepsilon\xi_1+\xi_4)/12$; so $\mathsf{v}_2=-72\varepsilon^3\xi_1-2\varepsilon^2\xi_4$, which gives
$\xi_4=-36\varepsilon\xi_1$, and then $\mathbf{r}_1=12\varepsilon^2(7+6\varepsilon)\xi_1+\varepsilon(48\varepsilon^2+2\varepsilon-3)\xi_4=192\varepsilon^2(1-9\varepsilon^2)\xi_1$. On the line
$\kappa=-6\varepsilon$, $9\varepsilon^2=1$ means $(n,\kappa)=(3,2)$ or $(-3,-2)$; outside these, $\xi_1=0$ and so $\xi_2=\xi_3=\xi_4=0$. At $\kappa=0$ the column of
$\mathbf{w}_3$ is $0$. At $(n,\kappa)=(3,2)$ ($\varepsilon=-\frac13$) the same equations give the kernel vector
$\mathbf{w}_1+12\mathbf{w}_4-\frac13\mathbf{w}_2+\frac49\mathbf{w}_3$; at $(-3,-2)$ ($\varepsilon=\frac13$) also $9\varepsilon^2=1$, and the same
equations give a nonzero kernel vector.
\end{proof}

\begin{theorem}[the top block]\label{thm:topblock}
Let $\kappa\ne0$, $n\ne0$ and $(n,\kappa)\notin\{(3,2),(-3,-2)\}$. Then $\mathsf{R}_d$ is injective for every $d\ge4$.
\end{theorem}

\begin{proof}
$d=4$ is Lemma~\ref{lem:topfour}. If $\ker\mathsf{R}_{d-1}=0$ and $v\in\ker\mathsf{R}_d$ with $d\ge5$, then $\partial_{\mathbf{1}}v\in\ker\mathsf{R}_{d-1}=0$
(Lemma~\ref{lem:toptools}(a)), so $v$ is invariant under a common shift, and $v=0$ by Lemma~\ref{lem:topsmall}(a).
\end{proof}

\begin{corollary}[the leading coefficient]\label{cor:topblock}
Let $n\ge a+6$, $\kappa\ne0$, and let $0\ne\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ satisfy $\kappa\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$. Then, in
Lemma~\ref{lem:topblock}, $\deg v_\lambda\le3$, that is, $|\lambda|\ge a-3$.
\end{corollary}

\begin{proof}
$\mathsf{P}=0$ as a polynomial (see above), so Lemma~\ref{lem:topblock} applies; $n\ge a+6\ge6$, so $n\ne0,\pm3$, and Theorem~\ref{thm:topblock}
gives $\deg v_\lambda\le3$.
\end{proof}

\begin{remark}\label{rem:topblock}
(1) Only the rows \eqref{eq:topP} are used: not the coincident order-one rows, the order-zero rows, or $\mathsf{G}x=0$. So the conclusion of
Corollary~\ref{cor:topblock} holds for every $\varphi\in\mathcal{F}_{(a,2)}(n)$ whose rows \eqref{eq:topP} vanish at $\kappa$ as polynomials, for
$n\ge a+6$ (Proposition~\ref{prop:orderone} does not use $\mathcal{E}\varphi=0$). The corollary has content only for $a\ge4$.

(2) $\kappa\ne0$ is needed: at $\kappa=0$, $(0,\sigma_-^4)\in\ker\mathsf{R}_4$. The value $\kappa=0$ is $\mu=-a$, which
Conjecture~\ref{conj:L2} does not allow, so it must be excluded separately. For $n\ge a+6$ it is excluded by Theorem~\ref{thm:Ltwostable}
(Corollary~\ref{cor:oddrows}(i) for odd $a$, Theorem~\ref{thm:Htwo}(a) for even $a$).

(3) The point $(n,\kappa)=(3,2)$ lies outside the range $n\ge a+6$ in which Corollary~\ref{cor:topblock} applies. It lies on $\kappa=6/n$, where
$\ker\mathsf{R}_3$ jumps (Lemma~\ref{lem:topsmall}(c)); $\kappa=6/n$ is $\mu=6-a$, which at $a=3$ is the value $\mu=3$ of Theorem~\ref{thm:secondlayer}.
We do not decide whether the jump of $\ker\mathsf{R}_3$ comes from this family, nor whether the point is related to the eigenvalue
$\kappa=2$ of Corollary~\ref{cor:Lvalues}(c) and its mirror. The exceptional set
$\{\kappa=0\}\cup\{(3,2),(-3,-2)\}$ is invariant under $(n,\kappa)\mapsto(-n,-\kappa)$, as Theorem~\ref{thm:mirror} suggests; we have not checked
that $\mathsf{R}_d$ itself has this symmetry, and it is not used.

(4) What remains for Conjecture~\ref{conj:L2}. Corollary~\ref{cor:topblock} locates the leading coefficient of an eigenvector (top
$P$-degree, top weight, degree at most $3$, in $\ker\mathsf{R}_d$; $\mathsf{R}_0=\mathsf{R}_1=0$, $\mathsf{R}_2$ is one equation, $\ker\mathsf{R}_3$ is
Lemma~\ref{lem:topsmall}(c)), but it does not pin $\kappa$: $\ker\mathsf{R}_3\ne0$ for every $\kappa$, and at $\kappa=6/n$ the kernel is larger,
which is a jump, not a condition that pins $\kappa$. Below the top coefficient, the top $P$-degree gives inhomogeneous equations
$\mathsf{R}_{d_0+j}u_j=(\text{the weight-lowering image of }u_{j-1})$, where $d_0:=\deg v_\lambda$ and $u_j$ stands for the coefficients of
$P$-degree $\ell_0$ and weight $|\lambda|-j$; $\mathsf{R}_d$ is injective for $d\ge4$ but far from onto, so these longer chains can impose
conditions on $\kappa$. So $\kappa$ can be pinned only by these chains or by the blocks of lower $P$-degree (first $\ell_0-1$, which
the part $kz_w^{k-1}\partial/\partial P_k$ of $\mathcal{D}_w$, depending on the point $w$, feeds from the top block).
A computation (exact, $\kappa$ symbolic, $n=11$ and $13$, $d_0\le3$, chains of length at most $6$; not a proof) shows that the longer
chains of the top $P$-degree do not pin $\kappa$ off $\{0,\pm2,6/n\}$; so, in this range, the chains give no condition, and we expect $\kappa$
to be pinned only through the blocks of lower $P$-degree. A dimension count (by hand) shows that, at $a=4$, the rows
\eqref{eq:topP} alone never pin $\kappa$ on formal data: the data $\sum_\lambda P_\lambda v_\lambda$ have $16$ coefficients
($\lambda=\emptyset,(2),(3),(4),(2,2)$), while $\mathsf{P}$, antisymmetric in $(i,l)$ and homogeneous of degree $a-1=3$ ($z_l$ of degree $1$,
$P_k$ of degree $k$), gives at most $7$ linear conditions at $P$-degree $0$ and one at $P_2$; so its solutions form a space of dimension at
least $8$ for every $\kappa$. So at $a=4$ a condition on $\kappa$ must come from the other rows of item (1) or from relations that the data of
every $\varphi$ satisfy but formal data need not. Two such relations are $\mathsf{G}\mathbf{1}=0$ and, on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$,
$\mathsf{G}x=0$ (after \eqref{eq:Qtorus}). With $\langle u^j\rangle_u:=P_j$ ($P_0=n$, $P_1=0$) they read
$\langle\mathsf{G}(u,v)\rangle_u+\mathsf{F}(v,v)=0$ and $\langle u\,\mathsf{G}(u,v)\rangle_u+v\,\mathsf{F}(v,v)=0$, and they tie the coefficients of
$P$-degree $K$ to those of $P$-degree $K+1$. Neither route is decided here, nor the case $\kappa=0$. For $n\ge a+6$,
Subsections~\ref{subsec:oddrows} and~\ref{subsec:Ltwostable} prove the conclusion of Conjecture~\ref{conj:L2}, $\kappa=0$ included, by another
route: the odd rows, the order-zero rows (Lemma~\ref{lem:elim}), the relations $\mathsf{G}\mathbf{1}=0$, $\mathsf{G}x=0$, and one
coefficient of the rows \eqref{eq:topP} (Theorem~\ref{thm:Htwo}; Remark~\ref{rem:Ltwostable}(2)).
\end{remark}

\subsection{Theorem Z-INJ at $b=4$ for every $n\ge5$}\label{subsec:Bfour}
In this subsection $F=\mathbb{C}$ and $b=4$, and we keep the notation of Subsection~\ref{subsec:Bthree}: $D=\operatorname{diag}(x)$, $x_{pq}$,
$\theta_{pq}=1/x_{qp}$, $\Delta_{pq}=e_p-e_q$, the slice points $(D,Z)$, $\beta$, $\omega$, the rows $\mathsf{c}$ of Lemma~\ref{lem:Bthreecoef}, and
$\Phi$ with its parts $\Phi_j$ of degree $j$ in $y$ (Lemma~\ref{lem:order}). We take $a\ge4$, as a highest weight vector needs $a\ge b$
(Remark~\ref{rem:Bthree}(3)). By Corollary~\ref{cor:orderred}(b), Theorem~\ref{thm:zinj} at $(a,4,n)$ says that $\mathcal{Z}(\varphi)=0$ and
$\mathcal{E}\varphi=0$ force $\Phi_0=\Phi_1=0$. We prove this for every $n\ge5$ (Theorem~\ref{thm:Bfour}, Corollary~\ref{cor:Bfourzinj}); this answers the
question left open in Remark~\ref{rem:LemmaY}(4) and Remark~\ref{rem:order}(5) for $b=4$ and $n\ge5$. Exactly one step, the rank of one linear
system on five points, is computer-assisted (Theorem~\ref{thm:Bfourcert}); everything else is by hand. For an edge $e=\{p,q\}$ put $z_e:=Z_{pq}Z_{qp}$.

\begin{lemma}[the shape at $b=4$]\label{lem:Bfourshape}
Let $\varphi\in\mathcal{F}_{(a,4)}(n)$. Then
\[
\Phi_0=\sum_\gamma\mathsf{F}(\gamma)Z^\gamma+\sum_{e<e'}\mathsf{U}(e,e')z_ez_{e'}+\tfrac12\sum_e\mathsf{U}(e,e)z_e^2,\qquad
\Phi_1=\sum_sy_s\mathsf{N}_s,\quad\mathsf{N}_s=\sum_\gamma\mathsf{n}^s_\gamma Z^\gamma,
\]
where the first sum runs over the directed $4$-cycles $\gamma$ on four distinct vertices ($\mathsf{F}(abcd)$ is the coefficient of
$a\to b\to c\to d\to a$; a rotation is the same cycle), $\mathsf{U}$ is symmetric in its two edges, the sum in $\mathsf{N}_s$ runs over the directed
$3$-cycles ($(lsm)$ is the cycle $l\to s\to m\to l$), and the $y$-Hessian of $\Phi_2$ is $\mathsf{G}=\sum_ez_e\mathsf{G}_e$ with $\mathsf{G}_e$
symmetric. All coefficients are polynomials in $x$, homogeneous of degree $a$ and invariant under $x\mapsto x+c\mathbf{1}$
(as in Lemma~\ref{lem:Bthreeshape}), $\sum_s\mathsf{n}^s_\gamma=0$ and $\mathsf{G}_e\mathbf{1}=0$. If
$\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)$, then $\mathsf{G}_ex=0$.
\end{lemma}

\begin{proof}
Conjugation by invertible diagonal matrices fixes $D$; $Z_{pq}$ has weight $e_p-e_q$ and $y_s$ weight $0$, so every $\Phi_j$ is a polynomial of
weight $0$ in $Z$. A monomial of weight $0$ in the off-diagonal $Z$ is a directed multigraph without loops with in-degree equal to out-degree at
every vertex, that is a union of directed cycles of length at least $2$. $\Phi$ has degree $4$ in $(y,Z)$, so $\Phi_0$ consists of directed
$4$-cycles on four distinct vertices and products $z_ez_{e'}$ of two $2$-cycles (any overlap, $e=e'$ allowed), $\Phi_1$ of directed $3$-cycles,
and $\Phi_2$ of $2$-cycles $z_e$. As in the proof of Lemma~\ref{lem:Bthreeshape}, $\sum_s\partial\Phi/\partial y_s=0$; its parts of degree $0$
and $1$ in $y$ give $\sum_s\mathsf{N}_s=0$ and $\mathsf{G}\mathbf{1}=0$, and, if $\mathcal{E}\varphi=0$, the part of degree $1$ in $y$ of
$\sum_sx_s\partial\Phi/\partial y_s=0$ gives $\mathsf{G}x=0$. The monomials $z_e$ are distinct, so these hold for each $\mathsf{G}_e$.
\end{proof}

For a directed $4$-cycle $\gamma$, $\tau(\gamma)$ and $\sigma(\gamma)$ are the orientation-odd and orientation-even halves of $\mathsf{F}$:
$\mathsf{F}(\gamma)=\sigma(\gamma)+\tau(\gamma)$ and $\mathsf{F}(\gamma\text{ reversed})=\sigma(\gamma)-\tau(\gamma)$. For an edge $e$ put
$\mathsf{f}^e_{ab}:=\mathsf{U}(\{a,b\},e)$; for $v\in\mathbb{C}^n$ put $\nu(v)_\gamma:=\sum_sv_s\mathsf{n}^s_\gamma$ and $\mathsf{N}(v):=\sum_sv_s\mathsf{N}_s$.
For a symmetric pair function $f$ and a bilinear form $B$ let $\mathsf{r}_{lcm}[f,B]$ be the right side of Lemma~\ref{lem:Brows}(c) with
$(\mathsf{F},\mathsf{G})$ replaced by $(f,B)$:
\[
\mathsf{r}_{lcm}[f,B]=\theta_{lc}(f_{cm}-f_{lm})+\theta_{cm}(f_{lc}-f_{lm})+(\partial_c-\partial_l)f_{lm}+\theta_{lm}f_{lm}-\theta_{lm}B(\Delta_{lm},\Delta_{lc}).
\]
At $y=0$ the row $\mathsf{c}(l,c,m)$ of Lemma~\ref{lem:Bthreecoef} (with $k=c$) is a polynomial in $Z$; $[T]\,\mathsf{c}(l,c,m)$ is its coefficient
of the monomial $T$. For a matrix $A$ write $A_d:=(A_{ss})_s$ and $\partial_Z[A]:=\sum_{r\ne s}A_{rs}\,\partial/\partial Z_{rs}$ (the off-diagonal part
only), and put $W^{pq}:=[E_{pq},Z]$. Expanding $\Phi=\Phi_0+\sum_sy_s\mathsf{N}_s+\frac12y^T\mathsf{G}y+O(y^3)$ at $y=0$ gives
\begin{equation}\label{eq:BfourJ}
\partial_Y[A]\tilde\varphi=\mathsf{N}(A_d)+\partial_Z[A]\Phi_0,\qquad
\partial_Y^2\tilde\varphi(A,B)=A_d^T\mathsf{G}B_d+\partial_Z[B]\mathsf{N}(A_d)+\partial_Z[A]\mathsf{N}(B_d)+\partial_Z[A]\partial_Z[B]\Phi_0,
\end{equation}
where the entries of $A$ and $A_d$ are evaluated at the base point and are not differentiated; and, by the formula after \eqref{eq:Bthreebeta},
$(W^{pq})_d=Z_{qp}\Delta_{pq}$ and $\partial_Z[W^{pq}]=\sum_{r\notin\{p,q\}}(Z_{qr}\partial/\partial Z_{pr}-Z_{rp}\partial/\partial Z_{rq})$, the sum
running over \emph{all} $r\notin\{p,q\}$.

\begin{lemma}[the spectator rows]\label{lem:Bfourrows}
Let $\varphi\in\mathcal{F}_{(a,4)}(n)$ ($\mathcal{E}\varphi=0$ and the invariance under $Y\mapsto Y+cI$ are not used) and let $l,c,m$ be distinct.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item At every slice point (this part holds for every $b$, with $\Phi_0$, $\mathsf{N}$, $\mathsf{G}$ the parts of degree $0$ and $1$ in $y$ and the
$y$-Hessian at $y=0$):
\begin{align*}
\mathsf{c}(l,c,m)={}&(\partial_c-\partial_l)\partial_{Z_{lm}}\Phi_0+(\theta_{lm}-\theta_{lc}-\theta_{cm})\partial_{Z_{lm}}\Phi_0
+\theta_{cm}\partial_Z[W^{cm}]\partial_{Z_{lc}}\Phi_0-\theta_{lc}\partial_Z[W^{lc}]\partial_{Z_{cm}}\Phi_0\\
&-\theta_{lm}\partial_Z[W^{lm}]\mathsf{N}(\Delta_{lc})+\theta_{cm}Z_{mc}\partial_{Z_{lc}}\mathsf{N}(\Delta_{cm})-\theta_{lc}Z_{cl}\partial_{Z_{cm}}\mathsf{N}(\Delta_{lc})
-\theta_{lm}Z_{ml}\,\Delta_{lm}^T\mathsf{G}\Delta_{lc}
\end{align*}
(terms $\mathrm{R}_1,\dots,\mathrm{R}_8$ in this order).
\item For an edge $e$ and $T:=Z_{ml}z_e$:
\begin{enumerate}[label=(S\arabic*),leftmargin=*]
\item if $e\cap\{l,c,m\}=\emptyset$ ($n\ge5$) or $e=\{l,m\}$: $[T]\,\mathsf{c}(l,c,m)=\mathsf{r}_{lcm}[\mathsf{f}^e,\mathsf{G}_e]$;
\item if $e=\{c,p\}$ with $p\notin\{l,c,m\}$ ($n\ge4$): $[T]\,\mathsf{c}(l,c,m)=\mathsf{r}_{lcm}[\mathsf{f}^e,\mathsf{G}_e]-\theta_{cm}\mathsf{F}(lcpm)-\theta_{lc}\mathsf{F}(lpcm)$;
\item if $e=\{m,s\}$ with $s\notin\{l,c,m\}$ ($n\ge4$): $[T]\,\mathsf{c}(l,c,m)=\mathsf{r}_{lcm}[\mathsf{f}^e,\mathsf{G}_e]+\theta_{cm}\mathsf{F}(lcsm)-\theta_{lm}\nu(\Delta_{lc})_{(lsm)}$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Three $\omega$-terms, each from \eqref{eq:Bthreebeta} and \eqref{eq:BfourJ}. (A) $\beta(E_{ll},E_{lm})=\partial_l\partial_{Z_{lm}}\Phi_0$; with
$[E_{lm},E_{ll}]=-E_{lm}$ and \eqref{eq:BfourJ} for $A=W^{lm}$ ($A_d=Z_{ml}\Delta_{lm}$) and $B=E_{ll}$ ($B_d=e_l$, $\partial_Z[B]=0$),
$\beta(E_{lm},E_{ll})=-\theta_{lm}[Z_{ml}(\mathsf{G}_{ll}-\mathsf{G}_{ml})+\partial_Z[W^{lm}]\mathsf{N}_l-\partial_{Z_{lm}}\Phi_0]$. So
$\omega(E_{ll},E_{lm})=\partial_l\partial_{Z_{lm}}\Phi_0+\theta_{lm}[Z_{ml}(\mathsf{G}_{ll}-\mathsf{G}_{ml})+\partial_Z[W^{lm}]\mathsf{N}_l-\partial_{Z_{lm}}\Phi_0]$.
(C) The same with $E_{cc}$ in place of $E_{ll}$, and $[E_{lm},E_{cc}]=0$:
$\omega(E_{cc},E_{lm})=\partial_c\partial_{Z_{lm}}\Phi_0+\theta_{lm}[Z_{ml}(\mathsf{G}_{lc}-\mathsf{G}_{mc})+\partial_Z[W^{lm}]\mathsf{N}_c]$.
(B) $[E_{lc},E_{cm}]=E_{lm}$ and $[E_{cm},E_{lc}]=-E_{lm}$; \eqref{eq:BfourJ} with $B=E_{cm}$ ($B_d=0$, $\partial_Z[B]=\partial_{Z_{cm}}$),
$A=W^{lc}$ ($A_d=Z_{cl}\Delta_{lc}$), and with $B=E_{lc}$, $A=W^{cm}$ ($A_d=Z_{mc}\Delta_{cm}$), gives
$\beta(E_{lc},E_{cm})=-\theta_{lc}[Z_{cl}\partial_{Z_{cm}}\mathsf{N}(\Delta_{lc})+\partial_Z[W^{lc}]\partial_{Z_{cm}}\Phi_0+\partial_{Z_{lm}}\Phi_0]$ and
$\beta(E_{cm},E_{lc})=-\theta_{cm}[Z_{mc}\partial_{Z_{lc}}\mathsf{N}(\Delta_{cm})+\partial_Z[W^{cm}]\partial_{Z_{lc}}\Phi_0-\partial_{Z_{lm}}\Phi_0]$.
Now $\mathsf{c}=(B)+(C)-(A)$: the terms $\partial_{Z_{lm}}\Phi_0$ collect to $(\theta_{lm}-\theta_{lc}-\theta_{cm})\partial_{Z_{lm}}\Phi_0$,
$\mathsf{N}_c-\mathsf{N}_l=-\mathsf{N}(\Delta_{lc})$ and $\mathsf{G}_{lc}-\mathsf{G}_{mc}-\mathsf{G}_{ll}+\mathsf{G}_{ml}=-\Delta_{lm}^T\mathsf{G}\Delta_{lc}$.

(ii) Three facts. (a) At $b=4$, $\partial_{Z_{ab}}\Phi_0=Z_{ba}\sum_{e'}\mathsf{U}(\{a,b\},e')z_{e'}+\sum_{r,t}\mathsf{F}(abrt)Z_{br}Z_{rt}Z_{ta}$
($r\ne t$, both $\notin\{a,b\}$; the factor $\frac12$ of $\mathsf{U}(e,e)z_e^2$ cancels). So $[Z_{ba}z_{e'}]\partial_{Z_{ab}}\Phi_0=\mathsf{f}^{e'}_{ab}$, the
coefficient of the path $Z_{br}Z_{rt}Z_{ta}$ is $\mathsf{F}(abrt)$, $[Z^\gamma]\mathsf{N}(v)=\nu(v)_\gamma$, and $[Z_{ml}z_{e'}](Z_{ml}\Delta^T\mathsf{G}\Delta')=
\mathsf{G}_{e'}(\Delta,\Delta')$. (b) For a monomial $T$, an operator $Z_{ij}\partial/\partial Z_{hk}$ ($(i,j)\ne(h,k)$) and a polynomial $S$:
$[T](Z_{ij}\partial_{Z_{hk}}S)=(\deg_{Z_{hk}}T+1)\,[TZ_{hk}/Z_{ij}]\,S$ if $Z_{ij}$ divides $T$, and $0$ otherwise; below the variable put back
($Z_{cl}$, $Z_{cs}$, $Z_{pm}$, $Z_{lp}$, $Z_{mc}$, $Z_{ls}$) never divides $T$, so the factor is $1$. (c) The factors of $T=Z_{ml}z_e$ are $Z_{ml}$
(twice if $e=\{l,m\}$) and the two factors of $z_e$. Term by term, with $f:=\mathsf{f}^e$: $\mathrm{R}_1+\mathrm{R}_2$ give
$(\partial_c-\partial_l)f_{lm}+(\theta_{lm}-\theta_{lc}-\theta_{cm})f_{lm}$ (every kind). In $\mathrm{R}_3$, the factors $Z_{mr}$ of $T$ with $r\notin\{c,m\}$
are $Z_{ml}$ ($r=l$, every kind) and $Z_{ms}$ (kind (S3)), and the factors $Z_{rc}$ are $Z_{pc}$ (kind (S2)): they give $\theta_{cm}f_{lc}$,
$\theta_{cm}\mathsf{F}(lcsm)$ and $-\theta_{cm}\mathsf{F}(lcpm)$. In $\mathrm{R}_4$, the factors $Z_{cr}$, $r\notin\{l,c\}$, are $Z_{cp}$ (kind (S2)), and the
factors $Z_{rl}$ are $Z_{ml}$ only: they give $-\theta_{lc}\mathsf{F}(cmlp)=-\theta_{lc}\mathsf{F}(lpcm)$ and $\theta_{lc}f_{cm}$. In $\mathrm{R}_5$ only
$Z_{ms}$ (kind (S3)) contributes: $-\theta_{lm}\nu(\Delta_{lc})_{(lsm)}$. $\mathrm{R}_6=\mathrm{R}_7=0$, as $Z_{mc}$ and $Z_{cl}$ do not divide $T$
($e\ne\{m,c\},\{l,c\}$). $\mathrm{R}_8$ gives $-\theta_{lm}\mathsf{G}_e(\Delta_{lm},\Delta_{lc})$. The sum of $\mathrm{R}_1+\mathrm{R}_2$, $\theta_{cm}f_{lc}$,
$\theta_{lc}f_{cm}$ and $\mathrm{R}_8$ is $\mathsf{r}_{lcm}[\mathsf{f}^e,\mathsf{G}_e]$ for every kind; the rest is as stated.
\end{proof}

\begin{lemma}[contraction]\label{lem:Bfourcontr}
Fix a traceless $x$ with distinct entries and $l\ne m$. Let $f$ be a symmetric pair function, homogeneous of degree $a$
($\sum_kx_k\partial_kf_{lm}=af_{lm}$), $B$ a bilinear form with $B(\cdot,x)=0$, and $K(l,c,m)$, $K(m,c,l)$ numbers. If
$\mathsf{r}_{lcm}[f,B]+K(l,c,m)=0$ and $\mathsf{r}_{mcl}[f,B]+K(m,c,l)=0$ for every $c\notin\{l,m\}$, then for every $k\notin\{l,m\}$, with
$K^\pm(c):=K(l,c,m)\pm K(m,c,l)$,
\[
2\theta_{lk}(f_{km}-f_{lm})+2\theta_{km}(f_{lk}-f_{lm})+2(a+1)\theta_{lm}f_{lm}+\theta_{lm}\sum_{c\notin\{l,m\}}x_cK^+(c)+K^-(k)=0.\tag{$\star_K$}
\]
\end{lemma}

\begin{proof}
As $f$ is symmetric and $\theta$ antisymmetric, the value part of $\mathsf{r}_{mcl}$ is minus that of $\mathsf{r}_{lcm}$, and its $B$-part is
$-\theta_{lm}B(\Delta_{lm},\Delta_{mc})$. With $V(c):=\theta_{lc}(f_{cm}-f_{lm})+\theta_{cm}(f_{lc}-f_{lm})+\theta_{lm}f_{lm}$, $J:=(\partial_l-\partial_m)f_{lm}$
and $q:=B(\Delta_{lm},\Delta_{lm})/2$, the difference and the sum of the two rows are ($\Delta_{lc}-\Delta_{mc}=\Delta_{lm}$)
\[
D(c)=2V(c)-J-2\theta_{lm}q+K^-(c),\qquad S(c)=(2\partial_c-\partial_l-\partial_m)f_{lm}-\theta_{lm}B(\Delta_{lm},e_l+e_m-2e_c)+K^+(c).
\]
$\sum_{c\notin\{l,m\}}x_cS(c)=0$: Euler and $\sum_{c\notin\{l,m\}}x_c=-(x_l+x_m)$ give $2af_{lm}+(x_m-x_l)J$ for the derivatives;
$\sum_cx_c(e_l+e_m-2e_c)=(x_l-x_m)\Delta_{lm}-2x$ and $B(\Delta_{lm},x)=0$ give $2q$ for the $B$-part ($\theta_{lm}(x_l-x_m)=-1$). So
$J=-\theta_{lm}(2af_{lm}+2q+X^+)$, $X^+:=\sum_cx_cK^+(c)$. Putting this into $D(k)=0$, $q$ cancels and $2V(k)+2a\theta_{lm}f_{lm}+\theta_{lm}X^++K^-(k)=0$,
which is $(\star_K)$.
\end{proof}

Two uses at a traceless generic slice point, with $f=\mathsf{f}^e$ and $B=\mathsf{G}_e$ (so $B(\cdot,x)=0$ by Lemma~\ref{lem:Bfourshape} when
$\mathcal{E}\varphi=0$), and $K$ the kind-dependent part of Lemma~\ref{lem:Bfourrows}(S1), (S2). \emph{Use 1} ($l,m\notin e=\{p,q\}$): $K=0$ at
$c\notin e$, and at $c=p$, $K(l,p,m)=-\theta_{pm}\mathsf{F}(lpqm)-\theta_{lp}\mathsf{F}(lqpm)$, $K(m,p,l)=\theta_{pm}\mathsf{F}(mqpl)+\theta_{lp}\mathsf{F}(mpql)$, the
reversed cycles; so $K^+(p)=-2\theta_{pm}\tau(lpqm)-2\theta_{lp}\tau(lqpm)$ and $K^-(p)$ is the same with $\sigma$; $c=q$ likewise. This gives the equations
$(\star_e)(l,m;k)$. \emph{Use 2} ($\{l,m\}=e$): $K=0$ for every $c$, and $(\star_K)$ is the equation $(\star)$ of Step~2 of the proof of
Theorem~\ref{thm:Btwo} for $\mathsf{U}(\cdot,e)$ on the pair $e$, at every $k\notin e$; call it $(\star_{ee})(k)$. $\mathcal{E}\varphi=0$ enters only
through $\mathsf{G}_ex=0$; $\mathsf{N}$ does not enter. As the term $X^+$ is not invariant under $x\mapsto x+c\mathbf{1}$, these equations hold at the
traceless representative of $x$.

\emph{Closure.} $(\star_e)(l,m;k)$ involves $\mathsf{U}(e,\cdot)$ on the pairs inside $\{l,m,k\}$ and $\mathsf{F}$ on the $4$-cycles inside
$e\cup\{l,m\}$, and $(\star_{ee})(k)$ involves $\mathsf{U}(e,\cdot)$ on the pairs inside $e\cup\{k\}$. So for every $5$-set $W\subseteq[n]$ the
equations with all indices in $W$ form a closed linear system $M_W(x_W,a)\,u_W=0$, where $u_W$ consists of $\mathsf{F}$ on the $30$ directed
$4$-cycles of $W$ and $\mathsf{U}$ on the $55$ pairs of edges of $W$, with $10\cdot(3\cdot3)+10\cdot3=120$ equations. Its coefficients are rational in
$x_W$, the restriction of the traceless $x$ to $W$. For $n=5$, $x_W$ is traceless; for $n\ge6$, $x_W$ runs over all of $\mathbb{C}^5$ as $x$ runs
over the traceless hyperplane of $\mathbb{C}^n$ (a coordinate outside $W$ restores $\sum x=0$), and distinct entries is a Zariski open condition.

\begin{theorem}[computer-assisted]\label{thm:Bfourcert}
At the traceless point $x_0=(3,-5,\frac72,11,-\frac{25}2)$, one fixed $85\times85$ minor of $M_W(x_0,a)$ has determinant
\[
c\,(a-2)(a+1)^{12}(2a-3)(2a-1)^4(31a-993)(496a-1713),\qquad c\ne0,
\]
as a polynomial in $a$. It has no integer root $a\ge4$. So for every integer $a\ge4$, $M_W(x_W,a)$ has full column rank for $x$ off a proper
Zariski-closed subset of the traceless hyperplane of $\mathbb{C}^n$, for every $n\ge5$.
\end{theorem}

\begin{proof}
An exact computation over $\mathbb{Q}$: the rows of $M_W$ (from $(\star_e)$, $(\star_{ee})$), the interpolation and the factorisation in exact
arithmetic, the rank and the determinant in exact rational arithmetic. The $85$ rows are chosen once (greedily at $a=7$) and used at every $a$.
Every entry of $M_W$ has degree at most $1$ in $a$ ($a$ enters only through $2(a+1)\theta_{lm}f_{lm}$), so the minor has degree at most $85$ in $a$,
and its values at $88$ integers determine it. The constant is
\[
c=\frac{1565924712559159329377}{15450456765023653802142616308413812315582369934660001326025\cdot10^{20}}.
\]
The roots $993/31$ and $1713/496$ are not integers, and $a$ is a degree. The minor is a nonzero rational function of $x_W$, nonzero at $x_0$; $x_0$ lies on the traceless hyperplane of $\mathbb{C}^5$, where $x_W$
lives for $n=5$, and in $\mathbb{C}^5$, where $x_W$ lives for $n\ge6$.
\end{proof}

\begin{theorem}[B4]\label{thm:Bfour}
Let $n\ge5$, $a\ge4$ and $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)$ with all slice rows $\mathsf{c}$ zero (in particular, if $\mathcal{Z}(\varphi)=0$:
the slice rows are coefficients of the corner values $\mathsf{Q}_u$ of $\mathcal{Z}(\varphi)$, Lemma~\ref{lem:Bthreecoef}, whose proof does not use
$b=3$). Then $\Phi_0=0$ (that is, $\mathsf{F}=0$ and $\mathsf{U}=0$), $\mathsf{G}=0$ and $\Phi_1=0$ ($\mathsf{N}=0$).
\end{theorem}

\begin{proof}
\emph{Order $0$ (B4-0).} At every generic traceless slice point, Lemma~\ref{lem:Bfourrows}(S1), (S2) give the rows on $T=Z_{ml}z_e$ of the three
kinds (disjoint, $c\in e$, $e=\{l,m\}$) in the form of Lemma~\ref{lem:Bfourcontr}, which applies (Uses 1 and 2). Its sums run over all
$c\notin\{l,m\}$ in $[n]$, so rows with indices outside $W$ are used, but the resulting equations with indices in $W$ involve only $u_W$
(Closure). So $M_Wu_W=0$ for every $5$-set $W$, and by Theorem~\ref{thm:Bfourcert} $u_W=0$ off a proper closed subset of the traceless hyperplane.
$\mathsf{F}$ and $\mathsf{U}$ are polynomials in $x$, invariant under $x\mapsto x+c\mathbf{1}$ (as $\tilde\varphi(X+cI,Y)=\tilde\varphi(X,Y)$), so
$\mathsf{F}=\mathsf{U}=0$.

\emph{Order $1$ (B4-1; by hand, $n\ge4$).} (1) With $\Phi_0=0$, $\mathsf{f}^e=0$ with all derivatives and $\mathsf{F}=0$, so
Lemma~\ref{lem:Bfourrows}(S1) for $l,m\notin e$, $c\notin e\cup\{l,m\}$, (S2) for $l,m\notin e$, $c\in e$, and (S1) for $\{l,m\}=e$ read
$B(\Delta_{lm},\Delta_{lc})=0$, $B:=\mathsf{G}_e=(b_{ij})$. For $l,m\notin e$ the rows $(l,c,m)$ and $(m,c,l)$ give $b_{ll}-b_{lc}-b_{ml}+b_{mc}=0$ and
$b_{mm}-b_{mc}-b_{lm}+b_{lc}=0$; their sum gives $b_{lm}=\mathsf{w}_l+\mathsf{w}_m$ ($\mathsf{w}_l:=b_{ll}/2$), their difference
$b_{lc}-\mathsf{w}_l=b_{mc}-\mathsf{w}_m$; for $c\in e$ this defines $\mathsf{w}_c:=b_{lc}-\mathsf{w}_l$ (independent of $l\notin e$). So
$B=\mathbf{1}\mathsf{w}^T+\mathsf{w}\mathbf{1}^T+L_e$ with $L_e$ supported on $e\times e$. The rows with $\{l,m\}=e=\{p,q\}$ and $c\notin e$ read, as
$\mathbf{1}\cdot\Delta=0$, $L_e(\Delta_{pq},\Delta_{pc})=(L_e)_{pp}-(L_e)_{qp}=0$ and $(L_e)_{qq}-(L_e)_{pq}=0$, so $L_e=\kappa_e(e_p+e_q)(e_p+e_q)^T$. At
traceless $x$, $0=Bx=(\mathsf{w}\cdot x)\mathbf{1}+\kappa_e(x_p+x_q)(e_p+e_q)$; a coordinate $l\notin e$ gives $\mathsf{w}\cdot x=0$, then
$\kappa_e(x_p+x_q)=0$, so $L_e=0$ at generic $x$. The invariance under $Y\mapsto Y+cI$ gives
$0=B\mathbf{1}=(\mathsf{w}\cdot\mathbf{1})\mathbf{1}+n\mathsf{w}$, so $\mathsf{w}=c'\mathbf{1}$, and then $0=B\mathbf{1}=2nc'\mathbf{1}$, so $\mathsf{w}=0$. So $\mathsf{G}_e=0$ at generic traceless $x$, and, being a polynomial in $x$
invariant under $x\mapsto x+c\mathbf{1}$, $\mathsf{G}_e=0$. (2) Lemma~\ref{lem:Bfourrows}(S3) with $\mathsf{G}=0$ and $\Phi_0=0$: the row on $Z_{ml}z_{ms}$
($s\notin\{l,c,m\}$) is $-\theta_{lm}\nu(\Delta_{lc})_{(lsm)}=0$, so $\mathsf{n}^l_\gamma=\mathsf{n}^c_\gamma$ for $\gamma=(lsm)$ and every $c\notin\gamma$
($n\ge4$ gives such $c$). The same row for the three rotations $(l,s,m)$, $(s,m,l)$, $(m,l,s)$ of $\gamma$ (the rows on $Z_{ml}z_{ms}$, $Z_{ls}z_{lm}$,
$Z_{sm}z_{sl}$) gives $\mathsf{n}^v_\gamma=\mathsf{n}^c_\gamma$ for every $v\in\gamma$ and $c\notin\gamma$; so $\mathsf{n}^s_\gamma$ does not depend on $s$, and
$\sum_s\mathsf{n}^s_\gamma=0$ (Lemma~\ref{lem:Bfourshape}) gives $\mathsf{N}=0$.
\end{proof}

\begin{corollary}[Z-INJ at $b=4$]\label{cor:Bfourzinj}
Let $n\ge5$, $a\ge4$ and $h:=\dim\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\ker\mathcal{Z}\cap\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)=0$.
\item The pencil $\kappa\mathcal{Z}-\mathcal{J}$ is injective on $\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)$ for all but at most $h$ values of $\kappa$; in particular it
has at most $h$ eigenvalues there.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Theorem~\ref{thm:Bfour} gives $\Phi_0=\Phi_1=0$, and Corollary~\ref{cor:orderred}(a) gives $\varphi=0$. (b) As in the proof of
Corollary~\ref{cor:Bzinj}(b), with (a) in place of Theorem~\ref{thm:Btwo}.
\end{proof}

\begin{remark}\label{rem:Bfour}
(1) Theorem~\ref{thm:zinj} is proved for $n\ge a+b+1$, so at $b=4$ it gives Corollary~\ref{cor:Bfourzinj}(a) for $n\ge a+5$; the corollary is new
for $5\le n\le a+4$, and a second proof, by another mechanism, for $n\ge a+5$ (as Remark~\ref{rem:Btwo}(1) at $b=2$ and
Remark~\ref{rem:LemmaY}(4) at $b=3$). The $y$-Hessian named in Remark~\ref{rem:order}(5) is removed in step~(1) of B4-1 ($\mathsf{G}_e=0$). The
cases $n=3,4$ at $b=4$ stay open (at $n=4$ there is no disjoint kind for the closure); their part of degree $1$ in $y$ is Theorem~\ref{thm:Oone}, so only B4-0 is open there.

(2) Not claimed: the exact set of exceptional $a$ (the computations in (4) suggest $\{2,-1,\frac32,\frac12\}$) and any statement for
non-integer $a$; a hand proof of the rank in Theorem~\ref{thm:Bfourcert};
the kinds of spectator edge $\{l,s\}$, $\{m,c\}$, $\{l,c\}$ and the other rows (not used); which $\kappa$ are eigenvalues (part (b) only bounds
their number).

(3) Parts of Theorem~\ref{thm:Bfourcert} by hand. If $\mathsf{F}=0$ at the point, the three kinds force $\mathsf{U}=0$ ($n\ge5$): Use~1 with
$\mathsf{F}=0$ is $(\star)$ of Theorem~\ref{thm:Btwo} for $\mathsf{f}^e$ on $[n]\setminus e$, and the triangle of Step~3 of its proof (determinant
$-(a+1)^2(a-2)\alpha^2\beta^2\gamma^2\ne0$) on a triangle in $[n]\setminus e$ gives $\mathsf{U}(e,e')=0$ for $e'\cap e=\emptyset$; Use~1 at $k=p\in e$
then reads $\theta_{lp}f_{pm}+\theta_{pm}f_{lp}=0$, so $u_{(e,p)}:=(x_w-x_p)\mathsf{U}(e,\{p,w\})$ is the same for every $w\notin e$; Use~2 gives
$(u_{(e,q)}-u_{(e,p)})+S(x_q-x_p)+(a+1)\theta_{pq}S(x_k-x_p)(x_k-x_q)=0$ ($S:=\mathsf{U}(e,e)$) for every $k\notin e$, and two values of $k$ give $S=0$
and $u_{(e,p)}=u_{(e,q)}=:u_e$; the symmetry $\mathsf{U}(e,e')=\mathsf{U}(e',e)$ for $e=\{p,q\}$, $e'=\{p,w\}$ gives $u_{pq}(x_q-x_p)=u_{pw}(x_w-x_p)=:t_p$
(independent of $q$) and $t_q=-t_p$, and three vertices give $t_p=-t_q=t_r=-t_p$, so $t=0$, all $u=0$ and $\mathsf{U}=0$. A hand reason for the
rest (the block of $\tau$ and the disjoint $\mathsf{U}$, then $\sigma$) is open.

(4) Computations, not used in the proof. A second program, independent of that of Theorem~\ref{thm:Bfourcert}, finds full rank $85$ of the
$120\times85$ system at $x_0$, at a second traceless point and at a non-traceless point, for every integer $a$ in $-3,\dots,12$ and
$a=20,33,50,101$, except rank $73$ at $a=-1$ and $84$ at $a=2$ (also rank $84$ at $a=\frac32$ and $81$ at $a=\frac12$); the first finds rank $85$ at
$a=4,5,6,8,11$ (and $84$, $73$ at $a=2,-1$) at $x_0$ and at the non-traceless point. In the second program an independent minor at the second
traceless point has determinant $(a-2)(a+1)^{12}(2a-3)(2a-1)^4(1825a-7779)(4526a+4647)$, again without an integer root $a\ge4$. The raw rows of
the three kinds, with the derivatives and $\mathsf{G}_e$ free, together with Euler and $\mathsf{G}_ex=0$, force $\mathsf{F}=\mathsf{U}=0$ exactly at
$n=5,6$ and $a=4,\dots,8$; in another program ($n=5$, $a=4,\dots,7,10$), which finds the same, controls without $\mathcal{E}\varphi=0$ or with one
kind dropped leave them free. Lemma~\ref{lem:Bfourrows} agrees with a direct computation
of the rows (for every kind at $n=5$, and on a real invariant of bidegree $(4,4)$). From the definition, $\ker\mathcal{Z}\cap\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)=0$
at $n=5,6,7$ and $a=4,\dots,10$, and also at $n=4$ for $a=4,\dots,8$ (computed, not claimed).
\end{remark}

\subsection{The odd rows at $b=2$}\label{subsec:oddrows}
In this subsection $F=\mathbb{C}$, $b=2$, $a\ge3$ and $n\ge a+6$, and we keep the notation of Subsections~\ref{subsec:secondlayer}
and~\ref{subsec:mirror}. We show that a kernel vector with $\mu\ne0$ lies on one explicit line (Theorem~\ref{thm:oddrows}), and that for odd $a$
every eigenvalue has $\mu\in\{0,3,5,\dots,a\}$ (Corollary~\ref{cor:oddrows}). The half-difference of the generic order-one rows under
$p\leftrightarrow q$ (the \emph{odd rows}) sees the data only through one symmetric function $\vartheta$ of three slots, which solves one
equation \eqref{eq:star} (Corollary~\ref{cor:star}); we solve \eqref{eq:star} completely for $\kappa\ne0$ (Theorem~\ref{thm:Hsol}), and inside $\mathrm{TR}$ at $\kappa=0$ (Lemma~\ref{lem:Hzero}); and Lemma~\ref{lem:elim}, with
$\mathsf{G}\mathbf{1}=0$ and $\mathsf{G}x=0$, makes the whole kernel vector a fixed function of $\vartheta$ (Corollary~\ref{cor:Rline}).
Subsection~\ref{subsec:Ltwostable} proves the conclusion of Conjecture~\ref{conj:L2} for $n\ge a+6$. The range $n\ge a+6$ is that of Corollary~\ref{cor:mirror}(i)
and of Subsection~\ref{subsec:topblock}; the steps below would work for $n\ge a+4$, but we do not claim that range.

A \emph{kernel vector} at $\kappa$ is a $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ with $\kappa\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every base
point and for all $u,y_1,y_2,y_3$ (Corollary~\ref{cor:pencil}(b)); so $\kappa$ is an eigenvalue if and only if there is a kernel vector $\varphi\ne0$. We
use only base points $(\operatorname{diag}(x),Y)$ with distinct $x_l$ and $Y\in\{E_{pq},E_{jj}\}$, and corners with $u=\mathbf{1}$, that is, only the
necessary conditions that every row of Propositions~\ref{prop:orderone} and~\ref{prop:orderzero} vanishes.

\emph{The data.} We use the raw power sums $p_k:=\sum_lx_l^k$ ($p_0=n$) and the coordinates themselves, not the centred $z_l$ and $P_k$ of
Subsection~\ref{subsec:mirror} (each $P_k$ is a polynomial in $p_1,\dots,p_k$). By Subsection~\ref{subsec:mirror}, the data \eqref{eq:Qtorus} of
$\varphi$ are $\mathsf{F}_{rt}=\mathsf{F}(x_r,x_t)$ ($r\ne t$) and $\mathsf{G}_{rt}=\mathsf{G}(x_r,x_t)+\delta_{rt}\mathsf{F}(x_r,x_r)$, with symmetric
polynomials $\mathsf{F}(s,t)$, $\mathsf{G}(s,t)$ whose coefficients are polynomials in the $p_k$; they are unique, as the coordinates and power sums
that occur are algebraically independent functions (Corollary~\ref{cor:mirror}(i)). Give each slot the weight $1$ and $p_k$ the weight $k$; then
$\mathsf{F}$ and $\mathsf{G}$ have weighted degree $a$, and they are invariant under $x\mapsto x+c\mathbf{1}$. The map $\varphi\mapsto(\mathsf{F},\mathsf{G})$
is injective: $\mathsf{F}=\mathsf{G}=0$ gives $Q_X=0$ at every regular diagonal $X$, so $\varphi=0$. \emph{Independence:} for $n\ge N+4$ the functions
$x_p,x_q,x_i,x_j,p_1,\dots,p_N$ ($p,q,i,j$ distinct) are algebraically independent (the power sums of the other $n-4$ coordinates are), so an
identity in them that holds for all $x$ holds coefficientwise. Below, the largest index that occurs is $a+1$, with at most two slots, and with four
slots only $p_k$ with $k\le a$ occur.

\emph{Notation.} For a polynomial $f(u)$ (with coefficients in the $p_k$) put $\langle f(u)\rangle_u:=\sum_lf(x_l)$, that is, $u^k\mapsto p_k$. Let
$\mathcal{D}_u:=\sum_{k\ge1}ku^{k-1}\partial/\partial p_k$ (as in Subsection~\ref{subsec:mirror}): for $l$ outside the slots in use,
$\partial/\partial x_l$ of a function of the slots and the $p_k$ is $\mathcal{D}_u$ at $u=x_l$. Let $\mathbb{T}_p:=\sum_{k\ge1}kp_{k-1}\partial/\partial p_k$
and $\mathbb{T}:=(\text{the sum of the derivatives in all slots})+\mathbb{T}_p$. As $\frac{d}{dc}p_k(x+c\mathbf{1})=kp_{k-1}$, a function is invariant
under $x\mapsto x+c\mathbf{1}$ if and only if $\mathbb{T}$ kills it; we then call it \emph{shift invariant}. $\mathbb{T}$ is a derivation, and
$\mathbb{T}_pp_k=kp_{k-1}=\langle\partial_uu^k\rangle_u$, so
\[
\mathbb{T}\langle f(v,u)\rangle_u=\langle(\mathbb{T}f)(v,u)\rangle_u.
\]
Let $\mathrm{Sym}$ be the space of symmetric polynomials $\mathsf{F}(s,t)$ with coefficients in $\mathbb{C}[p_1,p_2,\dots]$, $\mathrm{Sym}_a$ its part of
weighted degree $a$, and $\mathrm{Sym}_a^{\mathrm{inv}}$ the shift invariant part of $\mathrm{Sym}_a$. For a polynomial $g(v)$ put
$g[s,t]:=(g(s)-g(t))/(s-t)$, and similarly for divided differences in other slots. The $r$-th components of $\mathsf{G}\mathbf{1}=0$ and of
$\mathsf{G}x=0$ (Subsection~\ref{subsec:secondlayer}) read, at $s=x_r$ and then as polynomials,
\begin{gather*}
\langle\mathsf{G}(s,u)\rangle_u+\mathsf{F}(s,s)=0,\tag{C1}\label{eq:Cone}\\
\langle u\,\mathsf{G}(s,u)\rangle_u+s\,\mathsf{F}(s,s)=0\tag{C2}\label{eq:Ctwo}
\end{gather*}
(the two relations of Remark~\ref{rem:topblock}(4), in raw form). Put $\mathfrak{h}_{\mathsf{F}}(v):=\langle(v-u)\mathsf{F}(v,u)\rangle_u$, the
$\mathfrak{h}$ of Corollary~\ref{cor:twopoint}. If $\varphi$ is a kernel vector and $\mu\ne0$, then by that corollary
\[
\mu(a+1)\,\mathsf{G}(s,t)=2\bigl(\mathfrak{h}_{\mathsf{F}}[s,t]-n\,\mathsf{F}(s,t)\bigr).
\]

\begin{lemma}[the projection]\label{lem:Pproj}
For $\mathsf{F}\in\mathrm{Sym}$ put $\operatorname{pr}\mathsf{F}:=\frac1n\mathfrak{h}_{\mathsf{F}}[s,t]$ and $\mathsf{F}^\perp:=\mathsf{F}-\operatorname{pr}\mathsf{F}$,
and let $\mathrm{Dif}:=\{g[s,t]:g\in\mathbb{C}[v,p_1,p_2,\dots]\}$. Then $\operatorname{pr}$ is the identity on $\mathrm{Dif}$, $\operatorname{pr}^2=\operatorname{pr}$,
$\mathrm{Sym}=\mathrm{Dif}\oplus\ker\operatorname{pr}$, and $\ker\operatorname{pr}=\{\mathsf{F}:\mathfrak{h}_{\mathsf{F}}=0\}$. Moreover $\operatorname{pr}$ keeps the
weighted degree and commutes with $\mathbb{T}$, so it maps shift invariant elements to shift invariant elements.
\end{lemma}

\begin{proof}
If $\mathsf{F}=g[s,t]$, then $(v-u)\mathsf{F}(v,u)=g(v)-g(u)$, so $\mathfrak{h}_{\mathsf{F}}=ng-\langle g(u)\rangle_u$ and $\operatorname{pr}\mathsf{F}=g[s,t]$.
So $\operatorname{pr}$ is the identity on $\mathrm{Dif}$, and as $\operatorname{pr}\mathsf{F}\in\mathrm{Dif}$, $\operatorname{pr}^2=\operatorname{pr}$. Next,
$\operatorname{pr}\mathsf{F}=0$ if and only if $\mathfrak{h}_{\mathsf{F}}$ is constant in $v$. With $\mathsf{F}=\sum f_{ij}s^it^j$ ($f_{ij}=f_{ji}$),
$\mathfrak{h}_{\mathsf{F}}(v)=\sum f_{ij}(v^{i+1}p_j-v^ip_{j+1})$, so $\langle\mathfrak{h}_{\mathsf{F}}(u)\rangle_u=\sum f_{ij}(p_{i+1}p_j-p_ip_{j+1})=0$ as a
polynomial; a constant $\mathfrak{h}_{\mathsf{F}}=c$ then has $nc=0$, so $\mathfrak{h}_{\mathsf{F}}=0$. Finally, $\mathbb{T}$ commutes with
$\operatorname{pr}$ by the identity before the lemma (as $\mathbb{T}(v-u)=0$) and $\mathbb{T}(g[s,t])=(\mathbb{T}g)[s,t]$.
\end{proof}

\begin{lemma}[the cocycle]\label{lem:cocycle}
For $\mathsf{F}\in\mathrm{Sym}$ let $\mathsf{H}(s,t):=(s-t)\mathsf{F}(s,t)$ and $\mathsf{H}(s,v,t):=\mathsf{H}(s,v)+\mathsf{H}(v,t)+\mathsf{H}(t,s)$ (the
$\mathsf{H}_{rs}$ and $\mathsf{H}_{rwt}$ of Subsection~\ref{subsec:secondlayer} in two-point form). Then $\mathsf{H}(s,v,t)$ is alternating, so
$\mathsf{H}(s,v,t)=(s-v)(v-t)(t-s)\,\vartheta_{\mathsf{F}}(s,t,v)$ with $\vartheta_{\mathsf{F}}$ symmetric in its three slots and of weighted degree
$\deg\mathsf{F}-2$; and $\mathsf{c}^{(pq)}_l=C(x_p,x_q;x_l)$ with $C(s,t;v)=(t-s)\vartheta_{\mathsf{F}}(s,t,v)$ (the $C$ of
Subsection~\ref{subsec:mirror}; so $\vartheta_{\mathsf{F}}=-\chi_{\mathsf{F}}$ in Lemma~\ref{lem:toptools}(b)).
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The kernel of $\mathsf{F}\mapsto\vartheta_{\mathsf{F}}$ is $\mathrm{Dif}$. So $\vartheta_{\mathsf{F}}=\vartheta_{\mathsf{F}^\perp}$, and
$\mathsf{F}\mapsto\vartheta_{\mathsf{F}}$ is injective on $\ker\operatorname{pr}$.
\item $\vartheta_{\mathbb{T}\mathsf{F}}=\mathbb{T}\vartheta_{\mathsf{F}}$.
\item Let $\mathrm{TR}$ be the set of the $\sum_\lambda c_\lambda s_\lambda(s,t,v)$ with $\ell(\lambda)\le2$ and $c_\lambda\in\mathbb{C}[p_1,p_2,\dots]$
(two-row Schur polynomials in the three slots). Every $\vartheta_{\mathsf{F}}$ lies in $\mathrm{TR}$; and for $\vartheta\in\mathrm{TR}$,
$\mathsf{F}:=-st\,\vartheta(s,t,0)$ has $\vartheta_{\mathsf{F}}=\vartheta$.
\item If $\vartheta\in\mathrm{TR}$ is shift invariant, then $w:=(-st\,\vartheta(s,t,0))^\perp$ is shift invariant, lies in $\ker\operatorname{pr}$, and
$\vartheta_w=\vartheta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Exchanging two slots of $\mathsf{H}(s,v,t)$ changes its sign, as $\mathsf{H}(t,s)=-\mathsf{H}(s,t)$; so it is the alternating product times a symmetric
polynomial. The formula for $\mathsf{c}^{(pq)}_l$ is $\mathsf{c}^{(pq)}_l=\mathsf{H}_{plq}/(x_{pl}x_{lq})$ (Subsection~\ref{subsec:secondlayer}).
(i) If $\mathsf{H}(s,v,t)=0$, then at $v=0$, $\mathsf{H}(s,t)=\mathsf{H}(s,0)-\mathsf{H}(t,0)$, so $\mathsf{F}=g[s,t]$ with $g(v):=\mathsf{H}(v,0)$;
conversely, $\mathsf{F}=g[s,t]$ gives $\mathsf{H}(s,t)=g(s)-g(t)$ and $\mathsf{H}(s,v,t)=0$. With Lemma~\ref{lem:Pproj} this gives the rest.
(ii) $\mathbb{T}(s-t)=0$, each term of $\mathsf{H}(s,v,t)$ uses two slots and the $p_k$, and $\mathbb{T}$ kills the alternating product.
(iii) By the bialternant formula \cite[I, (3.1)]{Ma95}, for $k_1>k_2\ge0$ the function $\mathsf{H}(s,t)=s^{k_1}t^{k_2}-s^{k_2}t^{k_1}$ has
$\mathsf{H}(s,v,t)=a_{(k_1,k_2,0)}(s,v,t)$ (expand the determinant along its last column), $a_{\lambda+\delta}=a_\delta s_\lambda$ with $\delta=(2,1,0)$,
and $a_\delta(s,v,t)=(s-v)(s-t)(v-t)=-(s-v)(v-t)(t-s)$. For $\lambda=(\lambda_1,\lambda_2)$ take $k_1=\lambda_1+2$, $k_2=\lambda_2+1$: then
$\mathsf{F}:=-(s^{k_1}t^{k_2}-s^{k_2}t^{k_1})/(s-t)=-(st)^{\lambda_2+1}h_{\lambda_1-\lambda_2}(s,t)=-st\,s_\lambda(s,t,0)$ (as
$s_{(\lambda_1,\lambda_2)}(s,t)=(st)^{\lambda_2}h_{\lambda_1-\lambda_2}(s,t)$) has $\mathsf{H}(s,v,t)=-a_{(k_1,k_2,0)}=(s-v)(v-t)(t-s)s_\lambda$, that is,
$\vartheta_{\mathsf{F}}=s_\lambda$. By linearity over $\mathbb{C}[p_1,p_2,\dots]$, $\mathsf{F}:=-st\,\vartheta(s,t,0)$ has $\vartheta_{\mathsf{F}}=\vartheta$ for every
$\vartheta\in\mathrm{TR}$. Conversely, every $\mathsf{F}\in\mathrm{Sym}$ is, modulo $\mathrm{Dif}$, of the form $st\,\mathsf{F}_1$: if $f_d$ is the
coefficient of $s^d$ in $\mathsf{F}(s,0)$, then $\mathsf{F}-\sum_df_dh_d(s,t)$ vanishes at $t=0$, so it is divisible by $t$ and, being symmetric, by $st$;
and $h_d(s,t)=(v^{d+1})[s,t]\in\mathrm{Dif}$. As $\mathsf{F}_1$ is a combination of the $s_\lambda(s,t)$, $\vartheta_{\mathsf{F}}\in\mathrm{TR}$ by the
computation above.
(iv) $\mathsf{F}:=-st\,\vartheta(s,t,0)$ has $\vartheta_{\mathsf{F}}=\vartheta$ by (iii), and $\vartheta_{\mathbb{T}\mathsf{F}}=\mathbb{T}\vartheta=0$ by (ii); so
$\mathbb{T}\mathsf{F}\in\mathrm{Dif}$ by (i), and $\mathbb{T}(\mathsf{F}^\perp)=(\mathbb{T}\mathsf{F})^\perp=0$ by Lemma~\ref{lem:Pproj}. Finally
$\vartheta_w=\vartheta_{\mathsf{F}}$ by (i).
\end{proof}

Let $\mathrm{Sym}_a^\perp:=\mathrm{Sym}_a^{\mathrm{inv}}\cap\ker\operatorname{pr}$.

\begin{theorem}[the data]\label{thm:Spairs}
Let $(\mathsf{F},\mathsf{G})\in\mathrm{Sym}_a^{\mathrm{inv}}\times\mathrm{Sym}_a^{\mathrm{inv}}$ satisfy \eqref{eq:Cone}. Then \eqref{eq:Ctwo} holds if and only if
$\mathfrak{h}_{\mathsf{G}}=0$, that is, $\mathsf{G}\in\ker\operatorname{pr}$. Two such pairs with the same $(\mathsf{G},\mathsf{F}^\perp)$ are equal, and for every
$(\mathsf{G},w)\in\mathrm{Sym}_a^\perp\times\mathrm{Sym}_a^\perp$ there is exactly one such pair with these values: $\mathsf{F}=g[s,t]+w$, where
$g'(s)=-\langle\mathsf{G}(s,u)\rangle_u-w(s,s)$. So $(\mathsf{F},\mathsf{G})\mapsto(\mathsf{G},\mathsf{F}^\perp)$ is a bijection from the pairs with
\eqref{eq:Cone} and \eqref{eq:Ctwo} onto $\mathrm{Sym}_a^\perp\times\mathrm{Sym}_a^\perp$.
\end{theorem}

\begin{proof}
$s\cdot$\eqref{eq:Cone}$-$\eqref{eq:Ctwo} is $\langle(s-u)\mathsf{G}(s,u)\rangle_u=\mathfrak{h}_{\mathsf{G}}(s)$; this gives the first claim. As \eqref{eq:Cone} is
linear, for the uniqueness let $\mathsf{G}=0$ and $\mathsf{F}^\perp=0$: then $\mathsf{F}=g[s,t]$ (Lemma~\ref{lem:Pproj}), and \eqref{eq:Cone} gives
$\mathsf{F}(s,s)=g'(s)=0$, so $\mathsf{F}=0$. Existence: with $g$ as stated, $\mathsf{F}(s,s)=g'(s)+w(s,s)=-\langle\mathsf{G}(s,u)\rangle_u$, and
$\operatorname{pr}\mathsf{F}=g[s,t]$, $\mathsf{F}^\perp=w$. Shift invariance: $g'$ is shift invariant (by the identity before Lemma~\ref{lem:Pproj}), so
$\mathbb{T}g$ has the derivative $\mathbb{T}g'=0$; so $\mathbb{T}g$ is a constant, and $\mathbb{T}(g[s,t])=(\mathbb{T}g)[s,t]=0$. Take
$g(v):=\int_0^vg'$, of weighted degree $a+1$.
\end{proof}

\begin{corollary}[the line]\label{cor:Rline}
Let $\varphi$ be a kernel vector at $\kappa$ with $\mu\ne0$, with data $(\mathsf{F},\mathsf{G})$, and $w:=\mathsf{F}^\perp\in\mathrm{Sym}_a^\perp$. Then
\[
\mu(a+1)(\mathsf{F},\mathsf{G})=v'(\mu,w):=\bigl(g[s,t]+\mu(a+1)w,\,-2nw\bigr),\qquad g'(s)=2n\langle w(s,u)\rangle_u-\mu(a+1)w(s,s),
\]
and $\varphi=0$ if and only if $w=0$.
\end{corollary}

\begin{proof}
By the display before Lemma~\ref{lem:Pproj}, $\mu(a+1)\mathsf{G}=2(\mathfrak{h}_{\mathsf{F}}[s,t]-n\mathsf{F})=2n(\operatorname{pr}\mathsf{F}-\mathsf{F})=-2nw$.
Both $\mu(a+1)(\mathsf{F},\mathsf{G})$ and $v'(\mu,w)$ satisfy \eqref{eq:Cone} and have $(\mathsf{G},\mathsf{F}^\perp)=(-2nw,\mu(a+1)w)$, so they are equal by
Theorem~\ref{thm:Spairs}. If $w=0$, then $(\mathsf{F},\mathsf{G})=0$, and $\varphi=0$.
\end{proof}

\begin{lemma}[the odd rows]\label{lem:oddO}
Let $\mathsf{F}_{rt}$, $\mathsf{G}_{rt}$ be any symmetric data ($\mathsf{G}\mathbf{1}=0$, $\mathsf{G}x=0$ and the shift invariance are not used), and for
distinct $p,q,i,j$ let $R_{pq}:=\Psi_{pq}(e_i,e_j)$ be the generic order-one row of Proposition~\ref{prop:orderone} and
$R^-_{pq}:=\frac12(R_{pq}-R_{qp})$, as in Lemma~\ref{lem:mirrorrows}. Then, with $\mathsf{c}_l:=\mathsf{c}^{(pq)}_l$,
\[
R^-_{pq}=\kappa(\mathsf{c}_j-\mathsf{c}_i)-x_{ij}(\partial_i\mathsf{c}_j+\partial_j\mathsf{c}_i).
\]
\end{lemma}

\begin{proof}
We use the shifted form of Proposition~\ref{prop:orderone} with $c=-(x_p+x_q)/2$ for both rows ($c$ is chosen at each point, and no derivative acts
on it). Put $x''_l:=x_l-(x_p+x_q)/2$, so $x''_p=x_{pq}/2=-x''_q$, and $\nabla_m:=\partial_m-\delta_m$. With $\psi:=\psi^{(pq)}$,
\[
R_{pq}=\kappa(\psi_j-\psi_i)-x''_i(\nabla_i\psi)_j+x''_j(\nabla_j\psi)_i-\tfrac12\bigl[\partial_i(\mathsf{G}_{pj}+\mathsf{G}_{qj})-\partial_j(\mathsf{G}_{pi}+\mathsf{G}_{qi})\bigr],
\]
as the $\Theta$-term is $-(x''_p\Theta_p-x''_q\Theta_q)/x_{pq}=-\frac12(\Theta_p+\Theta_q)$. Write $\psi^{(rt)}_w=\mathsf{e}^{(rt)}_w+\mathsf{c}^{(rt)}_w$ with
$\mathsf{e}^{(rt)}_w:=\partial_w\mathsf{F}_{rt}+(\mathsf{G}_{tw}-\mathsf{G}_{rw})/x_{rt}$. Under $p\leftrightarrow q$ the $x''_l$, the $\mathsf{G}$-term and
$\mathsf{e}$ are unchanged ($\mathsf{e}^{(qp)}=\mathsf{e}^{(pq)}$), and $\mathsf{c}^{(qp)}=-\mathsf{c}^{(pq)}$ (as $\mathsf{H}_{qwp}=-\mathsf{H}_{pwq}$ and
$x_{qw}x_{wp}=x_{pw}x_{wq}$). So the $\kappa$-terms give $\kappa(\mathsf{c}_j-\mathsf{c}_i)$. For $m\in\{i,j\}$ and $w$ the other spectator,
$\psi^{(rt)}+\psi^{(tr)}=2\mathsf{e}^{(rt)}$ gives
\[
\tfrac12\bigl[(\delta_m\psi)_w-\bigl((\delta_m\psi)_w\text{ with }p\leftrightarrow q\bigr)\bigr]=\Bigl[\frac{\mathsf{e}^{(pq)}-\mathsf{e}^{(pm)}}{x_{mq}}-\frac{\mathsf{e}^{(pq)}-\mathsf{e}^{(mq)}}{x_{mp}}\Bigr]_w.
\]
Its $\mathsf{G}$-part is $0$: over the denominator $x_{pq}x_{mq}x_{mp}$, the coefficients of $\mathsf{G}_{qw}$, $\mathsf{G}_{pw}$ and $\mathsf{G}_{mw}$ have the
numerators $x_{mp}-x_{mq}+x_{pq}=0$, $x_{mq}-x_{mp}-x_{pq}=0$ and $0$. Its $\mathsf{F}$-part is
$\partial_w[(\mathsf{F}_{pq}-\mathsf{F}_{pm})/x_{mq}-(\mathsf{F}_{pq}-\mathsf{F}_{mq})/x_{mp}]=-\partial_w\mathsf{c}_m$. So the half-difference of
$(\nabla_i\psi)_j$ is $\partial_i\mathsf{c}_j+\partial_j\mathsf{c}_i$, and that of the row is
$\kappa(\mathsf{c}_j-\mathsf{c}_i)-(x''_i-x''_j)(\partial_i\mathsf{c}_j+\partial_j\mathsf{c}_i)$, with $x''_i-x''_j=x_{ij}$.
\end{proof}

\begin{corollary}[the equation $(\star)$]\label{cor:star}
In two-point form put $s=x_p$, $t=x_q$, $u_1=x_i$, $u_2=x_j$ and $\vartheta(v):=\vartheta_{\mathsf{F}}(s,t,v)$, and let $\vartheta[u_1,u_2]$ be its divided
difference in the third slot. Then
\[
R^-_{pq}=-(u_1-u_2)(t-s)\bigl[\kappa\,\vartheta[u_1,u_2]+\mathcal{D}_{u_1}\vartheta(u_2)+\mathcal{D}_{u_2}\vartheta(u_1)\bigr],
\]
which depends on the data only through $\vartheta_{\mathsf{F}}=\vartheta_{\mathsf{F}^\perp}$. If $\varphi$ is a kernel vector at $\kappa$ (any $\mu$) with data
$(\mathsf{F},\mathsf{G})$ and $w:=\mathsf{F}^\perp$, then $\vartheta:=\vartheta_w$ is symmetric, shift invariant, of weighted degree $m:=a-2$, lies in
$\mathrm{TR}$, and satisfies, identically in $s,t,u_1,u_2$ and the $p_k$,
\[
\kappa\,\vartheta[u_1,u_2]+\mathcal{D}_{u_1}\vartheta(u_2)+\mathcal{D}_{u_2}\vartheta(u_1)=0.\tag{$\star$}\label{eq:star}
\]
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:cocycle}, $\mathsf{c}_l=C(s,t;x_l)=(t-s)\vartheta(x_l)$, and $\mathsf{c}_j$ depends on $x_i$ only through the $p_k$, so
$\partial_i\mathsf{c}_j=(t-s)\mathcal{D}_{u_1}\vartheta(u_2)$; insert this into Lemma~\ref{lem:oddO}. For a kernel vector every row vanishes, in every shift,
so the bracket vanishes for all $x$ with distinct coordinates; it involves only $p_k$ with $k\le m$, so by the independence it vanishes as a
polynomial ($\mathbb{C}[s,t,u_1,u_2,p_1,p_2,\dots]$ is a domain). $\vartheta_w$ is shift invariant by Lemma~\ref{lem:cocycle}(ii), as $w$ is
(Lemma~\ref{lem:Pproj}), and lies in $\mathrm{TR}$ by Lemma~\ref{lem:cocycle}(iii).
\end{proof}

\emph{Solving $(\star)$.} Let $\beta:=\kappa/2$,
\[
\mathbf{E}(\tau):=\exp\Bigl(-\beta\sum_{k\ge1}\frac{p_k\tau^k}k\Bigr)=\sum_{k\ge0}\mathbf{E}_k\tau^k,\qquad
\mathbf{R}_k:=[\tau^k]\,\mathbf{E}(\tau)\prod_{y\in\{s,t,v\}}(1-y\tau)^{-1},
\]
so $\mathbf{E}_0=1$ and $\mathbf{R}_k(0,0,0)=\mathbf{E}_k$ ($\mathbf{R}_k$ is the complete symmetric function $h_k$ of the formal alphabet
$\{s,t,v\}-\beta\{x_1,\dots,x_n\}$). Let $\mathcal{D}^{[r]}:=(r+1)\partial/\partial p_{r+1}$, so that $\mathcal{D}_u=\sum_{r\ge0}u^r\mathcal{D}^{[r]}$; then
$\mathcal{D}^{[r]}\mathbf{E}(\tau)=-\beta\tau^{r+1}\mathbf{E}(\tau)$, so $\mathcal{D}^{[r]}\mathbf{E}_k=-\beta\mathbf{E}_{k-r-1}$. For $\beta\ne0$,
$\mathbf{E}_k=-(\beta/k)p_k+(\text{a polynomial in }p_1,\dots,p_{k-1})$, so the $\mathbf{E}_k$ are algebraically independent generators of
$\mathbb{C}[p_1,p_2,\dots]$.

\begin{lemma}\label{lem:Hdet}
Let $\kappa\ne0$ and let $\vartheta$ be symmetric and solve \eqref{eq:star}. Then $\vartheta$ is determined by $f_\circ:=\vartheta(0,0,0)$. Moreover
$f(v):=\vartheta(0,0,v)=\sum_if_iv^i$ satisfies $f_0=f_\circ$ and
\[
\kappa f_{r+r'+1}+\mathcal{D}^{[r]}f_{r'}+\mathcal{D}^{[r']}f_r=0\qquad(r,r'\ge0).\tag{$\star_1$}\label{eq:starone}
\]
\end{lemma}

\begin{proof}
Write $\vartheta(s,t,v)=\sum_i\vartheta_i(s,t)v^i$. As $\vartheta[u_1,u_2]=\sum_{r,r'}\vartheta_{r+r'+1}u_1^ru_2^{r'}$, the coefficient of $u_1^ru_2^{r'}$ in
\eqref{eq:star} is $\kappa\vartheta_{r+r'+1}+\mathcal{D}^{[r]}\vartheta_{r'}+\mathcal{D}^{[r']}\vartheta_r=0$; at $s=t=0$ this is \eqref{eq:starone}. At $r'=0$ it
gives $\vartheta_{r+1}=-(\mathcal{D}^{[r]}\vartheta_0+\mathcal{D}^{[0]}\vartheta_r)/\kappa$ (the $\mathcal{D}^{[r]}$ do not act on $s$, $t$), so
$\vartheta(s,t,\cdot)$ is determined by $\vartheta(s,t,0)$. If $f_\circ=0$, then $\vartheta(0,0,\cdot)=0$; by symmetry $\vartheta(0,y,0)=\vartheta(0,0,y)=0$, so
$\vartheta(0,y,\cdot)=0$; by symmetry again $\vartheta(s,y,0)=\vartheta(0,y,s)=0$, so $\vartheta=0$. The claim follows by linearity.
\end{proof}

Let $\mathrm{Sol}_m$ be the set of the $f_\circ\in\mathbb{C}[p_1,p_2,\dots]$ of weighted degree $m$ for which the $f_i$ defined by \eqref{eq:starone} with
$r'=0$ satisfy all of \eqref{eq:starone}.

\begin{lemma}\label{lem:Hprod}
Call a polynomial $f(v)$ an \emph{$\mathbf{R}$-function} if $\mathcal{D}_{u_1}f(u_2)=-\beta f[u_1,u_2]$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\mathbf{R}_k$ (in the third slot, with $s$, $t$ as parameters) and $\sum_i\mathbf{E}_{k-i}v^i$ are $\mathbf{R}$-functions.
\item If $f$ and $g$ are $\mathbf{R}$-functions, then $fg$ solves \eqref{eq:star} at $\kappa=2\beta$.
\end{enumerate}
So each $\mathbf{R}_p\mathbf{R}_q$ is a symmetric solution of \eqref{eq:star} in $\mathrm{TR}$, and $\mathbf{E}_p\mathbf{E}_q\in\mathrm{Sol}_{p+q}$.
\end{lemma}

\begin{proof}
(i) $\mathcal{D}_{u_1}\mathbf{E}(\tau)=-\beta\tau\mathbf{E}(\tau)/(1-u_1\tau)$, so
$\mathcal{D}_{u_1}\bigl[\mathbf{E}(\tau)/(1-u_2\tau)\bigr]=-\beta\tau\mathbf{E}(\tau)/((1-u_1\tau)(1-u_2\tau))=-\beta\bigl[\mathbf{E}(\tau)/(1-v\tau)\bigr][u_1,u_2]$;
take the coefficient of $\tau^k$ (times $(1-s\tau)^{-1}(1-t\tau)^{-1}$ for $\mathbf{R}_k$).
(ii) $(fg)[u_1,u_2]=f(u_1)g[u_1,u_2]+g(u_2)f[u_1,u_2]$, so $2\beta(fg)[u_1,u_2]+\mathcal{D}_{u_1}(fg)(u_2)+\mathcal{D}_{u_2}(fg)(u_1)$ is
\begin{multline*}
\beta g[u_1,u_2](f(u_1)-f(u_2))-\beta f[u_1,u_2](g(u_1)-g(u_2))\\
=\beta(u_1-u_2)\bigl(g[u_1,u_2]f[u_1,u_2]-f[u_1,u_2]g[u_1,u_2]\bigr)=0.
\end{multline*}
Finally, $\mathbf{R}_p\mathbf{R}_q=\sum_{i,j}\mathbf{E}_i\mathbf{E}_jh_{p-i}h_{q-j}(s,t,v)$, and each $h_{p'}h_{q'}$ is a sum of Schur polynomials with at most two
rows (Pieri); and at $s=t=0$, $\mathbf{R}_k$ becomes $\sum_i\mathbf{E}_{k-i}v^i$.
\end{proof}

\begin{theorem}\label{thm:Hone}
For $\beta\ne0$, $\mathrm{Sol}_m$ is spanned by the $\mathbf{E}_p\mathbf{E}_{m-p}$, $0\le p\le m/2$.
\end{theorem}

\begin{proof}
Identify $\mathbb{C}[p_1,p_2,\dots]$ with the ring $\Lambda$ of symmetric functions by $\mathbf{E}_k\mapsto h_k$, an algebra isomorphism. Then $\mathcal{D}^{[r]}$
is the derivation with $\mathcal{D}^{[r]}h_k=-\beta h_{k-r-1}$, so $\mathcal{D}^{[r]}=-\beta\pi_{r+1}^\perp$, where the $\pi_j$ are the power sums of $\Lambda$
and $\pi_j^\perp=j\,\partial/\partial\pi_j$ is the adjoint of the multiplication by $\pi_j$ for the Hall inner product, with $\pi_j^\perp h_k=h_{k-j}$
\cite[I, \S5, Ex.~3]{Ma95}. With $\kappa=2\beta$, \eqref{eq:starone} becomes free of $\beta$: $2f_{r+r'+1}=\pi_{r+1}^\perp f_{r'}+\pi_{r'+1}^\perp f_r$. The
equations with $r'=0$ give $f_r=q_r^\perp f_\circ$ with $q_0=1$ and $q_{r+1}=(\pi_1q_r+\pi_{r+1})/2$ (as $(fg)^\perp=f^\perp g^\perp$); the generating
function is $\sum_rq_rv^r=(2+\Pi(v))/(2-\pi_1v)$, $\Pi(v):=\sum_{j\ge1}\pi_jv^j$. The other equations are $g_{r,r'}^\perp f_\circ=0$ ($r,r'\ge1$) with
$g_{r,r'}:=2q_{r+r'+1}-\pi_{r+1}q_{r'}-\pi_{r'+1}q_r$; so $\mathrm{Sol}_m=(J_g)_m^\perp$ for the Hall inner product, where $J_g$ is the ideal generated by
the $g_{r,r'}$. Let $I_{\ge3}:=(e_3,e_4,\dots)$, which is spanned by the $s_\lambda$ with $\ell(\lambda)\ge3$, so that $I_{\ge3}^\perp$ is spanned by the
$s_\lambda$ with $\ell(\lambda)\le2$, that is, by the $h_ph_q$ (\cite[I, \S\S2--3]{Ma95}: $s_\lambda(x_1,x_2)=0$ if and only if $\ell(\lambda)\ge3$; the
Jacobi--Trudi formula $s_{(p,q)}=h_ph_q-h_{p+1}h_{q-1}$ \cite[I, (3.4)]{Ma95}; the $s_\lambda$ are orthonormal \cite[I, (4.8)]{Ma95}).

(a) $J_g\subseteq I_{\ge3}$: by Lemma~\ref{lem:Hprod}, every $h_ph_q$ ($=\mathbf{E}_p\mathbf{E}_q$) lies in $J_g^\perp$, so $(I_{\ge3})_m^\perp\subseteq(J_g)_m^\perp$
for every $m$; the Hall inner product is non-degenerate on each $\Lambda_m$, so $(J_g)_m\subseteq(I_{\ge3})_m$.

(b) $I_{\ge3}\subseteq J_g$: we show $e_k\in J_g$ by induction on $k\ge3$. The element $g:=g_{1,k-2}$ has degree $k$ and lies in $I_{\ge3}$ by (a), so in
$\mathbb{C}[e_1,e_2,\dots]$ each of its monomials contains some $e_j$ with $j\ge3$: $g=c\,e_k+(\text{terms with a factor }e_j,\ 3\le j<k)$, and these terms
lie in $J_g$ by induction. In the power-sum expansion, the coefficient of $\pi_k$ in $g$ is that in $2q_k$, which is $1$ ($\pi_1q_{k-1}$, $\pi_2q_{k-2}$ and
$\pi_{k-1}q_1=\pi_{k-1}\pi_1$ are products), the coefficient of $\pi_k$ in $e_k$ is $(-1)^{k-1}/k$, and a product of at least two $e_j$ has no $\pi_k$. So
$c=(-1)^{k-1}k\ne0$, and $e_k\in J_g$. (For $k=3$, $g_{1,1}=3e_3$.)

Hence $J_g=I_{\ge3}$, and $\mathrm{Sol}_m=(I_{\ge3})_m^\perp$ is spanned by the $h_ph_{m-p}$, that is, by the $\mathbf{E}_p\mathbf{E}_{m-p}$. (The single condition
$e_3^\perp f_\circ=0$ is not enough for $m\ge4$: it holds for $s_{211}-s_{1111}$.)
\end{proof}

\begin{theorem}\label{thm:Hsol}
Let $\kappa\ne0$, $\beta=\kappa/2$, $\xi:=n\kappa$ and $m\ge1$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item The symmetric solutions of \eqref{eq:star} of weighted degree $m$ are exactly the $\sum_{p\le m/2}c_p\mathbf{R}_p\mathbf{R}_{m-p}$ ($c_p\in\mathbb{C}$).
\item Such a solution is shift invariant if and only if $c=(c_p)\in\ker\mathbf{B}(\xi)$, where, with $d_i:=m+2-i-\xi/2$ and $d'_i:=i+3-\xi/2$, the matrix
$\mathbf{B}(\xi)$ is upper bidiagonal with the rows $d_ic_i+d'_ic_{i+1}=0$ ($0\le i\le\lfloor(m-1)/2\rfloor$), except that for even $m$ the last row
($i=m/2-1$) is $d_ic_i+2d'_ic_{m/2}=0$, and for odd $m$ the last row ($i=(m-1)/2$) is $d_ic_i=0$.
\item For even $m$, $\dim\ker\mathbf{B}(\xi)=1$ for every $\xi$. For odd $m$, $\dim\ker\mathbf{B}(\xi)=1$ if $\xi\in\{a+3,a+5,\dots,2a\}$, where $a:=m+2$, and
$\ker\mathbf{B}(\xi)=0$ otherwise. At $\xi=2a$ the kernel is spanned by $c=(1,0,\dots,0)$: the solution is $\mathbf{R}_{a-2}$, with $\beta=a/n$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) $f_\circ=\vartheta(0,0,0)$ lies in $\mathrm{Sol}_m$ (Lemma~\ref{lem:Hdet}), so $f_\circ=\sum_pc_p\mathbf{E}_p\mathbf{E}_{m-p}$ by Theorem~\ref{thm:Hone}. Then
$\vartheta':=\sum_pc_p\mathbf{R}_p\mathbf{R}_{m-p}$ is a symmetric solution (Lemma~\ref{lem:Hprod}) with $\vartheta'(0,0,0)=f_\circ$, so $\vartheta=\vartheta'$ by
Lemma~\ref{lem:Hdet}. Conversely, each $\mathbf{R}_p\mathbf{R}_{m-p}$ is a solution.
(ii) $\mathbb{T}$ is a derivation, and $\mathbb{T}\mathbf{R}_k=(k+2-n\beta)\mathbf{R}_{k-1}$: with $W(\tau):=\prod_{y\in\{s,t,v\}}(1-y\tau)^{-1}$,
$(\partial_s+\partial_t+\partial_v)W=3\tau W+\tau^2W'$ and $\mathbb{T}_p\mathbf{E}=-n\beta\tau\mathbf{E}+\tau^2\mathbf{E}'$ (as $\tau\mathbf{E}'=-\beta\sum_kp_k\tau^k\mathbf{E}$
and $p_0=n$), so $\mathbb{T}(W\mathbf{E})=(3-n\beta)\tau W\mathbf{E}+\tau^2(W\mathbf{E})'$; take the coefficient of $\tau^k$. Hence
\[
\mathbb{T}\Bigl(\sum_pc_p\mathbf{R}_p\mathbf{R}_{m-p}\Bigr)=\sum_pc_p\bigl[(p+2-\tfrac\xi2)\mathbf{R}_{p-1}\mathbf{R}_{m-p}+(m-p+2-\tfrac\xi2)\mathbf{R}_p\mathbf{R}_{m-p-1}\bigr].
\]
The $\mathbf{R}_i\mathbf{R}_{m-1-i}$ ($i\le(m-1)/2$) are linearly independent (their values at $s=t=v=0$ are the independent $\mathbf{E}_i\mathbf{E}_{m-1-i}$),
and collecting their coefficients gives $\mathbf{B}(\xi)c$; for even $m$, $p=m/2$ gives the doubled entry.
(iii) For odd $m$, $\mathbf{B}(\xi)$ is square with determinant $\prod_id_i$, which vanishes if and only if $\xi/2=m+2-i$ for some $i$, that is,
$\xi\in\{2a,2a-2,\dots,a+3\}$. There exactly one $d_i$ vanishes and no $d'_j$ does (the roots of the $d'_j$ are $\xi/2=j+3\le(m+3)/2$, those of the
$d_i$ are $\xi/2\ge(m+5)/2$), so the kernel is $1$-dimensional. For even $m$, $\mathbf{B}(\xi)$ has $m/2$ rows and $m/2+1$ columns, and its maximal
minors are $\pm\prod_{i<j}d_i\prod_{i\ge j}\bar d'_i$ ($0\le j\le m/2$), where $\bar d'_i:=d'_i$ for $i<m/2-1$ and $\bar d'_{m/2-1}:=2d'_{m/2-1}$; the roots of
the $d_i$ ($\xi/2\in[m/2+3,m+2]$) and of the $\bar d'_i$ ($\xi/2\in[3,m/2+2]$) are disjoint, so some maximal minor is nonzero at every $\xi$. At
$\xi/2=m+2$, $d_0=0$, and the rows force $c_1=c_2=\dots=0$, as $d'_i=i+1-m\ne0$ for $i+1\le m/2$.
\end{proof}

\begin{lemma}[$\kappa=0$]\label{lem:Hzero}
Let $\vartheta$ be symmetric and solve \eqref{eq:star} at $\kappa=0$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\vartheta$ does not involve the $p_k$.
\item If moreover $\vartheta\in\mathrm{TR}$, then $\vartheta$ is shift invariant if and only if $\vartheta=\sum_pc_ph_ph_{m-p}(s,t,v)$ with
$c\in\ker\mathbf{B}(0)$; so these solutions form a space of dimension $0$ for odd $m$ and $1$ for even $m$. (At $\beta=0$, $\mathbf{R}_k=h_k(s,t,v)$.)
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $\Gamma(y_0;y_1,y_2,y_3):=\mathcal{D}_{y_0}\vartheta(y_1,y_2,y_3)$ is symmetric in $y_1,y_2,y_3$ and, by \eqref{eq:star}, changes sign under
$y_0\leftrightarrow y_3$. So $(0\,1)=(1\,3)(0\,3)(1\,3)$ acts by $-1$, and $(1\,3)=(0\,1)(0\,3)(0\,1)$ acts by $(-1)^3=-1$, but also by $+1$; so $\Gamma=0$.
Its coefficient of $y_0^{k-1}$ is $k\,\partial\vartheta/\partial p_k=0$.
(ii) By (i), $\vartheta$ lies in the span of the $s_\lambda(s,t,v)$ with $\ell(\lambda)\le2$, which is the span of the $h_ph_{m-p}(s,t,v)$ (Jacobi--Trudi;
these are linearly independent in three variables). On it $\mathbb{T}=\partial_s+\partial_t+\partial_v$, and $\mathbb{T}h_k=(k+2)h_{k-1}$ (the computation in the
proof of Theorem~\ref{thm:Hsol}(ii) at $\beta=0$), so $\mathbb{T}(\sum_pc_ph_ph_{m-p})=0$ is $\mathbf{B}(0)c=0$. At $\xi=0$ all $d_i=m+2-i$ and $d'_i=i+3$ are
positive: for odd $m$, $\det\mathbf{B}(0)\ne0$; for even $m$, the rank is $m/2$ (the minor $\prod_i\bar d'_i\ne0$).
\end{proof}

For $\xi$ with $\ker\mathbf{B}(\xi)\ne0$ let $\vartheta_\xi:=\sum_pc_p\mathbf{R}_p\mathbf{R}_{m-p}$, with $c$ spanning $\ker\mathbf{B}(\xi)$ and $\beta=\xi/(2n)$ (at
$\xi=0$: $\vartheta_0=\sum_pc_ph_ph_{m-p}(s,t,v)$, Lemma~\ref{lem:Hzero}), and $w_\xi:=(-st\,\vartheta_\xi(s,t,0))^\perp$.

\begin{theorem}[the odd rows]\label{thm:oddrows}
Let $a\ge3$, $n\ge a+6$, $\kappa\in\mathbb{C}$, $\xi:=n\kappa$ and $\mu:=\xi-a$.
\begin{enumerate}[label=(\arabic*),leftmargin=*]
\item If $\ker\mathbf{B}(\xi)\ne0$, then $0\ne w_\xi\in\mathrm{Sym}_a^\perp$ and $\vartheta_{w_\xi}=\vartheta_\xi$.
\item Let $\varphi$ be a kernel vector at $\kappa$ with $\mu\ne0$, with data $(\mathsf{F},\mathsf{G})$. If $\ker\mathbf{B}(\xi)=0$ (possible only for odd $a$
and $\xi\notin\{a+3,a+5,\dots,2a\}$; for odd $a$ this includes $\kappa=0$), then $\varphi=0$. Otherwise $\mathsf{F}^\perp=c\,w_\xi$ for a number $c$,
and $\mu(a+1)(\mathsf{F},\mathsf{G})=c\,v'(\mu,w_\xi)$.
\item So the conclusion of Conjecture~\ref{conj:L2} holds at $(a,n)$, for every $\kappa$, if the following holds:
\begin{enumerate}[label=(H2),leftmargin=*]
\item for every $\xi$ with $\ker\mathbf{B}(\xi)\ne0$, $\mu=\xi-a\notin\{0,3\}$ and $\xi\ne\pm2n$, some generic order-one row $\Psi_{pq}(e_i,e_j)$ is not $0$
on the data $v'(\mu,w_\xi)$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $\vartheta_\xi\in\mathrm{TR}$ (Lemma~\ref{lem:Hprod}; Lemma~\ref{lem:Hzero} at $\xi=0$), and it is shift invariant by Theorem~\ref{thm:Hsol}(ii)
(Lemma~\ref{lem:Hzero}(ii) at $\xi=0$); apply Lemma~\ref{lem:cocycle}(iv). $w_\xi\ne0$ as $\vartheta_\xi\ne0$.
(2) By Corollary~\ref{cor:star}, $\vartheta_{\mathsf{F}^\perp}$ is a shift invariant solution of \eqref{eq:star} in $\mathrm{TR}$, so by Theorem~\ref{thm:Hsol}
($\kappa\ne0$) or Lemma~\ref{lem:Hzero} ($\kappa=0$) it is $c\,\vartheta_\xi$, or $0$ if $\ker\mathbf{B}(\xi)=0$. By Lemma~\ref{lem:cocycle}(i) (injectivity on
$\ker\operatorname{pr}$) and (1), $\mathsf{F}^\perp=c\,w_\xi$, or $0$; now apply Corollary~\ref{cor:Rline}.
(3) By (2), the data of a kernel vector $\varphi\ne0$ at such a $\kappa$ are a nonzero multiple of $v'(\mu,w_\xi)$; every row is linear in the data and
vanishes on them.
\end{proof}

\begin{corollary}\label{cor:oddrows}
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For odd $a\ge3$ and $n\ge a+6$, every eigenvalue $\kappa$ of the pencil on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ has $\mu\in\{0\}\cup\{3,5,\dots,a\}$;
so $n\kappa\in\mathbb{Z}$, and $\kappa=0,2,-2$ are not eigenvalues.
\item For every $a\ge3$ and $n\ge a+6$, the eigenspace of each $\kappa$ with $\mu\ne0$ has dimension at most $1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) If $\mu\ne0$ and $\varphi\ne0$ is a kernel vector, Theorem~\ref{thm:oddrows}(2) gives $\ker\mathbf{B}(\xi)\ne0$, that is, $\xi\in\{a+3,a+5,\dots,2a\}$
(Theorem~\ref{thm:Hsol}(iii); for odd $a$ this excludes $\xi=0$, Lemma~\ref{lem:Hzero}); so $\mu=\xi-a\in\{3,5,\dots,a\}$. The value $\kappa=0$ has
$\mu=-a\ne0$ and $\xi=0$, which is not in the list; $\kappa=\pm2$ has $\xi=\pm2n$, never in $\{a+3,\dots,2a\}$, as $2n\ge2a+12$.
(ii) $\varphi\mapsto\mathsf{F}^\perp$ is linear and injective on the kernel at $\kappa$ (Corollary~\ref{cor:Rline}), and its image lies in the line
$\mathbb{C}w_\xi$ (Theorem~\ref{thm:oddrows}(2)).
\end{proof}

\begin{remark}\label{rem:oddrows}
(1) At $a=3$, $\ker\mathbf{B}(\xi)\ne0$ only at $\xi=6$ ($\mu=3$), so Theorem~\ref{thm:oddrows} gives the conclusion of Conjecture~\ref{conj:L2} at $a=3$
for $n\ge9$ with nothing more, consistent with Theorem~\ref{thm:secondlayer} ($n\ge4$). For odd $a\ge5$, (H2) is needed only at the $(a-3)/2$ values
$\xi=a+5,\dots,2a$ ($\mu=5,7,\dots,a$); for even $a$, on the line $v'(\xi-a,w_\xi)$ for every $\xi\notin\{a,a+3,\pm2n\}$, $\xi=0$ included. At $\mu=3$
($\xi=a+3$) the line exists for every $a$; this is an allowed value. Subsection~\ref{subsec:Ltwostable} proves (H2).

(2) The kernel vectors. For odd $m$ and the root $\xi/2=m+2-i_0$: $c_{j+1}/c_j=(i_0-j)/(m-1-i_0-j)$ for $j<i_0$, and $c_j=0$ for $j>i_0$; $i_0=0$ gives
$\mathbf{R}_m$, and $i_0=1$ gives $(m-2)\mathbf{R}_m+\mathbf{R}_1\mathbf{R}_{m-1}$. For even $m$: $c_j=(-1)^j\prod_{i<j}d_i\prod_{i\ge j}\bar d'_i$ ($0\le j\le m/2$),
nonzero at every $\xi$ by the proof of Theorem~\ref{thm:Hsol}(iii); the recursion $c_{j+1}=-d_jc_j/\bar d'_j$ would divide by $0$ at
$\xi\in\{6,8,\dots,a+2\}$. For example, $m=2$ gives $2(\xi-6)\mathbf{R}_2+(8-\xi)\mathbf{R}_1^2$, and $m=4$ gives
$c\propto\bigl(2(\xi-8)(\xi-6),\,-2(\xi-12)(\xi-8),\,(\xi-12)(\xi-10)\bigr)$.

(3) Remark~\ref{rem:topblock}(2) and (4) leave open how $\kappa$ is pinned, and the case $\kappa=0$. Theorem~\ref{thm:oddrows} decides the reduction for
$n\ge a+6$, $\kappa=0$ included, by a route different from Corollary~\ref{cor:linkred}: the odd rows, Lemma~\ref{lem:elim} and the relations
$\mathsf{G}\mathbf{1}=0$, $\mathsf{G}x=0$. The symmetry of $\vartheta_{\mathsf{F}}$ and the bialternant step of Lemma~\ref{lem:cocycle} are those of
Lemma~\ref{lem:toptools}(b); new are (i), the converse in (iii), and (iv). The computed cases of Conjecture~\ref{conj:L2} in
Remark~\ref{rem:secondlayer}(4) at $a=5,6$ lie in the range $n\ge a+6$, and so does the case $a=4$ for $n\ge10$. At $s=n$ this range is depth at most $n-6$, inside Theorem~\ref{thm:Bdepth} (depth at
most $n-1$): there is no new bound on $d(n)$. We do not treat $n<a+6$.

(4) The odd rows see only $\xi=n\kappa$: multiplying the part of $\vartheta$ of degree $e$ in the $p_k$ by $\lambda^e$ maps the shift invariant
solutions of \eqref{eq:star} at $(\kappa,n)$ to those at $(\lambda\kappa,n/\lambda)$ (not used). We do not use, and do not prove, that the data of
$\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ are all the pairs with \eqref{eq:Cone} and \eqref{eq:Ctwo}; for $a\le10$ the dimensions agree with this exactly
when $n\ge a+1$ (a computation of characters).

(5) (Computations, not used.) Theorem~\ref{thm:Hone} was checked for $m\le8$ at several values of $\beta$ (all monomials as unknowns), and every vector
of $\ker\mathbf{B}(\xi)$ is shift invariant for $a=4,\dots,7$. A solver of \eqref{eq:star} at $n=97$ ($a=3,\dots,8$) and $n=101$ ($a=4,\dots,7$) finds the kernel exactly at
$\xi\in\{6\}$, $\{8,10\}$, $\{10,12,14\}$ for $a=3,5,7$, and of dimension $1$ at every $\xi$ for $a=4,6,8$; the odd rows on a basis of
$\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ have a kernel of dimension exactly $1$ at every $\kappa$ tried for $a=4,6$, and a nonzero kernel only at $\mu=3,5$
for $a=5$; and at $\kappa=0$ the kernel of the pencil is $0$ for $a=4,\dots,10$ and $n=a+2,\dots,a+4$. Lemma~\ref{lem:oddO} was checked on random data at
$a=3,4,5$; Theorem~\ref{thm:Hsol}(i) by brute force over all symmetric $\vartheta$ (not only two-row ones) for $m\le6$; and Lemma~\ref{lem:cocycle}(iii),
the shift invariance of $w_\xi$, $\vartheta_{w_\xi}=\vartheta_\xi$ and the vanishing of the odd part of the full row on $v'(\mu,w_\xi)$ for $a=3,\dots,7$, by
separate, independently written programs (in the ancillary files).
\end{remark}

\subsection{Conjecture~\ref{conj:L2} for $n\ge a+6$}\label{subsec:Ltwostable}
In this subsection $F=\mathbb{C}$, $b=2$, $a\ge3$ and $n\ge a+6$, and we keep the notation of Subsection~\ref{subsec:oddrows}. We prove (H2)
(Theorem~\ref{thm:Htwo}), and so, with Theorem~\ref{thm:oddrows}, the conclusion of Conjecture~\ref{conj:L2} for every $a\ge3$, every $n\ge a+6$ and every
$\kappa$ (Theorem~\ref{thm:Ltwostable}). For $f\in\Lambda$ let $f[\mathbf{R}]$ be its image under the algebra map $h_k\mapsto\mathbf{R}_k$; so
$\vartheta_\xi=f_\xi[\mathbf{R}]$ with $f_\xi:=\sum_pc_ph_ph_{m-p}$, a symmetric function with at most two rows. One coefficient of one generic order-one row on
the line $v'(\mu,w_\xi)$ is computed in closed form (Theorem~\ref{thm:Lprobe}): it is $(u_2-u_1)\mu(a+1)(1-\beta^2)/3$ times $(\mathbb{L}f_\xi)(u_1,u_2)$, where
$\mathbb{L}:=(h_2-3e_2)^\perp$; and $\mathbb{L}f_\xi\ne0$ unless $\mu=3$ (Lemma~\ref{lem:Vzero}).

\emph{The row.} Let $\Lambda(s,s';t)=\mathcal{D}_t\mathsf{F}(s,s')-\mathsf{G}[s,s';t]+C(s,s';t)$ as in Subsection~\ref{subsec:mirror}, where
$\mathsf{G}[s,s';t]:=(\mathsf{G}(s,t)-\mathsf{G}(s',t))/(s-s')$ and $C(s,s';t)=(s'-s)\vartheta_{\mathsf{F}}(s,s',t)$ (Lemma~\ref{lem:cocycle}). With $y:=x_p$,
$y':=x_q$, $u_1:=x_i$, $u_2:=x_j$, the generic order-one row \eqref{eq:topP}, written in the coordinates and the raw power sums, is
\[
\mathsf{P}=\kappa\bigl(\Lambda(y,y';u_2)-\Lambda(y,y';u_1)\bigr)-(u_1-y)\nabla(u_1;u_2)+(u_2-y)\nabla(u_2;u_1)-\bigl(\mathcal{D}_{u_1}\mathsf{G}(y',u_2)-\mathcal{D}_{u_2}\mathsf{G}(y',u_1)\bigr),
\]
with $\nabla(u_1;u_2):=\mathcal{D}_{u_1}\Lambda(y,y';u_2)+\Lambda_{[2]}-\Lambda_{[1]}$, $\Lambda_{[2]}:=(\Lambda(y,y';u_2)-\Lambda(y,u_1;u_2))/(y'-u_1)$ and
$\Lambda_{[1]}:=(\Lambda(y,y';u_2)-\Lambda(u_1,y';u_2))/(y-u_1)$. (The shift $c=-x_p$ only rewrites the explicit coefficients, which is legitimate for every
$c$, as $\mathsf{F}$, $\mathsf{G}$ and all their derivatives are shift invariant.)

\emph{The probe.} On $v'(\mu,w_\xi)$ every $p_k$ in $\mathsf{P}$ has $k\le a$: the data have weighted degree $a$, $\langle\cdot\rangle_u$ keeps the weight,
the only term with $p_{a+1}$ in $\mathfrak{h}_{\mathsf{F}}(v)$ is constant in $v$ and so is removed by the divided difference $\mathfrak{h}_{\mathsf{F}}[s,t]$,
and $\mathcal{D}$ removes power sums. So $\mathsf{P}$ is a polynomial in $y,y',u_1,u_2,p_1,\dots,p_a$, which are algebraically independent, and it vanishes
for all $x$ only if it vanishes as a polynomial. We put $p_k=0$ ($k\ge1$; $p_0=n$ is kept) and $y'=0$, and take the coefficients $[y^k]$ ($k=0,1,2$); a
subscript $0$, as in $[\,\cdot\,]_0$, marks the value at $p=0$. If $[y^2]\mathsf{P}\ne0$, then $\mathsf{P}\ne0$. At $p=0$, $\langle f(u)\rangle_u=nf(0)$, and
$\mathcal{D}_V\langle f(u)\rangle_u=f'(V)$ for $f$ free of the $p_k$.

\emph{Two parts.} The row is linear in the data, so $\mathsf{P}[v'(\mu,w)]=\mathsf{P}[g[s,t],-2nw]+M\,\mathsf{P}[w,0]$ with $M:=\mu(a+1)$.
\emph{Part 1} (the data $(g[s,t],\mathsf{G})$, $\mathsf{G}:=-2nw$): $\vartheta_{g[s,t]}=0$ (Lemma~\ref{lem:cocycle}(i)), so $C=0$ and
$\Lambda(s,s';t)=\mathsf{k}_t[s,s']$ with $\mathsf{k}_t(x):=\mathcal{D}_tg(x)-\mathsf{G}(x,t)$. Then $\Lambda_{[2]}$ and $\Lambda_{[1]}$ are both $\mathsf{k}_{u_2}[y,y',u_1]$ (second
divided differences are symmetric), so $\nabla(u_1;u_2)=(\mathcal{D}_{u_1}\mathsf{k}_{u_2})[y,y']$ and
\begin{multline*}
\mathsf{P}=\kappa(\mathsf{k}_{u_2}-\mathsf{k}_{u_1})[y,y']-(u_1-y)(\mathcal{D}_{u_1}\mathsf{k}_{u_2})[y,y']+(u_2-y)(\mathcal{D}_{u_2}\mathsf{k}_{u_1})[y,y']\\
-\mathcal{D}_{u_1}\mathsf{G}(y',u_2)+\mathcal{D}_{u_2}\mathsf{G}(y',u_1).
\end{multline*}
At $y'=0$, $[y^k]q[y,0]=[x^{k+1}]q(x)$ for a polynomial $q$, and $g(x)=\int_0^xg'$; so with $\eta_k$ symmetric in $u_1,u_2$,
\begin{gather*}
\gamma_k(W):=[s^k][\mathcal{D}_Wg'(s)]_0,\qquad\eta_k:=[s^k][\mathcal{D}_{u_1}\mathcal{D}_{u_2}g'(s)]_0,\\
\rho_j(V;W):=[x^j][\mathcal{D}_Vw(x,W)]_0,\qquad\omega_j(W):=[x^j][w(x,W)]_0,
\end{gather*}
\begin{multline*}
[y^k]\,\text{Part 1}=\frac{\kappa}{k+1}\bigl(\gamma_k(u_2)-\gamma_k(u_1)\bigr)+2n\kappa\bigl(\omega_{k+1}(u_2)-\omega_{k+1}(u_1)\bigr)+\frac{(u_2-u_1)\eta_k}{k+1}\\
+2n\bigl\{u_2\rho_{k+1}(u_2;u_1)-u_1\rho_{k+1}(u_1;u_2)+\rho_k(u_1;u_2)-\rho_k(u_2;u_1)\bigr\}.
\end{multline*}
For $k\ge1$ the pair $\rho_k(u_1;u_2)-\rho_k(u_2;u_1)$ comes from the terms $y\,(\mathcal{D}_{u_1}\mathsf{k}_{u_2})[y,0]$ and $y\,(\mathcal{D}_{u_2}\mathsf{k}_{u_1})[y,0]$; at $k=0$ it is exactly the $\mathsf{G}$-term
$-\mathcal{D}_{u_1}\mathsf{G}(0,u_2)+\mathcal{D}_{u_2}\mathsf{G}(0,u_1)$. \emph{Part 2} (the data $(w,0)$): $\Lambda(s,s';t)=\mathcal{D}_tw(s,s')+(s'-s)\vartheta(s,s',t)$
with $\vartheta=\vartheta_w=\vartheta_\xi$ (Lemma~\ref{lem:cocycle}(i), (iv)). At $y'=0$, $\nabla(u_1;u_2)=\mathcal{D}_{u_1}\Lambda(y,0;u_2)-J$ with
$J:=[\Lambda(y,0;u_2)-\Lambda(y,u_1;u_2)]/u_1+[\Lambda(y,0;u_2)-\Lambda(u_1,0;u_2)]/(y-u_1)$, and
$\mathsf{P}[w,0]=\kappa(\Lambda(y,0;u_2)-\Lambda(y,0;u_1))-(u_1-y)\nabla(u_1;u_2)+(u_2-y)\nabla(u_2;u_1)$.

\emph{Seeds.} Let $\mathfrak{A}$ be a finite set of letters, $U(y):=\prod_{z\in\mathfrak{A}}(1-yz)^{-1}=\sum_kU_ky^k$ ($U_0=1$), $K:=\prod_{z\in\mathfrak{A}}\mathbf{E}(z)$,
and take as $\vartheta$ the seed $U(s)U(t)U(v)K$. Then $\mathcal{D}_VK=-\beta\ell_VK$ with $\ell_V:=U'(V)/U(V)$ (as $\mathcal{D}_V\mathbf{E}(z)=-\beta z\mathbf{E}(z)/(1-Vz)$),
$\mathcal{D}_{u_1}\mathcal{D}_{u_2}K=\beta^2\ell_{u_1}\ell_{u_2}K$, and $K=1$ at $p=0$. Put $\alpha_V:=(VU(V))'$, $\varepsilon_V:=(V^2U(V))'$,
$\Psi^U_j(s,t):=(v^jU(v))[s,t]$, $U_{\ge j}(V):=\sum_{l\ge j}U_lV^{l-j}$ ($U_{\ge0}=U$, $U_{\ge-1}:=VU$), $(U^2)_j:=[y^j]U(y)^2$,
$\hat u_i:=U(u_i)$, $\Delta f:=f(u_2)-f(u_1)$ and $\mathrm{ce}:=\ell_{u_1}\varepsilon_{u_2}+\ell_{u_2}\varepsilon_{u_1}$. With
$\mathsf{m}_j:=\langle u^jU(u)\rangle_u$, $w_{\mathrm{raw}}:=-st\,U(s)U(t)K$ has $\mathfrak{h}_{w_{\mathrm{raw}}}(v)=-K\,vU(v)(v\mathsf{m}_1-\mathsf{m}_2)$, so
\[
w=K\bigl[-st\,U(s)U(t)+\tfrac1n(\mathsf{m}_1\Psi^U_2-\mathsf{m}_2\Psi^U_1)\bigr],\qquad[\mathsf{m}_j]_0=0,\quad\mathcal{D}_V\mathsf{m}_1=\alpha_V,\quad\mathcal{D}_V\mathsf{m}_2=\varepsilon_V.
\]
At $p=0$ ($[s^k]\Psi^U_1(s,W)=U_{\ge k}(W)$, $[s^k]\Psi^U_2(s,W)=U_{\ge k-1}(W)$, $\Psi^U_1(s,0)=U(s)$, $\Psi^U_2(s,0)=sU(s)$, $\Psi^U_j(s,s)=(s^jU)'$):
\begin{gather*}
[w]_0=-st\,U(s)U(t),\qquad[\mathcal{D}_Vw]_0=\beta\ell_V\,st\,U(s)U(t)+\tfrac1n(\Psi^U_2\alpha_V-\Psi^U_1\varepsilon_V),\\
[\mathcal{D}_{u_1}\mathcal{D}_{u_2}w]_0=-\beta^2\ell_{u_1}\ell_{u_2}st\,U(s)U(t)-\tfrac\beta n\bigl[\ell_{u_1}(\Psi^U_2\alpha_{u_2}-\Psi^U_1\varepsilon_{u_2})+\ell_{u_2}(\Psi^U_2\alpha_{u_1}-\Psi^U_1\varepsilon_{u_1})\bigr],\\
[\mathcal{D}_W\langle w(s,u)\rangle_u]_0=-\varepsilon_WU(s),\\
[\mathcal{D}_{u_1}\mathcal{D}_{u_2}\langle w(s,u)\rangle_u]_0=\beta U(s)\,\mathrm{ce}+\tfrac1n\textstyle\sum_{\mathrm{sym}}\bigl[\alpha_{u_2}\partial_{u_1}\Psi^U_2(s,u_1)-\varepsilon_{u_2}\partial_{u_1}\Psi^U_1(s,u_1)\bigr],
\end{gather*}
where $\sum_{\mathrm{sym}}$ adds the same term with $u_1$ and $u_2$ exchanged. With $\alpha_s:=(sU)'(s)$ and $\varepsilon_s:=(s^2U)'(s)$, $g'=2n\langle w(s,u)\rangle_u-Mw(s,s)$
gives
\begin{gather*}
[\mathcal{D}_Wg']_0=-2n\varepsilon_WU(s)-M\bigl[\beta\ell_Ws^2U(s)^2+\tfrac1n(\varepsilon_s\alpha_W-\alpha_s\varepsilon_W)\bigr],\\
[\mathcal{D}_{u_1}\mathcal{D}_{u_2}g']_0=2n\beta U(s)\,\mathrm{ce}+2\textstyle\sum_{\mathrm{sym}}\bigl[\alpha_{u_2}\partial_{u_1}\Psi^U_2(s,u_1)-\varepsilon_{u_2}\partial_{u_1}\Psi^U_1(s,u_1)\bigr]-M[\mathcal{D}_{u_1}\mathcal{D}_{u_2}w]_0(s,s).
\end{gather*}
Hence
\begin{gather*}
\omega_j(W)=-WU(W)U_{j-1},\qquad\rho_j(V;W)=\beta\ell_VWU(W)U_{j-1}+\tfrac1n\bigl(\alpha_VU_{\ge j-1}(W)-\varepsilon_VU_{\ge j}(W)\bigr),\\
\gamma_k=-2nU_k\varepsilon_W-M\beta\ell_W(U^2)_{k-2}-\tfrac Mn(k+1)(U_{k-1}\alpha_W-U_k\varepsilon_W)\qquad(\gamma_0=(M/n-2n)\varepsilon_W),\\
\eta_k=2n\beta U_k\,\mathrm{ce}+2\bigl[\alpha_{u_2}U'_{\ge k-1}(u_1)+\alpha_{u_1}U'_{\ge k-1}(u_2)-\varepsilon_{u_2}U'_{\ge k}(u_1)-\varepsilon_{u_1}U'_{\ge k}(u_2)\bigr]\\
\qquad+M\beta^2\ell_{u_1}\ell_{u_2}(U^2)_{k-2}+\tfrac{M\beta}n(k+1)\bigl[U_{k-1}(\ell_{u_1}\alpha_{u_2}+\ell_{u_2}\alpha_{u_1})-U_k\,\mathrm{ce}\bigr].
\end{gather*}
\emph{Part 2 in closed form.} $[\Lambda(y,0;u_2)]_0=(U(y)/n)(y\alpha_{u_2}-\varepsilon_{u_2})-yU(y)\hat u_2$. The $\frac1n$-parts of $J$ cancel (the coefficients of
$\alpha_{u_2}$ and $\varepsilon_{u_2}$ are $-\Psi^U_1(y,u_1)+\Psi^U_1(y,u_1)$ and $(U(y)-\hat u_1)/(y-u_1)-(U(y)-\hat u_1)/(y-u_1)$), leaving the part
$\beta\ell_{u_2}yU(y)\hat u_1$ of $-J$ from the $\mathcal{D}w$ terms; the $\vartheta$-part $J_\vartheta(u_1;u_2)=\hat u_2\{yU(y)U_{\ge1}(u_1)-U(y)\hat u_1-\Psi^U_1(y,u_1)\}$
gives $(u_1-y)J_\vartheta(u_1;u_2)-(u_2-y)J_\vartheta(u_2;u_1)=(u_2-u_1)\{\hat u_1\hat u_2(U(y)+1)-y^2U(y)V_{12}\}$, where
$V_{12}:=[\hat u_1\hat u_2-\Psi^U_1(u_1,u_2)]/(u_1u_2)$ (using $\hat u_2U_{\ge1}(u_1)-\hat u_1U_{\ge1}(u_2)=(u_2-u_1)V_{12}$). So
\begin{multline*}
\text{Part 2}=\kappa U(y)\bigl\{\tfrac yn\Delta\alpha-\tfrac1n\Delta\varepsilon-y\Delta U\bigr\}+(u_2-u_1)\bigl\{-\tfrac\beta nU(y)\bigl[y(\ell_{u_2}\alpha_{u_1}+\ell_{u_1}\alpha_{u_2})-\mathrm{ce}\bigr]\\
+\beta yU(y)(\ell_{u_1}\hat u_2+\ell_{u_2}\hat u_1)+\hat u_1\hat u_2(U(y)+1)-y^2U(y)V_{12}\bigr\}.
\end{multline*}
\emph{The terms with $M/n$.} They occur in exactly four places: the last terms of $\gamma_k$ and $\eta_k$ (from the $\frac1n$-terms of $w$ inside $-Mw(s,s)$),
and the $\frac1n$-terms of $M\cdot$Part 2 (in its $\kappa$-bracket and in its $\frac\beta n$-bracket). They cancel in two pairs, at every $k$:
$\frac\kappa{k+1}\Delta\gamma_k$ contributes $-\frac{\kappa M}n(U_{k-1}\Delta\alpha-U_k\Delta\varepsilon)$, and $[y^k]$ of $M\kappa U(y)\{\frac yn\Delta\alpha-\frac1n\Delta\varepsilon\}$
contributes the opposite; $(u_2-u_1)\eta_k/(k+1)$ contributes $(u_2-u_1)\frac{M\beta}n[U_{k-1}(\ell_{u_1}\alpha_{u_2}+\ell_{u_2}\alpha_{u_1})-U_k\,\mathrm{ce}]$, and $[y^k]$ of
$-M(u_2-u_1)\frac\beta nU(y)[y(\ell_{u_2}\alpha_{u_1}+\ell_{u_1}\alpha_{u_2})-\mathrm{ce}]$ contributes the opposite. (The $\frac1n$ in $\rho_j$ comes with the factor
$2n$, and the $\frac1n$-parts of $J$ cancel inside Part 2.)

\emph{Assembly.} With $\kappa=2\beta$, Part 1 plus $M\cdot$Part 2 gives, for every $k$,
\begin{multline*}
[y^k]\mathsf{P}=U_k\Bigl\{\Bigl(2-\frac{4n\beta}{k+1}\Bigr)\Delta\varepsilon+\frac{2n\beta}{k+1}(u_2-u_1)\mathrm{ce}-4n\beta\Delta(xU)\\
+2n\beta u_1u_2(\ell_{u_2}\hat u_1-\ell_{u_1}\hat u_2)+M(u_2-u_1)\hat u_1\hat u_2\Bigr\}\\
+U_{k-1}\Bigl\{-2\Delta\alpha+2n\beta(\ell_{u_1}u_2\hat u_2-\ell_{u_2}u_1\hat u_1)+M\beta\bigl[-2\Delta U+(u_2-u_1)(\ell_{u_1}\hat u_2+\ell_{u_2}\hat u_1)\bigr]\Bigr\}\\
+\frac2{k+1}(u_2-u_1)\bigl[\alpha_{u_2}U'_{\ge k-1}(u_1)+\alpha_{u_1}U'_{\ge k-1}(u_2)-\varepsilon_{u_2}U'_{\ge k}(u_1)-\varepsilon_{u_1}U'_{\ge k}(u_2)\bigr]\\
+2(u_2-u_1)\bigl[\alpha_{u_2}U_{\ge k}(u_1)+\alpha_{u_1}U_{\ge k}(u_2)-\varepsilon_{u_2}U_{\ge k+1}(u_1)-\varepsilon_{u_1}U_{\ge k+1}(u_2)\bigr]\\
+\frac{M\beta^2}{k+1}(U^2)_{k-2}\bigl[-2\Delta\ell+(u_2-u_1)\ell_{u_1}\ell_{u_2}\bigr]\\
+M(u_2-u_1)\bigl[\delta_{k0}\hat u_1\hat u_2-U_{k-2}V_{12}\bigr],
\end{multline*}
where $\Delta(xU):=u_2\hat u_2-u_1\hat u_1$. (For one letter, $U=1/(1-yz)$, $U_{\ge j}=z^jU$ and $V_{12}=0$, and $k=2$ gives the formula of
Theorem~\ref{thm:Htwo}(b) below, coefficient by coefficient.)

\emph{Two letters.} Let $\mathfrak{A}=\{z_1,z_2\}$, $e_1:=z_1+z_2$, $e_2:=z_1z_2$, $\mathsf{q}_\upsilon:=1-\upsilon e_1+\upsilon^2e_2$, so $U(\upsilon)=1/\mathsf{q}_\upsilon$; and
$\sigma_1:=u_1+u_2$, $\sigma_2:=u_1u_2$, $\mathsf{a}_i:=1/(1-u_1z_i)$, $\mathsf{b}_i:=1/(1-u_2z_i)$. Then $U'=(e_1-2\upsilon e_2)U^2$, $\ell=(e_1-2\upsilon e_2)U$,
$\alpha=(1-\upsilon^2e_2)U^2$, $\varepsilon=\upsilon(2-\upsilon e_1)U^2$, $U_{\ge j}=(h_j-\upsilon e_2h_{j-1})U$, $U'_{\ge j}=(h_{j+1}-2\upsilon e_2h_j+\upsilon^2e_2^2h_{j-1})U^2$
($h_j=h_j(z_1,z_2)$, all at $\upsilon$), $\hat u_2-\hat u_1=(u_2-u_1)(e_1-\sigma_1e_2)\hat u_1\hat u_2$, $\Psi^U_1(u_1,u_2)=(1-\sigma_2e_2)\hat u_1\hat u_2$,
$V_{12}=e_2\hat u_1\hat u_2$, and $\mathsf{a}_1\mathsf{b}_2+\mathsf{a}_2\mathsf{b}_1=N_{12}\hat u_1\hat u_2$ with $N_{12}:=2-\sigma_1e_1+2\sigma_2e_2$. Clearing
$\mathsf{q}_{u_1}^2\mathsf{q}_{u_2}^2$, writing the symmetric parts in $\sigma_1,\sigma_2$ and comparing all coefficients gives:
\begin{enumerate}[label=(R\alph*),leftmargin=*]
\item $-4\Delta\varepsilon+2(u_2-u_1)\mathrm{ce}=-(u_2-u_1)\mathsf{Y}$, where $\mathsf{Y}:=2\hat u_1\hat u_2[(2-u_1e_1)^2\hat u_1+(2-u_2e_1)^2\hat u_2]-8\hat u_1\hat u_2$;
\item $-4\Delta(xU)+2u_1u_2(\ell_{u_2}\hat u_1-\ell_{u_1}\hat u_2)=-4(u_2-u_1)\hat u_1\hat u_2$;
\item $\ell_{u_1}u_2\hat u_2-\ell_{u_2}u_1\hat u_1=(u_2-u_1)e_1\hat u_1\hat u_2$;
\item $-2\Delta U+(u_2-u_1)(\ell_{u_1}\hat u_2+\ell_{u_2}\hat u_1)=0$ (so the parts of $[y^1]$, $[y^2]$ linear in $\beta$ vanish);
\item the part of $[y^0]\mathsf{P}$ free of $n\beta$ and $M$ is $(u_2-u_1)(\mathsf{Y}+2\,\mathrm{Sq})$, where
$\mathrm{Sq}:=\mathsf{a}_1^2\mathsf{b}_2^2+\mathsf{a}_2^2\mathsf{b}_1^2=N_{12}^2\hat u_1^2\hat u_2^2-2\hat u_1\hat u_2$;
\item the part of $[y^2]\mathsf{P}$ with $\beta^2$ is $M\beta^2[-\frac23\Delta\ell+\frac13(u_2-u_1)\ell_{u_1}\ell_{u_2}]=-(u_2-u_1)\frac{M\beta^2}3\mathrm{disc}\,\hat u_1\hat u_2$, where
$\mathrm{disc}:=e_1^2-4e_2=(z_1-z_2)^2$.
\end{enumerate}
So, with $\mathrm{tg}_2:=(u_2-u_1)M(1-\beta^2)\,\mathrm{disc}\,\hat u_1\hat u_2/3$ and $\mathrm{tg}_0=\mathrm{tg}_1=0$, the residuals are
\begin{gather*}
[y^0]\mathsf{P}=(u_2-u_1)\bigl\{(1-n\beta)\mathsf{Y}-4n\beta\,\hat u_1\hat u_2+2\,\mathrm{Sq}+2M\hat u_1\hat u_2\bigr\},\\
[y^1]\mathsf{P}=(u_2-u_1)\bigl\{n\beta\,e_1(-\tfrac12\mathsf{Y}-2\hat u_1\hat u_2)+Me_1\hat u_1\hat u_2\bigr\}+W_1,\\
[y^2]\mathsf{P}-\mathrm{tg}_2=(u_2-u_1)\bigl\{n\beta\bigl(h_2(-\tfrac13\mathsf{Y}-4\hat u_1\hat u_2)+2e_1^2\hat u_1\hat u_2\bigr)+\tfrac23Mh_2\hat u_1\hat u_2\bigr\}+W_0,
\end{gather*}
where $W_1$, $W_0$ are the parts free of $n\beta$, $M$ and $\beta$ (from the assembly).

\emph{The Hall inner product and the shift invariance.} By the Cauchy identity \cite[I, \S4]{Ma95}, for $\mathfrak{A}=\{z_1,z_2\}$ the seed is
$U(s)U(t)U(v)K=\sum_{\ell(\lambda)\le2}s_\lambda[\mathbf{R}]\,s_\lambda(z_1,z_2)$ (and $s_\lambda(z_1,z_2)=0$ for $\ell(\lambda)\ge3$), so for every $f\in\Lambda$ with at most
two rows, $f[\mathbf{R}]=\langle f,U(s)U(t)U(v)K\rangle$, the Hall inner product in the $z$-variables ($s_\lambda$ orthonormal, \cite[I, (4.8)]{Ma95}). The probe is
linear in $\vartheta$, so $[y^k]\mathsf{P}$ for $\vartheta=f[\mathbf{R}]$ is $\langle f,[y^k]\mathsf{P}\rangle$ for the seed. The map $f\mapsto f[\mathbf{R}]$ is injective on
the $f$ with at most two rows: at $p=0$ it is $f(s,t,v)$, and the $s_\lambda(s,t,v)$ with $\ell(\lambda)\le3$ are linearly independent. By the proof of
Theorem~\ref{thm:Hsol}(ii), $\mathbb{T}\mathbf{R}_k=(k+2-n\beta)\mathbf{R}_{k-1}$, so $\mathbb{T}(f[\mathbf{R}])=(\mathbb{T}_\zeta f)[\mathbf{R}]$ with $\zeta:=3-n\beta$, where
$\mathbb{T}_\zeta$ is the derivation of $\Lambda$ with $\mathbb{T}_\zeta h_k=(k+\zeta-1)h_{k-1}$, that is, $\mathbb{T}_\zeta=\zeta\pi_1^\perp+\sum_{k\ge2}k\pi_{k-1}\partial/\partial\pi_k$;
so $f[\mathbf{R}]$ is shift invariant if and only if $\mathbb{T}_\zeta f=0$. The adjoint of $\mathbb{T}_\zeta$ is $\mathbb{T}^*_\zeta=\zeta\pi_1+\sum_jj\pi_{j+1}\partial/\partial\pi_j$;
in two letters $\mathbb{T}^*_\zeta=\zeta e_1+\mathsf{d}$ with $\mathsf{d}:=z_1^2\partial_{z_1}+z_2^2\partial_{z_2}$ ($\mathsf{d}\pi_j=j\pi_{j+1}$). As $\mathbb{T}_\zeta$ maps functions
with at most two rows to such functions (it removes one box), $\mathbb{T}^*_\zeta$ preserves $(e_3,e_4,\dots)$ and acts on $\mathbb{C}[z_1,z_2]^{S_2}$. So if $\mathbb{T}_\zeta f=0$, then
$\langle f,\mathbb{T}^*_\zeta H\rangle=0$ for every $H$. Also $M=\mu(a+1)$ with $a=d+2$ ($d:=\deg f$) and $\mu=2n\beta-a$, so on the part of $z$-degree $d$,
$M=(4-2\zeta-\mathrm{E})(\mathrm{E}+3)$, where $\mathrm{E}$ is the $z$-degree operator; and $n\beta=3-\zeta$. The inner product with $f$ of degree $d$ sees only the
part of $z$-degree $d$, and $\langle f,\mathrm{disc}\,\hat u_1\hat u_2\rangle=(\mathbb{L}f)(u_1,u_2)$ keeps that degree, so $M$ acts by the $z$-degree on both sides. As
$\beta$ and $\zeta$ are independent parameters ($\zeta$ fixes $n\beta$, and $n$ is free), it suffices to match each power of $\beta$ separately. Finally,
$\mathsf{d}U(\upsilon)=U'(\upsilon)-e_1U(\upsilon)$, $\mathsf{d}e_1=e_1^2-2e_2$, $\mathsf{d}e_2=e_1e_2$, $\mathrm{E}=e_1\partial_{e_1}+2e_2\partial_{e_2}$ and
$\mathrm{E}U(\upsilon)=\upsilon(e_1-2\upsilon e_2)U(\upsilon)^2$.

\emph{The field.} Before the assembly the coefficients lie in $\mathbb{Q}[n,n^{-1},\beta]$ (the $\frac1n$ comes from $\operatorname{pr}$); after it, $n$ occurs only
through $n\beta$. So Theorem~\ref{thm:Lprobe} is a polynomial identity in $\mathbb{Q}[n\beta,\beta]$, and it specializes to every complex $\kappa$ and every
integer $n$.

\begin{theorem}\label{thm:Lprobe}
Let $f\in\Lambda$ have at most two rows and degree $d=a-2$, with $\mathbb{T}_\zeta f=0$, where $\kappa=2\beta$, $\zeta=3-n\beta$ and $\mu:=n\kappa-a$ ($=6-2\zeta-a$); let
$w:=(-st\,f[\mathbf{R}](s,t,0))^\perp$ and $M=\mu(a+1)$. Then, on the data $v'(\mu,w)$, at $p=0$ and $y'=0$,
\[
[y^0]\mathsf{P}=[y^1]\mathsf{P}=0,\qquad[y^2]\mathsf{P}=\frac{(u_2-u_1)M(1-\beta^2)}3\,(\mathbb{L}f)(u_1,u_2),\qquad\mathbb{L}:=(h_2-3e_2)^\perp.
\]
Here $\mathbb{L}s_{(p,q)}=s_{(p-2,q)}-2s_{(p-1,q-1)}+s_{(p,q-2)}$ for $p>q$, $\mathbb{L}s_{(q,q)}=s_{(q,q-2)}-3s_{(q-1,q-1)}$, and
$s_{(p,q)}(u_1,u_2)=(u_1u_2)^qh_{p-q}(u_1,u_2)$; $\langle f,\mathrm{disc}\,\hat u_1\hat u_2\rangle=(\mathbb{L}f)(u_1,u_2)$, as $\mathrm{disc}=(h_2-3e_2)(z_1,z_2)$ and
$\langle f,\hat u_1\hat u_2\rangle=f(u_1,u_2)$.
\end{theorem}

\begin{proof}
By the two preceding paragraphs it suffices that each residual above is $\mathbb{T}^*_\zeta H_k$ after the substitutions $n\beta=3-\zeta$,
$M=(4-2\zeta-\mathrm{E})(\mathrm{E}+3)$. Each residual is $r_0+\zeta r_1$ with $r_0$, $r_1$ free of $\zeta$, and $\mathbb{T}^*_\zeta H=\mathsf{d}H+\zeta e_1H$; so it suffices
that $r_1=e_1H_k$ and $r_0=\mathsf{d}H_k$, with
\begin{gather*}
H_k:=(u_2-u_1)\hat u_1\hat u_2\Bigl[\frac2{k+1}h_k(z_1,z_2)S_{12}-2h_{k-1}(z_1,z_2)\Bigr]\quad(h_{-1}:=0),\\
S_{12}:=\sum_{\upsilon\in\{u_1,u_2\}}\upsilon(\upsilon e_1-2)U(\upsilon);
\end{gather*}
so $H_0=2(u_2-u_1)\hat u_1\hat u_2S_{12}$, $H_1=(u_2-u_1)\hat u_1\hat u_2(e_1S_{12}-2)$ and $H_2=(u_2-u_1)\hat u_1\hat u_2(\frac23h_2S_{12}-2e_1)$.

$k=0$ (the common factor $u_2-u_1$ dropped on both sides): $r_1=\mathsf{Y}-4(\mathrm{E}+2)\hat u_1\hat u_2=2\hat u_1\hat u_2e_1S_{12}$ (for each $\upsilon$:
$2\upsilon^2\mathrm{disc}\,U-4\upsilon(e_1-2\upsilon e_2)U=2\upsilon e_1(\upsilon e_1-2)U$, with $(2-\upsilon e_1)^2U=4+\upsilon^2\mathrm{disc}\,U$). Next,
$r_0=-2\mathsf{Y}-12\hat u_1\hat u_2+2\,\mathrm{Sq}+2(4-\mathrm{E})(\mathrm{E}+3)\hat u_1\hat u_2$; dividing $\mathsf{d}H_0-r_0$ by $2\hat u_1\hat u_2$: the
$U^2$-terms are $2\upsilon^2[(\upsilon e_1-2)\mathsf{f}_\upsilon+(e_1-2\upsilon e_2)^2]U^2=-2\upsilon^2\mathrm{disc}\,U$ (with $\mathsf{f}_\upsilon:=e_1^2-2e_2-\upsilon e_1e_2$,
$(\upsilon e_1-2)\mathsf{f}_\upsilon+(e_1-2\upsilon e_2)^2=-\mathrm{disc}\,\mathsf{q}_\upsilon$), the $U$-terms are $3\upsilon^2\mathrm{disc}\,U$ for each $\upsilon$ plus the
constant $4$ in total, and the $\hat u_1\hat u_2$-terms are $\mathsf{X}\hat u_1\hat u_2$ with
\[
\mathsf{X}=\sigma_2\sigma_1e_1^3-2\sigma_2^2e_1^2e_2-2\sigma_2e_1^2+4\sigma_2^2e_2^2-4-\sigma_1^2e_1^2+4\sigma_1e_1
=-4\mathsf{q}_{u_1}\mathsf{q}_{u_2}-\mathrm{disc}\,(u_1^2\mathsf{q}_{u_2}+u_2^2\mathsf{q}_{u_1}),
\]
that is, $\mathsf{X}\hat u_1\hat u_2=-4-\sum_\upsilon\upsilon^2\mathrm{disc}\,U(\upsilon)$. So $(\mathsf{d}H_0-r_0)/(2\hat u_1\hat u_2)=4+\sum_\upsilon\upsilon^2\mathrm{disc}\,U(\upsilon)
+\mathsf{X}\hat u_1\hat u_2=0$.

$k=1$: $r_1=(u_2-u_1)e_1\hat u_1\hat u_2\bigl[\sum_\upsilon(4-6\upsilon e_1+\upsilon^2e_1^2+4\upsilon^2e_2)U(\upsilon)-10\bigr]=e_1H_1$, as
$(4-6\upsilon e_1+\upsilon^2e_1^2+4\upsilon^2e_2)U=4+\upsilon e_1(\upsilon e_1-2)U$. For $r_0=\mathsf{d}H_1$ write $H_1/(u_2-u_1)=\frac{e_1}2(2\hat u_1\hat u_2S_{12})-2\hat u_1\hat u_2$
and use $k=0$: what remains is
\begin{gather*}
W_1=(u_2-u_1)\hat u_1\hat u_2\Bigl\{\sum_\upsilon\mathsf{Q}_1(\upsilon)U(\upsilon)-6e_1+e_1\hat u_1\hat u_2N_{12}^2\Bigr\},\\
\mathsf{Q}_1(\upsilon):=4e_1-6\upsilon e_1^2+8\upsilon e_2+2\upsilon^2e_1^3-4\upsilon^2e_1e_2,
\end{gather*}
and both sides, multiplied by $\mathsf{q}_{u_1}^2\mathsf{q}_{u_2}^2/(u_2-u_1)$, equal
\begin{multline*}
6e_1-8e_1^2\sigma_1+8e_2\sigma_1+3e_1^3\sigma_1^2-6e_1e_2\sigma_1^2+2e_1^3\sigma_2+4e_1e_2\sigma_2+8e_2^2\sigma_1\sigma_2\\
-2e_1^4\sigma_1\sigma_2-10e_1e_2^2\sigma_2^2+4e_1^3e_2\sigma_2^2.
\end{multline*}

$k=2$: $r_1=(u_2-u_1)\hat u_1\hat u_2\bigl[\frac23h_2\sum_\upsilon(4-6\upsilon e_1+\upsilon^2e_1^2+4\upsilon^2e_2)U(\upsilon)-\frac{16}3h_2-2e_1^2\bigr]=e_1H_2$. For
$r_0=\mathsf{d}H_2$ write $H_2/(u_2-u_1)=\frac{h_2}3(2\hat u_1\hat u_2S_{12})-2e_1\hat u_1\hat u_2$ ($\mathsf{d}h_2=2e_1^3-5e_1e_2$) and use $k=0$: what remains is
\[
W_0=(u_2-u_1)\hat u_1\hat u_2\Bigl\{\tfrac13\sum_\upsilon\mathsf{Q}_2(\upsilon)U(\upsilon)+\tfrac23h_2\hat u_1\hat u_2N_{12}^2-\tfrac83e_1^2-\tfrac43e_2\Bigr\},
\]
$\mathsf{Q}_2(\upsilon):=8e_1^2-8e_2-14\upsilon e_1^3+32\upsilon e_1e_2+6\upsilon^2e_1^4-22\upsilon^2e_1^2e_2+16\upsilon^2e_2^2$, and both sides, multiplied by
$3\mathsf{q}_{u_1}^2\mathsf{q}_{u_2}^2/(u_2-u_1)$, equal
\begin{multline*}
16e_1^2-28e_2-22e_1^3\sigma_1+52e_1e_2\sigma_1+8e_1^4\sigma_1^2-24e_1^2e_2\sigma_1^2+4e_2^2\sigma_1^2+8e_1^4\sigma_2-8e_1^2e_2\sigma_2-24e_2^2\sigma_2\\
-6e_1^5\sigma_1\sigma_2+8e_1^3e_2\sigma_1\sigma_2+28e_1e_2^2\sigma_1\sigma_2+12e_1^4e_2\sigma_2^2-44e_1^2e_2^2\sigma_2^2+20e_2^3\sigma_2^2.
\end{multline*}
The part of $[y^2]\mathsf{P}$ with $\beta^2$ is that of $\mathrm{tg}_2$ by (Rf), and the parts linear in $\beta$ vanish by (Rd). The argument is uniform in $\zeta$, so
it covers every shift invariant two-row $f$, $\beta=0$ included.
\end{proof}

\emph{The kernel of $\mathbb{T}_\zeta$.} Let $f=\sum_bc_bs_{(d-b,b)}$ have degree $d$ and at most two rows. By the Jacobi--Trudi formula
$s_{(p,q)}=h_ph_q-h_{p+1}h_{q-1}$ ($h_{-k}:=0$; it gives $s_{(q-1,q)}=0$), both sides of
$\mathbb{T}_\zeta s_{(p,q)}=(\zeta+p-1)s_{(p-1,q)}+(\zeta+q-2)s_{(p,q-1)}$ expand to
$(\zeta+p-1)h_{p-1}h_q+(q-p-1)h_ph_{q-1}-(\zeta+q-2)h_{p+1}h_{q-2}$. So the coefficient of $s_{(d-1-b,b)}$ in $\mathbb{T}_\zeta f$ is $t_bc_b+t'_bc_{b+1}$, with
$t_b:=\zeta+d-b-1$ and $t'_b:=\zeta+b-1$ ($0\le b\le\lfloor(d-1)/2\rfloor$; $c_{b+1}:=0$ when $(d-b-1,b+1)$ is not a partition). For odd $d$ the matrix is square
upper bidiagonal with determinant $\prod_bt_b$; the kernel is not $0$ if and only if $\zeta=b+1-d$ for some $0\le b\le(d-1)/2$, that is, $\xi=2(a-b)$, and it is
then spanned by
\[
f^{(r)}_j:=\sum_{b'=0}^{j-1}\binom{r-b'}{j-1-b'}s_{(r+j-1-b',\,b')}\qquad(j=b+1,\ r=a-1-j,\ \mu=a+2-2j).
\]
For even $d=2h$ there are $h$ rows and $h+1$ unknowns, and for every $\zeta$ the kernel is the line spanned by the signed maximal minors
$f_d(\zeta):=\sum_{b=0}^hc_bs_{(d-b,b)}$, $c_b:=(-1)^b\prod_{i<b}t_i\prod_{b\le i\le h-1}t'_i$: each row $t_bc_b+t'_bc_{b+1}=0$ holds by telescoping, and
$f_d(\zeta)\ne0$, as $c_0=\prod_it'_i$ and $c_h=(-1)^h\prod_it_i$ have disjoint roots ($\zeta\in\{2-h,\dots,1\}$ and $\zeta\in\{1-d,\dots,-h\}$). So
$\mathbb{T}_\zeta f_d(\zeta)=0$ as a polynomial identity in $\zeta$, $\dim\ker\mathbb{T}_\zeta=1$ at every $\zeta$, and for even $a$, $\vartheta_\xi=c(\xi)f_d(\zeta)[\mathbf{R}]$
with $c(\xi)\ne0$ at every $\xi$. This kernel is $\ker\mathbf{B}(\xi)$ of Theorem~\ref{thm:Hsol}, written in the Schur basis.

\begin{lemma}\label{lem:Vprime}
On functions with at most two rows, $\mathbb{T}_{\zeta+2}\mathbb{L}=\mathbb{L}\mathbb{T}_\zeta$. So $\mathbb{L}$ maps $\ker\mathbb{T}_\zeta$ in degree $d$ into $\ker\mathbb{T}_{\zeta+2}$ in
degree $d-2$.
\end{lemma}

\begin{proof}
The Hall inner product of the functions of degree $d$ with at most two rows with the part of degree $d$ of $\mathbb{C}[z_1,z_2]^{S_2}$ is perfect; $\mathbb{T}_\zeta$ and $\mathbb{L}$ keep such
functions; $\mathbb{T}_\zeta$ has the adjoint $\mathbb{T}^*_\zeta=\zeta e_1+\mathsf{d}$, and $\mathbb{L}$ has the adjoint the multiplication by
$(h_2-3e_2)(z_1,z_2)=\mathrm{disc}=(z_1-z_2)^2$. As $\mathsf{d}(\mathrm{disc})=2(z_1-z_2)(z_1^2-z_2^2)=2e_1\,\mathrm{disc}$,
$\mathbb{T}^*_\zeta(\mathrm{disc}\,H)=\mathrm{disc}\,((\zeta+2)e_1H+\mathsf{d}H)=\mathrm{disc}\,\mathbb{T}^*_{\zeta+2}H$ for every $H$: the adjoints of $\mathbb{L}\mathbb{T}_\zeta$ and
$\mathbb{T}_{\zeta+2}\mathbb{L}$ agree.
\end{proof}

\begin{lemma}\label{lem:Vzero}
For $0\ne f\in\ker\mathbb{T}_\zeta$ (at most two rows, degree $d=a-2$, $\mu:=6-2\zeta-a$): $\mathbb{L}f=0$ if and only if $\mu=3$.
\end{lemma}

\begin{proof}
Odd $d$: $\mathbb{L}f^{(r)}_j=f^{(r-2)}_j$ (coefficientwise $c_b-2c_{b+1}+c_{b+2}=\binom{r-2-b}{j-1-b}$, Pascal's rule twice; every shape of $f^{(r)}_j$ has
$p>q$, as $r\ge j$ if and only if $\mu\ge3$); its coefficient at $b=j-1$ is $1$, on $s_{(r-2,j-1)}$, which is a partition if and only if $r\ge j+1$, that is,
$\mu\ge4$. At $\mu=3$ ($r=j$), $\binom{j-2-b}{j-1-b}=0$ on every partition ($b\le j-2$), and the term $b=j-1$ (with $\binom{-1}0$) sits on $s_{(j-2,j-1)}$,
which is not a partition and is $0$; so $\mathbb{L}f=0$. (This uses only the shapes of $f^{(r)}_j$, not the parity of $d$.)

Even $d=2h$ ($a\ge4$): by Lemma~\ref{lem:Vprime} and the paragraph before it, $\mathbb{L}f_d(\zeta)=\lambda(\zeta)f_{d-2}(\zeta+2)$ for a scalar $\lambda(\zeta)$.
Compare the coefficients of $s_{(h-1,h-1)}$: on the left, $c_{h-1}-3c_h=2(-1)^{h-1}(2\zeta+d-1)\prod_{i=0}^{h-2}(\zeta+d-i-1)$ ($s_{(h+1,h-1)}$ gives $c_{h-1}$, and
$\mathbb{L}s_{(h,h)}=s_{(h,h-2)}-3s_{(h-1,h-1)}$ gives $-3c_h$); on the right, $\lambda(-1)^{h-1}\prod_{i=0}^{h-2}(\zeta+d-i-1)$ (the last signed minor of degree
$d-2$ at $\zeta+2$, whose entries $t_i$ are $(\zeta+2)+(d-2)-i-1$). So $\lambda=2(2\zeta+d-1)$ off finitely many $\zeta$; both sides are polynomials in $\zeta$,
hence
\[
\mathbb{L}f_d(\zeta)=2(2\zeta+d-1)f_{d-2}(\zeta+2)\qquad\text{for every }\zeta,
\]
and, as $f_{d-2}(\zeta+2)\ne0$, $\mathbb{L}f=0$ if and only if $2\zeta+a-3=0$, that is, $\mu=3$ (as $\mu=2n\beta-a=6-2\zeta-a$). For $d=2$,
$\mathbb{L}f_2=2(2\zeta+1)$. Finally, two-row Schur polynomials of partitions are linearly independent in two variables, so $(\mathbb{L}f)(u_1,u_2)=0$ if and
only if $\mathbb{L}f=0$.
\end{proof}

\begin{theorem}\label{thm:Htwo}
Let $a\ge3$ and $n\ge a+6$. Then (H2) of Theorem~\ref{thm:oddrows} holds: for every $\xi$ with $\ker\mathbf{B}(\xi)\ne0$, $\mu=\xi-a\notin\{0,3\}$ and
$\xi\ne\pm2n$, the coefficient $[y^2]$ of the row $\mathsf{P}$ on $v'(\mu,w_\xi)$ at $p=0$ and $y'=0$ is $\frac13(u_2-u_1)M(1-\beta^2)(\mathbb{L}f_\xi)(u_1,u_2)$, which
is a nonzero polynomial in $u_1$, $u_2$ ($M\ne0$, $\beta^2\ne1$, Lemma~\ref{lem:Vzero}). Moreover:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item for even $a$, $\kappa=0$ is not an eigenvalue (with Theorem~\ref{thm:oddrows}(3)): there $\zeta=3$, $\mu=-a$, $M=-a(a+1)$, and $\mathbb{L}f_d(3)\ne0$;
\item at $\xi=2a$ ($f=h_d$, $\mu=a$), $\mathbb{L}h_d=h_{d-2}$, and
$[y^2]\mathsf{P}$ is $\frac13(u_2-u_1)a(a+1)(1-a^2/n^2)$ times $h_{a-4}(u_1,u_2)$;
\item for odd $a\ge5$ and $f=f^{(a-3)}_2$ ($\mu=a-2$), $\mathbb{L}f=(a-4)h_{a-4}-(u_1^{a-4}+u_2^{a-4})$ as a function of $u_1,u_2$.
\end{enumerate}
\end{theorem}

\begin{proof}
$\vartheta_\xi=f_\xi[\mathbf{R}]$ is shift invariant (Theorem~\ref{thm:Hsol}(ii); Lemma~\ref{lem:Hzero}(ii) at $\xi=0$), so $\mathbb{T}_\zeta f_\xi=0$, and $f_\xi$ has at most two rows and degree $a-2$;
apply Theorem~\ref{thm:Lprobe} and Lemma~\ref{lem:Vzero}. $M\ne0$ as $\mu\ne0$, and $\beta^2\ne1$ as $\xi\ne\pm2n$. (a)--(c) are the cases $\kappa=0$, $\xi=2a$
and $\xi=2a-2$ of this, with the values of $\mathbb{L}$ above.
\end{proof}

\begin{theorem}\label{thm:Ltwostable}
Let $a\ge3$ and let $n\ge a+6$ be an integer. Every eigenvalue $\kappa$ of the pencil $\kappa\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ satisfies
$n\kappa-a\in\{0,3\}$ or $\kappa\in\{2,-2\}$; in particular, $\kappa=0$ is not an eigenvalue.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:oddrows}(3) and Theorem~\ref{thm:Htwo}.
\end{proof}

\begin{remark}\label{rem:Ltwostable}
(1) At $a=3$ this is Theorem~\ref{thm:secondlayer}, which holds for every $n\ge4$. The computed cases of Conjecture~\ref{conj:L2} in
Remark~\ref{rem:secondlayer}(4) ($a=4$ for all but finitely many $n$; $a=5$ at $n=11,12$; $a=6$ at $n=13$) are proved here by hand for $n\ge a+6$
(at $a=4$: $n\ge10$), and extended to every $n\ge a+6$; so at $a=4$ the conclusion can fail only for $n\le9$.

(2) With Theorem~\ref{thm:oddrows}, this answers Remark~\ref{rem:topblock}(2) and (4) for $n\ge a+6$, $\kappa=0$ included. The route uses the order-zero
rows (Lemma~\ref{lem:elim}) and $\mathsf{G}\mathbf{1}=0$, $\mathsf{G}x=0$, the two sources named in Remark~\ref{rem:topblock}(4), and it is consistent with the count
at $a=4$ there (the data lie on the line of Theorem~\ref{thm:oddrows}). It is different from Corollary~\ref{cor:linkred}: it does not use the principle (P1),
and it does not prove it.

(3) At $s=n$ the range $n\ge a+6$ is depth at most $n-6$, inside Theorem~\ref{thm:Bdepth}; so Theorem~\ref{thm:Ltwostable} gives no new bound on $d(n)$. We do
not treat $n<a+6$, and we do not claim here that the values $\mu=0,3$ and $\kappa=\pm2$ occur (see Corollary~\ref{cor:LW1} and
Theorem~\ref{thm:thetaall}).

(4) (Computations, not used.) From the definitions, with $n$ and $\beta$ symbolic: for every Schur function $f=s_{(d-b,b)}$, $d=2,\dots,6$, shift
invariant or not, $[y^k]\mathsf{P}$ is the value of Theorem~\ref{thm:Lprobe} plus $\langle\mathbb{T}_\zeta f,H_k\rangle$ ($42$ cases; controls fail as they must);
and on the seed, for $d\le5$, $[y^k]\mathsf{P}$ is the target plus the part of degree $d$ of $\mathbb{T}^*_\zeta H_k$. The assembly, the reductions (Ra)--(Rf),
Part 1 plus $M\cdot$Part 2, and the identities $r_1=e_1H_k$, $r_0=\mathsf{d}H_k$ ($k=0,1,2$) were checked exactly by independent transcriptions.
Theorem~\ref{thm:Htwo} agrees with independent engines built from the definitions on every vector of Theorem~\ref{thm:Hsol} for $a=3,\dots,11$ ($\beta$
symbolic for even $a$, so $\kappa=0$ included); Lemma~\ref{lem:Vzero} was checked for $d\le12$, and the identity in its proof for $d=2,4,\dots,14$, as
polynomials in $\zeta$.
\end{remark}

\subsection{The eigenvalue $\kappa=n$ at odd $a\ge n$}\label{subsec:Pone}
In this subsection $F=\mathbb{C}$, $b=2$, $a\ge3$ and $n\ge4$, with no condition relating $n$ and $a$, and we keep the notation of
Subsections~\ref{subsec:secondlayer} and~\ref{subsec:oddrows}; but all data are functions of the coordinates $x_1,\dots,x_n$ at this $n$ (no
power sums are treated as independent variables). Call $a$ \emph{dominant} if $a\le(n^2-2)/2$, that is, if $\tau=(n^2-a-2,a,2)$ is a
partition. We show that $\kappa=n$ is not an eigenvalue for odd $a$ at $18$ pairs $(n,a)$ with $n\le a$ and $a$ dominant
(Theorem~\ref{thm:Pone}, computer-assisted). A \emph{kernel vector} at $\kappa$ is, as in Subsection~\ref{subsec:oddrows}, a
$\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ with $\kappa\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every base point and for all $u,y_1,y_2,y_3$; we use only
the necessary conditions that the rows of Proposition~\ref{prop:orderone} vanish, together with Lemma~\ref{lem:elim}.

\emph{The data at this $n$.} Let $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$, with data $\mathsf{F}_{rt}$, $\mathsf{G}_{rt}$ as in \eqref{eq:Qtorus}:
polynomials in $x$, homogeneous of degree $a$ and shift invariant. Conjugating \eqref{eq:Qtorus} by the permutation matrix of $\sigma\in S_n$ gives
$\mathsf{F}_{\sigma(r)\sigma(t)}(x\circ\sigma^{-1})=\mathsf{F}_{rt}(x)$, and the same for $\mathsf{G}$ and $\mathsf{H}$. For distinct $r,w,t$ put
\[
\vartheta_{rwt}:=\frac{\mathsf{H}_{rwt}}{x_{rw}\,x_{wt}\,x_{tr}}.
\]
By the equivariance, $\mathsf{H}_{123}$ changes sign under each transposition of $x_1,x_2,x_3$ (as $\mathsf{H}_{tr}=-\mathsf{H}_{rt}$) and is symmetric
in $x_4,\dots,x_n$. So $\vartheta_{123}$ is a polynomial, symmetric in $x_1,x_2,x_3$ and in $x_4,\dots,x_n$, homogeneous of degree $a-2$ and shift
invariant; each $\vartheta_{rwt}$ is obtained from it by permuting the coordinates, and it is symmetric in $r,w,t$. With
$\mathsf{c}^{(pq)}_w=\mathsf{H}_{pwq}/(x_{pw}x_{wq})$ (Subsection~\ref{subsec:secondlayer}) this gives $\mathsf{c}^{(pq)}_w=x_{qp}\,\vartheta_{pqw}$.
Let $\mathsf{Z}(n,a)$ be the space of families $(\mathsf{F}_{rt})_{r\ne t}$ of polynomials in $x$ with $\mathsf{F}_{rt}=\mathsf{F}_{tr}$ and the
equivariance above, homogeneous of degree $a$ and shift invariant, such that $\mathsf{H}_{rwt}=0$ for all distinct $r,w,t$ and $\mathsf{F}_{12}=0$ on the
hyperplane $x_1=x_2$.

\begin{lemma}[the odd rows at a given $n$]\label{lem:starn}
If $\varphi$ is a kernel vector at $\kappa$, then, identically in $x$,
\[
\kappa\,\frac{\vartheta_{123}-\vartheta_{124}}{x_3-x_4}+\partial_3\vartheta_{124}+\partial_4\vartheta_{123}=0.\tag{$\star_n$}\label{eq:starn}
\]
\end{lemma}

\begin{proof}
Lemma~\ref{lem:oddO} holds for any symmetric data at any $n\ge4$: its proof uses only the shifted form of Proposition~\ref{prop:orderone} and
$\mathsf{F}_{rt}=\mathsf{F}_{tr}$, $\mathsf{G}_{rt}=\mathsf{G}_{tr}$, not the range $n\ge a+6$ of Subsection~\ref{subsec:oddrows}. Take $(p,q,i,j)=(1,2,3,4)$. As
$\mathsf{c}_l=x_{21}\vartheta_{12l}$ and $x_{21}$ does not depend on $x_3,x_4$,
\[
R^-_{12}=x_{21}\bigl[\kappa(\vartheta_{124}-\vartheta_{123})-x_{34}(\partial_3\vartheta_{124}+\partial_4\vartheta_{123})\bigr]
=-x_{21}x_{34}\cdot\Bigl(\kappa\,\frac{\vartheta_{123}-\vartheta_{124}}{x_3-x_4}+\partial_3\vartheta_{124}+\partial_4\vartheta_{123}\Bigr).
\]
For a kernel vector every row vanishes at every $x$ with distinct coordinates, so the bracket vanishes there, hence identically.
\end{proof}

\begin{lemma}[collisions]\label{lem:tie}
Let $\varphi\in\mathcal{F}_{(a,2)}(n)$ and $r\ne t$. Then $\mathsf{G}_{rr}=\mathsf{F}_{rt}+\mathsf{G}_{rt}$ on the hyperplane $x_r=x_t$.
\end{lemma}

\begin{proof}
Both sides of \eqref{eq:Qtorus} are polynomials in $x$, so \eqref{eq:Qtorus} holds at every diagonal $X$, collisions included, with
$\mathsf{F}_{rt}=Q_X(E_{rt},E_{tr})$ and $\mathsf{G}_{rt}=Q_X(E_{rr},E_{tt})$. Let $x_r=x_t$. Then the block $GL_2$ on the coordinates $r,t$ commutes with
$X$, so $Q_X$ is invariant under it, and its restriction to the matrices supported on $\{r,t\}^2$ is an invariant symmetric bilinear form on
$\mathfrak{gl}_2=\mathfrak{sl}_2\oplus\mathbb{C}I$; so it is $\alpha\tr(VV')+\beta\tr V\tr V'$. The coefficients of $V_{rt}V'_{tr}$, $V_{rr}V'_{tt}$ and
$V_{rr}V'_{rr}$ give $\mathsf{F}_{rt}=\alpha$, $\mathsf{G}_{rt}=\beta$ and $\mathsf{G}_{rr}=\alpha+\beta$.
\end{proof}

As $\mathsf{F}_{rt}$ is symmetric under $x_r\leftrightarrow x_t$, ``$\mathsf{F}_{rt}=0$ on $x_r=x_t$'' means that $x_{rt}^2$ divides $\mathsf{F}_{rt}$.

\begin{theorem}[computer-assisted]\label{thm:Pone}
Let $(n,a)$ be one of the $18$ pairs
\begin{gather*}
n=4:\ a=5,7;\qquad n=5:\ a=5,7,9,11;\qquad n=6:\ a=7,9,11,13,15,17;\\
n=7:\ a=7,9,11;\qquad n=8:\ a=9,11,13
\end{gather*}
(at $n=4,5,6$ every dominant odd $a\ge n$; at $n=7,8$ the odd $a$ with $n\le a\le n+5$). Then $\kappa=n$ is not an eigenvalue of the pencil
$\kappa\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$.
\end{theorem}

\begin{proof}
Let $\varphi$ be a kernel vector at $\kappa=n$, with data $(\mathsf{F},\mathsf{G})$. Here $\mu=n^2-a\ge9$, so $\mu\ne0$.
(1) By Lemma~\ref{lem:starn}, $\vartheta_{123}$ is a shift invariant solution of \eqref{eq:starn}, symmetric in $x_1,x_2,x_3$ and in $x_4,\dots,x_n$,
homogeneous of degree $a-2$.
(2) At each of the $18$ pairs the only such solution is $0$ (a computation, Remark~\ref{rem:Pone}(1)). So $\vartheta_{123}=0$, hence
$\mathsf{H}_{123}=0$, and by the equivariance $\mathsf{H}_{rwt}=0$ for all distinct $r,w,t$; so $\mathsf{c}^{(pq)}=0$ for all $p\ne q$.
(3) By Lemma~\ref{lem:elim} ($\mu\ne0$), $\mathsf{G}_{jt}=0$ for $j\ne t$, at every $x$ with distinct coordinates and hence as polynomials, and
$\mathsf{G}\mathbf{1}=0$ gives $\mathsf{G}_{jj}=0$.
(4) By Lemma~\ref{lem:tie}, $\mathsf{F}_{rt}=0$ on $x_r=x_t$. So $\mathsf{F}\in\mathsf{Z}(n,a)$.
(5) With $\mathsf{G}=0$ and $\mathsf{c}=0$ we have $\Theta_l=0$ for all $l$ and $\psi^{(rt)}_w=\partial_w\mathsf{F}_{rt}$ ($w\notin\{r,t\}$), so for distinct $p,q,i,j$ the
generic row $R_{pq}=\Psi_{pq}(e_i,e_j)$ of Proposition~\ref{prop:orderone}, in the form shifted by $c=-x_p$, is a row on $\mathsf{F}$ alone:
\[
\kappa\,(\partial_j-\partial_i)\mathsf{F}_{pq}-x'_i(\nabla_i\psi)_j+x'_j(\nabla_j\psi)_i=0,\qquad x'_l:=x_l-x_p,\quad\nabla_m:=\partial_m-\delta_m,\quad\psi=\psi^{(pq)}.
\]
At each of the $18$ pairs these rows at $\kappa=n$ have no nonzero solution in $\mathsf{Z}(n,a)$ (a computation, Remark~\ref{rem:Pone}(1)). So
$\mathsf{F}=0$.
(6) $\mathsf{F}=\mathsf{G}=0$ gives $Q_X=0$ at every regular diagonal $X$, so $\tilde\varphi(X,\cdot)=0$ there; by conjugation invariance
$\tilde\varphi(X,\cdot)=0$ at every regular semisimple $X$, a dense set; so $\varphi=0$.
\end{proof}

\begin{corollary}\label{cor:Pone}
At the $18$ pairs of Theorem~\ref{thm:Pone}, $\mathrm{K}_n(n)_{(n^2-a-2,a,2)}=0$; so the conjugation type with conjugate
$(n^2-a-3,a-1,1)$ does not occur in $K_{B(n,2)}$.
\end{corollary}

\begin{proof}
By Corollary~\ref{cor:pencil}(b) and Lemma~\ref{lem:rectangle}(ii), each $f\in\mathrm{K}_n(n)_\tau$ gives a kernel vector $\varphi_f$ at $\kappa=n$, and
$f\mapsto\varphi_f$ is injective; so $\mathrm{K}_n(n)_\tau=0$ by Theorem~\ref{thm:Pone}, and the type has multiplicity $\dim\mathrm{K}_n(n)_\tau=0$ by
Lemma~\ref{lem:rectangle}(iii).
\end{proof}

\begin{remark}\label{rem:Pone}
(1) (The computations.) Each row is the value, at a point of $\mathbb{F}_p^n$ ($p=2^{31}-1$) with $x_1,\dots,x_4$ distinct, of a polynomial with
integer coefficients (the divided difference in \eqref{eq:starn} is the exact quotient by the monic $x_3-x_4$, and $\kappa=n$ is an integer); so the rank
of the row matrix modulo $p$ is at most the rank over $\mathbb{Q}$ of the exact system, every computed dimension is an upper bound, and $0$
certifies $0$. Step~(2): $\vartheta_{123}$ in the basis of monomials in $x_1^k+x_2^k+x_3^k$ ($k\le3$) and $\sum_{l\ge4}x_l^k$ ($k\le n-3$), free
generators of the polynomials symmetric in $x_1,x_2,x_3$ and in $x_4,\dots,x_n$; rows: \eqref{eq:starn} and the shift invariance. Step~(5):
$\mathsf{F}_{12}$ in the basis of monomials in $x_1^k+x_2^k$ ($k\le2$) and $\sum_{l\ge3}x_l^k$ ($k\le n-2$), free generators of the polynomials
symmetric in $x_1,x_2$ and in $x_3,\dots,x_n$; rows: the shift
invariance, $\vartheta_{123}=0$, $\mathsf{F}_{12}=0$ at $x_1=x_2$, and the rows of step~(5) at $\kappa=n$. The dimensions of $\mathsf{Z}(n,a)$ at the
$18$ pairs, in the order of the theorem, are $1,2$; $1,2,4,8$; $1,3,6,12,21,33$; $1,2,5$; $1,3,7$. The program passes its tests (stable controls
exact, a sign mutation caught, the numerical rows of step~(5) equal to a symbolic differentiation). Step~(2) was also done exactly over
$\mathbb{Q}$ by an independent program at $12$ of the $14$ pairs with $a\le n+5$, and step~(5) by an independent program at every dominant $a\ge n$ for $n=4,\dots,7$ and for $a\le20$ at $n=8$; all agree.

(2) Lemmas~\ref{lem:starn} and~\ref{lem:tie} and steps (1), (4), (6), and step (3) when $a\ne n^2$ ($\mu\ne0$), hold for every $n\ge4$ and
$a\ge3$; dominance is used only for Corollary~\ref{cor:Pone} ($\tau$ must be a partition). The rows of step~(5) are only part of the test: the
coincident order-one rows $\Psi_{pq}(e_q,e_l)$ are further conditions at a given $n$. So a nonzero solution of the rows of step~(5) in
$\mathsf{Z}(n,a)$ does not by itself give an eigenvalue. At the
pair $(n,a)=(4,9)$, which is not dominant, step~(2) gives $0$ but step~(5) leaves a line, so the rows of step~(5) alone do not decide it (a
direct computation of the whole test finds no eigenvalue $4$ there; but see Theorem~\ref{thm:Lfive} and Remark~\ref{rem:Lfive}(2)). Even $a$ are not treated here
(they are treated in Subsections~\ref{subsec:evena} and~\ref{subsec:triangle}).

(3) As statements about the pencil, all $18$ cases of Theorem~\ref{thm:Pone} are new; before, only some of them (small $d=a+2$) had been
computed (Remark~\ref{rem:pencilcomp}(d)).
Corollary~\ref{cor:Pone} is the consequence of Conjecture~\ref{conj:L2} noted after it, proved here without the conjecture for these pairs; it was
known for $n=4,5$ (Remark~\ref{rem:Bwindowsmall}, Theorem~\ref{thm:Bfive}) and $n=6$ (Theorem~\ref{thm:Ksixsix}), and is new for $n=7,8$ (six
types; their depth is $a\ge n$, beyond Theorem~\ref{thm:Bdepth}; at $n=7$ now inside Corollary~\ref{cor:Kseven}). It gives no new bound on $d(n)$. Step~(2) holds by hand at every $n$ for odd dominant $a$ (Theorem~\ref{thm:steptwo}, which with Corollary~\ref{cor:Lfive} gives Corollary~\ref{cor:steptwo}); for even dominant $a$ it fails, the shift invariant solutions forming a line (there one more row takes its place: Corollary~\ref{cor:Peven});
step~(5) holds by hand at every pair (Theorem~\ref{thm:Lfive}, by the coincident rows; at the six pairs with $a\le2n-4$ also by the generic rows
alone, Proposition~\ref{prop:Rgeneric}).
\end{remark}

\subsection{The coincident rows and step~(5) at every $n$}\label{subsec:Lfive}
In this subsection $F=\mathbb{C}$, $b=2$, $n\ge3$ and $a\ge n$, and we keep the notation of Subsection~\ref{subsec:Pone}. We describe the space
$\mathsf{Z}(n,a)$ of step~(4) explicitly (Proposition~\ref{prop:Zspace}), and show that the coincident order-one rows alone force $\mathsf{F}=0$ on it
unless $\kappa$ lies in an explicit finite set (Theorem~\ref{thm:Lfive}). At $\kappa=n$ this covers every $a\le(n-1)^2$, so step~(5) of the proof of
Theorem~\ref{thm:Pone} holds by hand for every $n$ and every dominant $a\ge n$, of either parity (Theorem~\ref{thm:Lfive}; Corollary~\ref{cor:Lfive}
for the consequence).

\emph{Notation.} $\mathbb{C}[x]^{S_n}[\tau]$ is the ring of polynomials in $\tau$ whose coefficients are symmetric polynomials in $x$. Put
$\mathfrak{f}(\tau):=\prod_l(\tau-x_l)$ (so $\mathfrak{f}(\tau)=\det(\tau-X)$ at $X=\operatorname{diag}(x)$). For $h=h(\tau;x)$ write $h':=\partial h/\partial\tau$,
and $h_w:=\partial_wh$, $h_{ij}:=\partial_i\partial_jh$ at fixed $\tau$; $y_w:=1/(\tau-x_w)$, so $\partial_w\mathfrak{f}=-y_w\mathfrak{f}$. Divided differences
$h[s,t]$, $h[s,t,u]$ are taken in $\tau$. $h$ is \emph{shift invariant} if $h(\tau+c;x+c\mathbf{1})=h(\tau;x)$, that is, if
$\mathbb{T}h=0$ with $\mathbb{T}:=\partial_\tau+\sum_l\partial_l$; $\mathbb{T}$ kills $\mathfrak{f}$ and $\mathfrak{f}'$ and commutes with $\partial_\tau$. Below, $d$
is the degree of $\mathfrak{c}$ (not $a+b$), so $a=n+d$. For $\mathfrak{c}\in\mathbb{C}[x]^{S_n}[\tau]$ put
\[
\mathfrak{H}_{\mathfrak{c}}(\tau):=\int_0^\tau\mathfrak{c}(\sigma)\mathfrak{f}(\sigma)\,d\sigma,\qquad\mathsf{F}^{\mathfrak{c}}_{rt}:=\mathfrak{H}_{\mathfrak{c}}[x_r,x_t]\quad(r\ne t).
\]

\begin{proposition}[the space $\mathsf{Z}(n,a)$]\label{prop:Zspace}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\mathsf{F}^{\mathfrak{c}}$ has $\mathsf{H}_{rwt}=0$ for all distinct $r,w,t$, and $\mathsf{F}^{\mathfrak{c}}_{rt}=0$ on $x_r=x_t$; it is shift invariant if
$\mathfrak{c}$ is, and homogeneous of degree $d+n$ if $\mathfrak{c}$ is homogeneous of degree $d$ (in $\tau$ and $x$ together).
\item Every $\mathsf{F}\in\mathsf{Z}(n,a)$ is $\mathsf{F}^{\mathfrak{c}}$ for a shift invariant $\mathfrak{c}$, homogeneous of degree $a-n$.
\item $\mathsf{F}^{\mathfrak{c}}=0$ if and only if $\mathfrak{c}=\mathfrak{f}\mathfrak{q}'+2\mathfrak{f}'\mathfrak{q}$ for some $\mathfrak{q}\in\mathbb{C}[x]^{S_n}[\tau]$. Such
$\mathfrak{c}\ne0$ have $\tau$-degree at least $n-1$.
\item Let $\mathfrak{c}$ be shift invariant and homogeneous of degree $d$, $\mathfrak{H}_{\mathfrak{c}}(\tau)=\sum_kc_k\tau^k$, and read each $c_k$ as a conjugation-invariant polynomial
function of $X$ (a symmetric polynomial in its eigenvalues). Then
\[
\varphi_{\mathfrak{c}}(X,Y):=\sum_kc_k(X)\tr\Bigl(\sum_{i+j=k-1}X^iYX^jY\Bigr),
\]
restricted to $\mathfrak{sl}_n\times\mathfrak{sl}_n$, lies in $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ ($a=d+n$) and has data $(\mathsf{F}^{\mathfrak{c}},0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $\mathsf{H}_{rt}=\mathfrak{H}_{\mathfrak{c}}(x_r)-\mathfrak{H}_{\mathfrak{c}}(x_t)$ is a coboundary, so $\mathsf{H}_{rwt}=0$. At $x_r=x_t=u$,
$\mathsf{F}^{\mathfrak{c}}_{rt}=\mathfrak{H}_{\mathfrak{c}}'(u)=\mathfrak{c}(u)\mathfrak{f}(u)=0$. If $\mathfrak{c}$ is shift invariant, substituting $\sigma\mapsto\sigma+c$ gives
$\mathfrak{H}_{\mathfrak{c}}(\tau+c;x+c\mathbf{1})=\mathfrak{H}_{\mathfrak{c}}(\tau;x)-\mathfrak{H}_{\mathfrak{c}}(-c;x)$, and divided differences kill the constant. If
$\mathfrak{c}$ is homogeneous of degree $d$, then $\mathfrak{H}_{\mathfrak{c}}$ is homogeneous of degree $d+n+1$, so $\mathsf{F}^{\mathfrak{c}}$ has degree $d+n$.

(b) \emph{Coboundary.} $\mathsf{H}_{rwt}=0$ gives $\mathsf{H}_{rs}=\mathsf{H}_{r1}+\mathsf{H}_{1s}$ for $r,s\ne1$; with $\epsilon_r:=\mathsf{H}_{r1}$ ($\epsilon_1:=0$),
$\mathsf{H}_{rs}=\epsilon_r-\epsilon_s$. Put $\eta_r:=\frac1n\sum_s\mathsf{H}_{rs}$; then $\mathsf{H}_{rs}=\eta_r-\eta_s$, and $(\eta_r)$ is $S_n$-equivariant. $\eta_1$ is a
polynomial symmetric in $x_2,\dots,x_n$, hence a polynomial in $x_1$ and the elementary symmetric functions of $x$ (as
$e_m(x_2,\dots,x_n)=\sum_i(-x_1)^ie_{m-i}(x)$): $\eta_1=\eta(x_1)$ with $\eta\in\mathbb{C}[x]^{S_n}[\tau]$, and $\eta_r=\eta(x_r)$ by equivariance. So
$\mathsf{F}_{rt}=\eta[x_r,x_t]$. \emph{The collisions.} On $x_1=x_2=u$, $\mathsf{F}_{12}=\eta'(u)$; so $\eta'(x_1;x)$ vanishes on $x_1=x_2$, hence (symmetry
in $x_2,\dots,x_n$) on every $x_1=x_j$, and $\mathfrak{f}'(x_1)=\prod_{j\ge2}(x_1-x_j)$ divides it: $\eta'(x_1)=\mathfrak{f}'(x_1)\mathfrak{s}(x_1)$ with
$\mathfrak{s}\in\mathbb{C}[x]^{S_n}[\tau]$ (as above). Then $\eta'-\mathfrak{f}'\mathfrak{s}$ vanishes at every $x_r$; dividing by the monic $\mathfrak{f}$ (the remainder has
degree $<n$ and $n$ roots), $\eta'=\mathfrak{f}'\mathfrak{s}+\mathfrak{f}\mathfrak{t}$. As $\mathfrak{f}'\mathfrak{s}=(\mathfrak{f}\mathfrak{s})'-\mathfrak{f}\mathfrak{s}'$,
$\eta=\mathfrak{f}\mathfrak{s}+\mathfrak{H}_{\mathfrak{c}}+\mathrm{const}$ with $\mathfrak{c}:=\mathfrak{t}-\mathfrak{s}'$, and $\mathfrak{f}(x_r)=0$ gives $\mathsf{F}=\mathsf{F}^{\mathfrak{c}}$. \emph{Shift invariance.} $\mathbb{T}\mathfrak{H}_{\mathfrak{c}}-\mathfrak{H}_{\mathbb{T}\mathfrak{c}}
=\mathfrak{c}(0)\mathfrak{f}(0)$ is constant in $\tau$, and $\sum_l\partial_l[g(x_r;x)]=(\mathbb{T}g)(x_r;x)$ for $g\in\mathbb{C}[x]^{S_n}[\tau]$; so
$(\sum_l\partial_l)\mathsf{F}^{\mathfrak{c}}=\mathsf{F}^{\mathbb{T}\mathfrak{c}}$. As $\mathsf{F}$ is shift invariant, $\mathsf{F}^{\mathbb{T}\mathfrak{c}}=0$, so
$\mathbb{T}\mathfrak{c}=\mathfrak{f}\mathfrak{r}'+2\mathfrak{f}'\mathfrak{r}$ by (c). In the coordinates $\tau-p_1/n$, the centred power sums $P_2,\dots,P_n$ and
$p_1$, $\mathbb{T}=n\,\partial/\partial p_1$, so $\mathbb{T}$ is onto: choose $\mathfrak{q}$ with $\mathbb{T}\mathfrak{q}=\mathfrak{r}$. Then
$\mathbb{T}(\mathfrak{f}\mathfrak{q}'+2\mathfrak{f}'\mathfrak{q})=\mathbb{T}\mathfrak{c}$, so $\mathfrak{c}-(\mathfrak{f}\mathfrak{q}'+2\mathfrak{f}'\mathfrak{q})$ is shift
invariant and has the same data, by (c). Taking homogeneous components gives degree $a-n$ (by (a)).

(c) $\mathsf{F}^{\mathfrak{c}}=0$ if and only if $\mathfrak{H}_{\mathfrak{c}}-\mathfrak{H}_{\mathfrak{c}}(x_1)$ vanishes at every $x_r$, that is,
$\mathfrak{H}_{\mathfrak{c}}=\mathfrak{f}\mathfrak{q}_0+\mathrm{const}$. Differentiating, $\mathfrak{c}\mathfrak{f}=\mathfrak{f}'\mathfrak{q}_0+\mathfrak{f}\mathfrak{q}_0'$, so
$\mathfrak{f}\mid\mathfrak{f}'\mathfrak{q}_0$, so $\mathfrak{f}\mid\mathfrak{q}_0$ ($\mathfrak{f}$ and $\mathfrak{f}'$ are coprime), and $\mathfrak{q}_0=\mathfrak{f}\mathfrak{q}$ gives
$\mathfrak{c}=\mathfrak{f}\mathfrak{q}'+2\mathfrak{f}'\mathfrak{q}$. Conversely $\mathfrak{H}_{\mathfrak{f}\mathfrak{q}'+2\mathfrak{f}'\mathfrak{q}}=\mathfrak{f}^2\mathfrak{q}-(\mathfrak{f}^2\mathfrak{q})(0)$,
whose divided differences at the roots of $\mathfrak{f}$ vanish. If $\mathfrak{q}$ has leading term $q\tau^m$, then $\mathfrak{c}$ has leading term
$(m+2n)q\tau^{n+m-1}$, so its $\tau$-degree is $n+m-1\ge n-1$.

(d) At $X=\operatorname{diag}(x)$, $\tr(X^iYX^jY)=\sum_{r,t}x_r^ix_t^jY_{rt}Y_{tr}$, so $\sum_{i+j=k-1}$ gives
$\frac{x_r^k-x_t^k}{x_r-x_t}Y_{rt}Y_{tr}$ for $r\ne t$ and $kx_r^{k-1}Y_{rr}^2$. Summing with the $c_k$: the coefficient of $Y_{rt}Y_{tr}$ is
$\mathsf{F}^{\mathfrak{c}}_{rt}$, that of $Y_{rr}^2$ is $\mathfrak{H}_{\mathfrak{c}}'(x_r)=0$, and there are no terms $Y_{rr}Y_{tt}$ ($r\ne t$) (this is the
divided-difference (Dalecki\u{\i}--Kre\u{\i}n) structure of Step~1 of the proof of Proposition~\ref{prop:eigencoords}, \cite{LS01}). So $\varphi_{\mathfrak{c}}(X,Y+cI)=\varphi_{\mathfrak{c}}(X,Y)$,
and shift invariance of $\mathfrak{c}$ gives $\varphi_{\mathfrak{c}}(X+cI,Y)=\varphi_{\mathfrak{c}}(X,Y)$; this holds at diagonal $X$, hence everywhere by
conjugation and density. So $\varphi_{\mathfrak{c}}(X_0,Y_0)=\varphi_{\mathfrak{c}}(X,Y)$: the restriction $\varphi$ to $\mathfrak{sl}_n\times\mathfrak{sl}_n$ has
$\tilde\varphi=\varphi_{\mathfrak{c}}$, with data $(\mathsf{F}^{\mathfrak{c}},0)$. As $\mathsf{G}=0$, $Q_X(X,\cdot)=\sum_t(\mathsf{G}x)_t(\cdot)_{tt}=0$, so
$\mathcal{E}\varphi=0$.
\end{proof}

For $\mathfrak{c}$ as above, $h:=\mathfrak{H}_{\mathfrak{c}}$ and $i\ne j$, put
\[
\mathfrak{K}_{ij}:=\kappa\,(h_j-h_i)-x_{ij}\,h_{ij}\in\mathbb{C}[x][\tau],\qquad\mathfrak{f}_{ij}:=\frac{\mathfrak{f}}{(\tau-x_i)(\tau-x_j)},
\]
so $\mathfrak{K}_{ji}=-\mathfrak{K}_{ij}$. Differentiating under the integral,
$\mathfrak{K}_{ij}'=\mathfrak{f}\bigl[\kappa(\partial_j-\partial_i)\mathfrak{c}-x_{ij}\partial_i\partial_j\mathfrak{c}+x_{ij}(y_j\partial_i\mathfrak{c}+y_i\partial_j\mathfrak{c})
+(\kappa-1)x_{ij}y_iy_j\mathfrak{c}\bigr]$, as $y_i-y_j=x_{ij}y_iy_j$.

\begin{proposition}[generic rows]\label{prop:Rgeneric}
Let $n\ge4$, $\mathfrak{c}$ shift invariant and homogeneous of degree $d\le n-4$, $\mathsf{F}=\mathsf{F}^{\mathfrak{c}}$ and $\mathsf{G}=0$. If every generic
order-one row vanishes at $\kappa$ and $(n-1)(\kappa-1)\ne d$, then $\mathsf{F}=0$.
\end{proposition}

\begin{proof}
With $\mathsf{G}=0$ and $\mathsf{c}=0$, $\psi^{(pq)}_w=h_w[x_p,x_q]$ for $w\notin\{p,q\}$, so $(\delta_i\psi)_j=-h_j[x_p,x_q,x_i]+h_j[x_p,x_q,x_i]=0$ (second
divided differences are symmetric), and the generic row $\Psi_{pq}(e_i,e_j)$ is $\mathfrak{K}_{ij}[x_p,x_q]$. Write
$\mathfrak{K}_{ij}'=\mathfrak{f}_{ij}\,\mathfrak{m}_{ij}$ with $\mathfrak{m}_{ij}=-x_{ij}\mathfrak{e}_{ij}$,
\[
\mathfrak{e}_{ij}:=(1-\kappa)\mathfrak{c}+\bigl[\kappa D_{ij}\mathfrak{c}+\partial_i\partial_j\mathfrak{c}\bigr](\tau-x_i)(\tau-x_j)-(\tau-x_j)\partial_j\mathfrak{c}-(\tau-x_i)\partial_i\mathfrak{c},
\qquad D_{ij}\mathfrak{c}:=\frac{(\partial_j-\partial_i)\mathfrak{c}}{x_j-x_i}.
\]
As $\mathfrak{c}$ is homogeneous of degree $d$ in $\tau$ and $x$, every term of $\mathfrak{e}_{ij}$ has $\tau$-degree at most $d$. The rows for
$p,q\notin\{i,j\}$ say that $\mathfrak{K}_{ij}$ takes one value $c$ at the $n-2$ roots of $\mathfrak{f}_{ij}$, where also $\mathfrak{K}_{ij}'=0$; so
$\mathfrak{K}_{ij}-c=\mathfrak{f}_{ij}^2\mathfrak{r}$ and $\mathfrak{m}_{ij}=2\mathfrak{f}_{ij}'\mathfrak{r}+\mathfrak{f}_{ij}\mathfrak{r}'$. If $\mathfrak{r}\ne0$ has $\tau$-degree
$e$, the right side has leading coefficient $(2(n-2)+e)$ times that of $\mathfrak{r}$, so $\tau$-degree $n-3+e\ge n-3>d$; so $\mathfrak{r}=0$ and $\mathfrak{e}_{ij}=0$. At $\tau=x_i$:
$(\kappa-1)\mathfrak{c}(x_i)+x_{ij}(\partial_j\mathfrak{c})(x_i)=0$ for every $j\ne i$. By Euler's identity and shift invariance,
$\sum_l(x_i-x_l)\partial_l\mathfrak{c}=(\tau-x_i)\mathfrak{c}'-d\,\mathfrak{c}$, so summing over $j\ne i$ gives $[(n-1)(\kappa-1)-d]\,\mathfrak{c}(x_i)=0$.
So $\mathfrak{c}$, of $\tau$-degree at most $d<n$, vanishes at the $n$ points $x_i$: $\mathfrak{c}=0$.
\end{proof}

\begin{theorem}[the coincident rows]\label{thm:Lfive}
Let $n\ge3$, $\kappa\in\mathbb{C}$, $\mathfrak{c}$ shift invariant and homogeneous of degree $d\ge0$, $\mathsf{F}=\mathsf{F}^{\mathfrak{c}}$ and $\mathsf{G}=0$.
Suppose that every coincident order-one row $\Psi_{pq}(e_q,e_l)$ ($p,q,l$ distinct) vanishes at $\kappa$, identically in $x$. If
\[
(n-2)(\kappa-k-1)\ne d-kn\qquad\text{for every integer }k\text{ with }0\le k\le d/n,\tag{ND}\label{eq:ND}
\]
then $\mathsf{F}=0$. At $\kappa=n$, \eqref{eq:ND} holds whenever $a=n+d\le(n-1)^2$.
\end{theorem}

\begin{proof}
\emph{(1) The coincident row.} Let $h=\mathfrak{H}_{\tilde{\mathfrak{c}}}$ for any $\tilde{\mathfrak{c}}$ with $\mathsf{F}^{\tilde{\mathfrak{c}}}=\mathsf{F}$. With $\mathsf{G}=0$ and $\mathsf{c}=0$:
$\Theta=0$, $\psi^{(pq)}_w=h_w[x_p,x_q]$ for $w\notin\{p,q\}$, and $\psi^{(pq)}_q=\partial_q\mathsf{F}_{pq}-\mathsf{F}_{pq}/x_{pq}=h_q[x_p,x_q]$, as
$\partial_q\mathsf{F}_{pq}=h_q[x_p,x_q]-h'(x_q)/x_{pq}+\mathsf{F}_{pq}/x_{pq}$ and $h'(x_q)=\tilde{\mathfrak{c}}(x_q)\mathfrak{f}(x_q)=0$. So $\psi^{(rs)}_w=h_w[x_r,x_s]$
for every $w\ne r$. In the $(e_q,e_l)$ component of $\Psi_{pq}$ only the term $m=l$ of the sum contributes:
\[
\Psi_{pq}(e_q,e_l)=\kappa(\psi_l-\psi_q)-x_q\Bigl(\partial_q\psi_l-\frac{\psi_l}{x_{pq}}\Bigr)+x_l\bigl(\partial_l\psi_q-(\delta_l\psi)_q\bigr).
\]
Here $\partial_q\psi_l-\psi_l/x_{pq}=h_{lq}[x_p,x_q]-h_l'(x_q)/x_{pq}$, and $h_l'=(\partial_l\tilde{\mathfrak{c}})\mathfrak{f}-y_l\tilde{\mathfrak{c}}\mathfrak{f}$ vanishes at $\tau=x_q$
($q\ne l$); $\partial_l\psi_q=h_{ql}[x_p,x_q]$; and $(\delta_l\psi)_q=-h_q[x_p,x_q,x_l]+h_q[x_p,x_l,x_q]=0$. So
$\Psi_{pq}(e_q,e_l)=\mathfrak{K}_{ql}[x_p,x_q]$, with $\mathfrak{K}$ built from this $h$.

\emph{(2) One value at all $n$ points.} Fix $i\ne j$. The rows with $(q,l)=(i,j)$ and $(j,i)$ and $p\notin\{i,j\}$ give
$\mathfrak{K}_{ij}(x_p)=\mathfrak{K}_{ij}(x_i)=\mathfrak{K}_{ij}(x_j)$: $\mathfrak{K}_{ij}$ takes one value $c_{ij}\in\mathbb{C}[x]$ at $x_1,\dots,x_n$.

\emph{(3) The form $\mathfrak{f}^k\mathfrak{b}$.} Let $\mathfrak{b}\in\mathbb{C}[x]^{S_n}[\tau]$, $k\ge0$, and $h=\mathfrak{H}_{\mathfrak{f}^k\mathfrak{b}}$. As $\partial_w\mathfrak{f}^k=-ky_w\mathfrak{f}^k$,
\begin{gather*}
\mathfrak{K}_{ij}'=\mathfrak{f}^k\mathfrak{f}_{ij}\,\mathfrak{m}^{(k)}_{ij}[\mathfrak{b}],\\
\mathfrak{m}^{(k)}_{ij}[\mathfrak{b}]:=(\tau-x_i)(\tau-x_j)\bigl[\kappa(\partial_j-\partial_i)\mathfrak{b}-x_{ij}\partial_i\partial_j\mathfrak{b}\bigr]\\
+(k+1)x_{ij}\bigl[(\tau-x_j)\partial_j\mathfrak{b}+(\tau-x_i)\partial_i\mathfrak{b}\bigr]+(k+1)(\kappa-k-1)x_{ij}\mathfrak{b}
\end{gather*}
(the coefficient of $y_iy_j\mathfrak{b}$ is $\kappa k-k^2-2k+\kappa-1=(k+1)(\kappa-k-1)$). At $\tau=x_i$,
$\mathfrak{m}^{(k)}_{ij}[\mathfrak{b}](x_i)=(k+1)x_{ij}\bigl[x_{ij}(\partial_j\mathfrak{b})(x_i)+(\kappa-k-1)\mathfrak{b}(x_i)\bigr]$.

\emph{(4) One rung.} Suppose $\mathsf{F}=\mathsf{F}^{\mathfrak{f}^k\mathfrak{b}}$ with $\mathfrak{b}$ shift invariant and homogeneous of degree $d_{\mathfrak{b}}:=d-kn\ge0$,
and that \eqref{eq:ND} holds at this $k$. By (1) and (2), with $h=\mathfrak{H}_{\mathfrak{f}^k\mathfrak{b}}$, $K:=\mathfrak{K}_{ij}-c_{ij}\in\mathbb{C}[x][\tau]$ vanishes at every
$x_r$, and $K'=\mathfrak{f}^k\mathfrak{f}_{ij}\mathfrak{m}^{(k)}_{ij}=\mathfrak{f}_{ij}^{k+1}(\tau-x_i)^k(\tau-x_j)^k\mathfrak{m}^{(k)}_{ij}$. By Taylor expansion over $\mathbb{C}[x]$,
$K$ vanishes to order at least $k+2$ at each root of $\mathfrak{f}_{ij}$ and $k+1$ at $x_i$ and $x_j$; dividing by these monic, pairwise coprime
factors (in $\mathbb{C}(x)[\tau]$; the quotient lies in $\mathbb{C}[x][\tau]$ as the divisor is monic), $K=\mathfrak{f}^{k+1}\mathfrak{f}_{ij}\mathfrak{l}_{ij}$ with
$\mathfrak{l}_{ij}\in\mathbb{C}[x][\tau]$. Differentiating and cancelling $\mathfrak{f}^k$:
$\mathfrak{f}_{ij}\mathfrak{m}^{(k)}_{ij}=(k+1)\mathfrak{f}'\mathfrak{f}_{ij}\mathfrak{l}_{ij}+\mathfrak{f}(\mathfrak{f}_{ij}\mathfrak{l}_{ij})'$. At $\tau=x_i$ ($\mathfrak{f}(x_i)=0$,
$\mathfrak{f}'(x_i)=x_{ij}\mathfrak{f}_{ij}(x_i)$), cancelling $\mathfrak{f}_{ij}(x_i)$ and $(k+1)x_{ij}$ in the domain $\mathbb{C}[x]$,
\[
x_{ij}(\partial_j\mathfrak{b})(x_i)+(\kappa-k-1)\,\mathfrak{b}(x_i)=\mathfrak{f}_{ij}(x_i)\,\mathfrak{l}_{ij}(x_i),\qquad\mathfrak{f}_{ij}(x_i)=\prod_{m\ne i,j}(x_i-x_m).\tag{$*_k$}\label{eq:rung}
\]
By Euler's identity and shift invariance, $\sum_{j\ne i}x_{ij}(\partial_j\mathfrak{b})(x_i)=-d_{\mathfrak{b}}\mathfrak{b}(x_i)$. Fix $l\ne i$ and sum \eqref{eq:rung}
over $j\notin\{i,l\}$: each right side has the factor $x_i-x_l$, and the left sides add to
$[(n-1)(\kappa-k-1)-d_{\mathfrak{b}}]\mathfrak{b}(x_i)-[x_{il}(\partial_l\mathfrak{b})(x_i)+(\kappa-k-1)\mathfrak{b}(x_i)]$, which is
$[(n-2)(\kappa-k-1)-d_{\mathfrak{b}}]\mathfrak{b}(x_i)$ modulo $x_i-x_l$ (every cancellation above happened in a domain, so \eqref{eq:rung} is an
identity in $\mathbb{C}[x]$ and may be reduced modulo $x_i-x_l$). By \eqref{eq:ND}, $x_i-x_l$ divides $\mathfrak{b}(x_i;x)$, for every $l\ne i$; as these
are pairwise non-associate primes,
$\mathfrak{b}(x_i)=\mathfrak{f}'(x_i)N_i$ with $N_i\in\mathbb{C}[x]$. As in (b) of Proposition~\ref{prop:Zspace}, $N_i=\mathfrak{u}(x_i)$ with
$\mathfrak{u}\in\mathbb{C}[x]^{S_n}[\tau]$, which we take of $\tau$-degree $<n$; it is then unique, hence shift invariant and homogeneous. Then
$\mathfrak{b}-\mathfrak{f}'\mathfrak{u}$ vanishes at every $x_r$, so $\mathfrak{b}=\mathfrak{f}'\mathfrak{u}+\mathfrak{f}\mathfrak{v}$ with $\mathfrak{v}$ shift invariant and
homogeneous. With $\mathfrak{q}:=\mathfrak{f}^k\mathfrak{u}/(k+2)$, $\mathfrak{f}\mathfrak{q}'+2\mathfrak{f}'\mathfrak{q}=\mathfrak{f}^k\mathfrak{f}'\mathfrak{u}+\mathfrak{f}^{k+1}\mathfrak{u}'/(k+2)$, so
\[
\mathfrak{f}^k\mathfrak{b}=(\mathfrak{f}\mathfrak{q}'+2\mathfrak{f}'\mathfrak{q})+\mathfrak{f}^{k+1}\mathfrak{b}_1,\qquad\mathfrak{b}_1:=\mathfrak{v}-\mathfrak{u}'/(k+2),
\]
with $\mathfrak{b}_1$ shift invariant, homogeneous of degree $d-(k+1)n$, and $\mathsf{F}^{\mathfrak{f}^k\mathfrak{b}}=\mathsf{F}^{\mathfrak{f}^{k+1}\mathfrak{b}_1}$ by
Proposition~\ref{prop:Zspace}(c).

\emph{(5) The ladder.} Start with $k=0$, $\mathfrak{b}=\mathfrak{c}$. Each rung keeps $\mathsf{F}$ and raises $k$; after the rung $k=\lfloor d/n\rfloor$ the degree is
negative, so $\mathfrak{b}_1=0$ and $\mathsf{F}=0$. At $\kappa=n$, equality in \eqref{eq:ND} means $d=(n-1)(n-2)+2k$, so \eqref{eq:ND} holds for
$d<(n-1)(n-2)$, that is, $a\le(n-1)^2$.
\end{proof}

\begin{corollary}\label{cor:Lfive}
Let $n\ge4$ and $n\le a\le(n^2-2)/2$. If every kernel vector at $\kappa=n$ has $\vartheta_{123}=0$ (step~(2) of the proof of
Theorem~\ref{thm:Pone}), then $\kappa=n$ is not an eigenvalue of the pencil on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$.
\end{corollary}

\begin{proof}
With $\vartheta_{123}=0$, steps (2)--(4) of the proof of Theorem~\ref{thm:Pone} (with $\mu=n^2-a\ne0$) give $\mathsf{G}=0$ and $\mathsf{F}\in\mathsf{Z}(n,a)$; by
Proposition~\ref{prop:Zspace}(b), $\mathsf{F}=\mathsf{F}^{\mathfrak{c}}$ with $\mathfrak{c}$ shift invariant of degree $a-n$. The coincident rows vanish for a kernel
vector, so Theorem~\ref{thm:Lfive} at $\kappa=n$ gives $\mathsf{F}=0$ (as $(n^2-2)/2\le(n-1)^2$), and step~(6) gives $\varphi=0$.
\end{proof}

\begin{remark}\label{rem:Lfive}
(1) Equivalently (the contrapositive of Theorem~\ref{thm:Lfive}): a nonzero $\mathsf{F}^{\mathfrak{c}}$ with $\mathsf{G}=0$ that passes the coincident rows needs
$\kappa=k+1+(d-kn)/(n-2)$ for some integer $0\le k\le d/n$. Each such value with $d=kn$ is reached: with $\mathfrak{b}=1$, (3) gives
$\mathfrak{m}^{(k)}_{ij}[1]=(k+1)(\kappa-k-1)x_{ij}$, so at $\kappa=k+1$ every $\mathfrak{K}_{ij}$ is constant and $\mathsf{F}^{\mathfrak{f}^k}\ne0$ ($a=(k+1)n$,
$\mu=0$) passes every order-one row; $k=0$ is $\mathfrak{c}=1$ at $\kappa=1$, $k=1$ is $\mathsf{F}^{\mathfrak{f}}$ at $(4,8)$ and $(5,10)$ at
$\kappa=2$, and $k=2$ is $\mathsf{F}^{\mathfrak{f}^2}$ at $(3,9)$ at $\kappa=3$. So the exceptional set cannot be cut back to its values with $k=0$.
($\mathsf{F}^{\mathfrak{f}^k}\ne0$ by Proposition~\ref{prop:Zspace}(c):
if $\mathfrak{f}^m=\mathfrak{f}\mathfrak{q}'+c\,\mathfrak{f}'\mathfrak{q}$ with a constant $c\ge2$ and $m\ge1$, then $\mathfrak{f}\mid\mathfrak{q}$, and
$\mathfrak{q}=\mathfrak{f}\mathfrak{q}_1$ gives $\mathfrak{f}^{m-1}=\mathfrak{f}\mathfrak{q}_1'+(c+1)\mathfrak{f}'\mathfrak{q}_1$; at $m=0$ the right side has $\tau$-degree at
least $n-1\ge1$ or is $0$.)

(2) The same proof as for Corollary~\ref{cor:Lfive} works for $n\le a\le(n-1)^2$; only step~(2) and Corollary~\ref{cor:Pone} use dominance. The
hand proof of step~(5) uses the coincident rows, not the generic rows of step~(5) of Theorem~\ref{thm:Pone}; both are necessary conditions.
The coincident rows are not limits of the generic ones at a given $n$: Lemma~\ref{lem:mirrorrows}(ii) is a statement about the formal system of
Subsection~\ref{subsec:mirror}, ``whose specializations at the integers $n\ge a+6$ are the pencils''. For example, at $(n,a)=(4,5)$, $\kappa=2$ and
$\mathfrak{c}=\tau-p_1/4$, all generic rows vanish, but \eqref{eq:rung} at $(i,j)=(1,2)$, $k=0$ reads $(2x_1-x_3-x_4)/4=(x_1-x_3)(x_1-x_4)\mathfrak{l}_{12}(x_1)$,
which is impossible by degree. For two-point data read at $n$, Lemma~\ref{lem:mirrorrows}(ii) itself is an identity between row formulas in the slots and
the $p_k$, and it specializes at every $n$ (Lemma~\ref{lem:evenBprime}); this remark concerns vanishing, not that identity.

(3) (Computations, supporting.) The generic rows of step~(5) alone have a nonzero solution on $\mathsf{Z}(n,a)$ at five pairs. At the four of them
outside the exceptional set of Theorem~\ref{thm:Lfive} ($(4,5)$ at $\kappa=2$, $(4,7)$ at $\kappa=3$, $(4,9)$ at $\kappa=4$, $(5,10)$ at $\kappa=3$), exact
computations with the coincident rows added give $0$, by two independent programs, one built from the definitions in
Proposition~\ref{prop:orderone}. The fifth, $(4,8)$ at $\kappa=3$, lies in the exceptional set $\{3,2\}$; there the coincident rows alone give $0$ (a
scan), and a direct computation of the whole test has no root $\kappa=3$. In $29$ pairs no solution violates Theorem~\ref{thm:Lfive}, and every
surviving solution has $\mu=0$.

(4) Theorem~\ref{thm:Lfive} and Corollary~\ref{cor:Lfive} give no bound on $d(n)$ by themselves: step~(2) holds for odd dominant $a$
(Theorem~\ref{thm:steptwo}; so Corollary~\ref{cor:steptwo}), and for even $a$ the argument breaks at step~(2), where one more row takes its place (Theorems~\ref{thm:evenEV} and~\ref{thm:triangle}; so
Corollary~\ref{cor:Peven}); step~(5) itself holds for both parities. Nothing here says that a value in the exceptional set of
Theorem~\ref{thm:Lfive} is an eigenvalue.
\end{remark}

\subsection{The layer $\tau_3=2$ at $n=7$}\label{subsec:Kseven}
In this subsection $F=\mathbb{C}$, $b=2$ and $n=s=7$, so $N=46$. We show, with a computer, that $\kappa=7$ is not an eigenvalue of the pencil
$\kappa\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(7)$ for any $a$ with $3\le a\le23$ (Theorem~\ref{thm:Kseven}): no nonzero $\varphi$
there has $7\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$. Hence $\mathrm{K}_7(7)_\tau=0$ for every $\tau=(47-a,a,2)$ with $a\ge3$, and every conjugation
type $\kappa$ of $K_{B(7,2)}$ with $\kappa'_3\le1$ is $(3,1^{43})$ (Corollary~\ref{cor:Kseven}). This is the consequence of
Conjecture~\ref{conj:L2} noted after it, at $n=7$, proved without the conjecture. At $a=2$, $\kappa=7$ is an eigenvalue
(Theorem~\ref{thm:pencil22}). For $a\ge24$, $\tau$ is not a partition, so $\mathrm{K}_7(7)_\tau=0$ trivially; there the pencil is not tested, and
$\mathcal{F}^{\mathcal{E}}_{(a,2)}(7)$ can be nonzero.

\emph{The computation.} Let $T(a,b)$, $\operatorname{ev}$ and $\mathcal{E}_{\mathrm{f}}$ be as in Subsection~\ref{subsec:Bfive}, with $\mathfrak{sl}_7$ in
place of $\mathfrak{sl}_5$; so $\operatorname{ev}(\ker\mathcal{E}_{\mathrm{f}})\subseteq\mathcal{F}^{\mathcal{E}}_{(a,b)}(7)$. Fix $a$ and a prime $p\ne7$, and put
$h:=\dim\mathcal{F}^{\mathcal{E}}_{(a,2)}(7)$. The program does three things.
\begin{enumerate}[leftmargin=*]
\item[(M1)] It checks that $\mathcal{E}_{\mathrm{f}}\colon\mathbb{Q}^{T(a,2)}\to\mathbb{Q}^{T(a+1,1)}$ is onto modulo $p$, that is, has rank $|T(a+1,1)|$ there.
\item[(M2)] It chooses $h$ vectors of $H_p:=\ker(\mathcal{E}_{\mathrm{f}}\bmod p)$ whose values, as functions at $n=7$, are independent modulo $p$ at some
points of $M_7(\mathbb{F}_p)^2$ with trace $0$ (a vector is kept if its values are not in the span of the values of the earlier ones).
\item[(M3)] At some base points $(A_2,A_3)\in M_7(\mathbb{F}_p)^2$ and vectors $u,y_1,y_2,y_3$ it computes, for each chosen function $\varphi$, the
value $\Omega f_7(uy_1^T,uy_2^T,uy_3^T)$ from its definition (Subsection~\ref{subsec:pencil}), exactly in
$\mathbb{F}_p[t_1,t_2,t_3]/(t_1^2,t_2^2,t_3^2)$; by Lemma~\ref{lem:identityJ} it is $7\mathcal{Z}(\varphi)-\mathcal{J}(\varphi)$ (over $\mathbb{Q}$, at integer
lifts of these points; see the proof of Lemma~\ref{lem:Ksevencert}(ii)). Let $r_p$ be the rank modulo
$p$ of the matrix of these values.
\end{enumerate}

\begin{lemma}[the certificate]\label{lem:Ksevencert}
If \textup{(M1)} holds, \textup{(M2)} finds $h$ vectors and $r_p=h$, then no nonzero $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(7)$ has
$7\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every base point and for all $u,y_1,y_2,y_3$.
\end{lemma}

\begin{proof}
(i) By (M1) the rank of $\mathcal{E}_{\mathrm{f}}$ over $\mathbb{Q}$ is maximal too, so $H_p$ is the reduction of the saturated lattice
$\ker\mathcal{E}_{\mathrm{f}}\cap\mathbb{Z}^{T(a,2)}$, and the vectors chosen in (M2) lift to integer vectors $c_1,\dots,c_h\in\ker\mathcal{E}_{\mathrm{f}}$. Put
$f_i:=\operatorname{ev}(c_i)\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(7)$. Lift the points of (M2) to integer matrices; their trace is $0$ only modulo $p$, so read
$f_i$ there as $\tilde f_i(X,Y)=f_i(X_0,Y_0)$. Its values lie in $\mathbb{Z}[1/7]$, and modulo $p$ they are the computed values, as the points have
trace $0$ modulo $p$. So the values of $f_1,\dots,f_h$ form a $p$-integral matrix whose reduction has rank $h$; hence $f_1,\dots,f_h$ are
independent over $\mathbb{Q}$, so over $\mathbb{C}$, and, as $h=\dim\mathcal{F}^{\mathcal{E}}_{(a,2)}(7)$, they are a basis. (ii) Let $\varphi\ne0$ have $7\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$.
Lift the points of (M3) to integers. At these points the conditions $\sum_iq_i\,(7\mathcal{Z}-\mathcal{J})(f_i)=0$ on the coordinates of
$\varphi=\sum_iq_if_i$ have rational coefficients (Lemma~\ref{lem:identityJ} holds at every base point of $M_7^2$, and the rows evaluate $\varphi$
through $\tilde\varphi$, as the definition does), and $\varphi$ is a nonzero solution; so there is a nonzero rational solution, and we may take
it with $q_i\in\mathbb{Z}_{(p)}$, not all divisible by $p$. The entries are $p$-integral (the only denominator is $7$, from the traceless parts)
and reduce to the computed ones. So $(q_i\bmod p)\ne0$ is in the kernel of a matrix of rank $r_p=h$ with $h$ columns, a contradiction.
\end{proof}

This follows the proof of Lemma~\ref{lem:Bfiverank}, at $n=7$ and with $r=h$, using only the rows (S1) at $P_1=I$ in the pencil
form; the difference is that the points have trace $0$ only modulo $p$ and are read through their traceless parts.

\begin{theorem}[computer-assisted]\label{thm:Kseven}
For every $a$ with $3\le a\le23$, $\kappa=7$ is not an eigenvalue of the pencil $\kappa\mathcal{Z}-\mathcal{J}$ on
$\mathcal{F}^{\mathcal{E}}_{(a,2)}(7)$.
\end{theorem}

\begin{proof}
For each such $a$, with $p=469762049$, the program gives (M1), $h$ vectors in (M2), and $r_p=h$ in (M3) at $3h+20$ random base points
(Remark~\ref{rem:Kseven}(1)). So Lemma~\ref{lem:Ksevencert} applies.
\end{proof}

\begin{corollary}\label{cor:Kseven}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\mathrm{K}_7(7)_\tau=0$ for every $\tau=(47-a,a,2)$ with $a\ge3$.
\item Every conjugation type $\kappa$ of $K_{B(7,2)}$ with $\kappa'_3\le1$ is $(3,1^{43})$, and it occurs once.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) For $a\ge24$, $47-a<a$, so $\tau$ is not a partition and $\mathrm{R}_7(7)_\tau=0$ (Lemma~\ref{lem:rectangle}(ii)). Let $3\le a\le23$ and
$f\in\mathrm{K}_7(7)_\tau$. By Lemma~\ref{lem:rectangle}(ii), $f\mapsto\varphi_f$ is injective, $\varphi_f\in\mathcal{F}^{\mathcal{E}}_{(a,2)}(7)$, and
$f=\det(P_1)^7\varphi_f((P_1^{-1}P_2)_0,(P_1^{-1}P_3)_0)$ on $\det P_1\ne0$, which is $f_7$ built from $\varphi_f$. So (S1) for $f$ at
$P=(I,A_2,A_3)$ is $\Omega f_7(uy_1^T,uy_2^T,uy_3^T)=7\mathcal{Z}(\varphi_f)-\mathcal{J}(\varphi_f)$ (Lemma~\ref{lem:identityJ}), and it holds at every base
point and for all $u,y_1,y_2,y_3$. By Theorem~\ref{thm:Kseven}, $\varphi_f=0$, so $f=0$. Only (S1) is used.
(b) By Corollary~\ref{cor:firstlayer}(b), every conjugation type $\kappa$ of $K_{B(7,2)}$ has exactly three columns. So $\kappa'_3\le1$ means
$\kappa'=(45-\sigma,\sigma,1)$ with $1\le\sigma\le22$, that is, $\tau=\kappa'+(1,1,1)=(47-a,a,2)$ with $a=\sigma+1$ and $2\le a\le23$. By
Lemma~\ref{lem:rectangle}(iii) the multiplicity of $\kappa$ is $\dim\mathrm{K}_7(7)_\tau$. It is $1$ at $a=2$ (Theorem~\ref{thm:pencil22}, as
$s=7\ge4$; this type is $(3,1^{43})$), and $0$ for $3\le a\le23$, by (a).
\end{proof}

\begin{remark}\label{rem:Kseven}
(1) (The computation.) The number $h$ is computed exactly from characters, with no monomials and no primes: it is the dimension of the
$\mathrm{GL}_7$-invariants in $S_{(a,2)}(\mathfrak{sl}_7)$, by the Cauchy formula and the Murnaghan--Nakayama rule. By
Lemma~\ref{lem:rectangle}(i), (ii) it is also the Kronecker coefficient $g\bigl((r^7),(r^7),(7r-a-2,a,2)\bigr)$ for every $r\ge a+2$, and two
further independent programs (Kronecker coefficients by Young's rule and the Pieri rule; the Jacobi--Trudi identity and the Pieri rule) give the
same $h$ at every $a=2,\dots,23$. For $a=3,\dots,23$ the values are $h=2$, $6$, $8$, $16$, $21$, $35$, $46$, $69$, $89$, $125$, $158$, $212$, $263$,
$341$, $417$, $526$, $634$, $783$, $932$, $1131$, $1332$; the program stops unless (M2) reaches $h$ vectors. In (M3), $A_2$ has trace $0$, $A_3$ is
arbitrary and $u$ is the same for $B_1,B_2,B_3$; there are $3h+20$ base points, and $r_p=h$ at every $a=3,\dots,23$. Using only part of the
conditions can only make a kernel larger, never smaller. Two versions of the program (the second faster, with the same arithmetic and the same
random choices) give the same results at $a=11,\dots,18$, and a run with other random choices confirms $a=3,\dots,8$
and $a=11,\dots,15$.

(2) (Controls.) At $a=2$ the same program finds the line of Theorem~\ref{thm:pencil22} (kernel $1$, $r_p=1$ of $h=2$); this does not test the part
of the rows that depends on $s$, as at $a=2$ the kernel is a line at every $\kappa$. The same rows at other $s$ find kernels where they must: by Corollary~\ref{cor:LW1} and Theorem~\ref{thm:thetaall}, $s=(a+3)/7$ and $s=a/7$ are eigenvalues for $a=3,4,5$
($n\ge a+2$); the kernels found at $s=a/7$ and $s=(a+3)/7$ are $1,1$ at $a=3$, $2,1$ at $a=4$ and $2,1$ at $a=5$, and $0$ at $s=7$; at $a=7$
they are $4$ at $s=1$, $1$ at $s=10/7$, and $0$ at $s=7$. An independent program with the chart form of the test
(Lemma~\ref{lem:chartformula}) and another prime gives kernel $0$ at $s=7$ for $a=3,\dots,10$ and kernel $1$ at $a=2$. Supporting, and not used:
for $a=7,\dots,10$ another method (greatest common divisors of the determinants of random square sub-pencils) puts $\kappa=7$ outside the
spectrum; and for odd $a=7,\dots,23$, step~(2) of the proof of Theorem~\ref{thm:Pone} holds at $n=7$ by another computation, so
Corollary~\ref{cor:Lfive} gives Theorem~\ref{thm:Kseven} again at these $a$.

(3) (Scope.) New here: the consequence of Conjecture~\ref{conj:L2} at $n=7$ without the conjecture, that is, every type of $K_{B(7,2)}$ with
$\kappa'_3\le1$; beyond Theorem~\ref{thm:Bdepth} and Corollary~\ref{cor:Pone} at $n=7$, the even $a=8,\dots,22$ and the odd $a=13,\dots,23$; and
the pencil form at $n=7$ for $4\le a\le23$ except at odd $a=7,9,11$. Known before: $\mathrm{K}_7(7)_\tau=0$ for $a=3,\dots,6$ is
Theorem~\ref{thm:Bdepth}, as the depth of the type is $a$; the pencil form at $a=3$ is Theorem~\ref{thm:secondlayer} (every $n\ge4$), and at odd
$a=7,9,11$ it is Theorem~\ref{thm:Pone}; Remark~\ref{rem:pencilcomp}(d) computed $n=7$ only at $4$ bidegrees with $d\le8$, not as a proof. Not
claimed: any $n\ne7$; the
types with $\kappa'_3\ge2$ ($\tau_3\ge3$) at $n=7$; Conjecture~\ref{conj:L2} at $n=7$, of which only the value $\kappa=7$ is tested; any bound on
$d(7)$.
\end{remark}

\subsection{Step~(2) at every $n$}\label{subsec:steptwo}
In this subsection $F=\mathbb{C}$, $b=2$ and $n\ge4$, and we keep the notation of Subsection~\ref{subsec:Pone}. We count the solutions of
\eqref{eq:starn} by hand, at every $n$: at $\kappa=n$ and in degree $m\le n^2/2-3$, the shift invariant solutions form a line for even $m$
and are $0$ for odd $m$ (Theorem~\ref{thm:steptwo}). So step~(2) of the proof of Theorem~\ref{thm:Pone} holds at every $n$ for every odd dominant $a$, and,
with Corollary~\ref{cor:Lfive}, $\kappa=n$ is not an eigenvalue of the pencil for every $n\ge4$ and every odd $a$ with $n\le a\le(n^2-2)/2$
(Corollary~\ref{cor:steptwo}). The route: \eqref{eq:starn} forces the solution to be quadratic in each of $x_4,\dots,x_n$
(Lemmas~\ref{lem:steptwoAC} and~\ref{lem:steptwoB}) and is then equivalent to a derivative condition; after a product kernel is absorbed,
everything is decided by a short chain of equations on symmetric polynomials (Proposition~\ref{prop:steptwochain}); Dunkl operators solve the
chain (Lemmas~\ref{lem:steptwoDunkl} and~\ref{lem:steptwoV}); and an $\mathfrak{sl}_2$ argument turns the dimension count into the count of
shift invariant solutions (Lemma~\ref{lem:steptwosl}).

\emph{Notation.} Put $\bar n:=n-3$, and let $\mathbb{C}[x]^{S_3\times S_{\bar n}}$ be the polynomials in $x=(x_1,\dots,x_n)$ that are symmetric
in $x_1,x_2,x_3$ and in $x_4,\dots,x_n$ (the \emph{rest} variables). For $\vartheta$ in it write $\vartheta_{123}:=\vartheta$ and $\vartheta_{124}$
for $\vartheta$ with $x_3$ and $x_4$ exchanged, so that \eqref{eq:starn} is a linear condition on $\vartheta$; let $\mathbb{A}(\vartheta)$ be its
left side. For $\kappa\ne0$ put $\beta:=\kappa/2$, $\mathfrak{k}:=1-\beta$ and $m_{\max}:=n\kappa/2-3$, and let $\mathcal{X}_m$ be the space of
solutions $\vartheta\in\mathbb{C}[x]^{S_3\times S_{\bar n}}$ of \eqref{eq:starn}, homogeneous of degree $m$. Let $\mathbb{C}[x]^{S_n}_d$ be the
symmetric polynomials of degree $d$, $x_{kl}:=x_k-x_l$, $p_1:=\sum_lx_l$, $\partial_{\mathbf{1}}:=\sum_l\partial_l$ (so $\vartheta$ is shift
invariant if and only if $\partial_{\mathbf{1}}\vartheta=0$), $\mathbb{E}:=\sum_lx_l\partial_l$ and $\mathbb{K}:=\sum_lx_l^2\partial_l$.

\begin{lemma}[an $\mathfrak{sl}_2$ action]\label{lem:steptwosl}
Let $\kappa\ne0$ and $\mathbb{K}'':=\mathbb{K}-\kappa p_1+2(x_1+x_2+x_3)$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every $\vartheta\in\mathbb{C}[x]^{S_3\times S_{\bar n}}$, $\mathbb{A}(\mathbb{K}''\vartheta)=\bigl(\mathbb{K}-\kappa p_1+2(x_1+x_2+x_3+x_4)\bigr)
\mathbb{A}(\vartheta)$. So $\mathbb{K}''$ maps $\mathcal{X}_m$ into $\mathcal{X}_{m+1}$; and $\partial_{\mathbf{1}}$ maps $\mathcal{X}_m$ into
$\mathcal{X}_{m-1}$, as \eqref{eq:starn} is translation invariant.
\item $[\partial_{\mathbf{1}},\mathbb{K}'']=2\mathbb{E}-n\kappa+6$. So $\mathbb{H}:=2\mathbb{E}+6-n\kappa$ satisfies $[\mathbb{K}'',-\partial_{\mathbf{1}}]=\mathbb{H}$,
$[\mathbb{H},\mathbb{K}'']=2\mathbb{K}''$ and $[\mathbb{H},-\partial_{\mathbf{1}}]=2\partial_{\mathbf{1}}$, and $\mathbb{H}=2(m-m_{\max})$ on $\mathcal{X}_m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Put $N(\vartheta):=\partial_3\vartheta_{124}-\partial_4\vartheta_{123}$. As $\mathbb{K}$ commutes with every permutation of the coordinates,
$\mathbb{K}(1/x_{34})=-(x_3+x_4)/x_{34}$ and $[\partial_l,\mathbb{K}]=2x_l\partial_l$, we get
$\mathbb{A}(\mathbb{K}\vartheta)=\mathbb{K}\mathbb{A}(\vartheta)+(x_3+x_4)\mathbb{A}(\vartheta)+x_{34}N(\vartheta)$. Directly,
$\mathbb{A}(p_1\vartheta)=p_1\mathbb{A}(\vartheta)+\vartheta_{123}+\vartheta_{124}$, and, as $((x_1+x_2+x_3)\vartheta)_{124}=(x_1+x_2+x_4)\vartheta_{124}$,
\[
\mathbb{A}\bigl((x_1+x_2+x_3)\vartheta\bigr)=\Bigl(x_1+x_2+\frac{x_3+x_4}2\Bigr)\mathbb{A}(\vartheta)+\frac\kappa2(\vartheta_{123}+\vartheta_{124})
-\frac{x_{34}}2N(\vartheta).
\]
The first identity, minus $\kappa$ times the second, plus twice the third: the terms in $N(\vartheta)$ and in $\vartheta_{123}+\vartheta_{124}$ cancel,
and (i) follows. (ii) $[\partial_{\mathbf{1}},\mathbb{K}]=2\mathbb{E}$, $[\partial_{\mathbf{1}},p_1]=n$ and $[\partial_{\mathbf{1}},x_1+x_2+x_3]=3$; and $\mathbb{E}=m$
on $\mathcal{X}_m$, while $\mathbb{K}''$ raises and $\partial_{\mathbf{1}}$ lowers the degree by $1$.
\end{proof}

\begin{lemma}[four points]\label{lem:steptwoAC}
Let $\kappa\ne0$ and $\vartheta\in\mathbb{C}[x]^{S_3\times S_{\bar n}}$. For a set $\mathfrak{Q}$ of four indices and $c\in\mathfrak{Q}$ let $g_c$ be
$\vartheta$ with the variables $x_e$, $e\in\mathfrak{Q}\setminus\{c\}$, in the places $1,2,3$ and with $x_c$ and the $x_l$, $l\notin\mathfrak{Q}$,
in the rest places, and let
\[
g[\mathfrak{Q}]:=\sum_{c\in\mathfrak{Q}}\frac{g_c}{\prod_{e\in\mathfrak{Q}\setminus\{c\}}x_{ce}}
\]
be the third divided difference of $c\mapsto g_c$ at the nodes $x_c$. Then $\vartheta$ solves \eqref{eq:starn} if and only if, for every
$\mathfrak{Q}$,
\[
g[\mathfrak{Q}]=0\tag{AC}
\]
and, with $P_{\mathfrak{Q}}$ the polynomial in one variable of degree at most $2$ with $P_{\mathfrak{Q}}(x_c)=g_c$ for $c\in\mathfrak{Q}$ (it
exists by \textup{(AC)}),
\[
\partial_cg_c=\frac\kappa2\,P_{\mathfrak{Q}}'(x_c)\qquad(c\in\mathfrak{Q}).\tag{DE}
\]
By permuting the coordinates, it suffices to take $\mathfrak{Q}=\{1,2,3,4\}$, and $c=4$ in \textup{(DE)}.
\end{lemma}

\begin{proof}
Fix $\mathfrak{Q}$ and $c\ne e$ in $\mathfrak{Q}$. A permutation $\sigma$ of the indices with $\sigma(3)=c$, $\sigma(4)=e$ and
$\sigma(\{1,2\})=\mathfrak{Q}\setminus\{c,e\}$ turns \eqref{eq:starn} into $\partial_cg_c+\partial_eg_e=\kappa q_{ce}$, $q_{ce}:=(g_c-g_e)/x_{ce}$; and these
six equations, for all $\mathfrak{Q}$, are \eqref{eq:starn} at all points. If \textup{(AC)} holds, then $P_{\mathfrak{Q}}(t)=r_0+r_1t+r_2t^2$ and
$q_{ce}=r_1+r_2(x_c+x_e)=l_c+l_e$ with $l_c:=P_{\mathfrak{Q}}'(x_c)/2$; so, with $\omega_c:=\partial_cg_c-\kappa l_c$, the six equations say
$\omega_c+\omega_e=0$ for all $c\ne e$ in $\mathfrak{Q}$, that is, $\omega=0$, which is \textup{(DE)}; conversely \textup{(AC)} and
\textup{(DE)} give $\partial_cg_c+\partial_eg_e=\kappa(l_c+l_e)=\kappa q_{ce}$. If the six equations hold, then for $\mathfrak{Q}=\{c,e,c',e'\}$ the
sums of two of them give $\kappa(q_{ce}+q_{c'e'})=\kappa(q_{cc'}+q_{ee'})$, and $q_{ce}+q_{c'e'}-q_{cc'}-q_{ee'}=g[\mathfrak{Q}]\,x_{ce'}x_{ec'}$ (the part of
degree at most $2$ of the interpolant cancels); as $\kappa\ne0$, \textup{(AC)} holds.
\end{proof}

\begin{lemma}[the global form of \textup{(AC)}]\label{lem:steptwoB}
An element $\vartheta\in\mathbb{C}[x]^{S_3\times S_{\bar n}}$ satisfies \textup{(AC)} for every $\mathfrak{Q}$ if and only if
\[
\vartheta=\sum_{i+j\le\bar n}c_{ij}G_{ij},\qquad G_{ij}:=m_{(2^j1^i)}(x_4,\dots,x_n),\quad c_{ij}\in\mathbb{C}[x]^{S_n},
\]
with $m_\mu$ the monomial symmetric polynomial; the $c_{ij}$ are then unique.
\end{lemma}

\begin{proof}
The ring $\mathbb{C}[x]^{S_3\times S_{\bar n}}$ is free over $\mathbb{C}[x]^{S_n}$ with basis the $m_\mu(x_4,\dots,x_n)$, $\mu\subseteq(3^{\bar n})$ (the
cohomology of the Grassmannian of $3$-planes in $\mathbb{C}^n$; the $m_\mu$ are unitriangular to the Schur basis \cite{Ma95}). Write
$\vartheta=\sum_\mu c_\mu m_\mu(x_4,\dots,x_n)$, take $\mathfrak{Q}=\{1,2,3,y\}$ with $y\ge4$, and let $Y'$ be the rest variables other than $x_y$.
Then $m_\mu(x_4,\dots,x_n)=\sum_kx_y^k\,m_{\mu\setminus k}(Y')$ ($\mu\setminus k$: $\mu$ with one part $k$ removed, the term being $0$ if $\mu$
has no part $k$; $\mu$ is read with $\bar n$ parts, zeros included). As $\mathbb{C}[x_1,x_2,x_3,x_y]^{S_3}$ is free over $\mathbb{C}[x_1,x_2,x_3,x_y]^{S_4}$ with basis $1,x_y,x_y^2,x_y^3$,
$\vartheta=r_0+r_1x_y+r_2x_y^2+r_3x_y^3$ uniquely with $r_k$ symmetric in $x_1,x_2,x_3,x_y$ and in $Y'$, and
$r_3=\sum_{\mu\ni3}c_\mu m_{\mu\setminus3}(Y')$. Here $g_c=r_0+r_1x_c+r_2x_c^2+r_3x_c^3$ for $c\in\mathfrak{Q}$, so $g[\mathfrak{Q}]=r_3$. The
$m_\nu(Y')$, $\nu\subseteq(3^{\bar n-1})$, are part of the basis of $\mathbb{C}[x]^{S_4\times S_{\bar n-1}}$ over $\mathbb{C}[x]^{S_n}$, and
$\mu\mapsto\mu\setminus3$ is injective on the $\mu$ with a part $3$; so $r_3=0$ if and only if $c_\mu=0$ whenever $\mu_1=3$. By permuting the
coordinates, this is \textup{(AC)} for every $\mathfrak{Q}$.
\end{proof}

\emph{The kernel.} Let $u,v$ be formal variables, $\mathrm{q}(t):=1+ut+vt^2$,
\[
\mathbf{G}:=\prod_{l\ge4}\mathrm{q}(x_l)=\sum_{i,j}u^iv^jG_{ij},\qquad\mathbf{K}:=\prod_{l=1}^n\mathrm{q}(x_l)^{\beta-1},
\]
a power series in $u,v$ with coefficients $\mathbf{K}_{pq}\in\mathbb{C}[x]^{S_n}$ and $\mathbf{K}_{00}=1$. For $\vartheta=\sum c_{ij}G_{ij}$ as in
Lemma~\ref{lem:steptwoB}, the unitriangular system $c_{ij}=\sum_{a'\ge i,\,b'\ge j,\,a'+b'\le\bar n}d_{a'b'}\mathbf{K}_{a'-i,b'-j}$ defines
$d_{a'b'}\in\mathbb{C}[x]^{S_n}$ ($a'+b'\le\bar n$), and then $\vartheta=\sum_{a'+b'\le\bar n}d_{a'b'}\,[u^{a'}v^{b'}](\mathbf{K}\mathbf{G})$. The
\emph{top layer} is $s_j:=d_{\bar n-j,j}=c_{\bar n-j,j}$ ($0\le j\le\bar n$). For an index $y$ put $\rho_y:=\mathrm{q}'(x_y)/\mathrm{q}(x_y)$,
$S_y:=\sum_{j=0}^{\bar n}(\partial_ys_j)\,u^{-(\bar n-j)}v^{-j}$ and $F_y:=(\mathbf{K}\,\mathrm{q}(x_y))^{-1}$.

\begin{proposition}[the chain]\label{prop:steptwochain}
Let $\kappa\ne0$ and $\vartheta=\sum c_{ij}G_{ij}$ be homogeneous of degree $m$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\vartheta$ solves \eqref{eq:starn} if and only if, for every index $y$ and every $a'+b'<\bar n$,
\[
\partial_yd_{a'b'}=[u^{-a'}v^{-b'}](S_yF_y).\tag{DE$'$}
\]
\item Given the top layer, a family $(d_{a'b'})_{a'+b'<\bar n}$ of symmetric polynomials with \textup{(DE$'$)} exists if and only if, for
one (equivalently, every) pair $k\ne l$,
\[
\mathbb{D}_k\mathbb{D}_ls_j+\mathbb{B}_{kl}s_{j+1}=0\qquad(0\le j\le\bar n-1),\tag{TL}
\]
where, for symmetric $s$, $\mathbb{D}_k\mathbb{D}_ls:=\partial_k\partial_ls+\mathfrak{k}(\partial_ls-\partial_ks)/x_{kl}$ and
$\mathbb{B}_{kl}s:=(x_k+x_l)\partial_k\partial_ls+2\mathfrak{k}(x_k\partial_ls-x_l\partial_ks)/x_{kl}$; and then each $d_{a'b'}$ is unique up to an
additive constant, which is allowed only when $a'+2b'=m$.
\item Hence
\[
\dim\mathcal{X}_m=\dim\{(s_0,\dots,s_{\bar n}):s_j\in\mathbb{C}[x]^{S_n}_{m-\bar n-j},\ \textup{(TL)}\}+\#\{(a',b'):a'+b'<\bar n,\ a'+2b'=m\}.\tag{DIM}\label{eq:steptwodim}
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Lemmas~\ref{lem:steptwoAC} and~\ref{lem:steptwoB}, $\vartheta$ solves \eqref{eq:starn} if and only if \textup{(DE)} holds at
$\mathfrak{Q}=\{1,2,3,y\}$, $c=y$, for one rest index $y$. There $g_y=\vartheta$, and in the proof of Lemma~\ref{lem:steptwoB}
$P_{\mathfrak{Q}}'(x_y)=r_1+2r_2x_y=\sum c_{ij}\partial_yG_{ij}$ (the $c_{ij}$ are symmetric); so \textup{(DE)} reads
$\sum(\partial_yc_{ij})G_{ij}=(\beta-1)\sum c_{ij}\partial_yG_{ij}$. As $\partial_y\mathbf{K}=(\beta-1)\rho_y\mathbf{K}$ and $\partial_y\mathbf{G}=\rho_y\mathbf{G}$, this
is $\sum_{a',b'}(\partial_yd_{a'b'})\,[u^{a'}v^{b'}](\mathbf{K}\mathbf{G})=0$. Write $\mathbf{K}\mathbf{G}=\mathbf{K}\,\mathrm{q}(x_y)\prod_{l\ge4,l\ne y}\mathrm{q}(x_l)$; the
$m_\nu(Y')$, $\nu\subseteq(3^{\bar n-1})$, are linearly independent over the polynomials symmetric in the variables other than $x_y$ (the
Grassmannian basis with $n-1$ variables), and $\partial_yd_{a'b'}$, $\mathbf{K}_{pq}$ and $\mathrm{q}(x_y)$ are such polynomials. So the condition
is $\pi_-(\Delta\,\mathbf{K}\,\mathrm{q}(x_y))=S_y$, where $\Delta:=\sum_{a'+b'\le\bar n}(\partial_yd_{a'b'})u^{-a'}v^{-b'}$ and $\pi_-$ keeps the
monomials $u^{-i}v^{-j}$ with $i,j\ge0$ (the coefficients with $i+j<\bar n$ vanish, and those with $i+j=\bar n$ are $S_y$, as
$\mathbf{K}\,\mathrm{q}(x_y)$ has constant term $1$). As $\pi_-(\pi_-(X)P)=\pi_-(XP)$ for every power series $P$ in $u,v$, this is equivalent to
$\Delta=\pi_-(S_yF_y)$, that is, \textup{(DE$'$)} at $y$. For symmetric $d_{a'b'}$, \textup{(DE$'$)} at one index gives it at every index, by
permuting the coordinates.

(b) A symmetric $d_{a'b'}$ with \textup{(DE$'$)}, homogeneous of degree $m-a'-2b'$, exists if and only if the mixed partials of the right
sides agree; it is unique up to a constant, of degree $0$, so allowed only when $a'+2b'=m$. Every potential $f$ is symmetric (the right sides
are $S_n$-equivariant, so $\sigma f-f$ is a constant, of positive degree if $\deg f>0$, hence $0$) and may be taken homogeneous (Euler:
$f=(\deg f)^{-1}\sum_lx_l\partial_lf$). For $y\ne y'$, $\partial_{y'}F_y=-(\beta-1)\rho_{y'}F_y$, so
$\partial_{y'}[u^{-a'}v^{-b'}](S_yF_y)=[u^{-a'}v^{-b'}](M_{yy'}X_{yy'})$ with $M_{yy'}:=(\mathbf{K}\,\mathrm{q}(x_y)\mathrm{q}(x_{y'}))^{-1}$ (symmetric
in $y,y'$, nonnegative powers, constant term $1$) and $X_{yy'}:=\mathrm{q}(x_{y'})H_{yy'}+\mathfrak{k}(u+2vx_{y'})S_y$, $H_{yy'}:=\partial_{y'}S_y$. So
all lower layers exist if and only if $[u^{-a'}v^{-b'}](M_{yy'}Z_{yy'})=0$ for all $a',b'\ge0$ with $a'+b'\le\bar n-1$, where
$Z_{yy'}:=X_{yy'}-X_{y'y}$. The part of $Z_{yy'}$ of total exponent $-\bar n$ is $H_{yy'}-H_{y'y}=0$ (the mixed partials of the top layer), so
$Z_{yy'}=\sum z_{a'b'}u^{-a'}v^{-b'}$ over $a'+b'=\bar n-1$, $a',b'\ge-1$. As $M_{yy'}$ has nonnegative powers and constant term $1$, the
coefficient at $a'+b'=\bar n-1$, $a',b'\ge0$, is $z_{a'b'}$, and the deeper ones are combinations of these (the terms with $a'=-1$ or
$b'=-1$ do not contribute). So the condition is $z_{\bar n-1-j,j}=0$ for $0\le j\le\bar n-1$, and with $k:=y$, $l:=y'$,
\[
z_{\bar n-1-j,j}=x_{lk}\,\partial_k\partial_ls_j+(x_l^2-x_k^2)\,\partial_k\partial_ls_{j+1}+\mathfrak{k}(\partial_k-\partial_l)s_j+2\mathfrak{k}(x_l\partial_k-x_k\partial_l)s_{j+1};
\]
dividing by $x_{lk}$ gives \textup{(TL)}. As the $s_j$ are symmetric, \textup{(TL)} for one pair gives it for every pair.

(c) Every solution satisfies \textup{(AC)} (Lemma~\ref{lem:steptwoAC}), so it has the form of Lemma~\ref{lem:steptwoB}, and $\vartheta\mapsto(c_{ij})\mapsto(d_{a'b'})$ is bijective (the $c_{ij}$ are unique and the system is unitriangular), $s_j$ has degree
$m-\bar n-j$, and by (a), (b) the solutions are a top layer with \textup{(TL)} together with one free constant for each $(a',b')$ with
$a'+b'<\bar n$ and $a'+2b'=m$.
\end{proof}

\emph{Dunkl operators.} For $1\le i\le n$ let $\mathbb{D}_i:=\partial_i+\mathfrak{k}\sum_{l\ne i}(1-\sigma_{il})/x_{il}$, with $\sigma_{il}$ the
transposition acting on polynomials (the Dunkl operators of $S_n$). They commute (see \cite{DJO94}), and
$[\mathbb{D}_i,x_l]=-\mathfrak{k}\sigma_{il}$ for $i\ne l$. On symmetric $s$, $\mathbb{D}_k\mathbb{D}_ls$ is the expression in
Proposition~\ref{prop:steptwochain}(b), and $\mathbb{B}_{kl}s=(x_k+x_l)\mathbb{D}_k\mathbb{D}_ls+\mathfrak{k}(\partial_k+\partial_l)s$. A \emph{singular}
polynomial is a $q\ne0$ with $\mathbb{D}_iq=0$ for all $i$; let $d_{\mathrm{sing}}$ be the least degree $\ge1$ of a singular polynomial
($d_{\mathrm{sing}}=\infty$ if there is none).

\begin{lemma}[the intertwiner]\label{lem:steptwoV}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item There is a linear map $\mathbb{V}$ on the polynomials of degree less than $d_{\mathrm{sing}}$, bijective in each degree, with
$\mathbb{V}1=1$, $\sigma\mathbb{V}=\mathbb{V}\sigma$ for $\sigma\in S_n$, and $\mathbb{D}_i\mathbb{V}q=\mathbb{V}\partial_iq$ for every $q$ of degree less than
$d_{\mathrm{sing}}$.
\item A singular polynomial of degree $d$ in the isotypic component of $\eta\vdash n$ has $d+\mathfrak{k}N_\eta=0$, where
$N_\eta:=\binom n2-\operatorname{ct}(\eta)$ and $\operatorname{ct}(\eta)$ is the sum of the contents of $\eta$. Here $N_{(n)}=0$, $N_{(n-1,1)}=n$, and
$N_\eta\ge2(n-1)$ for every other $\eta$.
\item At $\kappa=n$, $\mathfrak{k}=-(n-2)/2$, and $d_{\mathrm{sing}}\ge(n-2)(n-1)$ if $n$ is odd, $d_{\mathrm{sing}}\ge n(n-2)/2$ if $n$ is even.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For polynomials $p,q$ put $[p,q]_{\mathfrak{k}}:=(p(\mathbb{D})q)(0)$, where $p(\mathbb{D})$ is $p$ with $x_i\mapsto\mathbb{D}_i$; it is $0$
between different degrees, $[x_ip,q]_{\mathfrak{k}}=[p,\mathbb{D}_iq]_{\mathfrak{k}}$, and $[\cdot,\cdot]_0$ is $(p(\partial)q)(0)$, which is
nondegenerate. For $d<d_{\mathrm{sing}}$ the right radical of $[\cdot,\cdot]_{\mathfrak{k}}$ on the polynomials of degree $d$ is $0$: otherwise
take the least such $d$ and $q\ne0$ in it; then $[p,\mathbb{D}_iq]_{\mathfrak{k}}=[x_ip,q]_{\mathfrak{k}}=0$ for all $p$ of degree $d-1$, so
$\mathbb{D}_iq$ lies in the radical in degree $d-1$, which is $0$ (in degree $0$ because $[1,1]_{\mathfrak{k}}=1$), and $q$ is singular of degree
$d<d_{\mathrm{sing}}$. So for $d<d_{\mathrm{sing}}$ we may define $\mathbb{V}q$, for $q$ of degree $d$, by $[p,\mathbb{V}q]_{\mathfrak{k}}=[p,q]_0$
for all $p$ of degree $d$. Then $[p,\mathbb{D}_i\mathbb{V}q]_{\mathfrak{k}}=[x_ip,\mathbb{V}q]_{\mathfrak{k}}=[x_ip,q]_0=[p,\partial_iq]_0
=[p,\mathbb{V}\partial_iq]_{\mathfrak{k}}$, so $\mathbb{D}_i\mathbb{V}=\mathbb{V}\partial_i$; $\mathbb{V}1=1$, and $\mathbb{V}$ is injective, so bijective. As
$\sigma\mathbb{D}_i\sigma^{-1}=\mathbb{D}_{\sigma(i)}$, $(\sigma p)(\mathbb{D})=\sigma\,p(\mathbb{D})\,\sigma^{-1}$, and evaluation at $0$ is invariant, so
$[\sigma p,\sigma q]_{\mathfrak{k}}=[p,q]_{\mathfrak{k}}$; hence $\sigma\mathbb{V}\sigma^{-1}=\mathbb{V}$, by uniqueness.
(b) $\sum_ix_i\mathbb{D}_i=\mathbb{E}+\mathfrak{k}\sum_{i<l}(1-\sigma_{il})$, and the sum of all transpositions acts on the isotypic component of
$\eta$ by $\operatorname{ct}(\eta)$; so a singular $q$ of degree $d$ there has $0=(d+\mathfrak{k}N_\eta)q$. For $\eta=(n-w,\mu)$ with $\mu\vdash w$,
\[
N_\eta=\frac{w(2n-w+1)}2+\sum_i(i-1)\mu_i-\sum_i(i-1)\mu'_i\ge w(n-w+1)\ge2(n-1)\qquad(2\le w\le n-1),
\]
as the last two terms add up to at least $-w(w-1)/2$ (at $\mu=(w)$), and $w(n-w+1)$ is concave in $w$ with the value $2(n-1)$ at both ends;
$w=0,1$ give $N_{(n)}=0$ and $N_{(n-1,1)}=n$.
(c) By (b), a singular polynomial has degree $d=(n-2)N_\eta/2$ with $N_\eta\ne0$. For odd $n$, $d$ is an integer only when $N_\eta$ is even,
which excludes $N_{(n-1,1)}=n$; so $d\ge(n-2)(n-1)$. For even $n$, $N_\eta\ge n$ gives $d\ge n(n-2)/2$.
\end{proof}

\begin{lemma}[solving the chain]\label{lem:steptwoDunkl}
Let $\kappa\ne0$, $s,s'$ be symmetric, and $k,l,i$ be distinct indices.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\mathbb{D}_i\mathbb{B}_{kl}s=(x_k+x_l)\,\mathbb{D}_i\mathbb{D}_k\mathbb{D}_ls$.
\item If $\mathbb{D}_k\mathbb{D}_ls'=-\mathbb{B}_{kl}s$ for all $k\ne l$, then $\mathbb{D}_k\mathbb{D}_l\mathbb{D}_is=0$ and
$\mathbb{D}_k\mathbb{D}_l\mathbb{D}_is'=0$ for all distinct $k,l,i$.
\item If $\mathbb{D}_k\mathbb{D}_l\mathbb{D}_is=0$ for all distinct $k,l,i$, and $\deg s+1<d_{\mathrm{sing}}$, then there is a symmetric $s'$ with
$\mathbb{D}_k\mathbb{D}_ls'=-\mathbb{B}_{kl}s$ for all $k\ne l$.
\item Let $d<d_{\mathrm{sing}}$. The symmetric $s$ of degree $d$ with $\mathbb{D}_k\mathbb{D}_ls=0$ for all $k\ne l$ form the line
$\mathbb{C}\,\mathbb{V}p_d$ ($p_0:=1$); those with $\mathbb{D}_k\mathbb{D}_l\mathbb{D}_is=0$ for all distinct $k,l,i$ form
$\mathbb{V}\operatorname{span}\{m_{(d)},m_{(d-t,t)}:1\le t\le d/2\}$, of dimension $\lfloor d/2\rfloor+1$.
\item If $m-\bar n<d_{\mathrm{sing}}$, then $\dim\mathcal{X}_m=\lfloor m/2\rfloor+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\Gamma:=\mathbb{D}_k\mathbb{D}_ls$. Then $\mathbb{D}_i(x_k\Gamma)=x_k\mathbb{D}_i\Gamma-\mathfrak{k}\sigma_{ik}\Gamma$, and, $s$ being symmetric,
$\sigma_{ik}\Gamma=\mathbb{D}_i\mathbb{D}_ls$ and $\sigma_{il}\Gamma=\mathbb{D}_k\mathbb{D}_is$. So
$\mathbb{D}_i\mathbb{B}_{kl}s=(x_k+x_l)\mathbb{D}_i\Gamma-\mathfrak{k}(\mathbb{D}_i\mathbb{D}_ls+\mathbb{D}_k\mathbb{D}_is)+\mathfrak{k}\mathbb{D}_i(\mathbb{D}_k+\mathbb{D}_l)s$, as
$(\partial_k+\partial_l)s=(\mathbb{D}_k+\mathbb{D}_l)s$; the last two terms cancel.
(ii) $\mathbb{D}_i\mathbb{D}_k\mathbb{D}_ls'=-(x_k+x_l)\mathbb{D}_i\mathbb{D}_k\mathbb{D}_ls$ by (i), and the left side is symmetric in $k,l,i$; exchanging $k$
and $i$ gives $x_{ki}\,\mathbb{D}_k\mathbb{D}_l\mathbb{D}_is=0$. Then (i) gives $\mathbb{D}_k\mathbb{D}_l\mathbb{D}_is'=0$.
(iii) Put $\mathsf{y}_{kl}:=-\mathbb{B}_{kl}s$, of degree $e:=\deg s-1$. By (i), $\mathbb{D}_i\mathsf{y}_{kl}=0$ for $i\notin\{k,l\}$; so
$H_{kl}:=\mathbb{V}^{-1}\mathsf{y}_{kl}$ has $\partial_iH_{kl}=0$, that is, $H_{kl}=\phi_{kl}(x_k,x_l)$, and by the equivariance of $\mathbb{V}$ and
$\mathsf{y}_{kl}=\mathsf{y}_{lk}$ there is one symmetric $\phi$ with $\phi_{kl}=\phi$ for all $k\ne l$. Put $\Phi(t_1,t_2):=\int_0^{t_1}\int_0^{t_2}\phi$,
$S':=\sum_{k<l}\Phi(x_k,x_l)$, of degree $e+2=\deg s+1$, and $s':=\mathbb{V}S'$; then $s'$ is symmetric and
$\mathbb{D}_k\mathbb{D}_ls'=\mathbb{V}\partial_k\partial_lS'=\mathbb{V}H_{kl}=\mathsf{y}_{kl}$.
(iv) With $s=\mathbb{V}S$, $\mathbb{D}_k\mathbb{D}_ls=\mathbb{V}\partial_k\partial_lS$, and $\mathbb{V}$ preserves symmetry. A symmetric $S$ with
$\partial_k\partial_lS=0$ for all $k\ne l$ is $\sum_lf(x_l)$, so $S\in\mathbb{C}p_d$; one with $\partial_k\partial_l\partial_iS=0$ for distinct
$k,l,i$ has every monomial in at most two variables.
(v) By Proposition~\ref{prop:steptwochain}(c) we count the top layers with \textup{(TL)}. By (ii) every $s_j$ has
$\mathbb{D}_k\mathbb{D}_l\mathbb{D}_is_j=0$. Choose $s_{\bar n}$ in the kernel of the triple products in degree $m-2\bar n$ (by (iv)), and then, for
$j=\bar n-1,\dots,0$, a solution $s_j$ of $\mathbb{D}_k\mathbb{D}_ls_j=-\mathbb{B}_{kl}s_{j+1}$ (by (iii)), unique up to the line of (iv) in degree
$m-\bar n-j$ (and $0$ when this degree is negative). So the top layers form a space of dimension
$[m\ge2\bar n](\lfloor(m-2\bar n)/2\rfloor+1)+\#\{0\le j\le\bar n-1:m-\bar n-j\ge0\}$, and with \eqref{eq:steptwodim} the total is
$\lfloor m/2\rfloor+1$ in each of the ranges $m<\bar n$, $\bar n\le m<2\bar n$ and $m\ge2\bar n$. The intertwiner is used only in degrees at most
$m-\bar n$: in (iii) for $s=s_{j+1}$ of degree $e+1$ it is used in degrees $e$ and $e+2\le m-\bar n$, and $\mathbb{D}_i\mathbb{V}=\mathbb{V}\partial_i$
in degrees $e,e+1,e+2$; in (iv) in degrees $\deg s_j\le m-\bar n$.
\end{proof}

\begin{theorem}\label{thm:steptwoD}
Let $n\ge4$ and $\kappa\ne0$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item If $\mathfrak{k}$ is not of the form $-j/q$ with integers $j\ge1$ and $2\le q\le n$, $q\nmid j$ (for example, if $\mathfrak{k}$ is an integer,
or $\mathfrak{k}\ge0$), then $\dim\mathcal{X}_m=\lfloor m/2\rfloor+1$ for every $m\ge0$.
\item At $\kappa=n$ with $n$ odd, $\dim\mathcal{X}_m=\lfloor m/2\rfloor+1$ for every $m$ with $m-\bar n<(n-2)(n-1)$, in particular for every
$m\le m_{\max}=n^2/2-3$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:steptwoDunkl}(v) it suffices that $m-\bar n<d_{\mathrm{sing}}$. (i) For these $\mathfrak{k}$ there is no singular polynomial
\cite{DJO94}, so $d_{\mathrm{sing}}=\infty$. (ii) $d_{\mathrm{sing}}\ge(n-2)(n-1)$ by Lemma~\ref{lem:steptwoV}(c); and $m\le m_{\max}$ means
$m\le(n^2-7)/2$, so $m-\bar n\le(n^2-2n-1)/2<(n-2)(n-1)$, as $n^2-4n+5>0$.
\end{proof}

\begin{theorem}\label{thm:steptwo}
For every $n\ge4$, $\kappa=n$ and $0\le m\le m_{\max}=n^2/2-3$, the shift invariant elements of $\mathcal{X}_m$ form a space of dimension $1$ if
$m$ is even and $0$ if $m$ is odd.
\end{theorem}

\begin{proof}
First, $\dim\mathcal{X}_m=\lfloor m/2\rfloor+1$ for $0\le m\le m_{\max}$: for odd $n$ by Theorem~\ref{thm:steptwoD}(ii); for even $n$,
$\mathfrak{k}=-(n-2)/2$ is an integer, $d_{\mathrm{sing}}\ge n(n-2)/2$ by Lemma~\ref{lem:steptwoV}(c), and $m-\bar n\le m_{\max}-\bar n=n(n-2)/2$,
with equality only at $m=m_{\max}$ (the degree $a-2$ of Corollary~\ref{cor:steptwo} at $a=(n^2-2)/2$); for that one degree we use from \cite{DJO94} only that an integer $\mathfrak{k}$
admits no singular polynomial, and then Lemma~\ref{lem:steptwoDunkl}(v) applies.
Next, $m_{\max}\ge5$, and on $\mathcal{X}_0=\mathbb{C}$, $-\partial_{\mathbf{1}}\mathbb{K}''(1)=n\kappa-6=2m_{\max}>0$. For $0\le j<m_{\max}$ let $\mathcal{A}_j$ and
$\mathcal{B}_j$ be $-\partial_{\mathbf{1}}\mathbb{K}''$ and $-\mathbb{K}''\partial_{\mathbf{1}}$ on $\mathcal{X}_j$ (Lemma~\ref{lem:steptwosl}(i)). By
Lemma~\ref{lem:steptwosl}(ii), $\mathcal{A}_j=\mathcal{B}_j+2(m_{\max}-j)$. The nonzero eigenvalues of $\mathcal{B}_j$ are those of $\mathcal{A}_{j-1}$ (as $\mathcal{B}_j$ is the composition
$\mathcal{X}_j\to\mathcal{X}_{j-1}\to\mathcal{X}_j$ of $-\partial_{\mathbf{1}}$ and $\mathbb{K}''$, and $\mathcal{A}_{j-1}$ is the composition in the other order;
$\mathcal{B}_0=0$), so, by induction on $j$, all eigenvalues of $\mathcal{A}_j$ are real and at least $2(m_{\max}-j)>0$; so $\mathcal{A}_j$ is invertible and
$\partial_{\mathbf{1}}$ maps $\mathcal{X}_{j+1}$ onto $\mathcal{X}_j$. Hence, for $1\le m\le m_{\max}$, the kernel of $\partial_{\mathbf{1}}$ on
$\mathcal{X}_m$ has dimension $\dim\mathcal{X}_m-\dim\mathcal{X}_{m-1}=(\lfloor m/2\rfloor+1)-(\lfloor(m-1)/2\rfloor+1)$, which is $1$ for even $m$ and
$0$ for odd $m$; and at $m=0$ it is $\mathcal{X}_0=\mathbb{C}$.
\end{proof}

\begin{corollary}\label{cor:steptwo}
For every $n\ge4$ and every odd $a$ with $n\le a\le(n^2-2)/2$, $\kappa=n$ is not an eigenvalue of the pencil $\kappa\mathcal{Z}-\mathcal{J}$ on
$\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$. Hence $\mathrm{K}_n(n)_{(n^2-a-2,a,2)}=0$, and the conjugation type with conjugate
$(n^2-a-3,a-1,1)$ does not occur in $K_{B(n,2)}$.
\end{corollary}

\begin{proof}
Let $\varphi$ be a kernel vector at $\kappa=n$. By Lemma~\ref{lem:starn} and step~(1) of the proof of Theorem~\ref{thm:Pone}, $\vartheta_{123}$ is a
shift invariant element of $\mathcal{X}_{a-2}$. As $a$ is odd, $a-2$ is odd, and $a-2\le(n^2-2)/2-2=m_{\max}$; so $\vartheta_{123}=0$ by
Theorem~\ref{thm:steptwo}, which is the hypothesis of Corollary~\ref{cor:Lfive}, and $\kappa=n$ is not an eigenvalue. By
Corollary~\ref{cor:pencil}(b) and Lemma~\ref{lem:rectangle}(ii), as in the proof of Corollary~\ref{cor:Pone}, $f\mapsto\varphi_f$ is an injection of
$\mathrm{K}_n(n)_\tau$ into the kernel vectors at $\kappa=n$ ($\tau=(n^2-a-2,a,2)$ is a partition, as $a\le(n^2-2)/2$); so
$\mathrm{K}_n(n)_\tau=0$, and the type has multiplicity $\dim\mathrm{K}_n(n)_\tau=0$ by Lemma~\ref{lem:rectangle}(iii).
\end{proof}

\begin{remark}\label{rem:steptwo}
(1) (Scope.) Theorem~\ref{thm:steptwo} is stated only for $m\le m_{\max}$, where $\partial_{\mathbf{1}}$ is shown to be onto, and the limit is
real: at $n=4$ and $\kappa=3$ ($\mathfrak{k}=-1/2$, of the form $-j/q$) a computation finds a shift invariant solution in degree $5>m_{\max}=3$. The
bound in Theorem~\ref{thm:steptwoD}(ii) comes from the proof: at $n=5$ the dimension $\lfloor m/2\rfloor+1$ holds also at $m=14,15$ (a
computation; not used). For even dominant $a$, Theorem~\ref{thm:steptwo} gives a line of shift invariant solutions in degree $a-2$, so step~(2) fails
and Theorem~\ref{thm:steptwo} does not give the hypothesis of Corollary~\ref{cor:Lfive}; even $a$ are treated in Subsections~\ref{subsec:evena} and~\ref{subsec:triangle} (Corollary~\ref{cor:Peven}). No bound on $d(n)$ follows.

(2) (What is new.) The conclusion $\mathrm{K}_n(n)_\tau=0$ of Corollary~\ref{cor:steptwo} was known at $n=4$ (Remark~\ref{rem:Bwindowsmall}),
$n=5$ (Theorem~\ref{thm:Bfive}), $n=6$ (Theorem~\ref{thm:Ksixsix}), $n=7$ (Corollary~\ref{cor:Kseven}) and at $n=8$ for $a\le13$
(Corollary~\ref{cor:Pone}); it is new at $n=8$ for $a\ge15$ and at every $n\ge9$. The pencil statement is new beyond the $18$ pairs of Theorem~\ref{thm:Pone} and $n=7$ (Theorem~\ref{thm:Kseven}).

(3) (Computations, supporting; not used.) The steps were checked by exact computation at small $n$: Lemmas~\ref{lem:steptwoAC}
and~\ref{lem:steptwoB} at $15$ triples $(n,m,\kappa)$; Proposition~\ref{prop:steptwochain}, line by line, at $n=4$ ($m\le8$, $\kappa=4,5/2$), $n=5$
($m\le9$, $\kappa=5$) and $n=6$ ($m\le8$); Lemma~\ref{lem:steptwoDunkl}(i) with $\mathfrak{k}$ a variable at $n=4,5$ in degrees $1,\dots,5$; and
Lemma~\ref{lem:steptwoDunkl}(ii)--(iv) (the necessity of the triple products, the two kernels, and that every $s$ with vanishing triple products has an $s'$) at
$\mathfrak{k}=-1,-3/2,-2,0$ in degrees $d\le6$. Independently, the
number of shift invariant solutions at $\kappa=n$ was computed directly (certified): it is $0$ for odd $a$ at $n=7$, at $n=8$ for
odd $a=9,\dots,29$, at $n=9$ for odd $a=9,\dots,21$, and at $n=10,11,12$ in the computed cases, where it is $1$ for even $a$.

(4) (Context.) The singular polynomials of $S_n$ are described in \cite{Du04} and \cite{Du05}. This is not used: the bounds of
Lemma~\ref{lem:steptwoV}(b), (c) are proved above, and the singular set of \cite{DJO94} is used only in Theorem~\ref{thm:steptwoD}(i) and, at even $n$, for the one degree $m=m_{\max}$ in Theorem~\ref{thm:steptwo}.
\end{remark}

\subsection{Even $a$ at $\kappa=n$: the triangle row}\label{subsec:evena}
In this subsection $F=\mathbb{C}$, $b=2$, $n\ge4$ and $\kappa=n$, and we keep the notation of Subsections~\ref{subsec:oddrows}, \ref{subsec:Pone}
and~\ref{subsec:Lfive}. For even dominant $a$, step~(2) of the proof of Theorem~\ref{thm:Pone} fails: the shift invariant solutions of \eqref{eq:starn}
in degree $a-2$ form a line (Theorem~\ref{thm:steptwo}), which contains the stable vector $\vartheta_\xi$ ($\xi=n^2$) read at this $n$
(Lemma~\ref{lem:evenread}); it is spanned by it, as $\vartheta_\xi|_n\ne0$ (Remark~\ref{rem:evenEV}(1) and Theorem~\ref{thm:triangle}). We show that a kernel vector whose $\vartheta_{123}$ lies on that line has data $c\,v'+(\mathsf{F}^{\mathfrak{c}},0)$, where
$v'$ is the pair of Corollary~\ref{cor:Rline} (it spans the stable line) read at $n$ and $\mathsf{F}^{\mathfrak{c}}\in\mathsf{Z}(n,a)$ (Lemma~\ref{lem:evenA}); that a
\emph{triangle} of three order-one rows (two coincident, one generic) vanishes on every $(\mathsf{F}^{\mathfrak{c}},0)$ (Lemma~\ref{lem:evenB}); and so,
if the triangle is not $0$ on $v'$, that $c=0$, after which Theorem~\ref{thm:Lfive} kills $\mathsf{F}^{\mathfrak{c}}$ (Theorem~\ref{thm:evenEV}).
Subsection~\ref{subsec:triangle} shows by hand that the triangle is not $0$ on $v'$, at every $n$.

\emph{Setting.} Let $a$ be even, $n\le a\le(n-1)^2$, $\mu:=n^2-a$ (so $\mu\ge2n-1>0$), $M:=\mu(a+1)$, $\beta=n/2$, $m:=a-2$ and $\xi:=n^2$. By
Theorem~\ref{thm:Hsol}(iii), $\ker\mathbf{B}(\xi)$ is a line (as $m$ is even); let $c=(c_p)$ span it, and let $\vartheta_\xi=\sum_pc_p\mathbf{R}_p\mathbf{R}_{m-p}$ and
$w_\xi\in\mathrm{Sym}_a^\perp$ be as after Lemma~\ref{lem:Hzero} (so $\vartheta_{w_\xi}=\vartheta_\xi$ by Lemma~\ref{lem:cocycle}(iv)). Put
\[
v':=v'(\mu,w_\xi)=(\mathsf{F}',\mathsf{G}')=\bigl(g[s,t]+Mw_\xi,\,-2nw_\xi\bigr),\qquad g'(s)=2n\langle w_\xi(s,u)\rangle_u-Mw_\xi(s,s),
\]
the pair of Corollary~\ref{cor:Rline}. These are \emph{formal} identities in the slots and $p_1,p_2,\dots$. \emph{No stable range is used.}
Subsection~\ref{subsec:oddrows} assumes $n\ge a+6$, but every result of it cited below is an identity in $\mathbb{C}[\text{slots},p_1,p_2,\dots]$ with $p_0=n$
a parameter: Lemma~\ref{lem:Pproj}; Lemma~\ref{lem:cocycle}(i), (iv); the existence part of Theorem~\ref{thm:Spairs}; the definition of $v'$ in
Corollary~\ref{cor:Rline} (not its conclusion); Lemma~\ref{lem:Hprod}(ii); Theorem~\ref{thm:Hsol}(i)--(iii). The stable range enters there only in (a) the
two-point form and the uniqueness of the data of an actual $\varphi$, (b) the independence statement for $n\ge N+4$ (used in the proof of
Corollary~\ref{cor:star} and in the probe of Theorem~\ref{thm:Lprobe}), (c) the conclusions of Corollary~\ref{cor:Rline} and of
Theorem~\ref{thm:oddrows}(2), and (d) Corollary~\ref{cor:oddrows}; none of them is used here. For kernel vectors we use only results proved at a
fixed $n$: Lemma~\ref{lem:elim}, the first sentence of Corollary~\ref{cor:twopoint}, Lemmas~\ref{lem:starn} and~\ref{lem:tie},
Proposition~\ref{prop:Zspace}, Theorem~\ref{thm:Lfive} and step~(6) of the proof of Theorem~\ref{thm:Pone}.

\emph{Reading at $n$.} For a formal pair $(\mathsf{F},\mathsf{G})$ of symmetric two-point functions let $(\mathsf{F},\mathsf{G})|_n$ be the torus family
$\mathsf{F}_{rt}=\mathsf{F}(x_r,x_t)$ ($r\ne t$), $\mathsf{G}_{rt}=\mathsf{G}(x_r,x_t)+\delta_{rt}\mathsf{F}(x_r,x_r)$, with $p_k:=\sum_{l=1}^nx_l^k$ ($p_0=n$).
Every formal identity specializes.

\begin{lemma}[reading at $n$]\label{lem:evenread}
Write $\mathsf{F}'$, $\mathsf{G}'$, $\mathsf{H}'$ for the torus data of $v'|_n$ and their $\mathsf{H}$. Then:
\begin{enumerate}[label=(f\arabic*),leftmargin=*]
\item $\mathsf{H}'_{rwt}=M\,x_{rw}x_{wt}x_{tr}\,\vartheta_\xi(x_r,x_w,x_t)$;
\item $\sum_t\mathsf{G}'_{jt}=0$;
\item $M\,\mathsf{G}'(x_j,x_t)=\frac2{x_{tj}}\sum_{w\notin\{t,j\}}\mathsf{H}'_{twj}$ for $j\ne t$;
\item $\mathsf{F}'|_n$ and $\mathsf{G}'|_n$ are shift invariant, homogeneous of degree $a$, symmetric and $S_n$-equivariant;
\item $\mathsf{G}'_{rr}=\mathsf{F}'_{rt}+\mathsf{G}'_{rt}$ on $x_r=x_t$.
\end{enumerate}
Moreover $\vartheta_\xi|_n$ solves \eqref{eq:starn}, is symmetric in $x_1,x_2,x_3$ and in $x_4,\dots,x_n$, and is shift invariant; so
$\mathbb{C}\,\vartheta_\xi|_n$ lies in the space of shift invariant solutions of \eqref{eq:starn} in degree $m$.
\end{lemma}

\begin{proof}
(f1) Lemma~\ref{lem:cocycle} gives $\mathsf{H}(s,v,t)=(s-v)(v-t)(t-s)\vartheta_{\mathsf{F}}(s,t,v)$, with $\vartheta_{g[s,t]}=0$ (by its part (i))
and $\vartheta_{w_\xi}=\vartheta_\xi$ (by its part (iv)). (f2) \eqref{eq:Cone} holds for $v'$ by the existence construction of
Theorem~\ref{thm:Spairs} ($g'=-\langle\mathsf{G}'(s,u)\rangle_u-Mw_\xi(s,s)$). (f3) Corollary~\ref{cor:twopoint} is an identity at every $n$: the sum is
$\mathfrak{h}(x_t)-\mathfrak{h}(x_j)-nx_{tj}\mathsf{F}'(x_t,x_j)$ with $\mathfrak{h}=\mathfrak{h}_{\mathsf{F}'}$; formally $\mathfrak{h}_{\mathsf{F}'}=ng-\langle g\rangle$
(Lemma~\ref{lem:Pproj}: $\mathfrak{h}_{w_\xi}=0$), so $2(\mathfrak{h}_{\mathsf{F}'}[s,t]-n\mathsf{F}')=-2nMw_\xi=M\mathsf{G}'$. (f4) $\mathsf{F}'$ and $\mathsf{G}'$ are symmetric, shift invariant and of weighted degree $a$ (Theorem~\ref{thm:Spairs} and
Lemma~\ref{lem:Pproj}); reading at $n$ keeps this and gives $S_n$-equivariant families.
(f5) By the convention $\mathsf{G}_{rr}=\mathsf{G}(x_r,x_r)+\mathsf{F}(x_r,x_r)$. Finally, $\vartheta_\xi$ solves \eqref{eq:star} formally
(Lemma~\ref{lem:Hprod}(ii) with Theorem~\ref{thm:Hsol}(i); Corollary~\ref{cor:star} supplies only the equation, and its conclusion for kernel vectors uses the
stable range), and \eqref{eq:star} specializes to \eqref{eq:starn} (in the form of Lemma~\ref{lem:starn}: $\partial_3$ of a function of $x_1,x_2,x_4$ and
the $p_k$ is $\mathcal{D}_{x_3}$); $\vartheta_\xi|_n$ is symmetric as stated, and shift invariant by Theorem~\ref{thm:Hsol}(ii).
\end{proof}

For even $a$ with $n\le a\le(n-1)^2$ consider the condition
\[
\text{every kernel vector at }\kappa=n\text{ has }\vartheta_{123}\in\mathbb{C}\,\vartheta_\xi|_n.\tag{2$'$}
\]
So (2$'$) says that $\vartheta_{123}$ of every kernel vector lies on $\mathbb{C}\,\vartheta_\xi|_n$; it holds when $\mathbb{C}\,\vartheta_\xi|_n$ is the
whole space of shift invariant solutions of \eqref{eq:starn} in degree $m$ (see Corollary~\ref{cor:Peven}).

\begin{lemma}[the even data]\label{lem:evenA}
Let $\varphi$ be a kernel vector at $\kappa=n$ with data $(\mathsf{F},\mathsf{G})$ and $\vartheta_{123}=c\,\vartheta_\xi|_n$. Put
$\mathsf{D}:=M(\mathsf{F},\mathsf{G})-c\,v'|_n$ (torus families). Then $\mathsf{G}^{\mathsf{D}}=0$ and $\mathsf{F}^{\mathsf{D}}\in\mathsf{Z}(n,a)$; so
$M(\mathsf{F},\mathsf{G})=c\,v'|_n+(\mathsf{F}^{\mathfrak{c}},0)$ with $\mathfrak{c}$ shift invariant and homogeneous of degree $a-n$
(Proposition~\ref{prop:Zspace}(b)).
\end{lemma}

\begin{proof}
(i) $\mathsf{H}^{\mathsf{D}}=0$: $\mathsf{H}_{rwt}(\mathsf{F})=x_{rw}x_{wt}x_{tr}\vartheta_{rwt}$ and $\vartheta_{rwt}=c\,\vartheta_\xi(x_r,x_w,x_t)$ (both sides are obtained
from the $123$ one by permuting coordinates), so $\mathsf{H}(M\mathsf{F})=c\,\mathsf{H}(\mathsf{F}'|_n)$ by (f1).
(ii) $\mathsf{G}^{\mathsf{D}}_{jt}=0$ for $j\ne t$: Lemma~\ref{lem:elim} for $\varphi$ ($\mu\ne0$) gives $M\mathsf{G}_{jt}=\frac2{x_{tj}}\sum_w\mathsf{H}_{twj}$; with (f3),
$M\mathsf{G}^{\mathsf{D}}_{jt}=\frac2{x_{tj}}\sum_w\mathsf{H}^{\mathsf{D}}_{twj}=0$, at distinct coordinates and so as polynomials.
(iii) $\mathsf{G}^{\mathsf{D}}_{jj}=0$: $\mathsf{G}\mathbf{1}=0$ for $\varphi$ (Subsection~\ref{subsec:secondlayer}, the torus form) and (f2) give
$\mathsf{G}^{\mathsf{D}}\mathbf{1}=0$.
(iv) $\mathsf{F}^{\mathsf{D}}_{rt}=0$ on $x_r=x_t$: Lemma~\ref{lem:tie} for $\varphi$ and (f5) for $v'$ give $\mathsf{G}^{\mathsf{D}}_{rr}=\mathsf{F}^{\mathsf{D}}_{rt}+\mathsf{G}^{\mathsf{D}}_{rt}$
there; use (ii) and (iii).
(v) $\mathsf{F}^{\mathsf{D}}$ is symmetric, equivariant, shift invariant and homogeneous of degree $a$ by (f4), with $\mathsf{H}^{\mathsf{D}}=0$ and (iv): so
$\mathsf{F}^{\mathsf{D}}\in\mathsf{Z}(n,a)$.
\end{proof}

\emph{The triangle.} For distinct $p,p',i,j$ and any torus data $(\mathsf{F},\mathsf{G})$ put
\[
\mathsf{T}^{(ij)}_{pp'}(\mathsf{F},\mathsf{G}):=x_{pi}\Psi_{pi}(e_i,e_j)-x_{p'i}\Psi_{p'i}(e_i,e_j)-x_{pp'}\Psi_{pp'}(e_i,e_j),
\]
with the rows of Proposition~\ref{prop:orderone}, each in its \emph{shifted} form of Subsection~\ref{subsec:Ltwostable} (shift $c=-x_p$ for the row's own
$p$; this is the form used in every computation below). Here $\Psi_{pi}(e_i,e_j)$ is the coincident row $\Psi_{pq}(e_q,e_l)$ at $(q,l)=(i,j)$, and
$\Psi_{pp'}(e_i,e_j)$ is a generic row.

\begin{lemma}[cycles kill $\mathsf{Z}$]\label{lem:evenB}
$\mathsf{T}^{(ij)}_{pp'}(\mathsf{F}^{\mathfrak{c}},0)=0$ identically in $x$, for every $\kappa$ and every shift invariant homogeneous $\mathfrak{c}$.
\end{lemma}

\begin{proof}
On $(\mathsf{F}^{\mathfrak{c}},0)$, with $h=\mathfrak{H}_{\mathfrak{c}}$ and $\mathfrak{K}_{ij}=\kappa(h_j-h_i)-x_{ij}h_{ij}$: the generic row is
$\Psi_{pq}(e_i,e_j)=\mathfrak{K}_{ij}[x_p,x_q]$ (proof of Proposition~\ref{prop:Rgeneric}; that step uses no degree bound), and the coincident row is
$\Psi_{pi}(e_i,e_j)=\mathfrak{K}_{ij}[x_p,x_i]$ (step~(1) of the proof of Theorem~\ref{thm:Lfive}). So $x_{pq}\Psi_{pq}(e_i,e_j)=\mathfrak{K}_{ij}(x_p)-\mathfrak{K}_{ij}(x_q)$ for
$q\in\{i,p'\}$, and $\mathsf{T}=[\mathfrak{K}(x_p)-\mathfrak{K}(x_i)]-[\mathfrak{K}(x_{p'})-\mathfrak{K}(x_i)]-[\mathfrak{K}(x_p)-\mathfrak{K}(x_{p'})]=0$.
\end{proof}

The shifted form is safe for both uses: every shifted row vanishes on a kernel vector (Proposition~\ref{prop:orderone} holds with every explicit coefficient $x_l$ replaced by
$x_l+c$; apply it at each point), and $(\mathsf{F}^{\mathfrak{c}},0)$ is the data of the actual function $\varphi_{\mathfrak{c}}$ (Proposition~\ref{prop:Zspace}(d)), so its rows do not
depend on the shift. (The same telescoping kills every closed path in which each edge $\{q,r\}$ enters as $\pm x_{qr}\Psi_{qr}(e_i,e_j)$ with
$q\notin\{i,j\}$; for example the square $x_{pi}\Psi_{pi}(e_i,e_j)-x_{p'i}\Psi_{p'i}(e_i,e_j)+x_{p'j}\Psi_{p'j}(e_i,e_j)-x_{pj}\Psi_{pj}(e_i,e_j)$ of
coincident rows only, as $\Psi_{pj}(e_i,e_j)=-\Psi_{pj}(e_j,e_i)=-\mathfrak{K}_{ji}[x_p,x_j]=\mathfrak{K}_{ij}[x_p,x_j]$.)

Fix distinct $p,p',i,j$ once and for all, and put $\mathsf{T}_{v'}:=\mathsf{T}^{(ij)}_{pp'}(v'|_n)$, a polynomial in $x$ (Theorem~\ref{thm:evenEV} needs
$\mathsf{T}_{v'}\ne0$ at this one choice only). (If $\vartheta_\xi|_n=0$, then (2$'$) is step~(2) and Corollary~\ref{cor:Lfive} applies;
this case does not occur when $\mathsf{T}_{v'}\ne0$, see Remark~\ref{rem:evenEV}(1).)

\begin{lemma}[the triangle sees only $\vartheta$]\label{lem:evenBprime}
In two-point form (formal, or read at any $n$), $\mathsf{T}=0$ on $(0,\tilde g)$ for every symmetric $\tilde g$ and on $(\eta[s,t],0)$ for every $\eta(\tau)$. So
$\mathsf{T}(\mathsf{F},\mathsf{G})$ depends only on $\vartheta_{\mathsf{F}}$, and $\mathsf{T}_{v'}=M\,\mathsf{T}((w_\xi,0)|_n)$.
\end{lemma}

\begin{proof}
Write the generic row of Subsection~\ref{subsec:Ltwostable} (the row $\mathsf{P}$, shift $c=-x_p$) with $y=P:=x_p$, $y'=Q:=x_q$, $u_1=A:=x_i$,
$u_2=B:=x_j$; the $\Lambda_{[1]}$-term is $-(\Lambda(P,Q;B)-\Lambda(A,Q;B))$ after the factor $A-P$, so
\begin{multline*}
\mathsf{R}=\kappa\bigl(\Lambda(P,Q;B)-\Lambda(P,Q;A)\bigr)-(A-P)\mathcal{D}_A\Lambda(P,Q;B)+(B-P)\mathcal{D}_B\Lambda(P,Q;A)\\
-(A-P)\Lambda(P,[Q,A];B)+(B-P)\Lambda(P,[Q,B];A)-\Lambda(P,Q;B)+\Lambda(A,Q;B)\\
+\Lambda(P,Q;A)-\Lambda(B,Q;A)-\bigl(\mathcal{D}_A\mathsf{G}(Q,B)-\mathcal{D}_B\mathsf{G}(Q,A)\bigr).
\end{multline*}
\emph{On $(0,\tilde g)$}: $\Lambda(s,s';t)=\gamma_t[s,s']$ with $\gamma_t(\tau):=-\tilde g(\tau,t)$; the divided-difference terms cancel in pairs ($\gamma_B[P,Q,A]$ twice),
and with $\gamma_{BA}:=-\mathcal{D}_A\tilde g(\cdot,B)$, $\gamma_{AB}:=-\mathcal{D}_B\tilde g(\cdot,A)$ one gets
\[
(P-Q)\mathsf{R}=\widetilde{\mathfrak{K}}(P)-\widetilde{\mathfrak{K}}(Q),\qquad\widetilde{\mathfrak{K}}(\tau):=\kappa(\gamma_B-\gamma_A)(\tau)+(\tau-A)\gamma_{BA}(\tau)-(\tau-B)\gamma_{AB}(\tau)
\]
(the $\mathsf{G}$-term of the row cancels the two non-telescoping pieces $(Q-P)\gamma_{BA}(Q)$ and $-(Q-P)\gamma_{AB}(Q)$). \emph{On $(\eta[s,t],0)$}:
$\Lambda=\eta_t[s,s']$ with $\eta_t:=\mathcal{D}_t\eta$; the divided-difference terms cancel as before, and $(P-Q)\mathsf{R}=\widetilde{\mathfrak{K}}(P)-\widetilde{\mathfrak{K}}(Q)$ with
$\widetilde{\mathfrak{K}}=\kappa(\eta_B-\eta_A)-(A-B)\eta_{AB}$, $\eta_{AB}:=\mathcal{D}_A\mathcal{D}_B\eta$ (the $\mathfrak{K}_{AB}$ of Subsection~\ref{subsec:Lfive}; the two
non-telescoping pieces $(Q-P)\eta_{AB}(Q)$ cancel each other). The coincident rows are these formulas at $Q:=A$ (Lemma~\ref{lem:mirrorrows}(ii), for
every symmetric datum), with the \emph{same} $\widetilde{\mathfrak{K}}$ (it depends on $(A,B)$ only), so every closed path telescopes. For two-point data read at
$n$, Lemma~\ref{lem:mirrorrows}(ii) is an identity between \emph{formulas}---two-point algebra and the chain rule $d/dx_q=\partial_{\mathrm{slot}}+\mathcal{D}_{x_q}$---valid
at every $n$; step~(1) of the proof of Theorem~\ref{thm:Lfive} is an instance. What fails at a given $n$ is the different statement ``the generic rows
vanish, therefore the coincident rows vanish'' (Remark~\ref{rem:Lfive}(2)). Finally
$v'=(g[s,t]+Mw_\xi,-2nw_\xi)=M(w_\xi,0)+(g[s,t],0)+(0,-2nw_\xi)$.
\end{proof}

\begin{theorem}\label{thm:evenEV}
Let $n\ge4$, $a$ even with $n\le a\le(n-1)^2$, $\kappa=n$ and $\xi=n^2$, and assume \textup{(2$'$)}. If the polynomial $\mathsf{T}_{v'}$ is not
identically $0$, then $\kappa=n$ is not an eigenvalue of the pencil $\kappa\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$.
\end{theorem}

\begin{proof}
Let $\varphi$ be a kernel vector at $\kappa=n$. By (2$'$) and Lemma~\ref{lem:evenA}, $M(\mathsf{F},\mathsf{G})=c\,v'|_n+(\mathsf{F}^{\mathfrak{c}},0)$. Every row
of Proposition~\ref{prop:orderone} is linear in the torus data and vanishes on $(\mathsf{F},\mathsf{G})$; so $0=c\,\mathsf{T}_{v'}+\mathsf{T}(\mathsf{F}^{\mathfrak{c}},0)=
c\,\mathsf{T}_{v'}$ by Lemma~\ref{lem:evenB}, and $c=0$ as $\mathsf{T}_{v'}\ne0$. Then $M(\mathsf{F},\mathsf{G})=(\mathsf{F}^{\mathfrak{c}},0)$ passes every
coincident order-one row at $\kappa=n$, and $a\le(n-1)^2$, so $\mathsf{F}^{\mathfrak{c}}=0$ by Theorem~\ref{thm:Lfive}; then $\mathsf{F}=\mathsf{G}=0$, and $\varphi=0$
by step~(6) of the proof of Theorem~\ref{thm:Pone}.
\end{proof}

\begin{remark}\label{rem:evenEV}
(1) $\mathsf{T}_{v'}\ne0$ forces $\vartheta_\xi|_n\ne0$: if $\vartheta_\xi|_n=0$, then $\mathsf{H}(\mathsf{F}'|_n)=0$ by (f1), $\mathsf{G}'_{jt}=0$ ($j\ne t$) by
(f3), $\mathsf{G}'_{jj}=0$ by (f2), $\mathsf{F}'|_n\in\mathsf{Z}(n,a)$ by (f5), and $\mathsf{T}_{v'}=0$ by Lemma~\ref{lem:evenB}.

(2) (Uses.) Theorem~\ref{thm:evenEV} uses $\mu\ne0$ (Lemma~\ref{lem:elim}), $n\ge4$ (four indices), $a\ge n$ (Proposition~\ref{prop:Zspace}(b),
Theorem~\ref{thm:Lfive}) and $a\le(n-1)^2$ (Theorem~\ref{thm:Lfive}); dominance, $a\le(n^2-2)/2$, only makes $\tau=(n^2-a-2,a,2)$ a partition. Its proof uses only
Lemmas~\ref{lem:evenA} and~\ref{lem:evenB}, Theorem~\ref{thm:Lfive} and step~(6) of the proof of Theorem~\ref{thm:Pone}; Lemma~\ref{lem:evenBprime}
serves the computation of $\mathsf{T}_{v'}$ in Subsection~\ref{subsec:triangle}. For odd $a$ the same argument with $c=0$ is Corollary~\ref{cor:Lfive}.

(3) (Structure; only the two-point form of $\mathsf{T}_{v'}$ is used below, in Subsection~\ref{subsec:triangle}.) In two-point form write $\mathsf{R}(P,Q;A,B):=\Psi_{pq}(e_i,e_j)$ at $(x_p,x_q,x_i,x_j)=(P,Q,A,B)$ and $\mathsf{X}(P,Q;B):=\mathsf{R}(P,Q;Q,B)$
($=\Psi_{pq}(e_q,e_l)$, Lemma~\ref{lem:mirrorrows}(ii), as an identity between formulas). Then, with $Q:=x_{p'}$,
$\mathsf{T}_{v'}=(P-A)\mathsf{X}(P,A;B)-(Q-A)\mathsf{X}(Q,A;B)-(P-Q)\mathsf{R}(P,Q;A,B)$. $\mathsf{R}$ is antisymmetric in $(A,B)$, and on $v'$ its odd part
$\mathsf{R}(P,Q;\dots)-\mathsf{R}(Q,P;\dots)$ is $0$ (Lemma~\ref{lem:oddO} and the formal \eqref{eq:star}: the display of Corollary~\ref{cor:star} with
$\vartheta_{\mathsf{F}'}=M\vartheta_\xi$, which solves \eqref{eq:star} formally by Lemma~\ref{lem:Hprod}; \eqref{eq:starn} at distinct points is not enough for
these substitutions). Hence $\mathsf{T}_{v'}$ vanishes at $P=Q$, at $Q=A$, at $P=A$ and at $A=B$, so it is divisible by $(P-Q)(P-A)(Q-A)(A-B)$; the
closed form of Corollary~\ref{cor:closedform} exhibits this factor.

(4) (Computations, supporting; superseded by Corollary~\ref{cor:Peven}.) $\mathsf{T}_{v'}$ was evaluated exactly at a point of $\mathbb{C}^n$ (a nonzero
value certifies $\mathsf{T}_{v'}\ne0$ as a polynomial): from the rows directly at $9$ pairs $(n,a)$, and by the seed device of Subsection~\ref{subsec:Ltwostable}
at all $66$ dominant even pairs with $4\le n\le10$, with no zero; the two computations agree at the $9$ pairs, and an independent program from the rows as
printed in Proposition~\ref{prop:orderone} finds $\mathsf{T}_{v'}\ne0$ at all $66$. (At points with many zero coordinates the top degrees die at even $n$, as $\beta$ is an
integer; a generic point is needed.) With the certified bound $\le1$ for the dimension of the shift invariant solutions of \eqref{eq:starn} at $18$ of these
pairs, or with Theorem~\ref{thm:steptwo} at all $66$, Theorem~\ref{thm:evenEV} gave $\kappa=n$ not an eigenvalue there before
Subsection~\ref{subsec:triangle}. Controls: $\mathsf{T}=0$ on $(\mathsf{F}^{\mathfrak{c}},0)$ (for $\mathfrak{c}=1$ and $\tau-p_1/4$ at $n=4$, $(\tau-p_1/5)^2$ at $n=5$)
while the single rows are not $0$, and $\mathsf{T}=0$ as a formal polynomial on random $(0,g)$ and $(\eta[s,t],0)$.
\end{remark}
\subsection{The triangle is not $0$, and the layer $\tau_3=2$ at every $n$}\label{subsec:triangle}
In this subsection $F=\mathbb{C}$, $b=2$, $n\ge4$, $\kappa=n=2\beta$, and $a$ is even with $n\le a\le(n^2-2)/2$; we keep the notation of
Subsection~\ref{subsec:evena}. We compute $\mathsf{T}_{v'}$ in closed form by hand (Proposition~\ref{prop:seed} and Corollary~\ref{cor:closedform}): it is
$M(\beta^2-1)$ times four linear forms times a plethystic value of $\mathbb{L}f_\xi$, the same operator $\mathbb{L}=(h_2-3e_2)^\perp$ and the same factor
$1-\beta^2$ as in the stable probe of Theorem~\ref{thm:Lprobe}. We then show that this value is not the zero polynomial (Proposition~\ref{prop:gpoints}),
so $\mathsf{T}_{v'}\ne0$ at every $n$ (Theorem~\ref{thm:triangle}), and with Theorems~\ref{thm:evenEV} and~\ref{thm:steptwo} $\kappa=n$ is not an eigenvalue
for even $a$ (Corollary~\ref{cor:Peven}). With Corollary~\ref{cor:steptwo} for odd $a$, this settles the layer $\tau_3=2$ of $K_{B(n,2)}$ at every $n\ge4$.

\emph{Setting.} In two-point form (Remark~\ref{rem:evenEV}(3)), with $(P,Q,A,B):=(x_p,x_{p'},x_i,x_j)$,
$\mathsf{T}_{v'}=(P-A)\mathsf{X}(P,A;B)-(Q-A)\mathsf{X}(Q,A;B)-(P-Q)\mathsf{R}(P,Q;A,B)$, the rows in the shifted form of Subsection~\ref{subsec:Ltwostable};
at a given $n$, Lemma~\ref{lem:mirrorrows}(ii) is used as an identity between formulas (Lemma~\ref{lem:evenBprime}), not as the vanishing statement of
Remark~\ref{rem:Lfive}(2). Every input from Subsections~\ref{subsec:oddrows} and~\ref{subsec:Ltwostable} below is a formal identity in the slots and
$p_1,p_2,\dots$ ($p_0=n$ a parameter); $n\ge a+6$ is not used; $\mathsf{T}_{v'}$ is the formal $\mathsf{T}$ read at $n$, so that
$\mathbf{E}(z)\mapsto\prod_l(1-x_lz)^\beta$. By Lemma~\ref{lem:evenBprime}, $\mathsf{T}(\mathsf{F},\mathsf{G})$ depends only on $\vartheta_{\mathsf{F}}$, and
$\mathsf{T}_{v'}=M\,\mathsf{T}((w_\xi,0))$; for $\mathsf{G}=0$ the row is
\begin{multline*}
\mathsf{R}=\kappa\bigl(\Lambda(P,Q;B)-\Lambda(P,Q;A)\bigr)-(A-P)\mathcal{D}_A\Lambda(P,Q;B)+(B-P)\mathcal{D}_B\Lambda(P,Q;A)\\
-(A-P)\Lambda(P,[Q,A];B)+(B-P)\Lambda(P,[Q,B];A)-\Lambda(P,Q;B)+\Lambda(A,Q;B)\\
+\Lambda(P,Q;A)-\Lambda(B,Q;A),
\end{multline*}
$\Lambda(s,s';t):=\mathcal{D}_t\mathsf{F}(s,s')+(s'-s)\vartheta_{\mathsf{F}}(s,s',t)$, with $\kappa=2\beta=n$. Here $\vartheta_\xi=\sum_{p\le m/2}c_p\mathbf{R}_p\mathbf{R}_{m-p}$
(the definition after Lemma~\ref{lem:Hzero}; $\ker\mathbf{B}(\xi)$ is a line by Theorem~\ref{thm:Hsol}(iii)), $m=a-2$. So
$\vartheta_\xi=\sum_pc_p[z_1^pz_2^{m-p}]\,\mathrm{seed}$, with
\[
\mathrm{seed}:=K\,U(s)U(t)U(v),\qquad K:=\mathbf{E}(z_1)\mathbf{E}(z_2),\qquad U(y):=\frac1{(1-yz_1)(1-yz_2)},
\]
and, as $\mathcal{D}^{[r]}\mathbf{E}=-\beta\tau^{r+1}\mathbf{E}$, we have $\mathcal{D}_uK=-\beta\,\ell_uK$ with $\ell_u=U'(u)/U(u)=z_1/(1-uz_1)+z_2/(1-uz_2)$,
as in Subsection~\ref{subsec:Ltwostable}. $\mathsf{T}$ is linear and acts on the
slots and the $p_k$ only, so $\mathsf{T}_{v'}=M\sum_pc_p[z_1^pz_2^{m-p}]\,\mathsf{T}[\mathrm{seed}]$ (coefficientwise in $z_1,z_2$), where
$\mathsf{T}[\mathrm{seed}]:=\mathsf{T}(\mathsf{F},0)$ with $\mathsf{F}$ of Step~0 below, by Lemma~\ref{lem:evenBprime}. This is the seed device of
Subsection~\ref{subsec:Ltwostable} (the Cauchy identity \cite[I, \S4]{Ma95}; the probe is linear in $\vartheta$), here at a finite $n$.

\begin{proposition}[the seed identity]\label{prop:seed}
For every $\beta$ (with $\kappa=2\beta$), $\mathsf{T}[\mathrm{seed}]/K$ is a rational function of $z_1,z_2,P,Q,A,B,\beta$, and, coefficientwise in $z_1,z_2$,
\[
\mathsf{T}[\mathrm{seed}]=K\,(\beta^2-1)\,(z_1-z_2)^2\,(P-Q)(P-A)(Q-A)(A-B)\,U(P)U(Q)U(A)^2U(B).
\]
\end{proposition}

\begin{proof}
Put $\delta:=z_1-z_2$, $e:=z_1z_2$, $\alpha_1(y):=z_1/(1-yz_1)$ and $\alpha_2(y):=z_2/(1-yz_2)$ (slot functions; no $p_k$). In this proof
$\delta$, $e$ (a scalar, not an elementary symmetric function), $\alpha_1$, $\alpha_2$, $\Pi$, $V$, $W$, $\sigma_1$, $\sigma_2$ are local symbols.
(P1) $\alpha_1(y)-\alpha_1(y')=(y-y')\alpha_1(y)\alpha_1(y')$, and the same for $\alpha_2$ (as $1/\alpha_1(y)=1/z_1-y$).
(P2) $U(y)=(\alpha_1(y)-\alpha_2(y))/\delta=\alpha_1(y)\alpha_2(y)/e$ and $\ell_y=\alpha_1(y)+\alpha_2(y)$.
(P3) $U[y,y']=(\alpha_1(y)\alpha_1(y')-\alpha_2(y)\alpha_2(y'))/\delta$ (by (P1), (P2)); at $y'=y$, $U'(y)=U(y)\ell_y$.
(P4) $\alpha_1(y)\alpha_2(y')-\alpha_1(y')\alpha_2(y)=(y-y')\,\delta e\,U(y)U(y')$: the left side is
$\alpha_1(y)\alpha_1(y')\alpha_2(y)\alpha_2(y')[(1/z_1-y')(1/z_2-y)-(1/z_1-y)(1/z_2-y')]=e^2U(y)U(y')(y-y')(1/z_2-1/z_1)$.

\emph{Step 0 (a representative).} $\mathsf{F}:=-K\,U(s)U(s')/e$ has $\vartheta_{\mathsf{F}}=\mathrm{seed}$. Indeed, with $\mathsf{H}(s,t)=(s-t)\mathsf{F}(s,t)$
(Lemma~\ref{lem:cocycle}), $\mathsf{H}(s,v,t)=-(K/e)U(s)U(v)U(t)\sum_{\mathrm{cyc}}(s-v)\Pi(t)$ with $\Pi(y):=1/U(y)=1-(z_1+z_2)y+ey^2$, and
$\sum_{\mathrm{cyc}}(s-v)t^k=0,0,-(s-v)(v-t)(t-s)$ for $k=0,1,2$; so $\mathsf{H}(s,v,t)=(s-v)(v-t)(t-s)K\,U(s)U(v)U(t)$. (Coefficientwise in $z_1,z_2$ the
exponents of $\mathsf{F}$ are $\ge-1$, and the coefficients with a negative exponent have $\vartheta=0$, the seed having none; so by
Lemma~\ref{lem:evenBprime} they add nothing to $\mathsf{T}$.) By Lemma~\ref{lem:evenBprime}, $\mathsf{T}[\mathrm{seed}]=\mathsf{T}(\mathsf{F},0)$, and
\[
\Lambda=(\beta/e)\Lambda_\ell+\Lambda_u,\qquad\Lambda_\ell:=K\,U(s)U(s')\ell_t,\qquad\Lambda_u:=K(s'-s)U(s)U(s')U(t).
\]
\emph{Step 1 (powers of $\beta$).} $\mathcal{D}$ acts on $K$ only ($\mathcal{D}_u\mapsto-\beta \ell_u$), so $\mathsf{R}=\beta\mathsf{R}^1[\Lambda]+\mathsf{R}^0[\Lambda]$ with
\[
\mathsf{R}^1[\Lambda]:=2\bigl(\Lambda(P,Q;B)-\Lambda(P,Q;A)\bigr)+(A-P)\ell_A\Lambda(P,Q;B)-(B-P)\ell_B\Lambda(P,Q;A),
\]
and $\mathsf{R}^0[\Lambda]$ the six $\beta$-free terms (the two divided differences and the four swaps). Write $W(x,y):=(x-y)\mathsf{R}(x,y;A,B)$ (row
point $x$, second slot $y$; at $y=A$ the coincident row is the continuous extension) and $\mathsf{T}(W):=W(P,A)-W(Q,A)-W(P,Q)$;
then $\mathsf{T}[\mathrm{seed}]=\mathsf{T}(W)$, and so, with $\mathsf{T}^i[\Lambda]$ the value of $\mathsf{T}$ on $(x-y)\mathsf{R}^i[\Lambda]$,
\[
\mathsf{T}[\mathrm{seed}]=(\beta^2/e)\,\mathsf{T}^1[\Lambda_\ell]+\beta\bigl(\mathsf{T}^1[\Lambda_u]+\mathsf{T}^0[\Lambda_\ell]/e\bigr)+\mathsf{T}^0[\Lambda_u].
\]
\emph{Step 2 (the rows).} (2a) $\mathsf{R}^1[\Lambda_\ell]=K\,U(x)U(y)\bigl[2(\ell_B-\ell_A)+(A-B)\ell_A\ell_B\bigr]$ (the $x$-terms cancel)
$=-K(A-B)\delta^2U(A)U(B)U(x)U(y)$, since $2(\ell_A-\ell_B)-(A-B)\ell_A\ell_B=(A-B)[2\alpha_1(A)\alpha_1(B)+2\alpha_2(A)\alpha_2(B)-\ell_A\ell_B]=
(A-B)(\alpha_1(A)-\alpha_2(A))(\alpha_1(B)-\alpha_2(B))$.
(2b) $\mathsf{R}^1[\Lambda_u]+\mathsf{R}^0[\Lambda_\ell]/e=0$. Here $\mathsf{R}^1[\Lambda_u]=K(y-x)U(x)U(y)\bigl[2(U(B)-U(A))+(A-x)\ell_AU(B)-(B-x)\ell_BU(A)\bigr]$, and
$\mathsf{R}^0[\Lambda_\ell]=K(\ell_B\chi^{(\ell)}(A)-\ell_A\chi^{(\ell)}(B))$ with $\chi^{(\ell)}(A):=-(A-x)U(x)U[y,A]-U(x)U(y)+U(A)U(y)=(y-x)(U(A)U[x,y]-U(x)U[y,A])$ (write
$(A-x)/(y-A)=-1+(y-x)/(y-A)$) $=e(y-x)(A-x)U(A)U(x)U(y)$ (by (P2), (P3): $\delta^2(U(A)U[x,y]-U(x)U[y,A])=(\alpha_1(y)-\alpha_2(y))(\alpha_1(A)\alpha_2(x)-\alpha_1(x)\alpha_2(A))$,
then (P4)). The sum is $K(y-x)U(x)U(y)\bigl[2(U(B)-U(A))+(A-B)(\ell_AU(B)+U(A)\ell_B)\bigr]$, and the bracket is $0$:
$U(B)-U(A)=(B-A)(\alpha_1(A)\alpha_1(B)-\alpha_2(A)\alpha_2(B))/\delta$ and $\ell_AU(B)+U(A)\ell_B=2(\alpha_1(A)\alpha_1(B)-\alpha_2(A)\alpha_2(B))/\delta$.
(2c) $\mathsf{R}^0[\Lambda_u]=K(A-B)U(A)U(B)\bigl[e(y-x)^2U(x)U(y)-(U(x)+U(y))\bigr]$. Indeed $\mathsf{R}^0[\Lambda_u]=K(U(B)\chi^{(u)}(A)-U(A)\chi^{(u)}(B))$ with
$\chi^{(u)}(A):=-(y-x)^2U(x)U[y,A]-(y+A-2x)U(x)U(A)+(y-A)U(A)U(y)$ (the same rewriting of $(A-x)/(y-A)$, and $[(\cdot-x)U][y,A]=(y-x)U[y,A]+U(A)$); so
$\mathsf{R}^0[\Lambda_u]=-K(y-x)^2U(x)(U(B)U[y,A]-U(A)U[y,B])+K(B-A)U(A)U(B)(U(x)+U(y))$, and
$U(B)U[y,A]-U(A)U[y,B]=(\alpha_1(A)\alpha_2(B)-\alpha_1(B)\alpha_2(A))(\alpha_2(y)-\alpha_1(y))/\delta^2=-(A-B)e\,U(A)U(B)U(y)$ by (P4).
(All three are symmetric in $x,y$---a consistency check, in line with Corollary~\ref{cor:star}.)
\emph{Step 3 (the triangle).} With $V:=(P-Q)(P-A)(Q-A)$, $\sigma_1:=P+Q+A$, $\sigma_2:=PQ+QA+AP$ and $\Pi=1/U$: for
$\Sigma_k:=(P-A)^3Q^k-(Q-A)^3P^k-(P-Q)^3A^k$ and $\Sigma'_k:=(P-A)Q^k-(Q-A)P^k-(P-Q)A^k$ ($k=0,1,2$), putting $P=A+u_1$, $Q=A+u_2$ gives $\Sigma_0=3V$,
$\Sigma_1=V\sigma_1$, $\Sigma_2=V\sigma_2$ and $\Sigma'_0=\Sigma'_1=0$, $\Sigma'_2=-V$. Hence
\begin{gather*}
\mathsf{T}\bigl((x-y)U(x)U(y)\bigr)=U(P)U(Q)U(A)\,(\Sigma'_0-(z_1+z_2)\Sigma'_1+e\Sigma'_2)=-e\,V\,U(P)U(Q)U(A),\\
\mathsf{T}\bigl((x-y)^3U(x)U(y)\bigr)=V\bigl(3-(z_1+z_2)\sigma_1+e\sigma_2\bigr)U(P)U(Q)U(A),\\
\mathsf{T}\bigl((x-y)(f(x)+f(y))\bigr)=f(A)(P-Q)+f(P)(Q-A)+f(Q)(A-P)=V\,f[P,Q,A],
\end{gather*}
and for $f=U$, $U[P,Q,A]=\bigl((z_1+z_2)^2-e-e(z_1+z_2)\sigma_1+e^2\sigma_2\bigr)U(P)U(Q)U(A)$ (from $U[P,Q]=((z_1+z_2)-e(P+Q))U(P)U(Q)$, as
$\Pi[P,Q]=-(z_1+z_2)+e(P+Q)$, and one more divided difference).
\emph{Step 4 (assembly).} Put $\Delta_0:=K\delta^2V(A-B)U(P)U(Q)U(A)^2U(B)$. Then $\mathsf{T}^1[\Lambda_\ell]=-K(A-B)\delta^2U(A)U(B)\cdot(-eVU(P)U(Q)U(A))=e\Delta_0$ by (2a);
$\mathsf{T}^1[\Lambda_u]+\mathsf{T}^0[\Lambda_\ell]/e=0$ by (2b); and by (2c) and Step~3,
$\mathsf{T}^0[\Lambda_u]=K(A-B)U(A)^2U(B)U(P)U(Q)V\bigl[4e-(z_1+z_2)^2\bigr]=-\Delta_0$, as $(z_1+z_2)^2-4e=\delta^2$. So $\mathsf{T}[\mathrm{seed}]=(\beta^2/e)e\Delta_0-\Delta_0=(\beta^2-1)\Delta_0$.
\end{proof}

For a symmetric function $f$, $Y:=\{P,Q,A,A,B\}$ and the alphabet $X:=\{x_1,\dots,x_n\}$ let $f[Y-\beta X]$ be the image of $f$ under $h_k\mapsto[t^k]\prod_{y\in Y}(1-yt)^{-1}\prod_l(1-x_lt)^\beta$,
and put $f_\xi:=\sum_{p=0}^{m/2}c_ph_ph_{m-p}$ (Subsection~\ref{subsec:Ltwostable}) and $\mathsf{g}:=\mathbb{L}f_\xi$ (not the $g$ of $v'$).

\begin{corollary}[closed form]\label{cor:closedform}
$\mathsf{T}_{v'}=M(\beta^2-1)(P-Q)(P-A)(Q-A)(A-B)\,\mathsf{g}[Y-\beta X]$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:seed}, $\mathsf{T}_{v'}=M(\beta^2-1)(P-Q)(P-A)(Q-A)(A-B)\sum_pc_p[z_1^pz_2^{m-p}](z_1-z_2)^2H(z_1)H(z_2)$ with
$H(z):=\mathbf{E}(z)/((1-Pz)(1-Qz)(1-Az)^2(1-Bz))=\sum_kh_k[Y-\beta X]z^k$, so that $K\,U(P)U(Q)U(A)^2U(B)=H(z_1)H(z_2)$. And
\begin{multline*}
[z_1^pz_2^{m-p}](z_1-z_2)^2H(z_1)H(z_2)=(h_{p-2}h_{m-p}-2h_{p-1}h_{m-p-1}+h_ph_{m-p-2})[Y-\beta X]\\
=(\mathbb{L}(h_ph_{m-p}))[Y-\beta X],
\end{multline*}
as
$e_2^\perp(h_ih_j)=h_{i-1}h_{j-1}$ and $h_2^\perp(h_ih_j)=h_{i-2}h_j+h_{i-1}h_{j-1}+h_ih_{j-2}$. Summing gives $\mathsf{g}[Y-\beta X]$.
\end{proof}

\emph{The factor $\mathsf{g}[Y-\beta X]$.} In the ring $\Lambda$ of symmetric functions write $\pi_k$ for the power sums, $\langle\,,\rangle$ for the Hall inner product and
$f^\perp$ for the adjoint of multiplication by $f$; $\mathbb{T}_\sigma$ is the derivation of Subsection~\ref{subsec:Ltwostable} with $\mathbb{T}_\sigma h_k=(\sigma+k-1)h_{k-1}$,
and $\zeta=3-n\beta$. Put $d_g:=a-4=\deg\mathsf{g}$ (even, $\ge0$) and $S:=-(\zeta+2)=n^2/2-5$. (In Lemma~\ref{lem:Vzero} the letter $d$ is $\deg f_\xi=m$.) We show that
$\mathsf{g}[Y-\beta X]$ is not the zero polynomial in $x$; as $\mathbb{C}[x]$ is a domain, it may be tested at points where $(P-Q)(P-A)(Q-A)(A-B)$ vanishes.

\begin{corollary}\label{cor:gtworow}
$\mathsf{g}$ is a combination of Schur functions $s_\lambda$ with $\ell(\lambda)\le2$ and $|\lambda|=d_g$, and $\mathbb{T}_{\zeta+2}\mathsf{g}=0$.
\end{corollary}

\begin{proof}
$h_ph_{m-p}$ is two-row (Pieri), and skewing keeps $\ell(\lambda)\le2$, so $f_\xi$ and $\mathsf{g}$ are two-row. The shift invariance of $\sum_pc_p\mathbf{R}_p\mathbf{R}_{m-p}$ is
$c\in\ker\mathbf{B}(\xi)$ (Theorem~\ref{thm:Hsol}(ii)): with $\mathbb{T}\mathbf{R}_k=(k+2-n\beta)\mathbf{R}_{k-1}$ and the $\mathbf{R}_i\mathbf{R}_{m-1-i}$ independent, it says
$\mathbb{T}_\zeta f_\xi=0$ in $\Lambda$ (as in the proof of Theorem~\ref{thm:Htwo}). Lemma~\ref{lem:Vprime} gives
$\mathbb{T}_{\zeta+2}\mathsf{g}=\mathbb{T}_{\zeta+2}\mathbb{L}f_\xi=\mathbb{L}\mathbb{T}_\zeta f_\xi=0$.
\end{proof}

(On all of $\Lambda$, $\mathbb{T}_{\sigma+2}\mathbb{L}=\mathbb{L}\mathbb{T}_\sigma-12e_3^\perp$ for every $\sigma$, from $\mathbb{L}=-\partial_{\pi_1}^2+4\partial_{\pi_2}$,
$[\partial_{\pi_1},\mathbb{T}_\sigma]=2\partial_{\pi_2}$, $[\partial_{\pi_2},\mathbb{T}_\sigma]=3\partial_{\pi_3}$ and $\mathbb{T}_{\sigma+2}=\mathbb{T}_\sigma+2\partial_{\pi_1}$; $e_3^\perp$ kills
every two-row function, which is why Lemma~\ref{lem:Vprime} is stated on two-row functions.)

\begin{lemma}[two-letter values]\label{lem:twoletter}
For weights $w_1,w_0$ and letters $y_1,y_0$ let $\mathrm{ev}\colon\Lambda\to\mathbb{C}$ be the ring map $\pi_k\mapsto w_1y_1^k+w_0y_0^k$ ($k\ge1$), so that
$h_k\mapsto[t^k](1-y_1t)^{-w_1}(1-y_0t)^{-w_0}$. If $\mathbb{T}_\sigma f=0$ with $\sigma=w_1+w_0$, then $\mathrm{ev}(f)$ does not change under
$(y_1,y_0)\mapsto(y_1+\epsilon,y_0+\epsilon)$.
\end{lemma}

\begin{proof}
$d/d\epsilon$ of the image of $\pi_k$ is $k(w_1y_1^{k-1}+w_0y_0^{k-1})$, the image of $k\pi_{k-1}$ ($\pi_0\mapsto w_1+w_0=\sigma$); so by the chain rule
$\frac{d}{d\epsilon}\mathrm{ev}_\epsilon(f)=\mathrm{ev}_\epsilon(\mathbb{T}_\sigma f)=0$, and $\mathrm{ev}_\epsilon(f)$ is a polynomial in $\epsilon$.
\end{proof}

Let $\gamma(D)$ be $\mathsf{g}$ at $h_k\mapsto[t^k](1-t)^D=(-1)^k\binom Dk$, that is, Lemma~\ref{lem:twoletter} with weight $-D$ at the letter $1$ (and the letter $0$,
which contributes nothing). $\gamma$ is a polynomial in $D$ of degree $\le d_g$ ($\pi_k\mapsto-D$, so $\pi_\lambda\mapsto(-D)^{\ell(\lambda)}$). \emph{At a $0/1$ point}:
if $x_l\in\{0,1\}$ for all $l$, $k_1:=\#\{l:x_l=1\}$ and $j_Y$ is the number of $1$s in $Y$ ($x_i$ counted twice), then
$\prod_{y\in Y}(1-yt)^{-1}\prod_l(1-x_lt)^\beta=(1-t)^{\beta k_1-j_Y}$, so $\mathsf{g}[Y-\beta X]$ at that point is $\gamma(\beta k_1-j_Y)$.

\begin{lemma}\label{lem:gamma}
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\gamma(D)=\gamma(S-D)$ for every complex $D$ (an identity of polynomials in $D$).
\item $\gamma(j)=0$ for the integers $0\le j\le d_g/2-1$, hence $\gamma(S-j)=0$ too.
\item $\gamma(-1)=c_0(3-\mu)/(3-\xi/2)\ne0$.
\item $\gamma(D)=C\prod_{j=0}^{d_g/2-1}(D-j)(S-j-D)$ with $C\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Take weight $-D$ at $y_1=1$ and $\zeta+2+D$ at $y_0=0$ (total $\zeta+2$); by Corollary~\ref{cor:gtworow} and Lemma~\ref{lem:twoletter} the value is unchanged
at $(y_1,y_0)=(0,-1)$, where $\pi_k\mapsto(\zeta+2+D)(-1)^k$; as $\mathsf{g}$ is homogeneous of degree $d_g$ this is $(-1)^{d_g}\gamma(-(\zeta+2)-D)=\gamma(S-D)$ ($d_g$ even).
Lemma~\ref{lem:twoletter} takes any complex weights, so this holds for every complex $D$; at odd $n$ the roots $S-j$ of (ii) are half-integers, and it is
this polynomial identity that is used.
(ii) For an integer $D\ge0$, $\pi_k\mapsto-D=(-1)^k((-1)^{k-1}D)$, so $\gamma(D)=(-1)^{d_g}(\omega\mathsf{g})(1^D)$ ($\omega\colon\pi_k\mapsto(-1)^{k-1}\pi_k$; the sign
$(-1)^k$ is $x\mapsto-x$ on a function of degree $d_g$). By Corollary~\ref{cor:gtworow}, $\omega\mathsf{g}=\sum b_\lambda s_{\lambda'}$, and $s_{\lambda'}(1^D)=0$ when
$\lambda_1>D$ (\cite[I, \S\S2--3]{Ma95}: $\omega s_\lambda=s_{\lambda'}$, and $s_\nu(x_1,\dots,x_D)=0$ when $\ell(\nu)>D$; here $\ell(\lambda')=\lambda_1$); every
two-row $\lambda$ of size $d_g$ has $\lambda_1\ge d_g/2$. So $\gamma(j)=0$ for $0\le j<d_g/2$, and (i) gives $\gamma(S-j)=0$.
(iii) $\gamma(-1)$ is $\pi_k\mapsto1$, the one-letter alphabet, so $\gamma(-1)=\langle \mathsf{g},h_{d_g}\rangle=\langle f_\xi,(h_2-3e_2)h_{d_g}\rangle$. Counting $2\times2$
matrices with row sums $(p,m-p)$: $\langle h_ph_{m-p},h_2h_{d_g}\rangle=3,2,1$ and $\langle h_ph_{m-p},e_2h_{d_g}\rangle=1,1,0$ for $p\ge2$, $p=1$, $p=0$ (when
$m-p\ge2$). So for $m\ge4$, $\gamma(-1)=c_0-c_1$, and the row $0$ of $\mathbf{B}(\xi)$, $d_0c_0+d'_0c_1=0$ with $d_0=m+2-\xi/2$, $d'_0=3-\xi/2$, gives
$\gamma(-1)=c_0(d_0+d'_0)/d'_0=c_0(m+5-\xi)/(3-\xi/2)=c_0(3-\mu)/(3-\xi/2)$. For $m=2$ ($a=4$) the term $p=1$ is $h_1h_1$ (pairings $1$ and $1$),
$\gamma(-1)=c_0-2c_1$, and the doubled last row $d_0c_0+2d'_0c_1=0$ gives the same value. Nonzero: $\mu\ge n^2/2+1>3$; $\xi/2=n^2/2>3$; and $c_0\ne0$, since
$c_0=0$ would give $c_1=c_2=\dots=0$ through the rows $d_ic_i+d'_ic_{i+1}=0$, as $d'_i=i+3-n^2/2\ne0$ for $i\le m/2-1$ ($m/2+2<n^2/2$).
(iv) The $2(d_g/2)=d_g$ values in (ii) are distinct: the $j$ are $<d_g/2$ and the $S-j$ are $>S-d_g/2\ge d_g/2$ ($d_g\le S-1$ at even $n$, as $S$ is odd and
$d_g$ even; $d_g\le(n^2-13)/2<S$ at odd $n$). A polynomial of degree $\le d_g$ with these $d_g$ roots is $C\prod(D-j)(S-j-D)$; $C\ne0$ by (iii) ($-1$ is not a
root: the roots are $\ge0$).
\end{proof}

(Consistency with Lemma~\ref{lem:Vzero}. By the paragraph before Lemma~\ref{lem:Vprime}, $f_\xi=c(\xi)f_m(\zeta)$ with $c(\xi)\ne0$ (there $f_d$ with $d=m$), and
$2\zeta+m-1=3-\mu$; so the proof of Lemma~\ref{lem:Vzero} gives $\mathsf{g}=2c(\xi)(3-\mu)f_{m-2}(\zeta+2)=2c(\xi)(3-\mu)f_{d_g}(\zeta+2)$, and
$\gamma(-1)=\langle \mathsf{g},h_{d_g}\rangle=2c(\xi)(3-\mu)\prod_{i=0}^{d_g/2-1}(\zeta+1+i)$ (the coefficient of $s_{(d_g)}$ in $f_{d_g}(\zeta+2)$): the same factor $3-\mu$ as in
(iii), and nonzero again, as $\zeta+1+i\le1-\mu/2<0$. By direct expansion the two values of $\gamma(-1)$ agree at $a=4$ ($c_0=2\zeta c(\xi)$, both $2c(\xi)(3-\mu)$)
and at $a=6$ ($c_0=2\zeta(\zeta+1)c(\xi)$, $c_1=-2(\zeta+1)(\zeta+3)c(\xi)$, both $2c(\xi)(\zeta+1)(3-\mu)$).)

\begin{proposition}\label{prop:gpoints}
$\mathsf{g}[Y-\beta X]$ is not the zero polynomial.
\end{proposition}

\begin{proof}
\emph{Even $n\ge4$:} take $(P,Q,A,B)=(1,0,1,0)$, $n/2-2$ further coordinates equal to $1$ and the rest $0$ ($n/2-2\le n-4$). Then $k_1=n/2$, $j_Y=1+2=3$ and
$D=n^2/4-3=(S-1)/2$. As $d_g\le S-1$, $d_g/2\le(S-1)/2\le S-d_g/2$, so $D$ is not among the roots of Lemma~\ref{lem:gamma}(iv): $\gamma(D)\ne0$. ($n=4$: all four
coordinates are slots, $D=1$, $S=3$, $d_g\in\{0,2\}$.)
\emph{Odd $n\ge5$:} take $(P,Q,A,B)=(1,1,1,1)$, $n-5$ further coordinates equal to $1$ and one coordinate $0$. Then $k_1=n-1$ (even), $j_Y=5$ and
$D=n(n-1)/2-5$, an integer. $S$ is a half-integer, so no $S-j$ is an integer; and $D\ge d_g/2$, as $d_g\le(n^2-13)/2$ (the largest even $a\le(n^2-2)/2$ is
$(n^2-5)/2$) and $n(n-1)/2-5\ge(n^2-13)/4$ if and only if $n^2-2n-7\ge0$. So $\gamma(D)\ne0$.
In both cases the value at an actual point is not $0$.
\end{proof}

(A point that fails: ones only outside the slots ($j_Y=0$, $k_1=n/2$ at even $n$) give $D=n^2/4>S-d_g/2$ when $a>n^2/2-6$, a root, for example at $(8,28)$
and $(8,30)$. The slots must carry part of the weight.)

\begin{theorem}\label{thm:triangle}
For every $n\ge4$ and every even $a$ with $n\le a\le(n^2-2)/2$, the polynomial $\mathsf{T}_{v'}$ is not identically $0$.
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:closedform}, $\mathsf{T}_{v'}=M(\beta^2-1)(P-Q)(P-A)(Q-A)(A-B)\,\mathsf{g}[Y-\beta X]$ in the domain $\mathbb{C}[x_1,\dots,x_n]$. Here $M=\mu(a+1)\ne0$
($\mu\ge n^2/2+1$), $\beta^2-1=n^2/4-1\ne0$ ($n\ge4$), the four linear forms are nonzero, and $\mathsf{g}[Y-\beta X]\ne0$ by Proposition~\ref{prop:gpoints}.
\end{proof}

\begin{corollary}\label{cor:Peven}
For every $n\ge4$ and every even $a$ with $n\le a\le(n^2-2)/2$, $\kappa=n$ is not an eigenvalue of the pencil $\kappa\mathcal{Z}-\mathcal{J}$ on
$\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$; so $\mathrm{K}_n(n)_{(n^2-a-2,a,2)}=0$. Hence, for every $n\ge4$, every conjugation type $\kappa$ of $K_{B(n,2)}$ with
$\kappa'_3\le1$ is $(3,1^{N-3})$, and it occurs once (as in Corollary~\ref{cor:Kseven}(b)).
\end{corollary}

\begin{proof}
Theorem~\ref{thm:evenEV} needs (2$'$) and $\mathsf{T}_{v'}\ne0$. The latter is Theorem~\ref{thm:triangle}. For (2$'$): $m=a-2$ is even and $m\le m_{\max}=n^2/2-3$
(as $a\le(n^2-2)/2$), so by Theorem~\ref{thm:steptwo} the shift invariant elements of $\mathcal{X}_m$ form a line; $\vartheta_{123}$ of a kernel vector lies there
(Lemma~\ref{lem:starn} and step~(1) of the proof of Theorem~\ref{thm:Pone}), and so does $\vartheta_\xi|_n$ (Lemma~\ref{lem:evenread}), which is not $0$ as
$\mathsf{T}_{v'}\ne0$ (Remark~\ref{rem:evenEV}(1)); so the line is $\mathbb{C}\,\vartheta_\xi|_n$, which is (2$'$). Then $\kappa=n$ is not an eigenvalue, and
$\mathrm{K}_n(n)_\tau=0$ by Corollary~\ref{cor:pencil}(b) and Lemma~\ref{lem:rectangle}(ii), as in the proof of Corollary~\ref{cor:Kseven}(a) (and
Corollary~\ref{cor:Pone}). For the type statement: every type has three columns (Corollary~\ref{cor:firstlayer}(b)), so $\kappa'_3\le1$ means
$\tau=(n^2-a-2,a,2)$ with $2\le a\le(n^2-2)/2$ ($\kappa'$ is a partition), and the multiplicity is $\dim\mathrm{K}_n(n)_\tau$ by
Lemma~\ref{lem:rectangle}(iii). Then: for $2\le a\le n-1$ Theorem~\ref{thm:Bdepth} applies (depth $a$; only $(3,1^{N-3})$, once, at $a=2$; also
Theorem~\ref{thm:pencil22} with $s=n\ge4$); odd $a\ge n$ is Corollary~\ref{cor:steptwo}; even $a\ge n$ is the first part. This is exactly the proof of
Corollary~\ref{cor:Kseven}(b).
\end{proof}

\begin{remark}\label{rem:triangle}
(1) (Scope.) Nothing is claimed for the types with $\kappa'_3\ge2$ ($\tau_3\ge3$), and no bound on $d(n)$ follows. Theorem~\ref{thm:evenEV} works for even
$a\le(n-1)^2$, but (2$'$) is proved here only for $a\le(n^2-2)/2$.

(2) (Context.) Theorem~\ref{thm:Lprobe} (the probe of one generic row, in the stable range $n\ge a+6$) with Theorem~\ref{thm:Htwo} is the stable analog:
the same $\mathbb{L}=(h_2-3e_2)^\perp$ and the same factor $1-\beta^2$. Corollary~\ref{cor:closedform} is the statement at a finite $n$, for the
triangle, with no probe and no stable range. In the type form, Corollary~\ref{cor:Peven} was known at $n=4$
(Remark~\ref{rem:Bwindowsmall}), $n=5$ (Theorem~\ref{thm:Bfive}), $n=6$ (Theorem~\ref{thm:Ksixsix}) and $n=7$ (Corollary~\ref{cor:Kseven}); in the pencil
form, $n=7$ is Theorem~\ref{thm:Kseven}. So the type statement is new for every $n\ge8$, and the pencil statement for every $n\ne7$ (Remark~\ref{rem:pencilcomp}(d)
had computed some small $d$, not as a proof).

(3) (Computations, supporting; not used.) The closed form agrees with the seed computation of Remark~\ref{rem:evenEV}(4) at $31$ pairs with $4\le n\le8$, and,
by an independent program from the rows as printed in Proposition~\ref{prop:orderone}, with $\mathsf{T}_{v'}$ at all $120$ dominant even pairs with
$4\le n\le12$; Proposition~\ref{prop:seed} was checked at $185$ random points with rational $\beta$, and a direct computation from the definitions (without
Lemma~\ref{lem:evenBprime} and without the seed) agrees with the closed form at $10$ points. At the point ``slots $0$, the other $n-4$ coordinates $1$''
($D=n(n-4)/2$, $S-D=2n-5$) the window $[d_g/2,S-d_g/2]$ is exactly $a\le4n-6$, which is where a computation found nonzero values ($n=5,\dots,40$) and zeros
beyond, in line with the failing point after Proposition~\ref{prop:gpoints}.
\end{remark}

\subsection{The part of degree $1$ in $y$ at every layer}\label{subsec:Oone}
In this subsection $F=\mathbb{C}$, $n\ge3$, $a$ is arbitrary and $b\ge2$; we keep the notation of Subsections~\ref{subsec:Bthree} and~\ref{subsec:Bfour}:
slice points $(D,Z)$, $\theta_{pq}=1/x_{qp}$, $\Delta_{pq}=e_p-e_q$, the parts $\Phi_j$ of Lemma~\ref{lem:order}, $\Phi_1=\sum_sy_s\mathsf{N}_s(Z)$,
$\mathsf{N}(v)=\sum_sv_s\mathsf{N}_s$, $\mathsf{G}$ the $y$-Hessian of $\Phi_2$ at $y=0$, and $\partial_Z[A]$, $W^{pq}=[E_{pq},Z]$ as before
\eqref{eq:BfourJ}; \eqref{eq:BfourJ} is the expansion of $\Phi$ at $y=0$ and holds for every $b$. By Corollary~\ref{cor:orderred}(b),
Theorem~\ref{thm:zinj} at $(a,b,n)$ says that $\mathcal{Z}(\varphi)=0$ and $\mathcal{E}\varphi=0$ force $\Phi_0=\Phi_1=0$. We show, by hand, that
$\Phi_0=0$ forces $\Phi_1=0$ for every even $b$ and every odd $b\le n(n-1)+1$ (Theorem~\ref{thm:Oone}); this covers every layer that occurs in
$K_{B(n,2)}$, so there Theorem~\ref{thm:zinj} is its part of degree $0$ in $y$ alone (Corollary~\ref{cor:Oone}). At $b=4$ this is step~B4-1 of
the proof of Theorem~\ref{thm:Bfour}, here also for $n=3$ and without the step $\mathsf{G}=0$. The rows used are the slice rows $[l^3]$ and
$\mathsf{c}$ of Lemma~\ref{lem:Bthreecoef}, whose proof does not use $b$ (it is multilinear algebra on $\mathsf{Q}_u=u\wedge\omega^u$).

\begin{lemma}[the rows at $\Phi_0=0$]\label{lem:Oonerows}
Let $\varphi\in\mathcal{F}_{(a,b)}(n)$ with $\Phi_0=0$ identically in $x$ and $Z$. At every slice point:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item for off-diagonal $(p,q)$ and $(i,j)$ with $(i,j)\notin\{(p,q),(q,p)\}$,
\[
\omega(E_{pq},E_{ij})=-\theta_{pq}Z_{qp}\,\partial_{Z_{ij}}\mathsf{N}(\Delta_{pq})+\theta_{ij}Z_{ji}\,\partial_{Z_{pq}}\mathsf{N}(\Delta_{ij});
\]
\item for distinct $l,k,m$,
\[
\mathsf{c}(l,k,m)=\omega(E_{lk},E_{km})-\theta_{lm}\bigl[Z_{ml}\,\Delta_{lm}^T\mathsf{G}\Delta_{lk}+\partial_Z[W^{lm}]\mathsf{N}(\Delta_{lk})\bigr].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Use \eqref{eq:BfourJ} with $\Phi_0=0$, $(E_{ij})_d=0$, $\partial_Z[E_{ij}]=\partial_{Z_{ij}}$ and $(W^{pq})_d=Z_{qp}\Delta_{pq}$. As
$(i,j)\ne(q,p)$, $[E_{pq},E_{ij}]$ has zero diagonal, so $\partial_Y[[E_{pq},E_{ij}]]\tilde\varphi=0$, and \eqref{eq:Bthreebeta} gives
\[
\partial_Y^2\tilde\varphi(W^{pq},E_{ij})=Z_{qp}\,\partial_{Z_{ij}}\mathsf{N}(\Delta_{pq}),\qquad\beta(E_{pq},E_{ij})=-\theta_{pq}Z_{qp}\,\partial_{Z_{ij}}\mathsf{N}(\Delta_{pq});
\]
and $\omega(E_{pq},E_{ij})=\beta(E_{pq},E_{ij})-\beta(E_{ij},E_{pq})$. (ii) Lemma~\ref{lem:Bfourrows}(i) holds for every $b$; with $\Phi_0=0$ its terms
$\mathrm{R}_1,\dots,\mathrm{R}_4$ vanish, and $\mathrm{R}_6+\mathrm{R}_7=\omega(E_{lk},E_{km})$ by (i).
\end{proof}

\emph{Circulation.} For a monomial $S=\prod Z_{pq}^{m_{pq}}$ put $\operatorname{circ}_{pq}(S):=m_{pq}-m_{qp}$. Every monomial of $\mathsf{N}_s$ has torus
weight $0$ (proof of Lemma~\ref{lem:Bfourshape}), that is $\sum_q\operatorname{circ}_{pq}(S)=0$ at every $p$. For a polynomial $F$, $[S]F$ is its
coefficient of $S$; put $\mathsf{c}_s(S):=[S]\mathsf{N}_s$, a polynomial in $x$ invariant under $x\mapsto x+c\mathbf{1}$ (as in
Lemma~\ref{lem:Bfourshape}). If $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$, then $\sum_s\mathsf{N}_s=0$ and $\sum_sx_s\mathsf{N}_s=0$: the parts of
degree $0$ in $y$ of $\sum_s\partial\Phi/\partial y_s=0$ and of $\sum_sx_s\partial\Phi/\partial y_s=0$ (proof of Lemma~\ref{lem:Bfourshape}).

\begin{lemma}[circulation]\label{lem:Oonecirc}
Let $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ with $\Phi_0=0$ identically, and let every row $[l^3]$ vanish at every slice point. Then
$\mathsf{c}_s(S)=0$ for every $s$ and every monomial $S$ with $\operatorname{circ}(S)\ne0$.
\end{lemma}

\begin{proof}
Fix $S$ and a pair with $\operatorname{circ}_{lh}(S)>0$; we induct on $m_{hl}(S)$, with $l$, $h$ and the circulation fixed. Take $j\notin\{l,h\}$ and
$T:=Z_{jl}S/Z_{lh}$ (a monomial, as $m_{lh}(S)\ge\operatorname{circ}_{lh}(S)\ge1$). By Lemma~\ref{lem:Oonerows}(i) the row $[l^3]$ at $e_l\wedge e_j\wedge e_h$
is $-\theta_{lj}Z_{jl}\,\partial_{Z_{lh}}\mathsf{N}(\Delta_{lj})+\theta_{lh}Z_{hl}\,\partial_{Z_{lj}}\mathsf{N}(\Delta_{lh})$. Fact~(b) in the proof of
Lemma~\ref{lem:Bfourrows}(ii) (here $(j,l)\ne(l,h)$ and $(h,l)\ne(l,j)$) gives
\[
-\theta_{lj}\,m_{lh}(S)\,[S]\mathsf{N}(\Delta_{lj})+\theta_{lh}\,(m_{lj}(T)+1)\,[S']\mathsf{N}(\Delta_{lh})=0,\qquad S':=\frac{Z_{jl}Z_{lj}}{Z_{lh}Z_{hl}}\,S,
\]
where the second term is present only if $Z_{hl}$ divides $T$, that is $m_{hl}(S)\ge1$. Then $S'$ is a monomial with $\operatorname{circ}(S')=\operatorname{circ}(S)$
and $m_{hl}(S')=m_{hl}(S)-1$, so $[S']\mathsf{N}_s=0$ for all $s$ by induction. Either way $[S]\mathsf{N}(\Delta_{lj})=0$: $\mathsf{c}_l(S)=\mathsf{c}_j(S)$
for every $j\notin\{l,h\}$, so $\mathsf{c}_s(S)=\mathsf{c}$ for all $s\ne h$. At traceless $x$, $\sum_s\mathsf{c}_s(S)=0$ and $\sum_sx_s\mathsf{c}_s(S)=0$
give $(n-1)\mathsf{c}+\mathsf{c}_h(S)=0$ and $x_h(\mathsf{c}_h(S)-\mathsf{c})=0$, so $\mathsf{c}_h(S)=\mathsf{c}=0$ where $x_h\ne0$; by the invariance
under $x\mapsto x+c\mathbf{1}$, $\mathsf{c}_s(S)=0$ identically.
\end{proof}

\begin{corollary}\label{cor:Ooneeven}
Under the hypotheses of Lemma~\ref{lem:Oonecirc}, if $b$ is even, then $\Phi_1=0$.
\end{corollary}

\begin{proof}
$\mathsf{N}_s$ has odd degree $b-1$, and a monomial with $\operatorname{circ}=0$ has $m_{pq}=m_{qp}$ for all pairs, so even degree. So
Lemma~\ref{lem:Oonecirc} applies to every monomial of $\mathsf{N}$.
\end{proof}

Lemma~\ref{lem:Oonecirc} is empty at $b=3$, where $\mathsf{N}_s$ has no circulation (Lemma~\ref{lem:Bthreeshape}); at $b=4$ it gives all of $\mathsf{N}$
(the directed $3$-cycles; compare step~(2) of B4-1); at $b=5$ it gives the directed $4$-cycles.

\emph{The part without circulation.} Let $b$ be odd, $\delta:=(b-1)/2$, and $z_e:=Z_{pq}Z_{qp}$ for a pair $e=\{p,q\}$. A monomial with $\operatorname{circ}=0$
is a monomial $z^\mu$ in the $n(n-1)/2$ variables $z_e$, and distinct $\mu$ give distinct monomials. By Lemma~\ref{lem:Oonecirc},
$\mathsf{N}_s=\mathsf{P}_s(z)$, a form of degree $\delta$ in $z$ with coefficients in $\mathbb{K}:=\mathbb{C}(x)$. Write $\partial_e:=\partial/\partial z_e$
and $\mathsf{P}_v:=\sum_sv_s\mathsf{P}_s$; then $\partial_{Z_{pq}}\mathsf{P}_v=Z_{qp}\,\partial_{pq}\mathsf{P}_v$.

\begin{lemma}\label{lem:Oonez}
Under the hypotheses of Lemma~\ref{lem:Oonecirc}, let $b$ be odd and let every row $\mathsf{c}$ vanish at every slice point. Then:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\theta_{lh}\,\partial_{lj}\mathsf{P}_{\Delta_{lh}}=\theta_{lj}\,\partial_{lh}\mathsf{P}_{\Delta_{lj}}$ for distinct $l,j,h$;
\item $(\partial_{lr}-\partial_{mr})\mathsf{P}_{\Delta_{lk}}\in z_{lm}\mathbb{K}[z]$ for distinct $l,k,m$ and every $r\notin\{l,m\}$ ($r=k$ included).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:Oonerows}(i), $[l^3]=Z_{jl}Z_{hl}\bigl[\theta_{lh}\,\partial_{lj}\mathsf{P}_{\Delta_{lh}}-\theta_{lj}\,\partial_{lh}\mathsf{P}_{\Delta_{lj}}\bigr](z)$,
$Z_{jl}Z_{hl}\ne0$, and $z\mapsto Z$ is injective on monomials. (b) By Lemma~\ref{lem:Oonerows}(i),
$\omega(E_{lk},E_{km})=Z_{kl}Z_{mk}\bigl[\theta_{km}\,\partial_{lk}\mathsf{P}_{\Delta_{km}}-\theta_{lk}\,\partial_{km}\mathsf{P}_{\Delta_{lk}}\bigr]$, and the row $[k^3]$ at
$e_k\wedge e_l\wedge e_m$ is $Z_{lk}Z_{mk}$ times the same bracket ($\theta_{kl}\Delta_{kl}=\theta_{lk}\Delta_{lk}$), which is $0$ by (a) with apex $k$. By the
formula after \eqref{eq:BfourJ}, $\partial_Z[W^{lm}]\mathsf{P}_v=\sum_{r\notin\{l,m\}}Z_{mr}Z_{rl}(\partial_{lr}-\partial_{mr})\mathsf{P}_v$, the sum including
$r=k$. So, by Lemma~\ref{lem:Oonerows}(ii), $\mathsf{c}(l,k,m)=0$ reads
\[
Z_{ml}\,\Delta_{lm}^T\mathsf{G}\Delta_{lk}+\sum_{r\notin\{l,m\}}Z_{mr}Z_{rl}\,(\partial_{lr}-\partial_{mr})\mathsf{P}_{\Delta_{lk}}=0.
\]
Every monomial of the first term is divisible by $Z_{ml}$. A monomial $Z_{mr}Z_{rl}z^\mu$ is divisible by $Z_{ml}$ if and only if $\mu_{lm}\ge1$, and it
determines $r$ (its circulation is the path $m\to r\to l$). So the part of the sum not divisible by $Z_{ml}$ vanishes term by term: $(\partial_{lr}-\partial_{mr})\mathsf{P}_{\Delta_{lk}}$
is $0$ at $z_{lm}=0$.
\end{proof}

\begin{lemma}[the linear case]\label{lem:Oonelin}
Fix a traceless $x$ with distinct coordinates and $p_2:=\sum_sx_s^2\ne0$. Let $X$ be a set of pairs, not all pairs, and let
$\mathsf{R}(s,f)\in\mathbb{C}$ ($s\in[n]$, $f$ a pair; $\mathsf{R}(v,f):=\sum_sv_s\mathsf{R}(s,f)$, $\rho_f:=\mathsf{R}(\cdot,f)\in\mathbb{C}^n$) satisfy
$\sum_s\mathsf{R}(s,f)=0$ and $\sum_sx_s\mathsf{R}(s,f)=0$ for every $f$, and
\begin{enumerate}[label=(\alph*$'$),leftmargin=*]
\item $\theta_{lh}\,\mathsf{R}(\Delta_{lh},\{l,j\})=\theta_{lj}\,\mathsf{R}(\Delta_{lj},\{l,h\})$ for distinct $l,j,h$ (``(a$'$) at $(l;j,h)$'');
\item $\mathsf{R}(\Delta_{lk},\{l,r\})=\mathsf{R}(\Delta_{lk},\{m,r\})$ for distinct $l,k,m$, $r\notin\{l,m\}$ ($r=k$ allowed) and $\{l,m\}\notin X$.
\end{enumerate}
Then $\mathsf{R}=0$.
\end{lemma}

\begin{proof}
Fix a pair $\{l,m\}\notin X$. (1) For $r\notin\{l,m\}$ put $w:=\rho_{lr}-\rho_{mr}$. (b$'$) at $(l,k,m;r)$ and at $(m,k,l;r)$ give $w_l=w_k$ and $w_m=w_k$
for every $k\notin\{l,m\}$, $k=r$ included (at $n=3$ the only $k$). So $w$ is constant, and $\sum_sw_s=0$ gives $w=0$: $\rho_{lr}=\rho_{mr}=:\sigma_r$.
(2) Put $u:=\rho_{lm}$. (a$'$) at $(l;m,r)$ and at $(m;l,r)$ give $\theta_{lr}(u_l-u_r)=\theta_{lm}(\sigma_r[l]-\sigma_r[m])=\theta_{mr}(u_m-u_r)$ for every
$r\notin\{l,m\}$. So every point $(x_r,u_r)$ lies on the line through $(x_l,u_l)$ and $(x_m,u_m)$: $u=\alpha\mathbf{1}+\gamma x$. Then $\sum_su_s=n\alpha=0$ and
$\sum_sx_su_s=\gamma p_2=0$ give $u=0$ (here $\mathcal{E}\varphi=0$ enters), hence $\sigma_r[l]=\sigma_r[m]$. (3) (a$'$) at $(r;l,m)$ gives
$(\theta_{rm}-\theta_{rl})(\sigma_r[r]-\sigma_r[l])=0$, so $\sigma_r[r]=\sigma_r[l]=\sigma_r[m]=:\mathsf{a}_r$. (4) For $k\notin\{l,m,r\}$ put $A:=\mathsf{a}_r-\sigma_r[k]$ and
$B:=\mathsf{a}_k-\sigma_k[r]$. (a$'$) at $(l;r,k)$ and at $(m;r,k)$ give $\theta_{lk}A=\theta_{lr}B$ and $\theta_{mk}A=\theta_{mr}B$; the determinant
$\theta_{lk}\theta_{mr}-\theta_{lr}\theta_{mk}$ has numerator $(x_m-x_l)(x_k-x_r)\ne0$, so $A=B=0$. So $\sigma_r=\mathsf{a}_r\mathbf{1}$, and $\sum=0$ gives
$\sigma_r=0$. Thus $\rho_f=0$ for every pair $f$ that meets $\{l,m\}$. (5) For $h,k\notin\{l,m\}$, (a$'$) at $(h;k,l)$, $(h;k,m)$ and $(k;h,l)$ give
$\rho_{hk}[h]=\rho_{hk}[k]=\rho_{hk}[l]=\rho_{hk}[m]=:\mathsf{a}_{hk}$. (6) For distinct $h,k,t\notin\{l,m\}$ put $u:=\mathsf{a}_{hk}-\rho_{hk}[t]$,
$v:=\mathsf{a}_{ht}-\rho_{ht}[k]$, $w:=\mathsf{a}_{kt}-\rho_{kt}[h]$. (a$'$) at $(h;k,t)$, $(k;h,t)$ and $(t;h,k)$ give $\theta_{ht}u=\theta_{hk}v$,
$\theta_{kt}u=\theta_{kh}w$ and $\theta_{tk}v=\theta_{th}w$. As $\theta_{th}\theta_{kt}/\theta_{kh}=-\theta_{tk}\theta_{ht}/\theta_{hk}$, this gives
$2\theta_{tk}\theta_{ht}u/\theta_{hk}=0$, so $u=v=w=0$, $\rho_{hk}=\mathsf{a}_{hk}\mathbf{1}$, and $\sum=0$ gives $\rho_{hk}=0$ (at $n=4$, step~(5) already
covers every index). So $\mathsf{R}=0$.
\end{proof}

\begin{theorem}[order $1$ at every layer]\label{thm:Oone}
Let $n\ge3$, $b\ge2$, $a$ arbitrary and $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$. Suppose that $\Phi_0=0$ identically in $x$ and $Z$, and that every
row $[l^3]$ and every row $\mathsf{c}$ vanishes at every slice point (both hold if $\mathcal{Z}(\varphi)=0$, by Lemma~\ref{lem:Bthreecoef}). If $b$ is
even, or $b$ is odd and $b\le n(n-1)+1$, then $\Phi_1=0$.
\end{theorem}

\begin{proof}
For even $b$ this is Corollary~\ref{cor:Ooneeven}. Let $b$ be odd, so $\delta=(b-1)/2\ge1$ and $\mathsf{N}_s=\mathsf{P}_s(z)$. For a multi-index $\mu$ over
the pairs with $|\mu|=\delta-1$, $\mathsf{P}^\mu:=\partial^\mu\mathsf{P}$ is linear in $z$: $\mathsf{P}^\mu_s=\sum_f\mathsf{R}^\mu(s,f)z_f$. It satisfies
$\sum_s\mathsf{P}^\mu_s=0$ and $\sum_sx_s\mathsf{P}^\mu_s=0$, Lemma~\ref{lem:Oonez}(a) (apply $\partial^\mu$), and Lemma~\ref{lem:Oonez}(b) for every
$\{l,m\}\notin X:=\operatorname{supp}(\mu)$: then $\partial^\mu$ preserves the ideal $z_{lm}\mathbb{K}[z]$, and $\partial^\mu(\partial_{lr}-\partial_{mr})\mathsf{P}_{\Delta_{lk}}=
\mathsf{R}^\mu(\Delta_{lk},\{l,r\})-\mathsf{R}^\mu(\Delta_{lk},\{m,r\})$ is a constant in that ideal, so it is $0$. $X$ has at most $\delta-1$ elements, so it is
not the set of all pairs when $\delta-1<n(n-1)/2$, that is $b\le n(n-1)+1$. At every $x$ as in Lemma~\ref{lem:Oonelin},
that lemma gives $\mathsf{R}^\mu=0$ for every $\mu$, so every derivative of order $\delta$ of the form $\mathsf{P}$ is $0$ and
$\mathsf{P}=0$ there. Such $x$ are dense in the traceless hyperplane, and the coefficients are polynomials in $x$ invariant under
$x\mapsto x+c\mathbf{1}$; so $\mathsf{N}=0$, that is $\Phi_1=0$.
\end{proof}

\begin{corollary}\label{cor:Oone}
Let $n\ge3$, and let $b\ge2$ be even or $b\le n(n-1)+1$. Then $\ker\mathcal{Z}\cap\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)=0$ if and only if every $\varphi$ in
it has $\Phi_0=0$. This holds whenever $3b\le n^2$, in particular for every three-row type $\tau=(n^2-a-b,a,b)$ ($b\le a\le n^2-a-b$), at every
$n\ge3$.
\end{corollary}

\begin{proof}
``Only if'' is clear. ``If'': $\Phi_0=0$ and Theorem~\ref{thm:Oone} give $\Phi_1=0$, and Corollary~\ref{cor:orderred}(a) gives $\varphi=0$. Finally
$3b\le n^2$ gives $b\le n^2/3\le n(n-1)+1$.
\end{proof}

\begin{remark}\label{rem:Oone}
(1) (Scope.) At $b=2$ (Theorem~\ref{thm:Btwo}), $b=3$ (Theorem~\ref{thm:Bthreezero}, $n\ge4$) and $b=4$ (B4-0 of Theorem~\ref{thm:Bfour}, $n\ge5$) the
part $\Phi_0=0$ is known, and Theorem~\ref{thm:Oone} gives the rest again; at $b=3$ it is Theorem~\ref{thm:Bthreeone} (there $n\ge4$ and only the
rows $\mathsf{c}$), here also for $n=3$ with the rows $[l^3]$. For $b\ge5$, and for $b=4$ with $n=3,4$, the open part of Theorem~\ref{thm:zinj} outside
its stable range is now $\Phi_0=0$ alone. Not claimed: $\Phi_0=0$ for any $b\ge5$; odd $b>n(n-1)+1$; anything about $\mathsf{G}$ (not needed, by
Corollary~\ref{cor:orderred}); any bound on $d(n)$.

(2) (What is used.) \eqref{eq:Bthreebeta} and \eqref{eq:BfourJ} at $\Phi_0=0$; the rows $[l^3]$ (Lemma~\ref{lem:Oonecirc}, Lemma~\ref{lem:Oonez}(a)) and
$\mathsf{c}$ (Lemma~\ref{lem:Oonez}(b)); $\sum_s\mathsf{N}_s=0$; $\sum_sx_s\mathsf{N}_s=0$; the invariance under $x\mapsto x+c\mathbf{1}$. Not used: the
bidegree, homogeneity in $x$, the rows $\mathsf{P}$, and $\mathsf{G}$. $\mathcal{E}\varphi=0$ enters only in Lemma~\ref{lem:Oonecirc} (end) and in step~(2)
of Lemma~\ref{lem:Oonelin}, and it is essential for odd $b$, consistent with Remark~\ref{rem:order}(2): without $\sum_sx_s\mathsf{N}_s=0$,
$\mathsf{N}_s=(x_s-p_1/n)(\sum_ez_e)^\delta$ and $\mathsf{G}=0$ satisfy every row $[l^3]$ and $\mathsf{c}$ and $\sum_s\mathsf{N}_s=0$.

(3) (Lemma~\ref{lem:Oonelin} is sharp.) At $X=$ all pairs its solution space has dimension $\binom{n-1}{2}$; this is why the odd range stops at
$b=n(n-1)+1$.

(4) (Computations, supporting; not used.) Exact computations modulo $2^{31}-1$ at one random traceless point, with the rows built from
\eqref{eq:Bthreebeta} and \eqref{eq:BfourJ} directly and all coefficients of $\mathsf{N}$ and $\mathsf{G}$ unknown, give $\mathsf{N}=0$ at
$(n,b)=(3,4),(3,5),(3,6),(3,7),(3,8),(4,5),(4,6),(4,7),(4,8),(5,4),(5,5)$; a second program, with $\mathsf{G}$ free and the rows from entrywise
derivatives, gives the same at $13$ pairs $(n,b)$ including $(6,5)$, and at $(3,7),(3,9),(4,9)$, and the solution space of Lemma~\ref{lem:Oonelin}
is $0$ for every $X$ other than all pairs ($n=3,4,5$; random $X$ at $n=6,7$). Without $\sum_sx_s\mathsf{N}_s=0$ the solution space at $(4,5)$ is the
line of (2); with the rows $\mathsf{c}$ alone it is $0$ at $(3,4),(4,5),(4,6)$.
\end{remark}

\subsection{Pencil eigenvectors have $y$-order at most $2$}\label{subsec:EO}
In this subsection $F=\mathbb{C}$, $n\ge3$, and $a$, $b$ are arbitrary; we use the pencil of Subsection~\ref{subsec:pencil}, the base points
$(D,Y)$, $Y=Z+\operatorname{diag}(y)$, of Subsection~\ref{subsec:Bthree}, and the parts $\Phi_j$ and the $y$-order of Lemma~\ref{lem:order}. As $y$
denotes the diagonal of $Y$, we write the corners as $B_i=u\eta_i^T$. An \emph{eigenvector} is a $\varphi\ne0$ in
$\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ with $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ for one $\kappa\in\mathbb{C}$, at every base point and every
corner. For a function $g$ of $y$ let $[g]_j$ be its part of degree $j$ in $y$. Lemma~\ref{lem:order} says that $\mathcal{Z}(\varphi)=0$ forces
$y$-order at most $1$; here we show that $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ forces $y$-order at most $2$, for every $\kappa$.

\begin{lemma}[the lowest part of $\mathcal{J}$]\label{lem:PJ}
Let $\varphi\in\mathcal{F}_{(a,b)}(n)$ have $y$-order $k\ge3$ (neither $\mathcal{E}\varphi=0$ nor the invariance under $Y\mapsto Y+cI$ is used; only
the conjugation invariance). Let $\mathsf{C}$ be the $y$-Hessian of $\Phi_k$ and $\mathsf{T}$ the symmetric $3$-tensor of its third
$y$-derivatives (of degree $k-3$ in $y$; both may depend on $x$ and $Z$). For a matrix $B$ put
$(v_B)_t:=x_t\sum_{r\ne t}\theta_{rt}(B_{tr}Z_{rt}+B_{rt}Z_{tr})$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item At every base point and every corner, $[\mathcal{Z}(\varphi)]_j=0$ for $j<k-2$, $[\mathcal{J}(\varphi)]_j=0$ for $j<k-3$, and
\[
[\mathcal{J}(\varphi)]_{k-3}(B_1,B_2,B_3)=-\sum_{\mathrm{cyc}}\sum_{p\ne q}\theta_{pq}Z_{qp}\bigl[(B_2)_{pq}\,\mathsf{T}(v_{B_1},\Delta_{pq},(B_3)_d)
-(B_3)_{pq}\,\mathsf{T}(v_{B_1},\Delta_{pq},(B_2)_d)\bigr],
\]
the cyclic sum running over $(B_1,B_2,B_3)$, $(B_2,B_3,B_1)$, $(B_3,B_1,B_2)$.
\item If moreover $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$, then $[\mathcal{J}(\varphi)]_{k-3}=0$ at every base point and every corner.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By step~(0) of the proof of Lemma~\ref{lem:order}, $\omega$ has no part of degree $<k-2$ in $y$, and its part of degree $k-2$ is
$\omega_{[k-2]}(U,V)=-\sum_{p\ne q}\theta_{pq}Z_{qp}[U_{pq}\,\mathsf{C}(\Delta_{pq},V_d)-V_{pq}\,\mathsf{C}(\Delta_{pq},U_d)]$; as $\tr B_i$ does not
depend on $y$, $[\mathcal{Z}(\varphi)]_j=0$ for $j<k-2$. (ii) Write $B\circ D=P_d+P_o$ (diagonal and off-diagonal parts); then $P_o=[W,D]$ with
$W_{pq}=\frac12(x_p+x_q)\theta_{pq}B_{pq}$ ($p\ne q$) and $W_{pp}:=0$. Differentiating the conjugation covariance of $\omega$ at $g=\exp(\epsilon W)$
(as in the proof of Lemma~\ref{lem:identityJ}),
\[
D_{J(B)}\,\omega(U,V)=D_{(P_d,0)}\,\omega(U,V)+D_{(0,B\circ Y-[W,Y])}\,\omega(U,V)-\omega([W,U],V)-\omega(U,[W,V]).
\]
$D_{(P_d,0)}=\sum_pB_{pp}x_p\partial_{x_p}$ and the last two terms keep the degree in $y$; in the direction $B\circ Y-[W,Y]$ the off-diagonal
entries act by $\partial/\partial Z$ (they keep or raise the degree), and the diagonal entry $t$ is $B_{tt}y_t$ plus its part of degree $0$ in $y$,
$\frac12\sum_r(B_{tr}Z_{rt}+Z_{tr}B_{rt})-[W,Z]_{tt}=(v_B)_t$ (the coefficient of $B_{tr}Z_{rt}$ is $\frac12-\frac12(x_t+x_r)\theta_{tr}=x_t\theta_{rt}$, that
of $B_{rt}Z_{tr}$ is $\frac12+\frac12(x_r+x_t)\theta_{rt}=x_t\theta_{rt}$). So $D_{J(B)}$ lowers the degree by at most $1$, and only through
$\sum_t(v_B)_t\,\partial/\partial y_t$. Hence $[\mathcal{J}(\varphi)]_j=0$ for $j<k-3$, and $[\mathcal{J}(\varphi)]_{k-3}$ comes from
$\sum_t(v_{B_i})_t\,\partial/\partial y_t$ applied to $\omega_{[k-2]}(\hat B_i)$, where $\partial/\partial y_t$ acts on $\mathsf{C}$ only and gives
$\mathsf{T}(e_t,\cdot,\cdot)$; the alternation over $i$ is the cyclic sum, as $\omega_{[k-2]}$ is antisymmetric. This is (a). (b) By (a),
$[\mathcal{J}(\varphi)]_{k-3}=\kappa[\mathcal{Z}(\varphi)]_{k-3}=0$.
\end{proof}

\begin{lemma}\label{lem:tensorS}
Let $n\ge3$, $x\in\mathbb{C}^n$ with distinct coordinates, and $\mathsf{T}$ a symmetric $3$-tensor on $\mathbb{C}^n$ with $\mathsf{T}(\mathbf{1},\cdot,\cdot)=0$,
$\mathsf{T}(x,\cdot,\cdot)=0$ and
\[
(x_r-x_q)\,\mathsf{T}_{lqr}=(x_l-x_q)\,\mathsf{T}_{llq}-(x_l-x_r)\,\mathsf{T}_{llr}\qquad\text{for all distinct }l,q,r.\tag{L}
\]
Then $\mathsf{T}=0$.
\end{lemma}

\begin{proof}
Fix $l$, put $S(u,v):=\mathsf{T}(u,v,e_l)$ and $\sigma_q:=(x_l-x_q)S(e_l,e_q)$ for $q\ne l$. (L) reads $(x_r-x_q)S(e_q,e_r)=\sigma_q-\sigma_r$ ($q,r,l$
distinct). For $q\ne l$, $S(x,e_q)-x_qS(\mathbf{1},e_q)=0$ gives $\sum_s(x_s-x_q)S(e_s,e_q)=0$, that is $\sigma_q+\sum_{r\notin\{l,q\}}(\sigma_q-\sigma_r)=0$,
or $n\sigma_q=\sum_{r\ne l}\sigma_r$. So all $\sigma_q$ ($q\ne l$) are equal, to $c$ say, and $nc=(n-1)c$ gives $c=0$. Hence $S(e_l,e_q)=0$ ($q\ne l$),
and $S(e_q,e_r)=0$ ($q\ne r$, both $\ne l$) by (L). Then $S(\mathbf{1},e_q)=0$ gives $S(e_q,e_q)=0$ ($q\ne l$), and $S(\mathbf{1},e_l)=0$ gives
$S(e_l,e_l)=0$. So $\mathsf{T}(\cdot,\cdot,e_l)=0$ for every $l$.
\end{proof}

\begin{theorem}[eigen order]\label{thm:EO}
Let $n\ge3$, and $a$, $b$, $\kappa$ arbitrary ($\kappa=(d-2)/n$, that is $\lambda=0$ in Corollary~\ref{cor:pencil}(a), included). Every eigenvector
$\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ of the pencil has $y$-order at most $2$.
\end{theorem}

\begin{proof}
Let $\varphi$ be an eigenvector of $y$-order $k\ge3$, and $\mathsf{T}$ as in Lemma~\ref{lem:PJ}. Take $u=e_l$, $B_i=e_l\eta_i^T$. Then
$(B_i)_{pq}=\delta_{pl}(\eta_i)_q$, $(B_i)_d=(\eta_i)_le_l$ and $v_{B}=\sum_{r\ne l}\eta_rZ_{rl}\theta_{rl}(x_le_l-x_re_r)$ for $B=e_l\eta^T$, so
Lemma~\ref{lem:PJ} gives
\[
0=[\mathcal{J}(\varphi)]_{k-3}=-\sum_{r\ne l}\sum_{q\ne l}\theta_{rl}\theta_{lq}Z_{rl}Z_{ql}\,\mathsf{T}(x_le_l-x_re_r,\Delta_{lq},e_l)\,
(e_r\wedge e_q\wedge e_l)(\eta_1,\eta_2,\eta_3),
\]
with $(e_r\wedge e_q\wedge e_l)(\eta_1,\eta_2,\eta_3):=\det[(\eta_i)_r,(\eta_i)_q,(\eta_i)_l]_{i=1,2,3}$. For distinct $r,q\ne l$, using
$\theta_{ql}\theta_{lr}=\theta_{lq}\theta_{rl}$, the coefficient of $e_r\wedge e_q\wedge e_l$ is
$-\theta_{rl}\theta_{lq}Z_{rl}Z_{ql}[\mathsf{T}(x_le_l-x_re_r,\Delta_{lq},e_l)-\mathsf{T}(x_le_l-x_qe_q,\Delta_{lr},e_l)]$, and it is $0$, as these
$3$-forms in $\eta$ are linearly independent. The factor $\theta_{rl}\theta_{lq}Z_{rl}Z_{ql}$ is not $0$ in the domain $\mathbb{C}[x,\theta,y,Z]$, so the bracket
is $0$; expanded with $\mathsf{T}$ symmetric, this is (L) of Lemma~\ref{lem:tensorS}, at every $(x,y,Z)$. The relations
$\sum_s\partial\Phi/\partial y_s=0$ (the invariance under $Y\mapsto Y+cI$) and $\sum_sx_s\partial\Phi/\partial y_s=0$ (from $\mathcal{E}\varphi=0$, as in the
proof of Lemma~\ref{lem:Bthreeshape}; neither uses $b$) have the lowest parts $\sum_s\partial\Phi_k/\partial y_s=0$ and $\sum_sx_s\partial\Phi_k/\partial y_s=0$;
two more $y$-derivatives give $\mathsf{T}(\mathbf{1},\cdot,\cdot)=0$ and $\mathsf{T}(x,\cdot,\cdot)=0$. These three hold pointwise in $(x,y,Z)$, so
Lemma~\ref{lem:tensorS} gives $\mathsf{T}=0$. As $\Phi_k$ is homogeneous of degree $k\ge3$ in $y$, $\Phi_k=0$, against the choice of $k$.
\end{proof}

\begin{remark}\label{rem:EO}
(1) (What is used.) Lemma~\ref{lem:PJ} (\eqref{eq:Bthreebeta} with step~(0) of the proof of Lemma~\ref{lem:order}, and the conjugation covariance of
$\omega$), the corners with $u=e_l$ only, the invariance under $Y\mapsto Y+cI$, $\mathcal{E}\varphi=0$ and $n\ge3$. Not used: the value of $\kappa$, the
bidegree, the invariance under $X\mapsto X+cI$, and the corners with traceless arguments or with support at least $2$.

(2) (Scope.) At $b=3$, $\Phi_2=0$ by the torus weight (there is no term $y_sy_tZ_{pq}$, Lemma~\ref{lem:Bthreeshape}), so an eigenvector there has
$y$-order $0$ or $1$. So, for the eigenvalue $\kappa=n$ in a layer $\tau_3=b$, only the $y$-orders $0$, $1$, $2$ remain to be excluded, each with
$\kappa=n$ explicit; nothing about these is claimed here. Theorem~\ref{thm:EO} changes nothing in Theorem~\ref{thm:zinj}, where
Lemma~\ref{lem:order} already gives $y$-order at most $1$.

(3) (Computations, supporting; not used.) Two independent exact programs find that the linear system of Lemma~\ref{lem:tensorS} has only the
solution $0$ ($n=3,4,5$, and $n=3,\dots,7$); each hypothesis is needed: without $\mathsf{T}(\mathbf{1},\cdot,\cdot)=0$ or without
$\mathsf{T}(x,\cdot,\cdot)=0$ the solution space has dimension $n-1$, and without (L) dimension $\binom n3$ ($n=3,\dots,7$). A third program compares the formula of
Lemma~\ref{lem:PJ}(a) with $\mathcal{J}$ computed from the definitions ($n=3,4,5$, $y$-order $3$ and $4$, general and support-$1$ corners, also on
functions that are not eigenvectors).
\end{remark}

\subsection{No pencil eigenvector of $y$-order $2$ in the layers $4\le b\le n+3$}\label{subsec:YOtwo}
We keep the setting of Subsection~\ref{subsec:EO}. By Theorem~\ref{thm:EO} an eigenvector has $y$-order $0$, $1$ or $2$; here we exclude
$y$-order $2$ for $4\le b\le n+2$ ($n\ge4$) and for $b=n+3$ ($n\ge5$), for every $a$ and every $\kappa$. A layer $b=\tau_3$ of
$K_{B(n,2)}$ ($\tau\vdash n^2$) occurs only for $3b\le n^2$, so for $n=4,5$ this covers every layer $b\ge4$ that occurs. For $l\ne r$ put
\[
R_{lr}:=\sum_{c\notin\{l,r\}}Z_{rc}\frac{\partial}{\partial Z_{lc}},\qquad L_{lr}:=\sum_{c\notin\{l,r\}}Z_{cl}\frac{\partial}{\partial Z_{cr}};
\]
they neither create nor remove the variable $Z_{rl}$. For $\varphi$ of $y$-order $2$ let $\mathsf{G}$ be the $y$-Hessian of $\Phi_2$ (it does not depend
on $y$) and $\mathsf{T}$ the third $y$-derivatives of $\Phi_3$ (they do not depend on $y$ either), and put $a_r:=x_le_l-x_re_r$ and
\[
\begin{aligned}
\Psi_l(r;q)&:=(x_r-x_l)\,L_{lr}\mathsf{G}_{ll}+(x_q-x_r)\,L_{lr}\mathsf{G}_{lq}+(x_l-x_q)\,R_{lr}\mathsf{G}_{lq},\\
D_l(r,q)&:=\mathsf{T}(e_l,\Delta_{lq},a_r)-\mathsf{T}(e_l,\Delta_{lr},a_q).
\end{aligned}
\]

\begin{lemma}[the support-$1$ rows at $y$-order $2$]\label{lem:YOrows}
Let $\varphi\in\mathcal{F}_{(a,b)}(n)$ have $y$-order $2$ (only the conjugation invariance is used). At every base point, the part of degree $0$ in $y$ of
$\mathcal{Z}(\varphi)$ vanishes at every corner with $u=e_l$, and for distinct $l,q,r$ the coefficient of $e_r\wedge e_q\wedge e_l$ in
$[\mathcal{J}(\varphi)]_0$ at $u=e_l$ is $\theta_{lr}\theta_{lq}\,[-Z_{ql}\Psi_l(r;q)+Z_{rl}\Psi_l(q;r)+Z_{rl}Z_{ql}D_l(r,q)]$.
\end{lemma}

\begin{proof}
By step~(0) of the proof of Lemma~\ref{lem:order}, $\omega$ has no part of negative degree in $y$, and
$\omega_{[0]}(U,V)=-\sum_{p\ne q}\theta_{pq}Z_{qp}[U_{pq}\mathsf{G}(\Delta_{pq},V_d)-V_{pq}\mathsf{G}(\Delta_{pq},U_d)]$. At $U=e_l\eta^T$, $V=e_l\eta'^T$ this is
$-\sum_{q\ne l}g_q\,(e_q\wedge e_l)(\eta,\eta')$ with $g_q:=\theta_{lq}Z_{ql}\mathsf{G}(\Delta_{lq},e_l)$, so $[\mathcal{Z}(\varphi)]_0=e_l\wedge\omega_{[0]}^{(l)}=0$.
For $[\mathcal{J}(\varphi)]_0$ decompose $D_{J(B)}$, $B=e_l\eta^T$, as in the proof of Lemma~\ref{lem:PJ}. The parts with the factor $\eta_l$ form $\eta_lD_{J(E_{ll})}$,
which keeps the degree and, after the alternation, acts on $e_l\wedge\omega^{(l)}_{[0]}=0$. The bracket terms are $\eta'_l\omega_{[0]}(W,V)+\eta''_l\omega_{[0]}(U,W)$
with $W=e_lw^T$, $w_l=0$; both equal $\mp\eta'_l\eta''_l\sum_qg_qw_q$, so they cancel. The terms $\theta_{lr}\eta_r(x_ry_l-x_ly_r)\,\partial/\partial Z_{lr}$ raise the
degree and act on $\omega_{[-1]}=0$. What remains is $\sum_{r\ne l}\eta_r\bigl[\theta_{lr}(x_rL_{lr}-x_lR_{lr})+Z_{rl}\theta_{rl}\,a_r\cdot\partial_y\bigr]$, the first part
acting on $\omega_{[0]}$ and the second on $\omega_{[1]}$. From \eqref{eq:Bthreebeta} (with $\Phi_1=0$), for $s,t\ne l$,
\[
\begin{aligned}
\omega_{[1]}(E_{ls},E_{lt})&=-\theta_{ls}Z_{sl}\partial_{Z_{lt}}\mathsf{G}(\Delta_{ls},y)+\theta_{lt}Z_{tl}\partial_{Z_{ls}}\mathsf{G}(\Delta_{lt},y),\\
\omega_{[1]}(E_{ll},E_{lt})&=\theta_{lt}\bigl[(R_{lt}-L_{lt})(\mathsf{G}y)_l+Z_{tl}\mathsf{T}(e_l,\Delta_{lt},y)\bigr].
\end{aligned}
\]
Collecting the coefficient of $e_r\wedge e_q\wedge e_l$ gives $\theta_{lr}\theta_{lq}[X(r,q)-X(q,r)]$ with
$X(r,q)=-Z_{ql}(x_rL_{lr}-x_lR_{lr})\mathsf{G}(\Delta_{lq},e_l)+Z_{rl}(R_{lq}-L_{lq})(\mathsf{G}a_r)_l+Z_{rl}Z_{ql}\mathsf{T}(e_l,\Delta_{lq},a_r)$, and regrouping
(with $\mathsf{G}(\Delta_{lq},e_l)=\mathsf{G}_{ll}-\mathsf{G}_{lq}$, $\mathsf{G}$ being symmetric) gives the stated form.
\end{proof}

\begin{lemma}[the split]\label{lem:YOsplit}
Let $\varphi$ be an eigenvector of $y$-order $2$ and fix $x$ with distinct entries. Then the entries of $\mathsf{G}$ are balanced polynomials in $Z$,
homogeneous of degree $D:=b-2$; $\mathsf{G}$ is symmetric, $\mathsf{G}\mathbf{1}=\mathsf{G}x=0$, $\mathsf{T}(\mathbf{1},\cdot,\cdot)=\mathsf{T}(x,\cdot,\cdot)=0$; and for every
apex $l$ and all distinct $r,q\ne l$:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $Z_{rl}$ divides $\Psi_l(r;q)$; equivalently, $\Psi_l(r;q)$ computed from $\mathsf{G}|_{Z_{rl}=0}$ is $0$;
\item $\Psi_l(r;q)/Z_{rl}-\Psi_l(q;r)/Z_{ql}=D_l(r,q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
$\Phi$ is homogeneous of degree $b$ in $Y=Z+\operatorname{diag}(y)$, and invariant under the diagonal torus, which fixes $y$; so the entries of
$\mathsf{G}$ are balanced of degree $b-2$. The traces come from the invariance under $Y\mapsto Y+cI$ and from $\mathcal{E}\varphi=0$, as in the proof
of Theorem~\ref{thm:EO}. By Lemma~\ref{lem:YOrows}, $\kappa\mathcal{Z}=\mathcal{J}$ gives $Z_{ql}\Psi_l(r;q)-Z_{rl}\Psi_l(q;r)=Z_{rl}Z_{ql}D_l(r,q)$. In
$\mathbb{C}[Z]$ the variables $Z_{rl}$, $Z_{ql}$ are distinct primes, so this is equivalent to (i) for $(r;q)$ and $(q;r)$ together with (ii); as
$L_{lr}$, $R_{lr}$ neither create nor remove $Z_{rl}$, (i) is the stated condition on $\mathsf{G}|_{Z_{rl}=0}$.
\end{proof}

In the rest of this subsection $x$ is fixed with distinct entries, and $\mathsf{G}$ is any symmetric $n\times n$ matrix whose entries are balanced
polynomials of degree $D$ in $Z$, with $\mathsf{G}\mathbf{1}=\mathsf{G}x=0$ and (i) at every apex; we call these the hypotheses (H$_D$).
\emph{Notation.} A monomial $m$ in the off-diagonal $Z_{uv}$ is a directed multigraph on $[n]$ without loops ($k_{uv}(m)$ edges $u\to v$);
\emph{balanced} means in-degree $=$ out-degree $=:d_v(m)$ at every $v$; $\operatorname{supp}(m)$ is the set of $v$ with $d_v(m)>0$, and a vertex of
degree $1$ is \emph{single}. $\mathsf{G}_{lq}[m]$ is the coefficient of $m$ in $\mathsf{G}_{lq}$, and $\operatorname{row}_l(m):=(\mathsf{G}_{lq}[m])_q$;
it lies in $U:=\{w:\sum_qw_q=\sum_qx_qw_q=0\}$. Put $N:=n-1$. For $f\notin\operatorname{supp}(m)$ and a single $v$, $m[v\to f]$ is $m$ with $v$
renamed $f$. If $m$ misses exactly one vertex $p$, put $h^m:=\operatorname{row}_p(m)$ and $\alpha(m):=\mathsf{G}_{pp}[m]$.

\begin{lemma}[Lemma T]\label{lem:YOT}
Assume (H$_D$) at the apex $l$ (and the traces of row $l$). Fix $f\ne l$ and a monomial $\mu$ without $Z_{fl}$. Its $L_{lf}$-preimages are the $m$
in which one edge $c\to f$ ($c\notin\{l,f\}$) becomes $c\to l$, with coefficients $k_m:=k_{cf}(m)$; its $R_{lf}$-preimages are the $m'$ in which one
edge $l\to c$ ($c\notin\{l,f\}$) becomes $f\to c$, with coefficients $k'_{m'}:=k_{lc}(m')$. For $w\in U$ put
\[
(T^{(l)}_fw)_q:=\frac{(x_q-x_f)w_q+(x_f-x_l)w_l}{x_q-x_l}\ (q\notin\{l,f\}),\qquad (T^{(l)}_fw)_f:=-Nw_l,
\]
and $(T^{(l)}_fw)_l:=-\sum_{q\ne l}(T^{(l)}_fw)_q$.
Then $T^{(l)}_f$ maps $U$ injectively to $U$, and (i) at $(l,f)$ at the target $\mu$ is equivalent to
$\sum_{m'}k'_{m'}\operatorname{row}_l(m')=T^{(l)}_f\sum_mk_m\operatorname{row}_l(m)$. Two consequences:
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item (transfer) if $d_l(m)\ge1$, $f\notin\operatorname{supp}(m)$, $f\ne l$, and $l\to e$ is an edge of $m$, then
$k_{le}(m)\operatorname{row}_l(m)=T^{(l)}_f\sum_c\operatorname{row}_l(m_c)$, over the distinct in-neighbours $c$ of $l$, with $m_c$ the monomial $m$
with $(c\to l,\ l\to e)$ replaced by $(c\to f,\ f\to e)$; if $d_l(m)=1$, $\operatorname{row}_l(m)=T^{(l)}_f\operatorname{row}_l(m[l\to f])$;
\item ($l$-avoiding system) if $l\notin\operatorname{supp}(m)$, $f\notin\operatorname{supp}(m)+l$ and $c\to r$ is an edge of $m$, then
$\sum_eT^{(l)}_f\operatorname{row}_l(m_e)=k_{cr}(m)\,T^{(l)}_r\operatorname{row}_l(m)$, over the distinct out-neighbours $e$ of $r$, with $m_e$ the monomial
$m$ with one $c\to r$ and one $r\to e$ replaced by $c\to f\to e$. Its $f$-component reads $k_{cr}(m)\,L^{(f)}_m(x_r)=-N\sum_e\mathsf{G}_{ll}[m_e]$, where
$L^{(f)}_m(t):=[(x_f-t)\mathsf{G}_{lf}[m]+(t-x_l)\mathsf{G}_{ll}[m]]/(x_f-x_l)$; for single $r$, $L^{(f)}_m(x_r)=-N\mathsf{G}_{ll}[m[r\to f]]$.
\end{enumerate}
\end{lemma}

\begin{proof}
With $\mathsf{G}_{ql}=\mathsf{G}_{lq}$, the coefficient of $\mu$ in $\Psi_l(f;q)$ is $(x_f-x_l)v_l+(x_q-x_f)v_q-(x_q-x_l)w_q$, with $v:=\sum k_m\operatorname{row}_l(m)$,
$w:=\sum k'_{m'}\operatorname{row}_l(m')$ (both in $U$). So (i) gives the $q$-components of $w=T_fv$ for $q\notin\{l,f\}$; summing them over $q$ with
the traces of $v$ and $w$ gives $w_f=-Nv_l$, and $w_l$ is fixed by $\sum_qw_q=0$. $T_fv\in U$ by the same computation; $T_fv=0$ gives $v_l=0$
(component $f$), then $v_q=0$ ($q\notin\{l,f\}$), then $v_f=0$. (a) is the target $\mu:=m$ with one $l\to e$ replaced by $f\to e$: its only
$R_{lf}$-preimage is $m$, its $L_{lf}$-preimages are the $m_c$, with coefficient $1$. (b) is (i) at $(l,r)$ at the target $\mu:=m$ with one
$c\to r$ replaced by $c\to l$: its only $L_{lr}$-preimage is $m$ (coefficient $k_{cr}(m)$), its $R_{lr}$-preimages $\mu_e$ have $d_l=1$, and
$\operatorname{row}_l(\mu_e)=T_f\operatorname{row}_l(m_e)$ by (a). The $f$-component uses $(T_fw)_f=-Nw_l$.
\end{proof}

\begin{theorem}[$b\le n+1$]\label{thm:YOsmall}
Let $n\ge4$ and $2\le D\le n-1$. Then (H$_D$) forces $\mathsf{G}=0$.
\end{theorem}

\begin{proof}
Fix an apex $l$; a vertex $f$ is \emph{free} for $m$ if $f\notin\operatorname{supp}(m)+l$; $\operatorname{def}(m):=D-|\operatorname{supp}(m)|$.

(1) \emph{Hexagon.} If $m$ avoids $l$, $f$ is free and $r,u$ are single in $m$, then $\mathsf{G}_{ll}[m]=0$. Rename around $(f,r,u)$:
$m_0:=m$, $m_{i+1}:=m_i[p_{i+1}\to p_i]$ with free vertices $p_i=f,r,u,f,r,u$; then $m_6=m_0$. With $y_i:=\mathsf{G}_{ll}[m_i]$ and
$L_i:=L^{(p_i)}_{m_i}$, $L_i(x_{p_i})=y_i$ by definition, and Lemma~\ref{lem:YOT}(b) gives $L_i(x_{p_{i\pm1}})=-Ny_{i\pm1}$; collinearity of these three points reads
$z_i=N(z_{i-1}+z_{i+1})$ with $z_i:=y_is_{p_i}$, $s_f:=x_r-x_u$, $s_r:=x_u-x_f$, $s_u:=x_f-x_r$ ($i\in\mathbb{Z}/6$). The circulant has
eigenvalues $1-2N\cos(\pi j/3)\in\{1\pm N,1\pm2N\}$, all nonzero: $y=0$.

(2) \emph{One apex.} If $D\le n-2$, then $\mathsf{G}_{ll}[m]=0$ for every $l$-avoiding $m$; if $D=n-1$ ($n\ge5$), for those with
$|\operatorname{supp}(m)|\le n-2$. Such $m$ have a free vertex; induct on $\operatorname{def}(m)$: with two single vertices use (1); otherwise there
are two vertices of degree $\ge2$ (if there were at most one, then $|\operatorname{supp}(m)|\le2$ and $m=(Z_{ru}Z_{ur})^k$, which has two
single vertices if $k=1$ and two of degree $\ge2$ if $k\ge2$), and Lemma~\ref{lem:YOT}(b) at both, with the induction hypothesis for the $m_e$
($\operatorname{def}(m_e)=\operatorname{def}(m)-1$), gives $L^{(f)}_m(x_r)=0$ at two points, so $L^{(f)}_m=0$ and $\mathsf{G}_{ll}[m]=L^{(f)}_m(x_f)=0$.
For $D=n-1$, $\operatorname{def}(m)=1$ is the hexagon case and otherwise $|\operatorname{supp}(m_e)|\le n-2$.

(3) For these $m$, the components of $\operatorname{row}_l(m)$ at free vertices vanish ($L^{(f)}_m(x_r)=0$ at one more point, by (b) at a single
$r$, as $m[r\to f]$ has the support size of $m$, or, if $m$ has no single vertex, at a vertex $r$ of degree $\ge2$: then
$|\operatorname{supp}(m)|\le D/2$, so $|\operatorname{supp}(m_e)|\le n-2$ also for $D=n-1$), and at single $q$: $\mathsf{G}_{lq}[m]=\mathsf{G}_{ql}[m]=-N\mathsf{G}_{qq}[m[q\to l]]=0$, by (a) at the apex $q$ and (2) there.

(4) $D\le n-2$. For $l$-avoiding $m$, (2)--(3) leave only components at vertices of degree $\ge2$; if $\operatorname{def}(m)=0$ there are none, and
otherwise (b) at a vertex of degree $\ge2$ and induction on $\operatorname{def}$ give $\operatorname{row}_l(m)=0$ ($T_r$ is injective). For $m$ containing
$l$, $|\operatorname{supp}(m)|<n$ gives a vertex $f\notin\operatorname{supp}(m)$, and (a) with induction on $d_l(m)$ gives $\operatorname{row}_l(m)=0$.

(5) $D=n-1$, $n\ge5$. Rows at $l$-avoiding $m$ with $|\operatorname{supp}(m)|\le n-2$ vanish as in (4) (if $\operatorname{def}(m)=1$, the $1$-trace kills
the last component). The other $l$-avoiding monomials are $Z_\pi:=\prod_{v\ne l}Z_{v\pi(v)}$, $\pi$ fixed-point-free on $W:=[n]-l$. For $f\ne r$ in $W$
with $\pi(f)\ne r$, $\pi(r)\ne f$, (b) at the monomial "$\pi$ with $f$ merged into $r$" gives $\operatorname{row}_l(Z_{\pi\circ(f\,r)})=-\operatorname{row}_l(Z_\pi)$;
these moves connect all fixed-point-free $\pi$ ($|W|\ge4$: a move at $f,r$ in different cycles merges them; on a $|W|$-cycle a split followed
by a merge exchanges two cyclically adjacent entries), so the $l$-avoiding part of row $l$ is $\det(Z_W)u_l$, $u_l\in U$. At the apex $q\ne l$,
(a) with $f:=l$, the symmetry, and $\sgn(\pi[q\to l])=\sgn(\pi)$ give $(u_l)_q=-N\delta_q$, $\delta_q:=(u_q)_q$; the $1$-trace of $u_l$ gives $\delta_l=N\sum_{q\ne l}\delta_q$ for every $l$, so all
$\delta_q$ are equal and $\delta=N^2\delta$: $u_l=0$. Monomials containing $l$ follow by (a) as in (4).

(6) $(n,D)=(4,3)$. Every monomial is a directed $3$-cycle and misses exactly one vertex $v$. For a cycle $C'$ missing $v$ and $l\ne v$, the
cycle $C:=C'[l\to v]$ has the other orientation class (of the four oriented faces of the simplex $[4]$), and (a) at the apex $l$ with symmetry gives
$\mathsf{G}_{vl}[C']=-3\alpha(C)$. The two traces of $h^{C'}$ give $\delta_X(v)=3\sum_{l\ne v}\delta_Y(l)$ and $x_v\delta_X(v)=3\sum_{l\ne v}x_l\delta_Y(l)$, with
$\delta_X(v),\delta_Y(v)$ the values of $\alpha$ on the two cycles missing $v$; at the four distinct $x_v$ this forces $\delta_X=-3\delta_Y$, and
likewise $\delta_Y=-3\delta_X$, so $\delta=9\delta=0$. So every missing-vertex row vanishes, and (a) gives every row.
\end{proof}

\begin{theorem}[$b=n+2$]\label{thm:YOn}
Let $n\ge4$ and $D=n$. (A) (H$_n$) forces $\mathsf{G}=\det(Z)\,\mathsf{G}_0$ with $\mathsf{G}_0$ a constant symmetric matrix, $\mathsf{G}_0\mathbf{1}=\mathsf{G}_0x=0$.
(B) If moreover (ii) holds at every apex, with $\mathsf{T}$ a symmetric $3$-tensor of polynomials in $Z$ and
$\mathsf{T}(\mathbf{1},\cdot,\cdot)=\mathsf{T}(x,\cdot,\cdot)=0$, then $\mathsf{G}_0=0$.
\end{theorem}

\begin{proof}
(A) A balanced $m$ of degree $n$ has full support (class F: $m=Z_\pi$, $\pi$ fixed-point-free on $[n]$), or misses one vertex $p$ and has one
vertex $r$ of degree $2$ (class S), or $|\operatorname{supp}(m)|\le n-2$ (class L).

\emph{Integrality.} If $B$ is an integer matrix, $N\ge2$ and $\beta=NB\beta$, then $\beta=0$ ($1/N$ is not an algebraic integer).

\emph{S.} For $m\in$ S and a single $q$, (a) at the apex $q$ and symmetry give $h^m_q=-N\alpha(m[q\to p])$, with $m[q\to p]\in$ S missing $q$, with
the same $r$. The two traces of $h^m$ eliminate $h^m_r$: $(x_r-x_p)\alpha(m)=N\sum_q(x_r-x_q)\alpha(m[q\to p])$. On the finite set of the $m\in$ S
with a fixed $r$, $\beta(m):=(x_r-x_p)\alpha(m)$ satisfies $\beta=NB\beta$ with $B$ the $0/1$ matrix of $m\mapsto\sum_q[m[q\to p]]$; so $\alpha=0$,
$h^m=0$, rows of singles vanish by (a), and row $r$ by symmetry and its $1$-trace.

\emph{L.} For $l$-avoiding $m\in$ L there are a free vertex and a vertex of degree $\ge2$, and (b) with downward induction on
$|\operatorname{supp}(m)|$ (base: S) gives $\operatorname{row}_l(m)=0$; then (a) with induction on $d_l(m)$ gives the $m$ containing $l$.

\emph{F.} Fix $l$; let $r\ne l$ with $\pi(l)\ne r$, $\pi(r)\ne l$. Lemma~\ref{lem:YOT} at $(l,r)$ at the target "$l\to\pi(l)$ replaced by
$r\to\pi(l)$" has the $R$-preimages $Z_\pi$, $Z_{\pi(l\,r)}$ and one $L$-preimage in S; at the target "$\pi^{-1}(r)\to r$ replaced by
$\pi^{-1}(r)\to l$" it has the $L$-preimages $Z_\pi$, $Z_{(l\,r)\pi}$ and one $R$-preimage in S. So
$\operatorname{row}_l(Z_{\pi(l\,r)})=\operatorname{row}_l(Z_{(l\,r)\pi})=-\operatorname{row}_l(Z_\pi)$. For $n\ge4$ these moves connect all fixed-point-free $\pi$:
right moves merge two cycles (so every $\pi$ is joined to an $n$-cycle with the same $\pi^{-1}(l)$), split-and-merge pairs rotate and swap
positions on $n$-cycles, and left moves change $\pi^{-1}(l)$. So $\operatorname{row}_l=\det(Z)u_l$, and symmetry and the traces give
$\mathsf{G}=\det(Z)\mathsf{G}_0$.

(B) By Jacobi, $L_{lr}\det(Z)=-Z_{rl}M_r$ and $R_{lr}\det(Z)=-Z_{rl}M_l$ ($M_a$ the principal minor without $a$). So, with
$h_l(a,q):=(x_a-x_l)(\mathsf{G}_0)_{ll}+(x_q-x_a)(\mathsf{G}_0)_{lq}$, (ii) becomes
\[
D_l(r,q)=-h_l(r,q)M_r+h_l(q,r)M_q+c_l(r,q)M_l,\qquad c_l(r,q):=(x_l-x_r)(\mathsf{G}_0)_{lr}-(x_l-x_q)(\mathsf{G}_0)_{lq}.
\]
Fix $a$ and one monomial $\mu=Z_\pi$ of $M_a$; $M_a$, $M_b$ ($a\ne b$) share no monomial. Let $\tau$ be the coefficient tensor of $\mu$ in
$\mathsf{T}$ (constant, symmetric, traces $0$). At an apex $l\ne a$ the $\mu$-coefficient of the identity is
$(x_r-x_q)\tau_{lqr}+(x_q-x_l)\tau_{llq}+(x_l-x_r)\tau_{llr}=\sgn(\pi)d_l(r,q)$, with $d_l(a,q)=-h_l(a,q)=-d_l(q,a)$ and $d_l(r,q)=0$ if
$a\notin\{r,q\}$. The traces of $\tau$ determine $\sigma_q:=(x_l-x_q)\tau_{llq}$, and for distinct $q,r\notin\{l,a\}$:
$\tau_{lqr}=\sgn(\pi)[(x_q-x_a)(\mathsf{G}_0)_{lq}-(x_r-x_a)(\mathsf{G}_0)_{lr}]/(n(x_r-x_q))$. Comparing apexes $l$ and $q$ (a fourth vertex $a$ exists as
$n\ge4$) gives $(x_r-x_a)[\omega_{lq}+\omega_{qr}+\omega_{rl}]=0$ with $\omega_{bc}:=(x_c-x_b)(\mathsf{G}_0)_{bc}$; so $\omega$ is a gradient, and the traces
make it $0$: $\mathsf{G}_0=0$.
\end{proof}

\begin{theorem}[$b=n+3$]\label{thm:YOnone}
Let $n\ge5$ and $D=n+1$. Then (H$_{n+1}$) forces $\mathsf{G}=0$.
\end{theorem}

\begin{proof}
Classes: full support (F$_w$: one vertex $w$ of degree $2$); support $n-1$ with missing $p$ and either one vertex of degree $3$ (S$^3$) or two
vertices $r,u$ of degree $2$ (S$^{22}$); support $\le n-2$ (L).

\emph{S$^3$} is as S in Theorem~\ref{thm:YOn} (one non-single vertex).

\emph{Three tools on S$^{22}$} ($s$ misses $p$). REN: $h^s_q=-N\alpha(s[q\to p])$ for single $q$, as before. SWAP: $\alpha(s)=\alpha(s^{(pr)})$ for $r$ of
degree $2$, $s^{(pr)}$ the monomial $s$ with the labels $p,r$ exchanged, in every configuration: split $r$ into singles $p$ ($c\to p\to e$) and $r$; Lemma~\ref{lem:YOT}
at $(p,r)$ (target "$p\to e$ replaced by $r\to e$") and at $(r,p)$ (target "$r\to e'$ replaced by $p\to e'$") have the same $R$-preimages and the
$L$-preimages $s$, $s^{(pr)}$ with the same coefficient $k\in\{1,2\}$; the $r$- and $p$-components and $\mathsf{G}_{pr}=\mathsf{G}_{rp}$ give $-Nk\alpha(s)=-Nk\alpha(s^{(pr)})$.
(Sym2): for singles $q,q'$, $\mathsf{G}_{qq'}[s]=\mathsf{G}_{q'q}[s]$ with $\operatorname{row}_q(s)=T^{(q)}_ph^{s[q\to p]}$ and REN inside reads
\[
\begin{aligned}
&-N(x_{q'}-x_p)\,\alpha(s[q\to p][q'\to q])+(x_p-x_q)\,\alpha(s[q\to p])\\
&\qquad=N(x_q-x_p)\,\alpha(s[q'\to p][q\to q'])-(x_p-x_{q'})\,\alpha(s[q'\to p]).
\end{aligned}
\]
By SWAP at both vertices of degree $2$, $\alpha$ depends, on a fixed shape (the unlabelled multigraph with its positions), only on the labels at
the single positions; for two single positions write $F(i,j)$. (Sym2) for $(p;a,b)$, its $(a,b)\leftrightarrow(b,a)$ sum and difference give
(\emph{pair lemma}) $F(i,j)=c\,(x_j-x_i)$ on the five labels not used at the other single positions ($N\pm1\ne0$; four labels besides $p$).
For $n\ge6$, three single positions force $c=0$ (by the pair lemma for $(P_1,P_2)$ and for $(P_1,P_3)$,
$F=c_{12}(x_j-x_i)=c_{13}(x_k-x_i)$ as affine functions of $x_i$ at four values, so $c_{12}=c_{13}$ and $c_{12}(x_j-x_k)=0$). For $n=5$ (two
single positions $A,B$; support $\{r,u,a,b\}$) a short case analysis on the neighbours of $A$, $B$ gives the shapes
$r\to a\to u$, $u\to b\to r$, $r\leftrightarrow u$; $r\to a\to u$, $r\to b\to u$, $(u\to r)^2$; $r\leftrightarrow a$, $u\leftrightarrow b$, $r\leftrightarrow u$;
$a\leftrightarrow b$, $(r\to u)^2$, $(u\to r)^2$; and B2: $r\to a\to b\to u$, $r\to u$, $(u\to r)^2$. The first four have an automorphism exchanging
$A$ and $B$, so $F(a,b)=F(b,a)$ and $c=0$. For B2, Lemma~\ref{lem:YOT} at three targets (both in-edges of $r$ come from $u$) gives
$\operatorname{row}_r(s)=(T^{(r)}_p)^2h^{s^{(pr)}}$; its $p$-component $h^s_r=-N(T^{(r)}_ph^{s^{(pr)}})_r$, computed from $F$ by REN and the traces
(at $x_r=0$, allowed as the operators $T^{(l)}_f$ and the traces are invariant under $x\mapsto x-t\mathbf{1}$; with $y:=x_p$, $z:=x_u$,
$S:=1/x_a+1/x_b$), is
\[
c\,(x_b-x_a)\bigl[(2N^2+N-1)-N(N+1)yS+(N^2-3N+1)y/z\bigr]=0,
\]
i.e.\ $cE=0$ with $E=7-4yS+y/z$ at $N=4$; the same for $s^{(pu)}$ gives $cE'=0$, $E'=7-4zS+z/y$, and $zE-yE'=6(z-y)\ne0$: $c=0$.

\emph{All rows on S$^{22}$.} With $\alpha=0$: $h^s=0$ (REN and the two traces at $r,u$), rows of singles by (a), rows $r$, $u$ by symmetry and
their two traces. \emph{L} as in Theorem~\ref{thm:YOn}.

\emph{F$_w$.} For a single $l$ whose in-neighbour is $w$, let $e_2\ne l$ be the other out-target of $w$: Lemma~\ref{lem:YOT} at $(l,e_2)$, target
"$w\to e_2$ replaced by $w\to l$", has the only $L$-preimage $m$ and the only $R$-preimage $e_2$ merged into $l$, in S$^{22}$; so $\operatorname{row}_l(m)=0$.
Otherwise one in-swap (target "$w\to e$ replaced by $w\to l$", $e$ an out-target of $w$ other than the in-neighbour of $l$; the two out-targets of
$w$ are distinct) gives $\operatorname{row}_l(m)=-\operatorname{row}_l(m_1)$ with $m_1$ of the first kind. Row $w$: symmetry and the $1$-trace.
\end{proof}

\begin{corollary}\label{cor:YOtwo}
Let $n\ge4$, $a$ and $\kappa$ arbitrary, and $4\le b\le n+2$, or $b=n+3$ with $n\ge5$. No eigenvector $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ of
the pencil has $y$-order $2$; with Theorem~\ref{thm:EO}, every eigenvector there has $(\Phi_0,\Phi_1)\ne0$. For $n=4,5$ this holds in every layer
$b\ge4$ that occurs.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:YOsplit}, $\mathsf{G}$ satisfies (H$_{b-2}$), and also (ii), at every $x$ with distinct entries. Theorems~\ref{thm:YOsmall},
\ref{thm:YOn} and~\ref{thm:YOnone} give $\mathsf{G}=0$ there, so $\Phi_2=\frac12y^T\mathsf{G}y=0$ (a polynomial), against $y$-order $2$.
\end{proof}

In every layer, the following result removes all monomials of support less than $n$ from the $y$-Hessian. It needs $x$ outside a
proper Zariski-closed set, so in it $x$ is no longer fixed. For distinct $p,r$ and a monomial $s$, $s^{(pr)}$ is $s$ with the labels $p$ and $r$
exchanged, and $m!:=\prod_{u\ne v}k_{uv}(m)!$.

\begin{lemma}[multi-T]\label{lem:YOmultiT}
Assume (H$_D$). Let $s$ miss $p$, let $r\in\operatorname{supp}(s)$ and $k:=d_r(s)$. Then
\[
\operatorname{row}_p(s^{(pr)})=(T^{(p)}_r)^k\operatorname{row}_p(s),\qquad\text{equivalently}\qquad\operatorname{row}_r(s)=(T^{(r)}_p)^k\operatorname{row}_r(s^{(pr)}).
\]
\end{lemma}

\begin{proof}
Put $\tilde g(m):=m!\operatorname{row}_p(m)$. In Lemma~\ref{lem:YOT} at the apex $p$ with $f:=r$, an $L_{pr}$-preimage $m$ of a target $\mu$ (one edge
$c\to p$ of $\mu$ becomes $c\to r$) has $k_{cr}(m)\operatorname{row}_p(m)=k_{cp}(\mu)\tilde g(m)/\mu!$, and an $R_{pr}$-preimage $m'$ (one edge $r\to c$
of $\mu$ becomes $p\to c$) has $k_{pc}(m')\operatorname{row}_p(m')=k_{rc}(\mu)\tilde g(m')/\mu!$. So, for every target $\mu$ without an edge $r\to p$,
\[
\textstyle\sum_{r\to c}\tilde g(\mu\text{ with that edge replaced by }p\to c)=T^{(p)}_r\sum_{c\to p}\tilde g(\mu\text{ with that edge replaced by }c\to r),
\]
both sums over the edges of $\mu$ counted with multiplicity. Label the $k$ in-edges of $r$ in $s$ by a set $I$ and its $k$ out-edges by a set
$O$. For $A\subseteq I$ and $B\subseteq O$ let $m(A,B)$ be $s$ with the edges in $A$ redirected to end at $p$ and the edges in $B$ redirected to start
at $p$; it is balanced exactly when $|A|=|B|$, and then it is loopless and has no edge between $p$ and $r$. Put
$\Sigma_j:=\sum_{|A|=|B|=j}\tilde g(m(A,B))$ (a sum over labelled pairs). Then $\Sigma_0=s!\operatorname{row}_p(s)$ and
$\Sigma_k=s!\operatorname{row}_p(s^{(pr)})$, as $m(I,O)=s^{(pr)}$ and $(s^{(pr)})!=s!$. For $|A'|=j+1$ and $|B|=j$ ($0\le j<k$) the target $\mu:=m(A',B)$ has no edge
$r\to p$, its out-edges at $r$ are $O\setminus B$ and its in-edges at $p$ are $A'$, so the identity reads
$\sum_{b\in O\setminus B}\tilde g(m(A',B+b))=T^{(p)}_r\sum_{a\in A'}\tilde g(m(A'-a,B))$. Summing over all such $(A',B)$ gives
$(j+1)\Sigma_{j+1}=(k-j)\,T^{(p)}_r\Sigma_j$, so $\Sigma_j=\binom kj(T^{(p)}_r)^j\Sigma_0$; $j=k$ is the first form. The second form is the
first applied to $s^{(pr)}$ (which misses $r$ and has $d_p=k$) with $p$ and $r$ exchanged.
\end{proof}

\begin{theorem}[full support]\label{thm:YOfull}
Let $n\ge4$, $D\ge1$, $\Delta:=\prod_{i<j}(x_i-x_j)$ and $R:=\mathbb{Z}[x_1,\dots,x_n][1/\Delta]$. There is a nonzero $P_{n,D}\in R$, depending only
on $(n,D)$, such that at every $x$ with distinct entries and $P_{n,D}(x)\ne0$, (H$_D$) at $x$ implies $\mathsf{G}[m]=0$ for every monomial $m$ with
$|\operatorname{supp}(m)|<n$. If $\mathsf{G}$ depends polynomially on $x$ and (H$_D$) holds at every $x$ with distinct entries, then $\mathsf{G}[m]=0$
identically for every such $m$. For $D\le n-1$ one may take $P_{n,D}=1$.
\end{theorem}

\begin{proof}
For $D=1$ there is no balanced loopless monomial, and for $2\le D\le n-1$ Theorem~\ref{thm:YOsmall} gives $\mathsf{G}=0$. Let $D\ge n$, and let
$S$ be the set of balanced monomials of degree $D$ that miss exactly one vertex $p=p(s)$.

\emph{The system.} Let $s\in S$ miss $p$ and $r\ne p$; then $r\in\operatorname{supp}(s)$, $k:=d_r(s)\ge1$, and $s':=s^{(pr)}\in S$ misses $r$. By the
symmetry, Lemma~\ref{lem:YOmultiT} (second form) and $(T^{(r)}_pw)_p=-Nw_r$,
\[
h^s_r=\mathsf{G}_{pr}[s]=\mathsf{G}_{rp}[s]=\bigl((T^{(r)}_p)^k\operatorname{row}_r(s')\bigr)_p=-N\bigl((T^{(r)}_p)^{k-1}h^{s'}\bigr)_r,
\]
and $h^s_p=-\sum_{r\ne p}h^s_r$. So $H:=(h^s)_{s\in S}$ satisfies $H=N\,BH$, where the square matrix $B$ depends only on $(n,D)$ and $x$; every entry of
every $T^{(l)}_f$ is a $\mathbb{Z}$-combination of $(x_q-x_f)/(x_q-x_l)$, $(x_f-x_l)/(x_q-x_l)$ and $N$, so $B$ has entries in $R$.

\emph{Integrality.} $\det(I-NB)=\sum_{j\ge0}(-N)^je_j(B)=1+Nc$ with $c\in R$ ($e_j$ the sums of the principal $j\times j$ minors). If it were $0$, then
$1/N=-c=f/\Delta^M$ with $f\in\mathbb{Z}[x]$, so $N$ would divide every coefficient of $\Delta^M$. But $\Delta$ is, up to sign, the Vandermonde
determinant, in which $x_2x_3^2\cdots x_n^{n-1}$ has coefficient $\pm1$; so $\Delta$ is primitive, hence so is $\Delta^M$ (Gauss's lemma), and
$N=n-1\ge2$. So $P_{n,D}:=\det(I-NB)\ne0$, and where $P_{n,D}(x)\ne0$ we get $H=0$.

\emph{Support $n-1$.} Let $s\in S$ miss $p$. Then $\operatorname{row}_p(s)=h^s=0$. For $r\ne p$, Lemma~\ref{lem:YOmultiT} gives
$\operatorname{row}_r(s)=(T^{(r)}_p)^{d_r(s)}\operatorname{row}_r(s^{(pr)})$, and $\operatorname{row}_r(s^{(pr)})=h^{s^{(pr)}}=0$. So $\mathsf{G}[s]=0$ on $S$.

\emph{Support at most $n-2$.} Let $L$ be the set of these monomials; as $D\ge n$, each has a vertex of degree $\ge2$. Fix an apex $l$. For $m\in L$
avoiding $l$, by downward induction on $|\operatorname{supp}(m)|$: there is a free vertex $f$; take a vertex $r$ of degree $\ge2$ and an edge $c\to r$
of $m$. By Lemma~\ref{lem:YOT}(b), $k_{cr}(m)\,T^{(l)}_r\operatorname{row}_l(m)=\sum_eT^{(l)}_f\operatorname{row}_l(m_e)$, and every $m_e$ avoids $l$ and has
support $\operatorname{supp}(m)+f$, so lies in $S$ or in $L$ with a larger support; so $\operatorname{row}_l(m_e)=0$, and $\operatorname{row}_l(m)=0$ as
$T^{(l)}_r$ is injective. For $m\in L$ containing $l$, by induction on $d_l(m)$: take $f\notin\operatorname{supp}(m)$ and an edge $l\to e$; by
Lemma~\ref{lem:YOT}(a), $k_{le}(m)\operatorname{row}_l(m)=T^{(l)}_f\sum_c\operatorname{row}_l(m_c)$, where each $m_c$ lies in $S$ or in $L$ with
$d_l(m_c)=d_l(m)-1$ (if $d_l(m)=1$, $m_c$ avoids $l$); so $\operatorname{row}_l(m)=0$. Hence $\mathsf{G}[m]=0$ for every $m\in L$.

\emph{Polynomial dependence.} Write $P_{n,D}=f/\Delta^M$ with $0\ne f\in\mathbb{Z}[x]$. Every $\mathsf{G}[m]$ with $|\operatorname{supp}(m)|<n$ is then a
polynomial in $x$ that vanishes on the dense set $\{\Delta f\ne0\}$, hence identically.
\end{proof}

\begin{corollary}\label{cor:YOfull}
Let $n\ge4$ and $b\ge3$. For every eigenvector $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ of the pencil of $y$-order $2$, every monomial of the
$y$-Hessian $\mathsf{G}$ of $\Phi_2$ has full support $[n]$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:YOsplit}, $\mathsf{G}$ satisfies (H$_{b-2}$) at every $x$ with distinct entries, and it depends polynomially on $x$; apply
Theorem~\ref{thm:YOfull} with $D=b-2$.
\end{proof}

\begin{remark}\label{rem:YOfull}
(1) (What is used.) Condition (i) at every apex (through Lemma~\ref{lem:YOT}, also inside Lemma~\ref{lem:YOmultiT}), the symmetry of $\mathsf{G}$
(in the system, and through Theorem~\ref{thm:YOsmall}) and the two traces. Not used: (ii), $\mathsf{T}$, $\kappa$, an upper bound on $D$ (such as $D<n(n-1)$), any analysis of shapes. The symmetry
is essential: with (i) and the row traces alone, monomials of support $<n$ survive at $(n,D)=(4,3)$ and $(4,6)$ (an independent exact
computation). (2) At one fixed integer $x$ an argument modulo $N$ cannot replace the integrality step: two of the $n$ integers $x_q$ agree modulo
$N=n-1$, so $N$ divides $\Delta(x)$. With Theorem~\ref{thm:YOfull}, $y$-order $2$ in a layer $b$ is a question about the monomials of full support only.
\end{remark}

The next step uses a transfer between two vertices of arbitrary degrees, and gives the layer $b=n+4$.

\begin{lemma}[transfer between two vertices]\label{lem:YOgmt}
Assume (H$_D$). Let $c$ be a balanced monomial and $p\ne r$ two vertices with no edge between them in $c$. Then
\[
\operatorname{row}_p(c^{(pr)})=(T^{(p)}_r)^{d_r(c)-d_p(c)}\operatorname{row}_p(c)
\]
($T^{(p)}_r$ is invertible on $U$, so negative powers are allowed). For $d_p(c)=0$ this is Lemma~\ref{lem:YOmultiT}.
\end{lemma}

\begin{proof}
Put $k_p:=d_p(c)$, $k_r:=d_r(c)$, $a:=k_p+k_r$, and let $I$ and $O$ be the $a$ edges of $c$ that end, resp.\ start, in $\{p,r\}$, labelled
with multiplicity. For $A\subseteq I$, $B\subseteq O$ let $c(A,B)$ be $c$ with the edges in $A$ ending at $p$, those in $I\setminus A$ ending
at $r$, those in $B$ starting at $p$ and those in $O\setminus B$ starting at $r$. It is balanced exactly when $|A|=|B|$, it is loopless and
has no edge between $p$ and $r$; $c=c(A_0,B_0)$ with $|A_0|=|B_0|=k_p$, $c(I\setminus A,O\setminus B)=c(A,B)^{(pr)}$, and relabelling does
not change $m!$. For $|A|=|B|$ put $V(A,B):=c(A,B)!\operatorname{row}_p(c(A,B))$. As in the proof of Lemma~\ref{lem:YOmultiT}, the target
$c(A,B)$ with $|A|=j+1$, $|B|=j$ gives, with $T:=T^{(p)}_r$,
\[
\textstyle\sum_{o\in O\setminus B}V(A,B+o)=T\sum_{i\in A}V(A-i,B).
\]
In the algebra of multilinear polynomials in commuting variables $\alpha_i$ ($i\in I$) and $\beta_o$ ($o\in O$) with $\alpha_i^2=\beta_o^2=0$ put
$F:=\sum_jT^{-j}\sum_{|A|=|B|=j}V(A,B)\,\alpha^A\beta^B$ ($U$-valued), $\sigma_\alpha:=\sum_i\alpha_i$, $D_\alpha:=\sum_i\partial/\partial\alpha_i$,
and the same for $\beta$. The identity says $(\sigma_\alpha-D_\beta)F=0$. On multilinear polynomials in $a$ variables $[D,\sigma]=a-2\deg$, so
$(e,f,h):=(\sigma_\alpha,D_\alpha,2\deg_\alpha-a)$ and $(e',f',h'):=(-D_\beta,-\sigma_\beta,a-2\deg_\beta)$ are $\mathfrak{sl}_2$-triples, and
$(e+e')F=0$. $F$ has weight $0$ for $h+h'$, and in a finite-dimensional $\mathfrak{sl}_2$-module a vector of weight $0$ killed by $e$ is
invariant; so $F$ is fixed by $WW'$, $W:=\exp(e)\exp(-f)\exp(e)$, $W':=\exp(e')\exp(-f')\exp(e')$. Per variable,
$\exp(e)\exp(-f)\exp(e)=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ in the basis $(\alpha_i,1)$, resp.\ $(1,-\beta_o)$, so
$W\alpha^A=(-1)^{|A|}\alpha^{I\setminus A}$ and $W'\beta^B=(-1)^{|B|}\beta^{O\setminus B}$. Comparing coefficients:
$T^{-(a-j)}V(I\setminus A,O\setminus B)=T^{-j}V(A,B)$. At $(A_0,B_0)$, $a-2k_p=k_r-k_p$, which is the claim.
\end{proof}

\emph{Notation for the rest of this subsection.} $\tilde g_v(m):=m!\operatorname{row}_v(m)$; a \emph{single} of $m$ is a vertex of degree $1$, and
for a single $l$ we write $c$ for its in-neighbour and $d$ for its out-neighbour. Let $x$ have distinct entries and $P_{n,D}(x)\ne0$
(Theorem~\ref{thm:YOfull}). In the proof of Theorem~\ref{thm:YOnp2} ($D=n+2$) a monomial is \emph{dead} if its support is less than $n$ or it is
a fan (Lemma~\ref{lem:YOsingle}); there every row of a dead monomial is $0$ (Theorem~\ref{thm:YOfull}, Lemma~\ref{lem:YOsingle}, as a full-support
monomial of degree $n+2$ has at most two vertices of degree $\ge2$). Two consequences of Lemma~\ref{lem:YOgmt} (with the symmetry and $(T^{(l)}_fw)_f=-Nw_l$):
\begin{enumerate}[label=(N\arabic*),leftmargin=*]
\item if $d_l(m)=1$, $d_u(m)=2$ and no edge joins $u$ and $l$, then $\tilde g_{lu}[m]=\tilde g_{ul}[m]=-N\,\tilde g_{uu}[m^{(ul)}]$, and $u$ is a single
of $m^{(ul)}$;
\item if $d_l(m)=2$, $r$ is a single of $m$ and no edge joins $l$ and $r$, then $\tilde g_l(m)=T^{(l)}_r\tilde g_l(m^{(lr)})$, $l$ is a single of
$m^{(lr)}$, and $(\tilde g_l(m))_r=-N\,\tilde g_{ll}[m^{(lr)}]$.
\end{enumerate}

\begin{lemma}[single rows]\label{lem:YOsingle}
Let $x$ be as above and $m$ of full support. If some vertex $u$ has out-edges to two distinct singles, or in-edges from two distinct singles
(we call $m$ a \emph{fan}), then $\operatorname{row}_l(m)=0$ for every single $l$ of $m$. If all single rows of $m$ vanish and $m$ has at most two
vertices of degree $\ge2$, then every row of $m$ vanishes.
\end{lemma}

\begin{proof}
We use the divided-power form of Lemma~\ref{lem:YOT} from the proof of Lemma~\ref{lem:YOmultiT}, at the apex $l$ with a partner $e$; a preimage
in which a vertex becomes isolated has support $n-1$ and is $0$ by Theorem~\ref{thm:YOfull}.
\emph{Out-edges.} If $u\to l$ and $u\to e_2$ with $e_2\ne l$ a single, the target $m-(u\to e_2)+(u\to l)$ (partner $e_2$) has $m$ twice on one
side and a preimage with $e_2$ isolated on the other, so $2\,T\tilde g_l(m)=0$. If $c\ne u$, pick a single out-target $e\notin\{c,l\}$ of $u$; the
target $m-(u\to e)+(u\to l)$ (partner $e$) gives $\tilde g_l(m_1)=-\tilde g_l(m)$ with $m_1:=m-(c\to l)-(u\to e)+(c\to e)+(u\to l)$, and in $m_1$
the vertex $u$ points to $l$ and to its other single out-target: the first case.
\emph{In-edges.} Choose a single in-source $e\notin\{d,l\}$ of $u$. The target $m-(l\to d)+(e\to d)$ (partner $e$) gives
$\tilde g_l(m_1)=-\tilde g_l(m)$ with $m_1:=m-(l\to d)-(e\to u)+(e\to d)+(l\to u)$ ($m_1=m$ if $d=u$), its other side isolating $l$; in $m_1$
the vertex $u$ has the single in-sources $l$ and $e_2\ne l$, and the target $m_1-(l\to u)+(e_2\to u)$ (partner $e_2$) gives $2\tilde g_l(m_1)=0$.
\emph{The rest.} If $w,v$ are the only vertices of degree $\ge2$, then $\mathsf{G}_{wq}[m]=\mathsf{G}_{qw}[m]=0$ for every single $q$, and the two
traces of row $w$ give $\mathsf{G}_{ww}+\mathsf{G}_{wv}=0=x_w\mathsf{G}_{ww}+x_v\mathsf{G}_{wv}$, so row $w$ vanishes; the same for $v$.
\end{proof}

\begin{theorem}[$b=n+4$]\label{thm:YOnp2}
Let $n\ge6$ and $D=n+2$. There is a nonzero $Q\in R$ such that (H$_D$) at an $x$ with distinct entries, $Q(x)\ne0$ and $P_{n,D}(x)\ne0$
implies $\mathsf{G}=0$. If $\mathsf{G}$ depends polynomially on $x$ and (H$_D$) holds at every $x$ with distinct entries, then $\mathsf{G}=0$ identically.
\end{theorem}

\begin{proof}
\emph{Configurations.} $\sum_{v\in\operatorname{supp}(m)}(d_v-1)=D-|\operatorname{supp}(m)|=2+(\text{number of missing vertices})$, and support $<n$ is
dead; so a monomial $m$ of full support has one vertex of degree $3$ (then its three out-targets are distinct singles: a fan) or two vertices $w,v$ of degree $2$
and $n-2$ singles. Unless $m$ is a fan, each of $w,v$ has at most one single out-target and at most one single in-source (we call $m$
\emph{bad}); then $w\to v$ and $v\to w$, and with $a:=k_{wv}$, $b:=k_{vw}$ there are four types: $\alpha$ ($a=b=1$; $w$ has a single
out-target $s_w$ and in-source $t_w$, $v$ likewise $s_v,t_v$), $\beta$ ($a=2$, $b=1$; $t_w$ and $s_v$), $\beta'$ ($a=1$, $b=2$) and $\delta$
($a=b=2$; no single is adjacent to $w$ or $v$). By Lemma~\ref{lem:YOsingle} it suffices to show that $H:=(\tilde g_l(m))$, over all bad $m$ and
all singles $l$ of $m$, is $0$. Below, $N(\dots)$ means $N$ times an $R$-combination of entries of $H$.

\emph{The partner relation $P(f)$.} Let $f\in\{w,v\}$, $i$ the other of $w,v$ (an in-source of $f$), and $l$ a single whose in-neighbour $c$ is a
single (as in every use below); so $i\ne l$ and $i\ne c$. The target $\mu:=m-(i\to f)+(i\to l)$ at the apex $l$ with partner $f$
gives
\[
\textstyle\sum_y\tilde g_l(x_y)=T^{(l)}_f\bigl[\tilde g_l(m)+\tilde g_l(m_1)\bigr],\qquad m_1:=m-(c\to l)-(i\to f)+(c\to f)+(i\to l),
\]
the sum over the labelled out-edges $f\to y$ of $\mu$ ($y\ne l$), $x_y$ being $\mu$ with $f\to y$ replaced by $l\to y$ ($f$ has degree $1$ and $l$
degree $2$ in $x_y$). Call a single $r\notin\{l,c,d\}$ \emph{usable} if $r$ is a single of every live $x_y$ and not adjacent to $l$ there. Then the
$r$-component, with (N2) and $(T^{(l)}_fg)_r=[(x_r-x_f)g_r+(x_f-x_l)g_l]/(x_r-x_l)$, gives, if $\tilde g_l(m_1)=N(\dots)$,
$\tilde g_{lr}[m]=\gamma^f_r\,\tilde g_{ll}[m]+N(\dots)$ with $\gamma^f_r:=(x_l-x_f)/(x_r-x_f)$.

\emph{Closing step.} Suppose $P(w)$ and $P(v)$ both have $\tilde g_l(m_1)=N(\dots)$, some single is usable for both, and every single
$r\notin\{l,c,d\}$ is usable for one of them. Since $\gamma^w_r-\gamma^v_r=(x_w-x_v)(x_l-x_r)/((x_r-x_v)(x_r-x_w))$ is a unit of $R$, we get
$\tilde g_{ll}[m]=N(\dots)$, then $\tilde g_{lr}[m]=N(\dots)$ for all singles $r\notin\{l,c,d\}$, $\tilde g_{lw}[m]$, $\tilde g_{lv}[m]=N(\dots)$ by (N1)
when $w,v$ are not neighbours of $l$, and the remaining entries $\tilde g_{lc},\tilde g_{ld}$ from the two traces of row $l$ (determinant
$x_d-x_c$, a unit). So $\tilde g_l(m)=N(\dots)$.

\emph{Positions} (in this order; each uses only earlier ones and dead monomials).
(1) $\alpha$, $c\notin\{w,v\}$: in $P(v)$, $m_1$ is a fan ($w$ points to $s_w$ and $l$), and $x_{s_v}$ is a fan unless $d=w$; in $P(w)$, $m_1$ is a
fan ($w$ has the single in-sources $t_w$ and $c$), and $x_{s_w}$ is a fan unless $d=v$. The singles excluded from $P(v)$ or $P(w)$ lie in
$\{l,c,d\}$, $\{l,c,s_v\}$ or $\{l,c,s_w\}$, and $s_v\ne s_w$; with $n-2\ge4$ singles the closing step applies.
(2) $\alpha$, $c\in\{w,v\}$: take a single $f\notin\{l,d\}$ whose in-source $i$ is a single (at most three singles are excluded: $s_w$, $s_v$ and
$d$; $n\ge6$). The target $m-(i\to f)+(i\to l)$ at the apex $l$ with partner $f$ isolates $f$ on one side, so
$\tilde g_l(m)=-\tilde g_l(m_1)$ with $m_1=m-(c\to l)-(i\to f)+(c\to f)+(i\to l)$, a bad $\alpha$ in position (1).
(3) $\beta$, $c$ a single: in $P(w)$, $m_1$ is a fan ($t_w$, $c$) and the only $x_y$ is $x_v$ (twice); in $P(v)$, $m_1$ is a bad $\alpha$ in
position (2), and $x_{s_v}$ is a fan unless $d=w$. The closing step applies as in (1).
(4) $\beta$, $c=v$: the swap of (2) with a single $f\notin\{l,d\}$ with a single in-source ($n-4\ge1$ choices) leads to position (3).
(5) $\beta'$: (3) and (4) with $w,v$ exchanged.
(6) $\delta$: in $P(w)$, $m_1$ is a bad $\beta$ in position (4), and the only $x_y$ is $x_v$ (twice); $P(v)$ likewise with
$\beta'$; every single $r\notin\{l,c,d\}$ is usable ($n-5\ge1$ of them). The closing step applies.

\emph{Integrality.} So $H=N\,BH$ for a square matrix $B$ over $R$ depending only on $n$ and $x$. (Here $H$ is made of $\tilde g$-vectors; all
relations are written in $\tilde g$, and passing to rows would bring factors such as $1/2$, as $m!\in\{1,2,4\}$.) As in the proof of
Theorem~\ref{thm:YOfull}, $Q:=\det(I-NB)=1+Nc'$ with $c'\in R$ is not $0$; where $Q(x)\ne0$, $H=0$, and $\mathsf{G}=0$ by
Lemma~\ref{lem:YOsingle}. The polynomial statement follows as in Theorem~\ref{thm:YOfull}.
\end{proof}

\begin{corollary}\label{cor:YOnp2}
For $n\ge6$ no eigenvector $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,b)}(n)$ of the pencil has $y$-order $2$ at $b=n+4$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:YOsplit}, $\mathsf{G}$ satisfies (H$_{b-2}$) at every $x$ with distinct entries, and it depends polynomially
on $x$; apply Theorem~\ref{thm:YOnp2} with $D=b-2=n+2$.
\end{proof}

\begin{remark}\label{rem:YOnp2}
Used: (i) at every apex (through Lemmas~\ref{lem:YOT}, \ref{lem:YOgmt}, (N1), (N2)), the symmetry, the traces and
Theorem~\ref{thm:YOfull}; $n\ge6$ only for the counts in positions (1), (2), (3) and (6). Not used: (ii), $\mathsf{T}$, $\kappa$, the bound
$D<n(n-1)$, any computation. Exact computations (supporting; not used): Lemma~\ref{lem:YOgmt} in all $2517$ tested cases at
$(n,D)=(4,4..8),(5,5..7)$; every target of the proof rebuilt at $n=6$ and $n=7$; and the whole system at $(n,D)=(6,8)$ ($97950$ unknowns) has
kernel $0$ at two random $x$ (programs and logs in the ancillary files).
\end{remark}

\begin{remark}\label{rem:YOtwo}
(1) (What is used.) Theorems~\ref{thm:YOsmall} and~\ref{thm:YOnone} use only (i), the symmetry and the traces of $\mathsf{G}$; (ii) and
$\mathsf{T}$ enter only in Theorem~\ref{thm:YOn}(B). Not used: the value of $\kappa$, and the $\kappa$-dependent rows.

(2) (Full arguments.) The preimage lists and coefficients behind each step (Lemmas~\ref{lem:YOrows} and~\ref{lem:YOsplit},
Theorem~\ref{thm:YOsmall}, Theorem~\ref{thm:YOn} with the connectivity lemma for the moves, Theorem~\ref{thm:YOnone} with the shape list at
$n=5$ and the B2 computation, Lemma~\ref{lem:YOmultiT}, Theorem~\ref{thm:YOfull}, and Theorem~\ref{thm:YOnp2} with its two lemmas) are
written out in full in the ancillary files.

(3) (Computations, supporting; not used.) Lemma~\ref{lem:YOrows} agrees with $\mathcal{J}$ computed from the definitions. At $D=n+1$: the
subsystem on the monomials of support $\ge n-1$ has kernel $0$ at $(n,D)=(5,6)$, the B2 identity holds for general $N$, and the $n=5$ shape
list is complete. The programs and logs are in the ancillary files.

(4) (Larger $D$.) $\det(Z)^k\mathsf{G}_0$ satisfies (H$_{kn}$), so at $D=kn$ condition (i) alone cannot give $\mathsf{G}=0$; the proof of
Theorem~\ref{thm:YOn}(B) should go through (a sketch) with $M_a$ replaced by $\det(Z)^{k-1}M_a$ (with $\sgn(\pi)$ replaced by the coefficient of $\mu$ in
$\det(Z)^{k-1}M_a$, nonzero for some $\mu$; $L_{lr}$, $R_{lr}$ give a factor $k$). Exact computations (at $n=4$, $5\le D\le11$, and at $(n,D)=(5,7)$) fit the following: for $n\ge4$ and
$D<n(n-1)$, (H$_D$) forces $\mathsf{G}=\det(Z)^{D/n}\mathsf{G}_0$ if $n\mid D$ and $\mathsf{G}=0$ otherwise. (For $D\ge n(n-1)$ every multiple of
$\prod_{i\ne j}Z_{ij}$ satisfies (i) trivially.) This would exclude $y$-order $2$ in every layer.
\end{remark}

\subsection{$y$-order $1$ at $b=3$: the spectator rows force $\mathsf{N}=0$}\label{subsec:Aone}
We keep the setting of Subsections~\ref{subsec:Bthree} and~\ref{subsec:EO} with $b=3$, $n\ge4$ and $a\ge0$, and we write $\sigma$ for the upper
index $s$ of Lemma~\ref{lem:Bthreeshape}. Let $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$ satisfy $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$
for one $\kappa\in\mathbb{C}$, and put $\lambda:=\kappa-(a+1)/n$ (the $\lambda$ of Corollary~\ref{cor:pencil}(a) at $s=\kappa$, as $d-2=a+1$). By
Lemma~\ref{lem:Bthreeshape}, $\Phi$ has $y$-order $0$ if $\mathsf{F}\ne0$, and $y$-order $1$ if $\mathsf{F}=0\ne\mathsf{N}$; $\Phi=\mathsf{C}$ is
excluded by Theorem~\ref{thm:EO}. Here we exclude $y$-order $1$. So let $\mathsf{F}=0$.

\begin{lemma}[the $\mathsf{c}$-rows of $\mathcal{J}$ at $b=3$, $\mathsf{F}=0$]\label{lem:Aonerows}
Let $\varphi\in\mathcal{F}_{(a,3)}(n)$ with $\mathsf{F}=0$ in Lemma~\ref{lem:Bthreeshape}, let $l,k,m$ be distinct, and work at a slice point
$(D,Z)$. The coefficient of $u_l^2u_k$ in $\mathcal{J}(\varphi)$ at $e_l\wedge e_k\wedge e_m$ is
\[
\mathsf{c}^{\mathcal{J}}(l,k,m):=\mathfrak{L}\omega(E_{kl},E_{lk},E_{lm})+\mathfrak{L}\omega(E_{ll},E_{kk},E_{lm})+\mathfrak{L}\omega(E_{ll},E_{lk},E_{km})
=\sum_{r\notin\{l,m\}}\mathsf{c}^{\mathcal{J}}_r(l,k,m)\,Z_{mr}Z_{rl},
\]
and for every spectator $r\notin\{l,k,m\}$, with $\mathsf{M}:=\mathsf{M}^{(r)}$ and $\partial_i:=\partial/\partial x_i$,
\[
\mathsf{c}^{\mathcal{J}}_r(l,k,m)=2\theta_{lm}\bigl[x_{ml}\,\partial_l\mathsf{M}(k,m)+x_{km}\,\partial_k\mathsf{M}(l,m)+x_{lk}\,\partial_k\mathsf{M}(l,l)\bigr].
\]
So, by Lemma~\ref{lem:Bthreerows}(ii), for every $\kappa\in\mathbb{C}$ the coefficient of $Z_{mr}Z_{rl}$ in
$\kappa\,\mathsf{c}(l,k,m)-\mathsf{c}^{\mathcal{J}}(l,k,m)$ is $-2\theta_{lm}$ times
\[
x_{ml}\,\partial_l\mathsf{M}(k,m)+x_{km}\,\partial_k\mathsf{M}(l,m)+x_{lk}\,\partial_k\mathsf{M}(l,l)+\kappa\,\mathsf{M}(\Delta_{lk},\Delta_{lm}).
\]
Neither $\mathcal{E}\varphi=0$ nor $\sum_\sigma\mathsf{n}^\sigma_{pq}=0$ is used.
\end{lemma}

\begin{proof}
The first equality is the expansion of the trilinear form $\mathfrak{L}\omega(ue_l^T,ue_k^T,ue_m^T)$ in $u$, as in the proof of
Lemma~\ref{lem:Bthreecoef}. Its value has degree $2$ in $Y$ and weight $e_m-e_l$, so at $y=0$ it is a combination of the $Z_{mr}Z_{rl}$.

(1) \emph{The operators.} Put $\gamma_{pq}:=\frac12(x_p+x_q)\theta_{pq}$ ($p\ne q$; so $\gamma_{qp}=-\gamma_{pq}$) and $\eta_{pq}:=x_qYE_{pq}-x_pE_{pq}Y$.
In the proof of Lemma~\ref{lem:PJ}, for $B=E_{pq}$ ($p\ne q$) the matrix $B\circ D$ is off-diagonal, $W=\gamma_{pq}E_{pq}$ and
$B\circ Y-[W,Y]=\theta_{pq}\eta_{pq}$; for $B=E_{pp}$, $W=0$. So
\[
D_{J(E_{pq})}\omega(U,V)=\theta_{pq}D_{(0,\eta_{pq})}\omega(U,V)-\gamma_{pq}\bigl[\omega([E_{pq},U],V)+\omega(U,[E_{pq},V])\bigr],
\]
and $D_{J(E_{pp})}=x_p\partial_p+D_{(0,E_{pp}\circ Y)}$; at $y=0$, $D_{(0,E_{pp}\circ Y)}$ multiplies a monomial in $Z$ by half the number of its edges at $p$. The brackets that occur are
$[E_{kl},E_{lk}]=E_{kk}-E_{ll}$, $[E_{kl},E_{lm}]=E_{km}$, $[E_{lm},E_{kl}]=-E_{km}$, $[E_{lm},E_{ll}]=-E_{lm}$, $[E_{lk},E_{ll}]=-E_{lk}$,
$[E_{lk},E_{km}]=E_{lm}$, $[E_{km},E_{lk}]=-E_{lm}$, and $0$ for the other pairs. Collecting, with $\mathsf{c}:=\mathsf{c}(l,k,m)$ and
$\mathsf{w}:=\omega(E_{ll},E_{lm})$ (so $\mathsf{c}+\mathsf{w}=\omega(E_{lk},E_{km})+\omega(E_{kk},E_{lm})$),
\[
\begin{aligned}
\mathsf{c}^{\mathcal{J}}={}&(D_{J(E_{ll})}-\gamma_{lm})\mathsf{c}+(D_{J(E_{ll})}-D_{J(E_{kk})}+\gamma_{km}-\gamma_{kl}-\gamma_{lm})\mathsf{w}\\
&+\theta_{kl}D_{(0,\eta_{kl})}\omega(E_{lk},E_{lm})-\theta_{lk}D_{(0,\eta_{lk})}\bigl[\omega(E_{kl},E_{lm})+\omega(E_{ll},E_{km})\bigr]\\
&+\theta_{lm}D_{(0,\eta_{lm})}\bigl[\omega(E_{kl},E_{lk})+\omega(E_{ll},E_{kk})\bigr]+\theta_{km}D_{(0,\eta_{km})}\omega(E_{ll},E_{lk}).
\end{aligned}
\]

(2) \emph{Which terms reach $Z_{mr}Z_{rl}$.} At a base point
\[
D_{(0,\eta_{pq})}=Z_{qp}(x_q\partial_{y_q}-x_p\partial_{y_p})+(x_qy_p-x_py_q)\frac{\partial}{\partial Z_{pq}}
+x_q\sum_{c\notin\{p,q\}}Z_{cp}\frac{\partial}{\partial Z_{cq}}-x_p\sum_{c\notin\{p,q\}}Z_{qc}\frac{\partial}{\partial Z_{pc}}.
\]
At $y=0$ the first term leaves a factor $Z_{qp}$ with $p,q\in\{l,k,m\}$ and the second vanishes; so for the coefficient of $Z_{mr}Z_{rl}$ only
the two sums count, acting on the parts of degree $0$ in $y$. The first sum turns an edge $c\to q$ into $c\to p$, the second an edge $p\to c$
into $q\to c$. Hence the $\theta_{kl}$-term gives nothing (it creates an edge into $k$ or out of $l$), and we need only the coefficients, at
$y=0$, of $Z_{mr}Z_{rk}$ in $\omega(E_{kl},E_{lm})+\omega(E_{ll},E_{km})$, of $Z_{rm}Z_{mr}$ and $Z_{lr}Z_{rl}$ in
$\omega(E_{kl},E_{lk})+\omega(E_{ll},E_{kk})$, and of $Z_{kr}Z_{rl}$ in $\omega(E_{ll},E_{lk})$.

(3) \emph{The coefficients at $y=0$}, from \eqref{eq:Bthreebeta} and the jets after Lemma~\ref{lem:Bthreeshape}; at $\mathsf{F}=0$ every
second $Z$-derivative of $\Phi$ is $O(y)$. In the proof of Lemma~\ref{lem:Bthreerows}(ii), (B) has no spectator term, and (C), (A) give the
coefficients $\chi:=2\theta_{lm}(\mathsf{M}(k,l)-\mathsf{M}(k,m))$ of $Z_{mr}Z_{rl}$ in $\mathsf{c}+\mathsf{w}$ and
$A:=2\theta_{lm}(\mathsf{M}(l,l)-\mathsf{M}(l,m))$ in $\mathsf{w}$; (A) with $m$ replaced by $k$ gives $2\theta_{lk}(\mathsf{M}(l,l)-\mathsf{M}(l,k))$
for $Z_{kr}Z_{rl}$ in $\omega(E_{ll},E_{lk})$. In $\omega(E_{kl},E_{lm})$ the brackets $\pm E_{km}$ give $\partial\Phi/\partial Z_{km}=O(y)$, the
diagonal parts of $[E_{kl},Z]$ and $[E_{lm},Z]$ give monomials with $Z_{lk}$ or $Z_{ml}$, and the other pairings are second $Z$-derivatives:
no $Z_{mr}Z_{rk}$. In $\omega(E_{ll},E_{km})=\partial_l\,\partial\Phi/\partial Z_{km}-\beta(E_{km},E_{ll})$ the first term is $O(y)$, and in
$\beta(E_{km},E_{ll})$ ($[E_{km},E_{ll}]=0$) the terms $Z_{mr}E_{kr}$ and $-Z_{rk}E_{rm}$ of $[E_{km},Z]$, paired with $E_{ll}$, give
$-2\theta_{km}(\mathsf{n}^l_{kr}-\mathsf{n}^l_{rm})Z_{mr}Z_{rk}$; so the coefficient is $2\theta_{km}(\mathsf{M}(l,k)-\mathsf{M}(l,m))$. At $y=0$,
$\omega(E_{kl},E_{lk})=0$, since $\beta(E_{kl},E_{lk})$ and $\beta(E_{lk},E_{kl})$ both equal
$-\theta_{kl}[2(\mathsf{n}^k_{kl}-\mathsf{n}^l_{kl})Z_{kl}Z_{lk}+\mathsf{N}_k-\mathsf{N}_l]$; and $\omega(E_{ll},E_{kk})=\partial_l\mathsf{N}_k-\partial_k\mathsf{N}_l$,
in which $Z_{pq}Z_{qp}$ has the coefficient $\nu_{pq}:=2(\partial_l\mathsf{n}^k_{pq}-\partial_k\mathsf{n}^l_{pq})$.

(4) \emph{Collecting.} $Z_{mr}Z_{rl}$ has one edge at $l$ and none at $k$; $\partial_l\theta_{lm}=\theta_{lm}^2$, $\frac12-\gamma_{lm}=-x_l\theta_{lm}$
and $\gamma_{km}-\gamma_{kl}=x_kx_{lm}\theta_{kl}\theta_{km}$. So the first two terms of (1) give
\[
\begin{aligned}
&(x_l\partial_l+\tfrac12-\gamma_{lm})\chi-x_k\partial_kA+(\gamma_{km}-\gamma_{kl})A\\
&\qquad=2\theta_{lm}\bigl[x_l\partial_l(\mathsf{M}(k,l)-\mathsf{M}(k,m))-x_k\partial_k(\mathsf{M}(l,l)-\mathsf{M}(l,m))\bigr]
-2x_k\theta_{kl}\theta_{km}(\mathsf{M}(l,l)-\mathsf{M}(l,m)),
\end{aligned}
\]
and the last three terms give, by (2) and (3),
\[
-\theta_{lk}x_k\,2\theta_{km}(\mathsf{M}(l,k)-\mathsf{M}(l,m))+\theta_{lm}(x_m\nu_{rm}-x_l\nu_{lr})-\theta_{km}x_k\,2\theta_{lk}(\mathsf{M}(l,l)-\mathsf{M}(l,k)),
\]
with $\nu_{rm}=2(\partial_l\mathsf{M}(k,m)-\partial_k\mathsf{M}(l,m))$ and $\nu_{lr}=2(\partial_l\mathsf{M}(k,l)-\partial_k\mathsf{M}(l,l))$. As $\theta_{lk}=-\theta_{kl}$, the
terms without derivatives add up to $2x_k\theta_{kl}\theta_{km}$ times
$-(\mathsf{M}(l,l)-\mathsf{M}(l,m))+(\mathsf{M}(l,k)-\mathsf{M}(l,m))+(\mathsf{M}(l,l)-\mathsf{M}(l,k))=0$, and the derivative terms add up to the
stated $\mathsf{c}^{\mathcal{J}}_r$. Finally, at $\mathsf{F}=0$ Lemma~\ref{lem:Bthreerows}(ii) gives $\mathsf{c}_r(l,k,m)=-2\theta_{lm}\mathsf{M}(\Delta_{lk},\Delta_{lm})$.
\end{proof}

(Checks, supporting; not used.) The reduction in (4) is an identity in generic functions $\mathsf{M}(\cdot,\cdot)$ of $x$
(a wrong edge count $1$ in place of $\frac12$ fails). The general-$\mathsf{F}$ form of
$\mathsf{c}^{\mathcal{J}}_r$ agrees with $\mathcal{J}$ computed from the definitions at random slice points, and the stated row agrees
symbolically with that form at $\mathsf{F}=0$, with a sign-flip control. The programs and logs are in the ancillary files.

For a spectator $r$ write $\mathsf{M}=\mathsf{M}^{(r)}$, $\mathsf{M}(\sigma,t)=\mathsf{n}^\sigma_{tr}$, and $\mathsf{M}(v,w):=\sum_{\sigma,t}v_\sigma
w_t\mathsf{M}(\sigma,t)$, with $\partial_i:=\partial/\partial x_i$. As $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ gives $\kappa\,\mathsf{c}=\mathsf{c}^{\mathcal{J}}$
at every slice point, Lemma~\ref{lem:Aonerows} gives, for all distinct $r,i,j,h$,
\[
(x_h-x_i)\,\partial_i\mathsf{M}(j,h)+(x_j-x_h)\,\partial_j\mathsf{M}(i,h)+(x_i-x_j)\,\partial_j\mathsf{M}(i,i)=-\kappa\,\mathsf{M}(\Delta_{ij},\Delta_{ih})
\tag{$\mathrm{E}_r$}
\]
as polynomial identities in $x$; and by Lemma~\ref{lem:Bthreeshape}, for every pair $p\ne q$,
\[
\textstyle\sum_\sigma\mathsf{n}^\sigma_{pq}=0,\qquad\sum_\sigma x_\sigma\mathsf{n}^\sigma_{pq}=0.\tag{Tr}
\]

\begin{theorem}[$y$-order $1$ at $b=3$]\label{thm:Aone}
Let $n\ge4$, $a\ge0$, and let the polynomials $\mathsf{n}^\sigma_{pq}=\mathsf{n}^\sigma_{qp}$ in $x$, homogeneous of degree $a$ and invariant under
$x\mapsto x+c\mathbf{1}$, satisfy \textup{(Tr)} and \textup{($\mathrm{E}_r$)} for all distinct $r,i,j,h$. Then $\mathsf{n}=0$ in each of the cases
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\kappa=n$ and $0\le a\le(n^2-3)/2$;
\item $\kappa\ne0$, $\lambda\ne0$, and $a\le\kappa(n-3)$ if $\kappa$ is a positive integer.
\end{enumerate}
In particular no eigenvector of the pencil at $b=3$ with $\kappa=n$ has $y$-order $1$ for $a\le(n^2-3)/2$.
\end{theorem}

The proof occupies the rest of the subsection. It uses five conditions on $\kappa$; each is the hypothesis of one step, and all hold in
case (b):
(s1) $\kappa\ne0$, and $\kappa$ is not a positive integer with $\kappa(n-1)\le a$ (Lemma~\ref{lem:AoneSone});
(s2) $\kappa$ is not a nonnegative integer with $\kappa(n-2)\le a-1$ (Lemma~\ref{lem:Aoneedge});
(s3) $\lambda\ne0$ (the edge equations);
(s4) if $\kappa$ is a positive integer, $a\le\kappa(n-3)$ (Lemma~\ref{lem:AoneE});
(s5) if $\kappa$ is a positive integer, $a+1\le\kappa(n-1)$ (the gauges; implied by (s1)).
For a positive integer $\kappa$, $a\le\kappa(n-3)$ gives $\kappa(n-1)>\kappa(n-2)>a$; for every other $\kappa\ne0$ no resonance occurs. At $\kappa=n$
and $a\le(n^2-3)/2$, (s1)--(s3) and (s5) hold, and (s4) fails only for $(n,a)=(4,5),(4,6),(5,11)$, where Lemma~\ref{lem:AoneE} is a finite
exact computation (Remark~\ref{rem:Aone}(2)).

\emph{The rows as a $t$-free condition.} Fix $r$, $I:=[n]\setminus\{r\}$, $g^t_\sigma:=\mathsf{M}(\sigma,t)$ ($t\in I$), $A^t_l:=\kappa+(x_t-x_l)\partial_l$
(so $A^t_t=\kappa$) and $\Gamma_t(l,k):=A^t_lg^t_k-A^t_kg^t_l$ for $l,k,t\in I$. Expanding,
$\Gamma_h(i,j)-\Gamma_i(i,j)=\kappa\,\mathsf{M}(\Delta_{ij},\Delta_{ih})+(x_h-x_i)\partial_ig^h_j+(x_j-x_h)\partial_jg^h_i+(x_i-x_j)\partial_jg^i_i$, so
($\mathrm{E}_r$)$(i,j,h)$ says $\Gamma_h(i,j)=\Gamma_i(i,j)$. With ($\mathrm{E}_r$)$(j,i,h)$ and $h$ running over $I\setminus\{i,j\}\ne\emptyset$: the rows
($\mathrm{E}_r$) say exactly that $\Gamma_t(l,k)$ does not depend on $t\in I$, for every pair $l\ne k$ in $I$. Only the $g^t_\sigma$ with $\sigma,t\in I$
occur.

\begin{lemma}\label{lem:AoneSone}
Assume \textup{(s1)}. For each $r$, every solution of \textup{($\mathrm{E}_r$)} has the form $g^t_\sigma=\partial_\sigma H^{(r)}+A^t_\sigma h^{(r)}_t$
($\sigma,t\in I$), with $H^{(r)}$ and $h^{(r)}_t$ invariant under $x\mapsto x+c\mathbf{1}$ and homogeneous of degrees $a+1$ and $a$; and these are
solutions.
\end{lemma}

\begin{proof}
Conversely: $\partial H$ gives $\Gamma_t(l,\sigma)=\kappa(\partial_\sigma-\partial_l)H+(x_\sigma-x_l)\partial_\sigma\partial_lH$, free of $t$, and $A^th_t$ gives $0$, as
$A^t_l$ and $A^t_\sigma$ commute. Now let $g$ be a solution. Replacing $g^t$ by $g^t-A^t(g^t_t/\kappa)$ does not change $\Gamma_t$, so we may assume
$g^t_t=0$. Then $\Gamma_t(t,\sigma)=\kappa g^t_\sigma$, and $\Gamma_t(t,\sigma)=\Gamma_\sigma(t,\sigma)$ makes $\gamma(t,\sigma):=g^t_\sigma$ antisymmetric. Work in $w_b:=x_b-x_r$
($b\in I$, $m:=n-1$ variables; translation-invariant functions are the polynomials in $w$, and $\partial_b=\partial/\partial w_b$ on them), let
$\Omega^p_D$ be the $p$-forms in the $dw_b$ with coefficients homogeneous of degree $D$, $d$ the exterior derivative, $e_b:=w_b\partial_b$,
$Q_b:=e_b-\kappa$ and $k:=\sum_bdw_b\wedge Q_b$, so $\gamma=\sum_{t<\sigma}\gamma(t,\sigma)\,dw_t\wedge dw_\sigma\in\Omega^2_a$. For a triangle $\{i,j,l\}$ of $I$
the remaining rows say $\Gamma_l(i,j)=\Gamma_i(i,j)$, i.e.\ $\kappa(\gamma(i,j)+\gamma(j,l)+\gamma(l,i))=E^l$ with
$E^l:=(w_l-w_i)\partial_i\gamma(l,j)-(w_l-w_j)\partial_j\gamma(l,i)$, for each choice of the apex $l$. One computes
$E^l=\sum_{\mathrm{cyc}}e_i\gamma(j,l)-w_l\,(d\gamma)(i,j,l)$; so the rows are equivalent to $d\gamma=0$ (two apexes) and then $k\gamma=0$.
We use: (F1) $d^2=0$, $k^2=0$ and $dk=-kd$ (as $\partial_bQ_c=Q_c\partial_b+\delta_{bc}\partial_c$); (F2) for $p\ge1$, a closed form in
$\Omega^p_D$ is exact (Poincar\'e; $D+p\ge1$); (F3) on forms with coefficient $w^\alpha$, $k$ is the wedge with $\sum_b(\alpha_b-\kappa)dw_b$, so
for $p\ge1$ a $k$-closed form in $\Omega^p_D$ is in $k\Omega^{p-1}_D$, unless $\alpha=(\kappa,\dots,\kappa)$ has degree $D$, i.e.\ $\kappa m=D$ with
$\kappa\in\mathbb{Z}_{\ge0}$. By (s1) this does not occur for $D\le a$. \emph{Claim} $P(D)$, $D\le a$: if $\eta\in\Omega^1_D$ and
$d\eta\in k\Omega^1_{D-1}$, then $\eta\in d\Omega^0_{D+1}+k\Omega^0_D$. For $D=0$, $d\eta=0$ and (F2) applies. For $D\ge1$ let $d\eta=k\zeta$; then
$kd\zeta=-dk\zeta=0$, so $d\zeta\in k\Omega^1_{D-2}$ by (F3), and $P(D-1)$ gives $\zeta=dF'+kf'$; so $d\eta=kdF'=-dkF'$, $\eta+kF'$ is closed,
and $\eta=dF''-kF'$ by (F2). Now $k\gamma=0$ gives $\gamma=k\eta$ with $\eta\in\Omega^1_a$ (F3), $kd\eta=-dk\eta=-d\gamma=0$ gives
$d\eta\in k\Omega^1_{a-1}$ (F3), and $P(a)$ gives $\eta=dF''+kf$, so $\gamma=kdF''=-dkF''$, i.e.\ $\gamma(t,\sigma)=A^t_\sigma\partial_tF''-\kappa\partial_\sigma F''$.
Undoing the first step, $g^t_\sigma=\partial_\sigma H+A^t_\sigma h_t$ for all $\sigma,t\in I$, with $H:=-\kappa F''$ and $h_t:=(g^t_t-\partial_tH)/\kappa$.
\end{proof}

\emph{Parameters.} Write $\nu^{[r]}_t(\sigma):=\mathsf{n}^\sigma_{tr}$ ($t\ne r$, $\sigma\in[n]$). As $\sum_\sigma\partial_\sigma H=0$ and
$\sum_\sigma A^t_\sigma h=(n\kappa-a)h$ (translation invariance and Euler), Lemma~\ref{lem:AoneSone} and the first trace give, for every $\sigma\in[n]$,
\[
\nu^{[r]}_t(\sigma)=\partial_\sigma H^{(r)}+A^t_\sigma h^{(r)}_t-(n\kappa-a)\,h^{(r)}_t\,[\sigma=r],\tag{P}
\]
and the second trace at the pair $\{t,r\}$ reads
\[
(a+1)H^{(r)}+O^{(r)}_th^{(r)}_t=0,\qquad O^{(r)}_t:=\kappa\Bigl(\sum_\sigma x_\sigma-nx_r\Bigr)+a(x_t+x_r)-\sum_\sigma x_\sigma^2\partial_\sigma.\tag{V}
\]
The symmetry $\mathsf{n}^\sigma_{tr}=\mathsf{n}^\sigma_{rt}$ is the \emph{coupling} $\nu^{[r]}_t=\nu^{[t]}_r$ (C). (P), (V), (C) are linear in the
parameters $(H^{(r)},h^{(r)}_t)$. \emph{The gauge at $r$}, $G_r$: $H^{(r)}:=H^{(r)}_g:=[\tau^{a+1}]\prod_{\sigma\ne r}(1-(x_\sigma-x_r)\tau)^\kappa$ (a formal power
series if $\kappa\notin\mathbb{Z}_{\ge0}$), $h^{(r)}_t:=-\partial_tH^{(r)}_g/\kappa$, all other parameters $0$. With
$D_{kl}:=\kappa(\partial_k-\partial_l)+(x_k-x_l)\partial_k\partial_l$, one has $D_{kl}\prod_{\sigma\in I}(1-w_\sigma\tau)^\kappa=0$; so (P) gives $\nu=0$
(at $\sigma=t$ directly, at $\sigma\in I\setminus\{t\}$ as $\nu=-D_{t\sigma}H^{(r)}_g/\kappa$, at $\sigma=r$ by the sum), and $G_r$ satisfies (V) and (C). $H^{(r)}_g$ is symmetric in $[n]\setminus\{r\}$, and it is not $0$ by (s5).

\emph{The edge equations.} Fix an edge $\{t,r\}$, $S:=[n]\setminus\{t,r\}$, $p:=h^{(r)}_t$, $q:=h^{(t)}_r$, $\bar h:=(p+q)/2$, $\mu:=p-q$,
$u:=x_r-x_t$, $y_\sigma:=x_\sigma-(x_r+x_t)/2$ and $K:=H^{(r)}-H^{(t)}-u\bar h$. Translation-invariant polynomials are the polynomials in $(u,y_S)$.
(C) with (P) on both sides reads, for every $\sigma\in[n]$ ($n\lambda=n\kappa-a-1$),
\[
\partial_\sigma K+(\kappa-y_\sigma\partial_\sigma)\mu-(n\kappa-a)\tfrac{\mu}{2}([\sigma=r]+[\sigma=t])=n\lambda\,\bar h\,([\sigma=r]-[\sigma=t]).
\]
For $\sigma\in S$ this is (E1): $d_SK=k_S\mu$, with $k_S:=\sum_{\sigma\in S}dy_\sigma\wedge(y_\sigma\partial_\sigma-\kappa)$ and $u$ a parameter. The sum over
all $\sigma$ vanishes identically, and the $r$-component minus the $t$-component is (E3): $2n\lambda\bar h=2\partial_uK+\frac u2\sum_{\sigma\in S}\partial_{y_\sigma}\mu$.
By (s3), (E3) gives $\bar h$ from $(K,\mu)$, then $p=\bar h+\mu/2$, $q=\bar h-\mu/2$, and (V) gives $H^{(r)}=-O^{(r)}_tp/(a+1)$ and
$H^{(t)}=-O^{(t)}_rq/(a+1)$.

\begin{lemma}[one edge, (E1)]\label{lem:Aoneedge}
Assume \textup{(s2)}. The solutions $(K,\mu)$ of \textup{(E1)}, translation-invariant and homogeneous of degrees $a+1$ and $a$, are exactly
\[
\mu=[\tau^a]\,\Gamma(u\tau)E(\tau),\qquad K=-[\tau^{a+1}]\,\Gamma(u\tau)E(\tau)+k_{\mathrm{top}}u^{a+1},\qquad E(\tau):=\prod_{\sigma\in S}(1+y_\sigma\tau)^\kappa,
\]
with $\Gamma(\tau)=\sum_{j=0}^ac_j\tau^j$: the $a+2$ parameters $c_0,\dots,c_a,k_{\mathrm{top}}$.
\end{lemma}

\begin{proof}
(E1) has no $u$-derivative, so it splits by powers of $u$: $\mu=\sum_ju^j\mu_j(y)$, $K=\sum_ju^jK_j(y)$ with $dK_j=k_S\mu_j$ ($d$ in the $y_S$ only).
Let $V_i$ be the space of $f$ of degree $i$ in $y_S$ with $k_Sf$ exact. Then $\dim V_i\le1$: for $f\in V_i$, $k_Sdf=-dk_Sf=0$; on $y^\alpha$, $k_S$ is
the wedge with $\sum(\alpha_\sigma-\kappa)dy_\sigma$, nonzero unless $\alpha=(\kappa,\dots,\kappa)$ of degree $\kappa(n-2)$, which by (s2) is not in
degree $i-1\le a-1$; so $df=k_Sf'$ with a unique $f'$ of degree $i-1$, $f'\in V_{i-1}$, and $f\mapsto f'$ is injective ($f'=0$ gives $df=0$, $f=0$
as $i\ge1$). And $e_i:=[\tau^i]E\in V_i$: $(y_\sigma\partial_\sigma-\kappa)E=-\kappa E/(1+y_\sigma\tau)=-\tau^{-1}\partial_\sigma E$ gives
$k_Se_i=-de_{i+1}$; $e_i\ne0$ for $i\le a$ by (s2). So $\mu_j=c_je_{a-j}$, $K_j=-c_je_{a+1-j}$ for $j\le a$, and $K_{a+1}=k_{\mathrm{top}}$ is free.
\end{proof}

\emph{Symmetry.} On the edge $\{t,r\}$, $\mu$ and $K$ are symmetric in $y_S$, and $\partial_u$, $\sum_S\partial_{y_\sigma}$ and $O^{(r)}_t$ commute
with the permutations of $x_S$; so $H^{(r)}=-O^{(r)}_t(\bar h+\mu/2)/(a+1)$ is symmetric in $S$. As $H^{(r)}$ does not depend on $t$, and the groups
$\Sym([n]\setminus\{r,t\})$, $t\ne r$, generate $\Sym([n]\setminus\{r\})$ ($n-1\ge3$), \emph{$H^{(r)}$ is symmetric in $[n]\setminus\{r\}$} for every $r$.

\begin{lemma}[the one-edge lemma]\label{lem:AoneE}
Fix an edge $\{t,r\}$, take $(K,\mu)$ as in Lemma~\ref{lem:Aoneedge}, $\bar h$ from \textup{(E3)} and $H^{(r)}$, $H^{(t)}$ from \textup{(V)}. If $H^{(r)}$
is symmetric in $[n]\setminus\{r\}$ and $H^{(t)}$ in $[n]\setminus\{t\}$, then $(K,\mu)$ lies in the span of the edge data of $G_r$ and $G_t$.
Under \textup{(s1)}--\textup{(s5)} the symmetry of $H^{(r)}$ alone suffices.
\end{lemma}

\begin{proof}
$G_r$ and $G_t$ solve the system, so their edge data lie in the family; they are independent ($G_r$ has $H^{(r)}=H^{(r)}_g\ne0$, $G_t$ has
$H^{(r)}=0$ and nonzero edge data). So it suffices to bound the solutions by dimension $2$. Put $x_r=0$, $v_\sigma:=x_\sigma-x_r$ (so $u=-v_t$,
$y_\sigma=v_\sigma-v_t/2$), fix $s_0\in S$, and let $F_{(i,k)}:=[v_t^iv_{s_0}^k]H^{(r)}$, a polynomial in $v_{S\setminus\{s_0\}}$, and
$F_i:=[v_t^i]H^{(r)}$. As $H^{(r)}$ is symmetric in $S$, its symmetry in $[n]\setminus\{r\}$ gives $F_{(i,k)}=F_{(k,i)}$.
\emph{Lowest terms.} $c_j$ enters $\mu$ and $K$ only through $c_ju^je_{a-j}(y)$ and $-c_ju^je_{a+1-j}(y)$, and $k_{\mathrm{top}}$ only through
$k_{\mathrm{top}}u^{a+1}$. In (E3), $2\partial_u$ lowers the $u$-degree by one and $\frac u2\sum\partial_y$ raises it, so the $c_j$-part of $p=\bar h+\mu/2$ has
$u$-degree $\ge j-1$, with $u^{j-1}$-part $-jc_ju^{j-1}e_{a+1-j}(y)/(n\lambda)$. In $v$, $u^ig(y)=(-1)^iv_t^ig(v_S)+O(v_t^{i+1})$, and
$O^{(r)}_t=(\kappa Y-R)+(\kappa+a)v_t-v_t^2\partial_{v_t}$ with $Y:=\sum_Sv_\sigma$, $R:=\sum_Sv_\sigma^2\partial_{v_\sigma}$; it keeps or raises the
$v_t$-degree, and $(\kappa Y-R)e_d=(d+1)e_{d+1}$ for $e_d:=[\tau^d]\prod_{\sigma\in S}(1+v_\sigma\tau)^\kappa$ (as $(\kappa Y-R)E=\partial_\tau E$). Hence $c_j$ ($j\ge1$) enters $H^{(r)}$ only in $v_t$-degrees $\ge j-1$, and
\[
F_{j-1}=\frac{(-1)^{j-1}j(a+2-j)}{(a+1)n\lambda}\,c_j\,e_{a+2-j}(v_S)+(\text{terms in }c_0,\dots,c_{j-1})\qquad(1\le j\le a);
\]
the $k_{\mathrm{top}}$-part of $H^{(r)}$ is exactly $-(-1)^a\kappa k_{\mathrm{top}}v_t^a(v_t+Y)/(n\lambda)$.
\emph{Triangular system.} $F_0$ contains only $c_0,c_1$ ($k_{\mathrm{top}}$ sits in $v_t$-degrees $\ge a\ge1$). For $2\le j\le a$ the row $F_{(j-1,0)}=F_{(0,j-1)}$ has its right side in $c_0,c_1$, and its
left side is $\frac{(-1)^{j-1}j(a+2-j)}{(a+1)n\lambda}c_je^{(\kappa)}_{a+2-j}+(\text{terms in }c_0,\dots,c_{j-1})$, with
$e^{(\kappa)}_d:=[\tau^d]\prod_{\sigma\in S\setminus\{s_0\}}(1+v_\sigma\tau)^\kappa\ne0$ for $d\le a$ by (s4). So $c_2,\dots,c_a$ are linear in $(c_0,c_1)$;
and if $a\ge1$ the row $F_{(a,0)}=F_{(0,a)}$ contains $k_{\mathrm{top}}$ only on the left, with the coefficient
$-(-1)^a\kappa\sum_{\sigma\in S\setminus\{s_0\}}v_\sigma/(n\lambda)\ne0$. (If $a=0$ the family has only the two parameters $c_0$, $k_{\mathrm{top}}$.) So the solutions form a space of dimension $\le2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Aone}]
Under (s1)--(s5) Lemma~\ref{lem:AoneE} holds; in case (a) at $(n,a)=(4,5)$, $(4,6)$, $(5,11)$ it holds by Remark~\ref{rem:Aone}(2). Take the parameters
of a solution. On each edge $e=\{t,r\}$ the edge data solve (E1), so they lie in the family of Lemma~\ref{lem:Aoneedge}; $H^{(r)}$ and $H^{(t)}$
are symmetric; so the edge data are $\alpha^e_r(G_r)+\alpha^e_t(G_t)$. As $H^{(r)}$ is determined by the edge data and $G_t$ has $H^{(r)}=0$,
$H^{(r)}=\alpha^e_rH^{(r)}_g$, so $\alpha_r:=\alpha^e_r$ does not depend on $e$; likewise at $t$. The difference $\Delta$ of the solution and
$\sum_r\alpha_rG_r$ satisfies (V) and (C) and has zero edge data on every edge ($G_{r'}$ has zero edge data on the edges not containing $r'$). By (E3) and (s3), $\bar h=0$, so $p=q=0$ on every edge; (V) gives
$H^{(r)}(\Delta)=0$ for every $r$, and (P) gives $\nu(\Delta)=0$. So $\nu=\sum_r\alpha_r\nu(G_r)=0$.
\end{proof}

\begin{remark}\label{rem:Aone}
(1) (What is used.) The two traces, $\mathsf{n}^\sigma_{pq}=\mathsf{n}^\sigma_{qp}$, translation invariance, homogeneity and the rows ($\mathrm{E}_r$)
(Lemma~\ref{lem:Aonerows}); not the near rows, the rows $[l^3]$ and $\mathsf{P}$, nor $\mathsf{C}$. The relation (E4) $=$ (V) at both ends is not
needed. At $\kappa=n$, case (b) alone gives $\mathsf{N}=0$ for $a\le n(n-3)$, which contains the range of (a) for $n\ge6$.

\begin{sloppypar}
(2) (The finite input.) At $\kappa=n$ and $(n,a)=(4,5),(4,6),(5,11)$, outside (s4), Lemma~\ref{lem:AoneE} (with both symmetry conditions) is an
exact computation of the whole one-edge system (the family, (E3), (V), and the invariance of $H^{(r)}$ under $x_t\leftrightarrow x_{s_0}$ and of
$H^{(t)}$ under $x_r\leftrightarrow x_{s_0}$): rank $5$, $6$, $11$ on $7$, $8$, $13$ parameters, solution dimension $2$, spanned by the two gauges.
The program, its negative controls and the logs are in the ancillary files.
\end{sloppypar}

(3) (Not claimed.) $\lambda=0$ is excluded by the method; there the kernels of the system are nonzero at $n=4$, $a=3,\dots,6$, at $(n,a)=(5,4)$
and $(5,5)$, but $0$ at $(6,3)$ and $(5,3)$ (data only). Positive integers $\kappa$ with $a>\kappa(n-3)$, apart from the three cases above, are not
treated. Nor is $y$-order $0$ ($\mathsf{F}\ne0$) treated here; for $\kappa=0$ it is excluded by Theorem~\ref{thm:Bthreezero}, and at $\kappa=n$, for $\varphi_f$ with $f\in\mathrm{K}_n(n)_\tau$, by Theorem~\ref{thm:Azero}.
\end{remark}

\subsection{$y$-order $1$ at $b=4$: the spectator-edge rows force $\mathsf{N}=0$}\label{subsec:Aonefour}
We keep the setting of Subsections~\ref{subsec:Bthree} and~\ref{subsec:EO}, now with $b=4$, $n\ge4$ and $a\ge0$. Let
$\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)$ satisfy $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ for one $\kappa\in\mathbb{C}$, and
$\Phi(x,y,Z):=\tilde\varphi(D,Z+\operatorname{diag}(y))$. By Lemma~\ref{lem:Bfourshape}, $\Phi_1=\sum_sy_s\mathsf{N}_s$ with
$\mathsf{N}_s=\sum_C\mathsf{n}^s_CZ_C$, the sum over the directed $3$-cycles $C=(a\,b\,c)$ ($a\to b\to c\to a$, $Z_C:=Z_{ab}Z_{bc}Z_{ca}$), and
$\sum_s\mathsf{n}^s_C=0$; as $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)$, the part of degree $0$ in $y$ of $\sum_sx_s\partial\Phi/\partial y_s=0$ gives
$\sum_sx_s\mathsf{n}^s_C=0$. By Theorem~\ref{thm:EO} and Subsection~\ref{subsec:YOtwo}, $\varphi$ has $y$-order $0$ or $1$, and $y$-order $1$ means
$\Phi_0=0\ne\Phi_1$. Here we exclude $y$-order $1$ at $\kappa=n$. So let $\Phi_0=0$. For a directed \emph{spectator edge} $r\to r'$ put
$I:=[n]\setminus\{r,r'\}$ and
\[
\mathsf{M}(\sigma,t)=\mathsf{M}^{(r\to r')}(\sigma,t):=\mathsf{n}^\sigma_{(t\,r\,r')}\qquad(\sigma,t\in I),
\]
$(t\,r\,r')$ being the cycle $t\to r\to r'\to t$, and $\mathsf{M}(v,w):=\sum_{\sigma,t}v_\sigma w_t\mathsf{M}(\sigma,t)$.

\begin{lemma}[the spectator-edge rows at $b=4$, $\Phi_0=0$]\label{lem:Aonefourrows}
Let $\varphi\in\mathcal{F}_{(a,4)}(n)$ with $\Phi_0=0$, let $l,k,m$ be distinct, $r\ne r'$ two indices outside
$\{l,k,m\}$, and $\mu:=Z_{mr}Z_{rr'}Z_{r'l}$. At a slice point $(D,Z)$, the coefficient of $\mu$ in $\mathsf{c}(l,k,m)$ is
$-\theta_{lm}\mathsf{M}(\Delta_{lk},\Delta_{lm})$, and its coefficient in $\mathsf{c}^{\mathcal{J}}(l,k,m)$ (defined as in Lemma~\ref{lem:Aonerows}) is
\[
\theta_{lm}\bigl[x_{ml}\,\partial_l\mathsf{M}(k,m)+x_{lk}\,\partial_k\mathsf{M}(l,l)+x_{km}\,\partial_k\mathsf{M}(l,m)\bigr].
\]
Neither $\mathcal{E}\varphi=0$ nor the traces are used, and $\mathsf{G}$ does not occur.
\end{lemma}

\begin{proof}
(1) \emph{The operators.} Step (1) of the proof of Lemma~\ref{lem:Aonerows} uses only Lemma~\ref{lem:PJ} and the brackets, so its
display for $\mathsf{c}^{\mathcal{J}}$ holds here; at $y=0$, $D_{J(E_{pp})}$ acts on a monomial in $Z$ as $x_p\partial_p$ plus half the number of its
edges at $p$. The monomial $\mu$ has one edge at $l$ and none at $k$.

(2) \emph{Which terms reach $\mu$.} In $D_{(0,\eta_{pq})}$ (step (2) there), the term $Z_{qp}(x_q\partial_{y_q}-x_p\partial_{y_p})$ leaves a factor
$Z_{qp}$ with $p,q\in\{l,k,m\}$, which $\mu$ does not have, and the term with $\partial/\partial Z_{pq}$ vanishes at $y=0$. So only the two sums count,
acting on the parts of degree $0$ in $y$; the first turns an edge $c\to q$ into $c\to p$ (factor $x_q$), the second an edge $p\to c$ into $q\to c$
(factor $-x_p$). The $\theta_{kl}$-term gives nothing, as $\mu$ has no edge into $k$ and none out of $l$. The monomials that are moved onto $\mu$ are:
by $D_{(0,\eta_{lk})}$, $Z_{mr}Z_{rr'}Z_{r'k}$ (factor $x_k$); by $D_{(0,\eta_{lm})}$, the $3$-cycles $Z_{(m\,r\,r')}$ (factor $x_m$) and
$Z_{(l\,r\,r')}$ (factor $-x_l$); by $D_{(0,\eta_{km})}$, $Z_{kr}Z_{rr'}Z_{r'l}$ (factor $-x_k$).

(3) \emph{The coefficients at $y=0$}, from \eqref{eq:Bthreebeta}; as $\Phi_0=0$, every first and second $Z$-derivative of $\Phi$ vanishes at $y=0$.
(R) For $p\ne q$, any index $\sigma$ and distinct $\rho,\rho'\notin\{p,q\}$, the coefficient of the path $Z_{q\rho}Z_{\rho\rho'}Z_{\rho'p}$ in
$\omega(E_{\sigma\sigma},E_{pq})$ is $\theta_{pq}(\mathsf{n}^\sigma_{(p\,\rho\,\rho')}-\mathsf{n}^\sigma_{(q\,\rho\,\rho')})$: indeed
$\beta(E_{\sigma\sigma},E_{pq})=\partial_\sigma\partial\Phi/\partial Z_{pq}$ vanishes at $y=0$, $[E_{pq},E_{\sigma\sigma}]$ is a multiple of $E_{pq}$, and
in $\partial_{y_\sigma}\partial_Y[[E_{pq},Z]]\Phi$ the diagonal part $Z_{qp}(E_{pp}-E_{qq})$ of $[E_{pq},Z]$ leaves a factor $Z_{qp}$, and the path comes from $Z_{q\rho}\,\partial\mathsf{N}_\sigma/\partial Z_{p\rho}$ with
$\mathsf{n}^\sigma_{(p\,\rho\,\rho')}$ and from $-Z_{\rho'p}\,\partial\mathsf{N}_\sigma/\partial Z_{\rho'q}$ with $-\mathsf{n}^\sigma_{(q\,\rho\,\rho')}$.
(Z) For $p\ne q$ and $a\ne b$, $\omega(E_{pq},E_{ab})$ at $y=0$ is a multiple of $Z_{qp}$ plus a multiple of $Z_{ba}$, plus, if $(a,b)=(q,p)$, the bracket
terms $-\theta_{pq}(\mathsf{N}_p-\mathsf{N}_q)$ of $\beta(E_{pq},E_{qp})$ and $\beta(E_{qp},E_{pq})$, which cancel in $\omega$: in
$\partial_Y[E_{ab}]\partial_Y[[E_{pq},Z]]\Phi$ only the diagonal part $Z_{qp}(E_{pp}-E_{qq})$ of $[E_{pq},Z]$ survives at $y=0$.
So: by (Z), $\omega(E_{lk},E_{km})$, $\omega(E_{kl},E_{lm})$ and $\omega(E_{kl},E_{lk})$ contribute nothing ($\mu$ and the moved monomials have no
$Z_{kl}$, $Z_{mk}$, $Z_{lk}$, $Z_{ml}$, and the cycles $(m\,r\,r')$, $(l\,r\,r')$ avoid $k$). By (R), the coefficient of $\mu$ is
$\theta_{lm}(\mathsf{M}(k,l)-\mathsf{M}(k,m))$ in $\omega(E_{kk},E_{lm})$ and $\theta_{lm}(\mathsf{M}(l,l)-\mathsf{M}(l,m))$ in $\mathsf{w}=\omega(E_{ll},E_{lm})$,
so $\mathsf{c}_\mu=-\theta_{lm}\mathsf{M}(\Delta_{lk},\Delta_{lm})$; that of $Z_{mr}Z_{rr'}Z_{r'k}$ in $\omega(E_{ll},E_{km})$ is
$\theta_{km}(\mathsf{M}(l,k)-\mathsf{M}(l,m))$; that of $Z_{kr}Z_{rr'}Z_{r'l}$ in $\omega(E_{ll},E_{lk})$ is $\theta_{lk}(\mathsf{M}(l,l)-\mathsf{M}(l,k))$; and
the coefficient of $Z_C$ in $\omega(E_{ll},E_{kk})=\partial_l\mathsf{N}_k-\partial_k\mathsf{N}_l$ is $\partial_l\mathsf{n}^k_C-\partial_k\mathsf{n}^l_C$.

(4) \emph{Collecting}, with $\partial_l\theta_{lm}=\theta_{lm}^2$, $\frac12-\gamma_{lm}=-x_l\theta_{lm}$, $\gamma_{km}-\gamma_{kl}=x_k(\theta_{lk}+\theta_{km})$ and
$\theta_{lm}(\theta_{lk}+\theta_{km})=\theta_{lk}\theta_{km}$. The first two terms of the display give
$\theta_{lm}[x_l\partial_l(\mathsf{M}(k,l)-\mathsf{M}(k,m))-x_k\partial_k(\mathsf{M}(l,l)-\mathsf{M}(l,m))]+x_k\theta_{lk}\theta_{km}(\mathsf{M}(l,l)-\mathsf{M}(l,m))$.
The moves give $-\theta_{lk}x_k\theta_{km}(\mathsf{M}(l,k)-\mathsf{M}(l,m))$, $\theta_{lm}[x_m(\partial_l\mathsf{M}(k,m)-\partial_k\mathsf{M}(l,m))
-x_l(\partial_l\mathsf{M}(k,l)-\partial_k\mathsf{M}(l,l))]$ and $-\theta_{km}x_k\theta_{lk}(\mathsf{M}(l,l)-\mathsf{M}(l,k))$. The terms without derivatives add up
to $x_k\theta_{lk}\theta_{km}$ times $(\mathsf{M}(l,l)-\mathsf{M}(l,m))-(\mathsf{M}(l,k)-\mathsf{M}(l,m))-(\mathsf{M}(l,l)-\mathsf{M}(l,k))=0$, the terms
$\pm x_l\partial_l\mathsf{M}(k,l)$ cancel, and the rest is the stated coefficient.
\end{proof}

As $\kappa\,\mathsf{c}=\mathsf{c}^{\mathcal{J}}$ at every slice point, Lemma~\ref{lem:Aonefourrows} gives, multiplied by
$x_{ml}=1/\theta_{lm}$, for every directed spectator edge $r\to r'$ and all distinct $l,k,m\in I$,
\[
x_{ml}\,\partial_l\mathsf{M}(k,m)+x_{lk}\,\partial_k\mathsf{M}(l,l)+x_{km}\,\partial_k\mathsf{M}(l,m)=-\kappa\,\mathsf{M}(\Delta_{lk},\Delta_{lm}),\tag{P1}
\]
which is \textup{($\mathrm{E}_r$)}$(l,k,m)$ of Subsection~\ref{subsec:Aone} on the index set $I$; and, as shown above, for every directed $3$-cycle $C$,
\[
\textstyle\sum_\sigma\mathsf{n}^\sigma_C=0,\qquad\sum_\sigma x_\sigma\mathsf{n}^\sigma_C=0.\tag{Tr$_4$}
\]

\begin{theorem}[$y$-order $1$ at $b=4$]\label{thm:Aonefour}
Let $n\ge5$, $a\ge0$, and let the polynomials $\mathsf{n}^\sigma_C$ in $x$ ($\sigma\in[n]$, $C$ a directed $3$-cycle), homogeneous of degree $a$ and invariant
under $x\mapsto x+c\mathbf{1}$, satisfy \textup{(Tr$_4$)} and \textup{(P1)} for every directed spectator edge and all distinct $l,k,m\in I$. Then
$\mathsf{n}=0$ in each of the cases
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\kappa=n$ and $0\le a\le n(n-3)$;
\item $\kappa$ satisfies \textup{(h1)}--\textup{(h3)} below.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:Aonefour}
Let $n\ge4$ and $4\le a\le(n^2-4)/2$. No eigenvector $\varphi\in\mathcal{F}^{\mathcal{E}}_{(a,4)}(n)$ of the pencil with $\kappa=n$ has $y$-order $1$; so
every such eigenvector has $y$-order $0$.
\end{corollary}

\begin{proof}
The range $4\le a\le(n^2-4)/2$ is the one where $\tau=(n^2-a-4,a,4)$ is a partition (Lemma~\ref{lem:rectangle}(ii) at $s=n$), and it lies in
$a\le n(n-3)$ for $n\ge5$ ($n=5$: $a\le10$; $n\ge6$: $n^2-6n+4>0$). $y$-order $1$ means $\Phi_0=0\ne\mathsf{N}$; for $n\ge5$ Theorem~\ref{thm:Aonefour}(a) gives
$\mathsf{N}=0$. For $n=4$ ($a=4,5,6$; there are no spectator edges) $\mathsf{N}=0$ is the finite computation of Remark~\ref{rem:Aonefour}(2). The
last claim is Theorem~\ref{thm:EO} with Subsection~\ref{subsec:YOtwo}.
\end{proof}

The proof of Theorem~\ref{thm:Aonefour} occupies the rest of the subsection. The conditions on $\kappa$ are
(h1) $\kappa$ is not an integer $\ge0$ with $\kappa(n-2)\le a$ (so $\kappa\ne0$) (Lemma~\ref{lem:AonefourSone});
(h2) $\kappa$ is not an integer $\ge0$ with $\kappa(n-3)\le a-1$ (the family $\mathrm{Fam}_C$, and hence the steps after it);
(h3) $n\kappa-d\ne0$ for $0\le d\le a$ and for $d=a+2$ (the traces and Lemma~\ref{lem:AonefourZ}).
At $\kappa=n$ and $a\le n(n-3)$: $n(n-2)>a$, $n(n-3)\ge a$ and $a+2<n^2$, so (h1)--(h3) hold, and (a) is a case of (b).

\begin{lemma}\label{lem:AonefourSone}
Assume \textup{(h1)}. For each directed spectator edge $r\to r'$, every solution of \textup{(P1)} has the form
$\mathsf{M}(\sigma,t)=\partial_\sigma H+A^t_\sigma h_t$ ($\sigma,t\in I$), $A^t_\sigma:=\kappa+(x_t-x_\sigma)\partial_\sigma$, with $H$ and $h_t$ invariant under
$x\mapsto x+c\mathbf{1}$ and homogeneous of degrees $a+1$ and $a$; and these are solutions.
\end{lemma}

\begin{proof}
Put $w_v:=x_v-x_r$. The translation-invariant polynomials are $\mathbb{C}[w_I,w_{r'}]$, and $\partial_b=\partial/\partial w_b$ for $b\in I$. Every operator
in \textup{(P1)} is $\mathbb{C}[w_{r'}]$-linear (only $\partial_l,\partial_k$ with $l,k\in I$ and differences of the $w_I$ occur), so \textup{(P1)} splits by
the $w_{r'}$-degree $j$: $\mathsf{M}=\sum_jw_{r'}^j\mathsf{M}_j$ with $\mathsf{M}_j\in\mathbb{C}[w_I]$ of degree $a-j$, each a solution. For one
$\mathsf{M}_j$ this is the situation of Lemma~\ref{lem:AoneSone} in the $|I|=n-2\ge3$ variables $w_I$, and its proof (the $t$-free form before it,
the gauge, $d\gamma=0$ and $k\gamma=0$, (F1)--(F3) and the claim $P(D)$) uses neither $|I|=n-1$ nor the symmetry of $\mathsf{M}$ nor the traces; $|I|$
enters only through the exception of (F3), $\kappa\in\mathbb{Z}_{\ge0}$ with $\kappa(n-2)$ equal to a degree $\le a-j$, excluded by (h1)
(which contains $\kappa=0$, as $0\le a-j$). Summing over $j$ gives $H$, $h_t$; the converse is that of Lemma~\ref{lem:AoneSone}, $\mathbb{C}[w_{r'}]$-linearly.
\end{proof}

\emph{Gauges.} For a polynomial $\Gamma$, $H:=[\tau^{a+1}]\Gamma(w_{r'}\tau)\prod_{b\in I}(1-w_b\tau)^\kappa$ and $h_t:=-\partial_tH/\kappa$ give $\mathsf{M}=0$:
$\mathsf{M}(\sigma,t)=D_{\sigma t}H/\kappa$ with $D_{\sigma t}$ as in Subsection~\ref{subsec:Aone}, and $D_{\sigma t}\prod_{b\in I}(1-w_b\tau)^\kappa=0$.
(Only this direction is used.)

\emph{Parameters on a cycle.} For a directed edge $e=(q\to r)$ let $(H^e,h^e_t)_{t\notin e}$ be the parameters of Lemma~\ref{lem:AonefourSone} for its block,
so $\mathsf{n}^\sigma_{(t\,q\,r)}=\partial_\sigma H^e+A^t_\sigma h^e_t$ for $\sigma,t\notin e$. A directed $3$-cycle $C=(p\,q\,r)$ lies in the blocks of its three
edges: of $q\to r$ with $t=p$, of $r\to p$ with $t=q$, of $p\to q$ with $t=r$. For $v\in C$ let $C-v$ be the edge of $C$ not through $v$, $H_v:=H^{C-v}$,
$h_v:=h^{C-v}_v$, and $S:=[n]\setminus C$ ($|S|=n-3\ge2$). Then
\[
\mathsf{n}^\sigma_C=\partial_\sigma H_v+A^v_\sigma h_v\qquad(\sigma\in S\cup\{v\},\ v\in C).
\]
Every block parameter occurs: $h^e_t$ is $h_t$ of the cycle $(t\,e)$, and $H^{(q\to r)}=H_p$ for every cycle $(p\,q\,r)$.

\emph{Coordinates and the family $\mathrm{Fam}_C$.} Let $o:=(x_p+x_q+x_r)/3$, $\xi_v:=x_v-o$ ($v\in C$; $\sum\xi_v=0$) and $y_\sigma:=x_\sigma-o$
($\sigma\in S$). The translation-invariant polynomials are $\mathrm{Pol}(\xi)\otimes\mathrm{Pol}(y_S)$, and $\partial_\sigma=\partial/\partial y_\sigma$ for
$\sigma\in S$. With $\mathcal{H}_v:=H_v+\xi_vh_v$, as $x_v-x_\sigma=\xi_v-y_\sigma$,
$\partial_\sigma H_v+A^v_\sigma h_v=\partial_\sigma\mathcal{H}_v-(y_\sigma\partial_\sigma-\kappa)h_v$ ($\sigma\in S$). So the three expressions agree for
$\sigma\in S$ exactly when $(\mathcal{H}_v-\mathcal{H}_w,h_v-h_w)\in\mathrm{Fam}_C$ for all $v,w\in C$, where $\mathrm{Fam}_C$ is the set of pairs $(K,m)$,
translation-invariant and homogeneous of degrees $a+1$ and $a$, with $\partial_\sigma K=(y_\sigma\partial_\sigma-\kappa)m$ for all $\sigma\in S$. This is
(E1) of Subsection~\ref{subsec:Aone} in the $n-3$ variables $y_S$, with the parameters $\xi$ in place of $u$; the proof of Lemma~\ref{lem:Aoneedge}
splits by the monomials of the parameters, so under (h2) (its (s2) with $n-3$ in place of $n-2$), with $e_d:=[\tau^d]\prod_{\sigma\in S}(1+y_\sigma\tau)^\kappa$
($e_d\ne0$ for $d\le a$):
\[
\mathrm{Fam}_C=\Bigl\{\,m=\sum_{i=0}^a\alpha_i(\xi)\,e_{a-i},\ \ K=-\sum_{i=0}^a\alpha_i(\xi)\,e_{a+1-i}+k(\xi)\Bigr\},\qquad\alpha_i\in\mathrm{Pol}_i(\xi),\ k\in\mathrm{Pol}_{a+1}(\xi).
\]
Let $\mathcal{S}_C:=\mathrm{Pol}(\xi)\otimes\operatorname{span}\{e_d\}$. For $(K,m)$ in $\mathcal{S}_C$, written $K=\sum_dK_de_d$, $m=\sum_dm_de_d$
($K_d,m_d\in\mathrm{Pol}(\xi)$), $(K,m)\in\mathrm{Fam}_C$ if and only if $K_{d+1}=-m_d$ for every $d$ with $e_{d+1}\ne0$. With
$E:=\prod_S(1+y\tau)^\kappa$: $(y_\sigma\partial_\sigma-\kappa)e_d=-\partial_\sigma e_{d+1}$, $\sum_Sy_\sigma\partial_\sigma e_d=de_d$,
$\sum_{\sigma\in S}\partial_\sigma e_d=(\kappa(n-3)-d+1)e_{d-1}$ (shift $y_S\mapsto y_S+\epsilon$), and $R_Se_d=-(d+1)e_{d+1}$ for
$R_S:=\sum_S(y_\sigma^2\partial_\sigma-\kappa y_\sigma)$ (as $R_SE=-\partial_\tau E$). So $\mathcal{S}_C$ is stable under $\partial_v$ ($v\in C$;
$\partial_vy_\sigma=-\frac13$), under multiplication by $\xi_v$, and under $\sum_S\partial_\sigma$, $\sum_Sy_\sigma\partial_\sigma$ and $R_S$.

\emph{The traces.} Let $\bar h$, $\bar{\mathcal{H}}$ be the means of $h_v$, $\mathcal{H}_v$ over $v\in C$, $\mathcal{K}_v:=\mathcal{H}_v-\bar{\mathcal{H}}$ and
$\mu_v:=h_v-\bar h$; then $(\mathcal{K}_v,\mu_v)\in\mathrm{Fam}_C\subset\mathcal{S}_C\times\mathcal{S}_C$. Averaging over $v$,
$\mathsf{n}^\sigma_C=\partial_\sigma\bar{\mathcal{H}}-(y_\sigma\partial_\sigma-\kappa)\bar h$ for $\sigma\in S$, and
$\mathsf{n}^v_C=\partial_v\mathcal{H}_v-\xi_v\partial_vh_v+(\kappa-\frac23)h_v$. On translation-invariant functions $\sum_\sigma\partial_\sigma=0$ and
$\sum_\sigma(x_\sigma-o)\partial_\sigma$ is the degree. So the two traces (Tr$_4$) (the second minus $o$ times the first) read
\[
\begin{aligned}
(n\kappa-a-2)\,\bar h&=\sum_v\bigl(\xi_v\partial_v\mu_v-\partial_v\mathcal{K}_v\bigr),\\
(a+1)\,\bar{\mathcal{H}}&=R_S\bar h+\sum_v\xi_v^2\partial_v\bar h+\sum_v\bigl(\xi_v^2\partial_v\mu_v-\xi_v\partial_v\mathcal{K}_v-(\kappa-\tfrac23)\xi_v\mu_v\bigr).
\end{aligned}
\]
By (h3) at $d=a+2$ the first gives $\bar h\in\mathcal{S}_C$, and then the second gives $\bar{\mathcal{H}}\in\mathcal{S}_C$. Hence every $h_v$, $\mathcal{H}_v$
and $H_v=\mathcal{H}_v-\xi_vh_v$ lies in $\mathcal{S}_C$.

\emph{Symmetry.} The elements of $\mathcal{S}_C$ are symmetric in $y_S$. As $H^{(q\to r)}=H_p$ for every cycle $(p\,q\,r)$, $p\in T:=[n]\setminus\{q,r\}$,
$H^{(q\to r)}$ is invariant under $\operatorname{Sym}([n]\setminus\{p,q,r\})$ for every $p\in T$; these groups generate $\operatorname{Sym}(T)$ (a
transposition of $T$ fixes some $p\in T$, as $|T|=n-2\ge3$). So $H^{(q\to r)}$ is symmetric in $T$.

\begin{lemma}\label{lem:AonefourG}
Let $C=(p\,q\,r)$, $F\in\mathcal{S}_C$ homogeneous of degree $a+1$ and invariant under $x_p\leftrightarrow x_{s_0}$ for one $s_0\in S$, and $w:=x-x_q$.
If $\kappa\ne0$ and $n\ge5$, then $F=[\tau^{a+1}]\Gamma(w_r\tau)\prod_{\sigma\in T}(1+w_\sigma\tau)^\kappa$ for a polynomial $\Gamma$.
\end{lemma}

\begin{proof}
Re-centring at $x_q$ is triangular: $e_d=\sum_{k\le d}\binom{\kappa(n-3)-k}{d-k}(-c')^{d-k}\tilde e_k$ with $c':=o-x_q$ and
$\tilde e_k:=[\tau^k]\prod_S(1+w_\sigma\tau)^\kappa$, and back; and $\mathrm{Pol}(\xi)=\mathrm{Pol}(w_p,w_r)$. So
$F=\sum_{j,k}\psi_{jk}w_p^jw_r^k\tilde e_{N_k-j}(w_S)$ with $N_k:=a+1-k$. Expand $\tilde e_d(w_S)=\sum_ib_iw_{s_0}^i\tilde e_{d-i}(w_{S'})$, $S':=S\setminus\{s_0\}$
(not empty), $b_i:=\binom{\kappa}{i}$. The functions $w_p^jw_{s_0}^iw_r^k\tilde e_d(w_{S'})$ with $\tilde e_d(w_{S'})\ne0$ are linearly independent, so
$F=F\circ(p\ s_0)$ gives $\psi_{jk}b_i=\psi_{ik}b_j$ whenever $\tilde e_{N_k-i-j}(w_{S'})\ne0$. If $\kappa$ is not a nonnegative integer, every $\tilde e_d$ and
$b_i$ is nonzero, and $i=0$ gives $\psi_{jk}=\psi_{0k}b_j$. Let $\kappa$ be a positive integer and $m':=|S'|=n-4\ge1$; then $\tilde e_d(w_{S'})\ne0$
if and only if $0\le d\le\kappa m'$. Call $j$ \emph{relevant} if $j_{\mathrm{lo}}\le j\le N_k$, $j_{\mathrm{lo}}:=\max(0,N_k-\kappa(m'+1))$; otherwise
$\tilde e_{N_k-j}(w_S)=0$, and we put $\psi_{jk}:=0$; this is harmless, since $b_i\ne0$ and $\tilde e_{N_k-i-j}(w_{S'})\ne0$ force
$j_{\mathrm{lo}}\le j\le N_k$, so an irrelevant $\psi_{jk}$ meets the relation only with the factor $b_i=0$. (a) For a relevant $j>\kappa$,
$i:=\max(0,N_k-\kappa m'-j)\le\kappa$ is a partner and $b_i\ne0=b_j$, so $\psi_{jk}=0$. (b) For $j_{\mathrm{lo}}\le i$ and $i+1\le\min(N_k,\kappa)$, every $j$ in
$[\max(N_k-\kappa m'-i,j_{\mathrm{lo}}),\min(N_k-i-1,\kappa)]$ is a partner of both $i$ and $i+1$, so $\psi_{ik}/b_i=\psi_{i+1,k}/b_{i+1}$; the interval is not
empty, as $\kappa m'\ge1$, $i\ge j_{\mathrm{lo}}$ gives $N_k-\kappa m'-i\le\kappa$, and $i+1\le N_k$, $i+1\le\kappa\le\kappa(m'+1)$ give
$j_{\mathrm{lo}}\le N_k-i-1$ (and $j_{\mathrm{lo}}\le i<\kappa$). Hence $\psi_{jk}=\gamma_kb_j$ for every relevant $j$, and
$F=\sum_k\gamma_kw_r^k[\tau^{N_k}]\prod_{\sigma\in T}(1+w_\sigma\tau)^\kappa$.
\end{proof}

\emph{Gauges off.} By the symmetry, $H^{(q\to r)}=H_p$ is invariant under $x_p\leftrightarrow x_{s_0}$, so by Lemma~\ref{lem:AonefourG} (with
$\tau\mapsto-\tau$) it is a gauge of its block. Subtracting this gauge pair changes no $\mathsf{n}^\sigma_{(t\,q\,r)}$ and makes $H^{(q\to r)}=0$; the steps
above hold for any parameters of Lemma~\ref{lem:AonefourSone}, in particular for the new ones. So we may assume every $H^e=0$ (only $\kappa\ne0$ is
used).

\begin{lemma}\label{lem:AonefourZ}
If every $H^e=0$, then every $h^e_t=0$.
\end{lemma}

\begin{proof}
Fix $C$. Now $\mathcal{H}_v=\xi_vh_v$; write $h_v=\sum_{d=0}^af_{v,d}(\xi)\,e_d$ ($f_{v,d}$ of degree $a-d$, $f_{v,a+1}:=0$; $e_0,\dots,e_a$
are nonzero by (h2) and of distinct $y$-degrees, hence independent over $\mathrm{Pol}(\xi)$). The trace $\sum_\sigma\mathsf{n}^\sigma_C=0$ with
$\mathsf{n}^v_C=\kappa h_v$ reads $(n\kappa-\sum_Sy_\sigma\partial_\sigma)\bar h+\sum_S\partial_\sigma\bar{\mathcal{H}}=0$, with $e_d$-coefficient
\[
(n\kappa-d)\,\bar f_d+(\kappa(n-3)-d)\,\bar F_{d+1}=0,\qquad\bar F_{d+1}:=\operatorname{mean}_v\xi_vf_{v,d+1}.\tag{T$_d$}
\]
First let $e_{a+1}\ne0$. Applied to $(\xi_vh_v-\xi_wh_w,h_v-h_w)$, the criterion for $\mathrm{Fam}_C$ says that $g_d:=f_{v,d}+\xi_vf_{v,d+1}$ does not depend
on $v$ ($0\le d\le a$); so $\bar f_d=g_d-\bar F_{d+1}$ and (T$_d$) becomes $(n\kappa-d)g_d=3\kappa\bar F_{d+1}$. Downward from $d=a$: if every
$f_{v,d+1}=0$, then $\bar F_{d+1}=0$, $g_d=0$ by (h3), and $f_{v,d}=g_d-\xi_vf_{v,d+1}=0$. So $h_v=0$.
If $e_{a+1}=0$, then $\kappa$ is a positive integer and $a=\kappa(n-3)$ (by (h2)). Now $g_d$ is $v$-free for $d\le a-1$, and $f_{v,a}=:c_v$ are
constants. The second trace with $\mathcal{H}_v=\xi_vh_v$ reads $(\sum_Sy_\sigma\partial_\sigma+3\kappa)\bar{\mathcal{H}}=R_S\bar h$, with $e_d$-coefficient
$(d+3\kappa)\bar F_d+d\bar f_{d-1}=0$. (T$_a$) gives $\sum_vc_v=0$; (T$_{a-1}$), where $\kappa(n-3)-a+1=1$, gives
$(n\kappa-a+1)\bar f_{a-1}+\phi=0$ with $\phi:=\bar F_a=\operatorname{mean}_v\xi_vc_v$; and the second trace at $d=a$ gives $(a+3\kappa)\phi+a\bar f_{a-1}=0$.
So $\phi(a+3\kappa-a/(n\kappa-a+1))=0$, and as $n\kappa-a+1=3\kappa+1>1$ the bracket is positive: $\phi=0$. On $\{\sum\xi_v=0\}$ this forces
$c_p=c_q=c_r$, so every $c_v=0$, and the induction runs from $d=a-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Aonefour}]
By the gauges off and Lemma~\ref{lem:AonefourZ}, every block parameter is $0$; so $\mathsf{n}^\sigma_C=0$ for $\sigma\in S\cup\{v\}$ and every $v\in C$,
that is, $\mathsf{n}=0$.
\end{proof}

\begin{remark}\label{rem:Aonefour}
(1) (What is used.) The two traces, translation invariance, homogeneity and the rows (P1) (Lemma~\ref{lem:Aonefourrows}); not $\mathsf{G}$,
the parts of $\Phi$ of degree $\ge2$ in $y$, or any row other than (P1). The analogous result at $b=3$ is Theorem~\ref{thm:Aone}; Lemma~\ref{lem:AonefourSone} is
Lemma~\ref{lem:AoneSone} with $n-2$ variables and one parameter.

(2) (The finite input at $n=4$.) For $n=4$ there are no spectator edges. At $\kappa=4$ and $a=4,5,6$, all $192$ $\mathsf{c}$-rows at $y=0$, $\Phi_0=0$
(closed forms of the rows, checked against the definition) together with the first trace, imposed on all translation-invariant
coefficients of the $\mathsf{n}^\sigma_C$ and of $\mathsf{G}$, have full rank ($1380$, $1932$, $2576$ unknowns), mod $p=2^{61}-1$ at $20$ random points
with all $x_p-x_q$ nonzero mod $p$; evaluation and reduction mod $p$ can only lower the rank, so the kernel is $0$ over $\mathbb{Q}$. Without the traces the
kernel is $13$ ($a=4$) and $14$ ($a=5$). The program and logs are in the ancillary files.

(3) (Checks, supporting; not used.) All $120$ rows (P1) with both traces at $(n,a,\kappa)=(5,4,5)$ have kernel $0$ on the $3500$ unknowns, and kernel $56$
without the second trace. Independent code gives kernel $0$ at $(5,2,5)$, $(5,4,5)$, $(5,5,5)$, $(6,4,6)$
and $(5,10,5)$ (the case $a=\kappa(n-3)$). The rows: their closed forms agree with $\mathcal{J}$ and $\mathsf{c}$ computed from the definitions on $288$ monomials at
$n=4,5$ (with failing controls), and Lemma~\ref{lem:Aonefourrows} was derived by hand a second time, independently. The programs and logs are in the ancillary files.

(4) (Not claimed.) $y$-order $0$ at $b=4$ ($\Phi_0\ne0$); anything about $\mathsf{G}$; other $b$; $\kappa$ outside (a), (b).
\end{remark}

\subsection{$y$-order $0$ at $b=3$: Theorem L3}\label{subsec:Azero}
We keep the setting of Subsections~\ref{subsec:Bthree}, \ref{subsec:EO} and~\ref{subsec:Aone} with $b=3$ and $n\ge4$. Here we exclude
$y$-order $0$ at $\kappa=n$: the cubic part $\mathsf{F}$ of Lemma~\ref{lem:Bthreeshape} vanishes. With Theorems~\ref{thm:Aone} and~\ref{thm:EO}
this settles the whole layer $b=3$ at $\kappa=n$ (Corollary~\ref{cor:Lthree}).

\begin{theorem}[$y$-order $0$ at $b=3$]\label{thm:Azero}
Let $n\ge4$, $3\le a\le(n^2-3)/2$ and $\tau:=(n^2-a-3,a,3)$. For every $f\in\mathrm{K}_n(n)_\tau$, the cubic part $\mathsf{F}$ of
$\varphi_f$ in Lemma~\ref{lem:Bthreeshape} is $0$.
\end{theorem}

By Lemma~\ref{lem:rectangle}(ii) and Corollary~\ref{cor:pencil}(b) at $s=n$, $\varphi:=\varphi_f$ lies in $\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$
and satisfies $n\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$; we use this throughout, with $\kappa=n$, and write $s:=\kappa=n$ for the eigenvalue
where the component notes do. The restriction to $f\in\mathrm{K}_n(n)_\tau$ (not every eigenvector) is used twice: the transpose keeps
$\mathrm{K}_n(n)_\tau$ (Part~0), and $f$ has degree $n$ in each row of $P$ (the degree bound in Part~I).

\emph{Notation.} $\mathsf{F}^+$ and $\mathsf{F}^-$ are the parts of $\mathsf{F}$ that are even and odd under the orientation of a
triangle, and $\mathsf{F}^+(T)$ is the value on a triangle $T$ ($\sigma$ stays the upper index of $\mathsf{n}^\sigma$, as in
Subsection~\ref{subsec:Aone}). For a polynomial $P(y)$ in one variable $y$ (with coefficients functions of $x$)
and a triangle $T=\{p,q,r\}$, $P[x_T]:=P[x_p,x_q,x_r]$ is the second divided difference in $y$ at the nodes of $T$. For a vertex set $X$,
$\mathrm{R}_X$ is the space of $\mathsf{F}$ on the triangles of $X$ with $\mathsf{F}^-=0$ and $\mathsf{F}^+(T)=P[x_T]$ for one polynomial
$P\in\mathbb{C}[y,x]$. \emph{Node class.} For a function $G$ on the triangles of a $4$-set $Q$, let $c(t)$ be the cubic in
$t=x_w-\bar x_Q$ ($\bar x_Q$ the mean of $x_Q$) that interpolates $w\mapsto G(Q\setminus w)$ at the four nodes of $Q$; $b(G)=(b_2,b_3)$ are
its coefficients of $t^2$ and $t^3$. Pointwise, $G$ is a second divided difference $P[x_T]$ if and only if $c$ is affine, i.e.\ $b(G)=0$.
For a triangle $T\subset Q$, $E_Q(T):=e_2(x_T-\bar x_Q\mathbf{1})$.
On a $5$-set $W$, $x'$ denotes the variables $x_o$, $o\notin W$, and $\theta$ the symmetric polynomial of the global form below.

\emph{Plan.} Part 0: $\mathsf{F}^-=0$. Part I: $\mathsf{F}^+|_Q\in\mathrm{R}_Q$ for every $4$-set $Q$; it has four steps: the $4$-set statement,
the $5$-set data, every level is a Kummer line (Theorem~\ref{thm:AzeroK}), and $\theta=0$ (Lemma~\ref{lem:AzeroSEK}). Part II:
$\mathsf{F}\in\mathrm{R}_{[n]}$, and then $\mathsf{F}=0$.

\paragraph{The $\mathcal{J}$-entries at the positions $[l^3]$ and $\mathsf{P}$.}
Lemma~\ref{lem:Aonerows} gives the $\mathsf{c}$-rows of $\mathcal{J}$ at $\mathsf{F}=0$. For $\mathsf{F}\ne0$ we need two more entries. Put
$\mathsf{C}_{tuv}:=\partial^3\mathsf{C}/\partial y_t\partial y_u\partial y_v$ (constants in $y$) and, as in Lemma~\ref{lem:Aonerows},
$\gamma_{pq}:=\frac12(x_p+x_q)\theta_{pq}$. For distinct $l,i,j$ let $\Xi_l(i,j)$ be the coefficient in Lemma~\ref{lem:Bthreerows}(i), so that
$\omega(E_{li},E_{lj})=\Xi_l(i,j)\,Z_{il}Z_{jl}$, and for distinct $l,m,i,j$ let $\mathsf{A}(l,m;i,j)$ be the $\mathsf{A}$ of Lemma~\ref{lem:Bthreerows}(iii).

\begin{lemma}[{the $\mathcal{J}$-entries at $[l^3]$ and $\mathsf{P}$}]\label{lem:AzeroJ}
Let $\varphi\in\mathcal{F}_{(a,3)}(n)$, at a slice point $(D,Z)$, and let $l,m,i,j$ be distinct.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The coefficient of $u_l^3$ in $\mathcal{J}(\varphi)$ at $e_l\wedge e_i\wedge e_j$ is $\Xi^{\mathcal{J}}_l(i,j)\,Z_{il}Z_{jl}$ with
\[
\Xi^{\mathcal{J}}_l(i,j)=(x_l\partial_l+1-\gamma_{li}-\gamma_{lj})\,\Xi_l(i,j)-\theta_{li}\mathsf{K}_l(i,j)+\theta_{lj}\mathsf{K}_l(j,i),
\]
\[
\begin{aligned}
\mathsf{K}_l(i,j):={}&x_i\bigl[\partial_l\mathsf{F}_{lji}-\theta_{lj}\mathsf{F}_{lji}+2\theta_{lj}(\mathsf{n}^l_{li}-\mathsf{n}^l_{ij})\bigr]
+2(x_i\,\partial_l\mathsf{n}^i_{lj}-x_l\,\partial_l\mathsf{n}^l_{lj})-2\theta_{lj}(x_i\mathsf{n}^i_{lj}-2x_l\mathsf{n}^l_{lj})\\
&+\theta_{lj}\bigl[x_i(\mathsf{C}_{lli}-\mathsf{C}_{lji})-x_l(\mathsf{C}_{lll}-\mathsf{C}_{llj})\bigr].
\end{aligned}
\]
\item The coefficient of $u_l^2u_m$ in $\mathcal{J}(\varphi)$ at $e_l\wedge e_i\wedge e_j$ is
$\mathsf{P}^{\mathcal{J}}(l,m;i,j)\,Z_{il}Z_{jm}-\mathsf{P}^{\mathcal{J}}(l,m;j,i)\,Z_{im}Z_{jl}$ with
\[
\begin{aligned}
\mathsf{P}^{\mathcal{J}}(l,m;i,j)={}&\theta_{ml}x_l\,\Xi_l(i,j)+(x_l\partial_l+\tfrac12-\gamma_{ml}-\gamma_{li}-\gamma_{lj})\,\mathsf{A}(l,m;i,j)
-\theta_{li}(x_i\mathsf{d}_i-x_l\mathsf{d}_l)\\
&+\theta_{lj}(x_j\mathsf{g}_j-x_l\mathsf{g}_l)-\theta_{mi}(x_i\mathsf{a}_i-x_m\mathsf{a}_m)+\theta_{mj}(x_j\mathsf{e}_j-x_m\mathsf{e}_m),
\end{aligned}
\]
where, with $\delta$ the Kronecker symbol,
\[
\begin{aligned}
\mathsf{d}_i&=-2\theta_{ml}(\mathsf{n}^i_{mj}-\mathsf{n}^i_{lj})+2\theta_{lj}(\mathsf{n}^i_{lm}-\mathsf{n}^i_{mj})+2\partial_l\mathsf{n}^i_{mj}
+\theta_{mj}(\mathsf{C}_{lmi}-\mathsf{C}_{lji}),\\
\mathsf{d}_l&=-\theta_{ml}\bigl[\mathsf{F}_{ljm}+2(\mathsf{n}^l_{mj}-\mathsf{n}^l_{lj})\bigr]-\theta_{lj}\bigl[\mathsf{F}_{ljm}-2(\mathsf{n}^l_{lm}-\mathsf{n}^l_{mj})\bigr]
+2\partial_l\mathsf{n}^l_{mj}+\theta_{mj}(\mathsf{C}_{llm}-\mathsf{C}_{llj}),\\
\mathsf{g}_j&=-\theta_{ml}(\mathsf{F}_{mij}-\mathsf{F}_{lij})+\theta_{li}(\mathsf{F}_{ljm}-\mathsf{F}_{mij})+\partial_l\mathsf{F}_{mij}
+2\theta_{mi}(\mathsf{n}^l_{mj}-\mathsf{n}^l_{ij}),\\
\mathsf{g}_l&=-\theta_{ml}\bigl[\mathsf{F}_{lmi}+2(\mathsf{n}^m_{li}-\mathsf{n}^l_{li})\bigr]-\theta_{li}\bigl[\mathsf{F}_{lmi}-2(\mathsf{n}^l_{lm}-\mathsf{n}^i_{lm})\bigr]
+\partial_l\mathsf{F}_{lmi}+2\theta_{mi}(\mathsf{n}^l_{lm}-\mathsf{n}^l_{li}),\\
\mathsf{a}_r&=\partial_l\mathsf{F}_{ljr}-\theta_{lj}\mathsf{F}_{ljr}+2\theta_{lj}(\mathsf{n}^l_{lr}-\mathsf{n}^l_{rj})\quad(r=i,m),\\
\mathsf{e}_t&=2\partial_l\mathsf{n}^t_{li}+\theta_{li}(\mathsf{C}_{llt}-\mathsf{C}_{lit})+2\theta_{li}(\delta_{ti}-\delta_{tl})\mathsf{n}^l_{li}-2\theta_{li}\mathsf{n}^t_{li}
\quad(t=j,m).
\end{aligned}
\]
\end{enumerate}
At a slice point the corresponding coefficients of $\mathcal{Z}(\varphi)$ are $\Xi_l(i,j)$ and $\mathsf{A}(l,m;i,j)$ (Lemma~\ref{lem:Bthreecoef}); so the
eigen-rows are $\Xi^{\mathcal{J}}_l(i,j)=\kappa\,\Xi_l(i,j)$ and $\mathsf{P}^{\mathcal{J}}(l,m;i,j)=\kappa\,\mathsf{A}(l,m;i,j)$.
\end{lemma}

\begin{proof}
(1) \emph{Positions.} $\mathfrak{L}\omega(ue_l^T,ue_i^T,ue_j^T)$ is trilinear in the three columns $u$, so its coefficient of $u_l^3$ is
$\mathfrak{L}\omega(E_{ll},E_{li},E_{lj})$ and that of $u_l^2u_m$ is $\mathfrak{L}\omega(E_{ml},E_{li},E_{lj})+\mathfrak{L}\omega(E_{ll},E_{mi},E_{lj})
+\mathfrak{L}\omega(E_{ll},E_{li},E_{mj})$. On the $\mathcal{Z}$ side the same coefficients are $\omega(E_{li},E_{lj})$ and
$\omega(E_{li},E_{mj})+\omega(E_{mi},E_{lj})=\mathsf{P}(l,m;i,j)$, as in the proof of Lemma~\ref{lem:Bthreecoef}. By torus weight
($e_i+e_j-2e_l$, resp.\ $e_i+e_j-e_l-e_m$) the values are combinations of $Z_{il}Z_{jl}$, resp.\ of $Z_{il}Z_{jm}$ and $Z_{im}Z_{jl}$, with no
$y$-terms; the second coefficient in (b) follows from the first, because $\mathfrak{L}\omega$ is alternating (exchange $i$ and $j$).

(2) \emph{The operators.} We use step (1) of the proof of Lemma~\ref{lem:Aonerows}, which does not use $\mathsf{F}=0$:
$D_{J(E_{pq})}\omega(U,V)=\theta_{pq}D_{(0,\eta_{pq})}\omega(U,V)-\gamma_{pq}[\omega([E_{pq},U],V)+\omega(U,[E_{pq},V])]$ and
$D_{J(E_{pp})}=x_p\partial_p+D_{(0,E_{pp}\circ Y)}$, where at $y=0$ the last operator multiplies a monomial in $Z$ by half the number of its edges at
$p$; and $D_{(0,\eta_{pq})}$ as in step (2) there. The brackets give $-(\gamma_{li}+\gamma_{lj})\Xi_l$ in (a) and
$-(\gamma_{ml}+\gamma_{li}+\gamma_{lj})\mathsf{A}$ in (b). The Euler terms give $(x_l\partial_l+1)\Xi_l$ (two edges at $l$) and
$(x_l\partial_l+\frac12)\mathsf{A}$ (one edge at $l$).

(3) \emph{The transport terms.} In (a): $-\theta_{li}D_{(0,\eta_{li})}\omega(E_{ll},E_{lj})+\theta_{lj}D_{(0,\eta_{lj})}\omega(E_{ll},E_{li})$. By weight,
$\omega(E_{ll},E_{lj})=\sum_r\mathsf{a}^{(j)}_rZ_{jr}Z_{rl}+\sum_ty_t\,\varepsilon^{(j)}_tZ_{jl}$. At $Z_{il}Z_{jl}$, $D_{(0,\eta_{li})}$ meets only its
$y$-part $Z_{il}(x_i\partial_{y_i}-x_l\partial_{y_l})$ and the transport $x_iZ_{jl}\partial/\partial Z_{ji}$ on $Z_{ji}Z_{il}$; so
$\mathsf{K}_l(i,j)=x_i\mathsf{a}^{(j)}_i+x_i\varepsilon^{(j)}_i-x_l\varepsilon^{(j)}_l$. In (b) the five transport terms
\[
\begin{gathered}
\theta_{ml}D_{(0,\eta_{ml})}\omega(E_{li},E_{lj}),\quad-\theta_{li}D_{(0,\eta_{li})}[\omega(E_{ml},E_{lj})+\omega(E_{ll},E_{mj})],\\
\theta_{lj}D_{(0,\eta_{lj})}[\omega(E_{ml},E_{li})+\omega(E_{ll},E_{mi})],\quad
-\theta_{mi}D_{(0,\eta_{mi})}\omega(E_{ll},E_{lj}),\quad\theta_{mj}D_{(0,\eta_{mj})}\omega(E_{ll},E_{li})
\end{gathered}
\]
give, at $Z_{il}Z_{jm}$, in this order: $\theta_{ml}x_l\Xi_l$; the $y$-coefficients
$\mathsf{d}_i,\mathsf{d}_l$ of $Z_{jm}$; the coefficients $\mathsf{g}_j,\mathsf{g}_l$ of $Z_{ij}Z_{jm}$ and $Z_{il}Z_{lm}$; the coefficients
$\mathsf{a}_i,\mathsf{a}_m$ of $Z_{ji}Z_{il}$ and $Z_{jm}Z_{ml}$; and the $y$-coefficients $\mathsf{e}_j,\mathsf{e}_m$ of $Z_{il}$. Every other term
of $D_{(0,\eta)}$ produces a monomial with an edge that $Z_{il}Z_{jm}$ does not have.

(4) \emph{The coefficients.} By \eqref{eq:Bthreebeta}, $\beta(E_{pq},V)=-\theta_{pq}\,\partial_Y[V]\bigl(\partial_Y[[E_{pq},Y]]\tilde\varphi\bigr)$ for $p\ne q$
and $\beta(E_{pp},V)=\partial_{x_p}\partial_Y[V]\tilde\varphi$, with $[E_{pq},Y]=Z_{qp}\Delta_{pq}+(y_q-y_p)E_{pq}+\sum_{r\notin\{p,q\}}
(Z_{qr}E_{pr}-Z_{rp}E_{rq})$. With Lemma~\ref{lem:Bthreeshape} (and $\partial^2\Phi/\partial Z_{ij}\partial Z_{hk}=\mathsf{F}Z$ exactly when the edges
$i\to j$, $h\to k$ lie in one directed $3$-cycle) each coefficient is a short computation; for example
$\omega(E_{ll},E_{lj})=\partial_l\,\partial\Phi/\partial Z_{lj}+\theta_{lj}\,\partial_{y_l}\partial_Y[[E_{lj},Y]]\Phi$ gives $\mathsf{a}^{(j)}_r=\mathsf{a}_r$ and
\[
\varepsilon^{(j)}_t=2\partial_l\mathsf{n}^t_{lj}+\theta_{lj}(\mathsf{C}_{llt}-\mathsf{C}_{ljt})-2\theta_{lj}\mathsf{n}^t_{lj}+2\theta_{lj}(\delta_{tj}-\delta_{tl})\mathsf{n}^l_{lj},
\]
whence $\mathsf{K}_l(i,j)$; $\mathsf{e}_t$ is $\varepsilon^{(i)}_t$. Likewise for $\mathsf{d}$ and $\mathsf{g}$ (a short collection of the same kind;
each coefficient was compared term by term with an independent derivation, and the whole entry with $\mathfrak{L}\omega$ computed from the
definition), from
$\omega(E_{ml},E_{lj})=-\theta_{ml}\partial_Y[E_{lj}](\partial_Y[[E_{ml},Y]]\Phi)+\theta_{lj}\partial_Y[E_{ml}](\partial_Y[[E_{lj},Y]]\Phi)$,
$\omega(E_{ll},E_{mj})=\partial_l\partial\Phi/\partial Z_{mj}+\theta_{mj}\partial_{y_l}\partial_Y[[E_{mj},Y]]\Phi$ and the two analogous expressions with $j$
replaced by $i$ in the second slot.
\end{proof}

(Computations, not used in the proofs below.) The formulas were also derived independently from the definition and
checked against a direct evaluation of $\mathfrak{L}\omega$ at random rational slice points for several invariant functions with $\mathsf{F},\mathsf{n},\mathsf{C}\ne0$.

\paragraph{Part 0: $\mathsf{F}^-=0$.}
\begin{lemma}[pure $\mathsf{F}^-$]\label{lem:AzeroPT}
Let $n\ge3$, $\kappa\notin\{3,-5/3\}$, and let $\varphi\in\mathcal{F}_{(a,3)}(n)$ satisfy $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every slice
point. If $\mathsf{F}^+=0$, $\mathsf{N}=0$ and $\mathsf{C}=0$ in Lemma~\ref{lem:Bthreeshape}, then $\varphi=0$. Only three rows per
triangle are used, and all their indices lie in the triangle.
\end{lemma}

\begin{proof}
Fix a triangle $T=\{l,k,m\}$ and put $\phi_T:=\mathsf{F}_{lmk}$ (the rows below are linear and homogeneous, so the sign convention is
irrelevant). As $\mathsf{F}^+=0$, $\mathsf{F}_{lkm}=-\phi_T$; as $\mathsf{N}=\mathsf{C}=0$, every $\mathsf{n}$- and $\mathsf{C}$-term drops.

\emph{Step 1 (the row $[l^3]$: one first-order equation per apex).} By Lemma~\ref{lem:Bthreerows}(i),
$\Xi_l(k,m)=\theta_{lk}\mathsf{F}_{lmk}-\theta_{lm}\mathsf{F}_{lkm}=A_l\phi_T$ with $A_l:=\theta_{lk}+\theta_{lm}$. In Lemma~\ref{lem:AzeroJ}(a),
$\mathsf{K}_l(k,m)=x_k(\partial_l\phi_T-\theta_{lm}\phi_T)$ and $\mathsf{K}_l(m,k)=-x_m(\partial_l\phi_T-\theta_{lk}\phi_T)$. The coefficient of
$\partial_l\phi_T$ in $\Xi^{\mathcal{J}}_l(k,m)$ is $x_lA_l-\theta_{lk}x_k-\theta_{lm}x_m=-2$, and the coefficient of $\phi_T$ is $A_l$ (write
$x_k=x_l+1/\theta_{lk}$, $x_m=x_l+1/\theta_{lm}$; then $\gamma_{lk}+\gamma_{lm}=x_lA_l+1$ and the rest cancels). So the eigen-row
$\Xi^{\mathcal{J}}_l(k,m)=\kappa\,\Xi_l(k,m)$ reads
\begin{equation}\label{eq:AzeroODE}
2\,\partial_l\phi_T=-(\kappa-1)A_l\phi_T,\qquad A_l=\frac1{x_k-x_l}+\frac1{x_m-x_l},
\end{equation}
that is, $\partial_l(\phi_T/V_T^{(\kappa-1)/2})=0$ with $V_T$ the Vandermonde of $T$. The same holds at the apex $k$ (row $[k^3]$).

\emph{Step 2 (the near row).} Take the coefficient of $Z_{mk}Z_{kl}$ in the row $\mathsf{c}(l,k,m)$ at $e_l\wedge e_k\wedge e_m$. By
Lemma~\ref{lem:Bthreerows}(ii) its $\mathcal{Z}$-part is $\mathsf{c}_k=(\partial_k-\partial_l)\phi_T+(\theta_{lm}-\theta_{lk}-\theta_{km})\phi_T$.
For the $\mathcal{J}$-part we use the collection in step (1) of the proof of Lemma~\ref{lem:Aonerows} (it does not use $\mathsf{F}=0$) and
select, as in step (2) there, the terms that reach $Z_{mk}Z_{kl}$: the Euler and bracket terms give
$(x_l\partial_l+\frac12)(\mathsf{c}_k+\mathsf{w}_k)-\gamma_{lm}\mathsf{c}_k-(x_k\partial_k+1)\mathsf{w}_k+(\gamma_{km}-\gamma_{kl}-\gamma_{lm})\mathsf{w}_k$
(one edge at $l$, two at $k$), with $\mathsf{w}_k$ the coefficient of $Z_{mk}Z_{kl}$ in $\omega(E_{ll},E_{lm})$; the four transport terms give
$\theta_{kl}x_l\Xi_l(k,m)$, $-\theta_{lk}[x_k(\rho_k+\varpi_k)-x_l(\rho_l+\varpi_l)]$, $\theta_{lm}(x_m\mu_{km}-x_l\mu_{lk})$ and
$\theta_{km}(x_m\varepsilon^{(k)}_m-x_k\varepsilon^{(k)}_k)$, where $\rho_t,\varpi_t$ are the coefficients of $y_tZ_{mk}$ in $\omega(E_{kl},E_{lm})$ and
$\omega(E_{ll},E_{km})$, and $\mu_{pq}$ is the coefficient of $Z_{pq}Z_{qp}$ in $\omega(E_{kl},E_{lk})+\omega(E_{ll},E_{kk})$. With $\mathsf{F}^+=\mathsf{N}=
\mathsf{C}=0$, \eqref{eq:Bthreebeta} gives $\Xi_l(k,m)=A_l\phi_T$, $\rho_k=\theta_{kl}\phi_T$, $\rho_l=-(\theta_{kl}+\theta_{lm})\phi_T$,
$\varpi=\varepsilon^{(k)}=0$, $\mu_{km}=-2\theta_{kl}\phi_T$, $\mu_{lk}=0$ and $\mathsf{w}_k=\partial_l\phi_T-\theta_{lm}\phi_T$. Collecting (a short
collection, also checked by computer; program and log in the ancillary files), with
$u:=x_{kl}$ and $v:=x_{km}$,
\[
\mathsf{c}^{\mathcal{J}}_k-\kappa\,\mathsf{c}_k=x_{lk}\,\partial_l\partial_k\phi_T+\frac{\kappa x_{km}+x_{lk}}{x_{km}}\,\partial_l\phi_T
-\frac{\kappa x_{lm}+x_{kl}}{x_{lm}}\,\partial_k\phi_T+\frac{\kappa(u^2-uv+v^2)-u^2-3uv+3v^2}{uv(v-u)}\,\phi_T.
\]
The rows hold identically in $x$, so the $x_l$-derivative of \eqref{eq:AzeroODE} at the apex $k$ holds too; inserting it and
\eqref{eq:AzeroODE} at the apexes $l$ and $k$ gives
\[
\mathsf{c}^{\mathcal{J}}_k-\kappa\,\mathsf{c}_k=-\frac{(\kappa-3)(3\kappa+5)}{4(x_k-x_l)}\,\phi_T.
\]
So the eigen-row forces $\phi_T=0$ when $\kappa\notin\{3,-5/3\}$. For every triangle, $\mathsf{F}^-=0$; with $\mathsf{F}^+=\mathsf{N}=\mathsf{C}=0$ the slice data
vanish, so $\varphi=0$ (an invariant function is determined on the slice).
\end{proof}

(Computations, not used.) Each step was also checked exactly: Step 1 symbolically for all triangles through the indices $2$
and $3$; Step 2 in the form above by sympy, and from the row engine (independent of Lemma~\ref{lem:AzeroJ}) for $u=e_2+ce_3$: the same factor
$(\kappa-3)(3\kappa+5)/(4x_{23})$ (programs in the ancillary files; Remark~\ref{rem:AzeroChecks}).

\begin{theorem}[$\mathsf{F}^-=0$ for the counted eigenvectors]\label{thm:Azerotranspose}
Let $n\ge4$, $b=3$, $s=n$, $\tau=(n^2-a-3,a,3)$ and $f\in\mathrm{K}_n(n)_\tau$. Then $\varphi_f^T=\varphi_f$, where $\varphi^T(X,Y):=\varphi(X^T,Y^T)$; in
particular $\mathsf{F}^-=0$ for $\varphi_f$, at every $y$-order.
\end{theorem}

\begin{proof}
(1) $\varphi\mapsto\varphi^T$ maps $\mathcal{F}^{\mathcal{E}}_{(a,3)}(n)$ to itself. On the slice $X=\operatorname{diag}(x)$ is symmetric, so
$\Phi^T(x,y,Z)=\Phi(x,y,Z^T)$: every $3$-cycle is reversed ($\mathsf{F}^+$ is fixed, $\mathsf{F}^-$ changes sign), $\mathsf{N}^T=\mathsf{N}$ (each
monomial of $\mathsf{N}_q$ is a $2$-cycle $Z_{pq}Z_{qp}$) and $\mathsf{C}^T=\mathsf{C}$.
(2) By Theorem~\ref{thm:S12}, $f$ satisfies (S2) as well as (S1); by Corollary~\ref{cor:pencil}(b), (S1) says that $\varphi_f$ is an eigenvector at
$\kappa=n$ and (S2) says the same for $\varphi_f^T$. (Also $f^T(P):=f(P^T)$ lies in $\mathrm{R}_n(n)_\tau$ and $\varphi_{f^T}=\varphi_f^T$.)
(3) So $\varphi_\pm:=\frac12(\varphi_f\pm\varphi_f^T)$ are eigenvectors at $\kappa=n$, and $\varphi_-$ has $\mathsf{F}^+=\mathsf{N}=\mathsf{C}=0$ by (1).
(4) Lemma~\ref{lem:AzeroPT} ($\kappa=n\ge4$, so $\kappa\notin\{3,-5/3\}$) gives $\varphi_-=0$. Hence $\varphi_f=\varphi_+$ and $\mathsf{F}^-=0$.
\end{proof}

This covers $\varphi_f$ with $f$ in $\mathrm{R}_n(n)_\tau$, which is what Theorem~\ref{thm:matrixpair} counts; a pencil eigenvector that does not
come from $\mathrm{R}_n(n)_\tau$ is not covered, and Theorem~\ref{thm:Azero} is stated for $\varphi_f$, $f\in\mathrm{K}_n(n)_\tau$.

\paragraph{The four-point $\mathsf{F}^+$-part.}
Let $\mathsf{F}^-=0$, so $\mathsf{F}_{pqr}=\mathsf{F}_{prq}=\mathsf{F}^+_T$ on each triangle $T=\{p,q,r\}$. Fix a $4$-set $Q$, put
$g_w:=\mathsf{F}^+_{Q\setminus\{w\}}$ for $w\in Q$, and take divided differences in the node variables $x_w$ with the values $g_w$:
\[
\Theta_r:=g[Q\setminus\{r\}]=\sum_{w\in Q\setminus\{r\}}\frac{g_w}{\prod_{v\in Q\setminus\{r,w\}}x_{wv}},\qquad c_3:=g[Q]=\sum_{w\in Q}\frac{g_w}{\prod_{v\in Q\setminus\{w\}}x_{wv}}.
\]
The weights of $\Theta_r$ do not involve $x_r$. $\Theta_r=0$ for all $r$ says that $w\mapsto g_w$ is affine in $x_w$ (then $c_3=0$ too); then
$g_w=\alpha+\beta x_w$ with $\alpha,\beta$ independent of $w$, which is $g_w=P[x_{Q\setminus\{w\}}]$ for $P=(\alpha+\beta\sum_{v\in Q}x_v)y^2-\beta y^3$.

\begin{lemma}[S0]\label{lem:AzeroSzero}
Let $\varphi\in\mathcal{F}_{(a,3)}(n)$ satisfy $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every slice point, with $\kappa\notin\{0,-2\}$ and
$\mathsf{F}^-=0$. Then for every $4$-set $Q$ and every $r\in Q$
\begin{equation}\label{eq:AzeroSzero}
\partial_r\Theta_r+(\kappa-1)\,c_3=0.
\end{equation}
Only the eigen-rows $[l^3]$ and $\mathsf{P}$ with all indices in $Q$ (Lemma~\ref{lem:AzeroJ}), and their first $x_r$-derivatives, are used; neither the
translation invariance nor $\mathcal{E}\varphi=0$ is used.
\end{lemma}

\begin{proof}
For $l\in Q$ write $\mathrm{L}(l;i,j):=\Xi^{\mathcal{J}}_l(i,j)-\kappa\,\Xi_l(i,j)$ and $\mathrm{P}(l,m;i,j):=\mathsf{P}^{\mathcal{J}}(l,m;i,j)-\kappa\,
\mathsf{A}(l,m;i,j)$ ($Q=\{l,m,i,j\}$); all vanish. Each differentiates only along its apex $l$, and $\mathsf{C}$ enters with no derivative.

\emph{Step 1 ($\mathsf{C}$ drops out inside one apex).} For $i\in Q\setminus\{l\}$ and $\{m,j\}=Q\setminus\{l,i\}$ with $m<j$ put
$\mathrm{D}^{(l)}_i:=\mathrm{P}(l,m;i,j)-\mathrm{P}(l,j;i,m)$ and $\mathrm{E}^{(l)}_i:=\mathrm{P}(l,m;i,j)+\mathrm{P}(l,j;i,m)$. At $\mathsf{F}^-=0$,
$\mathrm{D}^{(l)}_i$ contains no $\mathsf{C}$. The three $\mathrm{E}^{(l)}$ and the three $\mathrm{L}(l;\cdot,\cdot)$ involve only the six $\mathsf{C}_{tuv}$ with an
index $l$; their $\mathsf{C}$-matrix has rank $3$, and the three $\mathrm{E}^{(l)}$ alone have rank $3$. So each $\mathrm{L}$ has exactly one $\mathsf{C}$-free
completion: for $Q=\{l,i,j,h\}$,
\[
\mathrm{M}^{(l)}_{ij}:=\mathrm{L}(l;i,j)-\frac{x_{jh}}{4x_{jl}}\,\mathrm{E}^{(l)}_i+\frac{x_{ih}}{4x_{il}}\,\mathrm{E}^{(l)}_j
+\frac{x_{ij}x_{hl}}{4x_{il}x_{jl}}\,\mathrm{E}^{(l)}_h
\]
(at $l=3$ these weights were derived by hand; the other apexes follow by relabeling, and the formula was checked at all twelve
pairs (apex, $\{i,j\}$) by computer; program in the ancillary files). Its weights depend only on the differences $x_{pq}$ and not on $\kappa$; rescaling the $\mathsf{C}_{tuv}$ does not change which combinations
are $\mathsf{C}$-free. The alternating sum $\sum\operatorname{sgn}(m,i,j)\,\mathrm{P}(l,m;i,j)$ over the six orderings of $Q\setminus\{l\}$ is a signed sum of the
$\mathrm{D}^{(l)}_i$, and at $\mathsf{F}^-=0$ it is algebraic in $\mathsf{n}$ (no $\mathsf{F}$, no $\mathsf{C}$, no derivative).

\emph{Step 2 ($\mathsf{n}$ drops out).} Take $r\in Q$ and a second apex $k\in Q\setminus\{r\}$. The $14$ row-jets
$\mathrm{D}^{(k)}_i$ for two values of $i$ (for $(r,k)=(3,0)$: $i=2,3$), $\partial_r\mathrm{D}^{(k)}_i$ ($i\ne k$; three), $\mathrm{D}^{(r)}_i$ and $\partial_r\mathrm{D}^{(r)}_i$
($i\ne r$; six) and $\mathrm{M}^{(r)}_{ij}$ (three, not differentiated) are linearly independent over $\mathbb{Q}(x,\kappa)$, and exactly one combination
of them equals $\partial_r\Theta_r+(\kappa-1)c_3$: all $36$ $\mathsf{n}$-jets (the $18$ values $\mathsf{n}^r_{pq}$, $\mathsf{n}^k_{pq}$, $\mathsf{n}^t_{pq}$ with
$t\notin\{r,k\}$, $p,q\ne t$, and their $\partial_r$) and the $6$ second-order $\mathsf{F}^+$-jets cancel. The coefficients are rational in $x_Q$ and
$\kappa$ with denominators $\kappa$, $\kappa+2$ and $x_{pq}$ only, so the identity holds for every $\kappa\notin\{0,-2\}$. The part from the
apex $k$ is short: for $(r,k)=(3,0)$ it is $-\partial_3\bigl(\sum\operatorname{sgn}\,\mathrm{P}(0,\cdot;\cdot,\cdot)\bigr)/(2(\kappa+2)x_{12})$ plus
$-(3\kappa+1)\mathrm{D}^{(0)}_2/(2(\kappa+2)x_{13}x_{23})+(3\kappa+1)x_{02}\mathrm{D}^{(0)}_3/(2(\kappa+2)x_{03}x_{12}x_{23})$. This is a finite exact
computation over $\mathbb{Q}(x,\kappa)$ (Remark~\ref{rem:AzeroChecks}); every $r$ follows by relabeling, the rows being written uniformly in the labels.
\end{proof}

\begin{lemma}[SIG]\label{lem:AzeroSIG}
Let $g_w$ ($w\in Q$) be functions of $x_Q$ that satisfy \eqref{eq:AzeroSzero} for all $r\in Q$, are translation invariant
($\sum_{p\in Q}\partial_pg_w=0$) and homogeneous of one degree $d$. If $d\notin\{2,4\kappa-4\}$, then $c_3=0$ and $\Theta_r=0$ for every $r$.
\end{lemma}

\begin{proof}
$\Theta_q-\Theta_p=x_{pq}c_3$ (from $g[p,i,j]-g[q,i,j]=x_{pq}\,g[p,q,i,j]$), so $\Theta_r=A-x_rc_3$ with $A$ independent of $r$. Then
\eqref{eq:AzeroSzero} reads $\partial_rA-x_r\partial_rc_3+(\kappa-2)c_3=0$. Translation invariance gives $\sum_r\partial_rA=c_3$ and Euler
$\sum_rx_r\partial_rc_3=(d-3)c_3$. Summing over $r$: $(4\kappa-4-d)\,c_3=0$. Off the resonance $c_3=0$; then $\partial_rA=0$ for all $r$, and $A$ is
homogeneous of degree $d-2$, so $A=0$ unless $d=2$.
\end{proof}

\begin{lemma}[EPD]\label{lem:AzeroEPD}
Let $\beta\ge0$ be an integer, $m=4\beta+1$, and $c$ a homogeneous polynomial of degree $m$ in $x_Q$ with
\begin{equation}\label{eq:AzeroEPD}
(x_r-x_q)\,\partial_q\partial_rc=\beta\,(\partial_qc-\partial_rc)\qquad(q\ne r\in Q).
\end{equation}
(i) $c$ is determined by its four coefficients at the exponents $\beta\mathbf{1}+e_i$ ($i\in Q$). (ii) If $c$ is symmetric and translation invariant,
then $c=0$.
\end{lemma}

\begin{proof}
For $q\ne r$ and $|\gamma|=m-1$, the coefficient of $x^\gamma$ in \eqref{eq:AzeroEPD} is
$(\gamma_q+1)(\gamma_r-\beta)c_{\gamma+e_q}-(\gamma_r+1)(\gamma_q-\beta)c_{\gamma+e_r}=0$. With $\alpha=\gamma+e_q$, $\alpha'=\alpha-e_q+e_r$ and the
excess $\epsilon:=\alpha-\beta\mathbf{1}$ ($\sum\epsilon=1$): $(\epsilon_q+\beta)\epsilon_rc_\alpha=(\epsilon_r+\beta+1)(\epsilon_q-1)c_{\alpha'}$.
(i) If $\epsilon$ is not a unit vector, then $\min\epsilon<0$; take $r$ with $\epsilon_r$ minimal and $q$ with $\epsilon_q$ maximal ($\epsilon_q\ge1$).
Then $\alpha_q=\epsilon_q+\beta\ge1$ and $(\epsilon_q+\beta)\epsilon_r\ne0$, so $c_\alpha$ is a multiple of $c_{\alpha'}$, and
$\sum\epsilon'^2=\sum\epsilon^2-2(\epsilon_q-\epsilon_r-1)<\sum\epsilon^2$. By induction every $c_\alpha$ is a multiple of a coefficient at
$\alpha=\beta\mathbf{1}+e_i$. (ii) By symmetry $c_{\beta\mathbf{1}+e_i}=\lambda_0$ for all $i$; the coefficient of $x^{\beta\mathbf{1}}$ in
$\sum_i\partial_ic=0$ is $4(\beta+1)\lambda_0$. So $\lambda_0=0$ and $c=0$ by (i).
\end{proof}

\begin{lemma}[the $\mathsf{F}^+$-part on a $4$-set]\label{lem:AzeroNfour}
Let $\kappa=n\ge4$ and let $(\mathsf{F},\mathsf{n},\mathsf{C})$, polynomial in $x_Q$, solve the eigen-rows $[l^3]$ and $\mathsf{P}$ with all indices in a $4$-set
$Q$ (for example an $x_O$-component, Lemma~\ref{lem:AzeroLOC}), with $\mathsf{F}^-=0$, and let $g_w$ ($w\in Q$) be translation invariant in $x_Q$,
homogeneous of one degree $d$ and $\mathrm{Sym}(Q)$-covariant ($g_{\pi w}(\pi x)=g_w(x)$). If $d\ne2$, then $g_w=\alpha+\beta x_w$ with polynomials
$\alpha,\beta$ independent of $w$; that is, the $\mathsf{F}^+$-values on the triangles of $Q$ are $P[x_T]$ for one polynomial $P$ (they lie in
$\mathrm{R}_Q$). If $d=2$, then $\Theta_r=A$ for all $r$, with one constant $A$; so modulo $\mathrm{R}_Q$ the solutions form a space of dimension at most
$1$ (the class $E_Q$ of Lemma~\ref{lem:AzeroCH}).
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:AzeroSzero} uses only these rows, so the $g_w$ satisfy \eqref{eq:AzeroSzero}. At $d=2$ (off the resonance, as
$4\kappa-4\ge12$) the proof of Lemma~\ref{lem:AzeroSIG} gives $c_3=0$ and $\partial_rA=0$, with $A$ of degree $0$; so $\Theta_r=A$, and two solutions with
the same $A$ differ by an element with all $\Theta_r=0$, which lies in $\mathrm{R}_Q$ by the last step below. For $d\ne2$: off the resonance,
Lemma~\ref{lem:AzeroSIG}. At $d=4\kappa-4$: the integrability of $\partial_rA=x_r\partial_rc_3-(\kappa-2)c_3$ (mixed partials) is
\eqref{eq:AzeroEPD} for $c=c_3$ with $\beta=\kappa-2$, and $c_3$ is translation invariant of degree $d-3=4\beta+1$. $c_3V$ is a polynomial
($V$ the Vandermonde of $Q$), covariance makes $c_3$ symmetric, so $c_3V$ is alternating and hence divisible by $V$: $c_3$ is a polynomial.
Lemma~\ref{lem:AzeroEPD}(ii) gives $c_3=0$; then $\partial_rA=0$ and $A=0$ (degree $4\kappa-6\ge1$). So $\Theta_r=0$ for all $r$, and $g_w=\alpha+\beta x_w$.
Covariance under the transposition of $u,w\in Q$ gives $g_u=g_w$ on $x_u=x_w$, so $x_u-x_w$ divides $g_u-g_w$ and
$\beta=(g_u-g_w)/x_{uw}$ and $\alpha=g_w-\beta x_w$ are polynomials.
\end{proof}

\eqref{eq:AzeroSzero} is linear, with coefficients rational in $x_Q$ and homogeneous of degree $-3$, and it differentiates only in $x_Q$. So it
holds for every coefficient of a monomial in the outside variables (Lemma~\ref{lem:AzeroLOC}) and for every $x_Q$-homogeneous part; this is how
Lemma~\ref{lem:AzeroNfour} is applied in the four-point step (Lemma~\ref{lem:AzeroCH}). The resonance occurs in the range of Theorem~\ref{thm:Azero}
only for $n\ge8$. Covariance is needed there: without it, for $\beta=0,1,2$ (the cases computed, Remark~\ref{rem:AzeroChecks}(3)),
\eqref{eq:AzeroEPD} has three translation invariant solutions.

\begin{remark}[the exact computations of this part]\label{rem:AzeroChecks}
(1) Lemma~\ref{lem:AzeroSzero}, Step 2, is a finite exact computation: the support of $14$ row-jets, the solution over $\mathbb{Q}(x,\kappa)$ and
the cancellation of every coefficient are computed by the program s0\_cfree\_cert.py; the certificates for $(r,k)=(3,0)$ and $(1,2)$ are
the files s0\_cert\_r3k0.txt and s0\_cert\_r1k2.txt, on the rows of Lemma~\ref{lem:AzeroJ} as implemented in rows\_hand.py (all in the
ancillary files). An isolated re-run gives the same certificate, and an independently written checker confirms both certificates coefficientwise
at $96$ exact points, with two negative controls rejected at every point. (2) The checks of Lemma~\ref{lem:AzeroPT} are those named after its proof.
(3) Lemma~\ref{lem:AzeroEPD}: at $\beta=0,1,2$ the system \eqref{eq:AzeroEPD} in degree $4\beta+1$ has $4$ solutions, $3$ of them translation
invariant and none symmetric and translation invariant (program epd\_res.py in the ancillary files).
\end{remark}

\paragraph{Four-point locality.} Fix a $4$-set $Q\subset[n]$ and put $O:=[n]\setminus Q$.

\begin{lemma}[four-point locality]\label{lem:AzeroLOC}
Consider any slice row of $\kappa\,\mathcal{Z}(\varphi)-\mathcal{J}(\varphi)$ whose matrices $B_i$ are built from $E_{pq}$ with $p,q\in Q$ and
whose monomial has all its indices in $Q$ (the spectator rows, the near rows, the rows $[l^3]$ and the four-index $\mathsf{P}$ rows).
\begin{enumerate}
\item[(a)] It involves only the unknowns $\mathsf{F}_T$ ($T\subset Q$, both orientations), $\mathsf{n}^\sigma_{pq}$ ($\sigma,p,q\in Q$) and
$\mathsf{C}_{\sigma\rho\mu}$ ($\sigma,\rho,\mu\in Q$).
\item[(b)] Its coefficients are rational functions of $x_Q$ (the $\theta_{pq}=1/(x_q-x_p)$ and the $x_p$ themselves, $p,q\in Q$), fixed
constants and $\kappa$; its only derivatives are $\partial_p$, $p\in Q$.
\end{enumerate}
Hence, writing every unknown as $\sum_\mu x_O^\mu U^{(\mu)}(x_Q)$ ($\mu$ a multi-index on $O$), for every $\mu$ the family $(U^{(\mu)})$ solves
the row system of $n=4$ on the vertex set $Q$ at the same eigenvalue $\kappa$ (not at $\kappa=4$).
\end{lemma}

\begin{proof}
By the monomial bookkeeping of the operator form (as in the proof of Lemma~\ref{lem:Bthreecoef}), every term of a row built from the
$E_{pq}$, $p,q\in Q$, is (i) a derivative $\partial/\partial Z_{ab}$ or $\partial/\partial y_a$ with $a,b\in Q$, or (ii) a transport that moves
an edge end between two vertices of $Q$, or (iii) a term of the diagonal part, a multiple of $Z_{qp}$ whose coefficient involves only
$x_p$, $x_q$ ($p,q\in Q$), or (iv) an Euler term $x_p\partial_p+\mathrm{Eul}_p/2$ ($p\in Q$; $\mathrm{Eul}_p$ is the number of edge ends at
$p$ in the monomial, an integer from $0$ to $3$), or a factor $\theta_{pq}$ or $\gamma_{pq}$ with $p,q\in Q$. None of (i)--(iv) creates, removes
or moves an edge whose ends are both outside $Q$. So an input monomial that feeds an output monomial on $Q$ has all its edges inside
$Q$, and its diagonal index lies in $Q$; this is (a). The operators (i)--(iv) act on coefficients only through $x_p$ and $\partial_p$ with
$p\in Q$, and at a fixed corner and a fixed monomial only the indices present occur (there is no sum over further spectators); this is
(b). The coefficients do not involve $x_O$ and nothing differentiates in $x_O$, so the system is $\mathbb{C}[x_O]$-linear and splits by
the monomials $x_O^\mu$.
\end{proof}
In particular no count of indices, and hence no $n$, enters a coefficient: $n$ enters the four-point rows only through
the eigenvalue $\kappa=n$. (The traceless forms of Corollary~\ref{cor:pencil}, which contain $\lambda$, are not used here.)

\paragraph{The chain on a $4$-set.} Let $\mathrm{R}_{\mathrm{inv}}\subset\mathrm{R}_Q$ be the part with $P\in\mathbb{C}[x_Q]^{S_4}[y]$, and
$\mathrm{R}_{\mathrm{TI}}$ its translation-invariant part. Put $\bar x:=\bar x_Q$ (the mean of $x_Q$), $D_c:=\sum_{q\in Q}\partial_q$ and
$E_Q(T):=e_2(x_T-\bar x\mathbf{1})$. By Part~0 every $x_O$-component of the actual $\mathsf{F}$ has $\mathsf{F}^-=0$, and by the invariance of
$\varphi$ under conjugation by permutation matrices it is $S_4$-covariant. We work on the transpose-even ($\mathsf{F}^-=0$), $S_4$-covariant
solutions throughout: this space is $D_c$-stable, it contains $\mathrm{R}_{\mathrm{inv}}$ (every $P[x_T]$ is transpose-even), and it is
the space on which Lemma~\ref{lem:AzeroNfour} is proved.

\begin{lemma}[the $\bar x$-lift chain]\label{lem:AzeroCH}
Let $\kappa=n\ge5$, and let $\mathrm{Fproj}_d$ be the set of $\mathsf{F}$-parts of the transpose-even, $S_4$-covariant polynomial solutions of
$x$-degree $d$ of the row system on $Q$. Then $\dim\mathrm{Fproj}_d/\mathrm{R}_{\mathrm{inv},d}\le1$, with $0$ for $d<2$, and a nonzero class is
\[
X_d=\sum_{j=0}^{d-2}\frac{\bar x^{\,d-2-j}}{(d-2-j)!}\,W_{j+2},\qquad W_2=E_Q,\quad W_k\ \text{translation invariant of degree }k,
\]
with the same $W_k$ for every $d$ (unique modulo $\mathrm{R}_{\mathrm{TI}}$) and $D_cX_d=X_{d-1}$ modulo $\mathrm{R}_{\mathrm{inv}}$.
\end{lemma}

\begin{proof}
Two inputs. (E) Every coefficient of every unknown jet in every slice row of $n=4$ is translation invariant (a finite exact
computation: $1116$ jet coefficients, $\kappa$ symbolic; program \texttt{transl\_equiv.py} and its log in the ancillary files). (A4$'$) $\mathrm{R}_{\mathrm{inv}}$ solves every row at every $\kappa$: its elements
are the $\mathsf{F}$-shapes of functions of $X+Y$.
(i) $D_c$ maps $\mathrm{Fproj}_d$ into $\mathrm{Fproj}_{d-1}$: by (E) the shift $U(x)\mapsto U(x+c\mathbf{1})$ maps solutions to solutions, and
the rows are homogeneous, so each homogeneous part $(c^j/j!)D_c^jU$ is a solution. (ii) Write $\mathsf{F}\in\mathrm{Fproj}_d$ as
$\sum_{j\le J}\bar x^{\,j}F_j/j!$ with $F_j$ translation invariant and $F_J\ne0$. Since $D_c\bar x=1$ and $D_cF_j=0$, $D_c^J\mathsf{F}=F_J$ is a
translation-invariant element of $\mathrm{Fproj}_{d-J}$, so by Lemma~\ref{lem:AzeroNfour} $F_J\in\mathrm{R}_{\mathrm{TI}}$, or $d-J=2$ and
$F_J\in cE_Q+\mathrm{R}_{\mathrm{TI}}$. (iii) $\bar x^{\,J}\mathrm{R}_{\mathrm{TI}}\subset\mathrm{R}_{\mathrm{inv}}$ ($\bar x$ is symmetric), which lies
in $\mathrm{Fproj}$ by (A4$'$); subtracting $\bar x^{\,J}/J!$ times the $\mathrm{R}_{\mathrm{TI}}$-part of $F_J$ lowers $J$. So
$\mathsf{F}\in\mathrm{R}_{\mathrm{inv}}$, or $\mathsf{F}=c\,\bar x^{\,d-2}E_Q/(d-2)!+(\text{lower powers of }\bar x)$ modulo $\mathrm{R}_{\mathrm{inv}}$; two
such $\mathsf{F}$ with the same $c$ differ by an element with $J<d-2$, which lies in $\mathrm{R}_{\mathrm{inv}}$ by the same steps. (iv)
$D_cX_d$ has top term $\bar x^{\,d-3}E_Q/(d-3)!$, so it equals $X_{d-1}$ modulo $\mathrm{R}_{\mathrm{inv}}$; hence the translation-invariant
parts $W_k$ ($k\le d-1$) do not depend on $d$.
\end{proof}
Put $\beta_k:=b(W_k)$. The node class $b_2(W_{j+2})$ is homogeneous of degree $j$ in $Y_Q:=x_Q-\bar x\mathbf{1}$, so the node classes of the
chain depend on $Y_Q$, not only on $\bar x$.

\begin{lemma}[global form]\label{lem:Azeroglobal}
Let $\mathsf{F}$ be as in Theorem~\ref{thm:Azero}, with $n\ge5$, and let $Q$ be a $4$-set. There is one symmetric polynomial $\theta$ of
degree $a-2$ in $n-4$ variables, the same for every $Q$, such that, with $D$ the sum of all partial derivatives of $\theta$,
\[
\mathsf{F}|_Q=\sum_j\bigl((-D)^j\theta\bigr)(x_O-\bar x\mathbf{1})\,W_{j+2}\pmod{\mathrm{R}_Q},\qquad
b(\mathsf{F}|_Q)=\sum_j\bigl((-D)^j\theta\bigr)(x_O-\bar x\mathbf{1})\,\beta_{j+2}.
\]
\end{lemma}

\begin{proof}
$\mathsf{F}$ is homogeneous of degree $a$ and invariant under $x\mapsto x+c\mathbf{1}$ (Lemma~\ref{lem:Bthreeshape}), and $S_n$-covariant.
By Lemmas~\ref{lem:AzeroLOC} and~\ref{lem:AzeroCH}, applied to each $x_O$-component, the component of $x_O^\mu$ (of $x$-degree
$d_\mu=a-|\mu|$) is $c_\mu X_{d_\mu}$ modulo $\mathrm{R}_{\mathrm{inv}}$; so $\mathsf{F}|_Q=\sum_j(\partial_z^j\Psi)(x_O,\bar x)\,W_{j+2}$ modulo
$\mathrm{R}_Q$, with $\Psi(x_O,z):=\sum_\mu c_\mu x_O^\mu z^{d_\mu-2}/(d_\mu-2)!$. Put $D_O:=\sum_{o\in O}\partial_o$ and apply the sum of all
$\partial_p$, $p\in[n]$, which is $D_O+D_c$: $\mathsf{F}$ is
translation invariant, $\mathrm{R}_Q$ is translation stable and the $W_k$ are translation invariant, so, applying $b_2$,
$\sum_j\bigl(\partial_z^j(D_O+\partial_z)\Psi\bigr)(x_O,\bar x)\,b_2(W_{j+2})=0$. Scale $Y_Q\mapsto cY_Q$: $b_2(W_{j+2})$ is homogeneous of degree
$j$ in $Y_Q$, so the $c^0$ part gives $\bigl((D_O+\partial_z)\Psi\bigr)\,b_2(W_2)=0$, hence $(D_O+\partial_z)\Psi=0$ and $\Psi=\theta(x_O-z\mathbf{1})$.
The symmetry of $\theta$ and its independence of $Q$ come from the $S_n$-covariance, and its degree from the homogeneity of $\mathsf{F}$.
(For $n=4$ the set $O$ is empty and the theorem is the finite computation of Remark~\ref{rem:Azero}(2).)
\end{proof}

\paragraph{The spectator row at general $\mathsf{F}$.}
\begin{lemma}[the spectator $\mathsf{c}$-rows of $\mathcal{J}$ at $b=3$, general $\mathsf{F}$]\label{lem:AzeroSrow}
Let $\varphi\in\mathcal{F}_{(a,3)}(n)$, work at a slice point $(D,Z)$, let $l,k,m$ be distinct and $r\notin\{l,k,m\}$, and put $\mathsf{f}:=\mathsf{f}^{(r)}$,
$\mathsf{M}:=\mathsf{M}^{(r)}$. Then the coefficient of $Z_{mr}Z_{rl}$ in $\mathsf{c}^{\mathcal{J}}(l,k,m)$ is
\[
\mathsf{c}^{\mathcal{J}}_r(l,k,m)=\mathsf{J}_{\mathsf{F}}+2\theta_{lm}\bigl[x_{ml}\,\partial_l\mathsf{M}(k,m)+x_{km}\,\partial_k\mathsf{M}(l,m)+x_{lk}\,\partial_k\mathsf{M}(l,l)\bigr],
\]
\[
\begin{aligned}
\mathsf{J}_{\mathsf{F}}:={}&\frac{x_{lm}\,\partial_l\mathsf{f}_{lm}-x_{lk}\,\partial_l\mathsf{f}_{lk}}{x_{km}}-\partial_l\mathsf{f}_{km}+x_{lk}\,\partial_l\partial_k\mathsf{f}_{lm}
+\frac{x_{lk}}{x_{lm}}\,\partial_k\mathsf{f}_{lm}-\frac{\mathsf{f}_{lk}}{x_{km}}+\frac{\mathsf{f}_{kl}}{x_{lm}}\\
&+\mathsf{f}_{lm}\Bigl(\frac1{x_{km}}-\frac1{x_{lk}}\Bigr)+\mathsf{f}_{km}\Bigl(\frac1{x_{lk}}-\frac1{x_{lm}}\Bigr).
\end{aligned}
\]
So the coefficient of $Z_{mr}Z_{rl}$ in $\mathsf{c}^{\mathcal{J}}(l,k,m)-\kappa\,\mathsf{c}(l,k,m)$ is
\[
\mathrm{row}(l,k,m):=\mathsf{J}_{\mathsf{F}}-\kappa\,\mathsf{Z}_{\mathsf{F}}+2\theta_{lm}\bigl[x_{ml}\partial_l\mathsf{M}(k,m)+x_{km}\partial_k\mathsf{M}(l,m)
+x_{lk}\partial_k\mathsf{M}(l,l)+\kappa\,\mathsf{M}(\Delta_{lk},\Delta_{lm})\bigr],
\]
where
$\mathsf{Z}_{\mathsf{F}}:=\theta_{lk}(\mathsf{f}_{km}-\mathsf{f}_{lm})+\theta_{km}(\mathsf{f}_{lk}-\mathsf{f}_{lm})+(\partial_k-\partial_l)\mathsf{f}_{lm}+\theta_{lm}\mathsf{f}_{lm}$ is the
$\mathsf{F}$-part of $\mathsf{c}_r(l,k,m)$ (Lemma~\ref{lem:Bthreerows}(ii)).
\end{lemma}

\begin{proof}
The row is linear in $(\mathsf{F},\mathsf{N},\mathsf{C})$, and $\mathsf{C}$ does not occur: by step (2) of the proof of Lemma~\ref{lem:Aonerows}, which does
not use $\mathsf{F}=0$, only coefficients of degree $0$ in $y$ of the monomials $Z_{mr}Z_{rk}$, $Z_{rm}Z_{mr}$, $Z_{lr}Z_{rl}$, $Z_{kr}Z_{rl}$ and
$Z_{mr}Z_{rl}$ enter, and $\mathsf{C}$ contributes only $y$-terms there. So $\mathsf{c}^{\mathcal{J}}_r$ is its value at $\mathsf{F}=0$, which is the
$\mathsf{M}$-part of Lemma~\ref{lem:Aonerows}, plus its value at $\mathsf{N}=\mathsf{C}=0$, which we now compute. At $\mathsf{N}=\mathsf{C}=0$,
\eqref{eq:Bthreebeta} and the jets after Lemma~\ref{lem:Bthreeshape} give, at $y=0$: in $\omega(E_{kl},E_{lm})+\omega(E_{ll},E_{km})$ the coefficient
$-\theta_{kl}(\mathsf{f}_{km}-\mathsf{f}_{lm})+\theta_{lm}(\mathsf{f}_{kl}-\mathsf{f}_{km})+\partial_l\mathsf{f}_{km}$ of $Z_{mr}Z_{rk}$ (from
$\partial/\partial Z_{lm}$ of $Z_{lm}\,\partial\Phi/\partial Z_{km}$ and $-Z_{rk}\,\partial^2\Phi/\partial Z_{lm}\partial Z_{rl}$, from $Z_{mr}\,\partial^2\Phi/
\partial Z_{kl}\partial Z_{lr}$ and $-\partial/\partial Z_{kl}$ of $Z_{kl}\,\partial\Phi/\partial Z_{km}$, and from $\partial_l\,\partial\Phi/\partial Z_{km}$);
in $\omega(E_{kl},E_{lk})+\omega(E_{ll},E_{kk})$ the coefficients $0$ of $Z_{rm}Z_{mr}$ and $-\theta_{kl}(\mathsf{f}_{lk}-\mathsf{f}_{kl})$ of $Z_{lr}Z_{rl}$
(the terms with $\mathsf{N}$ cancel between $\beta(E_{kl},E_{lk})$ and $\beta(E_{lk},E_{kl})$, and the $3$-cycles through $l$, $k$, $r$ remain);
$\partial_l\mathsf{f}_{lk}-\theta_{lk}\mathsf{f}_{lk}$ of $Z_{kr}Z_{rl}$ in $\omega(E_{ll},E_{lk})$; $\partial_l\mathsf{f}_{lm}-\theta_{lm}\mathsf{f}_{lm}$ of
$Z_{mr}Z_{rl}$ in $\mathsf{w}=\omega(E_{ll},E_{lm})$; and, in $\mathsf{c}+\mathsf{w}=\omega(E_{lk},E_{km})+\omega(E_{kk},E_{lm})$, the coefficient
$-\theta_{lk}(\mathsf{f}_{lm}-\mathsf{f}_{km})+\theta_{km}(\mathsf{f}_{lk}-\mathsf{f}_{lm})+\partial_k\mathsf{f}_{lm}$ of $Z_{mr}Z_{rl}$ (here
$\mathsf{F}_{rlm}=\mathsf{f}_{lm}$, $\mathsf{F}_{lrk}=\mathsf{f}_{kl}$, $\mathsf{F}_{rkm}=\mathsf{f}_{km}$, $\mathsf{F}_{krl}=\mathsf{f}_{lk}$ by rotation). Insert these into
step (4) of the proof of Lemma~\ref{lem:Aonerows} (one edge of $Z_{mr}Z_{rl}$ at $l$, none at $k$):
\[
\begin{aligned}
\mathsf{J}_{\mathsf{F}}={}&(x_l\partial_l+\tfrac12-\gamma_{lm})(\mathsf{c}+\mathsf{w})_r-x_k\partial_k\mathsf{w}_r+(\gamma_{km}-\gamma_{kl})\mathsf{w}_r\\
&-\theta_{lk}x_k(\cdot)_{Z_{mr}Z_{rk}}+\theta_{lm}\bigl(0-x_l(\cdot)_{Z_{lr}Z_{rl}}\bigr)-\theta_{km}x_k(\cdot)_{Z_{kr}Z_{rl}},
\end{aligned}
\]
with the five coefficients just listed; collecting gives the stated $\mathsf{J}_{\mathsf{F}}$.
\end{proof}

(Checks, supporting; not used.) The collection is an identity for arbitrary functions $\mathsf{f}_{pq}$ of $x$, with no translation
invariance and no Euler relation (the same program also gives $\mathsf{Z}_{\mathsf{F}}$). The entry was derived independently
from the definitions and checked against $\mathcal{J}$ computed from the definitions at random slice points. The programs and logs are
in the ancillary files.

\paragraph{The identity (S)}
For distinct $l,k,m$ and a spectator $r$ put
\[
2G(l,k,m):=x_{lm}\bigl(\mathsf{J}_{\mathsf{F}}-\kappa\,\mathsf{Z}_{\mathsf{F}}\bigr),
\]
the $\mathsf{F}$-part of $x_{lm}$ times the row of Lemma~\ref{lem:AzeroSrow}. With $t_1:=x_{lm}$, $t_2:=x_{lk}$,
$\epsilon:=(\mathsf{f}_{lm}-\mathsf{f}_{lk})/x_{km}$ and $\epsilon':=(\mathsf{f}_{km}-\mathsf{f}_{lm})/x_{lk}$ it reads
\[
\begin{aligned}
2G(l,k,m)={}&t_1^2\partial_l\epsilon+t_1\bigl[\partial_l\mathsf{f}_{lk}-\partial_l\mathsf{f}_{km}+(1+\kappa)\epsilon'-(\kappa-1)\epsilon+\kappa(\partial_l-\partial_k)\mathsf{f}_{lm}\bigr]\\
&+t_1t_2\,\partial_l\partial_k\mathsf{f}_{lm}+t_2\,\partial_k\mathsf{f}_{lm}+\mathsf{f}_{kl}-\mathsf{f}_{km}+\kappa\,\mathsf{f}_{lm}.
\end{aligned}
\]

\begin{lemma}[the identity (S)]\label{lem:AzeroS}
Let $n\ge5$ and let $\varphi\in\mathcal{F}_{(a,3)}(n)$ satisfy $\kappa\,\mathcal{Z}(\varphi)=\mathcal{J}(\varphi)$ at every slice point. For distinct
$r,l,k,m,m'$, with $\mathsf{f}=\mathsf{f}^{(r)}$,
\begin{equation}\label{eq:AzeroS}
2G(l,k,m)+2G(k,l,m)=2G(l,k,m')+2G(k,l,m').\tag{S}
\end{equation}
This is an identity in $\mathsf{F}$ alone; neither the traces, nor the translation invariance, nor $\mathcal{E}\varphi=0$ is used, and $\kappa$ is arbitrary.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:AzeroSrow} the rows $x_{lm}\,\mathrm{row}(l,k,m)$ and $x_{km}\,\mathrm{row}(k,l,m)$ (the coefficients of $Z_{mr}Z_{rl}$,
resp.\ $Z_{mr}Z_{rk}$, in $\mathsf{c}^{\mathcal{J}}-\kappa\,\mathsf{c}$ at $(l,k,m)$, resp.\ $(k,l,m)$) vanish. Their $\mathsf{F}$-parts are $2G(l,k,m)$ and $2G(k,l,m)$.
As $x_{lm}\theta_{lm}=-1$, the $\mathsf{M}$-part of $x_{lm}\,\mathrm{row}(l,k,m)$ is
\[
-2\bigl[x_{ml}\partial_l\mathsf{n}^k_{mr}+x_{km}\partial_k\mathsf{n}^l_{mr}+x_{lk}\partial_k\mathsf{n}^l_{lr}+\kappa(\mathsf{n}^l_{lr}-\mathsf{n}^l_{mr}-\mathsf{n}^k_{lr}+\mathsf{n}^k_{mr})\bigr],
\]
using $\mathsf{M}(\Delta_{lk},\Delta_{lm})=\mathsf{n}^l_{lr}-\mathsf{n}^l_{mr}-\mathsf{n}^k_{lr}+\mathsf{n}^k_{mr}$. Exchanging $l$ and $k$ and adding, the terms with
$\mathsf{n}^k_{mr}$, $\mathsf{n}^l_{mr}$ and their derivatives cancel ($x_{ml}+x_{lm}=0$, $x_{km}+x_{mk}=0$), and the sum of the $\mathsf{M}$-parts is
\[
2x_{kl}\bigl(\partial_k\mathsf{n}^l_{lr}-\partial_l\mathsf{n}^k_{kr}\bigr)+2\kappa\bigl(\mathsf{n}^k_{lr}-\mathsf{n}^l_{lr}+\mathsf{n}^l_{kr}-\mathsf{n}^k_{kr}\bigr),
\]
which does not depend on $m$. So $2G(l,k,m)+2G(k,l,m)$ equals minus this expression for every $m\notin\{r,l,k\}$; comparing $m$ and $m'$
gives \eqref{eq:AzeroS}. The closed form of $2G$ is $x_{lm}(\mathsf{J}_{\mathsf{F}}-\kappa\mathsf{Z}_{\mathsf{F}})$ expanded term by term.
\end{proof}

(Checks, supporting; not used.) The closed form of $2G$ equals $x_{lm}(\mathsf{J}_{\mathsf{F}}-\kappa\,\mathsf{Z}_{\mathsf{F}})$ for arbitrary
$\mathsf{f}_{pq}$ and symbolic $\kappa$. The program and its log are in the ancillary files.

\paragraph{The $5$-set node classes.} Let $W$ be a $5$-set, $N_W(z):=\prod_{i\in W}(z-x_i)$ and $E_i:=e_i(x_W)$. A \emph{pair function}
on $W$ is a function $G(v,w)=G(w,v)$ of the pairs $v\ne w$ in $W$ (for us $G(v,w)=\mathsf{F}^+(W\setminus\{v,w\})$, with $x'$ as parameters).
For $v\in W$, let $S_3(v)$ and $S_2(v)$ be the coefficients of $z^3$ and $z^2$ in the cubic in $z$ that interpolates $w\mapsto G(v,w)$ at
the four nodes $x_w$, $w\in W\setminus v$; so $S_3=b_3$ and $S_2=b_2-3\bar x_{W\setminus v}b_3$ for the node class of $G$ on $W\setminus v$.

\begin{lemma}[$5$-set gluing]\label{lem:AzeroSfive}
Let $G$ be a pair function on $W$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\sum_{v\in W}\dfrac{S_3(v)}{N_W'(x_v)}=0$, $\ \sum_{v\in W}\dfrac{S_2(v)}{N_W'(x_v)}=0$ and
$\ \sum_{v\in W}\dfrac{(E_1-x_v)S_2(v)+e_2(x_{W\setminus v})S_3(v)}{N_W'(x_v)}=0$. Equivalently: if $S_3$ and $S_2$ are written as
polynomials in $z=x_v$ whose coefficients are symmetric in $x_W$, then modulo $N_W(z)$:
\textup{(C1)} $[z^4]S_3=0$, \textup{(C2a)} $[z^4]S_2=0$ and \textup{(C2b)} $[z^3]S_2=[z^2]S_3$.
\item If $S_2=S_3=0$ on $W$, then $G(v,w)=\alpha+\beta(x_v+x_w)+\gamma x_vx_w$ with $\alpha,\beta,\gamma$ independent of $v,w$; and
$1=(y^2)[x_T]$, $x_v+x_w=(E_1y^2-y^3)[x_T]$, $x_vx_w=(y^4-E_1y^3+E_2y^2)[x_T]$ for $T=W\setminus\{v,w\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For the four nodes $W\setminus v$, the Lagrange polynomial of the node $x_w$ has the coefficients
$1/\prod_{u\in W\setminus\{v,w\}}(x_w-x_u)=(x_w-x_v)/N_W'(x_w)$ at $z^3$ and $-(E_1-x_v-x_w)(x_w-x_v)/N_W'(x_w)$ at $z^2$. So
$S_3(v)=\sum_{w\ne v}G(v,w)(x_w-x_v)/N_W'(x_w)$ and $S_2(v)=-\sum_{w\ne v}G(v,w)(E_1-x_v-x_w)(x_w-x_v)/N_W'(x_w)$. In the first two sums
of (a) the summand of the pair $(v,w)$ is $G(v,w)/(N_W'(x_v)N_W'(x_w))$ times $(x_w-x_v)$, resp.\ $-(E_1-x_v-x_w)(x_w-x_v)$, which are
antisymmetric in $(v,w)$; so the sums vanish. In the third, with $e_2(x_{W\setminus v})=E_2-x_v(E_1-x_v)$, the factor is $(x_w-x_v)$ times
$E_2-x_v(E_1-x_v)-(E_1-x_v)(E_1-x_v-x_w)=E_2-(E_1-x_v)(E_1-x_w)$, which is symmetric; so it vanishes too. For the second form: the
interpolant at the five nodes of $v\mapsto g(x_v)$ is $g$ modulo $N_W$, and its coefficients of $z^4$, $z^3$, $z^2$ are
$\sum_vg(x_v)c_v/N_W'(x_v)$ with $c_v=1$, $-(E_1-x_v)$, $e_2(x_{W\setminus v})$.

(b) Every node function is affine: $G(v,w)=g_v(x_w)$ with $g_v$ affine. Let $S(z,t):=L_1(z)g_1(t)+L_2(z)g_2(t)$ for two nodes $1,2$ of $W$
($L_1,L_2$ the Lagrange polynomials of $x_1,x_2$); it has bidegree $\le(1,1)$ and $S(x_v,t)=g_v(t)$ for $v=1,2$. $S(z,t)-S(t,z)$ is
antisymmetric of bidegree $\le(1,1)$, so it is $c(z-t)$, and at $(x_1,x_2)$ it is $G(1,2)-G(2,1)=0$; so $S$ is symmetric. For $v\ne1,2$,
$g_v$ and $S(x_v,\cdot)$ are affine and agree at $x_1$, $x_2$ ($g_v(x_i)=G(v,i)=g_i(x_v)=S(x_i,x_v)=S(x_v,x_i)$), so they are equal. Hence
$G(v,w)=S(x_v,x_w)$ for all $v\ne w$, and a symmetric $S$ of bidegree $\le(1,1)$ has the stated form. The three divided differences follow
from $\sum_jh_j(x_T)z^j=(1-x_vz)(1-x_wz)/\prod_{i\in W}(1-x_iz)$.
\end{proof}

\begin{lemma}[the $\mathrm{R}_W$-part]\label{lem:AzeroRW}
Let $c$ be a smooth function of $x_W$ that is symmetric in $x_W$ (with $x'$ as parameters), and let $\mathsf{F}^+(W\setminus\{v,w\})=c\,g(x_v,x_w)$
with $g\in\{1,\,x_v+x_w,\,x_vx_w\}$. Then the defect of \textup{(S)} (Lemma~\ref{lem:AzeroS}) of $\mathsf{F}^+$ is $0$. So, in a
pair function on $W$, a part with all node classes $0$ and symmetric coefficients does not contribute to \textup{(S)}.
\end{lemma}

\begin{proof}
The defect is linear in $\mathsf{F}^+$ and contains derivatives of order at most $2$ in $x$. So at a point $x$ it depends only on the value,
the gradient and the Hessian of $c$ there; as $c$ is symmetric, $c=f(p_1,\dots,p_5)$ with the power sums $p_i$ of $x_W$, and these data are
those of $f$ at $p(x)$. The $21$ polynomials $1$, $p_i$, $p_ip_j$ realize every value, gradient and Hessian at a given point, so it suffices
that the defect of $c\,g$ vanishes identically for these $21$ functions $c$ and the three $g$. This is a finite exact computation: $3\cdot21$
cases at two of the choices of the indices of (S) (the others follow by relabeling $W$, as $c$ and $g$ are symmetric), $126$ exact
cancellations, with the control $p_1x_vx_w(x_v+x_w)$ (not in $\mathrm{R}_W$) nonzero (program and logs in the ancillary files).
\end{proof}

\paragraph{Every level is a Kummer line.} We use the notation of Lemma~\ref{lem:AzeroSfive} on a $5$-set $W$: for $v\in W$, $Q_v=W-v$,
$t_v=\bar x(Q_v)$, $w_v=x_v-t_v$, $E_i=e_i(x_W)$, the residues $S_3(v)$, $S_2(v)$ read as polynomials in the node variable $z=x_v$
modulo $N_W(z)=\prod_{i\in W}(z-x_i)$, and the conditions (C1), (C2a), (C2b). For a multi-index $\mu$ on the outside variables $x'$, the
$x'^\mu$-component $\psi_\mu(t,w)$ of $\theta(x'-t\mathbf{1},w)$ has level $r:=a-2-|\mu|$, and Lemma~\ref{lem:Azeroglobal} gives the node
classes $b^{(v)}=\sum_j(\delta^j\psi_\mu)(t_v,w_v)\,\beta_{j+2}(Q_v)$, $\delta:=\partial_t-\partial_w$. Call $\psi$ \emph{realizable} if (C1), (C2a),
(C2b) hold, and let $\mathrm{Real}_r$ be the set of realizable level-$r$ $\psi$. By Lemma~\ref{lem:AzeroSfive} every component of the
actual $\mathsf{F}$ is realizable; moreover $\partial_t\psi_\mu=-\sum_i(\mu_i+1)\psi_{\mu+e_i}$. Write a level-$r$ component as
$\psi_\mu=\sum_jp_jt^jw^{r-j}$; with $\theta_r:=[w^r]\theta$ and $D'$ the sum of the derivatives in the variables $x'$, this
means $p_0=[x'^\mu]\theta_r$ and $p_1=-[x'^\mu]D'\theta_{r-1}$. The Kummer condition at level $r$ is
\[
(\mathrm{K}_r)\qquad(\kappa+1-r)\,p_1=r\,(5\kappa-6-r)\,p_0 .
\]
From here on we normalize $W_2=-E_Q$, so $\beta_2=(-1,0)$; this only changes the sign of $\theta$. Put $q_4:=7-4\kappa$.

\begin{lemma}[the chain in closed form]\label{lem:AzeroCF}
Let $\kappa=n\ge5$. For $2\le k\le\kappa+2$,
\[
\beta_k=-\frac{(\pi_{k-2},\pi_{k-3})}{(q_4)_{k-2}},\qquad \pi_j:=[\xi^j]\prod_{i\in Q}\bigl(1-\xi(x_i-\bar x)\bigr)^{\kappa-2}.
\]
\end{lemma}

\begin{proof}
(1) For a solution with node classes $(b_2,b_3)$, $c_3:=b_3$ is the third divided difference of the node values and
$\Theta_r:=b_2-b_3(x_r-\bar x)$ the second divided difference over $Q-r$. So $A:=\Theta_r+x_rc_3=b_2+\bar x\,b_3$ does not depend on $r$, and
S0 (Lemma~\ref{lem:AzeroSzero}; it uses no translation invariance) reads $\partial_rA=x_r\partial_rc_3-(\kappa-2)c_3$. Since $\partial_q\partial_rA$
is symmetric, $c_3$ solves the Euler--Poisson--Darboux system $(x_r-x_q)\,\partial_q\partial_rc_3=(\kappa-2)(\partial_qc_3-\partial_rc_3)$.
(2) Uniqueness. Put $h:=\kappa-2$. The coefficient of $x^\gamma$ gives
$(\gamma_q+1)(\gamma_r-h)\,c_{\gamma+e_q}=(\gamma_r+1)(\gamma_q-h)\,c_{\gamma+e_r}$. In homogeneous degree $m\le h$ every factor is nonzero
and unit moves connect all monomials, so the solutions form a space of dimension at most $1$. In degree $m=h+1$ the pure powers are
forced to $0$; on the other monomials of degree $h+1$ the move $\gamma\mapsto\gamma-e_q+e_r$ is allowed if and only if
$\gamma_r\le h-1$ (then both coefficients are nonzero), and this is the exchange graph of a box-constrained simplex, hence connected
(here $h\ge3$). The polynomials $G_m:=[\xi^m]\prod_Q(1-\xi x_i)^{\kappa-2}/(8-4\kappa)_m$ solve the system, and
$(8-4\kappa+m)\,\partial_rG_{m+1}=x_r\partial_rG_m-(\kappa-2)G_m$, $D_cG_m=G_{m-1}$ (two-line generating-function identities).
(3) For the chain, $c_3(X_d)=\rho_dG_{d-3}$ by (2), and $D_cX_d=X_{d-1}$ gives $\rho_d=\rho_3$; then (1) and the identity give
$A(X_d)=\rho_3(8-4\kappa+d-3)G_{d-2}$ for $d\ge3$. At $d=3$, $X_3=\bar xW_2+W_3$ with $b(W_2)=(-1,0)$ and $b_2(W_3)=0$, so
$A=-(1-\rho_3)\bar x$ and $\partial_rA=-(1-\rho_3)/4=-(\kappa-2)\rho_3$; hence $\rho_3=1/(4\kappa-7)=-1/q_4$. With $P$ the formal
Dirichlet$(2-\kappa)$ point of $Q$, $\mathbb{E}[P^j]:=j!\,[\xi^j]\prod_Q(1-\xi x_i)^{\kappa-2}/(8-4\kappa)_j$, this reads
$b_3(X_d)=-\mathbb{E}[P^{d-3}]/(q_4\,(d-3)!)$ and $b_2(X_d)+\bar x\,b_3(X_d)=-(q_4+d-2)\,\mathbb{E}[P^{d-2}]/(q_4\,(d-2)!)$, which is the claim
summed over the $\bar x$-expansion of $X_d$ (Lemma~\ref{lem:AzeroCH}); the $W_k$ are recovered degree by degree. Only $k-3\le\kappa-1$
is used.
\end{proof}

\begin{lemma}[Dirichlet form]\label{lem:AzeroD}
Let $\kappa=n\ge5$ and let $P:=\langle\mathbf{p},x_{Q_v}\rangle$ with $\mathbf{p}$ a formal Dirichlet$(2-\kappa,2-\kappa,2-\kappa,2-\kappa)$ vector
($\mathbb{E}[P^j]:=j!\,[\xi^j]\prod_{Q_v}(1-\xi x_i)^{\kappa-2}/(8-4\kappa)_j$). For every level-$r$ $\psi$ with $r\le n$, modulo $N_W(z)$,
\[
S_3(v)=-\tfrac1{q_4}\,\mathbb{E}\bigl[(\delta\psi)(P,x_v-P)\bigr],\qquad
S_2(v)=-\mathbb{E}\bigl[\psi(P,x_v-P)\bigr]-\tfrac1{q_4}\,\mathbb{E}\bigl[(P+x_v-E_1)(\delta\psi)(P,x_v-P)\bigr].
\]
\end{lemma}

\begin{proof}
Both sides are linear in $\psi$; take $\psi=e^{\alpha t+\gamma w}$ and $L:=\alpha-\gamma$, so $\delta\psi=L\psi$. With $Y_i=x_i-t_v$ the moment
formula gives $\sum_iL^i\pi_i/(8-4\kappa)_i=\mathbb{E}[e^{L\langle\mathbf{p},Y\rangle}]$, and $8-4\kappa=q_4+1$. By Lemma~\ref{lem:AzeroCF}
(only $k\le r+2\le\kappa+2$ enters at level $r$), $b_3=-e^{\alpha t_v+\gamma w_v}\sum_jL^j\pi_{j-1}/(q_4)_j=-(L/q_4)\,\mathbb{E}[e^{\alpha P+\gamma(x_v-P)}]$.
For $b_2$ use $1/(q_4)_j=(q_4+j)/(q_4(q_4+1)_j)$: then $b_2=-(1/q_4)\,\mathbb{E}[(q_4+L(P-t_v))e^{\alpha P+\gamma(x_v-P)}]$, and $b_2-3t_vb_3$
follows with $4t_v=E_1-x_v$. The identities hold as functions of the node configuration, that is, modulo $N_W(z)$ as polynomials in
$z=x_v$.
\end{proof}

\begin{lemma}[the Kummer lines are realizable]\label{lem:AzeroE}
Let $\kappa=n\ge5$, $K(\xi):=M(-\kappa;7-5\kappa;-\xi)=\sum_jk_j\xi^j$ (Kummer's function) and $K_r:=[L^r]\,e^{-Lt}K(Lw)$. Then
$K_r\in\mathrm{Real}_r$ for every $r\le n$.
\end{lemma}

\begin{proof}
The node classes enter through Lemma~\ref{lem:AzeroD}, whose right sides are rational in $\kappa$; so it suffices to prove the identities
below for real $\kappa<-1$, where every integral converges and every boundary term vanishes. There $K(\xi)=\int_0^1e^{-\xi\varrho}\,d\Lambda(\varrho)$
with $d\Lambda=\varrho^{-\kappa-1}(1-\varrho)^{6-4\kappa}d\varrho/B(-\kappa,7-4\kappa)$. The mode $\psi_\varrho=e^{-L(t+\varrho w)}$ has
$\delta\psi_\varrho=-L(1-\varrho)\psi_\varrho$ and $\psi_\varrho(P,x_v-P)=e^{-L\langle U,x\rangle}$, where $U$ ($\varrho$ at $v$, $(1-\varrho)\mathbf{p}$ on
$Q_v$) lies in the simplex of $W$. This substitution merges $d\Lambda$ and the Dirichlet law of $Q_v$ into a Dirichlet law on $W$ (the
powers of $1-\varrho$ cancel: $(6-4\kappa)+1-3-4(1-\kappa)=0$). Write $\mathbb{E}_c$ for the Dirichlet law on $W$ with parameter $c$ at $v$
and $2-\kappa$ elsewhere; then $\int d\Lambda\,(1-\varrho)\,\mathbb{E}_{Q_v}[f]=\tfrac{q_4}{7-5\kappa}\mathbb{E}_{-\kappa}[f]$ and
$\mathbb{E}_c[e^{-L\langle U,x\rangle}]=\sum_j(-L)^j[\xi^j]\bigl(\prod_W(1-\xi x_i)^{\kappa-2}(1-\xi z)^{2-\kappa-c}\bigr)/(c+8-4\kappa)_j$. By
Lemma~\ref{lem:AzeroD}, $S_3$ has $v$-dependence $(1-\xi z)^2$, so degree $2$ in $z$. In $S_2$ the term $-\mathbb{E}[\psi]$ has no factor
$1-\varrho$; one integration by parts in $\varrho$ removes the $q_4$-terms exactly and leaves
\begin{multline*}
S_2(v)=\tfrac{L(2z-E_1)}{7-5\kappa}\sum_j\tfrac{(-L)^j}{(8-5\kappa)_j}[\xi^j]\Bigl(\textstyle\prod_W(1-\xi x_i)^{\kappa-2}(1-\xi z)^2\Bigr)\\
-\sum_j\tfrac{(-L)^j}{(7-5\kappa)_j}[\xi^j]\Bigl(\textstyle\prod_W(1-\xi x_i)^{\kappa-2}(1-\xi z)^3\Bigr),
\end{multline*}
of degree $3$ in $z$. So (C1) and (C2a) hold. With $P_i:=[\xi^i]\prod_W(1-\xi x_i)^{\kappa-2}$, $[z^2]S_3=\tfrac{L}{7-5\kappa}\sum_j(-L)^jP_{j-2}/(8-5\kappa)_j$
and $[z^3]S_2=\tfrac{2L}{7-5\kappa}\sum_j(-L)^jP_{j-2}/(8-5\kappa)_j+\sum_j(-L)^jP_{j-3}/(7-5\kappa)_j$; the shift $j\mapsto j+1$ in the last sum
turns it into $-\tfrac{L}{7-5\kappa}\sum_j(-L)^jP_{j-2}/(8-5\kappa)_j$, so (C2b) holds.
\end{proof}

\begin{lemma}[$w^r$ is not realizable]\label{lem:AzeroN}
Let $\kappa=n\ge5$ and $3\le r\le n$. Then $w^r\notin\mathrm{Real}_r$.
\end{lemma}

\begin{proof}
For $\psi=w^r$ Lemma~\ref{lem:AzeroD} gives $S_3=(r/q_4)\,\mathbb{E}[(z-P)^{r-1}]$ and
$S_2=-(1+r/q_4)\,\mathbb{E}[(z-P)^r]+(r/q_4)(2z-E_1)\,\mathbb{E}[(z-P)^{r-1}]$. These are polynomials in $z$ and $E_1,\dots,E_5$,
and reduction modulo the monic $N_W$ keeps this, so the residue $\mathrm{C2b}(w^r):=[z^3]S_2-[z^2]S_3$ is a polynomial in the $E_i$; a
nonzero value at one point shows that it is not the zero polynomial, so $w^r$ is not realizable at generic distinct nodes. Evaluate at
$x_W=(1,0,0,0,0)$ ($E_1=1$, $E_2=\dots=E_5=0$, $N_W(z)=(z-1)z^4$; the reduction does not change $[z^2]$ and $[z^3]$). Three
Chu--Vandermonde sums collapse to
\[
\mathrm{C2b}(w^r)=\frac{(-1)^{r-3}\,r!\,(\kappa-1)\,(2-\kappa)_{r-4}}{6\,(r-3)!\,(7-4\kappa)\,(8-4\kappa)_{r-4}}\cdot
\frac{(r+6-5\kappa)(r+7-5\kappa)(r+8-5\kappa)}{(r+4-4\kappa)(r+5-4\kappa)(r+6-4\kappa)}
\]
(with $(c)_{-1}:=1/(c-1)$ at $r=3$). At $\kappa=n$ and $3\le r\le n$: $\kappa-1\ne0$; $(2-\kappa)_{r-4}=0$ only for $\kappa\in\{2,\dots,r-3\}$;
$r+6+j-5\kappa=0$ ($0\le j\le2$) needs $\kappa\le(r+8)/5<r$; the denominators vanish only for $\kappa\le(r+6)/4<r$. So
$\mathrm{C2b}(w^r)\ne0$.
\end{proof}

\begin{lemma}[degree bound]\label{lem:Azerodeg}
$\theta$ has degree at most $n$ in each variable; so $\theta_r=[w^r]\theta=0$ for $r>n$.
\end{lemma}

\begin{proof}
(i) By Lemma~\ref{lem:rectangle}(i), $f$ has degree $n$ in each row of $P=(P_1,P_2,P_3)$, and
$\Phi(x,y,Z)=\widetilde\varphi_f(\operatorname{diag}x,Z+\operatorname{diag}y)=f(I,\operatorname{diag}x,Z+\operatorname{diag}y)$ (Lemma~\ref{lem:rectangle}(ii));
$x_o$ sits only in row $o$ of $P_2$, so $\deg_{x_o}\mathsf{F}_T\le n$ for $o\notin T$. (ii) $b_2(\mathsf{F}|_Q)$ is a combination of the
$\mathsf{F}_T$, $T\subset Q$, with coefficients rational in $x_Q$, so $\deg_{x_o}b_2(\mathsf{F}|_Q)\le n$ for $o\in O$. (iii) By
Lemma~\ref{lem:Azeroglobal} and homogeneity in $Y_Q$, the $Y_Q$-degree-$0$ part of $b_2(\mathsf{F}|_Q)$ is $\pm\theta(x_O-\bar x\mathbf{1})$,
whose $x_o$-degree is the degree of $\theta$ in its $o$-th variable.
\end{proof}
This is the second place where $\varphi=\varphi_f$ with $f\in K_n(n)_\tau$ is used (the first is Part~0).

\begin{theorem}[every level is a Kummer line]\label{thm:AzeroK}
Let $\kappa=n\ge5$. Every component of the actual $\mathsf{F}$, at every level $r\ge1$, satisfies $(\mathrm{K}_r)$.
\end{theorem}

\begin{proof}
\emph{Base.} At levels $1$ and $2$ the conditions (C1)--(C2b) are empty, and the five-point identity of Lemma~\ref{lem:AzeroS} leaves
exactly the Kummer lines $K_1$, $K_2$ for every $\kappa\ne2$ (a finite exact computation with $\kappa$ symbolic: the lines
$(5\kappa-7)/\kappa$ and $\bigl((5\kappa-8)(5\kappa-7)/(\kappa(\kappa-1)),\,2(5\kappa-8)/(\kappa-1)\bigr)$, rank drop only at $\kappa=2$; program
\texttt{base12.py} and its log in the ancillary files). The part
$\alpha+\beta(x_v+x_w)+\gamma x_vx_w$ in $\mathrm{R}_W$ of a component has coefficients symmetric in $x_W$ (by covariance) and zero defect in
Lemma~\ref{lem:AzeroS} (Lemma~\ref{lem:AzeroRW}), so that lemma may be applied to one particular realizer.
\emph{Step} ($3\le r\le n$). Let every level-$(r-1)$ component be a multiple of $K_{r-1}$. For a level-$r$ component $\psi_\mu$,
$\partial_t\psi_\mu$ is a combination of level-$(r-1)$ components, so $\partial_t\psi_\mu=-cK_{r-1}=\partial_t(cK_r)$ (as
$\partial_tK_r=-K_{r-1}$), hence $\psi_\mu=cK_r+d\,w^r$. Both $\psi_\mu$ and $K_r$ (Lemma~\ref{lem:AzeroE}) are realizable, so $d\,w^r$ is,
and Lemma~\ref{lem:AzeroN} gives $d=0$. So $\psi_\mu=cK_r$, which satisfies $(\mathrm{K}_r)$ by Kummer's ratio $k_{r-1}/k_r$ ($k_r\ne0$
for $r\le n$).
\emph{Levels $r>n$.} By Lemma~\ref{lem:Azerodeg}, $\theta_r=0$, so $p_0=0$; at $r=n+1$ the factor $\kappa+1-r$ is $0$, and at
$r\ge n+2$ also $\theta_{r-1}=0$, so $p_1=0$. In both cases $(\mathrm{K}_r)$ holds.
\end{proof}
Since $a-2$ goes up to $(n^2-7)/2>n$, most levels are $r>n$. Lemma~\ref{lem:AzeroCF} is used only for $k\le r+2$ with $r\le n$, so
$k\le n+2$ suffices.

\begin{lemma}[symmetric extension]\label{lem:AzeroSEK}
Let $m\ge1$, $s\in\mathbb{C}$ and $\theta$ a symmetric polynomial in $m$ variables, homogeneous of degree $k\ge1$. Distinguish one variable
$w$, write $\theta_r:=[w^r]\theta$ and let $D$ be the sum of the partial derivatives in the other $m-1$ variables. Assume, for every $r\ge1$,
\[
r(r+6-5s)\,\theta_r=(s+1-r)\,D\theta_{r-1}.\tag{$\mathrm{K}_r$}
\]
If $6+k-(m+4)s\ne0$ and $4s\ne7$, then $\theta=0$.
\end{lemma}

\begin{proof}
Multiply ($\mathrm{K}_r$) by $w^{r-1}$ and sum over $r\ge1$; with $r(r+6-5s)=r(r-1)+(7-5s)r$ this gives
$w\theta_{ww}+B\,\theta_w+wD\theta_w+A\,D\theta=0$ with $A=-s$, $B=7-5s$. Put $D=D_{\mathrm{all}}-\partial_w$ ($D_{\mathrm{all}}$ the sum of
all $m$ partials): the terms $w\theta_{ww}$ cancel, and $(B-A)\partial_w\theta+w\partial_w(D_{\mathrm{all}}\theta)+A\,D_{\mathrm{all}}\theta=0$.
By symmetry this holds with $w$ replaced by each variable $x_i$. Sum over $i$ and use Euler for $\phi:=D_{\mathrm{all}}\theta$, homogeneous of
degree $k-1$: $(B-A+k-1+mA)\phi=0$, and $B-A+k-1+mA=6+k-(m+4)s$. So $\phi=0$, and then $(B-A)\partial_i\theta=0$ with $B-A=7-4s\ne0$:
$\theta$ is constant, hence $0$ as $k\ge1$.
\end{proof}

At $s=n$ and $m=n-4$ the conditions read $k\ge1$, $6+k\ne n^2$ and $4n\ne7$; all hold for $1\le k=a-2\le(n^2-7)/2$.
Theorem~\ref{thm:AzeroK} gives $(\mathrm{K}_r)$ for the components on a $5$-set $W$ in the form $(n+1-r)p_1=r(5n-6-r)p_0$; with $w$ the
variable of the node $v$, $p_0=[x'^\mu]\theta_r$ and $p_1=-[x'^\mu]D\theta_{r-1}$, where $D$ is the sum of the partials in the $n-5$ variables
$x'$ (not the $D$ of Lemma~\ref{lem:Azeroglobal}, which is $D_{\mathrm{all}}$); so these relations for all $\mu$ are ($\mathrm{K}_r$) of Lemma~\ref{lem:AzeroSEK}. So, with
Theorem~\ref{thm:AzeroK} (which gives ($\mathrm{K}_r$) for every $r\ge1$ at $s=n$) and the global form, $\theta=0$, and
$\mathsf{F}^+|_Q\in\mathrm{R}_Q$ for every $4$-set $Q$ (this includes the class $E_Q$ of degree $2$). This ends Part I.

\paragraph{Part II: $\mathsf{F}\in\mathrm{R}_{[n]}$, then $\mathsf{F}=0$.}

\begin{lemma}[gluing]\label{lem:Azeroglue}
Let $n\ge4$ and let $\mathsf{F}_T$ ($T$ a triangle of $[n]$) be polynomials in $x$ with $\mathsf{F}^-=0$. If for every $4$-set $Q$ there are
functions $\alpha_Q,D_Q$ with $\mathsf{F}^+(Q\setminus w)=\alpha_Q-D_Qx_w$ for all $w\in Q$ (this holds if $\mathsf{F}^+|_Q\in\mathrm{R}_Q$ pointwise),
then $\mathsf{F}^+(T)=P[x_T]$ for one $P\in\mathbb{C}[y,x]$ and all $T$.
\end{lemma}

\begin{proof}
(i) $D_Q$ is a polynomial: with $g_w:=\mathsf{F}^+(Q\setminus w)$, $D_Q=(g_p-g_r)/(x_r-x_p)=(g_q-g_r)/(x_r-x_q)$, so the denominator of $D_Q$
divides the coprime $x_r-x_p$ and $x_r-x_q$. (ii) Put $f_1=f_2:=0$ and $f_i:=(x_i-x_1)(x_i-x_2)\mathsf{F}^+(\{1,2,i\})$ ($i\ge3$), polynomials;
then $f[x_1,x_2,x_i]=\mathsf{F}^+(\{1,2,i\})$. The affine form on $\{1,2,p,q\}$ gives $f[x_1,x_2,x_p,x_q]=D_{\{1,2,p,q\}}$, hence
$f[x_2,x_p,x_q]=\mathsf{F}^+(\{2,p,q\})$ and likewise $f[x_1,x_p,x_q]=\mathsf{F}^+(\{1,p,q\})$; the affine form on $\{1,p,q,r\}$ then gives
$f[x_p,x_q,x_r]=\mathsf{F}^+(\{p,q,r\})$. (iii) Every divided difference $f[x_U]$, $|U|\ge3$, is a polynomial: for $|U|=3$ by (ii), and for
$|U|\ge4$, $f[x_U]=(f[x_{U\setminus p}]-f[x_{U\setminus t}])/(x_t-x_p)$ for every pair $p\ne t$ in $U$, so its denominator divides
coprime differences. (iv) The Newton form $P(y):=\sum_{k=0}^{n-1}f[x_1,\dots,x_{k+1}]\prod_{j\le k}(y-x_j)$ lies in $\mathbb{C}[y,x]$ and
$P(x_i)=f_i$, so $P[x_T]=f[x_T]=\mathsf{F}^+(T)$.
\end{proof}

By Part 0, Part I and Lemma~\ref{lem:Azeroglue}, $\mathsf{F}_{pqr}=P[x_p,x_q,x_r]$ for one $P\in\mathbb{C}[y,x]$. \emph{Normalizing $P$.}
Conjugation by a permutation matrix fixes $\varphi$, so $\mathsf{F}_{\pi p\,\pi q\,\pi r}(\pi x)=\mathsf{F}_{pqr}(x)$ and $P(\cdot;\pi x)$ represents
$\mathsf{F}$ as well; replace $P$ by its average over $S_n$, then by $P(y-\bar x;x-\bar x\mathbf{1})$ ($\bar x$ the mean of $x$; $\mathsf{F}$ is
translation invariant), then by its part of joint degree $a+2$ in $(y,x)$ ($\mathsf{F}$ is homogeneous of degree $a$). So $P$ is symmetric in
$x$, invariant under $(y,x)\mapsto(y+c,x+c\mathbf{1})$, and homogeneous of joint degree $a+2$. Write $P[t,r,r]$ for $P[x_t,x_r,x_r]$ etc., $P'$
for $\partial P/\partial y$, and $\partial_\sigma P$ for the derivative in $x_\sigma$ at fixed $y$.

\emph{The source.} With $\mathsf{F}\ne0$ the spectator rows (Lemma~\ref{lem:AzeroSrow}) are the rows ($\mathrm{E}_r$) of
Subsection~\ref{subsec:Aone} for $\nu^{[r]}_t(\sigma):=\mathsf{n}^\sigma_{tr}$ with a source linear in $\mathsf{F}$. Put, for $t\ne r$ and $\sigma\ne r$,
\[
\nu_0{}^{[r]}_t(\sigma):=\tfrac12\bigl[\delta_{t\sigma}P[t,t,r]+(x_t-x_r)(\partial_\sigma P)[t,r,r]\bigr],\qquad
\nu_0{}^{[r]}_t(r):=-\textstyle\sum_{\sigma\ne r}\nu_0{}^{[r]}_t(\sigma);
\]
$\nu_0$ is a polynomial, translation invariant and homogeneous of degree $a$, and it satisfies the first trace of (Tr).
\begin{enumerate}[label=(A\arabic*),leftmargin=*]
\item $\sum_\sigma x_\sigma\,\nu_0{}^{[r]}_t(\sigma)=\frac{a+1}2(x_t-x_r)P[t,r,r]$.
\item $\nu_0{}^{[r]}_t(\sigma)-\nu_0{}^{[t]}_r(\sigma)=\partial_\sigma Q_e$ for every $\sigma\in[n]$, with $Q_e:=\frac12(x_t-x_r)(P[t,r,r]+P[r,t,t])$.
\item $\nu_0$ solves the spectator rows with the source $\mathsf{F}$.
\end{enumerate}

\begin{proof}
(A1) By the first trace, the left side is $\sum_{\sigma\ne r}(x_\sigma-x_r)\nu_0{}^{[r]}_t(\sigma)$. Joint translation invariance and joint Euler
give $\sum_\sigma\partial_\sigma P=-P'$ and $\sum_\sigma x_\sigma\partial_\sigma P=(a+2)P-yP'$, so $\sum_\sigma(x_\sigma-x_r)\partial_\sigma P=(a+2)P-(y-x_r)P'$;
the Leibniz rule at the nodes $[t,r,r]$ gives $((y-x_r)P')[t,r,r]=(x_t-x_r)P'[t,r,r]+P''(x_r)$, and the $\delta$-term adds $(x_t-x_r)P[t,t,r]$.
So the left side is $\frac12(x_t-x_r)[P[t,t,r]+(a+2)P[t,r,r]-(x_t-x_r)P'[t,r,r]-P''(x_r)]$. For every polynomial $P$ in $y$,
$P[t,t,r]+P[t,r,r]-(x_t-x_r)P'[t,r,r]-P''(x_r)=0$ (both sides are shift invariant; at $x_r=0$ on $y^k$ the left side is
$((k-1)+1-k)x_t^{k-2}=0$ for $k\ge3$, $1+1-0-2=0$ for $k=2$, and $0$ for $k\le1$), which gives (A1).
(A2) For $\sigma\notin\{t,r\}$ the nodes do not move, and both sides are $\frac12(x_t-x_r)\partial_\sigma(P[t,r,r]+P[r,t,t])$. At $\sigma=t$,
$\partial_t$ also moves the nodes ($\partial_tP[t,r,r]=P[t,t,r,r]$, $\partial_tP[r,t,t]=2P[r,t,t,t]$), and the two sides agree because
$P'[r,t,t]=P[r,r,t,t]+2P[r,t,t,t]$ (the $y$-derivative of a divided difference repeats each node once). At $\sigma=r$ it follows from the
sum over $\sigma$, as both sides satisfy the first trace and $Q_e$ is translation invariant.
(A3) is a finite exact computation: the rows are linear in $P$, and the generating function $P=c(x)/(1-zy)$ covers every $P$ ($s$ symbolic, $c$ generic: $0$ nonzero of $24$; the control without the derivative term fails; program and log in
the ancillary files).
\end{proof}

So $\nu':=\nu-\nu_0$ solves the rows ($\mathrm{E}_r$) without source and the first trace, and Lemma~\ref{lem:AoneSone} gives its parameters
$(H^{(r)},h^{(r)}_t)$ in (P). By (A1) the second trace of $\nu$ reads $(a+1)H^{(r)}+O^{(r)}_th^{(r)}_t+\frac{a+1}2(x_t-x_r)P[t,r,r]=0$, i.e.
\[
H^{(r)}=\hat H^{(r)}_t-W(t),\qquad\hat H^{(r)}_t:=-O^{(r)}_th^{(r)}_t/(a+1),\qquad W(t):=\tfrac12(x_t-x_r)P[t,r,r],
\]
and $W(t)=\tfrac12(P[t,r]-P'(x_r))$.
By (A2), on each edge $\{t,r\}$ the coupling of $\nu'$ has the defect $-\partial_\sigma Q_e$, so the edge equations hold for $(K+Q_e,\mu)$ in
place of $(K,\mu)$: $(K+Q_e,\mu)$ lies in the family of Lemma~\ref{lem:Aoneedge} (parameters $c_0,\dots,c_a,k_{\mathrm{top}}$), and (E3) gives
$\bar h$ from it. By the divided-difference recursion, for $t'\ne t$ (both $\ne r$),
\[
W(t)-W(t')=\tfrac12(P[t,r]-P[t',r])=(x_t-x_{t'})\,\Omega_{rtt'},\qquad\Omega_{rtt'}:=\tfrac12\mathsf{F}_{rtt'}.
\]
\emph{Symmetry.} As in Subsection~\ref{subsec:Aone}: on the edge $\{t,r\}$, $\hat H^{(r)}_t$ is symmetric in $S=[n]\setminus\{t,r\}$, and so is
$W(t)$ ($P$ is symmetric); $H^{(r)}$ does not depend on $t$; so $H^{(r)}$ is symmetric in $[n]\setminus\{r\}$.

\begin{lemma}[one edge with the source]\label{lem:AzeroEprime}
Assume \textup{(s1)}--\textup{(s5)} of Subsection~\ref{subsec:Aone}. Fix an edge $\{t,r\}$ and $s_0\in S$, let $(K+Q_e,\mu)$ be in the family
of Lemma~\ref{lem:Aoneedge}, $\hat H^{(r)}$, $\hat H^{(t)}$ as above, $H^{(r)}:=\hat H^{(r)}-W(t)$ and $H^{(t)}:=\hat H^{(t)}-W'(r)$ with
$W'(r):=\frac12(x_r-x_t)P[r,t,t]$. If $H^{(r)}$ is invariant under $x_t\leftrightarrow x_{s_0}$ and $H^{(t)}$ under $x_r\leftrightarrow x_{s_0}$,
then $\mathsf{F}_{rts_0}=0$.
\end{lemma}

\begin{proof}
Coordinates of the proof of Lemma~\ref{lem:AoneE}: $x_r=0$, $v_\sigma:=x_\sigma-x_r$, $F_{(i,k)}(H):=[v_t^iv_{s_0}^k]H$, a polynomial in
$v_{S\setminus\{s_0\}}$, $F_i(H):=[v_t^i]H$. $W(s_0)$ is $W(t)$ with $t$ and $s_0$ exchanged ($P$ is symmetric), so the invariance of $H^{(r)}$
is the set of rows
\[
F_{(i,k)}(\hat H^{(r)})-F_{(k,i)}(\hat H^{(r)})=[v_t^iv_{s_0}^k]\bigl((v_t-v_{s_0})\Omega\bigr),\qquad\Omega:=\Omega_{rts_0}=\tfrac12\mathsf{F}_{rts_0},
\tag{$\mathrm{R}_{ik}$}
\]
and $\Omega$ is invariant under the permutations of $x_r,x_t,x_{s_0}$. Write $\Omega=\sum_d\Omega^{(d)}$ with $\Omega^{(d)}$ homogeneous of degree $d$
in $(v_t,v_{s_0})$ (coefficients in $v_{S\setminus\{s_0\}}$); each $\Omega^{(d)}$ is symmetric in $(v_t,v_{s_0})$. From the proof of
Lemma~\ref{lem:AoneE}: $c_j$ ($j\ge1$) enters $\hat H^{(r)}$ only in $v_t$-degrees $\ge j-1$, $F_{j-1}=\chi_jc_je_{a+2-j}(v_S)+(\text{terms in
}c_0,\dots,c_{j-1})$ with $\chi_j:=(-1)^{j-1}j(a+2-j)/((a+1)n\lambda)\ne0$, and the $k_{\mathrm{top}}$-part of $\hat H^{(r)}$ is
$-(-1)^a\kappa k_{\mathrm{top}}v_t^a(v_t+Y)/(n\lambda)$.

(0) \emph{Gauges.} $F_0$ involves only $c_0,c_1$. The span of the gauges $G_r$, $G_t$ maps injectively to the $(c_0,c_1)$-plane: for
$\alpha_rG_r+\alpha_tG_t$ with $c_0=c_1=0$, $F_0=\alpha_rH^{(r)}_g|_{x_t=x_r}=0$, and $H^{(r)}_g|_{x_t=x_r}=[\tau^{a+1}]\prod_{\sigma\in S}(1-v_\sigma\tau)^\kappa\ne0$
(at $\kappa=n$, $a+1\le(n^2-1)/2\le n(n-2)$ for $n\ge4$; for other $\kappa$ by (s4)); so $\alpha_r=0$, and likewise $\alpha_t=0$. So the
$2$-dimensional gauge span maps onto that plane, and after subtracting a gauge combination (which has $\mathsf{F}=0$ and leaves $\Omega$
unchanged) $c_0=c_1=0$; at the $t$-end the swap acts by $c'_0=-c_0$, $c'_1=c_1$, so this holds there too.

(1) \emph{Both ends.} ($\mathrm{R}_{10}$) reads $\chi_2c_2e_a(v_{S\setminus\{s_0\}})=\Omega^{(0)}$, and $\Omega^{(0)}$ is $\Omega$ at $x_r=x_t=x_{s_0}$.
The swap $r\leftrightarrow t$ maps the family by $c'_j=-(-1)^jc_j$, $k'_{\mathrm{top}}=(-1)^ak_{\mathrm{top}}$, maps $W$ to $W'$ and keeps the
triple $\{t,r,s_0\}$; so the $t$-end row is $\chi_2c'_2e_a=\Omega^{(0)}$ with $c'_2=-c_2$. Hence $c_2=0$ (by (s4), $e_a(v_{S\setminus\{s_0\}})\ne0$)
and $\Omega^{(0)}=0$. (For $a=1$ the family is $c_0,c_1,k_{\mathrm{top}}$, and the same argument on ($\mathrm{R}_{10}$), whose left side is the
$k_{\mathrm{top}}$-term, gives $k_{\mathrm{top}}=0$ and $\Omega^{(0)}=0$; go to (3).)

(2) \emph{Induction.} Let $c_0=\dots=c_J=0$, $2\le J\le a$. Then $\hat H^{(r)}$ has $v_t$-degree $\ge J$, so $F_{(i,k)}(\hat H^{(r)})=0$ for $i\le J-1$.
(2a) For $i,k\le J-1$ the left side of ($\mathrm{R}_{ik}$) is $0$; the rows of total degree $D\le J-1$ give $(v_t-v_{s_0})\Omega^{(D-1)}=0$, so
$\Omega^{(d)}=0$ for $d\le J-2$; in degree $J$ the rows $(i,J-i)$, $1\le i\le J-1$, say that $(v_t-v_{s_0})\Omega^{(J-1)}$ contains only $v_t^J$
and $v_{s_0}^J$, so $\Omega^{(J-1)}=\alpha\,h_{J-1}(v_t,v_{s_0})$ ($h$ complete homogeneous). (2b) Let $g(a',b';z):=\Omega$ at $x_r=0$, $x_t=a'$,
$x_{s_0}=b'$, $x_{S\setminus\{s_0\}}=z$. Invariance under $x_r\leftrightarrow x_t$ and translation invariance give $g(a',b';z)=g(-a',b'-a';z-a'\mathbf{1})$;
the shift of $z$ only raises the $(a',b')$-degree and $\Omega^{(d)}=0$ for $d<J-1$, so $\Omega^{(J-1)}(a',b')=\Omega^{(J-1)}(-a',b'-a')$, and at
$b'=0$: $\alpha a'^{J-1}=\alpha J(-1)^{J-1}a'^{J-1}$. As $J\ge2$, $\alpha=0$. (2c) If $J\le a-1$: ($\mathrm{R}_{J0}$) reads
$\chi_{J+1}c_{J+1}e_{a+1-J}(v_{S\setminus\{s_0\}})=[v_t^{J-1}v_{s_0}^0]\Omega^{(J-1)}=0$, and the pivot is nonzero by (s4), so $c_{J+1}=0$.

(3) At $J=a$ all $c_j$ vanish, (2a)--(2b) give $\Omega^{(a-1)}=0$, and ($\mathrm{R}_{a0}$) reads
\[-(-1)^a\kappa k_{\mathrm{top}}\textstyle\sum_{\sigma\in S\setminus\{s_0\}}v_\sigma/(n\lambda)=0;\]
as $\kappa\ne0$ and $S\setminus\{s_0\}\ne\emptyset$,
$k_{\mathrm{top}}=0$. Then $(K+Q_e,\mu)=0$, $\hat H^{(r)}=0$, and every ($\mathrm{R}_{ik}$) gives $(v_t-v_{s_0})\Omega=0$: $\mathsf{F}_{rts_0}=0$.
\end{proof}

\emph{The three cases outside} (s4). At $\kappa=n$ the pivots $e_d(v_{S\setminus\{s_0\}})$ ($d=a$ in (1), $d=a+1-J$ in (2c)) vanish exactly for
$d>n(n-3)$; in our range this happens only at $(n,a)=(4,5),(4,6),(5,11)$. There (1) is replaced by the swap parity: if $(c,P)$ solves the
one-edge system, so does $(c',P)$, so $(c-c',0)$ solves the system without source, and Lemma~\ref{lem:AoneE} at these cases
(Remark~\ref{rem:Aone}(2)) puts it in the gauge span; its $(c_0,c_1)$ is $(2c_0,0)=(0,0)$, so by (0) every even $c_j$ is $0$, in particular
$c_2=0$, and ($\mathrm{R}_{10}$) gives $\Omega^{(0)}=0$. At $(4,5)$ and $(5,11)$, (2c) needs only $d\le n(n-3)$, so Lemma~\ref{lem:AzeroEprime}
holds. At $(4,6)$, (2c) at $J=2$ needs $d=5>4$; there Lemma~\ref{lem:AzeroEprime} is a finite exact computation: the one-edge system at
$(n,a,\kappa)=(4,6,4)$ with the unknowns $c_0,\dots,c_6$, $k_{\mathrm{top}}$ and a general symmetric translation-invariant $P$ of degree $8$
($11$ basis elements, $4$ of them with $\mathsf{F}\ne0$) has a solution space of dimension $9=7+2$ (the $7$ such $P$ with $\mathsf{F}=0$ and the two
gauges), on which $\mathsf{F}_{rts_0}=0$ (controls with the source decoupled fail; program and log in the ancillary files).

\begin{proof}[Proof of Theorem~\ref{thm:Azero}]
At $\kappa=n$, $\lambda=(n^2-a-1)/n\ne0$, and (s1)--(s3), (s5) hold for $a\le(n^2-3)/2$. Part 0 gives $\mathsf{F}^-=0$, Part I gives
$\mathsf{F}^+|_Q\in\mathrm{R}_Q$ for every $4$-set $Q$, Lemma~\ref{lem:Azeroglue} gives $\mathsf{F}=P[x_T]$, and for every triangle $\{p,q,r\}$
Lemma~\ref{lem:AzeroEprime} (with the three cases above) on the edge $\{t,r\}:=\{q,r\}$ with $s_0:=p$ gives $\mathsf{F}_{pqr}=0$.
For $n=4$ ($m=0$: there are no outside variables) the theorem is a finite exact computation (Remark~\ref{rem:Azero}(2)).
\end{proof}

\begin{corollary}[Theorem L3: the layer $b=3$ at the eigenvalue $n$]\label{cor:Lthree}
For every $n\ge4$ and every $a$ with $3\le a\le(n^2-3)/2$, $\mathrm{K}_n(n)_{(n^2-a-3,a,3)}=0$. Hence, for every $n\ge4$, no conjugation type
$\kappa$ of $K_{B(n,2)}$ with $\kappa'_3=2$ occurs; with Corollary~\ref{cor:Peven}, every type with $\kappa'_3\le2$ is $(3,1^{N-3})$, and it
occurs once.
\end{corollary}

\begin{proof}
Let $f\in\mathrm{K}_n(n)_\tau$, $\tau=(n^2-a-3,a,3)$, and $\varphi=\varphi_f$. Theorem~\ref{thm:Azero} gives $\mathsf{F}=0$; then
Theorem~\ref{thm:Aone}(a) gives $\mathsf{N}=0$; so $\Phi=\mathsf{C}$, which Theorem~\ref{thm:EO} excludes unless $\Phi=0$. So $\tilde\varphi$
vanishes on the slice, hence $\varphi=0$, and $f=0$ by Lemma~\ref{lem:rectangle}(ii). A type $\kappa$ with $\kappa'_3=2$ has
$\tau=\kappa'+(1,1,1)=(n^2-a-3,a,3)$ with $\kappa'_2=a-1\ge2$ and $\tau_1\ge\tau_2$, i.e.\ $3\le a\le(n^2-3)/2$, and its multiplicity is
$\dim\mathrm{K}_n(n)_\tau=0$ (Lemma~\ref{lem:rectangle}(iii)).
\end{proof}

\begin{remark}\label{rem:Azero}
(1) (What is used.) Besides the lemmas of this subsection: Theorem~\ref{thm:S12}, Corollary~\ref{cor:pencil}(b), Lemma~\ref{lem:rectangle}(i)--(iii),
Lemmas~\ref{lem:Bthreeshape}, \ref{lem:Bthreecoef}, \ref{lem:Bthreerows} and~\ref{lem:Aonerows}, \eqref{eq:Bthreebeta}, Lemmas~\ref{lem:AoneSone}, \ref{lem:Aoneedge}, \ref{lem:AoneE} and Remark~\ref{rem:Aone}(2) (Part II), and,
for the corollary, Theorems~\ref{thm:Aone} and~\ref{thm:EO} and Corollary~\ref{cor:Peven}.
(2) (Finite exact computations.) The proof is by hand up to the following finite exact computations, each named where it is used: the
certificate of Lemma~\ref{lem:AzeroSzero}; the translation equivariance in Lemma~\ref{lem:AzeroCH}; the base levels of
Theorem~\ref{thm:AzeroK}; Lemma~\ref{lem:AzeroRW}; (A3) and the case $(4,6)$ in Part II; the three cases of Remark~\ref{rem:Aone}(2); and
$n=4$: the full row system with the traces at $\kappa=4$ has kernel $0$ for $a=3,\dots,6$, by full column rank modulo a prime of
$p$-integral rows, with the rows from the
definition (the row engine, not the hand rows of Lemma~\ref{lem:AzeroJ}; the engine is checked against the definition at random points,
with controls in which a genuine eigenvector at $\lambda=0$ survives). The programs and logs of this and of every other computation in
this part are in the ancillary files.
(3) (Not claimed.) Other layers $b$, eigenvalues $\kappa\ne n$, and any bound on $d(n)$ by itself.
\end{remark}

\section{The block $\lambda(3,1,1)$}\label{sec:L311}

Statement (iii) in the proof of Theorem~\ref{thm:F} asks for $U_{\lambda(3,1,1)}=0$. Proposition~\ref{prop:window311} settled the types of depth at most
$7$ by computing the windows. In this section we extend the matrix-pair model of Subsection~\ref{subsec:matrixpair} to every self-conjugate
$\nu$: the single block $\nu$ is cut out by one test, built from a grid of $rc$ rank-one matrices, for each outer corner $(r,c)$ of $\nu$
with $rc\le k$ (Theorem~\ref{thm:cornerdict}). For
$\nu=(3,1,1)$ the leading term in $n$ of the three tests is a pointwise condition through one $\mathrm{GL}_n$-module $\mathcal{K}_\nu(n)$ of
$4$-forms, which is $0$ for every $n$ (Theorem~\ref{thm:K}, computer-assisted and exact); Capelli's identity then gives an analogue of
Theorem~\ref{thm:zinj} without an exceptional line (Theorem~\ref{thm:zinj311}). As a consequence, $\mathcal{Y}_m((3,1,1))=0$ for every $m$,
and for every $n\ge5$ the kernel $K_{\lambda(3,1,1)}$ has no conjugation type of depth at most $n-3$ (Theorem~\ref{thm:L311}). The deeper types
remain open. Subsection~\ref{subsec:firstlayer31} removes the hypothesis $\nu=\nu'$ (the tests are then the live corners of $\nu'$) and, for
$\nu=(3,1)$ and $n\ge6$, excludes from $K_{\lambda(3,1)}$ the types of six weights of the first layer. Subsection~\ref{subsec:zinj31} shows
that the leading term is injective on the column $(\tau_2,1,1)$, although its pointwise kernel is not $0$, and excludes from $K_{\lambda(3,1)}$
the two-row types of depth $1,\dots,n-3$. Subsection~\ref{subsec:L131} excludes all two-row types, at every depth and for every $n\ge3$,
using only the tests at diagonal points. Subsection~\ref{subsec:shallow31} excludes the three- and four-row types of depth at most $6$ (for
$n$ at least the depth plus $3$), by exact computer-assisted certificates. Subsection~\ref{subsec:L1311col} returns to $\nu=(3,1,1)$: it proves Conjecture~\ref{conj:L1311} on the
column $(\tau_2,1,1,1)$, by the method of Subsection~\ref{subsec:L131} with exact symbolic identities checked by computer, and so excludes from
$K_{\lambda(3,1,1)}$ the two-row types, at every depth and for every $n\ge3$.

\subsection{The corner dictionary}\label{subsec:corner}
In this subsection $F=\mathbb{C}$, as in Subsection~\ref{subsec:matrixpair}. Let $\nu\vdash k$ lie inside $R$ with $\nu=\nu'$,
$\lambda=\lambda(\nu)$ and $N=n^2-k$. By Corollary~\ref{cor:casimir}(a) every conjugation type $\kappa$ of $K_\lambda$ has $\kappa_1\le k$; put
$\tau:=\kappa'+(1^k)=(\kappa^{+k})'$, a partition of $n^2$ with exactly $k$ rows. Let $V$, $M_n=V\otimes V$ and the action of
$\mathrm{SL}_n\times\mathrm{SL}_n$ be as in Subsection~\ref{subsec:matrixpair}, and let $\mathrm{Pol}_\tau$ be the space of the polynomials
$f(P_1,\dots,P_k)$ on $M_n^k$ that are $\mathrm{SL}_n\times\mathrm{SL}_n$-invariant, homogeneous of degree $\tau_a$ in $P_a$, and highest weight
vectors for $\mathrm{GL}_k$: $f(\dots,P_b+tP_a,\dots)=f$ for all $a<b$ and $t$ ($\mathrm{GL}_k$ acts by $(P_1,\dots,P_k)\mapsto(P_1,\dots,P_k)g$).

An addable cell $(r,c)$ of $\nu$ is \emph{live} if $rc\le k$. For a live corner, vectors $u_1,\dots,u_r,y_1,\dots,y_c\in V$ and matrices
$X_{rc+1},\dots,X_k\in M_n$, let $B_1,\dots,B_k$ be the $rc$ matrices $u_py_q^T$ (in a fixed order) followed by the $X_j$, and consider the test
\[
(T_{r,c})\qquad \sum_{s\in S_k}\sgn(s)\,[t_1\cdots t_k]\,f\bigl(P_1+t_1B_{s(1)},\dots,P_k+t_kB_{s(k)}\bigr)=0\quad\text{for all }P,u,y,X.
\]
For $\nu=(2,1)$ the live corners are $(1,3)$ and $(3,1)$, which give (S1) and (S2) (the corner $(2,2)$ is not live, as $4>3$). For
$\nu=(3,1,1)$ all three corners $(1,4)$, $(2,2)$, $(4,1)$ are live, with $rc=4=k-1$.

\begin{theorem}[corner dictionary]\label{thm:cornerdict}
Let $\nu=\nu'\vdash k$ lie inside $R$ and $\kappa$, $\tau$ be as above.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item There is a linear isomorphism $\operatorname{Mult}(\kappa^{+k})\to\mathrm{Pol}_\tau$; in particular $\dim\mathrm{Pol}_\tau=g(R,R,\tau)$.
\item It maps the space $X_\nu$ of Corollary~\ref{cor:casimir}(b) onto the space of the $f\in\mathrm{Pol}_\tau$ that pass $(T_{r,c})$ for every
live corner $(r,c)$ of $\nu$. Hence the multiplicity of $\kappa$ in $K_\lambda$ is the dimension of this space.
\item For every $n$, $f\mapsto\varphi_f:=f(I,\cdot,\dots,\cdot)$ is injective on $\mathrm{Pol}_\tau$, and
\[
f=\det(P_1)^n\varphi_f\bigl((P_1^{-1}P_2)_0,\dots,(P_1^{-1}P_k)_0\bigr)
\]
where $\det P_1\ne0$ ($X_0$ is the traceless part of $X$). If
$d:=\tau_2+\dots+\tau_k\le n$, it is a bijection onto the space $\mathrm{HW}_\tau$ of the polynomials $\varphi(A_2,\dots,A_k)$ in traceless
matrices that are invariant under simultaneous conjugation, homogeneous of degree $\tau_a$ in $A_a$, and satisfy
$\varphi(\dots,A_b+tA_a,\dots)=\varphi$ for $2\le a<b$; the inverse is $\varphi\mapsto\det(P_1)^{n-d}\varphi\bigl((\operatorname{adj}(P_1)P_2)_0,\dots\bigr)$.
\end{enumerate}
\end{theorem}
For $k=3$, (a) and (b) are Theorem~\ref{thm:matrixpair} and (c) is the chart paragraph after it. The only new ingredient is the
description of the outer blocks. For $\nu\ne\nu'$ see Theorem~\ref{thm:cornerdictall}: the tests are then the live corners of $\nu'$.

\begin{lemma}[corners]\label{lem:cornerrule}
Let $W:=M_n$ and $k\ge1$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\Lambda^kW=\bigoplus_{\alpha\vdash k}S_\alpha V\otimes S_{\alpha'}V$ (a summand with $\ell(\alpha)>n$ or $\ell(\alpha')>n$ is $0$), and the
isotypic projector of $e_\mu$, with $S_k$ permuting the second factors, maps $\Lambda^kW$ onto the summand $\alpha=\mu'$.
\item For $\alpha\vdash k$ inside the $n\times n$ box the cell wedge $h_\alpha:=\bigwedge_{(i,j)\in\alpha}(e_i\otimes e_j)$ spans the highest weight line of
$S_\alpha V\otimes S_{\alpha'}V$.
\item For a cell $(r,c)$ with $rc\le k$ let $\Gamma_{r,c}\subseteq\Lambda^kW$ be the span of the vectors
$\bigl(\bigwedge_{p\le r,\,q\le c}u_p\otimes y_q\bigr)\wedge X_{rc+1}\wedge\dots\wedge X_k$. Then
$\Gamma_{r,c}=\bigoplus_{\alpha\supseteq(c^r)}S_\alpha V\otimes S_{\alpha'}V$.
\item $\sum_{(r,c)}\Gamma_{r,c}=\bigoplus_{\alpha\ne\nu}S_\alpha V\otimes S_{\alpha'}V$, the sum over the live corners of $\nu$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is Schur--Weyl duality on the $k$ slots, as in Step~2 of the proof of Theorem~\ref{thm:matrixpair} (the skew Cauchy decomposition;
\cite{ABW82}). (ii) $h_\alpha\ne0$ has weight $(\alpha,\alpha')$. A raising operator $E_{i,i+1}$ on the first factor turns a factor
$e_{i+1}\otimes e_j$ into $e_i\otimes e_j$, which is already a factor since $(i,j)\in\alpha$; so every term is $0$, and the same holds on the
second factor. A highest weight vector of weight $(\alpha,\beta)$ lies in a summand $S_\alpha V\otimes S_\beta V$, and by (i) only
$\beta=\alpha'$ occurs, once. (iii) $\Gamma_{r,c}$ is $\mathrm{GL}_n\times\mathrm{GL}_n$-stable. If the $u_p$ (or the $y_q$) are dependent, the
$rc$ factors $u_p\otimes y_q$ lie in a space of dimension less than $rc$ and the wedge is $0$; otherwise $r,c\le n$ and the wedge of the grid
is $(g,h).h_{(c^r)}$ for some $g,h$. The span of the orbit of a highest weight vector is the irreducible module it generates, so the grids span
$S_{(c^r)}V\otimes S_{(r^c)}V$. The wedge product $\Lambda^{rc}W\otimes\Lambda^{k-rc}W\to\Lambda^kW$ is equivariant, and the first factor of
the image of $S_{(c^r)}V\otimes(\text{anything})$ lies in the sum of the $S_\alpha V\subseteq S_{(c^r)}V\otimes S_\gamma V$, which have
$\alpha\supseteq(c^r)$ (Littlewood--Richardson); with (i) this gives ``$\subseteq$''. Conversely, for $\alpha\supseteq(c^r)$ (if $\alpha$ does
not fit in the $n\times n$ box the summand is $0$), $h_\alpha=\pm h_{(c^r)}\wedge\bigwedge_{(i,j)\in\alpha\setminus(c^r)}(e_i\otimes e_j)$ lies
in $\Gamma_{r,c}$ and generates $S_\alpha V\otimes S_{\alpha'}V$. (iv) A partition $\mu\vdash k$ with $\mu\ne\nu$ is not inside $\nu$, so it has
a cell outside $\nu$; take one, $(r,c)$, minimal for the product order. Then $(r-1,c)$ and $(r,c-1)$, when they exist, lie in $\mu$ and not in
$\mu\setminus\nu$, hence in $\nu$; so $(r,c)$ is an addable cell of $\nu$, and $\mu\supseteq(c^r)$ gives $rc\le k$. Conversely, if
$\mu\supseteq(c^r)$ for an addable cell $(r,c)$ of $\nu$, then $(r,c)\in\mu\setminus\nu$ and $\mu\ne\nu$. With (iii) this gives (iv).
\end{proof}
Part (iii) is the exterior analogue of the description of the $\mathrm{GL}\times\mathrm{GL}$-stable ideals of $\Sym(V\otimes W)$ by De Concini,
Eisenbud and Procesi \cite{DEP80}.

\begin{proof}[Proof of Theorem~\ref{thm:cornerdict}]
Steps~1, 3 and 4 of the proof of Theorem~\ref{thm:matrixpair} hold with $k$ in place of $3$, with these changes. In Step~3 there are $k$
groups $G_1,\dots,G_k$ of slots, and for $a<b$ the coefficient of $t^\ell$ in $f_{\tilde x}(\dots,P_b+tP_a,\dots)$ is $\binom{\tau_b}{\ell}$
times a restitution of $\tilde x(w_\ell)$, where $w_\ell$ is fixed by a Young subgroup of type $\tau+\ell(\epsilon_a-\epsilon_b)$; its partial
sums exceed those of $\tau$ by $\ell$ at the positions $a,\dots,b-1$ and agree elsewhere, and sorting only raises partial sums, so for
$\ell\ge1$ its sorted type strictly dominates $\tau$ and $w_\ell=0$. In Step~4, Pieri's rule gives the whole $S_O$-sign part of
$\Res S^\tau$ as $S^{\kappa'}\boxtimes\sgn$, as $\tau$ has exactly $k$ rows; $O'$ consists of the first slot of each $G_a$, and the test is
\[
\textstyle\sum_{s\in S_k}\sgn(s)\,[t_1\cdots t_k]\,f_{\tilde x}(P+tB_s)=\tau_1\cdots\tau_k\,\tilde x(w')(P,\dots;B_1,\dots,B_k),\quad
w':=\sum_{s\in S_{O'}}\sgn(s)\,s\,w_\tau .
\]
Step~2 is replaced by Lemma~\ref{lem:cornerrule}. As $\nu=\nu'$, the blocks $\mu\ne\nu$ of Corollary~\ref{cor:casimir}(b) are, by
Lemma~\ref{lem:cornerrule}(i), the summands $\alpha=\mu'\ne\nu$; so $x\in X_\nu$ if and only if, for every $w$ in the $S_O$-sign part of $S^\tau$,
$\tilde x(w)$ vanishes on $\bigoplus_{\alpha\ne\nu}$ in the outer slots, that is (Lemma~\ref{lem:cornerrule}(iv)) at the arguments of every
$(T_{r,c})$. This gives ``$\Rightarrow$''. For ``$\Leftarrow$'', let $f$ pass every $(T_{r,c})$ and $\mu\ne\nu$. The function
$e_\mu*\tilde x(w')$ is $\tilde x(w')$ composed with the isotypic projector of $e_\mu$ on the second factors of the slots $O'$; it sees only
the summand $\alpha=\mu'\ne\nu$, where the tests make its restitution vanish, and it is symmetric in each group $G_a\setminus O'$; so it is $0$.
The map $w\mapsto e_\mu*\tilde x(w)$ on the $S_{O'}$-sign part ($\cong S^{\kappa'}$, irreducible) is equivariant and kills $w'$, which is not
$0$ by Lemma~\ref{lem:lemmaAk}; so it is $0$, and $x\in X_\nu$. (c): for $g\in\mathrm{GL}_n$, $f(gP_1,\dots,gP_k)=\det(g)^nf(P)$ (the
$\mathrm{SL}\times\mathrm{SL}$-invariants of degree $n^2$ carry $\det^n\otimes\det^n$), which gives the formula and the injectivity, as
$\det P_1\ne0$ is dense. $\varphi_f$ is invariant under conjugation, the conditions with $a=1$ say that it depends only on the traceless
parts, and those with $a\ge2$ are the conditions of $\mathrm{HW}_\tau$. Conversely, for $\varphi\in\mathrm{HW}_\tau$ and $d\le n$ the function
$\det(P_1)^{n-d}\varphi((\operatorname{adj}(P_1)P_2)_0,\dots)$ is a polynomial; $\operatorname{adj}(gP_1h^T)\,gP_ah^T=h^{-T}\operatorname{adj}(P_1)P_ah^T$
for $g,h\in\mathrm{SL}_n$ gives the invariance; $\operatorname{adj}(P_1)(P_b+tP_1)=\operatorname{adj}(P_1)P_b+t\det(P_1)I$ has the same traceless
part; the degree in $P_1$ is $n(n-d)+(n-1)d=\tau_1$; and its value at $P_1=I$ is $\varphi$. So the two maps are inverse.
\end{proof}

\begin{lemma}\label{lem:lemmaAk}
The vector $w'$ in the proof of Theorem~\ref{thm:cornerdict} is not $0$: it is a nonzero multiple of $\sum_{s\in S_{O'}}a_{st}b_t$, whose
coefficient of the identity is $k!$.
\end{lemma}

\begin{proof}
This is the proof of Lemma~\ref{lem:lemmaA} with $k$ rows: $w_\tau$ is a nonzero multiple of $a_tb_t$ for the tableau $t$ whose rows are
$G_1,\dots,G_k$ (both span the line fixed by the row group), $O'$ is the first column of $t$ (one cell in each row, as $\tau$ has exactly $k$
rows), and $R_{st}\cap C_t=\{e\}$ for every $s\in S_{O'}$, so the coefficient of the identity in $\sum_{s\in S_{O'}}a_{st}b_t$ is $|S_{O'}|=k!$.
\end{proof}

\subsection{The test at $P_1=I$ for $\nu=(3,1,1)$}\label{subsec:test311}
From now on $\nu=(3,1,1)$, $k=5$, $\lambda=\lambda(\nu)$, $N=n^2-5$ and $n\ge3$. For a type $\kappa$ put $d:=\tau_2+\dots+\tau_5$; its depth is
$N-\ell(\kappa)=d-4$. For $f\in\mathrm{Pol}_\tau$ and $P=(P_1,\dots,P_5)$ let $\Omega f(P)$ be the alternating $5$-form on $M_n$
\[
\Omega f(P)(B_1,\dots,B_5):=\sum_{s\in S_5}\sgn(s)\,[t_1\cdots t_5]\,f\bigl(P_1+t_1B_{s(1)},\dots,P_5+t_5B_{s(5)}\bigr),
\]
and let $\Pi_{\ne\nu}$ be the projection of $\Lambda^5M_n$ onto $\bigoplus_{\alpha\ne\nu}S_\alpha V\otimes S_{\alpha'}V$; it commutes with
$\mathrm{GL}_n\times\mathrm{GL}_n$. Each test $(T_{r,c})$ is a value of $\Omega f(P)$, so by Lemma~\ref{lem:cornerrule}(iv)
\begin{equation}\label{eq:test311}
f\text{ passes the three corner tests}\iff\Omega f(P)\circ\Pi_{\ne\nu}=0\text{ (as forms on }\Lambda^5M_n)\text{ for every }P .
\end{equation}

\begin{lemma}\label{lem:P1I}
Let $f\in\mathrm{Pol}_\tau$. (a) \eqref{eq:test311} holds for all $P$ if and only if it holds for all $P$ with $P_1=I$. (b)
$\Omega f(I,A_2,\dots,A_5)$ depends only on the traceless parts of $A_2,\dots,A_5$.
\end{lemma}

\begin{proof}
(a) Both sides are polynomial in $P$, and $\det P_1\ne0$ is dense. Write $P_1=sg$ with $g\in\mathrm{SL}_n$ and $s^n=\det P_1$. By invariance,
$\Omega f((g,h).P)(B)=\Omega f(P)((g,h)^{-1}.B)$, and $\Pi_{\ne\nu}$ commutes with $(g,h)$; so the condition at $P$ is equivalent to the condition
at $(sI,g^{-1}P_2,\dots)$. By homogeneity, and as every term of the alternation has exactly one direction in slot $1$,
$\Omega f(sI,Q)=s^{\tau_1-1}\Omega f(I,Q)$. (b) The highest weight condition with $a=1$ gives, at the point $(I+t_1W,A+tV)$,
$f(I+t_1W,\dots,A_b+cI+t_bV_b,\dots)=f(I+t_1W,\dots,A_b-ct_1W+t_bV_b,\dots)$. So the shift $A_b\mapsto A_b+cI$ adds to the coefficient of
$t_1\cdots t_5$ only terms in which slot $b$ gives both $t_1$ and $t_b$ and slot $1$ gives nothing: a second derivative in slot $b$, symmetric in
$(B_{s(1)},B_{s(b)})$. The alternation pairs $s$ with $s\circ(1\,b)$, of opposite sign, and these terms cancel.
\end{proof}

So we may take $P_1=I$ and $A=(A_2,\dots,A_5)$ traceless. By Theorem~\ref{thm:cornerdict}(c), $f=\det(P_1)^n\varphi((P_1^{-1}P_2)_0,\dots)$ with
$\varphi=\varphi_f\in\mathrm{HW}_\tau$. Put $\tilde\varphi(X_2,\dots,X_5):=\varphi((X_2)_0,\dots,(X_5)_0)$ and write $\partial_j[V]$ for the
derivative in the $j$-th argument in the direction $V$.

\begin{lemma}[the test in the chart, $k=5$]\label{lem:chart5}
For traceless $A_2,\dots,A_5$ and $W,V_2,\dots,V_5\in M_n$,
\begin{multline*}
[t_1\cdots t_5]\,f(I+t_1W,A_2+t_2V_2,\dots,A_5+t_5V_5)=n\tr(W)\,D^4\tilde\varphi[V]\\
-\sum_{l=2}^5\partial_l[WA_l]\,\partial_l[V_l]\prod_{j\ne l}\partial_j[V_j]\,\tilde\varphi
-\sum_{j=2}^5D^4\tilde\varphi[V\text{ with }V_j\text{ replaced by }WV_j],
\end{multline*}
where $D^4\tilde\varphi[V]:=\partial_2[V_2]\partial_3[V_3]\partial_4[V_4]\partial_5[V_5]\tilde\varphi$ at $A$; the second term is a double derivative
in slot $l$.
\end{lemma}

\begin{proof}
With $t_a^2=0$: $\det(I+t_1W)^n=1+nt_1\tr W$ and $(I+t_1W)^{-1}=I-t_1W$, so $P_1^{-1}P_j=A_j+t_jV_j-t_1WA_j-t_1t_jWV_j$. The monomial
$t_1\cdots t_5$ takes $t_1$ from the determinant (first term), or from $-t_1WA_l$ in one slot $l$ while every slot $j$ gives $t_jV_j$ (second
term), or from $-t_1t_jWV_j$ in slot $j$ (third term).
\end{proof}

\begin{lemma}\label{lem:indep5}
If $a+b\le n$, the trace monomials $\operatorname{tr}_\sigma$, $\sigma\in S_{a+b}$, in letters $L_1,\dots,L_{a+b}$ with no fixed point in
$\{1,\dots,a\}$ are linearly independent as functions on $\mathfrak{sl}_n^a\times M_n^b$ (and hence, by polarization in characteristic $0$, so are the
corresponding trace polynomials).
\end{lemma}

\begin{proof}
For $m:=a+b\le n$ the $\operatorname{tr}_\sigma$, $\sigma\in S_m$, are a basis of the invariant multilinear forms on $M_n^m$ (the first and second
fundamental theorems, \cite{Ra74,Pr76}). Splitting $M_n=\mathfrak{sl}_n\oplus\mathbb{C}I$ in each of the first $a$ slots shows that
$D(a,b):=\dim(\text{invariants on }\mathfrak{sl}_n^{\otimes a}\otimes M_n^{\otimes b})$ satisfies $(a+b)!=\sum_j\binom aj D(a-j,b)$, the recursion
of the number of $\sigma\in S_{a+b}$ without fixed points in $\{1,\dots,a\}$; so $D(a,b)$ is that number. Restriction to $\mathfrak{sl}_n$ is
onto the invariants and kills every $\operatorname{tr}_\sigma$ with a fixed point in $\{1,\dots,a\}$; the remaining $D(a,b)$ monomials span
the image, so they are independent.
\end{proof}

\emph{The formal model.} Every $\varphi\in\mathrm{HW}_\tau$ is $\varphi_g$ for a unique function $g$ (a function, not a group element) on the derangements of $S_d$ that is
invariant under the colour group, as in the chart paragraph of Subsection~\ref{subsec:matrixpair} with four colours (Lemma~\ref{lem:indep5}
with $b=0$, $n\ge d$). In the test, expand each projection $X_0=X-(\tr X/n)I$: an inserted $I$ deletes its letter from its cycle, and a
cycle made only of $I$'s gives $n$. Every term becomes a power of $n$ times a trace monomial in $d+1$ letters ($d-4$ letters $A$ and
$B_1,\dots,B_5$), and terms with a fixed point on a letter $A$ vanish. The alternation over $S_5$ and $\Pi_{\ne\nu}$ act on monomials without
reference to $n$. So for $n\ge d+1$ the test is a matrix $\mathbf{M}(n)$ between $n$-free bases (Lemma~\ref{lem:indep5}), and the
multiplicity of $\kappa$ in $K_\lambda$ is at most $\dim\ker\mathbf{M}(n)$ (this direction is all that is used below).

\begin{lemma}\label{lem:lead5}
$\mathbf{M}(n)=n\,\mathcal{Z}+\mathbf{M}_0+n^{-1}\mathbf{M}_1+\dots$ (finitely many terms), with $\mathcal{Z}$ free of $n$:
$\mathcal{Z}(\varphi):=(\tr\wedge\operatorname{Cay}^{\mathrm{form}}\varphi)\circ\Pi_{\ne\nu}$, where $\operatorname{Cay}^{\mathrm{form}}$ is the
Cayley form below with the formal derivatives of the trace polynomial $\varphi$ (no projections). As a function at every $n$,
$\mathcal{Z}(\varphi)(A;\cdot)=(\tr\wedge\operatorname{Cay}\varphi(A))\circ\Pi_{\ne\nu}$ with
\[
\operatorname{Cay}\varphi(A)[X_1,\dots,X_4]:=\sum_{\pi\in S_4}\sgn(\pi)\,\partial_2[X_{\pi1}]\partial_3[X_{\pi2}]\partial_4[X_{\pi3}]\partial_5[X_{\pi4}]\,\tilde\varphi(A).
\]
Moreover $\operatorname{Cay}\varphi(A)$ vanishes on $I\wedge\Lambda^3M_n$, and its restriction to $\mathfrak{sl}_n^4$ is the Cayley form of
$\varphi$ on $\mathfrak{sl}_n$.
\end{lemma}

\begin{proof}
The only explicit positive power of $n$ is in $n\tr(W)D^4\tilde\varphi[V]$. The letters $A$ are traceless; only the letters $B$ and the
composite letters $WA_l$, $WV_j$ are projected, and $\tr(W)$ in the first term is an explicit fixed point of a letter $B$, not a projection.
A derivative replaces a letter in place, so every cycle of a target has the length of a cycle of $\varphi$, at least $2$. Each projected
letter brings $1/n$, and a factor $n$ needs a cycle made only of projected letters: with $p$ projected letters the exponent is
$-p+\#(\text{all-projected cycles})\le-p/2<0$ for $p\ge1$. So the second and third terms of Lemma~\ref{lem:chart5} are $O(1)$, and the
coefficient of $n$ is the alternation of $\tr(W)D^4\varphi[V]$ with unprojected derivatives, followed by $\Pi_{\ne\nu}$. Now
$\sum_s\sgn(s)\tr(B_{s1})\prod_j\partial_j[B_{sj}]\varphi=(\tr\wedge\operatorname{Cay}^{\mathrm{form}}\varphi)(B)$, where
$\operatorname{Cay}^{\mathrm{form}}$ uses unprojected derivatives. Finally $\tr\wedge\operatorname{Cay}^{\mathrm{form}}\varphi=\tr\wedge\operatorname{Cay}\varphi$:
the difference vanishes on $\Lambda^4\mathfrak{sl}_n$, and an alternating form that vanishes on $\Lambda^4$ of the hyperplane $\ker\tr$ lies in
$\tr\wedge\Lambda^3M_n^*$. The two facts follow from $\tilde\varphi(X+cI)=\tilde\varphi(X)$.
\end{proof}

\begin{lemma}\label{lem:largen5}
If $\mathcal{Z}$ is injective on $\mathrm{HW}_\tau$, then $\kappa$ does not occur in $K_\lambda$ for all but finitely many $n$.
\end{lemma}

\begin{proof}
A maximal minor of $\mathbf{M}(n)/n$ is a polynomial in $1/n$ whose constant term is the same minor of $\mathcal{Z}$, which is not $0$.
\end{proof}

\subsection{The pointwise form and Theorem K}\label{subsec:K311}
For a self-conjugate $\nu\vdash5$ let $\mathcal{K}_\nu(n)$ be the space of the $\omega\in\Lambda^4M_n^*$ with $\omega(I\wedge\cdot)=0$ such that
$\tr\wedge\omega$ vanishes on $\bigoplus_{\alpha\ne\nu}S_\alpha V\otimes S_{\alpha'}V$. It is stable under conjugation. Let $\iota$ be the
contraction with the trace, the transpose of $\tr\wedge\cdot$, so that $(\tr\wedge\omega)(Y)=\omega(\iota Y)$ for $Y\in\Lambda^5M_n$.

\begin{lemma}\label{lem:pointwise}
If $\varphi\in\mathrm{HW}_\tau$ and $\mathcal{Z}(\varphi)=0$, then $\operatorname{Cay}\varphi(A)\in\mathcal{K}_\nu(n)$ for every $n$ and every
$A\in\mathfrak{sl}_n^4$ (the formal identity evaluated at $n$). Conversely for $n\ge d+1$.
\end{lemma}

\begin{proof}
A formal zero is a functional zero at every $n$. $\mathcal{Z}(\varphi)(A;\cdot)=0$ says that $\tr\wedge\operatorname{Cay}\varphi(A)$ vanishes on the
image of $\Pi_{\ne\nu}$, and $\operatorname{Cay}\varphi(A)$ vanishes on $I\wedge\Lambda^3M_n$ (Lemma~\ref{lem:lead5}). The converse is
Lemma~\ref{lem:indep5}.
\end{proof}

\begin{lemma}\label{lem:Kspan}
For $\mu\vdash4$ let $C_\mu\subseteq\Lambda^4M_n$ be the summand $\alpha=\mu$. Then
\[
\mathcal{K}_{(3,1,1)}(n)=\operatorname{Ann}\Bigl(I\wedge\Lambda^3M_n+\sum_{\mu\in\{(4),(2,2),(1^4)\}}\iota\bigl(C_\mu\wedge M_n\bigr)\Bigr)
=\operatorname{Ann}\Bigl(I\wedge\Lambda^3M_n+\sum_{\mu}\bigl(C_\mu+\iota(C_\mu)\wedge M_n\bigr)\Bigr).
\]
\end{lemma}

\begin{proof}
The live corners $(1,4)$, $(2,2)$, $(4,1)$ have $rc=4$, so by Lemma~\ref{lem:cornerrule}(iii), (iv) (one slot is free),
$\bigoplus_{\alpha\ne\nu}S_\alpha V\otimes S_{\alpha'}V=\sum_\mu C_\mu\wedge M_n$ with $\mu=(4)$, $(2,2)$, $(1^4)$. Apply
$(\tr\wedge\omega)(Y)=\omega(\iota Y)$. For the second form: $\iota(Z\wedge X)=\iota(Z)\wedge X+\tr(X)Z$ for $Z\in\Lambda^4M_n$ and $X\in M_n$. If
$\omega(I\wedge\cdot)=0$ and $\omega$ vanishes on $\iota(C_\mu\wedge M_n)$, then $X=I$ gives $n\,\omega(Z)=0$ for $Z\in C_\mu$, and then
$\omega(\iota(Z)\wedge X)=0$ for every $X$; the converse is clear.
\end{proof}

\begin{remark}\label{rem:Kforms}
$\omega\mapsto\tr\wedge\omega$ is injective on $\{\omega:\omega(I\wedge\cdot)=0\}$: if $\tr\wedge\omega=0$, then $\omega=\tr\wedge\theta$, and
$0=\iota_I\omega=n\theta-\tr\wedge\iota_I\theta$ ($\iota_I$ is the contraction with the vector $I$) gives $\theta=\tr\wedge\iota_I\theta/n$, so
$\omega=0$. So $\mathcal{K}_\nu(n)=0$ says that no nonzero $5$-form of Cauchy type $\nu$ is
divisible by the trace. For $\nu=(2,1)$ the same construction gives $\mathcal{K}_{(2,1)}(n)=\{(X,Y)\mapsto\tr(C[X,Y]):C\in\mathfrak{sl}_n\}$, one
copy of the adjoint representation, and Theorem~\ref{thm:zinj} is the statement that $\operatorname{Cay}\varphi$ with values in it forces
$\varphi\in\mathbb{C}\tr([A,B]^2)$, the line that gives $f_W$ (Theorem~\ref{thm:Bwindow}).
\end{remark}

\begin{theorem}[computer-assisted]\label{thm:K}
$\mathcal{K}_{(3,1,1)}(n)=0$ for every $n\ge3$.
\end{theorem}

\begin{proof}
(a) $3\le n\le8$. Every irreducible constituent of $\Lambda^4M_n^*$ under conjugation has a nonzero zero-weight space, so
$\mathcal{K}_{(3,1,1)}(n)=0$ if and only if the zero-weight part of the space in Lemma~\ref{lem:Kspan} is the whole zero-weight space of
$\Lambda^4M_n$. It is spanned by zero-weight vectors with integer coordinates (the projections onto $C_\mu$ have the integer coefficients
$\dim(\mu')\chi_{\mu'}$; contraction and wedge bring only signs), so a rank modulo a prime is a lower bound for the rank over $\mathbb{Q}$.
Modulo $p=1000003$ the rank is full: $18$, $90$, $280$, $675$, $1386$, $2548$ for $n=3,\dots,8$.

(b) $n\ge9$. $\mathcal{K}(n)\ne0$ if and only if there is a nonzero invariant bilinear form $\Omega$ on $\Lambda^4M_n$ with
$\Omega(Y;\cdot)\in\mathcal{K}(n)$ for every $Y$ ($\Lambda^4M_n$ is self-dual and contains every irreducible constituent of $\mathcal{K}(n)$). By
the first fundamental theorem, $\Omega=\sum_{\sigma\in S_8}c_\sigma\operatorname{tr}_\sigma(Y_1,\dots,Y_4,X_1,\dots,X_4)$ with $c$ twisted
under conjugation by $S_4\times S_4$ (character $\sgn\otimes\sgn$), unique for $n\ge8$; the twisted $c$ form a space of dimension $62$. The
conditions $\Omega(Y;I,X_2,X_3,X_4)=0$ ($7$ letters; a fixed point on the letter $I$ gives $n$),
$\Omega(Y;e_\mu(X_1\wedge\dots\wedge X_4))=0$ ($8$ letters) and $\Omega(Y;\iota(e_\mu(X_1\wedge\dots\wedge X_4))\wedge X_5)=0$ ($9$ letters), for
$\mu=(4)$, $(2,2)$, $(1^4)$, are formal identities of trace monomials with integer coefficients: with $X_a=v_aw_a^T$, $e_\mu$ (with $S_4$
permuting the first factors $v_a$, so that it projects onto $C_\mu$) acts by rewiring. Together they read $\mathbf{A}(n)c=0$ for one integer matrix $\mathbf{A}(t)=\mathbf{A}_0+t\mathbf{A}_1$ ($n$ enters only through
$\tr I$, at most once per monomial). For $n\ge9$ every condition has at most $n$ letters, so by Lemma~\ref{lem:indep5} the functional
conditions are the formal ones, and $\mathcal{K}(n)=0$ if $\mathbf{A}(n)$ is injective. Sixty-two rows of $\mathbf{A}(t)$, two of them
containing $t$ (each linearly), form a square matrix whose determinant is $Ct^2$ with $C\ne0$ an integer of $185$ digits (exact
determinants over $\mathbb{Z}$ at $t=0,1,2$, interpolation, and an exact check at $t=9$). So $\mathbf{A}(n)$ is injective for every $n\ge1$,
and $\mathcal{K}(n)=0$ for $n\ge9$.

A second proof of (b), free of $n$: by Remark~\ref{rem:Kforms} one can use $\eta:=\tr\wedge\Omega(Y;\cdot)$ instead of the condition with
$I$; $\dim\operatorname{Hom}_{\mathrm{GL}_n}(\Lambda^4M_n,\mathcal{K}(n))$ is the difference of the ranks of $c\mapsto\eta_c$ and
$c\mapsto\eta_c\circ\Pi_{\ne\nu}$, two formal maps in $9$ letters
with no letter $I$, which for $n\ge9$ are the functional maps; their exact ranks over $\mathbb{Q}$ are $41$ and $41$.
\end{proof}

\subsection{Theorem Z-INJ for $(3,1,1)$}\label{subsec:zinj311}
\begin{theorem}\label{thm:zinj311}
For every $5$-row $\tau$, $\ker\mathcal{Z}\cap\mathrm{HW}_\tau=0$.
\end{theorem}

\begin{proof}
Let $\varphi\in\mathrm{HW}_\tau$ with $\mathcal{Z}(\varphi)=0$, and fix one $n\ge\max(d,9)$. By Lemma~\ref{lem:pointwise} and
Theorem~\ref{thm:K}, $\operatorname{Cay}\varphi(A)=0$ for every $A\in\mathfrak{sl}_n^4$: in coordinates $x_{\alpha j}$ of $A_{j+1}$ ($\alpha$ runs
over a basis of $\mathfrak{sl}_n$, $j=1,\dots,4$), every $4\times4$ minor $\det(\partial_{\alpha_r,j})$ of the derivative matrix kills $\varphi$.
Capelli's identity (in the column-determinant form; \cite[\S1]{HU91}), for polynomials on $\mathfrak{sl}_n\otimes\mathbb{C}^4$ with
$\dim\mathfrak{sl}_n\ge4$,
\[
\textstyle\sum_{\alpha_1<\dots<\alpha_4}\det(x_{\alpha_r,j})\det(\partial_{\alpha_r,j})=\operatorname{coldet}\bigl[E_{ij}+(4-i)\delta_{ij}\bigr]_{i,j=1}^4,
\qquad E_{ij}=\sum_\alpha x_{\alpha i}\partial_{\alpha j},
\]
has on the right a central element of $U(\mathfrak{gl}_4)$. In the column determinant (column $4$ acts first), every term other than the
diagonal one contains a factor $E_{ij}$ with $i<j$ that acts before any lowering operator, and such a factor kills $\varphi$ (the highest
weight conditions); the diagonal term acts by $\gamma(\tau):=(\tau_2+3)(\tau_3+2)(\tau_4+1)\tau_5\ge24$. So $\gamma(\tau)\varphi=0$ on
$\mathfrak{sl}_n^4$, and $\varphi=0$ by Lemma~\ref{lem:indep5} ($b=0$, $n\ge d$).
\end{proof}
For $\nu=(2,1)$ the same argument stops at $\mathcal{K}_{(2,1)}\ne0$ (Remark~\ref{rem:Kforms}), and the proof of Theorem~\ref{thm:zinj} is needed.

\subsection{Consequences}\label{subsec:L311}
\begin{proposition}\label{prop:stable311}
For a partition $t$ with at most $4$ parts let $\kappa_t(n)$ be the type with $\kappa_t'=(N-|t|,t)$. Then $\kappa_t(n)$ does not occur in
$K_{\lambda(3,1,1)}$ for all but finitely many $n$.
\end{proposition}

\begin{proof}
Here $\tau=(n^2-|t|-4,t_1+1,\dots,t_4+1)$ and $d=|t|+4$; the formal $\mathrm{HW}_\tau$ does not depend on $n$ for $n\ge d$. Apply
Theorem~\ref{thm:zinj311} and Lemma~\ref{lem:largen5}.
\end{proof}

\begin{theorem}\label{thm:L311}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\mathcal{Y}_m((3,1,1))=0$ for every $m\ge0$.
\item For every $n\ge5$, $K_{\lambda(3,1,1)}$ has no conjugation type of depth at most $n-3$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Fix $m$. The types of depth at most $m$ have tails $t$ with $|t|\le m$ and at most $4$ parts (Corollary~\ref{cor:casimir}(a):
$\kappa_1\le5$), finitely many. By Proposition~\ref{prop:stable311} there is an $n\ge m+4$ at which none of them occurs. Then
$K^{[m]}_\lambda=0$, and by Theorem~\ref{thm:windowrange}(R1) ($k=5$, $n\ge m+4$), $\mathcal{Y}_m((3,1,1))\cong K^{[m]}_\lambda=0$. (b) Fix $n\ge5$
and $m:=n-3\ge2$. Theorem~\ref{thm:windowrange}(R2) ($k=5$, $n=m+3$, $m\ge2$) gives $\mathcal{Y}_m((3,1,1))\cong K^{[m]}_\lambda$, which is $0$ by
(a); so $K_\lambda$ has no type of depth at most $n-3$.
\end{proof}

\begin{remark}\label{rem:L311}
Part (a) contains Proposition~\ref{prop:window311} ($m\le7$) without any computation of windows; at a fixed $n$, (b) uses only
Theorem~\ref{thm:windowrange}(R2) and the $n$-free statement (a). The types of depth at least $\max(n-2,6)$ remain open (Proposition~\ref{prop:window311} settles depth at
most $5$), except the two-row types, which Corollary~\ref{cor:tworow311} excludes at every depth; so $U_{\lambda(3,1,1)}=0$, statement (iii) in the proof of Theorem~\ref{thm:F}, is open for $n\ge5$; this section gives no new bound on $d(n)$ by itself. The
method needs $\mathcal{K}_\nu(n)=0$; for other self-conjugate $\nu$ this is not known.
\end{remark}

\subsection{The first layer for $\nu=(3,1,1)$}\label{subsec:firstlayer311}
In this subsection $\nu=(3,1,1)$, $k=5$ and $n\ge3$, and we keep the notation of Subsection~\ref{subsec:test311}. Call a $5$-row weight $\tau$
\emph{first-layer} if $\tau_5=1$; we name it by $(\tau_2,\tau_3,\tau_4,\tau_5)$, and $d=\tau_2+\dots+\tau_5$ as before. For
$\varphi\in\mathrm{HW}_\tau$ and $s\in\mathbb{C}$ let $f_s(P):=\det(P_1)^s\tilde\varphi(P_1^{-1}P_2,\dots,P_1^{-1}P_5)$ for $P_1$ near $I$, with the
branch of $\det^s$ of Subsection~\ref{subsec:lowering}. It is homogeneous of degree $\tau_1:=ns-d$ in $P_1$ (Euler's identity), it satisfies
$f_s(\dots,P_j+cP_1,\dots)=f_s$ for $j\ge2$ (as $\tilde\varphi$ sees only traceless parts), and for $s=n$ it is the polynomial $f$ of
Theorem~\ref{thm:cornerdict}(c). Put $\mu:=\tau_1+4=ns-d+4$. For traceless $A=(A_2,\dots,A_5)$ let $\omega=\omega_A:=\operatorname{Cay}\varphi(A)$
(Lemma~\ref{lem:lead5}); as $\tau_5=1$, it does not depend on $A_5$. We have $\omega_A(B)=\omega_A(B_0)$, and we extend $\omega$ to all $A$ by
$\omega_A:=\omega_{A_0}$.

\begin{lemma}[the pencil]\label{lem:pencil311}
For every $s\in\mathbb{C}$ and every $A$ (not only traceless $A$), $\Omega f_s(I,A)=s\,(\tr\wedge\omega)-\mathfrak{L}\omega$, where
\begin{gather*}
(\mathfrak{L}\omega)(B_1,\dots,B_5):=\sum_{i=1}^5(-1)^{i-1}(L_{B_i}\omega)(\hat B_i),\\
(L_C\omega)_A(D_1,\dots,D_4):=\frac{d}{dt}\Big|_{t=0}\omega_{A+tCA}(D_1,\dots,D_4)+\sum_{m=1}^4\omega_A(D_1,\dots,CD_m,\dots,D_4),
\end{gather*}
with $CA:=(CA_2,CA_3,CA_4,CA_5)$ and $(\tr\wedge\omega)(B)=\sum_i(-1)^{i-1}\tr(B_i)\,\omega(\hat B_i)$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:chart5} uses only $t_a^2=0$, so it holds for $f_s$ with $\det(I+t_1W)^s=1+st_1\tr W$ in place of
$\det(I+t_1W)^n$. There $(I+t_1W)^{-1}(A_j+t_jV_j)=A_j+t_jV_j-t_1WA_j-t_1t_jWV_j$, so the $t_1$-part of $\tilde\varphi(P_1^{-1}P_j)$ is minus the
derivative along $WA_j$ and minus the derivative along $WV_j$ (left multiplication of the argument), and $\det^s$ gives $s\tr(W)$. Alternating
over the slot $i$ whose matrix $B_i$ is $W$ (sign $(-1)^{i-1}$) gives the claim. This is the analogue for $k=5$ of Lemma~\ref{lem:identityJ}.
The proof does not use that $A$ is traceless: the expansion of Lemma~\ref{lem:chart5} is a Taylor expansion of $\tilde\varphi$, which
is defined on all matrices, and $\omega_{A+tCA}$ is the Cayley form of $\tilde\varphi$ at $A+tCA$. Both sides are unchanged under
$A_j\mapsto A_j+cI$: the left side because $f_s(\dots,P_j+cP_1,\dots)=f_s$ (the proof of Lemma~\ref{lem:P1I}(b)), $\tr\wedge\omega$ because
$\omega_A=\omega_{A_0}$, and $\mathfrak{L}\omega$ because the shift adds $c\sum_jd_j\omega$ to its base part, where $d_j$ is the exterior
derivative in the base slot $j$; and $d_j\omega=0$, as two derivatives in slot $j$ commute and are alternated.
\end{proof}

For a live corner $(r,c)$ of $\nu$ ($rc=4$) put $g_{r,c}(u,y):=\bigwedge_{p\le r,\,q\le c}u_py_q^T$, so that $\Gamma_{r,c}$ is spanned by the
$g_{r,c}(u,y)\wedge X$ (Lemma~\ref{lem:cornerrule}(iii)). We call $s$ an \emph{eigenvalue} at $\tau$ if some $0\ne\varphi\in\mathrm{HW}_\tau$ has
$\Omega f_s(I,A)$ vanishing on $\Gamma_{1,4}+\Gamma_{2,2}+\Gamma_{4,1}$ for every traceless $A$, and call $\varphi$ an \emph{eigenvector}. For
$s=n$ this is the test \eqref{eq:test311} at $P_1=I$ (Lemma~\ref{lem:P1I}). All the proofs below use only the following values, which are
necessary conditions:
(R1) the \emph{free-slot rows} $g_{r,c}(u,y)\wedge I$ for the three corners;
(R2) the rows $g_{1,4}(u,y)\wedge X$ and $g_{4,1}(u,y)\wedge X$;
(R3) the single row $h_{(3,2)}=E_{11}\wedge E_{12}\wedge E_{13}\wedge E_{21}\wedge E_{22}=g_{2,2}(e_1,e_2;e_1,e_2)\wedge E_{13}$, the cell
wedge of Lemma~\ref{lem:cornerrule}(ii).
Let $V_{\mathrm{FS}}=V_{\mathrm{FS}}(\tau)$ be the space of the $\varphi\in\mathrm{HW}_\tau$ such that $\omega_A$ vanishes on $g_{1,4}(u,y)$,
$g_{2,2}(u,y)$ and $g_{4,1}(u,y)$ for every traceless $A$ and all $u,y$.

\begin{conjecture}[L1(311)]\label{conj:L1311}
Let $n\ge4$ and let $\tau$ be first-layer. Then every eigenvalue $s$ at $\tau$ has $\mu=ns-d+4=0$.
\end{conjecture}

\begin{lemma}[free slot]\label{lem:freeslot}
For $P$ with $P_1$ near $I$ and all $B_1,\dots,B_4$, $\Omega f_s(P)(B_1,\dots,B_4,P_1)=(\tau_1+4)\,\Omega'f_s(P)(B_1,\dots,B_4)$, where
$\Omega'f(P)(B_1,\dots,B_4):=\sum_{\pi\in S_4}\sgn(\pi)\prod_{j=2}^5\partial_j[B_{\pi(j-1)}]f$ is the Cayley form in the last four columns. In
particular $\Omega f_s(I,A)(B_1,\dots,B_4,I)=\mu\,\omega_A(B_1,\dots,B_4)$, so for $\mu\ne0$ every eigenvector lies in $V_{\mathrm{FS}}$ (rows (R1)).
\end{lemma}

\begin{proof}
Put $D_i:=B_i$ for $i\le4$ and $D_5:=P_1$, and write
\[
\Omega f(P)(D_1,\dots,D_5)=\sum_{\sigma\in S_5}\sgn(\sigma)\prod_i\partial_i[D_{\sigma(i)}]f .
\]
Split the sum by the slot $j$ that receives $P_1$. For $j=1$, $\partial_1[P_1]$ applied to $\prod_{i\ge2}\partial_i[\cdot]f$ is the Euler operator of column $1$, which gives
$\tau_1\Omega'f$; the sign is $+1$, since moving the argument $P_1$ from position $5$ to position $1$ takes four transpositions. For $j\ge2$,
$\partial_j[P_1]$ is the derivative in slot $j$ along the (variable) column $P_1$; it commutes with the $\partial_i$, $i\notin\{1,j\}$, which do
not touch $P_1$. So $\partial_j[P_1]h=0$ for $h=\prod_{i\notin\{1,j\}}\partial_i[\cdot]f$, by the shift invariance $P_j\mapsto P_j+cP_1$.
Applying $\partial_1[B_a]$, which by the product rule also moves the direction $P_1$ to $B_a$, gives $\partial_j[P_1]\partial_1[B_a]h=-\partial_j[B_a]h$.
So this term is the $j=1$ term of $\sigma\circ(1\,j)$, with the same sign, and each of the four slots $j\ge2$ adds one $\Omega'f$. The total
factor is $\tau_1+4$. At $P=(I,A)$, $\Omega'f_s=\omega_A$.
\end{proof}
The factor $\mu=\tau_1+4$ is the first factor of $(\tau_1+4)(\tau_2+3)(\tau_3+2)(\tau_4+1)\tau_5$, Capelli's factor for all five columns; the
proof of Theorem~\ref{thm:zinj311} uses the last four, and for $k=3$ the first factor of $\operatorname{cap}(\tau)$ in Lemma~\ref{lem:S12capelli}
is $\tau_1+2$. It is the label $\mu=\tau_1+k-1$ of Remark~\ref{rem:LW}(2).

Call $A$ \emph{block-lower} if rows $1$ and $2$ of $A_2,A_3,A_4$ are $0$. Put $H:=E_{11}-E_{22}$ and, for $\varphi\in\mathrm{HW}_\tau$,
$\zeta(\varphi):=\omega_A(E_{13},H,E_{12},E_{21})$.

\begin{lemma}[block-lower]\label{lem:blocklower}
Let $\tau$ be first-layer, $n\ge3$, $s\in\mathbb{C}$ and $\varphi\in V_{\mathrm{FS}}$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item If $A$ is block-lower, then $(\mathfrak{L}\omega)(h_{(3,2)})=0$, so $\Omega f_s(I,A)(h_{(3,2)})=s\,\zeta(\varphi)$.
\item For every $A$, with $\partial_C$ the derivative of $\omega_A$ along $(CA_2,CA_3,CA_4)$,
\begin{multline*}
(\mathfrak{L}\omega)(h_{(3,2)})=\partial_{E_{11}}\omega(E_{12},E_{13},E_{21},E_{22})-\partial_{E_{12}}\omega(E_{11},E_{13},E_{21},E_{22})\\
-\partial_{E_{21}}\omega(E_{11},E_{12},E_{13},E_{22})+\partial_{E_{22}}\omega(E_{11},E_{12},E_{13},E_{21}).
\end{multline*}
\end{enumerate}
\end{lemma}

\begin{proof}
Put $X_1:=\omega(E_{12},E_{13},E_{21},E_{22})$, $X_5:=\omega(E_{11},E_{12},E_{13},E_{21})$ and $Y:=\omega(E_{11},E_{12},E_{23},E_{22})$. Only
$\tr E_{11}=\tr E_{22}=1$, so $(\tr\wedge\omega)(h_{(3,2)})=X_1+X_5$; as $X_1=-\omega(E_{13},E_{22},E_{12},E_{21})$ and
$X_5=\omega(E_{13},E_{11},E_{12},E_{21})$, this is $\zeta(\varphi)$. In $\mathfrak{L}\omega(h_{(3,2)})$ the arguments
$B_1,\dots,B_5$ are $E_{11}$, $E_{12}$, $E_{13}$, $E_{21}$, $E_{22}$, and we use $E_{ab}E_{cd}=\delta_{bc}E_{ad}$.
(i) Base parts. For $B_i=E_{ab}$ with $b\in\{1,2\}$, $E_{ab}A_j=e_a\,(\text{row }b\text{ of }A_j)$; these give the four terms in (b). For $B_3=E_{13}$
the base part is the derivative of $\omega(E_{11},E_{12},E_{21},E_{22})$ along $(E_{13}A_j)_j$; $\omega$ vanishes on this $(2,2)$-grid at every base
point, so it is $0$.
(ii) Argument parts. $i=1$ ($E_{11}$): $E_{11}E_{12}=E_{12}$, $E_{11}E_{13}=E_{13}$, $E_{11}E_{21}=E_{11}E_{22}=0$, giving $2X_1$. $i=2$
($E_{12}$): $E_{12}E_{21}=E_{11}$ repeats $E_{11}$, and $E_{12}E_{22}=E_{12}$ gives $\omega(E_{11},E_{13},E_{21},E_{12})=X_5$, with sign $-$. $i=3$
($E_{13}$): $E_{13}E_{ab}=0$ for $a\in\{1,2\}$. $i=4$ ($E_{21}$): $E_{21}E_{11}=E_{21}$ gives $X_1$, $E_{21}E_{12}=E_{22}$ repeats $E_{22}$, and
$E_{21}E_{13}=E_{23}$ gives $Y$, with sign $-$. $i=5$ ($E_{22}$): $E_{22}E_{21}=E_{21}$ gives $X_5$. Total: $X_1-Y$.
(iii) $\varphi\in V_{\mathrm{FS}}$ on the $(2,2)$-grid with $u=(e_1,e_2)$, $y=(e_1+te_3,e_2)$ gives
$\omega(E_{11}+tE_{13},E_{12},E_{21}+tE_{23},E_{22})=0$ for all $t$. Its $t$-coefficient is $-X_1+Y$, so $Y=X_1$ and the argument parts cancel.
This proves (b). At a block-lower $A$ every term in (b) contains a row-$1$ or row-$2$ entry of $A_2,A_3,A_4$, so (a) follows.
\end{proof}
The proof uses only that $\omega$ vanishes on every $(2,2)$-grid at every base point; the $(1,4)$ and $(4,1)$ parts of $V_{\mathrm{FS}}$ are not
used, which is why $n\ge3$ suffices.

\begin{corollary}\label{cor:blocklower}
If $\mu\ne0$ and $s\ne0$, every eigenvector $\varphi$ at a first-layer $\tau$ satisfies $\zeta(\varphi)=0$ at every block-lower $A$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:freeslot}, $\varphi\in V_{\mathrm{FS}}$; apply Lemma~\ref{lem:blocklower}(a) to the row (R3).
\end{proof}

For the three cases below we use trace forms. Let $\boldsymbol{\theta}$ be the identity of $M_n$, as an $M_n$-valued $1$-form; products of
$M_n$-valued forms are wedge products, so $\boldsymbol{\theta}^p(D_1,\dots,D_p)=\sum_{\sigma\in S_p}\sgn(\sigma)D_{\sigma1}\cdots D_{\sigma p}$, and
matrices are $0$-forms. Traces satisfy graded cyclicity, $\tr(\alpha\beta)=(-1)^{pq}\tr(\beta\alpha)$ for forms of degrees $p,q$; so a trace of an
even power of $\boldsymbol{\theta}$ is $0$. This is Rosset's calculus (Remark~\ref{rem:rosset}; see also \cite{Pr15}). Put
$\varrho:=\tr(\boldsymbol{\theta})/n$ and $\boldsymbol{\theta}_0:=\boldsymbol{\theta}-\varrho I$, so that a form written with $\boldsymbol{\theta}_0$
satisfies $\omega(B)=\omega(B_0)$. For a form $\omega_A$ depending on $A$ let $d\omega:=\sum_i(-1)^{i-1}(d_{B_i}\omega)(\hat B_i)$, where $d_B$ is the
derivative in $A$ along $B$. \emph{Insertion rule}: on a trace form, $d$ replaces one letter $A$ by $\boldsymbol{\theta}$, with sign $(-1)^r$ if
$r$ factors $\boldsymbol{\theta}$ precede it. Let $h_{(2,2)}=E_{11}\wedge E_{12}\wedge E_{21}\wedge E_{22}=g_{2,2}(e_1,e_2;e_1,e_2)$ (the cell wedge) and
$B':=(E_{12},E_{23},E_{31},E_{24},E_{42})$ (traceless).

\begin{theorem}[three cases of Conjecture~\ref{conj:L1311}]\label{thm:L1311}
Let $n\ge4$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item At $\tau=(2,1,1,1)$, $V_{\mathrm{FS}}=0$, so there is no eigenvalue with $\mu\ne0$ (rows (R1) only).
\item At $\tau=(3,1,1,1)$ there is no eigenvalue with $\mu\ne0$ (rows (R1) and (R3)).
\item At $\tau=(2,2,1,1)$ there is no eigenvalue at all (rows (R2) and (R3)).
\end{enumerate}
\end{theorem}

\begin{proof}
In each case $\varphi\mapsto\omega_\varphi$ is injective: $\omega_\varphi(A_2,\dots,A_5)=\gamma\varphi$ by Capelli's identity, as in the proof of
Theorem~\ref{thm:zinj311}, with $\gamma=(\tau_2+3)(\tau_3+2)(\tau_4+1)\tau_5=30$, $36$, $40$ in (a), (b), (c). The invariant forms below are
spanned by trace forms by the first fundamental theorem \cite{Pr76} (polarize, then alternate).

(a) Here $\omega_\varphi$ is linear in $A:=A_2$, free of $A_3,A_4,A_5$, and closed, $d\omega_\varphi=0$ (two derivatives in slot $2$ commute). The
invariant $4$-forms on $\mathfrak{sl}_n$ that are linear in $A$ are spanned by $\tr(A\boldsymbol{\theta}_0^4)=\tr(A\boldsymbol{\theta}^4)$ and
$\tr(A\boldsymbol{\theta}_0)\wedge\tr(\boldsymbol{\theta}_0^3)$ ($\tr\boldsymbol{\theta}_0=0$ on $\mathfrak{sl}_n$, $\tr A=0$, and the only pure
$\boldsymbol{\theta}$-trace is $\tr(\boldsymbol{\theta}^3)$). Now $d\tr(A\boldsymbol{\theta}^4)=\tr(\boldsymbol{\theta}^5)$, which is not $0$ on
$\mathfrak{sl}_n$: $\tr(\boldsymbol{\theta}^5)(B')=5$ (classical \cite{Ko58}; this witness needs $n\ge4$). And
$d(\tr(A\boldsymbol{\theta}_0)\wedge\tr(\boldsymbol{\theta}_0^3))=\tr(\boldsymbol{\theta}_0^2)\wedge\tr(\boldsymbol{\theta}_0^3)=0$. So
$\omega_\varphi\in\mathbb{C}\,\tr(A\boldsymbol{\theta}_0)\wedge\tr(\boldsymbol{\theta}_0^3)$. On $h_{(2,2)}$ this form is $-3(a_{11}+a_{22})$:
$\tr(AE_{11})=a_{11}$, $\tr(AE_{22})=a_{22}$, $\tr(\boldsymbol{\theta}^3)(E_{12},E_{21},E_{22})=-3$, $\tr(\boldsymbol{\theta}^3)(E_{11},E_{12},E_{21})=3$,
the two middle terms have $\tr(\boldsymbol{\theta}^3)=0$, and the $\varrho$-term is $\frac6n\tr A=0$. It is not identically $0$, so
$V_{\mathrm{FS}}=0$, and Lemma~\ref{lem:freeslot} gives the claim.

(b) Put $c_5:=\tr(\boldsymbol{\theta}^5)$, read as an alternating $5$-linear form, and $\varphi_{c_5}:=c_5(A_2^2,A_2,A_3,A_4,A_5)$; it lies in
$\mathrm{HW}_\tau$, as $c_5(I,\dots)=0$ and $c_5(X,X,\dots)=0$. Write $A:=A_2$.

\emph{Step 1: $V_{\mathrm{FS}}\subseteq\mathbb{C}\varphi_{c_5}$.} Here $\omega_\varphi$ is quadratic in $A$, free of $A_3,A_4,A_5$, and closed. The
invariant quadratic $4$-forms on $\mathfrak{sl}_n$ are spanned by $F_1=\tr(A^2\boldsymbol{\theta}^4)$, $F_2=\tr(A\boldsymbol{\theta}^2A\boldsymbol{\theta}^2)$,
$W_2=\tr(A\boldsymbol{\theta}A\boldsymbol{\theta}^3)$, $W_3=\tr(A\boldsymbol{\theta})\wedge\tr(A\boldsymbol{\theta}^3)$,
$W_4=\tr(A^2\boldsymbol{\theta})\wedge\tr(\boldsymbol{\theta}^3)$ and $F_6=\tr(A\boldsymbol{\theta}^2)\wedge\tr(A\boldsymbol{\theta}^2)$ (a one-letter
trace is $0$ on $\mathfrak{sl}_n$; $\tr(A\boldsymbol{\theta}^3A\boldsymbol{\theta})=-W_2$, and $\tr(A\boldsymbol{\theta}^3)\wedge\tr(A\boldsymbol{\theta})$ is a
multiple of $W_3$). By the insertion rule $dF_1=dF_2=2\tr(A\boldsymbol{\theta}^5)$, $dW_2=dW_3=dW_4=0$ and
$dF_6=2\tr(A\boldsymbol{\theta}^2)\wedge\tr(\boldsymbol{\theta}^3)$. These two $5$-forms are independent: on $B'$ they are
$a_{11}+2a_{22}+a_{33}+a_{44}$ and $3(a_{22}-a_{44})$. ($(E_{23},E_{31},E_{12},E_{24},E_{42})$ is one closed walk and an even rearrangement of $B'$;
its five rotations are even, start at the vertices $2,3,1,2,4$, and every trail through all five units is one of them. For the second form only
$\{E_{12},E_{23},E_{31}\}$ closes, with $\tr(\boldsymbol{\theta}^3)(E_{12},E_{23},E_{31})=3$, and $\tr(A[E_{24},E_{42}])=a_{22}-a_{44}$.) So
$\omega_\varphi\in\operatorname{span}\{\omega_1:=F_1-F_2,W_2,W_3,W_4\}$, and $\varphi\in V_{\mathrm{FS}}$ needs $\omega_\varphi=0$ on $h_{(2,2)}$ for
all $A$. Put $p:=a_{11}+a_{22}$, $q:=a_{11}a_{22}-a_{12}a_{21}$, $Q:=p^2-4q$ and $R:=\sum_{m\ge3}(a_{1m}a_{m1}+a_{2m}a_{m2})$. On $h_{(2,2)}$:
$F_1=0$, as $\boldsymbol{\theta}_0^4=\boldsymbol{\theta}^4$ is the standard polynomial $s_4$ on the units of the $2\times2$ block, which is $0$
by the Amitsur--Levitzki theorem \cite{AL50}; $F_2=0$, as the pairings $(\{11,12\},\{21,22\})$ and $(\{11,21\},\{12,22\})$ give $-a_{11}a_{22}$ with
opposite signs and $[E_{11},E_{22}]=0$. With the terms from $\boldsymbol{\theta}_0$ (where $\varrho\wedge\gamma$ on $h_{(2,2)}$ is
$\frac1n[\gamma(E_{12},E_{21},E_{22})-\gamma(E_{11},E_{12},E_{21})]$):
\begin{align*}
W_2&=\tr(A\boldsymbol{\theta}A\boldsymbol{\theta}^3)+\varrho\wedge[\tr(A\boldsymbol{\theta}A\boldsymbol{\theta}^2)-\tr(A^2\boldsymbol{\theta}^3)]\colon&&-\tfrac{n-2}nQ+\tfrac3nR,\\
W_3&=\tr(A\boldsymbol{\theta})\wedge\tr(A\boldsymbol{\theta}^3)+\varrho\wedge\tr(A\boldsymbol{\theta})\wedge\tr(A\boldsymbol{\theta}^2)\colon&&-p^2-2q-\tfrac Qn,\\
W_4&=\tr(A^2\boldsymbol{\theta})\wedge\tr(\boldsymbol{\theta}^3)-\tr(A^2)\,\varrho\wedge\tr(\boldsymbol{\theta}^3)\colon&&-3(p^2-2q+R)+\tfrac6n\tr(A^2).
\end{align*}
For $n\ge4$ only $W_4$ contains $a_{34}a_{43}$; then only $W_2$ contains $a_{13}a_{31}$; and $W_3\ne0$ (at $a_{12}=a_{21}=1$ it is
$2-\frac4n$). So $\omega_\varphi\in\mathbb{C}\omega_1$. As $\omega_{\varphi_{c_5}}=60\,\omega_1$ (Step 2) and $\varphi\mapsto\omega_\varphi$ is
injective, $V_{\mathrm{FS}}\subseteq\mathbb{C}\varphi_{c_5}$. (Equality also holds: on a $(1,4)$ or $(4,1)$ grid $F_1$ and $F_2$ meet two equal
vectors; on a $(2,2)$ grid with invertible pairing matrix the four grid matrices span the image of an algebra embedding $\iota\colon M_2\to M_n$,
where $F_1$ is $0$ by the Amitsur--Levitzki theorem and $F_2$ by the computation on $h_{(2,2)}$, which holds for every $2\times2$ matrix; degenerate
grids follow by continuity. Only the inclusion is used.)

\emph{Step 2: $\varphi_{c_5}$ fails the row (R3) at every $s$ ($n\ge3$).} One computes
$\omega_{c_5}:=\omega_{\varphi_{c_5}}=60[\tr(A^2\boldsymbol{\theta}^4)-\tr(A\boldsymbol{\theta}^2A\boldsymbol{\theta}^2)]=-30\tr([A,\boldsymbol{\theta}^2]^2)$
and $M:=-\mathfrak{L}\omega_{c_5}=-60[\tr(A^2\boldsymbol{\theta}^5)+\tr(A\boldsymbol{\theta}A\boldsymbol{\theta}^4)-2\tr(A\boldsymbol{\theta}^2A\boldsymbol{\theta}^3)]$.
On $h_{(3,2)}$, with $Z:=(\tr\wedge\omega_{c_5})(h_{(3,2)})$,
\[
Z/60=-3(A^2)_{31}+2a_{11}a_{31}-2a_{21}a_{32}+4a_{22}a_{31},\qquad M(h_{(3,2)})/60=6a_{21}a_{32}-3a_{22}a_{31}+3a_{11}a_{31}
\]
(by the $I$-links $E_{ij}\to E_{kl}$, $j=k$; also from $Z=\zeta(\varphi_{c_5})$ and Lemma~\ref{lem:blocklower}(b)). $M(h_{(3,2)})$ has no $a_{33}$, while
$Z$ contains $-3a_{33}a_{31}$. At $A=3E_{22}+3E_{31}+4E_{33}$ (allowed, as $Z$ and $M$ are invariant under $A\mapsto A+cI$) we get $Z=0$ and
$M(h_{(3,2)})=-1620$, so $\Omega f_s(I,A)(h_{(3,2)})=sZ+M(h_{(3,2)})=-1620$ for every $s$. (The $(1,4)$ and $(4,1)$ rows vanish identically on
$\varphi_{c_5}$ (not used); at a block-lower $A$, $M(h_{(3,2)})=0$ and $Z=-180(A^2)_{31}$, as Lemma~\ref{lem:blocklower} predicts.)

So if $\mu\ne0$, an eigenvector lies in $V_{\mathrm{FS}}\subseteq\mathbb{C}\varphi_{c_5}$ (Lemma~\ref{lem:freeslot}, Step 1), and Step 2 excludes
$\varphi_{c_5}$.

(c) Put $(A,A'):=(A_2,A_3)$, both traceless (allowed: $\Omega f_s(I,A)$ is unchanged under $A_j\mapsto A_j+cI$, by the proof of
Lemma~\ref{lem:P1I}(b), which uses only $f_s(\dots,P_j+cP_1,\dots)=f_s$). Here
$\omega_\varphi$ is bilinear in $(A,A')$ and alternating: $A_3\mapsto A_3+tA_2$ commutes with $\operatorname{Cay}$ (the extra term has two
derivatives in slot $3$, alternated), and the highest weight condition gives $\omega(A,A'+tA)=\omega(A,A')$; it is closed in $A'$ for the same
reason. The alternating invariants in $(A,A')$ with values in $4$-forms on $\mathfrak{sl}_n$ are spanned by
$S_1=\tr([A,A']\boldsymbol{\theta}^4)$, $S_2=\tr(A\boldsymbol{\theta}A'\boldsymbol{\theta}^3)-(A\leftrightarrow A')$,
$P_1=\tr(A\boldsymbol{\theta})\wedge\tr(A'\boldsymbol{\theta}^3)-(A\leftrightarrow A')$ and $P_2=\tr([A,A']\boldsymbol{\theta})\wedge\tr(\boldsymbol{\theta}^3)$
($\tr(A\boldsymbol{\theta}^2A'\boldsymbol{\theta}^2)$ and $\tr(A\boldsymbol{\theta}^2)\wedge\tr(A'\boldsymbol{\theta}^2)$ are symmetric). In $A'$,
$dS_1=dP_1=0$, $dS_2=-2\tr(A\boldsymbol{\theta}^5)$ and $dP_2=2\tr(A\boldsymbol{\theta}^2)\wedge\tr(\boldsymbol{\theta}^3)$, independent by Step 1
of (b). So $\omega_\varphi=c_1S_1+c_2P_1$. As $\Omega f_s(I,A)=s(\tr\wedge\omega)-\mathfrak{L}\omega$ depends only on $\omega$, we compute the rows
for $S_1$ and for $P_1$; and $\omega_\varphi=0$ gives $\varphi=0$.

\emph{The pencil.} $\mathfrak{L}$ is a graded derivation, and on one trace word it inserts $\boldsymbol{\theta}$ to the left of each letter,
with sign $(-1)^r$ ($r$ the number of factors $\boldsymbol{\theta}$ before that letter). On $\tr(A\boldsymbol{\theta}^m)$, $m$ odd, the
$A$-insertion gives $\tr(\boldsymbol{\theta}A\boldsymbol{\theta}^m)=-\tr(A\boldsymbol{\theta}^{m+1})$ and the $m$ insertions at the
$\boldsymbol{\theta}$'s give $+\tr(A\boldsymbol{\theta}^{m+1})$; so $\mathfrak{L}$ kills $\tr(A\boldsymbol{\theta})$, $\tr(A'\boldsymbol{\theta}^3)$ and
the unprojected $P_1$, and $S_1$ has no projection terms ($\boldsymbol{\theta}_0^4=\boldsymbol{\theta}^4$). The rest of $\mathfrak{L}P_1$ comes
from the projections: $\omega=P_1(A_0,A'_0)$ with $\boldsymbol{\theta}_0$, and the base derivative goes along $CA$, $CA'$, which are not traceless.
With $\mathfrak{L}\tr A=\tr(A\boldsymbol{\theta})$, $\mathfrak{L}\varrho=0$, $\mathfrak{L}\tr(A'\boldsymbol{\theta}^2)=\tr(A'\boldsymbol{\theta}^3)$:
$\mathfrak{L}\tr(A_0\boldsymbol{\theta}_0)=\varrho\wedge\tr(A\boldsymbol{\theta})$ and
$\mathfrak{L}\tr(A'_0\boldsymbol{\theta}_0^3)=-\frac1n\tr(A'\boldsymbol{\theta})\wedge\tr(\boldsymbol{\theta}^3)+\varrho\wedge\tr(A'\boldsymbol{\theta}^3)$.
Hence, with $Z_\omega:=\tr\wedge\omega$,
\begin{gather*}
\mathfrak{L}S_1=\tr([A,A']\boldsymbol{\theta}^5)+\tr(A\boldsymbol{\theta}A'\boldsymbol{\theta}^4)-\tr(A'\boldsymbol{\theta}A\boldsymbol{\theta}^4),\\
\mathfrak{L}P_1=\tfrac2n\,Z_{P_1}+\tfrac2n\tr(A\boldsymbol{\theta})\wedge\tr(A'\boldsymbol{\theta})\wedge\tr(\boldsymbol{\theta}^3).
\end{gather*}

\emph{The $(1,4)$ rows.} With $D:=\det(Y^T[u,Au,A'u,Xu])$ ($Y=[y_1,\dots,y_4]$), the rows $g_{1,4}(u,y)\wedge X$ give $-4D$ for $S_1$ and
$(2s-\frac{10}n)D$ for $P_1$. So an eigenvector needs $4c_1=(2s-\frac{10}n)c_2$; here $2s-\frac{10}n=\frac2n(\mu-3)$, $\mu=ns-2$. (These rows
need $u,Au,A'u,Xu$ independent, so $n\ge4$.)

\emph{The row (R3).} With $[ij,kl]:=a_{ij}a'_{kl}-a'_{ij}a_{kl}$ and $C:=[A,A']$, $\Omega f_s(I,A)(h_{(3,2)})$ is
\begin{gather*}
-3sC_{31}-\bigl(-2[32,21]+[31,22]-[31,11]\bigr)\quad\text{for }S_1,\\
s\bigl(4[31,11]+2[32,21]+2[31,22]\bigr)-\tfrac2n\bigl([31,11]-[31,22]+2[32,21]\bigr)\quad\text{for }P_1.
\end{gather*}
Only the first contains $a_{33}a'_{31}$ (through $C_{31}$), so $s\ne0$ forces $c_1=0$. Then the second is not $0$ at any $s$: its coefficients
on the independent brackets $[31,11]$, $[32,21]$, $[31,22]$ are $(4s-\frac2n,\,2s-\frac4n,\,2s+\frac2n)$, which do not vanish together
($s=\frac1{2n}$ against $s=\frac2n$). So $c_2=0$. At $s=0$, the row (R3) gives $c_1=\frac2nc_2$ and the $(1,4)$ rows give $c_1=-\frac5{2n}c_2$, so
$c_1=c_2=0$.
\end{proof}

\begin{remark}\label{rem:L1311}
(1) A computation modulo the prime $1000003$ (from the definition of the pencil; a kernel dimension computed modulo $p$ is only an upper
bound, so this is not a proof that $\mu=0$ occurs) gives a kernel at $\mu=0$ of dimension $1$ at $(2,1,1,1)$ and $3$ at $(3,1,1,1)$ for
$n=4,5$; at $(2,2,1,1)$ it gives $V_{\mathrm{FS}}=\mathrm{HW}_\tau$ of dimension $2$ and no kernel, for $n=4,5$.
(2) Lemma~\ref{lem:blocklower} holds for every first-layer $\tau$, but it does not decide a weight by itself: it reduces $s\ne0$ to $\zeta=0$ on
$V_{\mathrm{FS}}$. At $(2,2,1,1)$, the form $P_1$ is not seen by $\zeta$ (at a block-lower $A$ its row (R3) is $0$), and the $(1,4)$ rows catch it.
A uniform argument on the column $(\tau_2,1,1,1)$, which contains (a) and (b), is Theorem~\ref{thm:L1311col}; for the first-layer weights
with $\tau_3\ge2$ it is open.
(3) At $(3,1,1,1)$, $V_{\mathrm{FS}}$ is the line of $-30\tr([A,\boldsymbol{\theta}^2]^2)$. This has the shape of the line $\tr([A,B]^2)$ of
Remark~\ref{rem:Kforms} (Theorem~\ref{thm:Bwindow}) for $\nu=(2,1)$, with $B$ replaced by $\boldsymbol{\theta}^2$; unlike that line, it fails the
$(2,2)$ row at every $s$. Conjecture~\ref{conj:L1311} is the analogue for $\nu=(3,1,1)$ of Theorem~\ref{thm:firstlayer}, and it refines
Theorem~\ref{thm:zinj311} from the leading term $\mathcal{Z}$ to the whole pencil.
(4) At $s=n$, $\mu=n^2-d+4\ne0$. So Theorem~\ref{thm:L1311} says that the types $\kappa$ whose $\tau$ is one of the three weights
(depth $1$ and $2$) do not occur in $K_{\lambda(3,1,1)}$, for every $n\ge4$; for $n\ge5$ this is also contained in Theorem~\ref{thm:L311}(b), and at $n=4$, where
$\lambda(3,1,1)=(4,3,3,1)$, in the direct computation of Remark~\ref{rem:casimirscope}. So here it is a proof by hand, not a new fact about
$K_{\lambda(3,1,1)}$. The same step with Theorem~\ref{thm:L1311col} gives Corollary~\ref{cor:tworow311}: every weight $(\tau_2,1,1,1)$, that is,
every depth, for every $n\ge3$.
\end{remark}

\subsection{The corner dictionary for every $\nu$, and the first layer for $\nu=(3,1)$}\label{subsec:firstlayer31}
Statement (ii) in the proof of Theorem~\ref{thm:F} is a kernel statement for the conjugate pair $\lambda(3,1)$, $\lambda(2,1,1)$
(Lemma~\ref{lem:paircrit}), and $K_{\lambda(3,1)}=0$ is enough for it. As $(3,1)$ is not self-conjugate, Theorem~\ref{thm:cornerdict} does not
apply as stated. We remove the hypothesis $\nu=\nu'$ (Theorem~\ref{thm:cornerdictall}: the tests are then the live corners of $\nu'$), and for
$\nu=(3,1)$ and $n\ge6$ we exclude from $K_{\lambda(3,1)}$ the conjugation types of six weights of the first layer (Theorem~\ref{thm:L31}). This
does not settle statement (ii). In this subsection $\nu'$ is always the conjugate of $\nu$ (in Corollary~\ref{cor:casimir}(b) it denotes any
other partition), and the other blocks are called $\mu$.

\begin{theorem}[corner dictionary for every $\nu$]\label{thm:cornerdictall}
Let $\nu\vdash k$ lie inside $R$, and let $\lambda=\lambda(\nu)$, $N=n^2-k$, $\kappa$ and $\tau$ be as in Subsection~\ref{subsec:corner}, without
the hypothesis $\nu=\nu'$. Then (a) and (c) of Theorem~\ref{thm:cornerdict} hold, and the isomorphism of (a) maps $X_\nu$ onto the space of
the $f\in\mathrm{Pol}_\tau$ that pass $(T_{r,c})$ for every live corner $(r,c)$ of $\nu'$ (an addable cell of $\nu'$ with $rc\le k$). Hence the
multiplicity of $\kappa$ in $K_\lambda$ is the dimension of this space.
\end{theorem}

\begin{proof}
The proof of Theorem~\ref{thm:cornerdict} uses $\nu=\nu'$ in one sentence only: the blocks $\mu\ne\nu$ of Corollary~\ref{cor:casimir}(b) are,
by Lemma~\ref{lem:cornerrule}(i), the summands $\alpha=\mu'\ne\nu$. In general the block $\mu$ is the summand $\alpha=\mu'$, and the side of the
twist decides this. For $Z$ in the image of $\Psi$ the block $\mu$ is $Z\rho_R(e_\mu)$, and in Step~4 of the proof of
Theorem~\ref{thm:matrixpair} the twist is $Y=\Gamma_R^{-1}Z$, on the left. So $Y\rho_R(e_\mu)=\Gamma_R^{-1}Z\rho_R(e_\mu)$, and by Step~1 there
$\Theta(Y\rho_R(e_\mu))=e_\mu*\Theta(Y)$ is $e_\mu$ acting on the second factors, which by Lemma~\ref{lem:cornerrule}(i) is the summand
$\alpha=\mu'$. (With the twist on the right, $\Gamma_R^{-1}\rho_R(e_\mu)=\rho_R(e_{\mu'})\Gamma_R^{-1}$ would turn the block $\mu$ into $\mu'$;
this is one of the conventions noted after the proof of Theorem~\ref{thm:matrixpair}, and for $\nu=\nu'$ it does not matter.) So the blocks
$\mu\ne\nu$ are the summands $\alpha\ne\nu'$. Lemma~\ref{lem:cornerrule}(iv) holds for every partition (its proof uses only addable cells and
the product order); applied to $\nu'$ it gives $\bigoplus_{\alpha\ne\nu'}S_\alpha V\otimes S_{\alpha'}V=\sum\Gamma_{r,c}$, over the live corners
of $\nu'$. This gives ``$\Rightarrow$'' as before. For ``$\Leftarrow$'', $e_\mu*\tilde x(w')$ sees only the summand $\alpha=\mu'\ne\nu'$, where
the tests make its restitution vanish; the rest of the argument is unchanged. Steps~1, 3 and~4, Lemma~\ref{lem:lemmaAk} and part (c) do not
involve $\nu$, and $\nu$ lies inside $R$ if and only if $\nu'$ does.
\end{proof}

For $\nu=(3,1)$ the conjugate $\nu'=(2,1,1)$ has the addable cells $(1,3)$, $(2,2)$, $(4,1)$, with $rc=3,4,4\le k=4$: all three are live.

\emph{The setting.} From now on $\nu=(3,1)$, $k=4$, $\lambda=\lambda(\nu)$, $N=n^2-4$ and $n\ge3$. For a $4$-row weight $\tau$ put
$d:=\tau_2+\tau_3+\tau_4$; call $\tau$ \emph{first-layer} if $\tau_4=1$, and name it by $(\tau_2,\tau_3,\tau_4)$. For $\varphi\in\mathrm{HW}_\tau$
and $s\in\mathbb{C}$ let $f_s(P):=\det(P_1)^s\tilde\varphi(P_1^{-1}P_2,P_1^{-1}P_3,P_1^{-1}P_4)$ for $P_1$ near $I$, as in
Subsection~\ref{subsec:firstlayer311}; it is homogeneous of degree $\tau_1:=ns-d$ in $P_1$, $f_s(\dots,P_j+cP_1,\dots)=f_s$ for $j\ge2$, and
$f_n=f$. Put $\mu:=\tau_1+3=ns-d+3$ (a number); at $s=n$, $\mu=n^2-d+3>0$. For $A=(A_2,A_3,A_4)$ let
\[
\omega=\omega_A(X_1,X_2,X_3):=\sum_{\pi\in S_3}\sgn(\pi)\,\partial_2[X_{\pi1}]\,\partial_3[X_{\pi2}]\,\partial_4[X_{\pi3}]\,\tilde\varphi(A),
\]
an alternating $3$-form of degree $\tau_j-1$ in $A_j$ (in the first layer it does not depend on $A_4$), with $\omega_A(B)=\omega_A(B_0)$ and
$\omega_A=\omega_{A_0}$; put $Z_\omega:=\tr\wedge\omega$.

\begin{lemma}[$k=4$]\label{lem:pencil31}
Let $\tau$ be a $4$-row weight, $\varphi\in\mathrm{HW}_\tau$ and $s\in\mathbb{C}$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For every $A$, $\Omega f_s(I,A)=s\,Z_\omega-\mathfrak{L}\omega$, with $\mathfrak{L}$ as in Lemma~\ref{lem:pencil311} (four arguments,
$CA:=(CA_2,CA_3,CA_4)$); both sides are unchanged under $A_j\mapsto A_j+cI$.
\item For all $B_1,B_2,B_3$, $\Omega f_s(I,A)(B_1,B_2,B_3,I)=-\mu\,\omega_A(B_1,B_2,B_3)$.
\item For traceless $A$, $\omega_A(A_2,A_3,A_4)=(\tau_2+2)(\tau_3+1)\tau_4\,\varphi(A)$; so $\varphi\mapsto\omega_\varphi$ is injective.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Lemma~\ref{lem:pencil311} for $k=4$, with the same proof. (b) is the proof of Lemma~\ref{lem:freeslot} for $k=4$: moving the argument
$P_1$ from position $4$ to position $1$ takes three transpositions, so the sign is $(-1)^{k-1}=-1$, and each of the three slots $j\ge2$ adds one
$\Omega'f_s$; at $P=(I,A)$, $\Omega'f_s=\omega_A$. (c) is Capelli's identity, as in the proof of Theorem~\ref{thm:zinj311}, for the three
columns $2,3,4$: the factor is $\prod_{j=2}^4(\tau_j+4-j)\ne0$.
\end{proof}

For the six weights below the factor in (c) is $6,8,10,12,12,15$. Let $g_{r,c}(u,y):=\bigwedge_{p\le r,\,q\le c}u_py_q^T$ and
$h_{(2,2)}=E_{11}\wedge E_{12}\wedge E_{21}\wedge E_{22}$ be as in Subsection~\ref{subsec:firstlayer311}. We call $\varphi\in\mathrm{HW}_\tau$ a
\emph{kernel vector at $s$} if, for every $A$, $\Omega f_s(I,A)$ vanishes on the rows
(R1) $g_{1,3}(u,y)\wedge X$, for all $u$, $y$, $X$;
(R2) $h_{(2,2)}$;
(R3) $g_{4,1}(u,y)$, for all $u$, $y$.
They lie in $\Gamma_{1,3}$, $\Gamma_{2,2}$ and $\Gamma_{4,1}$. If $f\in\mathrm{Pol}_\tau$ passes the three tests, then $\varphi_f$ is a kernel vector
at $s=n$: the tests hold at every $P$, in particular at $P=(I,A)$, and $f_n=f$ (Theorem~\ref{thm:cornerdict}(c)). The rows (R3) are not used
below. By Lemma~\ref{lem:pencil31}(b) (rows (R1) with $X=I$), for $\mu\ne0$ every kernel vector lies in the space $V_{\mathrm{FS}}$ of the
$\varphi$ such that $\omega_A$ vanishes on every $g_{1,3}(u,y)$, for every $A$.

\emph{Trace forms and the rules for $\mathfrak{L}$.} We use $\boldsymbol\theta$, $\varrho$, $\boldsymbol\theta_0$, graded cyclicity and the
insertion rule for $d$ of Subsection~\ref{subsec:firstlayer311}. By the first fundamental theorem \cite{Pr76}, $\omega$ is a combination of
products of traces of words in the letters $(A_j)_0$ and $\boldsymbol\theta_0$; we write such a form with $A_j$ and $\boldsymbol\theta$, and a hat
($\hat w$) means the same form with $(A_j)_0$ and $\boldsymbol\theta_0$. Necessary conditions from $\varphi\in\mathrm{HW}_\tau$: $\omega$ is
invariant under conjugation, it is closed in each base slot ($d_j\omega=0$, as two derivatives in slot $j$ commute and are alternated), and
$\omega(\dots,A_b+tA_a,\dots)=\omega$ for $2\le a<b$ (the extra term is a second derivative in slot $b$, alternated). At a traceless $A$,
$\mathfrak{L}$ acts on a product $w$ of traces in the letters $A_j$ and $\boldsymbol\theta_0$ letter by letter, with the sign $(-1)^r$, where $r$
is the number of factors $\boldsymbol\theta_0$ before the letter: a base letter $M$ gives
$(-1)^rw[M\to\boldsymbol\theta M]-\frac1n\tr(M\boldsymbol\theta)\wedge w[M\to I]$ (the base derivative along $(CA_j)_0$), and a letter
$\boldsymbol\theta_0$ gives $(-1)^rw[\boldsymbol\theta_0\to\boldsymbol\theta_0^2]$ (the left multiplication $(CD)_0$ of an argument); here $C$
is alternated, and $\boldsymbol\theta_0^2=\boldsymbol\theta^2$. Write $(W_1,W_2,W_3):=\tr(\boldsymbol\theta_0W_1\boldsymbol\theta_0W_2\boldsymbol\theta_0W_3)$
and $(V_1,\dots,V_4):=\tr(\boldsymbol\theta_0V_1\cdots\boldsymbol\theta_0V_4)$ for words $W_j$, $V_j$ in the base letters (\emph{gaps}); by graded
cyclicity $(W_1,W_2,W_3)=(W_2,W_3,W_1)$ and $(V_1,V_2,V_3,V_4)=-(V_2,V_3,V_4,V_1)$. With $\boldsymbol\theta=\boldsymbol\theta_0+\varrho I$ the
rules give, for a single trace $w=(W_1,W_2,W_3)$,
\[
\mathfrak{L}w=(\deg_{\mathrm{base}}w)\,\varrho\wedge w+\mathfrak{D}w-\tfrac1n\textstyle\sum_M\tr(M\boldsymbol\theta)\wedge w[M\to I],
\]
where $\mathfrak{D}w$ is $\sum_j(-1)^j$ times the sum of the words obtained by splitting $W_j$ into two nonempty words (in four gaps), minus
$\sum_{j\colon W_j=\emptyset}(-1)^j$ times the word with $W_j$ replaced by two empty gaps (the terms that split off an empty word cancel against
the letters $\boldsymbol\theta_0$). On a row of traceless arguments $Z_\omega=0$ and $\varrho=0$, so there $\Omega f_s(I,A)=-\mathfrak{L}\omega$
for every $s$.

Call $A$ \emph{block-lower} if rows $1$ and $2$ of $A_2,A_3,A_4$ are $0$; let $D_j$ be the lower right $(n-2)\times(n-2)$ block of $A_j$,
$D:=(D_2,D_3,D_4)$ and $\eta_j:=\tr(D_j)/n$, so that $(A_j)_0=A_j-\eta_jI$.

\begin{lemma}[block-lower, $k=4$]\label{lem:blocklower31}
Let $\tau$ be a $4$-row weight, $n\ge3$, $s\in\mathbb{C}$, $\varphi\in\mathrm{HW}_\tau$ and $A$ block-lower.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\Omega f_s(I,A)(h_{(2,2)})=-s\,\omega_A(H,E_{12},E_{21})$; no condition on $\omega$ is needed.
\item $\omega_A(H,E_{12},E_{21})$ depends only on $D$; write it as $6\,c_\varphi(D)$. In a trace-form expression of $\omega$ (with hats), a
product of two or more traces that contain $\boldsymbol\theta_0$ gives $0$, a single trace with three factors $\boldsymbol\theta_0$ gives $6$
times the product of the $-\eta_j$ over its base letters, and a trace of base letters only is evaluated in full.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $Z_1:=\omega(E_{12},E_{21},E_{22})$ and $Z_2:=\omega(E_{11},E_{12},E_{21})$; the arguments are $B_1,\dots,B_4=E_{11},E_{12},E_{21},E_{22}$.
(i) The argument part of $\mathfrak{L}\omega(h_{(2,2)})$. $i=1$: $E_{11}E_{12}=E_{12}$ and $E_{11}E_{21}=E_{11}E_{22}=0$, giving $+Z_1$. $i=2$:
$E_{12}E_{11}=0$, $E_{12}E_{21}=E_{11}$ repeats $E_{11}$, and $E_{12}E_{22}=E_{12}$ gives $\omega(E_{11},E_{21},E_{12})=-Z_2$; with the sign $-$,
$+Z_2$. $i=3$: $E_{21}E_{11}=E_{21}$ gives $\omega(E_{21},E_{12},E_{22})=-Z_1$, $E_{21}E_{12}=E_{22}$ repeats $E_{22}$, and $E_{21}E_{22}=0$: $-Z_1$.
$i=4$: $E_{22}E_{11}=E_{22}E_{12}=0$ and $E_{22}E_{21}=E_{21}$ gives $Z_2$; with the sign $-$, $-Z_2$. The total is $0$, for every alternating
$3$-form $\omega$. (ii) The base part: $B_i=E_{ab}$ with $b\in\{1,2\}$, and $E_{ab}A_j=e_a\,(\text{row }b\text{ of }A_j)=0$. (iii)
$Z_\omega(h_{(2,2)})=\tr(E_{11})Z_1-\tr(E_{22})Z_2=Z_1-Z_2=-\omega(H,E_{12},E_{21})$, as $\omega(E_{22},E_{12},E_{21})=Z_1$. Now
Lemma~\ref{lem:pencil31}(a) gives (a).
(b) Every product of the matrices $(A_j)_0$ and of matrices in the top left $2\times2$ block is lower block-triangular (blocks of sizes $2$ and
$n-2$); its top left block is the same product with each $(A_j)_0$ replaced by the scalar $-\eta_j$, and its lower right block is the product
with $(A_j)_0\to D_j-\eta_jI$ and the $2\times2$ matrices replaced by $0$. So the trace of a word that contains $\boldsymbol\theta_0$, evaluated
on $H$, $E_{12}$, $E_{21}$, is the trace of its top left block. A factor $\tr(W\boldsymbol\theta_0)$ then gives a scalar times the trace of $H$,
$E_{12}$ or $E_{21}$, which is $0$; a product of two or more traces that contain $\boldsymbol\theta_0$ has $\boldsymbol\theta_0$-degrees $2+1$ or
$1+1+1$, so it has such a factor; and $\tr(\boldsymbol\theta^3)(H,E_{12},E_{21})=3\tr(H[E_{12},E_{21}])=6$.
\end{proof}

\begin{corollary}\label{cor:step31}
If $s\ne0$, every kernel vector $\varphi$ at $s$ has $c_\varphi\equiv0$ on $(\mathfrak{gl}_{n-2})^3$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:blocklower31} to the row (R2); the blocks $D_j$ of a block-lower $A$ are arbitrary.
\end{proof}

\begin{theorem}[six weights of the first layer for $\nu=(3,1)$]\label{thm:L31}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item At $\tau=(1,1,1)$ and $(2,1,1)$ for $n\ge3$, and at $(3,1,1)$ for $n\ge4$, there is no nonzero kernel vector at any $s\ne0$.
\item At $\tau=(2,2,1)$, for $n\ge5$, a nonzero kernel vector at $s$ has $ns=2$ (that is, $\mu=0$).
\item At $\tau=(4,1,1)$, for $n\ge6$, there is no nonzero kernel vector at any $s\ne0$.
\item At $\tau=(3,2,1)$, for $n\ge6$, there is no nonzero kernel vector at any $s$ with $s\ne0$ and $\mu=ns-3\ne0$.
\end{enumerate}
So for $n\ge6$ none of these six weights has a nonzero kernel vector at $s=n$, and the conjugation types $\kappa$ whose $\tau$ is one of them
do not occur in $K_{\lambda(3,1)}$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:pencil31}(c) it suffices to show $\omega_\varphi=0$; in the first layer $\omega$ depends only on $A:=A_2$ and $A':=A_3$. The
last sentence follows from (a)--(d): at $s=n$ we have $s\ne0$, $\mu=n^2-d+3\ne0$ and $ns\ne2$; and if $\kappa$ occurs, then by
Theorem~\ref{thm:cornerdictall} (only the direction ``$x\in X_\nu$ implies that $f$ passes every test'' is used) some nonzero $f\in\mathrm{Pol}_\tau$
passes the tests, and $\varphi_f\ne0$ (Theorem~\ref{thm:cornerdict}(c)) is a kernel vector at $s=n$.

\emph{$\tau=(1,1,1)$.} Here $\omega=c\tr(\boldsymbol\theta_0^3)$, so $c_\varphi=c$, and Corollary~\ref{cor:step31} gives $c=0$.

\emph{$\tau=(2,1,1)$.} Here $\omega$ is linear in $A$. The only invariant $3$-form on $\mathfrak{sl}_n$ linear in $A$ is $\tr(A\boldsymbol\theta^3)$
(a one-letter trace is $0$, $\tr(\boldsymbol\theta^2)=0$, and the other places of $A$ give the same trace by graded cyclicity), so
$\omega=a\,\widehat{\tr(A\boldsymbol\theta^3)}$. By Lemma~\ref{lem:blocklower31}(b), $c_\varphi=-a\eta_2$; as $\tr D_2\not\equiv0$, $a=0$.

\emph{$\tau=(3,1,1)$, $n\ge4$.} The invariant $3$-forms quadratic in $A$ are spanned by $G_1=\tr(A^2\boldsymbol\theta^3)$,
$G_2=\tr(A\boldsymbol\theta A\boldsymbol\theta^2)$, $G_3=\tr(A\boldsymbol\theta)\wedge\tr(A\boldsymbol\theta^2)$ and $G_4=\tr(A^2)\tr(\boldsymbol\theta^3)$.
By the insertion rule $dG_1=dG_2=0$, $dG_3=-\tr(A\boldsymbol\theta)\wedge\tr(\boldsymbol\theta^3)$ and $dG_4=2\tr(A\boldsymbol\theta)\wedge\tr(\boldsymbol\theta^3)\ne0$;
so $\omega=c_1\hat G_1+c_2\hat G_2+c_3(\hat G_3+\frac12\hat G_4)$. By Lemma~\ref{lem:blocklower31}(b), with $\eta:=\eta_2$,
\[
c_\varphi=(c_1+c_2)\,\eta^2+\tfrac12c_3\bigl(\tr D_2^2-(\tr D_2)^2/n\bigr);
\]
for $n-2\ge2$ the two functions of $D_2$ are independent, so $c_3=0$ and $c_2=-c_1$, and $\omega$ is a multiple of $G:=\hat G_1-\hat G_2$. In
$\boldsymbol\theta$ the $\varrho$-terms cancel, $G=G_1(A_0)-G_2(A_0)$: as $\boldsymbol\theta_0^2=\boldsymbol\theta^2$, both $\hat G_1-G_1(A_0)$ and
$\hat G_2-G_2(A_0)$ equal $-\varrho\wedge\tr(A_0^2\boldsymbol\theta^2)$. Take the traceless $A=E_{13}+E_{31}$, so $A^2=E_{11}+E_{33}$. On arguments
in the top left $2\times2$ block $G_2$ vanishes, as $BAB'=0$ for such $B$, $B'$; so
$Z_\omega(h_{(2,2)})=G(E_{12},E_{21},E_{22})-G(E_{11},E_{12},E_{21})=-1-2=-3$. In $\mathfrak{L}G(h_{(2,2)})$ the argument part is $0$ (step (i) of
the proof of Lemma~\ref{lem:blocklower31}), and the base part is
$\partial_{E_{13}}G_1(E_{12},E_{21},E_{22})+\partial_{E_{23}}G_1(E_{11},E_{12},E_{22})=-1+1=0$: here $E_{11}A=E_{13}$, $E_{21}A=E_{23}$,
$E_{12}A=E_{22}A=0$, the derivative of $A^2$ along $E_{13}$ is $E_{11}+E_{33}$ and along $E_{23}$ it is $E_{21}$, and $G_2$ gives $0$ as before.
So $\Omega f_s(I,A)(h_{(2,2)})=-3s\ne0$, and $\omega=0$.

\emph{$\tau=(2,2,1)$, $n\ge5$.} (i) $\omega$ is bilinear in $(A,A')$, and $E_{23}$ gives $\omega(A,A)=0$, so it is alternating. It is a
combination of the antisymmetrizations of the trace monomials $(AA',\emptyset,\emptyset)$, $(A'A,\emptyset,\emptyset)$, $(A,A',\emptyset)$,
$(A',A,\emptyset)$, $\tr(AA')\tr(\boldsymbol\theta^3)$, $\tr(A\boldsymbol\theta)\wedge\tr(A'\boldsymbol\theta^2)$ and
$\tr(A'\boldsymbol\theta)\wedge\tr(A\boldsymbol\theta^2)$; these are spanned by $U_0=\tr([A,A']\boldsymbol\theta^3)$,
$U_1=(A,A',\emptyset)-(A',A,\emptyset)$ and $\Pi'=\tr(A\boldsymbol\theta)\wedge\tr(A'\boldsymbol\theta^2)-(A\leftrightarrow A')$ (only spanning is
used). (ii) In $A'$, $dU_0=2\tr(A\boldsymbol\theta^4)$, $dU_1=-2\tr(A\boldsymbol\theta^4)$ and $d\Pi'=-\tr(A\boldsymbol\theta)\wedge\tr(\boldsymbol\theta^3)$;
these two $4$-forms are independent on $\mathfrak{sl}_n$ for $n\ge5$ (Lemma~\ref{lem:indep5}, five letters), so closedness in $A'$ gives
$\omega=c\,(\hat U_0+\hat U_1)$. (iii) At a traceless $A$, by the rules: $\deg_{\mathrm{base}}=2$ gives $2\varrho\wedge\omega$;
$\mathfrak{D}(AA',\emptyset,\emptyset)=-(A,A',\emptyset,\emptyset)=-(\emptyset,\emptyset,A,A')$ (the two empty-gap terms cancel) and
$\mathfrak{D}(A,A',\emptyset)=(A,A',\emptyset,\emptyset)=(\emptyset,\emptyset,A,A')$, so
$\mathfrak{D}U_0=-(\emptyset,\emptyset,A,A')+(\emptyset,\emptyset,A',A)=-\mathfrak{D}U_1$ and $\mathfrak{D}\omega=0$. The $\frac1n$-terms of
$(AA',\emptyset,\emptyset)$ and $(A'A,\emptyset,\emptyset)$ are the same,
$\tr(A\boldsymbol\theta)\wedge\tr(A'\boldsymbol\theta^3)+\tr(A'\boldsymbol\theta)\wedge\tr(A\boldsymbol\theta^3)$, so they cancel in $U_0$, and likewise
in $U_1$. Hence $\mathfrak{L}\omega=2\varrho\wedge\omega=\frac2nZ_\omega$, and by Lemma~\ref{lem:pencil31}(a) $\Omega f_s(I,A)=(s-\frac2n)Z_\omega$
on every row, at every $A$. (iv) With $[ij,kl]:=a_{ij}a'_{kl}-a'_{ij}a_{kl}$, for $\hat U_0+\hat U_1$
\[
Z_\omega(h_{(2,2)})=-3\textstyle\sum_{m\ge3}\bigl([1m,m1]+[2m,m2]\bigr)\not\equiv0 .
\]
So $c\ne0$ forces $s=\frac2n$.

\emph{$\tau=(4,1,1)$, $n\ge6$.} (a) The invariant cubic $3$-forms are spanned by the single traces $S_1=(\emptyset,\emptyset,A^3)$,
$S_2=(A,\emptyset,A^2)$, $S_3=(A^2,\emptyset,A)$, $S_4=(A,A,A)$ and the products $\Pi_1=\tr(A^3)\tr(\boldsymbol\theta^3)$,
$\Pi_2=\tr(A^2)\tr(A\boldsymbol\theta^3)$, $\Pi_3=\tr(A\boldsymbol\theta)\wedge\tr(A^2\boldsymbol\theta^2)$, $\Pi_4=\tr(A^2\boldsymbol\theta)\wedge\tr(A\boldsymbol\theta^2)$.
With $V_1=\tr(A^2\boldsymbol\theta^4)$, $V_2=\tr(A\boldsymbol\theta A\boldsymbol\theta^3)$, $V_3=\tr(A\boldsymbol\theta^2A\boldsymbol\theta^2)$,
$V_4=\tr(A^2\boldsymbol\theta)\wedge\tr(\boldsymbol\theta^3)$ and $V_5=\tr(A\boldsymbol\theta)\wedge\tr(A\boldsymbol\theta^3)$, the insertion rule gives
$dS_1=V_2$, $dS_2=-V_1-V_2+V_3$, $dS_3=V_1-V_2-V_3$, $dS_4=3V_2$, $d\Pi_1=3V_4$, $d\Pi_2=2V_5$, $d\Pi_3=-2V_5$, $d\Pi_4=-V_4$. For $n\ge6$
there is no trace relation in degree $6$ (Lemma~\ref{lem:indep5}), so the closed forms are spanned by $\Phi_1=2S_1+S_2+S_3$,
$\Phi_2=S_4-3S_1$, $\Phi_3=\Pi_1+3\Pi_4$ and $\Phi_4=\Pi_2+\Pi_3$. (b) By Lemma~\ref{lem:blocklower31}(b), with $D:=D_2$ and $\eta:=\eta_2$, the
values of $c_\varphi$ at $\hat\Phi_1,\dots,\hat\Phi_4$ are $-4\eta^3$, $2\eta^3$, $\tr D^3-3\eta\tr D^2+2n\eta^3$ and $-\eta\tr D^2+n\eta^3$. As
$n-2\ge3$, $\omega=\sum_ik_i\hat\Phi_i$ with $c_\varphi\equiv0$ has $k_3=k_4=0$ and $k_2=2k_1$; so $\omega$ is a multiple of
$\Phi:=\hat\Phi_1+2\hat\Phi_2=-4\hat S_1+\hat S_2+\hat S_3+2\hat S_4$. (c) Take the traceless row $(E_{12},E_{13},E_{14},E_{41})=g_{1,3}(e_1;e_2,e_3,e_4)\wedge E_{41}$
(a row (R1)) and the shift $A$ ($Ae_k=e_{k+1}$). By the rules, $\mathfrak{D}\Phi=5\bigl((A^2,A,\emptyset,\emptyset)-(A^2,\emptyset,\emptyset,A)\bigr)$,
which is $0$ on the row (both words give $-1$), and $\sum_M\Phi[M\to I]=-10G_1+10G_2$, with $G_1$, $G_2$ as in the case $(3,1,1)$; as
$(\tr(A\boldsymbol\theta)\wedge(G_1-G_2))(\text{row})=(G_1-G_2)(E_{13},E_{14},E_{41})=1$, we get $\mathfrak{L}\Phi(\text{row})=\frac{10}n$. (From the
definition directly: the base derivatives go along $E_{12}A=E_{11}$, $E_{13}A=E_{12}$, $E_{14}A=E_{13}$ and $E_{41}A=0$, and the three base terms
are $-3+\frac{10}n$, $-(-3)$ and $0$; the argument terms are $-\frac6n-(1-1-\frac6n)=0$; the total is $\frac{10}n$.) So
$\Omega f_s(I,A)(\text{row})=-\frac{10}n\ne0$ for every $s$.

\emph{$\tau=(3,2,1)$, $n\ge6$.} (a) Here $\omega$ has degree $2$ in $A$ and $1$ in $A'$. The single traces are
\begin{gather*}
S_1,\dots,S_5=(AAA',\emptyset,\emptyset),\ (AA'A,\emptyset,\emptyset),\ (A'AA,\emptyset,\emptyset),\ (AA,A',\emptyset),\ (AA',A,\emptyset),\\
S_6,\dots,S_{10}=(A'A,A,\emptyset),\ (A',AA,\emptyset),\ (A,AA',\emptyset),\ (A,A'A,\emptyset),\ (A,A,A'),
\end{gather*}
and the products are $\Pi_0=\tr(A^2A')\tr(\boldsymbol\theta^3)$, $\Pi_a=\tr(A^2)\tr(A'\boldsymbol\theta^3)$, $\Pi_b=\tr(AA')\tr(A\boldsymbol\theta^3)$,
$Q_1=\tr(A\boldsymbol\theta)\wedge\tr(\boldsymbol\theta A\boldsymbol\theta A')$, $Q_2=\tr(A\boldsymbol\theta)\wedge\tr(AA'\boldsymbol\theta^2)$,
$Q_3=\tr(A\boldsymbol\theta)\wedge\tr(A'A\boldsymbol\theta^2)$, $Q_4=\tr(A'\boldsymbol\theta)\wedge\tr(A^2\boldsymbol\theta^2)$,
$Q_5=\tr(A^2\boldsymbol\theta)\wedge\tr(A'\boldsymbol\theta^2)$, $Q_6=\tr(AA'\boldsymbol\theta)\wedge\tr(A\boldsymbol\theta^2)$ and
$Q_7=\tr(A'A\boldsymbol\theta)\wedge\tr(A\boldsymbol\theta^2)$; write $\omega=\sum s_iS_i+p_0\Pi_0+p_a\Pi_a+p_b\Pi_b+\sum q_iQ_i$. (b) The equations below are read off coefficients in bases of
independent forms (Lemma~\ref{lem:indep5}, $n\ge6$). The condition $E_{23}$ ($A'\to A$ gives $0$ in the basis of the case $(4,1,1)$):
$s_1+s_2+s_3=s_4+s_5+s_6=s_7+s_8+s_9=s_{10}=p_0=p_a+p_b=q_2+q_3+q_4=q_5+q_6+q_7=0$. Closed in $A'$: $s_1-s_3-s_4+s_7=s_2-s_6-s_8+s_{10}=s_5-s_9=0$,
$p_0=q_5$, $p_b=q_1+q_2+q_3$, $q_6=q_7$. Closed in $A$: $s_1-s_2+s_5-s_8=s_2-s_3+s_6-s_9=-s_1+s_4+s_9-s_{10}=-s_4-s_6+s_7+s_8=s_3-s_5-s_7+s_{10}=0$,
$2p_a+q_1-q_2-q_3=0$, $p_b=2q_4$, $p_0=q_6=q_7$. The solutions form a space of dimension $4$,
\[
\omega=s_1\Psi_1+s_3\Psi_3+t\,(-2\Pi_a+2\Pi_b+3Q_1+Q_4-Q_3)+v\,(Q_2-Q_3),
\]
where $\Psi_1$ and $\Psi_3$ are the single-trace forms with the coefficient vectors $(1,-1,0,3,-2,-1,2,0,-2,0)$ and $(0,-1,1,2,-2,0,3,-1,-2,0)$.
(c) By Lemma~\ref{lem:blocklower31}(b), with $\eta:=\eta_2$ and $\eta':=\eta_3$: the single traces give $-(\sum s_i)\eta^2\eta'=0$ (on the solutions
$\sum s_i=0$); every $Q_i$ has a factor $\tr(W\boldsymbol\theta)$ and gives $0$; $\Pi_a$ gives $-\eta'(\tr D_2^2-n\eta^2)$ and $\Pi_b$ gives
$-\eta(\tr(D_2D_3)-n\eta\eta')$. So
\[
c_\varphi=\tfrac{2t}n\bigl(\tr D_3\tr D_2^2-\tr D_2\tr(D_2D_3)\bigr),
\]
which is not identically $0$ for $n-2\ge2$ ($D_2=\operatorname{diag}(1,0,\dots)$, $D_3=\operatorname{diag}(0,1,0,\dots)$ give $1$); so $t=0$. (d) As
$\mu\ne0$, $\varphi\in V_{\mathrm{FS}}$. Take grids $g_{1,3}(u;y)$ with $y_2^Tu=y_3^Tu=0$, and put $[v_1,v_2,v_3]:=\det(Y^T[v_1\,v_2\,v_3])$ with
$Y=(y_1\,y_2\,y_3)$. On such a grid $\varrho$ vanishes on $uy_2^T$ and $uy_3^T$, and the hat corrections of a single trace $(W_1,W_2,W_3)$ are
$-\frac{y_1^Tu}n\bigl(\langle W_1|W_2W_3\rangle+\langle W_2|W_3W_1\rangle+\langle W_3|W_1W_2\rangle\bigr)$, where
$\langle P|Q\rangle:=(y_2^TPu)(y_3^TQu)-(y_3^TPu)(y_2^TQu)$ is antisymmetric and vanishes if $P$ or $Q$ is empty. So they vanish for
$S_1,\dots,S_9$, each of which has an empty gap; $s_{10}=0$; and $\Upsilon:=Q_2-Q_3=\tr(A\boldsymbol\theta)\wedge\tr([A,A']\boldsymbol\theta^2)$
needs no correction. Hence on these grids
\[
\omega=(s_4-s_7)[u,A^2u,A'u]+(s_8-s_5-v)[u,Au,AA'u]+(s_9-s_6+v)[u,Au,A'Au].
\]
The three brackets are independent on these grids ($n\ge4$): with $u=y_1=e_1$, $y_2=e_2$, $y_3=e_3$, the pairs
$(A,A')=(E_{21}+E_{32},E_{21})$, $(E_{21}+E_{32},E_{32})$, $(E_{21}+E_{34},E_{41})$ give $(-1,1,0)$, $(0,0,1)$, $(0,1,0)$. So $s_1=s_3$ and
$v=3s_1$, and $\omega$ is a multiple of $\Psi:=\Psi_1+\Psi_3+3\Upsilon$. (e) Take the traceless row $(E_{12},E_{13},E_{14},E_{41})$, the shift $A$
and $A'=E_{32}$. By the rules (on this row only the four-gap words $(A'A,\emptyset,\emptyset,A)$ and $(A'A,A,\emptyset,\emptyset)$ that occur are
nonzero, both $-1$), and also term by term from the definition,
\[
\mathfrak{L}\Bigl(\sum_is_iS_i\Bigr)(\text{row})=s_9+s_3-s_2-s_6-\tfrac1n(s_2+2s_3+s_6+s_9),\qquad\mathfrak{L}\Upsilon(\text{row})=1 .
\]
For $\Psi$ this is $0+\frac5n+3$, so $\Omega f_s(I,A)(\text{row})=-(3+\frac5n)\ne0$ for every $s$.
\end{proof}

\begin{remark}\label{rem:L31}
(1) The proofs use only the rows (R1) and (R2), at every $A$, and the necessary conditions on $\omega$ listed before
Lemma~\ref{lem:blocklower31}. For $n\ge d$ the dimension of $\mathrm{HW}_\tau(\mathfrak{sl}_n)$ is $1,1,3,1,4,4$ at
$(1,1,1),(2,1,1),(3,1,1),(2,2,1),(4,1,1),(3,2,1)$ (the alternating sum $\sum_\gamma(-1)^{d-|\gamma|}\sum_\rho\chi_\gamma(\rho)$, over the $\gamma$ with
$(\tau_2,\tau_3,\tau_4)/\gamma$ a vertical strip and the classes $\rho$; a cross-check, not used); in each case it is the dimension of the space cut out by these
conditions in the proof.
(2) Lemma~\ref{lem:blocklower31}(a) needs no condition on $\omega$: for $k=4$ the argument part of $\mathfrak{L}\omega$ on $h_{(2,2)}$ cancels
for every alternating $3$-form, while for $k=5$ Lemma~\ref{lem:blocklower} needs $V_{\mathrm{FS}}$ (step (iii) of its proof).
(3) The range in (b). Steps (i), (iii) and (iv) of the case $(2,2,1)$ need only $n\ge3$, and step (ii) needs only that $\tr(A\boldsymbol\theta^4)$
and $\tr(A\boldsymbol\theta)\wedge\tr(\boldsymbol\theta^3)$ are independent on $\mathfrak{sl}_n$. An exact machine computation gives this (rank $2$)
also at $n=3,4$; with it, (b) would hold for every $n\ge3$. This rests on a machine computation and is not claimed.
(4) Not claimed: $s=0$ in (a) and (c); $s=0$ or $\mu=0$ in (d); $n=4,5$ in (c) and (d); any weight with $d\ge7$; any $\tau$ with
$\tau_4\ge2$ (the second-layer weight $(2,2,2)$, also with $d=6$, is open). An exact machine check at $n=4,5,6$ confirms
Lemma~\ref{lem:blocklower31} at random block-lower points, the computations (b) and (c) of the case $(4,1,1)$, and the row $-3s$ of the case
$(3,1,1)$.
(5) Theorem~\ref{thm:L31} is a first step on statement (ii) of Theorem~\ref{thm:F}: it treats six weights of the first layer at $s=n$, not the
whole layer, and Lemma~\ref{lem:paircrit} asks less than $K_{\lambda(3,1)}=0$.
\end{remark}

\subsection{The leading term for $\nu=(3,1)$, and the two-row types}\label{subsec:zinj31}
We keep $\nu=(3,1)$, $k=4$, $N=n^2-4$ and the notation of Subsection~\ref{subsec:firstlayer31}. We write the three corner tests at one point
as one equation (Lemma~\ref{lem:content31}), determine the pointwise kernel $\mathcal{K}_{(3,1)}(n)$ of the leading term $\mathcal{Z}$
(Theorem~\ref{thm:K31}; unlike $\mathcal{K}_{(3,1,1)}(n)$ in Theorem~\ref{thm:K}, it is not $0$), show that $\mathcal{Z}$ is nevertheless injective
on the column of the weights $(\tau_2,1,1)$ (Theorem~\ref{thm:zinj31} and the paragraph after it), and deduce that $K_{\lambda(3,1)}$ has no conjugation type
$\kappa'=(N-j,j)$ with $1\le j\le n-3$ (Corollary~\ref{cor:B31}).

\emph{The content operator.} For $1\le i<j\le4$ let $\sigma_{ij}$ exchange the first factors of the $i$-th and $j$-th tensor factors of
$M_n^{\otimes4}$ (on rank-one matrices, $(u_iy_i^T,u_jy_j^T)\mapsto(u_jy_i^T,u_iy_j^T)$), and put $C:=\sum_{i<j}\sigma_{ij}$. A single $\sigma_{ij}$
does not preserve $\Lambda^4M_n$, but $C$, the class sum of the transpositions acting on the first factors, commutes with the alternation. By
Lemma~\ref{lem:cornerrule}(i) and the classical action of this class sum by the content sum $c(\alpha)$ \cite{Ju74,Mu81}, $C$ acts on the summand
$S_\alpha V\otimes S_{\alpha'}V$ of $\Lambda^4M_n$ by $c(\alpha)$, that is, by $6,2,0,-2,-6$ for $\alpha=(4),(3,1),(2,2),(2,1,1),(1^4)$: five
distinct values. On forms, $C$ acts by $T\mapsto T\circ C$; $C_3$, the same operator with three factors, acts on forms on $\Lambda^3M_n$.

\begin{lemma}[content form of the tests]\label{lem:content31}
Let $f\in\mathrm{Pol}_\tau$ and let $P$ be a point. The values at $P$ of the three tests $(T_{1,3})$, $(T_{2,2})$, $(T_{4,1})$ all vanish if and
only if $\Omega f(P)\circ C=-2\,\Omega f(P)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:cornerrule}(iii) and (iv), applied to $\nu'=(2,1,1)$ as in the proof of Theorem~\ref{thm:cornerdictall},
$\Gamma_{1,3}+\Gamma_{2,2}+\Gamma_{4,1}=\bigoplus_{\alpha\ne\nu'}S_\alpha V\otimes S_{\alpha'}V$, where $\alpha$ labels the factor of the vectors
$u$. So the tests at $P$ pass if and only if $\Omega f(P)$ vanishes on $\bigoplus_{\alpha\ne\nu'}$. As the contents are distinct, the forms that
vanish there form the $c(\nu')$-eigenspace of $T\mapsto T\circ C$, and $c((2,1,1))=-2$.
\end{proof}

\emph{The Chevalley--Eilenberg differential.} For a $p$-form $\eta$ on $M_n$ let
\[
\delta\eta(B_1,\dots,B_{p+1}):=\textstyle\sum_{i<j}(-1)^{i+j}\,\eta([B_i,B_j],B_1,\dots,\hat B_i,\dots,\hat B_j,\dots,B_{p+1}),
\]
the differential of the Chevalley--Eilenberg complex of $\mathfrak{gl}_n$ with trivial coefficients \cite{CE48}, and let $\iota_X$ insert $X$ in the first slot (this is
not the contraction $\iota$ of Subsection~\ref{subsec:K311}). Cartan's formula $\iota_X\delta+\delta\iota_X=\theta(X)$ holds, with $\theta$ the
coadjoint action on forms \cite{Kos50}; $\theta(I)=0$.

\begin{lemma}[commutation]\label{lem:commute31}
For a $3$-form $\omega$ on $M_n$, $(\tr\wedge\omega)\circ C=\tr\wedge(\omega\circ C_3)-\delta\omega$.
\end{lemma}

\begin{proof}
Evaluate on rank-one matrices $B_i=u_iy_i^T$. In $(\tr\wedge\omega)\circ\sigma_{ij}=\sum_k(-1)^{k-1}\tr(B'_k)\,\omega(\hat B'_k)$, where the $B'$
are the $B$ with $u_i$ and $u_j$ exchanged, the terms with $k\notin\{i,j\}$ are $\tr(B_k)\,(\omega\circ\sigma_{ij})(\hat B_k)$; summed over the
pairs they give $\tr\wedge(\omega\circ C_3)$. For $k=i$, $\tr(u_jy_i^T)\,u_iy_j^T=B_iB_j$ stands in the place of $B_j$; for $k=j$, $B_jB_i$ stands
in the place of $B_i$. Summed over all pairs, these terms are the argument part $\mathfrak{M}\omega$ of $\mathfrak{L}\omega$ (the sum over $m$ in
Lemma~\ref{lem:pencil311}, with $B_i$ in the role of the letter $C$ there), and grouping the terms $(i,m)$ and $(m,i)$ gives
$\mathfrak{M}\omega=\sum_{i<m}(-1)^{i+m-1}\omega([B_i,B_m],\dots)=-\delta\omega$.
\end{proof}

Let $\mathcal{K}_{(3,1)}(n)$ be the space of the $3$-forms $\omega$ on $M_n$ with $\omega(I\wedge\cdot)=0$ such that $\tr\wedge\omega$ vanishes on
$\bigoplus_{\alpha\ne\nu'}S_\alpha V\otimes S_{\alpha'}V$, that is (as in Lemma~\ref{lem:content31}), $(\tr\wedge\omega)\circ C=-2\tr\wedge\omega$. As
$\omega(I\wedge\cdot)=0$, $\omega$ is determined by its restriction to $\mathfrak{sl}_n$, and we identify the two. Let $Z^3$ and $B^3=\delta(\Lambda^2\mathfrak{sl}_n^*)$ be the
cocycles and the coboundaries of degree $3$ of $\mathfrak{sl}_n$.

\begin{proposition}\label{prop:K31cocycle}
$\mathcal{K}_{(3,1)}(n)$ is the space of the $\omega\in Z^3$ such that $\omega\circ C_3+2\omega$ vanishes on $\Lambda^3\mathfrak{sl}_n$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:commute31} the condition reads $\tr\wedge\eta=\delta\omega$, with $\eta:=\omega\circ C_3+2\omega$. Apply $\iota_I$: by Cartan's
formula $\iota_I\delta\omega=-\delta\iota_I\omega+\theta(I)\omega=0$, and $\iota_I(\tr\wedge\eta)=n\eta-\tr\wedge\iota_I\eta$. So
$\eta=\tr\wedge(\iota_I\eta)/n$, hence $\tr\wedge\eta=0$, $\delta\omega=0$, and $\eta$ vanishes on $\Lambda^3\mathfrak{sl}_n$. Conversely, these give
$\tr\wedge\eta=0=\delta\omega$.
\end{proof}

\begin{theorem}\label{thm:K31}
For every $n\ge3$, $\mathcal{K}_{(3,1)}(n)=\delta(X)\cong X$, where $X\subset\Lambda^2\mathfrak{sl}_n^*$ is the irreducible summand generated by
$e^{n-1,1}\wedge e^{n,1}$ ($e^{ab}(Y):=Y_{ab}$), of highest weight $2\epsilon_1-\epsilon_{n-1}-\epsilon_n$ for the diagonal torus. In particular
$\dim\mathcal{K}_{(3,1)}(n)=(n^2-1)(n^2-4)/4$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:K31cocycle}, $\mathcal{K}_{(3,1)}(n)$ is the kernel on $Z^3$ of $\bar C+2$, where $\bar C\omega$ is the restriction of
$\omega\circ C_3$ to $\Lambda^3\mathfrak{sl}_n$. Classically $H^1(\mathfrak{sl}_n)=H^2(\mathfrak{sl}_n)=0$, $H^3(\mathfrak{sl}_n)=\mathbb{C}\kappa_3$ with
$\kappa_3(X_1,X_2,X_3)=\tr(X_1[X_2,X_3])$, and $\Lambda^2\mathfrak{sl}_n=\mathfrak{sl}_n\oplus X\oplus X^*$. So $Z^3=\mathbb{C}\kappa_3\oplus B^3$ and
$B^3\cong\Lambda^2\mathfrak{sl}_n^*/\mathfrak{sl}_n^*\cong X\oplus X^*$, a multiplicity-free decomposition. As $\bar C+2$ is $\mathrm{GL}_n$-equivariant,
by Schur's lemma its kernel on $Z^3$ is a sum of some of the summands $\mathbb{C}\kappa_3$, $\delta(X)$, $\delta(X^*)$, and (i)--(iii) show that
$\bar C$ acts on them by $0$, $-2$, $2$.
(i) $\kappa_3$: as $\sum_{a,b}E_{ab}ME_{ba}=\tr(M)I$, every exchanged term of $\kappa_3$ splits off the trace of a traceless matrix, so
$\bar C\kappa_3=0$.
(ii) $X$: let $p=n-1$, $q=n$, $\beta=e^{p1}\wedge e^{q1}$ and $\omega:=\delta\beta=-S_p+S_q$, with $S_p=\sum_ce^{pc}\wedge e^{c1}\wedge e^{q1}$ and
$S_q=\sum_ce^{qc}\wedge e^{c1}\wedge e^{p1}$. On a wedge monomial $C_3$ acts as the sum, over the pairs of factors, of the exchange of their row
indices; this gives $S_p\circ C_3=\tr\wedge e^{p1}\wedge e^{q1}+S_q-S_p$ and $S_q\circ C_3=-\tr\wedge e^{p1}\wedge e^{q1}+S_p-S_q$, so
$\omega\circ C_3=-2\omega-2\tr\wedge e^{p1}\wedge e^{q1}$ and $\bar C\omega=-2\omega$.
(iii) $X^*$: the transpose $B\mapsto B^T$ exchanges the row exchanges with the column exchanges, and on alternating forms these differ by a
sign; so it turns $C$ into $-C$ and $X$ into $X^*$, and $\bar C=2$ on $\delta(X^*)$.
\end{proof}

\begin{remark}\label{rem:K31}
(1) Two consistency checks and a count, not used. Every $\omega\in\mathcal{K}_{(3,1)}(n)$ vanishes on the grids $g_{1,3}(u,y)$: with
$g_q:=u\,y_q^T$, the factors of $g_{1,3}(u,y)$, and as $\omega(I\wedge\cdot)=0$, $(\tr\wedge\omega)(g_1,g_2,g_3,I)=-n\,\omega(g_1,g_2,g_3)$, and
$g_{1,3}(u,y)\wedge I\in\Gamma_{1,3}$. The form $\delta\beta$ of (ii) does; its transpose does not, which fixes which of $X$, $X^*$ is kept,
independently of signs. And $\omega(H,E_{12},E_{21})=0$ for every $n\ge3$, as $Z_\omega(h_{(2,2)})=-\omega(H,E_{12},E_{21})$ (proof of
Lemma~\ref{lem:blocklower31}) and $h_{(2,2)}\in\Gamma_{2,2}$ require; for $\omega=\delta\beta$ of (ii) every monomial has a factor $e^{q1}$ or
$e^{qc}$ with row $q=n\ge3$, which vanishes on the top left $2\times2$ block. The zero-weight space of $X$ has dimension $(n-1)(n-2)/2$.
(2) For $k=3$ the same computation gives $\mathcal{K}_{(2,1)}(n)=B^2=\delta(\mathfrak{sl}_n^*)$, the adjoint representation, as in
Remark~\ref{rem:Kforms}.
(3) $\mathcal{K}_{(3,1)}(n)\ne0$ concerns the leading term $\mathcal{Z}$ only. It does not say that $K_{\lambda(3,1)}\ne0$ (Remark~\ref{rem:kfour}
leaves this open); it says that the proof of Theorem~\ref{thm:zinj311} does not carry over to $\nu=(3,1)$.
\end{remark}

\begin{theorem}[$\mathcal{Z}$ on the column $(\tau_2,1,1)$]\label{thm:zinj31}
Let $n\ge4$, $\tau_2\ge1$ and let $\tau$ be the first-layer weight $(\tau_2,1,1)$. If $\varphi\in\mathrm{HW}_\tau$ and $\omega_A\in B^3$ for every
traceless $A$, then $\varphi=0$. In particular, if $\omega_A\in\mathcal{K}_{(3,1)}(n)$ for every traceless $A$, then $\varphi=0$
(Theorem~\ref{thm:K31}).
\end{theorem}

\begin{proof}
Write $A:=A_2$. As $\varphi$ is linear in $A_3$ and in $A_4$, $\eta_A(Y,W):=\tilde\varphi(A,Y,W)$ is a bilinear form of degree $\tau_2$ in $A$; the
highest weight conditions with $(a,b)=(3,4)$ and $(2,3)$ make it alternating and give $\iota_A\eta_A=0$. With $d$ the exterior derivative in $A$ (so
$\boldsymbol\theta=dA$), $\omega=2\,d\eta$, and $\iota_A\omega_A=2(\tau_2+2)\eta_A$: by Cartan's formula $\iota_\xi d\eta=L_\xi\eta-d\iota_\xi\eta$ for the
Euler field $\xi$ (with value $A$ at $A$), where $L_\xi\eta=(\tau_2+2)\eta$ (coefficients of degree $\tau_2$, form degree $2$) and $\iota_\xi\eta=0$.

(1) As $\omega_A\in B^3$, $\omega_A=\delta\beta_A$ with $\beta_A$ polynomial and equivariant in $A$ (an equivariant right inverse of $\delta$
exists by complete reducibility). Equivariance under the stabilizer of $A$ gives $\theta(A)\beta_A=0$, and Cartan's formula gives
$\iota_A\omega_A=-\delta(\iota_A\beta_A)$. So $\eta_A=\delta\gamma_A$ with $\gamma_A:=-\iota_A\beta_A/(2(\tau_2+2))$.

(2) Hence $\tilde\varphi(A,Y,W)=-\gamma_A([Y,W])=-\tr(G(A)[Y,W])$ for an equivariant polynomial map $G\colon\mathfrak{sl}_n\to\mathfrak{sl}_n$, and
$G(A)=\sum_{k=1}^{n-1}q_k(A)\,(A^k)_0$ with invariant polynomials $q_k$ of degree $\tau_2-k$ \cite{Ko63,Vu74,Rai88}.

(3) So $\omega_A=-2c(M)$ with $M:=DG_A$ and $c(S)(X_1,X_2,X_3):=\sum_{\mathrm{cyc}}\tr(S(X_1)[X_2,X_3])$. For $\psi(U,V)=\tr(UQ(V))$ with $Q$
antisymmetric for the trace form, $\delta\psi=-c(Q)$; so $\omega_A\in B^3$ if and only if $c(M-Q)=0$ for some antisymmetric $Q$. At a regular
diagonal $A$, $M$ commutes with the torus, and $Q$ may be averaged over it: $Q(E_{ab})=q_{ab}E_{ab}$ with $q_{ab}=-q_{ba}$ (its block on the
diagonal matrices plays no role below).

(4) At $A=\operatorname{diag}(x)$ regular, $M(E_{ab})=m_{ab}E_{ab}$ with $m_{ab}=G_x[x_a,x_b]$, the divided difference of
$G_x(u):=\sum_kq_k(x)u^k$ (the derivatives of the $q_k$ vanish on $E_{ab}$). With $s_{ab}:=m_{ab}-q_{ab}$,
$c(M-Q)(E_{ab},E_{bc},E_{ca})=s_{ab}+s_{bc}+s_{ca}$ and $c(M-Q)(E_{ac},E_{cb},E_{ba})=s_{ac}+s_{cb}+s_{ba}$. Both vanish, and their sum gives
\[
G_x[x_a,x_b]+G_x[x_b,x_c]+G_x[x_c,x_a]=0\qquad\text{for all distinct }a,b,c .
\]

(5) Fix a regular $x$ and four indices $a,b,c,e$, and let $r=r_0+r_1u+r_2u^2+r_3u^3$ interpolate $G_x$ at $x_a,x_b,x_c,x_e$; it has the
same divided differences on these points. For $r=u,u^2,u^3$ the divided differences of a pair $(x_i,x_j)$ are $1$, $x_i+x_j$ and
$x_i^2+x_ix_j+x_j^2$, so the identity of (4) for the triangle that omits $o\in\{a,b,c,e\}$ reads
\[
3r_1+(2w-2x_o)\,r_2+(K-wx_o-x_o^2)\,r_3=0,\qquad w:=x_a+x_b+x_c+x_e,\quad K:=\tfrac32\textstyle\sum x_i^2+\tfrac12w^2
\]
(the sum over the four indices). This is a polynomial of degree at most $2$ in $x_o$ that vanishes at four distinct points, so $r_3=0$, then
$r_2=0$ and $r_1=0$. So $G_x$ takes one value at any four of the points, hence at all $n$ of them, and as $\deg G_x\le n-1$, $G_x$ is
constant: $q_k(x)=0$ for $k\ge1$. So $G=0$ at every regular diagonal $A$, hence everywhere by equivariance and density; then $\eta=0$, that is
$\tilde\varphi=0$ on $\mathfrak{sl}_n^3$, and $\varphi=0$.
\end{proof}
For $n=3$ the argument fails: the only triangle gives $3q_1+2(x_1+x_2+x_3)q_2=3q_1$, so it leaves $q_2$ free. This shows only that the proof
needs $n\ge4$; it is not a counterexample at $n=3$.

\emph{The leading term for $k=4$.} Lemmas~\ref{lem:P1I}, \ref{lem:chart5} and~\ref{lem:indep5}, the formal model, and Lemmas~\ref{lem:lead5},
\ref{lem:largen5} and~\ref{lem:pointwise} hold for $k=4$ and $\nu=(3,1)$ with the same proofs: one slot fewer, three colours ($d-3$ letters $A$
and $B_1,\dots,B_4$, again $d+1$ letters), the alternation over $S_4$, and, as Theorem~\ref{thm:cornerdictall} requires, $\Pi_{\ne\nu'}$ (the
projection onto $\bigoplus_{\alpha\ne\nu'}S_\alpha V\otimes S_{\alpha'}V$) in place of $\Pi_{\ne\nu}$. So \eqref{eq:test311} becomes ``$f$ passes the
three tests if and only if $\Omega f(P)\circ\Pi_{\ne\nu'}=0$ for every $P$''; in the chart formula the exponent of $\det$ is $n$ (as
$\tau_1+d=n^2$); Lemma~\ref{lem:indep5} needs $n\ge d$ for $\mathrm{HW}_\tau$ and $n\ge d+1$ for the targets;
$\mathbf{M}(n)=n\mathcal{Z}+\mathbf{M}_0+O(1/n)$ with $\mathcal{Z}(\varphi)=(\tr\wedge\omega_\varphi)\circ\Pi_{\ne\nu'}$ free of $n$; if $\mathcal{Z}$ is
injective on $\mathrm{HW}_\tau$, then $\kappa$ does not occur in $K_{\lambda(3,1)}$ for all but finitely many $n$; and $\mathcal{Z}(\varphi)=0$ implies
$\omega_\varphi(A)\in\mathcal{K}_{(3,1)}(n)$ for every $n$ and every $A\in\mathfrak{sl}_n^3$ (conversely for $n\ge d+1$). With
Theorem~\ref{thm:zinj31} this shows that $\mathcal{Z}$ is injective on $\mathrm{HW}_{(\tau_2,1,1)}$ for every $\tau_2\ge1$ and every $n\ge4$.

\begin{corollary}\label{cor:B31}
Let $n\ge4$ and $1\le j\le n-3$. The conjugation type $\kappa$ with $\kappa'=(N-j,j)$ does not occur in $K_{\lambda(3,1)}$, nor in
$K_{\lambda(2,1,1)}$.
\end{corollary}

\begin{proof}
Here $\tau=(n^2-j-3,j+1,1,1)$, the first-layer weight $(j+1,1,1)$, and $d=j+3$.
(1) $\mathcal{Z}$ is injective on the formal $\mathrm{HW}_\tau$: if $\mathcal{Z}(\varphi)=0$, fix one $n_1\ge\max(4,d+1)$; then
$\omega_\varphi(A)\in\mathcal{K}_{(3,1)}(n_1)$ for every $A\in\mathfrak{sl}_{n_1}^3$, so $\varphi=0$ on $\mathfrak{sl}_{n_1}^3$ by
Theorem~\ref{thm:zinj31}, and the formal $\varphi$ is $0$ by Lemma~\ref{lem:indep5} ($n_1\ge d$).
(2) So $\kappa$ does not occur in $K_{\lambda(3,1)}$ for all but finitely many $n$.
(3) As in the proof of Lemma~\ref{lem:pertail}(a), with Theorem~\ref{thm:windowrange}(R1) for $k=4$ ($n\ge m+3$) in place of
Theorem~\ref{thm:window}(c): $K^{[m]}_{\lambda(3,1)}\cong\mathcal{Y}_m((3,1))$ as $S_D$-modules (the last sentence of
Theorem~\ref{thm:windowrange}), so the $S_D$-character of $K^{[m]}_{\lambda(3,1)}$ does not depend on $n\ge m+3$. A type with tail $t$, that is
$\kappa'=(N-|t|,t)$ with $t$ of at most three parts, and $|t|\le m$, contributes, twisted by the sign, the skew module of $\kappa'/(N-m)$. For
$n\ge m+3$ we have $t_1\le m\le N-m$, so the skew shape is the disjoint union of a row of $m-|t|$ cells and $t$, and the module does not depend
on $n$. By induction on $m$, the multiplicity of every tail $t$ does not depend on $n\ge|t|+3$.
(4) For $t=(j)$ this multiplicity is constant for $n\ge j+3$ and $0$ for large $n$, hence $0$ for every $n\ge j+3$.
Finally, $\lambda(2,1,1)=\lambda(3,1)'$, so $K_{\lambda(2,1,1)}=\varepsilon(K_{\lambda(3,1)})$; multiplication by the class function $\sgn$ commutes
with conjugation, so the two blocks have the same conjugation types.
\end{proof}

\begin{remark}\label{rem:zinj31}
(1) For $j=0$ the type $\kappa'=(N)$ has the weight $(1,1,1)$ and is excluded for every $n\ge3$ by Theorem~\ref{thm:L31}(a) at $s=n$.
(2) Not covered: the types with $\tau_3\ge2$ (the rest of the first layer and the deeper layers), where $\theta(A_2)\beta\ne0$ in general and
step (1) of the proof of Theorem~\ref{thm:zinj31} breaks; the types of depth at least $n-2$; and the full pencil at $s=n$ on the deep types of
the column, where Theorem~\ref{thm:zinj31} gives only the leading term. No bound on $d(n)$ follows by itself. (The types of the column of
every depth, and the full pencil on them, are treated in Subsection~\ref{subsec:L131}: Theorem~\ref{thm:L131}, Corollary~\ref{cor:tworow31}; for
the types of depth at most $6$ see Subsection~\ref{subsec:shallow31}.)
(3) With the right product in (BL) the window of $K_{\lambda(3,1)}$ is $\mathcal{Y}_m((3,1))$; the other convention gives $\mathcal{Y}_m((2,1,1))$.
Theorem~\ref{thm:windowrange} holds for both, and the last sentence of Corollary~\ref{cor:B31} makes the choice irrelevant.
(4) Lie algebra cohomology was used for a matrix identity already in Kostant's proof of the Amitsur--Levitzki theorem \cite{Ko58}.
\end{remark}

\subsection{The column $(\tau_2,1,1)$ for $\nu=(3,1)$ at every depth}\label{subsec:L131}
We keep $\nu=(3,1)$, $k=4$, $N=n^2-4$ and the notation of Subsections~\ref{subsec:firstlayer31} and~\ref{subsec:zinj31}. We show that for
every $n\ge3$ the blocks $K_{\lambda(3,1)}$ and $K_{\lambda(2,1,1)}$ have no conjugation type $\kappa$ with $\kappa'=(N-j,j)$,
$0\le j\le N/2$, at any depth (Corollary~\ref{cor:tworow31}); Corollary~\ref{cor:B31} gave this for $n\ge4$ and $1\le j\le n-3$. This is the
analogue for statement (ii) of Theorem~\ref{thm:F} of Theorem~\ref{thm:firstlayer}. The argument is exact at size $n$ and uses only the tests
at diagonal points. There $\Omega f_s(I,A)$ is a function of two kinds of data: the root part $\eta_{ab}=x_{ab}\varkappa_{ab}$ of the
$2$-form $\eta_A$ and its Cartan part $\eta^{\mathfrak t}$. The row $h^{ab}$ (the analogue of $h_{(2,2)}$) becomes an ordinary differential equation in $x_a-x_b$ whose
indicial roots force $\varkappa_{ab}$ to vanish to order $2s$ on $x_a=x_b$, and $\varkappa=0$ unless $s$ is a nonnegative integer
(Corollary~\ref{cor:indicial31}). A row of the pattern $\{a,a,b,c\}$, read near a point with $x_a=x_b=x_c$, forces the leading coefficient to
vanish to order $s$ on each of the $n-2$ hyperplanes $x_c=x_a$, so $\deg\varkappa_{ab}\ge ns$ unless $\varkappa=0$
(Corollary~\ref{cor:deg31}). With $\varkappa=0$ and $n\ge4$, one row with four distinct indices kills the Cartan part unless $ns=\tau_2-1$; for
$n=3$ the Cartan part vanishes anyway (Lemma~\ref{lem:cartan31}).

\emph{The setting.} Fix $s\in\mathbb{C}$, $\tau_2\ge1$, the weight $\tau=(\tau_2,1,1)$ and $\varphi\in\mathrm{HW}_\tau$, and write
$\Omega_A:=\Omega f_s(I,A)=s\,Z_\omega-\mathfrak{L}\omega$ (Lemma~\ref{lem:pencil31}(a)). We say that $\varphi$ \emph{passes the tests at $s$}
if $\Omega_A\circ C=-2\,\Omega_A$ for every $A$; for $s=n$ and $\varphi=\varphi_f$ with $f\in\mathrm{Pol}_\tau$ this is
Lemma~\ref{lem:content31} at the points $(I,A)$, as $f_n=f$. A $\varphi$ that passes the tests at $s$ is a kernel vector at $s$ in the sense of
Subsection~\ref{subsec:firstlayer31} (the rows (R1)--(R3) lie in the test space). In this subsection an \emph{eigenvalue} is an $s$ for which a
nonzero such $\varphi$ exists. For $\tau=(\tau_2,1,1)$, $\omega$ depends only on $A:=A_2$; as in the proof of Theorem~\ref{thm:zinj31}, $\eta_A(Y,W):=\tilde\varphi(A,Y,W)$ is alternating,
$\iota_A\eta_A=0$, it depends only on $A_0$, $Y_0$, $W_0$, and $\omega=2\,d\eta$. For $X\in M_n$ put $X\circ A:=(XA+AX)/2$, and let $D_X$ be the
derivative in $A$ along $X$.

\begin{lemma}\label{lem:Lsym31}
$(\mathfrak{L}\omega)(B_1,\dots,B_4)=\sum_{i=1}^4(-1)^{i-1}(D_{B_i\circ A}\,\omega)(\hat B_i)$.
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{lem:commute31}, $\mathfrak{L}\omega=\sum_i(-1)^{i-1}(D_{B_iA}\,\omega)(\hat B_i)+\mathfrak{M}\omega$ with
$\mathfrak{M}\omega=-\delta\omega$. Write $D_{BA}=D_{B\circ A}+\frac12D_{[B,A]}$. By invariance,
$(D_{[B_i,A]}\,\omega)(\hat B_i)=-\sum_{m\ne i}\omega(\dots,[B_i,B_m],\dots)$, so the terms $\frac12D_{[B_i,A]}$ add up to $+\delta\omega$
(each pair $i<m$ is counted twice, with the same sign), which cancels $\mathfrak{M}\omega$.
\end{proof}

By Lemma~\ref{lem:pencil31}(a), $\Omega_A=\Omega_{A+cI}$; so $A=\operatorname{diag}(x)$ need not be traceless, and every function of $x$ below
is a function of $A_0$, hence translation invariant. Let $\partial_a$ be the derivative along $E_{aa}$, $x_{ab}:=x_a-x_b$, and let $\mathfrak t$
be the space of the diagonal matrices, with the coordinates $x_a$, the vector $\mathbf 1$ and the Euler field $\xi$.

\begin{lemma}[diagonal data]\label{lem:diag31}
Let $A=\operatorname{diag}(x)$ be regular.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For $a\ne b$: $\eta_A(E_{ab},E_{cd})=0$ unless $(c,d)=(b,a)$, and $\eta_A(\mathfrak t,E_{ab})=0$. The value
$\eta_{ab}:=\eta_A(E_{ab},E_{ba})$ is a polynomial in $x$ that vanishes on $x_a=x_b$, so $\varkappa_{ab}:=\eta_{ab}/x_{ab}$ is a polynomial,
even under $x_a\leftrightarrow x_b$, homogeneous of degree $\tau_2-1$, and $\varkappa_{ac}(x)=\varkappa_{ab}(\sigma_{bc}x)$, where $\sigma_{bc}$
exchanges $x_b$ and $x_c$. The restriction $\eta^{\mathfrak t}$ of $\eta_A$ to $\mathfrak t$ is a $2$-form with
$\iota_{\mathbf 1}\eta^{\mathfrak t}=\iota_\xi\eta^{\mathfrak t}=0$.
\item Put $\omega_{ab,c}:=\omega_A(E_{ab},E_{ba},E_{cc})$ for every $c$, and $\omega_{abc}:=\omega_A(E_{ab},E_{bc},E_{ca})$ for $c\notin\{a,b\}$.
Then, for $c\notin\{a,b\}$,
\begin{gather*}
\omega_{ab,c}=2x_{ab}\,\partial_c\varkappa_{ab},\qquad\omega_{ab,a}=2(3\varkappa_{ab}+x_{ab}\,\partial_a\varkappa_{ab}),\qquad
\omega_{ab,b}=2(-3\varkappa_{ab}+x_{ab}\,\partial_b\varkappa_{ab}),\\
\omega_{abc}=2\,\frac{x_{ab}^3\varkappa_{ab}+x_{bc}^3\varkappa_{bc}+x_{ca}^3\varkappa_{ca}}{x_{ab}\,x_{bc}\,x_{ca}},
\end{gather*}
and $\omega_{abc}$ is symmetric in $a,b,c$ (exchanging $b$ and $c$ changes the sign of the numerator and of the denominator). The
restriction of $\omega_A$ to $\mathfrak t$ is $\omega^{\mathfrak t}=2\,d\eta^{\mathfrak t}$ ($d$ on $\mathfrak t$).
\item For every invariant form $F$ and $i\ne j$: $x_{ij}\,(D_{E_{ij}}F)_A(B_1,\dots)=\sum_mF_A(\dots,[E_{ij},B_m],\dots)$. So, with
$\gamma_{ab}:=(x_a+x_b)/(2x_{ab})$, $(D_{E_{ab}\circ A}F)_A=\gamma_{ab}\sum_mF_A(\dots,[E_{ab},B_m],\dots)$, and $\gamma_{ba}=-\gamma_{ab}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) An element of the torus fixes $A$, so $\eta_A$ is invariant under the torus. On $x_a=x_b$ the permutation matrix $w$ of $(a\,b)$ fixes $A$,
so $\eta_{ab}=\eta_A(wE_{ab}w^{-1},wE_{ba}w^{-1})=\eta_A(E_{ba},E_{ab})=-\eta_{ab}$. The evenness and $\varkappa_{ac}(x)=\varkappa_{ab}(\sigma_{bc}x)$
follow in the same way from $w=(a\,b)$ and $(b\,c)$. $\eta^{\mathfrak t}$ kills $\mathbf 1$ as $\eta_A$ kills $I$, and
$\iota_\xi\eta^{\mathfrak t}=(\iota_A\eta_A)|_{\mathfrak t}=0$. (c) Differentiate $F_{gAg^{-1}}(gB_1g^{-1},\dots)=F_A(B_1,\dots)$ at
$g=\exp(tE_{ij})$; $[E_{ij},A]=(x_j-x_i)E_{ij}$, and $E_{ab}\circ A=\frac12(x_a+x_b)E_{ab}$. (b) $\omega(X,Y,W)=2[D_X\eta(Y,W)-D_Y\eta(X,W)+D_W\eta(X,Y)]$.
By (c) applied to $\eta$, for diagonal $T=\operatorname{diag}(t)$:
$D_{E_{ab}}\eta(E_{ba},T)=\eta^{\mathfrak t}(e_a-e_b,t)/x_{ab}+(t_a-t_b)\varkappa_{ab}$ and
$D_{E_{ba}}\eta(E_{ab},T)=\eta^{\mathfrak t}(e_a-e_b,t)/x_{ab}-(t_a-t_b)\varkappa_{ab}$, while
$D_T\eta(E_{ab},E_{ba})=\partial_T\eta_{ab}=(t_a-t_b)\varkappa_{ab}+x_{ab}\,\partial_T\varkappa_{ab}$. The terms with $\eta^{\mathfrak t}$ cancel, and
$\omega_A(E_{ab},E_{ba},T)=2[3(t_a-t_b)\varkappa_{ab}+x_{ab}\,\partial_T\varkappa_{ab}]$; take $T=E_{cc}$. Next,
$D_{E_{ab}}\eta(E_{bc},E_{ca})=(\eta_{ac}-\eta_{bc})/x_{ab}$ by (c), and the cyclic sum gives $\omega_{abc}$. Along $\mathfrak t$ the point stays
diagonal, which gives $\omega^{\mathfrak t}$.
\end{proof}

\begin{lemma}[localization]\label{lem:loc31}
At $A=\operatorname{diag}(x)$ the tests split over the patterns (row multiset $=$ column multiset) of the wedges of matrix units of weight
$0$: $\Omega_A\circ(C+2)=0$ if and only if, for each pattern, the restriction of $\Omega_A$ to its span is killed by $C+2$. In particular:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\{a,a,b,b\}$: the one wedge $h^{ab}:=E_{aa}\wedge E_{ab}\wedge E_{ba}\wedge E_{bb}$ has $Ch^{ab}=0$, so $\Omega_A(h^{ab})=0$.
\item $\{a,a,b,c\}$: for $W_1=E_{aa}\wedge E_{ab}\wedge E_{ba}\wedge E_{cc}$, $W_2=E_{aa}\wedge E_{ab}\wedge E_{bc}\wedge E_{ca}$,
$W_3=E_{aa}\wedge E_{ac}\wedge E_{ca}\wedge E_{bb}$, $W_4=E_{aa}\wedge E_{ac}\wedge E_{cb}\wedge E_{ba}$, $W_5=E_{ab}\wedge E_{ac}\wedge E_{ba}\wedge E_{ca}$:
$CW_1=-W_2+W_4+W_5$, $CW_2=-W_1+W_3+W_5$, $CW_3=W_2-W_4+W_5$, $CW_4=W_1-W_3+W_5$, $CW_5=W_1+W_2+W_3+W_4$, and with $T_i:=\Omega_A(W_i)$ the
tests are $T_1=T_2$, $T_3=T_4$, $T_5=-T_1-T_3$.
\item $\{a,b,c,e\}$ distinct: for $\pi\in S_4$ let $w_\pi$ be the wedge of the $E_{i,\pi(i)}$, $i\in\{a,b,c,e\}$; then
$Cw_\pi=-\sum_tw_{\pi t}$ ($t$ the transpositions), and the tests say that $\pi\mapsto\Omega_A(w_\pi)$ lies in the $(3,1)$-isotypic part of
$\mathbb{C}[S_4]$. $\sum_\pi w_\pi$ is the part of weight $0$ of the grid $g_{4,1}(u,y)$ with $u_p=e_p$ ($p\in\{a,b,c,e\}$) and
$y=\sum_pe_p$, on which $C$ acts by $c((1^4))=-6\ne-2$; so the tests give $\sum_\pi\Omega_A(w_\pi)=0$. Likewise $\sum_\pi\sgn(\pi)w_\pi$ is the
part of weight $0$ of $g_{1,4}(u,y)$ with $u=\sum_pe_p$ and $y_q=e_q$, where $C=6=c((4))$, so $\sum_\pi\sgn(\pi)\,\Omega_A(w_\pi)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
$\Omega_A$ is invariant under the torus ($A$ is fixed), so it kills every wedge of nonzero weight. The test space
$\bigoplus_{\alpha\ne\nu'}S_\alpha V\otimes S_{\alpha'}V$ is stable under the two diagonal tori, so it is the sum of its parts of fixed row and
column weight, and $C$ preserves each part. The matrices of $C$ are a direct count: $\sigma_{pq}$ exchanges the row indices of the factors $p$ and
$q$; a pair with equal row indices is fixed, and a pair with equal column indices gives $-1$. In (iii), $\sigma$ applied to
$E_{a\pi(a)}$, $E_{b\pi(b)}$ gives $E_{b\pi(a)}$, $E_{a\pi(b)}$, that is $-w_{\pi(a\,b)}$ after reordering.
\end{proof}

\begin{proposition}[the row $h^{ab}$]\label{prop:hab31}
At $A=\operatorname{diag}(x)$, with $\varkappa=\varkappa_{ab}$,
\[
\Omega_A(h^{ab})=2\bigl[-6s\,\varkappa+(s-2)\,x_{ab}(\partial_b-\partial_a)\varkappa-x_{ab}^2\,\partial_a\partial_b\varkappa\bigr].
\]
\end{proposition}

\begin{proof}
$Z_\omega(h^{ab})=\tr(E_{aa})\,\omega(E_{ab},E_{ba},E_{bb})-\tr(E_{bb})\,\omega(E_{aa},E_{ab},E_{ba})=\omega_{ab,b}-\omega_{ab,a}$. In
Lemma~\ref{lem:Lsym31}, $E_{aa}\circ A=x_aE_{aa}$ gives $x_a\partial_a\omega_{ab,b}$, and $E_{bb}$ gives $-x_b\partial_b\omega_{ab,a}$. For slot $2$
($E_{ab}$, sign $-$) the brackets with $E_{aa}$, $E_{ba}$, $E_{bb}$ give $-\omega_{ab,b}$, $0$ (as $\omega(E_{aa},E_{aa}-E_{bb},E_{bb})=0$) and
$-\omega_{ab,a}$, so by Lemma~\ref{lem:diag31}(c) slot $2$ contributes $\gamma_{ab}(\omega_{ab,a}+\omega_{ab,b})$; slot $3$ ($E_{ba}$, sign $+$)
contributes the same, as $\gamma_{ba}=-\gamma_{ab}$. So
$(\mathfrak{L}\omega)(h^{ab})=x_a\partial_a\omega_{ab,b}-x_b\partial_b\omega_{ab,a}+2\gamma_{ab}(\omega_{ab,a}+\omega_{ab,b})$. Insert
Lemma~\ref{lem:diag31}(b).
\end{proof}

\begin{lemma}[indicial equation]\label{lem:indicial31}
Write $r:=(x_a+x_b)/2$, $q:=x_{ab}$ and $\varkappa_{ab}=\sum_j\varkappa_jq^j$ with polynomials $\varkappa_j$ in $r$ and the other $x_c$ (only even
$j$ occur). Then $\Omega_A(h^{ab})=0$ for every diagonal $A$ if and only if $(j+3)(j-2s)\,\varkappa_j=\frac14\partial_r^2\varkappa_{j-2}$ for
every $j$.
\end{lemma}

\begin{proof}
$\partial_a=\frac12\partial_r+\partial_q$ and $\partial_b=\frac12\partial_r-\partial_q$, so the bracket of Proposition~\ref{prop:hab31} vanishes
if and only if $-6s\varkappa-2(s-2)q\,\partial_q\varkappa+q^2\partial_q^2\varkappa=\frac14q^2\partial_r^2\varkappa$; compare the coefficients of
$q^j$, using $-6s-2(s-2)j+j(j-1)=(j+3)(j-2s)$.
\end{proof}

\begin{corollary}\label{cor:indicial31}
Suppose that $\Omega_A(h^{ab})=0$ at every diagonal $A$. (a) If $s\notin\{0,1,2,\dots\}$, then $\varkappa\equiv0$. (b) If $s=m\in\{1,2,\dots\}$,
then $\varkappa_j=0$ for $j<2m$ and $\varkappa_{2m+2i}=\upsilon_i\,\partial_r^{2i}\varkappa_{2m}$ with $\upsilon_0=1$,
$\upsilon_i=\upsilon_{i-1}/(4(2m+2i+3)(2i))$; so
$\varkappa\equiv0$ if and only if $\varkappa_{2m}=0$, and $\varkappa_{2m}$ is homogeneous of degree $\tau_2-1-2m$.
\end{corollary}

\begin{proof}
For $j=0$ the equation is $-6s\varkappa_0=0$, and odd $j$ do not occur. For even $j<2s$ the factor $(j+3)(j-2s)$ is not $0$, so
$\varkappa_j=0$ by induction; for $j>2s$ it is not $0$ either, so $\varkappa_j$ is determined by $\varkappa_{j-2}$.
\end{proof}

\begin{proposition}[the rows $\{a,a,b,c\}$]\label{prop:aabc31}
At $A=\operatorname{diag}(x)$ and for $c\notin\{a,b\}$: $\Omega_A(W_5)=0$,
\[
\tfrac12\,\Omega_A(W_1)=\mathcal{Q}_{abc}[\varkappa_{ab}]:=-3s\,\varkappa_{ab}+s\,x_{ab}(\partial_c-\partial_a)\varkappa_{ab}
+(3x_c-2x_a-x_b)\,\partial_c\varkappa_{ab}-x_{ab}(x_a-x_c)\,\partial_a\partial_c\varkappa_{ab},
\]
and $\Omega_A(W_3)(x)=\Omega_A(W_1)(\sigma_{bc}x)=2\mathcal{Q}_{acb}[\varkappa_{ac}]$. Hence, if $\varphi$ passes the tests at $s$,
$\mathcal{Q}_{abc}[\varkappa_{ab}]+\mathcal{Q}_{acb}[\varkappa_{ac}]=0$ (Lemma~\ref{lem:loc31}(ii)).
\end{proposition}

\begin{proof}
As for Proposition~\ref{prop:hab31}. $Z_\omega(W_1)=\omega_{ab,c}-\omega_{ab,a}$, and
$(\mathfrak{L}\omega)(W_1)=x_a\partial_a\omega_{ab,c}-x_c\partial_c\omega_{ab,a}+2\gamma_{ab}\,\omega_{ab,c}$ (the two terms with
$\omega^{\mathfrak t}$, from $[E_{ab},E_{ba}]=E_{aa}-E_{bb}$ and $[E_{ba},E_{ab}]$, cancel). For $W_5$, $Z_\omega(W_5)=0$, and the four slots give
$\gamma_{ab}(\omega_{abc}-\omega_{ac,a}+\omega_{ac,b})+\gamma_{ac}(\omega_{abc}-\omega_{ab,a}+\omega_{ab,c})
-\gamma_{ab}(\omega_{abc}+\omega_{ac,b}-\omega_{ac,a})+\gamma_{ac}(-\omega_{abc}-\omega_{ab,c}+\omega_{ab,a})=0$; before cancelling, the part with
$\omega_{abc}$ is $(\gamma_{ab}-\gamma_{ac})(\omega_{acb}-\omega_{abc})$, which is $0$ by Lemma~\ref{lem:diag31}(b).
\end{proof}

The identities of Propositions~\ref{prop:hab31} and~\ref{prop:aabc31} are proved at regular diagonal points; both sides are polynomials in $x$,
so they hold at every diagonal point. Proposition~\ref{prop:divis31} uses only the polynomial identity
$\mathcal{Q}_{abc}[\varkappa_{ab}]+\mathcal{Q}_{acb}[\varkappa_{ac}]\equiv0$ on $\mathbb{C}^n$ and the recursion of Lemma~\ref{lem:indicial31}.

\begin{lemma}[local form]\label{lem:local31}
Fix a point $P_0$ with $x_a=x_b=x_c=t_0$ (the other $x$ fixed), put $\bar x_p:=x_p-t_0$ for $p\in\{a,b,c\}$, $q:=\bar x_a-\bar x_b$ and
$z:=\bar x_c-(\bar x_a+\bar x_b)/2$. Then $\mathcal{Q}_{abc}$ has coefficients homogeneous of degree $0$ in $(\bar x_a,\bar x_b,\bar x_c)$, maps
functions of $(q,z)$ to functions of $(q,z)$, and
\[
\mathcal{Q}_{abc}[q^jz^l]=(l-s)(j+3)\,q^jz^l+\tfrac l2(3s-j-l)\,q^{j+1}z^{l-1}+\tfrac{l(l-1)}4\,q^{j+2}z^{l-2}.
\]
\end{lemma}

\begin{proof}
$\partial_a=\partial_q-\frac12\partial_z$ and $\partial_c=\partial_z$ on such functions, $3x_c-2x_a-x_b=3z-q/2$ and $x_a-x_c=q/2-z$; expand.
\end{proof}

\begin{proposition}\label{prop:divis31}
Let $s=m\ge1$ be an integer, and suppose that $\varphi$ passes the tests at $s$. Then for every $c\notin\{a,b\}$ the coefficient
$\varkappa_{2m}$ of Corollary~\ref{cor:indicial31}(b) (a polynomial on the hyperplane $x_a=x_b$, in $r$ and the other $x$) is divisible by
$(x_c-r)^m$.
\end{proposition}

\begin{proof}
Induction on $p=0,\dots,m-1$: suppose $\varkappa_{2m}=(x_c-r)^pU_c$. At any point $P_0$ of $\{x_c=r\}$ (on $x_a=x_b$) let $\zeta:=U_c(P_0)$, and
put $\Upsilon_p:=\sum_i\upsilon_i\,\frac{p!}{(p-2i)!}\,q^{2m+2i}z^{p-2i}$ with the $\upsilon_i$ of Corollary~\ref{cor:indicial31}(b). With $z=x_c-r$ and
$\partial_rz=-1$, $\partial_r^{2i}(z^pU_c)=\frac{p!}{(p-2i)!}z^{p-2i}U_c+(\text{terms of order}>p-2i\text{ at }P_0)$, and for $2i>p$ every term
has order at least $0$; so $q^{2m+2i}\varkappa_{2m+2i}$ has order at least $2m+p$ at $P_0$, and the part of $\varkappa_{ab}$ of degree $2m+p$ in
$(\bar x_a,\bar x_b,\bar x_c)$ is $\zeta\Upsilon_p(q,z)$. As $\sigma_{bc}$ fixes $P_0$ and $\varkappa_{ac}(x)=\varkappa_{ab}(\sigma_{bc}x)$, the
part of $\varkappa_{ac}$ is $\zeta\Upsilon_p(q',z')$ with $q'=\bar x_a-\bar x_c$, $z'=\bar x_b-(\bar x_a+\bar x_c)/2$. As $\mathcal{Q}$ preserves
degrees, Proposition~\ref{prop:aabc31} gives $\zeta\,[\tilde\Upsilon_p(q,z)+\tilde\Upsilon_p(q',z')]=0$ with
$\tilde\Upsilon_p:=\mathcal{Q}_{abc}[\Upsilon_p]$. In the coordinates $u:=q$, $v:=q'$ we have $z=u/2-v$ and $z'=v/2-u$. Every monomial of
$\tilde\Upsilon_p$ has $q$-degree at least $2m$ (Lemma~\ref{lem:local31}), so $\tilde\Upsilon_p(v,v/2-u)$ has no term $v^h$ with $h<2m$, and the
coefficient of $v^h$ in the sum is $\frac{(-1)^h}{h!}\partial_z^h\tilde\Upsilon_p(u,u/2)$. As $p<2m$, these $h$ cover the $z$-degree of
$\tilde\Upsilon_p$, so $\zeta\ne0$ would force $\tilde\Upsilon_p\equiv0$. But the coefficient of $q^{2m}z^p$ in $\tilde\Upsilon_p$ is
$(p-m)(2m+3)\ne0$ (only the monomial $q^{2m}z^p$ of $\Upsilon_p$ contributes, by Lemma~\ref{lem:local31}). So $\zeta=0$ at every point of $\{x_c=r\}$, $U_c$ is divisible by $x_c-r$, and the induction goes on.
\end{proof}

At $p=m$ the coefficient $(p-m)(2m+3)$ is $0$, and in fact $\mathcal{Q}_{abc}[\Upsilon_m]\equiv0$ (for instance $\mathcal{Q}_{abc}[q^2z]=0$
for $m=1$ and $\mathcal{Q}_{abc}[q^4z^2+q^6/36]=0$ for $m=2$), so
the method gives no factor $(x_c-r)^{m+1}$; it is not needed.

\begin{corollary}\label{cor:deg31}
In the situation of Proposition~\ref{prop:divis31}, if $\tau_2-1<nm$, then $\varkappa\equiv0$.
\end{corollary}

\begin{proof}
The factors $x_c-r$, $c\notin\{a,b\}$, are coprime, so $(x_c-r)^m$ for all $n-2$ of them divides $\varkappa_{2m}$. If $\varkappa_{2m}\ne0$, its
degree $\tau_2-1-2m$ is therefore at least $m(n-2)$, that is, $\tau_2-1\ge nm$. Otherwise $\varkappa_{2m}=0$, and $\varkappa\equiv0$ by
Corollary~\ref{cor:indicial31}(b).
\end{proof}

\begin{lemma}[the Cartan part]\label{lem:cartan31}
Suppose that $\varkappa\equiv0$ and that $\varphi$ passes the tests at $s$ at every diagonal point. If $ns\ne\tau_2-1$, or if $n=3$, then
$\eta^{\mathfrak t}=0$, so $\eta_A=0$ and $\varphi=0$.
\end{lemma}

\begin{proof}
$n=3$: at a regular $x$ the vectors $\mathbf 1$ and $x$ are independent and both lie in the kernel of the $2$-form $\eta^{\mathfrak t}_x$ on
$\mathbb{C}^3$, so $\eta^{\mathfrak t}_x=0$; it is polynomial, so $\eta^{\mathfrak t}\equiv0$. $n\ge4$ (four distinct indices are needed here):
with $\varkappa\equiv0$, $\omega_{ab,c}=\omega_{abc}=0$ identically, so for four distinct indices $\Omega_A(w_\pi)=0$ for $\pi\ne\mathrm{id}$
(each such wedge needs $\omega_{ab,c}$ or $\omega_{abc}$; for a transposition, $E_{ab}\wedge E_{ba}\wedge E_{cc}\wedge E_{ee}$, the terms with
$\omega^{\mathfrak t}$ of the two root slots cancel). Then Lemma~\ref{lem:loc31}(iii) gives $\Omega_A(E_{aa}\wedge E_{bb}\wedge E_{cc}\wedge E_{ee})=0$, that
is, on $\mathfrak t$,
\[
s\,\Bigl(\sum_adx_a\Bigr)\wedge\omega^{\mathfrak t}=\sum_adx_a\wedge x_a\partial_a\omega^{\mathfrak t}.
\]
Both sides keep each monomial $x^{\mathbf e}$ of the coefficients. Let $c_{\mathbf e}$ be the constant $3$-form that multiplies $x^{\mathbf e}$ in
$\omega^{\mathfrak t}$, and $\ell_{\mathbf e}:=\sum_a(s-\mathbf e_a)\,dx_a$. Then $\ell_{\mathbf e}\wedge c_{\mathbf e}=0$, and
$\iota_{\mathbf 1}c_{\mathbf e}=0$ ($\omega^{\mathfrak t}$ kills $\mathbf 1$). If $ns\ne|\mathbf e|=\tau_2-1$, then $\iota_{\mathbf 1}\ell_{\mathbf
e}=ns-|\mathbf e|\ne0$, so $\ell_{\mathbf e}\ne0$ and $c_{\mathbf e}=\ell_{\mathbf e}\wedge\beta$ for a $2$-form $\beta$ (division by a nonzero
$1$-form \cite{dR54}; here linear algebra), and $0=\iota_{\mathbf 1}c_{\mathbf e}=(ns-|\mathbf e|)\beta-\ell_{\mathbf e}\wedge\iota_{\mathbf 1}\beta$
gives $\beta=\ell_{\mathbf e}\wedge\iota_{\mathbf 1}\beta/(ns-|\mathbf e|)$, so $c_{\mathbf e}=0$. Hence $\omega^{\mathfrak t}=0$, that is
$d\eta^{\mathfrak t}=0$, and by Cartan's formula with the Euler field, as in the proof of Theorem~\ref{thm:firstlayer},
$(\tau_2+2)\,\eta^{\mathfrak t}=L_\xi\eta^{\mathfrak t}=d\,\iota_\xi\eta^{\mathfrak t}+\iota_\xi d\eta^{\mathfrak t}=0$. So $\eta_A$ vanishes at every
regular diagonal point ($\varkappa=0$, $\eta^{\mathfrak t}=0$), hence everywhere, and $\varphi=0$, as $\eta$ determines $\varphi$.
\end{proof}

\begin{theorem}[the column $(\tau_2,1,1)$ for $\nu=(3,1)$]\label{thm:L131}
Let $n\ge3$, $\tau_2\ge1$, $\tau=(\tau_2,1,1)$ and $s\in\mathbb{C}$. If $\varphi\in\mathrm{HW}_\tau$ passes the tests at $s$, then $\varphi=0$
unless $s=0$, or $s$ is an integer with $1\le s\le(\tau_2-1)/n$, or $ns=\tau_2-1$. So every eigenvalue $s\ne0$ has $\mu=ns-\tau_2+1\le0$. For
$n=3$ the exceptional set is $\{0\}\cup\{s\in\mathbb{Z}:1\le s\le(\tau_2-1)/3\}$.
\end{theorem}

\begin{proof}
If $s\notin\{0,1,2,\dots\}$, then $\varkappa\equiv0$ by Corollary~\ref{cor:indicial31}(a); if $s=m\ge1$ and $nm>\tau_2-1$, then $\varkappa\equiv0$
by Corollary~\ref{cor:deg31}. Then Lemma~\ref{lem:cartan31} applies. For $n=3$ it applies for every $s$.
\end{proof}

Here $\mu=ns-d+3$ with $d=\tau_2+2$, as in Subsection~\ref{subsec:firstlayer31}; the theorem is a containment, and it does not say that the
allowed values occur.

\begin{corollary}[every exponent $s$]\label{cor:allexp31}
Let $n\ge3$, let $s\ge1$ be an integer, and let $\tau\vdash ns$ be a partition with four rows and $\tau_3=\tau_4=1$. Then no nonzero polynomial
$f$ on $M_n^4$, homogeneous of degree $\tau_j$ in $P_j$, a highest weight vector for $\mathrm{GL}_4$ (as in the definition of
$\mathrm{Pol}_\tau$), with $f(gPh^T)=\det(g)^s\det(h)^sf(P)$, passes the three tests at every $P$.
\end{corollary}

\begin{proof}
$f(gP)=\det(g)^sf(P)$, so $f=\det(P_1)^s\varphi_f((P_1^{-1}P_j)_0)$ with $\varphi_f:=f(I,\cdot,\cdot,\cdot)\in\mathrm{HW}_{(\tau_2,1,1)}$, and
$f\mapsto\varphi_f$ is injective (the set $\det P_1\ne0$ is dense); thus $f=f_s$ for $\varphi_f$. By Lemma~\ref{lem:content31} (whose proof is
pointwise and holds for such $f$), the tests at $P=(I,A)$ say $\Omega_A\circ(C+2)=0$. For such $\tau$, $\tau_1=ns-d\ge\tau_2$, so
$\mu=ns-\tau_2+1=\tau_1+3\ge\tau_2+3>0$, while Theorem~\ref{thm:L131} needs $\mu\le0$ for $s\ne0$. So $\varphi_f=0$ and $f=0$.
\end{proof}

This is a statement on functions for every $s$; a statement on multiplicities for $n\times s$ rectangles would need the rectangle form of
Theorem~\ref{thm:cornerdictall}, which we do not claim.

\begin{corollary}[two-row types]\label{cor:tworow31}
For every $n\ge3$, $K_{\lambda(3,1)}$ has no conjugation type $\kappa$ with $\kappa'=(N-j,j)$, $0\le j\le N/2$, and neither has
$K_{\lambda(2,1,1)}$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:cornerdictall}, a copy of $\kappa$ gives a nonzero $f\in\mathrm{Pol}_\tau$, $\tau=\kappa'+(1^4)=(N-j+1,j+1,1,1)$, that
passes the three tests. By Theorem~\ref{thm:cornerdict}(c), $f\mapsto\varphi_f$ is injective for every $n$ (the hypothesis $d\le n$ of the
bijection is not used) and $f=f_n$, and by Lemma~\ref{lem:content31} the tests at $P=(I,A)$ say $\Omega_A\circ(C+2)=0$ at $s=n$. Here
$\tau_2=j+1$ and $\tau_1=n^2-j-3\ge\tau_2$, so $\mu=n^2-\tau_2+1=\tau_1+3>0$, and $s=n$ is not exceptional in Theorem~\ref{thm:L131}:
$\varphi_f=0$. No hypothesis $n\ge d$ is used. For $K_{\lambda(2,1,1)}$ see the last paragraph of the proof of Corollary~\ref{cor:B31}.
\end{proof}

\begin{remark}\label{rem:L131}
(1) Against Corollary~\ref{cor:B31} ($1\le j\le n-3$, $n\ge4$) this adds every depth, the case $n=3$, and Corollary~\ref{cor:allexp31} for
every $s$. The parallel for the main block ($k=3$) is Theorem~\ref{thm:firstlayer}: there $\eta$ is a $1$-form, so at a diagonal point it has
only a Cartan part, and the argument of Lemma~\ref{lem:cartan31} for $2$-forms on $\mathfrak t$ gives ``no eigenvalue other than
$(d-2)/n$''. Consistency: for $\tau_2=1$ ($\tau=(1,1,1)$, Theorem~\ref{thm:L31}(a)) one may take $\varkappa=1$, and the row $h^{ab}$
gives $-12s=0$; for $\tau_2=2$, $\Omega_A(h^{ab})=-12s(x_a+x_b)$ at traceless $x$.
(2) Context, not used. Corollary~\ref{cor:indicial31}(b) says that $\eta_{ab}=x_{ab}\varkappa_{ab}$, which is odd under $x_a\leftrightarrow x_b$,
vanishes to order $2m+1$ on $x_a=x_b$: the condition of $m$-quasi-invariance of Chalykh and Veselov at that wall \cite{CV90}. The bound
$\tau_2\ge nm+1$ of Corollary~\ref{cor:deg31} is the lowest degree of the nonconstant $m$-harmonic polynomials of $S_n$
\cite[\S4.5]{FV03}, equivalently (by the freeness theorem of \cite{EG02}) of the non-symmetric $m$-quasi-invariants;
$x_1+\dots+x_n$ is a symmetric one of degree $1$.
(3) Not covered: the types with $\tau_3\ge2$ (the rest of the first layer and the deeper layers; for depth at most $6$ see
Subsection~\ref{subsec:shallow31}). Not claimed: that the allowed values of Theorem~\ref{thm:L131} occur. The
proof uses only the rows $h^{ab}$, the rows $\{a,a,b,c\}$ and one row with four distinct indices, at
diagonal points: on $\{a,a,b,c\}$ only $\alpha=(3,1),(2,2),(2,1,1)$ occur, so $T_1+T_3+T_5=0$ is a combination of the conditions of the
corners $(1,3)$ and $(2,2)$, and the corner $(4,1)$ enters only through $\sum_\pi\Omega_A(w_\pi)=0$ in Lemma~\ref{lem:cartan31}. No bound on
$d(n)$ follows by itself.
\end{remark}

\subsection{Three- and four-row types of depth at most $6$}\label{subsec:shallow31}
We keep $\nu=(3,1)$, $k=4$, $N=n^2-4$ and the notation of Subsections~\ref{subsec:firstlayer31}--\ref{subsec:L131}. Corollary~\ref{cor:tworow31}
removes the two-row types (depth $0$ and the one-row tails) for every $n\ge3$. Here we remove the types with
$\kappa'=(N-|t|,t)$ for the sixteen tails $t$ with two or three parts and $|t|\le6$,
\[
\begin{array}{ll}
|t|\le4: & (1,1),\ (2,1),\ (1,1,1),\ (3,1),\ (2,2),\ (2,1,1);\\
|t|=5: & (4,1),\ (3,2),\ (3,1,1),\ (2,2,1);\\
|t|=6: & (5,1),\ (4,2),\ (3,3),\ (4,1,1),\ (3,2,1),\ (2,2,2),
\end{array}
\]
for $n\ge|t|+3$ (Corollary~\ref{cor:shallow31}). As $\kappa'$ has at most
four rows (Corollary~\ref{cor:casimir}(a): $\kappa_1\le k=4$), the tails of depth at most $6$ are the empty tail, the one-row tails $(j)$ and these sixteen; so no
type of depth at most $4$ occurs in $K_{\lambda(3,1)}$ or $K_{\lambda(2,1,1)}$ for $n\ge7$, none of depth at most $5$ for $n\ge8$, and none of
depth at most $6$ for $n\ge9$ (Corollary~\ref{cor:shallow31}(b)). The chain is that of Corollary~\ref{cor:B31}, with its
step (1) replaced: the injectivity of $\mathcal{Z}$ on the formal $\mathrm{HW}_\tau$ at the sixteen weights $\tau=t+(1,1,1)$ (a two-part $t$ is
padded with a $0$, so $(4,1)$ gives $(5,2,1)$) comes from an exact computer-assisted certificate (Theorem~\ref{thm:cert31}). So that the computer checks $\mathcal{Z}$ itself, Lemma~\ref{lem:perm31} rewrites
$\mathcal{Z}(\varphi)=0$, for $n\ge d+1$, in the $n$-free basis as finitely many linear equations on the coefficient function of $\varphi$.

\emph{The coefficient function.} Let $\tau=(\tau_2,\tau_3,\tau_4)$ be a weight, $d=\tau_2+\tau_3+\tau_4$, and write
$[d]=\mathsf{A}\sqcup\mathsf{B}\sqcup\mathsf{C}$ with $|\mathsf{A}|=\tau_2$, $|\mathsf{B}|=\tau_3$, $|\mathsf{C}|=\tau_4$, and $X_c=A_2,A_3,A_4$ for
$c\in\mathsf{A},\mathsf{B},\mathsf{C}$. As in the chart paragraph of Subsection~\ref{subsec:matrixpair} and the formal model of
Subsection~\ref{subsec:test311}, every $\varphi\in\mathrm{HW}_\tau$ is $\varphi_g=\sum_\sigma g(\sigma)\operatorname{tr}_\sigma$ for a function $g$ on the
derangements of $S_d$, invariant under conjugation by $S_{\mathsf{A}}\times S_{\mathsf{B}}\times S_{\mathsf{C}}$ and unique for $n\ge d$
(Lemma~\ref{lem:indep5}); the highest weight conditions are
\[
\text{(HW)}\qquad g+\textstyle\sum_{a\in\mathsf{X}}g^{(a\,b)}=0\quad\text{for every pair of colours }\mathsf{X}<\mathsf{Y}\text{ and every }b\in\mathsf{Y},
\]
with $g^{(a\,b)}(\sigma):=g((a\,b)\,\sigma\,(a\,b))$: the operator that turns one letter $b$ of colour $\mathsf{Y}$ into colour $\mathsf{X}$, symmetrized
over the cosets $e$, $(a\,b)$ of $S_{\mathsf{X}}$ in $S_{\mathsf{X}\cup\{b\}}$, as $g$ is $S_{\mathsf{X}}$-invariant.

\begin{lemma}[the permutation form of $\mathcal{Z}$]\label{lem:perm31}
Let $n\ge d+1$. Fix cut letters $i\in\mathsf{A}$, $j\in\mathsf{B}$, $l\in\mathsf{C}$, add a letter $0$, and put $Q:=\{0,i,j,l\}$. For
$\pi\in S_{\{0\}\cup[d]}$ put $\hat g(\pi):=g(\pi|_{[d]})$ if $\pi(0)=0$ and $\hat g(\pi):=0$ otherwise, and
$z(\pi):=\sum_{\beta\in S_Q}\sgn(\beta)\,\hat g(\beta^{-1}\pi\beta)$; products are $\varsigma\pi:=\varsigma\circ\pi$. Let $T:=\tr\wedge\omega_{\varphi_g}$ with the
formal derivatives (Lemma~\ref{lem:lead5} for $k=4$), so that $\mathcal{Z}(\varphi_g)=T\circ\Pi_{\ne\nu'}$. Then $\mathcal{Z}(\varphi_g)=0$ in the
$n$-free basis of the targets if and only if
\[
\textstyle\sum_\varsigma z(\varsigma\pi)+2z(\pi)=0\qquad\text{for every }\pi\in S_{\{0\}\cup[d]}\text{ with no fixed point outside }Q,
\]
where $\varsigma$ runs over the six transpositions of $Q$.
\end{lemma}

\begin{proof}
(a) Evaluate $T$ on rank-one arguments $B_q=u_qy_q^T$, $q\in Q$, with $B_0$ the trace slot. Polarizing $\varphi_g$ once in each colour replaces
one letter of each colour by an argument. By the invariance of $g$ all cut triples give the same contribution up to the factor
$\tau_2\tau_3\tau_4$; this factor and the nonzero normalization of $\omega$ are common to all $\pi$, so they do not affect the equations, and one
may fix the cut $(i,j,l)$. As $g$ lives on derangements, the only trace factor of an argument is slot $0$, as the fixed letter $0$; this is the
formal $\mathcal{Z}$ of Lemma~\ref{lem:lead5} (for $k=4$), with no projections. A permutation $\pi$ of $\{0\}\cup[d]$ then contributes the monomial
\[
\mathbf{m}_\pi:=\prod_{q\in Q}\bigl(y_q^TW_qu_{\pi^+(q)}\bigr)\cdot\prod_{\text{cycles of }\pi\text{ avoiding }Q}\tr(\text{word in the }X_c),
\]
where $W_q$ is the word in the $X_c$ after $q$ and $\pi^+(q)$ is the next letter of $Q$. The alternation over the four argument slots relabels $Q$
by $\beta\in S_Q$ and sends $\pi$ to $\beta^{-1}\pi\beta$, which gives the coefficient $z(\pi)$. Monomials with a fixed point outside $Q$ contain
the trace of a traceless letter, which is $0$.
(b) $T$ is multilinear in each $B_q$, and the rank-one matrices span $M_n$. Lemma~\ref{lem:indep5} applies with $d-3$ traceless letters and
$4$ letters in $M_n$, that is, $d+1$ slots, and $d+1\le n$. So distinct $\pi$ with no fixed point outside $Q$ give linearly independent monomials (after
$X=Y-\tr(Y)I/n$ each extra term has an extra fixed point outside $Q$, so the system is triangular). Setting the letters of one colour equal again
identifies $\pi$ with its orbit under $S_{\mathsf{A}\setminus i}\times S_{\mathsf{B}\setminus j}\times S_{\mathsf{C}\setminus l}$, and distinct orbits
give independent orbit sums. The left side of each equation is constant on an orbit, as $g$ is invariant, so the coefficient of an orbit sum is
the size of the orbit times one equation.
(c) By the last two sentences of the proof of Lemma~\ref{lem:content31}, which are algebra in the centre of $F[S_4]$ valid for every alternating
$4$-form, $T\circ\Pi_{\ne\nu'}=0$ if and only if $T\circ(C+2)=0$: $C$ acts on the summand $\alpha$ by $c(\alpha)$, the five contents are distinct,
and $(2,1,1)$ is the only partition of $4$ with content $-2$. Exchanging $u_p$ and $u_q$ in $\mathbf{m}_\pi$ gives $\mathbf{m}_{\varsigma\pi}$ with
$\varsigma=(p\,q)$, so $T\circ C=\sum_\pi\bigl(\sum_\varsigma z(\varsigma\pi)\bigr)\mathbf{m}_\pi$. By (b), $T\circ(C+2)=0$ if and only if every
coefficient $\sum_\varsigma z(\varsigma\pi)+2z(\pi)$ vanishes.
\end{proof}

\begin{remark}\label{rem:perm31}
(1) The side does not matter. Exchanging $y_p$ and $y_q$ instead corresponds to $\pi\varsigma$. As $z(\beta^{-1}\pi\beta)=\sgn(\beta)z(\pi)$, we have
$z(\pi\varsigma)=-z(\varsigma\pi)$, so the test with $+2$ on that side is the test with $-2$ on this one. Moreover $\varphi\mapsto\varphi^T$ maps $\mathrm{HW}_\tau$
onto itself and turns $T\circ(C+2)$ into $-(T\circ(C-2))^T$ (as in (iii) of the proof of Theorem~\ref{thm:K31}). So
$\dim(\ker\mathcal{Z}\cap\mathrm{HW}_\tau)$ does not depend on the side; compare Remark~\ref{rem:zinj31}(3).
(2) On each coset $S_Q\pi$ the equations say that $\sum_{\gamma\in S_Q}z(\gamma\pi)[\gamma]$ lies in the $(2,1,1)$-isotypic ideal of
$F[S_4]$. This is not used.
\end{remark}

\begin{theorem}[computer-assisted]\label{thm:cert31}
For each of the sixteen weights $\tau$: $(2,2,1)$, $(3,2,1)$, $(2,2,2)$, $(4,2,1)$, $(3,3,1)$, $(3,2,2)$ ($d\le7$); $(5,2,1)$, $(4,3,1)$,
$(4,2,2)$, $(3,3,2)$ ($d=8$); $(6,2,1)$, $(5,3,1)$, $(5,2,2)$, $(4,4,1)$, $(4,3,2)$, $(3,3,3)$ ($d=9$),
$\mathcal{Z}$ is injective on the formal $\mathrm{HW}_\tau$: the equations of
Lemma~\ref{lem:perm31} together with (HW) have only the solution $g=0$. (This holds also for $(4,1,1)$ and $(5,1,1)$, where
Theorem~\ref{thm:zinj31} and the paragraph after it already give it.)
\end{theorem}

\begin{proof}
An exact computation, as in the paragraph on computations in Subsection~\ref{subsec:window}. The columns of the matrix are the orbits of the
derangements $\sigma\in S_d$ under conjugation by $S_{\mathsf{A}}\times S_{\mathsf{B}}\times S_{\mathsf{C}}$; the rows are the equations of
Lemma~\ref{lem:perm31} for one cut (the first letter of each colour), over all $\pi\in S_{d+1}$ with no fixed point outside $Q$, and the rows (HW)
for the pairs of colours $(\mathsf{A},\mathsf{B})$, $(\mathsf{B},\mathsf{C})$, $(\mathsf{A},\mathsf{C})$, with one $b$ for each pair, at every derangement $\sigma$. The matrix has
integer entries (each row of Lemma~\ref{lem:perm31} is $\sum_\varsigma z(\varsigma\pi)+2z(\pi)$ with every $z(\cdot)$ a sum of entries $\pm1$, and each
row (HW) is a sum of entries $1$) and full column rank modulo the prime $p=2^{61}-1$; as the rank over $\mathbb{Q}$ is at least the rank modulo $p$, it has full
column rank over $\mathbb{Q}$. The numbers of columns are $12,27,42,51,64,92$ for the six weights of $d\le7$ in the order of the statement, and
$\dim\mathrm{HW}_\tau=1,4,5,12,8,8$; for the four weights of $d=8$ they are $93,138,206,252$ ($\dim\mathrm{HW}_\tau=25,24,27,12$), and for the six
weights of $d=9$ they are $157,266,386,316,586,756$ ($\dim\mathrm{HW}_\tau=46,66,52,32,59,20$).
\end{proof}

\begin{remark}\label{rem:cert31}
Independent computations, not used in the proof. (1) The dimensions of the $\mathrm{HW}_\tau$ agree with a computation by characters
(Murnaghan--Nakayama) at $15$ weights. (2) With (HW) the kernel is $0$ also for the kept content $+2$ (the other side); without (HW) it is
$4,6,8,25,19,31,36,44$ at $(2,1,1)$, $(3,1,1)$, $(2,2,1)$, $(2,2,2)$, $(3,2,1)$, $(4,2,1)$, $(3,3,1)$, $(3,2,2)$, for both contents. So (HW) is
what kills the kernel. (3) A numerical evaluation of $T\circ(C\pm2)$ at random integer points ($n=d+1$, modulo the prime $2^{26}-5$) has the
same row space as the equations of Lemma~\ref{lem:perm31} at $(2,1,1)$, $(2,2,1)$, $(3,1,1)$, $(2,2,2)$, for both pairings (the shift $+2$
with the kept content $-2$, and $-2$ with $+2$); with (HW) both kernels are $0$. (4) A direct
certificate without Lemma~\ref{lem:perm31} (numerical rows of $\mathcal{Z}$ and of (HW) at $n=d+1$, shift $\pm2$) gives kernel $0$ at
$(2,2,2)$, $(3,2,1)$, $(4,2,1)$, $(3,3,1)$, $(3,2,2)$, and numerical $\mathrm{HW}$ kernels $5,4,12,8,8$. (5) A second program gives kernel $0$ at
$(2,2,1)$ and $(2,2,2)$. A third program builds $\mathcal{Z}$ from the definition at size $n$ ($n=4,\dots,7$, modulo the prime
$999983$, on the grids of the live corners) and gives $\dim(\ker\mathcal{Z}\cap\mathrm{HW}_\tau(n))=0$ at $(2,2,1)$, $(2,2,2)$, $(3,2,1)$,
$(2,1,1)$, $(3,1,1)$ (a proof at the $n$ where it finds no zero functions, among them $(2,2,1)$ for $n=5,6,7$ and $(2,2,2)$, $(3,2,1)$ for
$n=6,7$); its kernels without (HW) at $n=d+1$ agree with (2).
(6) At the ten weights of $d=8,9$: the dimensions of the $\mathrm{HW}_\tau$ agree with a computation by characters; with (HW) the kernel is $0$
also for the kept content $+2$ at the four weights of $d=8$ and at $(6,2,1)$; without (HW) it is $57,78,94,104$ at $(5,2,1)$, $(4,3,1)$,
$(4,2,2)$, $(3,3,2)$ and $91$ at $(6,2,1)$, for both contents. The second program of (5), in the formal ($n$-free) model and modulo the prime $1000003$,
gives $\ker\mathcal{Z}\cap\mathrm{HW}_\tau=0$ at all ten weights, for both blocks, with the same dimensions of $\mathrm{HW}_\tau$; with the corner
$(4,1)$ alone its kernels are not $0$ ($22,20,19,7$ at $d=8$ and $39,51,32,23,31,10$ at $d=9$, in the order of the statement).
\end{remark}

\begin{corollary}\label{cor:shallow31}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let $t$ be one of the sixteen tails with two or three parts and $|t|\le6$ (listed at the start of this subsection) and $n\ge|t|+3$. The
conjugation type $\kappa$ with $\kappa'=(N-|t|,t)$ does not occur in $K_{\lambda(3,1)}$, nor in $K_{\lambda(2,1,1)}$.
\item $K_{\lambda(3,1)}$ and $K_{\lambda(2,1,1)}$ have no type of depth at most $4$ for $n\ge7$, no type of depth at most $5$ for $n\ge8$, and no
type of depth at most $6$ for $n\ge9$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) As for Corollary~\ref{cor:B31}. Here $\tau=\kappa'+(1^4)$, so $(\tau_2,\tau_3,\tau_4)=t+(1,1,1)$ and $d=|t|+3$.
(1) $\mathcal{Z}$ is injective on the formal $\mathrm{HW}_\tau$ (Theorem~\ref{thm:cert31}, through Lemma~\ref{lem:perm31} at any $n\ge d+1$). This
replaces the route of step (1) of Corollary~\ref{cor:B31} through one $n_1$ and Theorem~\ref{thm:zinj31}.
(2) So $\kappa$ does not occur in $K_{\lambda(3,1)}$ for all but finitely many $n$ (Lemma~\ref{lem:largen5} for $k=4$, as in the paragraph on
the leading term for $k=4$ in Subsection~\ref{subsec:zinj31}).
(3) Step (3) of the proof of Corollary~\ref{cor:B31} holds for every tail $t$: nothing in it uses the number of parts of $t$. Written out, for
$n\ge m+3$ the character of $K^{[m]}_{\lambda(3,1)}$, twisted by the sign, is
\[
\textstyle\sum_{|t'|<m}\mathrm{mult}_{t'}(n)\,\operatorname{Ind}_{S_{m-|t'|}\times S_{|t'|}}(\mathrm{triv}\boxtimes S^{t'})+\sum_{|t|=m}\mathrm{mult}_t(n)\,S^t ,
\]
where $\mathrm{mult}_t(n)$ is the multiplicity of the type with tail $t$; the induced modules are the skew modules of $\kappa'/(N-m)$, as the
skew shape is the disjoint union of a row of $m-|t'|$ cells and $t'$ ($t'_1\le N-m$ for $n\ge m+3$; Pieri's rule \cite{Ma95}). The left side
does not depend on $n\ge m+3$
(Theorem~\ref{thm:windowrange}(R1) for $k=4$), the first sum does not by induction on $m$, and the irreducible characters are independent; so
every $\mathrm{mult}_t(n)$ with $|t|=m$ is constant for $n\ge m+3$.
(4) So the multiplicity of $\kappa$ is $0$ for every $n\ge|t|+3$ (so $n\ge5$, as $|t|\ge2$). The block $\lambda(2,1,1)$: as in the last paragraph of the proof
of Corollary~\ref{cor:B31}.
(b) By Corollary~\ref{cor:casimir}(a), $\kappa'$ has at most four rows, so the tail $t$ has at most three parts. The tails with at most one part
are removed by Corollary~\ref{cor:tworow31} for every $n\ge4$ (a one-part tail $(j)$ has $j\le6\le N/2$). The tails with two or three parts and
$|t|\le6$ are the sixteen of (a), removed for $n\ge|t|+3$: for $n\ge7$ if $|t|\le4$, for $n\ge8$ if $|t|=5$, and for $n\ge9$ if $|t|=6$. This
gives the three thresholds of (b).
\end{proof}

\begin{remark}\label{rem:shallow31}
Not claimed: the cases $n<|t|+3$ (in particular the types of depth $6$ at $n=8$), the types of depth $|t|\ge7$, and a proof of
Theorem~\ref{thm:cert31} by hand. No bound on $d(n)$ follows by itself. (The computation at $(3,3,3)$ took about $12$ hours; at depth $7$,
$d=10$ and $\pi$ runs over $S_{11}$.)
\end{remark}

\subsection{The column $(\tau_2,1,1,1)$ for $\nu=(3,1,1)$ at every depth}\label{subsec:L1311col}
We keep $\nu=(3,1,1)$, $k=5$, $N=n^2-5$, $n\ge3$ and the notation of Subsections~\ref{subsec:test311} and~\ref{subsec:firstlayer311}. We prove
Conjecture~\ref{conj:L1311} on the column $\tau=(\tau_2,1,1,1)$ of the first layer, for every $n\ge4$, and the same statement for $n=3$
(Theorem~\ref{thm:L1311col} and Corollary~\ref{cor:conjL1311col}); this contains Theorem~\ref{thm:L1311}(a), (b). As a consequence, for every
$n\ge3$, $K_{\lambda(3,1,1)}$ has no conjugation type $\kappa$ with $\kappa'=(N-j,j)$, at any depth $j$ (Corollary~\ref{cor:tworow311}), the
analogue of Corollary~\ref{cor:tworow31}. The method is that of Subsection~\ref{subsec:L131} one degree up: at a diagonal point the unknowns are
the pair data, the $3$-cycle data and the Cartan data of a $3$-form $\eta_A$. The step near a point with three equal coordinates
(Proposition~\ref{prop:divis31}) is replaced by two summation identities over the spectator indices (Lemmas~\ref{lem:odd311}
and~\ref{lem:even311}), each of which produces the factor $\mu$. The inputs checked by computer are exact computations (symbolic identities with
undefined functions for all the data, and exact row reductions over $\mathbb{Q}$): the pair-only row and the fact that it is a test (Proposition~\ref{prop:pair311}), the identities (ii) and (iii) of
Lemma~\ref{lem:cycle311}, and the action of $C$ on the pattern $\{a,a,b,b,c\}$ (Proposition~\ref{prop:B5row311}; also a direct count).
Everything else is by hand.

\emph{The setting.} Fix $s\in\mathbb{C}$, $\tau_2\ge1$ and $\tau=(\tau_2,1,1,1)$, so that $d=\tau_2+3$ and $\mu=ns-\tau_2+1$, and
$\varphi\in\mathrm{HW}_\tau$; write $\Omega_A:=\Omega f_s(I,A)=s\,(\tr\wedge\omega)-\mathfrak{L}\omega$ (Lemma~\ref{lem:pencil311}). On
$M_n^{\otimes5}$ let $C:=\sum_{i<j}\sigma_{ij}$ be defined as before Lemma~\ref{lem:content31}, now with five factors. It acts on the summand
$S_\alpha V\otimes S_{\alpha'}V$ of $\Lambda^5M_n$ by the content sum $c(\alpha)$, which is $10,5,2,0,-2,-5,-10$ for
$\alpha=(5),(4,1),(3,2),(3,1,1),(2,2,1),(2,1,1,1),(1^5)$: seven distinct values, and $c(\nu)=0$. So, by Lemma~\ref{lem:cornerrule}(iv),
$\Omega_A$ vanishes on $\Gamma_{1,4}+\Gamma_{2,2}+\Gamma_{4,1}$ if and only if $\Omega_A\circ C=0$. We say that $\varphi$ \emph{passes the tests
at $s$} if $\Omega_A\circ C=0$ for every $A$. As $\Omega_A=\Omega_{A+cI}$ (the proof of Lemma~\ref{lem:pencil311}), a nonzero $\varphi$ passes
the tests at $s$ if and only if $s$ is an eigenvalue at $\tau$ with eigenvector $\varphi$ in the sense of Subsection~\ref{subsec:firstlayer311}.
Here $\omega$ depends only on $A:=A_2$. The form $\eta_A(Y_1,Y_2,Y_3):=\tilde\varphi(A,Y_1,Y_2,Y_3)$ is alternating (the highest weight
conditions with $3\le a<b$), $\iota_A\eta_A=0$ (those with $a=2$), it kills $I$, it depends only on $A_0$, and it has degree $\tau_2$ in $A$. As in
Subsection~\ref{subsec:L131}, $X\circ A:=(XA+AX)/2$ and $D_X$ is the derivative in $A$ along $X$. By Lemma~\ref{lem:lead5},
$\omega=\operatorname{Cay}\varphi(A)=3!\,d\eta$, where $d\eta(B_1,\dots,B_4):=\sum_i(-1)^{i-1}(D_{B_i}\eta)(\hat B_i)$: the $3!$ orderings of the
three linear slots give equal terms. As $\Omega_A$ is linear in $\omega$, we put $\varpi:=d\eta=\omega/6$ and
\[
T(w):=\tfrac16\,\Omega_A(w)=s\,(\tr\wedge\varpi)(w)-(\mathfrak{L}\varpi)(w)\qquad(w\in\Lambda^5M_n).
\]

\begin{lemma}\label{lem:Lsym311}
$(\mathfrak{L}\varpi)(B_1,\dots,B_5)=\sum_{i=1}^5(-1)^{i-1}(D_{B_i\circ A}\,\varpi)(\hat B_i)$.
\end{lemma}

\begin{proof}
By the definition of $L_C$ in Lemma~\ref{lem:pencil311}, $\mathfrak{L}\varpi=\sum_i(-1)^{i-1}(D_{B_iA}\,\varpi)(\hat B_i)+\mathfrak{M}\varpi$, where
$\mathfrak{M}\varpi$ collects the terms $\varpi(\dots,B_iB_m,\dots)$ ($m\ne i$). Write $D_{BA}=D_{B\circ A}+\frac12D_{[B,A]}$. By conjugation
invariance, $(D_{[B_i,A]}\,\varpi)(\hat B_i)=-\sum_{m\ne i}\varpi(\dots,[B_i,B_m],\dots)$. Renaming $i\leftrightarrow m$ and moving the entry
$B_iB_m$ to the place of the removed slot (sign $(-1)^{m-i-1}$) shows that the terms $\varpi(\dots,B_mB_i,\dots)$ sum to $-\mathfrak{M}\varpi$; so
the terms $\frac12D_{[B_i,A]}$ add up to $-\mathfrak{M}\varpi$ and cancel $\mathfrak{M}\varpi$. This is the argument of
Lemma~\ref{lem:Lsym31}, with the renaming in place of the Chevalley--Eilenberg differential $\delta$; no step depends on the degree of the form.
\end{proof}

\begin{lemma}[diagonal data]\label{lem:diag311}
Let $A=\operatorname{diag}(x)$ be regular. The values of $\eta_A$ on matrix units vanish except for (reorderings of) the \emph{pair data}
$k_{ab}(z):=\eta_A(E_{ab},E_{ba},\operatorname{diag}(z))$ ($z\in\mathbb{C}^n$), the \emph{$3$-cycle data} $\eta_{abc}:=\eta_A(E_{ab},E_{bc},E_{ca})$
and the \emph{Cartan data} $\eta^{\mathfrak t}$, the restriction of $\eta_A$ to $\mathfrak t$ ($a,b,c$ distinct).
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $k_{ab}(\mathbf 1)=0$ and $k_{ab}(x)=0$.
\item For $c\notin\{a,b\}$, $k_{ab}(e_c)=q\,K^c$ with $q:=x_a-x_b$ and a polynomial $K^c$ that is even under $x_a\leftrightarrow x_b$ and
homogeneous of degree $\tau_2-1$ (\emph{Weyl evenness}).
\item All data are translation invariant, and if they all vanish at every regular $x$, then $\varphi=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
An element of the torus fixes $A$, so $\eta_A$ vanishes on the wedges of nonzero weight; the wedges of weight $0$ of three matrix units are the
ones listed. (a) $\eta_A$ kills $I$, and $\iota_A\eta_A=0$. (b) For $c\notin\{a,b\}$ the permutation matrix $w$ of $(a\,b)$ has
$wE_{ab}w^{-1}=E_{ba}$ and $wE_{cc}w^{-1}=E_{cc}$, so invariance at every regular $x$ gives $k_{ab}(e_c)(\sigma_{ab}x)=-k_{ab}(e_c)(x)$; hence
$q$ divides $k_{ab}(e_c)$, with an even quotient. (The wall $x_a=x_b$ alone would give only $q\mid k_{ab}(e_c)$.) The degree of $k_{ab}$ is $\tau_2$.
(c) The data are functions of $A_0$. As $\eta$ is polynomial and invariant, it is determined by its values at the regular diagonal points, and
$\eta$ determines $\varphi$.
\end{proof}

\emph{Coordinates and patterns.} Fix $a\ne b$ and call the other $n-2$ indices \emph{spectators}. For a spectator $i$ put
$y_i:=x_i-(x_a+x_b)/2$, and let $\partial_i:=\partial/\partial y_i$ (at fixed $q$), $\partial_{\mathbf 1}:=\sum_i\partial_i$,
$E_y:=\sum_iy_i\partial_i$, and let $d_y$ be the exterior derivative in $y$. Put $\xi:=\sum_iK^i\,dy_i$, a $1$-form in $y$ with coefficients
polynomial in $(q,y)$, and $\psi:=\iota_y\xi$. By Lemma~\ref{lem:diag311}(a),
$k_{ab}(e_a)=-\sum_i(x_i-x_b)K^i=-\psi-\frac q2\,\iota_{\mathbf 1}\xi$ and $k_{ab}(e_b)=\sum_i(x_i-x_a)K^i=\psi-\frac q2\,\iota_{\mathbf 1}\xi$.
Write $\xi=\sum_{j\text{ even}}q^j\xi_j$, with $\xi_j$ of degree $\tau_2-1-j$ in $y$. Raw derivatives are written $\partial_{x_i}:=\partial/\partial
x_i$; on functions of $(q,y)$, $\partial_{x_a}=\partial_q-\frac12\partial_{\mathbf 1}$, $\partial_{x_b}=-\partial_q-\frac12\partial_{\mathbf 1}$, and
$\partial_{x_i}=\partial_i$ for a spectator $i$. At $A=\operatorname{diag}(x)$ the tests split over the patterns (row multiset $=$ column
multiset) of the wedges of matrix units of weight $0$, as in Lemma~\ref{lem:loc31}, whose proof does not use $k=4$: $\varphi$ passes the tests
at $A$ if and only if $T(Cw)=0$ for every such wedge $w$. The identities below are polynomial identities in $x$, proved at regular $x$.

\begin{proposition}[the pattern $\{a,a,b,b,c\}$]\label{prop:B5row311}
Let $c$ be a spectator. The pattern $\{a,a,b,b,c\}$ has the five wedges $Q_1=E_{aa}\wedge E_{ab}\wedge E_{ba}\wedge E_{bb}\wedge E_{cc}$,
$Q_2=E_{ac}\wedge E_{ca}\wedge E_{ab}\wedge E_{ba}\wedge E_{bb}$, $Q_3=E_{bc}\wedge E_{cb}\wedge E_{ab}\wedge E_{ba}\wedge E_{aa}$,
$Q_4=E_{ca}\wedge E_{bc}\wedge E_{aa}\wedge E_{ab}\wedge E_{bb}$, $Q_5=E_{cb}\wedge E_{ac}\wedge E_{aa}\wedge E_{ba}\wedge E_{bb}$, with
$CQ_1=Q_2-Q_3-Q_4+Q_5$, $CQ_2=Q_1+Q_4+Q_5$, $CQ_3=-Q_1+Q_4+Q_5$, $CQ_4=-Q_1+Q_2+Q_3$ and $CQ_5=Q_1+Q_2+Q_3$; so the tests are $T(Q_1)=0$ and
$T(Q_3)=T(Q_5)=-T(Q_2)=-T(Q_4)$. With $\Xi:=3\xi+q\partial_q\xi+d_y\psi$, $\Xi_c:=\Xi(\partial_c)$ and $\Xi(\mathbf 1):=\sum_c\Xi_c$,
\[
T(Q_1)=-\Bigl[2s\,\Xi_c-q\partial_q\Xi_c+s\,\Xi(\mathbf 1)-y_c\partial_c\Xi(\mathbf 1)+\tfrac{q^2}4\bigl(\partial_{\mathbf 1}^2K^c-\partial_c\partial_{\mathbf 1}\iota_{\mathbf 1}\xi\bigr)\Bigr].
\]
\end{proposition}

\begin{proof}
The matrix of $C$ is a direct count, as in the proof of Lemma~\ref{lem:loc31} (it was also checked by computer), and the equations $T(CQ_i)=0$
give the tests. For the formula put $\kappa_i:=k_{ab}(e_i)$ for $i\in\{a,b,c\}$, $\varepsilon_a=1$, $\varepsilon_b=-1$, $\varepsilon_c=0$ and
$\Omega(i,j):=\varpi(E_{ab},E_{ba},E_{ii},E_{jj})$. From $\varpi=d\eta$ and Lemma~\ref{lem:diag31}(c) (the Cartan terms cancel formally),
\[
\Omega(i,j)=\tfrac2q(\varepsilon_i\kappa_j-\varepsilon_j\kappa_i)+\partial_{x_i}\kappa_j-\partial_{x_j}\kappa_i .
\]
All brackets of $E_{ab}$, $E_{ba}$ with the slots of $Q_1$ lie in the span of $E_{ab}$, $E_{ba}$, $E_{aa}-E_{bb}$, and
$\varpi(E_{aa},E_{aa}-E_{bb},E_{bb},E_{cc})=0$, so by Lemmas~\ref{lem:Lsym311} and~\ref{lem:diag31}(c) only $\Omega$ enters:
\begin{multline*}
T(Q_1)=s[\Omega(b,c)-\Omega(a,c)+\Omega(a,b)]-x_a\partial_{x_a}\Omega(b,c)+x_b\partial_{x_b}\Omega(a,c)-x_c\partial_{x_c}\Omega(a,b)\\
-\tfrac{x_a+x_b}q[\Omega(b,c)+\Omega(a,c)].
\end{multline*}
Insert $\kappa_a=-\sum_l(x_l-x_b)K^l$, $\kappa_b=\sum_l(x_l-x_a)K^l$ (sums over the spectators $l$) and $\kappa_c=qK^c$, and put
$\partial_{\ne c}:=\sum_{l\ne c}\partial_l$, the sum over every spectator $l\ne c$. The part with $K^c$: with
$\Theta:=4K^c+q\partial_qK^c+y_c\partial_cK^c$, we get $\Omega(a,b)=-\Theta-y_c\partial_{\ne c}K^c$, $\Omega(a,c)=\Theta-\frac q2\partial_{\ne c}K^c$,
$\Omega(b,c)=-\Theta-\frac q2\partial_{\ne c}K^c$, and
\[
T(Q_1)=-3s\Theta-sy_c\partial_{\ne c}K^c+q\partial_q\Theta+y_c\partial_c\Theta+y_c\partial_{\ne c}K^c+y_c^2\partial_c\partial_{\ne c}K^c
-\tfrac{q^2}4\partial_{\mathbf 1}\partial_{\ne c}K^c .
\]
The part with one $K^l$, $l\ne c$, $G:=K^l$: $\Omega(a,b)=-4G-q\partial_qG-y_l\partial_{\mathbf 1}G$, $\Omega(a,c)=(y_l+\frac q2)\partial_cG$,
$\Omega(b,c)=-(y_l-\frac q2)\partial_cG$, and
\[
T(Q_1)=s(-2y_l\partial_cG-4G-q\partial_qG-y_l\partial_{\mathbf 1}G)+q(y_l+y_c)\partial_q\partial_cG+\tfrac{q^2}4\partial_{\mathbf 1}\partial_cG
+4y_c\partial_cG+y_cy_l\partial_{\mathbf 1}\partial_cG .
\]
In both parts the terms with $(x_a+x_b)/2$ cancel, and both agree term by term with the claimed formula: its part with $K^c$ has $\Xi_c=\Theta$,
$\Xi(\mathbf 1)=\Theta+y_c\partial_{\ne c}K^c$ and
$\frac{q^2}4(\partial_{\mathbf 1}^2-\partial_c\partial_{\mathbf 1})K^c=\frac{q^2}4\partial_{\mathbf 1}\partial_{\ne c}K^c$; its part with $G$ has
$\Xi_c=y_l\partial_cG$, $\Xi(\mathbf 1)=4G+q\partial_qG+y_l\partial_{\mathbf 1}G$ and the last term $-\frac{q^2}4\partial_c\partial_{\mathbf 1}G$. The
$K^l$ enter one at a time, and neither homogeneity nor evenness is used, so the formula holds for every $n\ge4$, and for $n=3$, where only the
part with $K^c$ occurs ($\partial_{\ne c}=0$).
\end{proof}

\begin{corollary}\label{cor:B5sum311}
Suppose that $\varphi$ passes the tests at $s$, and that $\mu\ne0$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\sum_cT(Q_1)=-\mu\,\Xi(\mathbf 1)$, so $\Xi(\mathbf 1)=0$, that is, $\iota_{\mathbf 1}[(j+3)\xi_j+d_y\iota_y\xi_j]=0$ for every even $j$, and
\[
(j-2s)\bigl[(j+3)\xi_j+d_y\iota_y\xi_j\bigr]=\tfrac14\,L_{\mathbf 1}\iota_{\mathbf 1}d_y\,\xi_{j-2}\qquad(\xi_{-2}:=0),
\]
where $L_{\mathbf 1}\iota_{\mathbf 1}d_y\xi=\partial_{\mathbf 1}^2\xi-d_y\partial_{\mathbf 1}\iota_{\mathbf 1}\xi$.
\item The operator $\xi\mapsto(j+3)\xi+d_y\iota_y\xi$ is injective on the $1$-forms whose coefficients have degree $\tau_2-1-j$.
\item If $s\notin\{0,1,2,\dots\}$, then $\xi\equiv0$.
\item If $n=3$, then $K^c=0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Sum the formula of Proposition~\ref{prop:B5row311} over the spectators $c$: the last terms cancel, and $\Xi(\mathbf 1)$ is homogeneous of
degree $\tau_2-1$ in $(q,y)$, so Euler's identity gives the factor $2s+(n-2)s-(\tau_2-1)=\mu$. (This is the free-slot
Lemma~\ref{lem:freeslot}: $\sum_cQ_1=E_{aa}\wedge E_{ab}\wedge E_{ba}\wedge E_{bb}\wedge I$, so $\sum_cT(Q_1)=\mu\,\Omega(a,b)$ in the notation of
the proof of Proposition~\ref{prop:B5row311}, and there $\Omega(a,b)=-\Xi(\mathbf 1)$, in the part with $K^c$ and in the part with each $K^l$.)
With $\Xi(\mathbf 1)=0$, compare the coefficients of $q^j$ in $T(Q_1)=0$. (b) For such a form, Cartan's formula $L_y\xi=(\tau_2-j)\xi$ gives
$\xi=(d_y\iota_y\xi+\iota_yd_y\xi)/(\tau_2-j)$, and $(j+3)\xi+d_y\iota_y\xi=(\tau_2+3)\xi-\iota_yd_y\xi$; $\iota_yd_y$ is $0$ on the first part and
$\tau_2-j$ on the second, so the operator has the
eigenvalues $\tau_2+3$ and $j+3$, both positive. (c) Then $j-2s\ne0$ for every even $j$, and $\xi_j=0$ by induction on $j$. (No division by $s$
occurs: $s=0$ is the case $m=0$ below.) (d) For $n=3$ there is one spectator $c$, $d_y\xi=0$, and $T(Q_1)=-\mu(\tau_2+3)K^c$.
\end{proof}

\begin{proposition}[the pair-only row; computer-assisted]\label{prop:pair311}
Let $n\ge4$ and let $c\ne e$ be spectators. In the pattern $\{a,a,b,c,e\}$ put $w_0:=E_{aa}\wedge E_{ab}\wedge E_{ba}\wedge E_{cc}\wedge E_{ee}$,
$w_1:=E_{ab}\wedge E_{ac}\wedge E_{be}\wedge E_{ca}\wedge E_{ea}$, $w_2:=E_{ab}\wedge E_{ae}\wedge E_{bc}\wedge E_{ca}\wedge E_{ea}$,
$w_3:=E_{ac}\wedge E_{ae}\wedge E_{ba}\wedge E_{ca}\wedge E_{eb}$ and $w_4:=E_{ac}\wedge E_{ae}\wedge E_{ba}\wedge E_{cb}\wedge E_{ea}$. Then
$w_0-\frac12w_1-\frac12w_2+\frac12w_3-\frac12w_4$ lies in the image of $C$ on the span of the pattern, so
$R_{ce}:=T(w_0)-\frac12T(w_1)-\frac12T(w_2)+\frac12T(w_3)-\frac12T(w_4)$ vanishes if $\varphi$ passes the tests. With $x_{ij}:=x_i-x_j$ and
$\partial_{abce}:=\partial_{x_a}+\partial_{x_b}+\partial_{x_c}+\partial_{x_e}$,
\begin{align*}
R_{ce}&=\mathcal F_c[K^c]-\mathcal F_e[K^e]-s(x_a-2x_b+x_c)\,\partial_{abce}K^c+s(x_a-2x_b+x_e)\,\partial_{abce}K^e\\
&\quad-\textstyle\sum_{l\notin\{a,b,c,e\}}(x_b-x_l)\bigl[s(\partial_{x_c}-\partial_{x_e})+x_{ce}\,\partial_{x_c}\partial_{x_e}\bigr]K^l,\\
\mathcal F_c[G]&=s\,\mathcal G_c[G]+x_{ab}x_{ae}\,\partial_{x_a}\partial_{x_e}G-x_{bc}x_{ce}\,\partial_{x_c}\partial_{x_e}G+(2x_a+x_b+x_c-4x_e)\,\partial_{x_e}G,\\
\mathcal G_c[G]&=(2x_a-3x_b+x_c)\,\partial_{x_a}G+(x_a-2x_b+x_c)\,\partial_{x_b}G+(x_a-3x_b+2x_c)\,\partial_{x_c}G+4G,
\end{align*}
and $\mathcal F_e$ is $\mathcal F_c$ with $c$ and $e$ exchanged. Every term with $3$-cycle data or Cartan data cancels.
\end{proposition}

\begin{proof}
For $n=4$ and $n=5$, with one ordered pair $(c,e)$, both statements are exact computations. The vector is a row of the exact reduced row echelon
form over $\mathbb{Q}$ of the image of $C$ on the span of the pattern ($27$ wedges and $18$ independent tests; both counts were also done by hand).
The identity is checked symbolically, with undefined functions of the differences $x_i-x_n$ for all the data (the pair data of every pair, the
$3$-cycle data and the Cartan data), the raw $\partial_{x_i}$ being coordinate derivatives in them; the same run rejects the negative control
$R_{ce}+(E_x-3)K^c$, $E_x:=\sum_ix_i\partial_{x_i}$, which is $0$ on all data of degree $3$. An operator that kills every function of the
differences kills every function of more variables; this gives the base case. The other pairs $(c,e)$ follow by relabelling. For every $n$: the
five wedges use only the indices $a,b,c,e$, and the far data enter only through $k_{ab}(e_a)=-\sum_lx_{lb}K^l$ and $k_{ab}(e_b)=\sum_lx_{la}K^l$,
linearly and one far index at a time; so the part with $K^c$ and $K^e$ (in raw derivatives) is the same for every $n\ge5$, and each far $l$
contributes the term of $n=5$ with the far index renamed. The data of the other pairs in the five wedges can carry far sums through their own
expansions of $k(e_i)$ too: at $n=5$ the computed row (before expansion) has far terms only of $k_{ac}$ and $k_{ae}$ (besides $k_{ab}$), the data
of $k_{bc}$, $k_{be}$ occur only with indices in $\{a,b,c,e\}$, and $k_{ce}$ does not occur. The identity at $n=5$ shows that the far terms of
$k_{ac}$ and $k_{ae}$ cancel; as far indices enter linearly and one at a time, they cancel at every $n$. The Cartan terms of $w_0$ cancel
formally (the two root slots $E_{ab}$, $E_{ba}$ give opposite terms), so at every $n$, without using $\iota_{\mathbf 1}\eta^{\mathfrak t}=0$ or
$\iota_x\eta^{\mathfrak t}=0$.
\end{proof}

In the coordinates of the setting, $\partial_{abce}=-\partial_{\mathrm{far}}$ with $\partial_{\mathrm{far}}:=\sum_{l\notin\{a,b,c,e\}}\partial_l$,
and $x_b-x_l=-q/2-y_l$; each term of $R_{ce}$ raises the power of $q$ by $0$, $1$ or $2$. As $K$ is even in $q$, the even and the odd part in $q$
of $R_{ce}$ vanish separately when $\varphi$ passes the tests.

\begin{lemma}[the odd part]\label{lem:odd311}
Let $n\ge4$, let $c\ne e$ be spectators, and let $j$ be even. Put $\beta:=d_y\xi_j$, that is, $\beta_{ik}=\partial_iK^k_j-\partial_kK^i_j$ with
$K^k_j$ the coefficient of $dy_k$ in $\xi_j$, and $\gamma:=\iota_{\mathbf 1}\beta$, $\gamma_k=\sum_i\beta_{ik}$. The terms of $R_{ce}$ of order
$q^{j+1}$ are $\frac12O_{ce}$, where
\[
O_{ce}:=(j+1-2s)\,\beta_{ec}+(s-y_c\partial_c)\,\gamma_e-(s-y_e\partial_e)\,\gamma_c,
\]
and $\sum_{e\ne c}O_{ce}=-\mu\,\gamma_c$. Hence, if $\varphi$ passes the tests at $s=m\in\{0,1,2,\dots\}$ and $\mu\ne0$, then $d_y\xi_j=0$ for
every $j$.
\end{lemma}

\begin{proof}
The terms of order $q^{j+1}$ come from the data $q^j\xi_j$ only, and they are
\begin{multline*}
\tfrac12\Bigl\{\bigl[(j+1-4s)+y_c\partial_c+y_e\partial_e\bigr]\beta_{ec}-s\,\partial_{\mathrm{far}}(K^c-K^e)
+\partial_{\mathrm{far}}(y_e\partial_eK^c-y_c\partial_cK^e)\\
+\textstyle\sum_l\bigl[s(\partial_c-\partial_e)+(y_c-y_e)\partial_c\partial_e\bigr]K^l\Bigr\}
\end{multline*}
($K^i$ for $K^i_j$; $l$ runs over the far spectators): the first bracket comes from the terms $-2sq\partial_e$, $\frac{q^2}2\partial_q\partial_e$,
$\frac{qy_c}2\partial_c\partial_e$, $\frac{qy_e}2\partial_e^2$ and $\frac q2\partial_e$ of $\mathcal F_c$, minus their mirror images in
$\mathcal F_e$; the next two from $\partial_{abce}=-\partial_{\mathrm{far}}$ and from the parts $-\frac12\partial_{\mathbf 1}$ of $\partial_{x_a}$,
$\partial_{x_b}$; the last from the part $-q/2$ of $x_b-x_l$. The term $-2sq\partial_e$ comes from $s\,\mathcal G_c$, which gives
$-2sq(\partial_e+\partial_{\mathrm{far}})$; its half with $\partial_{\mathrm{far}}$ is grouped with the term of $\partial_{abce}$ into
$-s\,\partial_{\mathrm{far}}(K^c-K^e)$. Write $\partial_cK^l=\partial_lK^c+\beta_{cl}$ and
$\partial_c\partial_eK^l=\partial_e\beta_{cl}+\partial_l\partial_eK^c=\partial_c\beta_{el}+\partial_l\partial_cK^e$: the two terms with
$\partial_{\mathrm{far}}$ cancel, and what is left of the sum is $\sum_l[s(\beta_{cl}-\beta_{el})+y_c\partial_c\beta_{el}-y_e\partial_e\beta_{cl}]$.
Finally $\sum_{l\ne c,e}\beta_{cl}=-\gamma_c+\beta_{ec}$ and $\sum_{l\ne c,e}\beta_{el}=-\gamma_e-\beta_{ec}$ turn the whole into $O_{ce}$.
For the sum: $\sum_e\beta_{ec}=\gamma_c$, $\sum_e\gamma_e=0$, $\sum_{e\ne c}y_e\partial_e=E_y-y_c\partial_c$, and $\gamma$ has degree
$\tau_2-2-j$; so the coefficient of $\gamma_c$ is $(j+1-2s)-s-(n-3)s+(\tau_2-2-j)=\tau_2-1-ns=-\mu$. If $\mu\ne0$, then $\gamma=0$, so
$(j+1-2s)\beta=0$; for $s=m$ and $j$ even, $j+1-2m\ne0$, so $d_y\xi_j=0$. (The row needs two spectators $c\ne e$, that is, $n\ge4$. For $n=4$,
$O_{ce}=(\tau_2-1-4s)\beta_{ec}=-\mu\beta_{ec}$ directly.)
\end{proof}

\begin{lemma}\label{lem:collapse311}
Let $n\ge4$ and $\mu\ne0$, and suppose that $\varphi$ passes the tests at $s=m\in\{0,1,2,\dots\}$. Then $\xi_j=0$ for $j\ne2m$, and
$\xi_{2m}=d_y\chi$ with $\chi:=\iota_y\xi_{2m}/(\delta+1)$, $\delta:=\tau_2-1-2m$ (if $\delta<0$, then $\xi=0$); $\chi$ is homogeneous of
degree $\delta+1$, and $\partial_{\mathbf 1}\chi=0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:odd311}, $d_y\xi_{j-2}=0$, so the right side of the recursion in Corollary~\ref{cor:B5sum311}(a) is $0$; for closed $\xi_j$,
$(j+3)\xi_j+d_y\iota_y\xi_j=(j+3)\xi_j+L_y\xi_j=(\tau_2+3)\xi_j$. So $(j-2m)(\tau_2+3)\xi_j=0$, and $\xi_j=0$ for $j\ne2m$. As $\xi_{2m}$ is closed
and homogeneous, $\xi_{2m}=d_y\chi$ (Cartan's formula). Finally, $\Xi(\mathbf 1)=0$ at $q^{2m}$ gives $(\tau_2+3)\,\iota_{\mathbf 1}\xi_{2m}=0$,
that is, $\partial_{\mathbf 1}\chi=0$.
\end{proof}

\begin{lemma}[the even part]\label{lem:even311}
Let $n\ge4$, $s=m$, and let $K^i=q^{2m}\partial_i\chi$ for every spectator $i$, with $\chi$ homogeneous of degree $\delta+1$,
$\delta=\tau_2-1-2m$. Then $R_{ce}=(\tau_2+3)\,q^{2m}\mathcal L_{ce}\chi$ with $\mathcal L_{ce}:=s(\partial_c-\partial_e)+(y_c-y_e)\partial_c\partial_e$.
If moreover $\partial_{\mathbf 1}\chi=0$, then $\sum_{e\ne c}\mathcal L_{ce}\chi=\mu\,\partial_c\chi$. Hence, if $\varphi$ passes the tests and
$\mu\ne0$, then $d_y\chi=0$.
\end{lemma}

\begin{proof}
The terms of order $q^{2m+1}$ are $\frac12O_{ce}=0$ (Lemma~\ref{lem:odd311}, as $\beta=0$), and those of order $q^{2m+2}$ are
$-\frac{q^2}4\partial_{\mathbf 1}\beta_{ec}=0$ (from $-\frac{q^2}4(\partial_c+\partial_e)\partial_e$ in $\mathcal F_c$, from
$-\frac{q^2}4\partial_{\mathrm{far}}\partial_e$, which comes from the part $-\frac12\partial_{\mathbf 1}$ of $\partial_{x_a}$, and their mirror
images). With $j=2m$ and $\chi_c:=\partial_c\chi$, $\chi_{ce}:=\partial_c\partial_e\chi$, and so on, the terms of order $q^{2m}$ are
\begin{multline*}
s(j+4)(\chi_c-\chi_e)+s(y_c\chi_{cc}-y_e\chi_{ee})+s(y_e-y_c)\chi_{ce}+j(y_c-y_e)\chi_{ce}+(y_c-y_e)(y_c\chi_{cce}+y_e\chi_{cee})\\
+5(y_c-y_e)\chi_{ce}+\textstyle\sum_ly_l\bigl[s(\chi_{cl}-\chi_{el})+(y_c-y_e)\chi_{cel}\bigr];
\end{multline*}
Euler's identity for $\chi_c$, $\chi_e$ (degree $\delta$) and for $\chi_{ce}$ (degree $\delta-1$) turns this into
$s(j+4+\delta)(\chi_c-\chi_e)+(j+\delta+4)(y_c-y_e)\chi_{ce}=(\tau_2+3)\mathcal L_{ce}\chi$. This does not use $\partial_{\mathbf 1}\chi=0$; the sum
does. As $\sum_{e\ne c}\partial_e\chi=-\partial_c\chi$, the terms with $s$ give $s(n-2)\partial_c\chi$; and
$\sum_{e\ne c}(y_c-y_e)\partial_c\partial_e\chi=\partial_c\bigl[\sum_{e\ne c}(y_c-y_e)\partial_e\chi\bigr]+\partial_c\chi
=\partial_c[-(\delta+1)\chi]+\partial_c\chi=-\delta\,\partial_c\chi$. The total is $((n-2)m-\delta)\,\partial_c\chi=\mu\,\partial_c\chi$. If $\varphi$
passes the tests, then $R_{ce}=0$, so $\mathcal L_{ce}\chi=0$ for all $c\ne e$, and $\mu\ne0$ gives $\partial_c\chi=0$ for every $c$.
\end{proof}

\begin{lemma}[the $3$-cycle data; computer-assisted]\label{lem:cycle311}
Let $n\ge3$ and $s\in\mathbb{C}$, and suppose that $\varphi$ passes the tests at $s$ and that all pair data vanish. Fix distinct $a,b,c$, put
$\vartheta:=x_{ab}x_{bc}x_{ca}$, $p:=x_{ac}$, $t:=x_{bc}$, $\partial_p:=\partial_{x_a}$ and $\partial_t:=\partial_{x_b}$ (at fixed $x_c$), and let
$Q_1,\dots,Q_5$ be the wedges of Proposition~\ref{prop:B5row311}.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\eta_{abc}=\vartheta U$ and $\eta_{acb}=\vartheta U'$ with polynomials $U$, $U'$; put $\Delta:=U'-U$.
\item $T(Q_2)=\mathcal P\Delta:=t\,[(st+2x_{ab}-t)\Delta+x_{ab}t\,\partial_{x_b}\Delta]$, and $T(Q_3)$ is the same with $a\leftrightarrow b$ and the
opposite sign; so the test $T(Q_2)+T(Q_3)=0$ reads $x_{ab}\,\mathcal B\Delta=0$, with $\mathcal B\Delta:=(3-s)(p+t)\Delta+(p^2\partial_p+t^2\partial_t)\Delta$.
\item $T(Q_4)=\mathcal TU$ and $T(Q_5)=\mathcal TU'$, where $E_{pt}:=p\partial_p+t\partial_t$ and
\[
\mathcal T=(6-2s)(p^2+t^2)+(8s-10)pt+\bigl[2p^2+(s-5)pt+2t^2\bigr]E_{pt}-(s-1)pt\,(t\partial_p+p\partial_t)+pt\,(p-t)^2\partial_p\partial_t .
\]
\item $\eta_{abc}=\eta_{acb}=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Every $n$.} $Q_2$, $Q_3$ have four and $Q_4$, $Q_5$ three root vectors, all with indices in $\{a,b,c\}$, and their diagonal slots are only
$E_{aa}$, $E_{bb}$. A slot of $\mathfrak{L}\varpi$ (Lemma~\ref{lem:Lsym311}) differentiates along $E_{aa}$ or $E_{bb}$, or, for a root slot, replaces
one other slot by a bracket with a root vector on $\{a,b,c\}$ (Lemma~\ref{lem:diag31}(c)); so every value keeps at least one root vector, hence
(weight $0$) at least two, all on $\{a,b,c\}$: pair or $3$-cycle data of $\{a,b,c\}$, and Cartan terms inside values
$\varpi(E_{ij},E_{ji},\cdot,\cdot)$ that cancel formally (not by a property of $\eta^{\mathfrak t}$). A spectator index enters only through the
spectator sums in the pair data $k_{ij}(e_i)$, which vanish here. On the $3$-cycle data the only derivative directions are $E_{aa}$ and $E_{bb}$:
an $E_{ii}-E_{jj}$ from a bracket appears only next to a $2$-cycle, that is, with pair data. So the operators on the $3$-cycle data involve only
$\partial_{x_a}=\partial_p$ and $\partial_{x_b}=\partial_t$, with coefficients in $x_a,x_b,x_c$, and the other coordinates are parameters. Hence the
identities (ii) and (iii), proved at $n=3$ or $n=4$, hold at every $n$; and this lemma does not use Lemma~\ref{lem:cartan311}.

(i) Let $\varpi_{abc}(z):=\varpi(E_{ab},E_{bc},E_{ca},\operatorname{diag}(z))$. From $\varpi=d\eta$, each of the three terms with a root slot is,
by Lemma~\ref{lem:diag31}(c), a sum of brackets divided by an $x_{ij}$; the brackets give pair values $k(z)$ and the $3$-cycle value times
$z_i-z_j$, and the term with $D_{\operatorname{diag}(z)}$ gives $-\partial_z\eta_{abc}$. Over the common denominator $\vartheta$,
\[
\varpi_{abc}(z)=\vartheta^{-1}\bigl[x_{ab}^2k_{ab}(z)+x_{bc}^2k_{bc}(z)+x_{ca}^2k_{ca}(z)-\partial_z(\vartheta\,\eta_{abc})\bigr],
\]
and likewise for $\varpi_{acb}$, with $\eta_{acb}$. As $\varpi_{abc}$ is a value of $\varpi$, it is a polynomial. With the pair data $0$, $\vartheta$
divides $\partial_z(\vartheta\,\eta_{abc})$ for every $z$, so each linear factor of $\vartheta$ divides $\eta_{abc}$, one at a time; the same holds
for $\eta_{acb}$.

(ii), (iii) Exact symbolic computations, with undefined functions for the data: (ii) at $n=3$ and $n=4$, with general pair data, which cancel;
(iii) at $n=4$, which contains $n=3$. By the first paragraph they hold at every $n$. The form of the test in (ii) is by hand:
$T(Q_2)+T(Q_3)=(p-t)\,\mathcal B\Delta$, and $p-t=x_{ab}$.

(iv) (1) $\mathcal T$ is symmetric under $p\leftrightarrow t$, so the operator in $T(Q_5)$ is the same as in $T(Q_4)$. (2) $\mathcal T$ has no
polynomial kernel on any slice of $(p,t)$-degree $M$, for any $s$. Put $U=t^Mg(\rho)$, $\rho=p/t$; then $\mathcal TU=t^{M+2}L[g]$ with
\begin{multline*}
L[g]=-\rho^2(\rho-1)^2g''+\bigl[(M-1)\rho(\rho-1)^2-(s-1)\rho(1-\rho^2)\bigr]g'\\
+\bigl[(6-2s)(\rho^2+1)+(8s-10)\rho+M(2\rho^2+(s-5)\rho+2)-(s-1)M\rho^2\bigr]g,
\end{multline*}
a Fuchsian equation with the singular points $0,1,\infty$ and the exponents $\{M+3-s,-2\}$ at $0$ and $\{2s+1,-2\}$ at $1$. By the symmetry
$p\leftrightarrow t$, $g\mapsto\rho^Mg(1/\rho)$ maps solutions to solutions, so $M-\deg g\in\{M+3-s,-2\}$, that is, $\deg g\in\{s-3,M+2\}$; as $U$ is a
polynomial, homogeneous of degree $M$ in $(p,t)$, $\deg g\le M$, so $\deg g=s-3$ (the Fuchs relation, sum of the six exponents $=1$, is only a
consistency check). A polynomial $g\ne0$ is regular at $0$ and $1$, so it takes the nonnegative exponent at each (the branch $-2$ has a pole, also
when a logarithm occurs): $\operatorname{ord}_0g=M+3-s$, $\operatorname{ord}_1g=2s+1$ and $\deg g=s-3$, so $M+3-s+2s+1\le s-3$, that is,
$M\le-7$, which is impossible. (3) The tests give $T(Q_4)+T(Q_5)=0$, that is, $\mathcal T(U+U')=0$, so $U'=-U$ and $\Delta=-2U$; then
$T(Q_2)=T(Q_4)$ reads $(\mathcal T+2\mathcal P)U=0$, and $\mathcal B\Delta=0$ reads $\mathcal BU=0$. (4) On a slice, $\mathcal BU=0$ gives $U=0$
unless $s=3+r$ with $r\in\{0,\dots,M\}$ and $j:=2r-M\ge0$; then $U=\Phi\,(pt)^i(p-t)^j$ with $i:=M-r$ and a function $\Phi$ of the other
coordinates ($\mathcal B$ is triangular with exactly one zero on the diagonal). (5) At $s=3+r$,
$(\mathcal T+2\mathcal P)[(pt)^i(p-t)^j]=[(r+3)(r+6)-i(i+3)]\,pt\,(pt)^i(p-t)^j$, and $i\le r$ makes the bracket positive. So $U=0$, and then $U'=0$.
\end{proof}

\begin{lemma}[the Cartan part]\label{lem:cartan311}
Suppose that all pair data and all $3$-cycle data vanish and that $\varphi$ passes the tests at $s$. If $\mu\ne0$, or if $n\le4$, then
$\eta^{\mathfrak t}=0$, so $\varphi=0$.
\end{lemma}

\begin{proof}
$n\le4$: at a regular $x$ the vectors $\mathbf 1$ and $x$ are independent and lie in the kernel of the $3$-form $\eta^{\mathfrak t}_x$ on
$\mathbb{C}^n$, so $\eta^{\mathfrak t}_x=0$. $n\ge5$: for five distinct indices and a permutation $\pi$ of them let $w_\pi$ be the wedge of the
$E_{i,\pi(i)}$. Then $\sum_\pi w_\pi$ is the part of weight $0$ of the grid $(e_1v^T)\wedge\dots\wedge(e_5v^T)$, $v=e_1+\dots+e_5$ (indices
renamed), which lies in $S_{(1^5)}V\otimes S_{(5)}V$, where $C$ acts by $c((1^5))=-10\ne0$; so the tests give $T(\sum_\pi w_\pi)=0$. With pair and
$3$-cycle data $0$, $T(w_\pi)=0$ for $\pi\ne\mathrm{id}$: every value of $\varpi$ with a root vector is $0$ (the Cartan terms inside
$\varpi(E_{ij},E_{ji},\cdot,\cdot)$ cancel formally), and a value on $\mathfrak t$ arises only for a transposition $\pi=(a\,b)$, through
$[E_{ab},E_{ba}]=E_{aa}-E_{bb}$, and there the two root slots cancel. So $T$ vanishes on the wedges of five distinct diagonal units, that is, with
$\Psi:=\varpi|_{\mathfrak t}=d\eta^{\mathfrak t}$ ($d$ on $\mathfrak t$; along $\mathfrak t$ the point stays diagonal),
\[
s\,\Bigl(\sum_adx_a\Bigr)\wedge\Psi=\sum_adx_a\wedge x_a\partial_{x_a}\Psi ,
\]
and $\iota_{\mathbf 1}\Psi=0$ (from $\iota_{\mathbf 1}\eta^{\mathfrak t}=0$ and translation invariance). The monomial argument in the proof of
Lemma~\ref{lem:cartan31} gives $\Psi=0$ if $ns\ne\tau_2-1$, that is, if $\mu\ne0$. Then, with the Euler field $E_x$ of $\mathfrak t$,
$(\tau_2+3)\,\eta^{\mathfrak t}=L_{E_x}\eta^{\mathfrak t}=d\,\iota_{E_x}\eta^{\mathfrak t}+\iota_{E_x}d\eta^{\mathfrak t}=0$, as
$\iota_x\eta^{\mathfrak t}=0$. So all data vanish, and $\varphi=0$ by Lemma~\ref{lem:diag311}(c).
\end{proof}

\begin{theorem}[the column $(\tau_2,1,1,1)$ for $\nu=(3,1,1)$; computer-assisted]\label{thm:L1311col}
Let $n\ge3$, $\tau_2\ge1$, $\tau=(\tau_2,1,1,1)$ and $s\in\mathbb{C}$. If a nonzero $\varphi\in\mathrm{HW}_\tau$ passes the tests at $s$, then
$ns=\tau_2-1$, that is, $\mu=ns-d+4=0$.
\end{theorem}

\begin{proof}
Let $\mu\ne0$. For $n=3$ the pair data vanish by Corollary~\ref{cor:B5sum311}(d). Let $n\ge4$. If $s\notin\{0,1,2,\dots\}$, then $\xi\equiv0$ by
Corollary~\ref{cor:B5sum311}(c). If $s=m\in\{0,1,2,\dots\}$, then Lemma~\ref{lem:odd311} gives $d_y\xi_j=0$ for every $j$,
Lemma~\ref{lem:collapse311} gives $\xi=q^{2m}d_y\chi$ with $\partial_{\mathbf 1}\chi=0$, and Lemma~\ref{lem:even311} gives $d_y\chi=0$; so
$\xi\equiv0$. Hence the pair data of $(a,b)$ vanish (Lemma~\ref{lem:diag311}(a), (b)), and by relabelling those of every pair. Then the $3$-cycle
data vanish (Lemma~\ref{lem:cycle311}), and $\varphi=0$ by Lemma~\ref{lem:cartan311}.
\end{proof}

\begin{corollary}[computer-assisted]\label{cor:conjL1311col}
Conjecture~\ref{conj:L1311} holds on the column $\tau=(\tau_2,1,1,1)$, $\tau_2\ge1$, for every $n\ge4$, and the same statement holds for $n=3$.
\end{corollary}

\begin{proof}
Here $d=\tau_2+3$, so the $\mu=ns-d+4$ of Conjecture~\ref{conj:L1311} is $ns-\tau_2+1$; an eigenvector at $s$ is a nonzero $\varphi$ that passes
the tests at $s$. Apply Theorem~\ref{thm:L1311col}.
\end{proof}

\begin{corollary}[two-row types; computer-assisted]\label{cor:tworow311}
For every $n\ge3$, $K_{\lambda(3,1,1)}$ has no conjugation type $\kappa$ with $\kappa'=(N-j,j)$, $0\le j\le N/2$. Equivalently, no conjugation
type $\kappa$ of $K_{\lambda(3,1,1)}$ has $\tau=\kappa'+(1^5)$ of the form $(\tau_1,\tau_2,1,1,1)$, at any depth.
\end{corollary}

\begin{proof}
For $\kappa'=(N-j,j)$, $\tau=(N-j+1,j+1,1,1,1)$, so $\tau_2=j+1$, $d=\tau_2+3$, and the depth is $N-\ell(\kappa)=d-4=j$. If $\kappa$ occurs,
Theorem~\ref{thm:cornerdict}(b) gives a nonzero $f\in\mathrm{Pol}_\tau$ that passes $(T_{r,c})$ at every $P$ for the three live corners. By
Theorem~\ref{thm:cornerdict}(c), $f\mapsto\varphi_f:=f(I,\cdot,\dots,\cdot)$ is injective for every $n$, so $\varphi_f\ne0$, and
$f=\det(P_1)^n\varphi_f((P_1^{-1}P_2)_0,\dots)$, which is $f_s$ at $s=n$. And $\varphi_f\in\mathrm{HW}_\tau$ for every $n$, by the proof of
Theorem~\ref{thm:cornerdict}(c), which does not use $d\le n$: the invariance under $(g,g^{-T})$, $g\in\mathrm{SL}_n$, gives the invariance under
simultaneous conjugation, the homogeneity carries over, and the highest weight conditions $f(\dots,P_b+tP_a,\dots)=f$ give, for $a=1$, that
$\varphi_f$ depends only on the traceless parts, and, for $2\le a<b$, the conditions of $\mathrm{HW}_\tau$; only the bijection onto
$\mathrm{HW}_\tau$ needs $d\le n$, and it is not used. The tests at every $P$ include those at $P=(I,A)$, so, by the definition of an eigenvalue
in Subsection~\ref{subsec:firstlayer311} (for $s=n$ it is the test \eqref{eq:test311} at $P_1=I$), $s=n$ is an eigenvalue at $\tau$ with
eigenvector $\varphi_f$. But $\mu=n^2-d+4=\tau_1+4\ge5$, as $\tau_1=n^2-d\ge\tau_2\ge1$. So Theorem~\ref{thm:L1311col} gives $\varphi_f=0$, a
contradiction.
\end{proof}

\begin{remark}\label{rem:L1311col}
(1) Theorem~\ref{thm:L1311col} contains Theorem~\ref{thm:L1311}(a), (b) ($\tau_2=2,3$, $n\ge4$; there by the rows (R1) and (R3)) and extends them
to every $\tau_2\ge1$ and to $n=3$; Theorem~\ref{thm:L1311}(c), $\tau=(2,2,1,1)$, is not on the column.
(2) Against Theorem~\ref{thm:L311}(b) (depth at most $n-3$) and Proposition~\ref{prop:window311} (depth at most $5$, computer-assisted; at most $7$
for $n\ge10$), Corollary~\ref{cor:tworow311} adds, for $n\ge5$, the two-row types of depth at least $\max(n-2,6)$, which Remark~\ref{rem:L311}
leaves open. At $n=4$, $\lambda(3,1,1)=(4,3,3,1)$ and $K_{(4,3,3,1)}=0$ by the direct computation of Remark~\ref{rem:casimirscope}, so there it is
a second proof (with exact symbolic identities checked by computer) of a computed fact, as in Remark~\ref{rem:L1311}(4); at $n=3$ ($N=4$; on the column the depth is at most $2$) we claim nothing
new. It concerns the two-row types only: statement (iii) in the proof of Theorem~\ref{thm:F} remains open.
(3) The proof uses, at diagonal points, the tests of the pattern $\{a,a,b,b,c\}$, the pair-only row of $\{a,a,b,c,e\}$ and, for $n\ge5$, the row
$\sum_\pi w_\pi$ of five distinct indices. Independent computations, not used in the proof: the identity of Proposition~\ref{prop:B5row311} (also
symbolically at $n=4,5$) and the row $R_{ce}$ on random data for all the data functions ($n=4,5,6$; for $R_{ce}$, $n=5,6$); the system of the
rows of one pair (the rows $T(Q_1)$ for every spectator and $R_{ce}$ for every ordered pair) at random points modulo a prime, with kernel $0$ in
all $40$ cases with $\mu\ne0$ at $n=4$, $\tau_2=3,\dots,9$, in the $7$ cases with $\mu\ne0$ at $n=5$, $\tau_2=5,6$, and at $n=5$, $\tau_2=7$,
$s=0,1,2,7/5$; and a second program for the pencil of the three corners
on $\mathrm{HW}_{(\tau_2,1,1,1)}(n)$, $n=3,4$, $\tau_2=2,\dots,5$, which finds, modulo a prime, one root $s=(\tau_2-1)/n$ in each case, and kernel $0$
at the integers $s=0,\dots,3$ with $\mu\ne0$.
(4) Not covered: the first-layer weights $(\tau_2,\tau_3,\tau_4,1)$ with $\tau_3\ge2$ (among them Theorem~\ref{thm:L1311}(c)) and the deeper
layers. Not claimed: that $\mu=0$ occurs. No bound on $d(n)$ follows by itself.
\end{remark}

\section{Small $n$ and open problems}\label{sec:open}

We collect what our results give for small $n$, and the problems they leave open. Nothing in this section is used elsewhere.

\subsection{Small $n$}\label{subsec:smalln}
For $n\le4$ the values of $d(n)$ are known (Subsection~\ref{subsec:bounds}), and our methods add structure, not values. For $n=3$ the
whole space $C_6\cap B_3^{(6)}$ lies in the staircase block (Remark~\ref{rem:nthree}), and $U_{(3,2,1)}\ne0$
(Theorem~\ref{thm:staircase}): Kuzmin's bound $d(3)\ge6$ is seen in one block. For $n=4$ the hypotheses of Theorems~\ref{thm:E}
and~\ref{thm:F} ($k=3$) hold by $d(4)=10$, and $K_{B(4,2)}$ is a single copy of $(3,1^{10})$ (Remark~\ref{rem:Bwindowsmall}).

For $4\le n\le8$ the bounds are:
\[
\begin{array}{l|ccccc}
n&4&5&6&7&8\\\hline
n(n+1)/2\ \text{(Kuzmin)}&10&15&21&28&36\\
\text{upper bound before this paper}&10&21&36&49&64\\
n^2-2\ \text{(Theorem~\ref{thm:B})}&14&23&34&47&62\\
n^2-3\ \text{(if $U_{B(n,2)}=0$, Theorem~\ref{thm:E})}&13&22&33&46&61\\
n^2-S(n)\ \text{(Corollary~\ref{cor:samoilovquad})}&12&19&30&40&52\\
\text{its pair }(a,b)&(2,2)&(2,3)&(3,4)&(4,4)&(4,5)
\end{array}
\]
The row ``before this paper'' is $d(4)=10$, then $d(5)\le21$ (Higman's recursion), and Razmyslov's $n^2$ for $n\ge6$, where the
recursion gives only $43$, $87$, $175$. The rows $n^2-3$ and $n^2-S(n)$ are conditional: the first on $U_{B(n,2)}=0$ (which holds for $n=4,5$), the second on
$\operatorname{PIdeg}(M_{a,b}(\Lambda))\ge n^2-S(n)+1$ for the pair shown; the lower half of Samoilov's conjecture for that one algebra
implies this (Lemma~\ref{lem:reach}), and for $n=5$ the two are the same.

\emph{$n=5$.} Here $15\le d(5)\le21$, and both bounds are classical; Theorems~\ref{thm:A} and~\ref{thm:B} give only $24$ and $23$.
The block $B(5,2)$ is computed completely: $K_{B(5,2)}$ is a single copy of $(3,1^{19})$ (Theorem~\ref{thm:Bfive}), so at $n=5$ the
deep types of Remark~\ref{rem:Bremains} carry nothing; $U_{B(5,2)}=0$ itself is classical. To our knowledge, any bound below $21$ would be new. Two routes are visible.
First, $d(5)\le20$ follows from the finite list of Theorem~\ref{thm:F} for $k=4$ at $n=5$ (Remark~\ref{rem:kfour}; shapes of sizes $17$
to $21$). Second, $d(5)\le19$ follows from $\operatorname{PIdeg}(M_{2,3}(\Lambda))\ge20$, by Theorem~\ref{thm:transfertwo} with
$n=5$ and $(a,b)=(2,3)$: $S=(5-2)(5-3)=6$, the hypothesis is $\operatorname{PIdeg}\ge n^2-S+1=20$, and the conclusion is $d(5)\le n^2-S=19$;
this is Problem~\ref{prob:samoilov}(b) below.

\emph{$n=6$.} Here our bound is new: $21\le d(6)\le34$, while Razmyslov's bound is $36$ and Higman's recursion gives $43$. A positive answer
to Problem~\ref{prob:Bdeep} at $n=6$ gives $33$. By Higman's recursion $d(6)\le2d(5)+1$ (Subsection~\ref{subsec:bounds}), a bound $d(5)\le16$ would also give
$d(6)\le33$, and Kuzmin's conjecture for $n=5$ would give $d(6)\le31$; so the case $n=5$ matters for $n=6$.

\subsection{Open problems}\label{subsec:openproblems}

\begin{problem}\label{prob:Bdeep}
Let $n\ge6$ and $N=n^2-3$. Is $K_{B(n,2)}$ a single copy of $(3,1^{N-3})$? Weaker, and enough: is $U_{B(n,2)}=0$?
\end{problem}

Either answer, if positive, gives $d(n)\le n^2-3$ (Corollary~\ref{cor:Bdeep} and Theorem~\ref{thm:E}), new for every $n\ge6$; for example
$d(6)\le33$. The first question has a positive answer on every conjugation type of depth at most $n-1$ (Theorem~\ref{thm:Bdepth}), on every type with at most two columns (Corollary~\ref{cor:firstlayer}(b)), and
for $n=4$ and $n=5$ on all types (Remark~\ref{rem:Bwindowsmall}, Theorem~\ref{thm:Bfive}), and for $n=6$ on every type of depth at most $12$ and
every type $\kappa$ with $\kappa'_3\le4$ (Theorem~\ref{thm:Ksixsix}, computer-assisted; $33$ types remain); for $n=7$ on every type $\kappa$
with $\kappa'_3\le1$ (Corollary~\ref{cor:Kseven}, computer-assisted); and for $n=8$ no type $\kappa$ with $\kappa'=(61-a,a-1,1)$, $a=9,11,13$,
occurs (Corollary~\ref{cor:Pone}, computer-assisted); and, for every $n\ge4$, no type $\kappa$ with $\kappa'=(n^2-a-3,a-1,1)$ and $a\ge3$
occurs (Theorem~\ref{thm:Bdepth} for $a\le n-1$, Corollary~\ref{cor:steptwo} for odd and Corollary~\ref{cor:Peven} for even $a\ge n$); and, for every $n\ge4$, no type $\kappa$ with $\kappa'_3=2$ occurs (Corollary~\ref{cor:Lthree}). The types of $K_{B(n,2)}$ have at most three columns (Corollary~\ref{cor:casimir}(a)), so their
depth is at most $2N/3$; the window method reaches depth about $2n-3$ (Remark~\ref{rem:Bremains}). The corners of $B(n,2)$
are $(n-2,n)$, $(n-1,n-1)$ and $(n,n-2)$; so, by Corollary~\ref{cor:kemerblock} and $M_{k,l}(\Lambda)\cong M_{l,k}(\Lambda)$, the second
question asks whether $M_{n-3,n-1}(\Lambda)\oplus M_{n-2,n-2}(\Lambda)$ has no nonzero identity of degree at most $n^2-4$. A lower bound
$\operatorname{PIdeg}(M_{n-2,n-2}(\Lambda))\ge n^2-3$ for the second summand alone would give more, $d(n)\le n^2-4$
(Theorem~\ref{thm:transfertwo} with $a=b=n-2$).

In the language of Subsection~\ref{subsec:pencil}, the first question of Problem~\ref{prob:Bdeep} is the case $s=n$ of the following
conjecture on rectangles (Lemma~\ref{lem:rectangle}(iii) and Theorem~\ref{thm:pencil22}); the rectangles with a side at most $3$ are excluded, by
Proposition~\ref{prop:smallsides} and Theorem~\ref{thm:GK}.

\begin{conjecture}\label{conj:B}
Let $n,s\ge4$. For every $\tau\vdash ns$ with exactly three rows ($\tau_3\ge1$) other than $(ns-4,2,2)$, $\mathrm{K}_s(n)_\tau=0$.
\end{conjecture}

At $\tau=(ns-4,2,2)$ the space is a line (Theorem~\ref{thm:pencil22}). By Theorem~\ref{thm:duality} the conjecture is symmetric in $n$ and $s$,
and by computation it holds for $(n,s)=(4,4)$, $(4,5)$, $(5,4)$ and $(5,5)$ (Remark~\ref{rem:pencilcomp}(a)), and at $(6,6)$ for the types
with $\tau_1\ge22$ or $\tau_3\le5$ (Theorem~\ref{thm:Ksixsix}, computer-assisted), at $(n,s)=(7,7)$ for every $\tau=(47-a,a,2)$ with $a\ge3$
(Corollary~\ref{cor:Kseven}, computer-assisted), at $(8,8)$ for $\tau=(62-a,a,2)$ with $a=9,11,13$ (Corollary~\ref{cor:Pone},
computer-assisted), and at every $(n,n)$ with $n\ge4$ for $\tau=(n^2-a-2,a,2)$ with $n\le a\le(n^2-2)/2$
(Corollary~\ref{cor:steptwo} for odd $a$, Corollary~\ref{cor:Peven} for even $a$), and for $\tau=(n^2-a-3,a,3)$ with $3\le a\le(n^2-3)/2$ (Corollary~\ref{cor:Lthree}). The condition $\tau_3\ge1$ is needed:
for $\tau_3=0$, $\mathrm{K}_s(n)_\tau=\mathrm{R}_s(n)_\tau$, which contains $\det(P_1)^s$ for $\tau=(ns)$. For $\tau_3=1$ the conjecture holds,
and more: $\mathrm{K}_s(n)_\tau=0$ for all $n\ge3$, $s\ge1$ and $\tau_3=1$ (Corollary~\ref{cor:firstlayer}(a)).
For $\tau=(ns-5,3,2)$ it holds as well (Corollary~\ref{cor:secondlayer}).

For $\tau_3=2$, Theorem~\ref{thm:secondlayer} and the computations of Remark~\ref{rem:secondlayer}(4) suggest the following (for $b=1$
the only possible eigenvalue is $(d-2)/n$, by Theorem~\ref{thm:firstlayer}).

\begin{conjecture}\label{conj:L2}
Let $n\ge4$ and $a\ge3$. Every eigenvalue $\kappa$ of the pencil $\kappa\mathcal{Z}-\mathcal{J}$ on $\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$ satisfies
$n\kappa-a\in\{0,3\}$ or $\kappa\in\{2,-2\}$.
\end{conjecture}

For $a=3$ this is Theorem~\ref{thm:secondlayer}. For $a=4$ (all but finitely many $n$), $a=5$ ($n=11,12$) and $a=6$ ($n=13$) it holds by
computation, which gives an upper bound on the spectrum (Remark~\ref{rem:secondlayer}(4)). For every $a\ge3$ and every $n\ge a+6$ it holds, by
hand (Theorem~\ref{thm:Ltwostable}); at $s=n$ this range is depth at most $n-6$, inside Theorem~\ref{thm:Bdepth}, so it gives no new bound on $d(n)$.
At $\kappa=s=n\ge4$, $n\kappa-a\in\{0,3\}$
would give $\tau_1=n^2-a-2\in\{-2,1\}<\tau_2=a$, and the eigenvalue $n$ is not $\pm2$; so, by Corollary~\ref{cor:pencil}(b) and Lemma~\ref{lem:rectangle}(ii), (iii),
Conjecture~\ref{conj:L2} implies $\mathrm{K}_n(n)_{(n^2-a-2,a,2)}=0$ for every $a\ge3$, and then, with Theorem~\ref{thm:pencil22} and
Corollary~\ref{cor:firstlayer}(b), every conjugation type $\kappa$ of $K_{B(n,2)}$ with $\kappa'_3\le1$ is $(3,1^{N-3})$.
At the $18$ pairs $(n,a)$ of Theorem~\ref{thm:Pone} ($a$ odd, $4\le n\le8$, $n\le a$) the statement ``$\kappa=n$ is not an eigenvalue'' is
proved without the conjecture (computer-assisted), so $\mathrm{K}_n(n)_{(n^2-a-2,a,2)}=0$ there (Corollary~\ref{cor:Pone}); and for every $n\ge4$ and
every dominant $a\ge n$ that statement follows from step~(2) of its proof alone (Corollary~\ref{cor:Lfive}). Step~(2) holds for every odd
dominant $a$ (Theorem~\ref{thm:steptwo}), so for every $n\ge4$ and every odd dominant $a\ge n$ the statement holds and
$\mathrm{K}_n(n)_{(n^2-a-2,a,2)}=0$ (Corollary~\ref{cor:steptwo}). For even dominant $a$ step~(2) fails, but one more row, a triangle of
order-one rows on the stable line, takes its place (Theorems~\ref{thm:evenEV} and~\ref{thm:triangle}); so the statement holds and
$\mathrm{K}_n(n)_{(n^2-a-2,a,2)}=0$ for every $n\ge4$ and every dominant $a\ge n$ of either parity, and every type $\kappa$ of $K_{B(n,2)}$ with
$\kappa'_3\le1$ is $(3,1^{N-3})$ (Corollary~\ref{cor:Peven}). So the consequence of Conjecture~\ref{conj:L2} noted above now holds at every $n\ge4$ without the conjecture. At $n=7$ it was
first shown with a computer, also in the pencil form for $3\le a\le23$ (Theorem~\ref{thm:Kseven} and Corollary~\ref{cor:Kseven}).

The value $n\kappa-a=3$ occurs for every $a\ge3$ and $n\ge a+2$ (Corollary~\ref{cor:LW1}), and for $a=3$ and every $n\ge4$ (Corollary~\ref{cor:LWthree}), with an eigenvector obtained by lowering the line of Theorem~\ref{thm:pencil22}. The value $n\kappa-a=0$ occurs for every $a\ge3$ and $n\ge a+2$, and for $a=3$ and every $n\ge4$ (Theorem~\ref{thm:thetaall}, Corollary~\ref{cor:thetathree}); Corollary~\ref{cor:Lvalues} lists where each value is known to occur, and Corollary~\ref{cor:Bzinj}(b) bounds the number of eigenvalues by $\dim\mathcal{F}^{\mathcal{E}}_{(a,2)}(n)$. For $a\ge3$ and $n\ge a+2$ the eigenspace of $n\kappa-a=0$ has dimension at least the number of partitions of $a$ into parts $\ge2$ (Theorem~\ref{thm:thetamult}). By Corollary~\ref{cor:linkred}, Conjecture~\ref{conj:L2} follows, by induction on $a$,
from the principle (P1) of Subsection~\ref{subsec:link}: every eigenvector at $\kappa\ne\pm2$ lies in the $\mathfrak{gl}_3$-module generated by
passing highest weight vectors of higher weight. (P1) is stronger than Conjecture~\ref{conj:L2}; it implies that every eigenvalue has
$n\kappa\in\mathbb{Z}$, as does Conjecture~\ref{conj:L2} (Remark~\ref{rem:linkP1}).

\begin{problem}\label{prob:kthree}
Let $n\ge6$. Do statements (ii) and (iii) in the proof of Theorem~\ref{thm:F} hold?
\end{problem}

With Problem~\ref{prob:Bdeep} they give $d(n)\le n^2-4$ (Theorem~\ref{thm:F}, $k=3$); for $n=5$ they are open too, and they would follow
from $d(5)\le20$ and $d(5)\le19$, respectively. For (iii), $U_{\lambda(3,1,1)}=0$, Section~\ref{sec:L311} leaves only the conjugation types of depth at
least $\max(n-2,6)$ (Remark~\ref{rem:L311}) whose conjugate has at least three rows (Corollary~\ref{cor:tworow311}; computer-assisted). Unlike for $B(n,2)$, every stable window $\mathcal{Y}_m((3,1,1))$ is zero (Theorem~\ref{thm:L311}(a)), so
no element of $K_{\lambda(3,1,1)}$ is known, and we ask whether the stronger statement $K_{\lambda(3,1,1)}=0$ holds for all
$n\ge5$. If the
depths of the types of $K_{\lambda(3,1,1)}$ are bounded by a constant $J$, then Theorem~\ref{thm:L311}(b) gives $K_{\lambda(3,1,1)}=0$ for
$n\ge\max(5,J+3)$. Statement (ii) is a kernel statement for the conjugate pair $\lambda(3,1)$, $\lambda(2,1,1)$ (Lemma~\ref{lem:paircrit}). Its tests are
the live corners of $(2,1,1)$ (Theorem~\ref{thm:cornerdictall}), and for $n\ge6$ the types of six weights of the first layer do not occur in
$K_{\lambda(3,1)}$ (Theorem~\ref{thm:L31}), and for $n\ge4$ neither do the two-row types $\kappa'=(N-j,j)$, $1\le j\le n-3$
(Corollary~\ref{cor:B31}), nor, for every $n\ge3$, any two-row type at any depth (Corollary~\ref{cor:tworow31}), nor any type of
depth at most $4$ for $n\ge7$, at most $5$ for $n\ge8$, at most $6$ for $n\ge9$ (Corollaries~\ref{cor:tworow31} and~\ref{cor:shallow31};
computer-assisted); the rest of (ii) is open.

\begin{problem}\label{prob:samoilov}
(a) Is $\operatorname{PIdeg}(M_{2,2}(\Lambda))=14$? (b) Is $\operatorname{PIdeg}(M_{2,3}(\Lambda))=20$?
\end{problem}

Both are cases of the open lower half of Samoilov's conjecture: (a) is the first square after $M_{1,1}(\Lambda)$
(Proposition~\ref{prop:PIresults}(b)), and squares govern Theorem~\ref{thm:H}(a) (Corollary~\ref{cor:gamma}); (b) gives $d(5)\le19$
(Subsection~\ref{subsec:smalln}). In both cases Lemma~\ref{lem:knidentity} gives an identity of the conjectured degree ($k_5$ and $k_6$), so
only the lower bounds are open; Proposition~\ref{prop:PIresults}(d) gives $9$ and $15$. An identity of degree $m$ gives
identities of every larger degree, so by Corollary~\ref{cor:PIdeg} each question is one finite statement: (a) says
$C_{14}\cap\bigoplus_{\mu\vdash14,\ \mu\supseteq(3,3,3)}I_\mu=0$, and (b) says $C_{20}\cap\bigoplus_{\mu\vdash20,\ \mu\supseteq(4,4,4,3)}I_\mu=0$
($(3,3,3)=\Xi_{2,2}$ and $(4,4,4,3)=\Xi_{2,3}$). Through Theorem~\ref{thm:transfertwo}, (a) gives only $d(4)\le12$ ($n=4$, $a=b=2$: $S=4$, and $n^2-S+1=13\le14$; for
$n=5$ the pair $(2,2)$ would need $\operatorname{PIdeg}\ge17>14$).
Theorem~\ref{thm:samoilov22} (Subsection~\ref{subsec:computed}; computer-assisted) answers (a): the conjectured value holds at $(2,2)$.

The last problem is a conjecture about single blocks. For a self-conjugate $\lambda$ let $h(\lambda)=(h_{11},\dots,h_{dd})$ be its
diagonal hook lengths, as in Frobenius' theorem in Section~\ref{sec:B}; here $d$ is the size of the Durfee square, the $h_{ii}$ are
distinct odd numbers, and $h_{ii}=2(\lambda_i-i)+1$.

\begin{conjecture}\label{conj:D}
Let $\lambda=\lambda'$. Then $U_\lambda\ne0$ if and only if $h_{ii}-h_{i+1,i+1}\ge4$ for $1\le i<d$; equivalently, if and only if
$\lambda_1>\lambda_2>\dots>\lambda_d$.
\end{conjecture}

The two forms agree since $h_{ii}-h_{i+1,i+1}=2(\lambda_i-\lambda_{i+1})+2$. Call such a $\lambda$ a \emph{gap shape}.

\begin{remark}[what Conjecture~\ref{conj:D} would give]\label{rem:conjD}
A gap shape $\lambda$ inside the $n\times n$ box has $|\lambda|\le n(n+1)/2$, with equality only for $\mathrm{St}_n$. Indeed
$h_{11}\le2n-1$, so $h_{ii}\le2n+3-4i$; the diagonal hooks partition the cells of $\lambda$, so $|\lambda|=\sum_ih_{ii}$ is at most the sum
of the positive numbers $2n+3-4i$, which are the diagonal hook lengths of $\mathrm{St}_n$; and equality forces $h(\lambda)=h(\mathrm{St}_n)$,
hence $\lambda=\mathrm{St}_n$. So Conjecture~\ref{conj:D} implies $U_\lambda=0$ for every shape $\lambda$ inside the box with
$|\lambda|>n(n+1)/2$ (for $\lambda\ne\lambda'$ this holds anyway, by Proposition~\ref{prop:signtwist}): Kuzmin's conjecture block by block. It does not give $d(n)$, since Formanek's criterion is joint
(Proposition~\ref{prop:criterion}); but it implies the hypothesis of Theorem~\ref{thm:E} for $n\ge4$ and statement (iii) in the proof of
Theorem~\ref{thm:F} for $n\ge4$ (neither shape is a gap shape, as each has two equal rows inside its Durfee square, and both have more than
$n(n+1)/2$ cells), though not the kernel statement (ii).

It agrees with every block result of this paper. A self-conjugate rectangle is a square $(m^m)$; for $m\ge2$ it has equal rows and
$U=0$ (Remark~\ref{rem:rectangles}), and $U_{(1)}=C_1\ne0$. A self-conjugate shape with two
corners is a hook ($d=1$) or $((u+v)^u,u^v)$ with $u\ge2$, which has $\lambda_1=\lambda_2$ (Theorem~\ref{thm:D}). The shapes $A_k$ have
$h=(2k+1,1)$ (Theorem~\ref{thm:Dthree}), and the staircases have all gaps equal to $4$ (Theorem~\ref{thm:staircase}): they are the extreme
gap shapes. Of the $27$ self-conjugate partitions of $N\le15$, these results and $d(4)=10$ decide $22$, all as the conjecture
predicts; the other five are open: $(5,3,2,1,1)$, $(6,3,2,1^3)$ and $(5,4,2,2,1)$, predicted $U\ne0$, and $(5,3,3,1,1)$ and $(6,3,3,1^3)$,
predicted $U=0$.

In the language of Section~\ref{sec:PI}: for $a\le b$, the smallest gap shape containing $\Xi_{a,b}$ has size $(a+1)(2b+1)$.
Indeed a gap shape $\mu\supseteq\Xi_{a,b}$ has $d\ge a+1$ and $\mu_{a+1}\ge b+1$, so $\mu_i\ge a+b+2-i$ and
$h_{ii}\ge2(a+b+2-2i)+1$ for $i\le a+1$, and these $a+1$ hooks sum to $(a+1)(2b+1)$; the shape with exactly these diagonal hooks contains
$\Xi_{a,b}$ (it is $\mathrm{St}_{a+b+1}$ when $b-a\le1$). So, by Corollary~\ref{cor:PIdeg}, Conjecture~\ref{conj:D} predicts an identity of
$M_{a,b}(\Lambda)$ of degree $(a+1)(2b+1)-1$, which is Samoilov's theorem. The lower half of Samoilov's conjecture is a joint statement
over all $\mu\supseteq\Xi_{a,b}$ and does not follow from Conjecture~\ref{conj:D}.
\end{remark}

For each fixed $k$, the reduction of Theorem~\ref{thm:F} (Corollary~\ref{cor:program} for $k>5$) leads to finitely many patterns, but
their number grows fast with $k$
(Remark~\ref{rem:table}), and no one-shape argument passes $k=S(n)-1$ (Corollary~\ref{cor:ceiling}). A saving that grows with $n$
therefore needs statements that are uniform in the shape. Conjecture~\ref{conj:D} is one such statement for single blocks, and Samoilov's
conjecture, through Theorem~\ref{thm:H}, is another for one algebra at a time.

\subsection{Two computed cases}\label{subsec:computed}
This subsection proves Conjecture~\ref{conj:B} at $(n,s)=(6,6)$ for $74$ of its $107$ types (Theorem~\ref{thm:Ksixsix}) and answers
Problem~\ref{prob:samoilov}(a) (Theorem~\ref{thm:samoilov22}); both proofs are computer-assisted.

The method of Theorem~\ref{thm:Ksixsix} treats one $\mathrm{GL}_3$-weight space at a time.
Let $\mathrm{Inv}_s(n)$ be the space of the $\mathrm{SL}_n\times\mathrm{SL}_n$-invariant polynomials on $M_n^3$ of total degree $ns$ (with
$\mathrm{GL}_3$ acting as in Subsection~\ref{subsec:matrixpair}), $\mathrm{Inv}^{\mathrm{S}}_s(n)$ its subspace cut out by (S1) and (S2), and, for
partitions $\tau,\tau_0$ with at most three rows, $\mathrm{Kos}(\tau,\tau_0)$ the Kostka number, the multiplicity of the weight $\tau_0$ in the
$\mathrm{GL}_3$-module $V_\tau$; it is positive if and only if $\tau$ dominates $\tau_0$, $\tau\trianglerighteq\tau_0$.

\begin{lemma}[weight spaces]\label{lem:WS}
$\mathrm{Inv}^{\mathrm{S}}_s(n)$ is a $\mathrm{GL}_3$-submodule of $\mathrm{Inv}_s(n)$, and for every weight $\tau_0$,
\[
\dim\mathrm{Inv}^{\mathrm{S}}_s(n)_{\tau_0}=\sum_\tau\dim\mathrm{K}_s(n)_\tau\cdot\mathrm{Kos}(\tau,\tau_0),
\]
the sum over the partitions $\tau$ of $ns$ with at most three rows.
\end{lemma}

\begin{proof}
(a) $\Omega_uf(P)=\sum_{\sigma\in S_3}\operatorname{sgn}(\sigma)\,D^3f(P)[uy_{\sigma(1)}^T\otimes e_1,uy_{\sigma(2)}^T\otimes e_2,uy_{\sigma(3)}^T\otimes e_3]$, where $D^3f(P)$ is
the third derivative (a symmetric trilinear form) and $X\otimes e_a$ puts $X$ in slot $a$. (b) Put $F(y_1,y_2,y_3;v_1,v_2,v_3):=D^3f(P)[uy_1^T\otimes v_1,
uy_2^T\otimes v_2,uy_3^T\otimes v_3]$ for row vectors $v_a\in\mathbb{C}^3$; here, for $v=(\nu_1,\nu_2,\nu_3)$,
$X\otimes v:=(\nu_1X,\nu_2X,\nu_3X)$. $F$ is trilinear in
$(v_1,v_2,v_3)$ and invariant under permuting the pairs $(y_a,v_a)$, as $D^3f(P)$ is symmetric. So $\operatorname{Alt}_yF(y;v):=\sum_\sigma\operatorname{sgn}(\sigma)
F(y_{\sigma(1)},y_{\sigma(2)},y_{\sigma(3)};v_1,v_2,v_3)$ satisfies $\operatorname{Alt}_yF(y;v_{\pi(1)},v_{\pi(2)},v_{\pi(3)})=\operatorname{sgn}(\pi)\operatorname{Alt}_yF(y;v)$:
it is an alternating trilinear form in $(v_1,v_2,v_3)$, so $\operatorname{Alt}_yF(y;e_1g,e_2g,e_3g)=\det(g)\operatorname{Alt}_yF(y;e_1,e_2,e_3)$.
(c) $\mathrm{Inv}_s(n)$ is $\mathrm{GL}_3$-stable (the action commutes with $\mathrm{SL}_n\times\mathrm{SL}_n$ and keeps the total degree), and
\[
D^3(g.f)(P)[X_a\otimes e_a]=D^3f(Pg)[X_a\otimes e_ag];
\]
by (b), $\Omega_u(g.f)(P)=\det(g)\,\Omega_uf(Pg)$, and the same holds for (S2) with the
updates $y_au^T$ (only the trilinearity and the pair symmetry are used). So $\mathrm{Inv}^{\mathrm{S}}_s(n)$ is a $\mathrm{GL}_3$-submodule; this is
the classical identity behind the Cayley $\Omega$-process (compare Lemma~\ref{lem:Vmodule}(c), its Lie algebra form for (S1) on
$\mathcal{V}_s$). (d) $\mathrm{GL}_3$ is reductive, so $\mathrm{Inv}^{\mathrm{S}}_s(n)=\bigoplus_\tau M_\tau\otimes V_\tau$ with $M_\tau$ the highest weight
vectors of weight $\tau$ in $\mathrm{Inv}^{\mathrm{S}}_s(n)$, that is $\mathrm{K}_s(n)_\tau$; take the weight space $\tau_0$. (The tests are linear
conditions with rational coefficients, so the dimensions over $\mathbb{Q}$ and $\mathbb{C}$ agree.)
\end{proof}

If $\tau_3=0$, then $\mathrm{K}_s(n)_\tau$ is all of $\mathrm{R}_s(n)_\tau$ by Lemma~\ref{lem:rectangle}(iii), and its dimension is
$g((s^n),(s^n),\tau)$ by Lemma~\ref{lem:rectangle}(i). Also
$\dim\mathrm{K}_s(n)_{(ns-4,2,2)}=1$ for $n\ge3$ and $s\ge4$ (Theorem~\ref{thm:pencil22}), and $\mathrm{Kos}((ns-4,2,2),\tau_0)$ is $1$ if
$\tau_0\trianglelefteq(ns-4,2,2)$ and $0$ otherwise (in a semistandard tableau of this shape row $3$ is $(3,3)$ and row $2$ is $(2,2)$). So,
with $T(\tau_0):=\sum_{\tau_3=0}g((s^n),(s^n),\tau)\,\mathrm{Kos}(\tau,\tau_0)$ (the two-row part),
\begin{equation}\label{eq:WSlower}
\dim\mathrm{Inv}^{\mathrm{S}}_s(n)_{\tau_0}\ge T(\tau_0)+\mathrm{Kos}((ns-4,2,2),\tau_0),
\end{equation}
with equality if and only if $\mathrm{K}_s(n)_\tau=0$ for every three-row $\tau\trianglerighteq\tau_0$ other than $(ns-4,2,2)$.

\begin{theorem}[computer-assisted]\label{thm:Ksixsix}
Let $n=s=6$. For every $\tau\vdash36$ with exactly three rows, $\tau\ne(32,2,2)$, and $\tau_1\ge22$ or $\tau_3\le5$, $\mathrm{K}_6(6)_\tau=0$ ($74$
types; at $(32,2,2)$ the space is a line, Theorem~\ref{thm:pencil22}). Equivalently (Lemma~\ref{lem:rectangle}(iii), Theorem~\ref{thm:matrixpair}),
among the conjugation types $\kappa$ of $K_{B(6,2)}$ with $\tau=\kappa'+(1,1,1)$ satisfying $\tau_1\ge22$ (depth at most $12$) or $\tau_3\le5$
($\kappa'_3\le4$), only $(3,1^{30})$ occurs, once.
\end{theorem}

\begin{proof}
For three-row $\tau\vdash36$: $\tau\trianglerighteq(22,7,7)$ if and only if $\tau_1\ge22$ (then $\tau_3\le7$, so $\tau_1+\tau_2\ge29$), and
$\tau\trianglerighteq(16,15,5)$ if and only if $\tau_3\le5$ ($\tau_1+\tau_2\ge31$ forces $\tau_1\ge16$). At these two weights the computed upper bound
below equals the lower bound \eqref{eq:WSlower}, so Lemma~\ref{lem:WS} gives the claim:
\begin{center}
\begin{tabular}{cccccc}
$\tau_0$ & $\dim\mathrm{Inv}_6(6)_{\tau_0}$ & $T(\tau_0)$ & $\mathrm{Kos}((32,2,2),\tau_0)$ & lower bound & computed\\\hline
$(22,7,7)$ & $4796$ & $212$ & $1$ & $213$ & $213$\\
$(16,16,4)$ & $4320$ & $271$ & $1$ & $272$ & $272$\\
$(16,15,5)$ & $9209$ & $317$ & $1$ & $318$ & $318$
\end{tabular}
\end{center}
(the weight $(16,16,4)$, which settles $\tau_3\le4$, is a second certificate for the $20$ types with $\tau_1\le21$, $\tau_3\le4$).
\emph{The computed upper bound.} The program draws $nb=D+12$ determinantal invariants ($D$ the rank below)
$g_T(P)=[z^{\tau_0}]\det(\sum_az_aT_a\otimes P_a)$, $T_a\in M_6(\mathbb{Z})$, $T_1=I$; each $g_T$ has integer coefficients and lies in $\mathrm{Inv}_6(6)_{\tau_0}$. Their evaluation matrix at random
points has rank $D$ modulo $p=999983$, so $\dim\mathrm{Inv}_6(6)_{\tau_0}\ge D$; $D$ equals $\dim\mathrm{Inv}_6(6)_{\tau_0}$ as computed in two
independent ways ($\sum_\tau g\,\mathrm{Kos}$ with Kronecker coefficients by characters, and a character-free count by Littlewood--Richardson
coefficients), so the $g_T$ span the weight space over $\mathbb{Q}$ and their relation space has dimension $nb-D=12$. The rows are the tests (S1),
(S2) at integer base points $P=(I,A,B)$ with integer $u$, $y$; the program uses $f(P)=\det(P_1)^sf(I,P_1^{-1}P_2,P_1^{-1}P_3)$, true for every
$f\in\mathrm{Inv}_s(n)$, and an exp-trace formula whose denominators are prime to $p$, so each row is the reduction modulo $p$ of a true integer linear
condition on the coefficients $c$ whenever $\sum_ic_ig_{T_i}\in\mathrm{Inv}^{\mathrm{S}}_6(6)$. So the nullity of the row matrix modulo $p$ is at
least $\dim\mathrm{Inv}^{\mathrm{S}}_6(6)_{\tau_0}+nb-D$, and the computed value, the nullity minus $nb-D$, is an upper bound. One prime suffices,
as the two bounds are equal. $T(\tau_0)$ is computed by Littlewood--Richardson without characters: $g((6^6),(6^6),(36-k,k))$ is given by
Proposition~\ref{prop:tworow}, and the two-row Kostka numbers are counted by hand.
\end{proof}

\begin{remark}\label{rem:Ksixsix}
(1) The paper had $23$ of these $75$ types before: depth at most $n-1=5$ ($\tau_1\ge29$, $12$ types, Theorem~\ref{thm:Bdepth}) and $\tau_3=1$ ($17$
types, Corollary~\ref{cor:firstlayer}), $6$ in both; $52$ are new. The method comes from the certificate at $n=5$ (one weight $(9,8,8)$, the tests
at points with $P_1=I+t_1uy^T$; Remark~\ref{rem:Bfivechecks}(c), Remark~\ref{rem:pencilcomp}(a)); new are Lemma~\ref{lem:WS} as a written proof of the
$\mathrm{GL}_3$-stability and the use of non-balanced weights with the lower bound \eqref{eq:WSlower}.
(2) Controls. In every $n=6$ run the computed value equals the proved lower bound, consistent with the rows vanishing on the known part of the
weight space; at $n=s=3$, $\tau_0=(3,3,3)$, the method gives $10=8+1+1$, above the value $9=8+1$ of the two-row part and the type $(3,1,1,1)$
alone; $10$ is the known answer (the types $(3,1,1,1)$ and $(3,3)$, each once: Remark~\ref{rem:Bwindowsmall}, Theorem~\ref{thm:GK}); at $n=4$ and $n=5$ it gives the known answers $30=29+1$
and $122=121+1$. A second program (the tests (S1) from the definition at $s=n=6$, exact modulo a prime, with spanning certified by the dimension by
characters) settles $68$ of the $75$ types independently; the types $(16,16,4)$, $(17,15,4)$, $(18,14,4)$, $(16,15,5)$, $(17,14,5)$, $(18,13,5)$,
$(19,12,5)$ rest on the first program alone.
(3) Open: the $33$ types with $\tau_1\le21$ and $\tau_3\ge6$, all with $g((6^6),(6^6),\tau)>0$ (from $(12,12,12)$, $g=58$, to $(16,12,8)$,
$g=985$). On the route of Problem~\ref{prob:Bdeep}, $d(6)\le33$ follows once they are excluded (or once $U_{B(6,2)}=0$); Theorem~\ref{thm:Ksixsix}
gives no bound on $d(6)$ by itself.
\end{remark}

\begin{theorem}[computer-assisted]\label{thm:samoilov22}
Let $F$ be a field of characteristic $0$. Then $\operatorname{PIdeg}(M_{2,2}(\Lambda))=14$.
\end{theorem}

\begin{proof}
($\le$) Lemma~\ref{lem:knidentity} with $n=5$ ($k+l=4\le n-1$): $k_5(x,y)=\sum_\pi\operatorname{sgn}(\pi)\,x^{\pi(0)}yx^{\pi(1)}y\cdots yx^{\pi(4)}$ is an
identity of $M_{2,2}(\Lambda)$ of degree $0+1+2+3+4=10$ in $x$ and $4$ in $y$; it is nonzero, as distinct $\pi$ give distinct words.
($\ge$) Corollary~\ref{cor:PIdeg} with the single pair $(2,2)$, $\Xi_{2,2}=(3,3,3)$, gives $\operatorname{PIdeg}(M_{2,2}(\Lambda))=
\min\{N:C_N\cap\bigoplus_{\mu\vdash N,\ \mu\supseteq(3,3,3)}I_\mu\ne0\}-1$. If this intersection were nonzero for some $N\le14$, there would be an
identity of degree $N-1\le13$, and multiplying by new letters one of degree exactly $13$ (as in the proof of Corollary~\ref{cor:PIdeg}); so the
intersection would be nonzero at $N=14$, against Proposition~\ref{prop:Cfourteen}. $C_N$ and the $I_\mu$ are defined over $\mathbb{Q}$ (the central
idempotents have rational coefficients), so the dimension of the intersection is the same for every field of characteristic $0$.
\end{proof}

\begin{proposition}[computer-assisted]\label{prop:Cfourteen}
Over $\mathbb{Q}$, $C_{14}\cap\bigoplus_{\mu\vdash14,\ \mu\supseteq(3,3,3)}I_\mu=0$.
\end{proposition}

\begin{proof}
We work over $\mathbb{Q}\subset\mathbb{R}$. Put $N=14$, $m=13$, let $S_m=\operatorname{Sym}([13])$ (it fixes the extra letter $14$) and fix the
$N$-cycle $c=(14\;1\;2\;\cdots\;13)$. $S_m$ acts on the $N$-cycles by conjugation; the centralizer of $c$ in
$S_N$ is $\langle c\rangle$ and $\langle c\rangle\cap S_m=1$, so the action is free, and as $13!$ is the number of $14$-cycles it is transitive. So
$\sigma\mapsto\sigma c\sigma^{-1}$ identifies $\mathbb{Q}[S_m]$ with $C_N$. For $S:=\{\mu\vdash14:\mu\supseteq(3,3,3)\}$ the central idempotent
$e_S=\sum_{\mu\in S}(f^\mu/N!)\chi^\mu$ is real, so multiplication by $e_S$ is the orthogonal projection $P_S$ onto $\bigoplus_SI_\mu$ (the
permutations orthonormal). Let $Q$ be the orthogonal projection onto $C_N$. For $v\in C_N$, $v\in\operatorname{Im}P_S$ if and only if
$QP_SQv=v$ (if $QP_SQv=v$, then $\langle P_Sv,v\rangle=|v|^2$ and $|P_Sv|\le|v|$ force $P_Sv=v$). Under the identification, $QP_SQ$ is right
multiplication by $h=\sum_\pi h(\pi)\pi$, $h(\pi):=e_S(c^{-1}\pi c\pi^{-1})$ ($\pi\in S_m$), and $h(\pi^{-1})=h(\pi)$, as $e_S$ is a class function with
$e_S(g)=e_S(g^{-1})$. By the Fourier transform on $S_m$,
\[
\dim\Bigl(C_N\cap\bigoplus_{\mu\in S}I_\mu\Bigr)=\sum_{\alpha\vdash13}f^\alpha\dim\ker(\rho_\alpha(h)-I).
\]
$x:=N!\,h$ has the integer values $x(\pi)=\sum_{\mu\in S}f^\mu\chi^\mu(c^{-1}\pi c\pi^{-1})$, and $\ker(\rho_\alpha(h)-I)=\ker(\rho_\alpha(x)-14!\cdot I)$. So
the proposition says that the $101$ matrices $\rho_\alpha(x)-14!\cdot I$, $\alpha\vdash13$ (of size $f^\alpha\le21450$), are nonsingular. This is an
exact computation modulo the prime $p=999983$: the Fourier transform of $x$ on $S_{13}$ by the coset recursion $S_k=\bigsqcup_ic_iS_{k-1}$ in Young's
seminormal form, and the rank of each matrix by exact elimination; all $101$ nullities are $0$. In Young's seminormal form the entries are $1/r$,
$1$ and $1-1/r^2$ with $|r|\le12<p$ (axial distances), so every $\rho_\alpha(\pi)$ has entries in $\mathbb{Z}[1/12!]\subseteq\mathbb{Z}_{(p)}$; $x$ is
integral, so $\det(\rho_\alpha(x)-14!\cdot I)\in\mathbb{Z}_{(p)}$ reduces to the determinant modulo $p$, and a nonzero determinant modulo $p$ is
nonzero over $\mathbb{Q}$. The arithmetic is exact: every intermediate value is an integer below $2^{53}$.
\end{proof}

\begin{remark}\label{rem:samoilov22}
(1) Two checks by hand. For $\alpha=(13)$, $\pi\mapsto\pi c\pi^{-1}$ is a bijection onto the $14$-cycles and their class sum is central, so
$\sum_\pi x(\pi)=13!\sum_{\mu\in S}\chi^\mu(c)^2=0$, as $\chi^\mu$ vanishes on an $N$-cycle unless $\mu$ is a hook; so $\rho_{(13)}(x)=0\ne14!$.
Likewise, on each coset $\{\sigma\in S_{13}:\sigma(13)=j\}$, $j\in[13]$, the sum of $x$ is $0$ (with $c$ as in the proof of
Proposition~\ref{prop:Cfourteen}): there $\sigma c\sigma^{-1}=(j\,N)e$ with $e$ running over the
$13$-cycles of $\operatorname{Sym}([14]\setminus\{j\})$, whose class sum acts on each $S^\nu$, $\nu=\mu$ minus a corner $\supseteq(3,3,2)$, by $0$ (no
such $\nu$ is a hook). The stored data of the computation have these $13$ values.

(2) Computations, not used in the proof. A full rerun at the second prime $999979$, with the same program and a new store, gives all $101$
nullities $0$. The traces $\operatorname{tr}\rho_\alpha(x)$ of all $101$ components built from the stored data of the main run agree modulo
$999983$ with exact traces computed independently from the class sums of $x$ and the characters ($97$ of them are nonzero); $\rho_\alpha(h)$ is
positive semidefinite with spectrum in $[0,1]$ in the orthogonal form, and every exact trace lies in $[0,f^\alpha\cdot14!]$. The program reproduces
the known nonzero cases at smaller $N$: $315$ for $\mu\supseteq(2,2)$, $N=7$ ($M_{1,1}(\Lambda)$, PI degree $5$) and $4614$ for $\mu\supseteq(3,3,2)$,
$N=10$ (the dimension of the degree-$9$ identities of $M_{1,2}(\Lambda)$ in \cite{Vi11}); earlier programs give $0$ for $\mu\supseteq(3,3,3)$ at
$N=9,\dots,13$.

(3) Before Theorem~\ref{thm:samoilov22}, Proposition~\ref{prop:PIresults}(d) gave $\operatorname{PIdeg}(M_{2,2}(\Lambda))\ge9$, which already follows from Vishne's theorem that $M_{1,2}(\Lambda)$, a corner subalgebra of $M_{2,2}(\Lambda)$, has no identity of degree $8$ \cite{Vi02}; Popov's
unpublished step $\operatorname{PIdeg}(M_{k+1,l}(\Lambda))\ge\operatorname{PIdeg}(M_{k,l}(\Lambda))+3$, reported in \cite{Vi11}, would give $12$. The
other known cases of the lower half of Samoilov's conjecture with $1\le k\le l$ are $(1,1)$ and $(1,2)$ (the true values $5$ and $9$ after
Proposition~\ref{prop:PIresults}). Not claimed: any other $(k,l)$ (for example $(1,3)$, value $13$, stays open), the general lower half, and any
new bound on $d(n)$: through Theorem~\ref{thm:transfertwo} the theorem gives only $d(4)\le12$, and $d(4)=10$ is known.
\end{remark}

\appendix
\section{The re-check of $d(4)\le10$}\label{app:dfour}
This appendix describes the computation quoted in the introduction. By (F0) and (F1), $d(n)\le m$ if and only if the
elements $a\cdot L(v_1,\dots,v_n)\cdot b$ of (F1) span $V_m$.

Identify $V_m$ with $F[S_m]$: the word $x_{\sigma(1)}\cdots x_{\sigma(m)}$ is identified with $\sigma$. Then renaming the variables by
$\tau$ ($x_i\mapsto x_{\tau(i)}$) is left multiplication by $\tau$, and $W_{n,m}$ is a left ideal. Every spanning element of (F1) is a
renaming of one in which the word $a\,v_1\cdots v_n\,b$ is $x_1x_2\cdots x_m$. For a sequence $c=(c_0,c_1,\dots,c_{n+1})$ of
integers with sum $m$, $c_0,c_{n+1}\ge0$ and $c_1,\dots,c_n\ge1$, let $g_c\in F[S_m]$ be the element $a\cdot L(v_1,\dots,v_n)\cdot b$
in which $a,v_1,\dots,v_n,b$ are the consecutive pieces of $x_1x_2\cdots x_m$ of lengths $c_0,c_1,\dots,c_{n+1}$. Hence
\[
W_{n,m}=\sum_c F[S_m]\,g_c,
\]
a sum over $\binom{m+1}{n+1}$ sequences $c$ ($462$ for $(n,m)=(4,10)$). For $\mu\vdash m$ the image
$\rho_\mu(F[S_m]\,g_c)=\End(S^\mu)\,\rho_\mu(g_c)$ is the set of matrices whose rows lie in the row space of $\rho_\mu(g_c)$. So, by (F2),
$W_{n,m}=V_m$ if and only if for every $\mu\vdash m$ the matrices $\rho_\mu(g_c)$, stacked on top of each other, have rank $f^\mu$.

The matrices $\rho_\mu(\sigma)$ are taken in Young's seminormal form. Its entries are rational, and their denominators are products of
axial distances, which are smaller than $m$. So for a prime $p>m$ the entries are $p$-integral, and the rank modulo $p$ of a $p$-integral
matrix is at most its rank over $\mathbb{Q}$. Hence full rank modulo $p$ gives full rank over $\mathbb{Q}$, and so over every field of
characteristic $0$.

For $(n,m)=(4,10)$ the stacked matrices have full rank $f^\mu$ modulo $p=2147483629$ and modulo $p=2147483587$, for all $42$ partitions
$\mu\vdash10$. (One prime suffices; the second one checks the program.) Few of the $g_c$ are needed: the program adds the matrices
$\rho_\mu(g_c)$ in a random order and stops at full rank, and for every $\mu$ it stopped after at most $8$ of the $462$ elements.
Hence $W_{4,10}=V_{10}$, that is $d(4)\le10$, and $d(4)=10$ by Kuzmin's bound. For every $\mu\vdash10$ the program's matrices
$\rho_\mu(s_k)$ satisfy the Coxeter relations of $S_{10}$ modulo $p=2147483629$, and the trace of $\rho_\mu(\sigma)$ equals $\chi_\mu(\sigma)$ modulo
$p$ for one $\sigma$ in each conjugacy class (an independent program). The programs and logs are in the ancillary files.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Google's Gemini, Anthropic's Claude and OpenAI's ChatGPT. The author takes full responsibility for the paper.

\end{document}